\documentclass[a4paper,10pt]{article}
\usepackage{amsmath,amssymb,graphicx,eso-pic}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfminorversion\pdfminorversion=7\fi
\hypersetup{pdftitle={Spectral height inequalities and a uniform sieve for power-free polynomial values},
 pdfauthor={Lun Bi, Bohan Zhao, Weidi Zhao},pdfsubject={Number theory}}
\newcommand{\startsheet}[1]{\noindent\hypertarget{sheet#1}{}\null
}
\newcommand{\layer}[1]{\AddToShipoutPictureBG*{\AtPageLowerLeft{#1}}}
\newcommand{\glyphat}[5]{\put(#1,#2){\font\face=#3 at #4bp\relax\face\char#5\relax}}
\newcommand{\wordat}[6]{\put(#1,#2){\font\face=#3 at #4bp\relax\face\resizebox{#5bp}{!}{#6}}}
\newcommand{\linkarea}[1]{\ifdefined\XeTeXversion\XeTeXLinkBox{\phantom{#1}}\else\phantom{#1}\fi}
\newcommand{\finishsheet}{\par\clearpage}
\newcommand{\frontmatterblock}{%
\AddToShipoutPictureFG*{\AtPageLowerLeft{\put(79.37,783){\makebox(0,0)[lt]{%
\begin{minipage}[t]{436.53bp}
\centering
{\fontsize{17}{20}\selectfont\bfseries Spectral height inequalities and a uniform sieve\\for power-free polynomial values\par}
\vspace{10pt}
{\large Lun Bi\textsuperscript{1}\qquad Bohan Zhao\textsuperscript{2}\qquad Weidi Zhao\textsuperscript{2}\par}
\vspace{5pt}
{\small \textsuperscript{1}Renmin University of China\qquad
\textsuperscript{2}University of Electronic Science and Technology of China\par}
\vspace{12pt}
\begin{minipage}{410bp}
\fontsize{10}{12.3}\selectfont
\textbf{Abstract.} Let $F_1,\ldots,F_r$ be nonconstant integral polynomials, each separable over $\mathbb Q$, with sum of degrees at most $D$ and each of height at most $H^A$. For each polynomial and each prime we may forbid a different prime power of exponent at least two. The number of arguments in $[1,H]$ at which all values are nonzero and pass these tests equals $H$ times the product of the local densities, with error $O_{D,A,\varepsilon}(H^{1/2+\varepsilon})$. The polynomials may share factors. For a primitive separable $F$ of degree $d$ and $B\ge\max(2,\operatorname{ht}(F))$, we bound the sum of $(v_p(F(n))-1)\log p$ over at most one $n\in[1,H]$ with $F(n)\ne0$ per root class modulo $p^2$, summed over all primes, by $O_d(\sqrt H\log(2BH))$. The bound follows from a two-column spectral height inequality of OpenAI. We apply its good-prime version on shorter residue classes to control the remainder of inclusion--exclusion. For a fixed nonconstant separable $F\in\mathbb Z[T]$ with $s$ irreducible factors, we bound the number of pairs $(n,b)$ with $1\le n\le H$, $b>\sqrt H$ and $b^2\mid F(n)\ne0$ by $O_F(\sqrt H\log^s(2H))$. We also prove joint distribution estimates for local divisibility data, individual bounds in arithmetic progressions and uniform asymptotics in very short translated intervals.\par
\smallskip\small
\emph{2020 Mathematics Subject Classification.} Primary 11N32, 11N36. Secondary 11G50, 11N25, 11N37.\par
\emph{Key words and phrases.} Spectral heights, squarefree values, power-free values, inclusion--exclusion, short intervals.
\end{minipage}
\end{minipage}}}}}}
\newcommand{\contacts}{\AddToShipoutPictureFG*{\AtPageLowerLeft{\put(79.37,571){\makebox(0,0)[lt]{%
\begin{minipage}[t]{435bp}
\small\hrule\medskip
\textbf{Lun Bi}\quad Renmin University of China\\
\href{mailto:2024201866@ruc.edu.cn}{\texttt{2024201866@ruc.edu.cn}}\par\medskip
\textbf{Bohan Zhao}\quad University of Electronic Science and Technology of China\\
\href{mailto:202612330920@std.uestc.edu.cn}{\texttt{202612330920@std.uestc.edu.cn}}\par\medskip
\textbf{Weidi Zhao}\quad University of Electronic Science and Technology of China\\
\href{mailto:2024080906019@std.uestc.edu.cn}{\texttt{2024080906019@std.uestc.edu.cn}}
\end{minipage}}}}}}
\ifdefined\pdfmapline
\pdfmapline{=NewPXMI NewPXMI <NewPXMI.pfb}
\pdfmapline{=NewPXMI_gnu NewPXMI_gnu <NewPXMI_gnu.pfb}
\pdfmapline{=pxmiaX pxmiaX <pxmiaX.pfb}
\pdfmapline{=pxsys pxsys <pxsys.pfb}
\pdfmapline{=txexs txexs <txexs.pfb}
\pdfmapline{=txmiaSTbb txmiaSTbb <txmiaSTbb.pfb}
\fi
\begin{document}
\startsheet{1}
\layer{
\wordat{79.370}{457.375}{zpl-Bold-lf-t1}{11.9550}{8.9664}{1.}
\wordat{94.553}{457.375}{zpl-Bold-lf-t1}{11.9550}{69.0652}{Introduction}
\wordat{79.370}{436.310}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\wordat{97.716}{436.310}{zpl-Regular-lf-t1}{10.9090}{11.5676}{an}
\wordat{111.892}{436.310}{zpl-Regular-lf-t1}{10.9090}{36.5629}{integral}
\wordat{151.074}{436.310}{zpl-Regular-lf-t1}{10.9090}{54.1067}{polynomial}
\glyphat{208.016}{436.310}{NewPXMI}{10.9091}{27} 
\wordat{217.131}{436.310}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{237.850}{436.310}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{245.804}{436.310}{zpl-Regular-lf-t1}{10.9090}{28.3203}{prime}
\glyphat{277.065}{436.310}{NewPXMI}{10.9091}{63} 
\wordat{283.065}{436.310}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{288.378}{436.310}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{305.976}{436.310}{zpl-Regular-lf-t1}{10.9090}{47.3714}{frequency}
\wordat{355.966}{436.310}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{367.972}{436.310}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{385.580}{436.310}{zpl-Regular-lf-t1}{10.9090}{45.1050}{condition}
\glyphat{433.626}{436.310}{NewPXMI}{10.9091}{63} 
\wordat{439.626}{440.270}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{447.139}{436.310}{pxsys}{10.9091}{106} 
\glyphat{453.554}{436.310}{NewPXMI}{10.9091}{27} 
\glyphat{460.055}{436.310}{pxsys}{10.9091}{185} 
\glyphat{464.048}{436.310}{NewPXMI}{10.9091}{61} 
\glyphat{470.659}{436.310}{pxsys}{10.9091}{186} 
\wordat{477.045}{436.310}{zpl-Regular-lf-t1}{10.9090}{12.0594}{on}
\wordat{491.713}{436.310}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{499.678}{436.310}{zpl-Regular-lf-t1}{10.9090}{16.2289}{full}
\wordat{79.043}{422.219}{zpl-Regular-lf-t1}{10.9090}{32.5250}{period}
\wordat{114.595}{422.219}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{125.588}{422.219}{zpl-Regular-lf-t1}{10.9090}{57.2610}{determined}
\wordat{185.876}{422.219}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{200.920}{422.219}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{209.510}{422.219}{zpl-Regular-lf-t1}{10.9090}{20.0180}{root}
\wordat{232.555}{422.219}{zpl-Regular-lf-t1}{10.9090}{30.6112}{count.}
\wordat{268.018}{422.219}{zpl-Regular-lf-t1}{10.9090}{15.2221}{On}
\wordat{286.266}{422.219}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{294.868}{422.219}{zpl-Regular-lf-t1}{10.9090}{35.1399}{sample}
\wordat{333.034}{422.219}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{345.853}{422.219}{zpl-Regular-lf-t1}{10.9090}{31.5013}{length}
\glyphat{380.599}{422.219}{NewPXMI}{10.9091}{29} 
\wordat{389.762}{422.219}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{395.648}{422.219}{zpl-Regular-lf-t1}{10.9090}{22.8777}{even}
\wordat{421.564}{422.219}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{430.154}{422.219}{zpl-Regular-lf-t1}{10.9090}{29.1868}{single}
\wordat{462.367}{422.219}{zpl-Regular-lf-t1}{10.9090}{53.5334}{occurrence}
\wordat{79.370}{408.128}{zpl-Regular-lf-t1}{10.9090}{20.9967}{may}
\wordat{103.085}{408.128}{zpl-Regular-lf-t1}{10.9090}{11.4045}{be}
\wordat{117.219}{408.128}{zpl-Regular-lf-t1}{10.9090}{55.3651}{exceptional}
\wordat{175.314}{408.128}{zpl-Regular-lf-t1}{10.9090}{27.3731}{when}
\glyphat{205.738}{408.128}{NewPXMI}{10.9091}{63} 
\wordat{211.738}{412.088}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{219.480}{408.128}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{230.269}{408.128}{NewPXMI}{10.9091}{29} 
\wordat{239.431}{408.128}{zpl-Regular-lf-t1}{10.9090}{2.7627}{.}
\wordat{246.128}{408.128}{zpl-Regular-lf-t1}{10.9090}{15.6371}{We}
\wordat{264.495}{408.128}{zpl-Regular-lf-t1}{10.9090}{31.9924}{bound}
\wordat{299.205}{408.128}{zpl-Regular-lf-t1}{10.9090}{22.6875}{such}
\wordat{324.623}{408.128}{zpl-Regular-lf-t1}{10.9090}{57.8516}{occurrences}
\wordat{385.193}{408.128}{zpl-Regular-lf-t1}{10.9090}{13.9242}{for}
\wordat{401.835}{408.128}{zpl-Regular-lf-t1}{10.9090}{11.9571}{all}
\wordat{416.522}{408.128}{zpl-Regular-lf-t1}{10.9090}{33.9595}{primes}
\wordat{453.200}{408.128}{zpl-Regular-lf-t1}{10.9090}{42.7119}{together.}
\wordat{499.857}{408.128}{zpl-Regular-lf-t1}{10.9090}{16.2670}{For}
\wordat{79.370}{394.037}{zpl-Regular-lf-t1}{10.9090}{43.4073}{example,}
\wordat{125.505}{394.037}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{141.966}{394.037}{zpl-Regular-lf-t1}{10.9090}{26.6073}{every}
\wordat{171.301}{394.037}{zpl-Regular-lf-t1}{10.9090}{23.8473}{fixed}
\wordat{197.876}{394.037}{zpl-Regular-lf-t1}{10.9090}{44.5309}{primitive}
\wordat{245.134}{394.037}{zpl-Regular-lf-t1}{10.9090}{45.8946}{separable}
\wordat{293.756}{394.037}{zpl-Regular-lf-t1}{10.9090}{55.2219}{polynomial}
\wordat{351.705}{394.037}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{364.021}{394.037}{zpl-Regular-lf-t1}{10.9090}{37.9964}{positive}
\wordat{404.745}{394.037}{zpl-Regular-lf-t1}{10.9090}{35.6073}{degree,}
\wordat{119.993}{367.576}{zpl-Regular-lf-t1}{10.9090}{5.4546}{\char35{}}
\glyphat{125.448}{367.576}{pxsys}{10.9091}{102} 
\glyphat{130.706}{367.576}{pxsys}{10.9091}{185} 
\glyphat{134.698}{367.576}{NewPXMI}{10.9091}{61} 
\glyphat{141.637}{367.576}{NewPXMI}{10.9091}{150} 
\glyphat{146.731}{367.576}{NewPXMI}{10.9091}{63} 
\glyphat{152.731}{367.576}{pxsys}{10.9091}{186} 
\wordat{159.528}{367.576}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{165.506}{367.576}{NewPXMI}{10.9091}{45} 
\glyphat{177.429}{367.576}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{188.219}{367.576}{NewPXMI}{10.9091}{61} 
\glyphat{197.862}{367.576}{pxsys}{10.9091}{20} 
\wordat{208.837}{367.576}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{214.509}{367.576}{NewPXMI}{10.9091}{45} 
\glyphat{223.499}{367.576}{NewPXMI}{10.9091}{150} 
\glyphat{231.320}{367.576}{NewPXMI}{10.9091}{63} 
\wordat{237.320}{372.081}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{244.833}{367.576}{pxsys}{10.9091}{21} 
\glyphat{256.037}{367.576}{NewPXMI}{10.9091}{45} 
\glyphat{265.026}{367.576}{NewPXMI}{10.9091}{150} 
\glyphat{272.837}{367.576}{NewPXMI}{10.9091}{63} 
\wordat{278.842}{372.081}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{286.355}{367.576}{pxsys}{10.9091}{106} 
\glyphat{292.770}{367.576}{NewPXMI}{10.9091}{27} 
\glyphat{299.271}{367.576}{pxsys}{10.9091}{185} 
\glyphat{303.264}{367.576}{NewPXMI}{10.9091}{61} 
\glyphat{309.875}{367.576}{pxsys}{10.9091}{186} 
}
\layer{
\glyphat{316.682}{367.576}{pxmiaX}{10.9091}{60} 
\wordat{327.002}{367.576}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{332.457}{367.576}{pxsys}{10.9091}{103} 
\glyphat{340.748}{367.576}{pxsys}{10.9091}{28} 
\glyphat{351.610}{365.939}{NewPXMI}{7.9701}{27} 
\glyphat{359.889}{377.729}{pxsys}{10.9091}{112} 
\glyphat{368.180}{367.576}{NewPXMI}{10.9091}{45} 
\glyphat{398.660}{367.576}{pxsys}{10.9091}{185} 
\glyphat{402.653}{367.576}{NewPXMI}{10.9091}{45} 
\glyphat{414.347}{367.576}{pxsys}{10.9091}{50} 
\glyphat{423.969}{367.576}{txmiaSTbb}{11.4873}{78} 
\glyphat{432.579}{367.576}{NewPXMI}{10.9091}{150} 
\glyphat{440.292}{367.576}{NewPXMI}{10.9091}{45} 
\glyphat{451.987}{367.576}{pxsys}{10.9091}{21} 
\wordat{462.961}{367.576}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{468.416}{367.576}{pxsys}{10.9091}{186} 
\glyphat{472.365}{367.576}{NewPXMI}{10.9091}{149} 
\wordat{496.092}{367.576}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(1.1)}
\wordat{79.032}{342.526}{zpl-Regular-lf-t1}{10.9090}{21.2531}{This}
\wordat{104.235}{342.526}{zpl-Regular-lf-t1}{10.9090}{32.5473}{counts}
\wordat{140.744}{342.526}{zpl-Regular-lf-t1}{10.9090}{27.3842}{pairs,}
\wordat{172.390}{342.526}{zpl-Regular-lf-t1}{10.9090}{10.7935}{so}
\wordat{187.134}{342.526}{zpl-Regular-lf-t1}{10.9090}{19.4616}{that}
\wordat{210.545}{342.526}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{232.377}{342.526}{zpl-Regular-lf-t1}{10.9090}{26.8056}{value}
\wordat{263.133}{342.526}{zpl-Regular-lf-t1}{10.9090}{16.9802}{can}
\wordat{284.074}{342.526}{zpl-Regular-lf-t1}{10.9090}{50.5735}{contribute}
\wordat{338.598}{342.526}{zpl-Regular-lf-t1}{10.9090}{34.1496}{several}
\wordat{376.698}{342.526}{zpl-Regular-lf-t1}{10.9090}{29.5207}{times.}
\wordat{413.841}{342.526}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{436.418}{342.526}{zpl-Regular-lf-t1}{10.9090}{25.1031}{main}
\wordat{465.482}{342.526}{zpl-Regular-lf-t1}{10.9090}{50.4288}{arithmetic}
\wordat{79.370}{328.435}{zpl-Regular-lf-t1}{10.9090}{39.4816}{estimate}
\wordat{121.578}{328.435}{zpl-Regular-lf-t1}{10.9090}{18.8267}{also}
\wordat{143.141}{328.435}{zpl-Regular-lf-t1}{10.9090}{37.9955}{controls}
\wordat{183.863}{328.435}{zpl-Regular-lf-t1}{10.9090}{62.3494}{multiplicities}
\wordat{248.949}{328.435}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{269.775}{328.435}{zpl-Regular-lf-t1}{10.9090}{62.7450}{distinguishes}
\wordat{335.246}{328.435}{zpl-Regular-lf-t1}{10.9090}{40.3154}{different}
\wordat{378.299}{328.435}{zpl-Regular-lf-t1}{10.9090}{23.7445}{roots}
\wordat{404.780}{328.435}{zpl-Regular-lf-t1}{10.9090}{13.4492}{for}
\wordat{420.966}{328.435}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{438.692}{328.435}{zpl-Regular-lf-t1}{10.9090}{24.4395}{same}
\wordat{465.857}{328.435}{zpl-Regular-lf-t1}{10.9090}{30.9930}{prime.}
\wordat{500.806}{328.435}{zpl-Regular-lf-t1}{10.9090}{15.0956}{We}
\wordat{79.370}{314.344}{zpl-Regular-lf-t1}{10.9090}{16.4291}{use}
\wordat{98.526}{314.344}{zpl-Regular-lf-t1}{10.9090}{6.7309}{it}
\wordat{107.985}{314.344}{zpl-Regular-lf-t1}{10.9090}{12.3055}{on}
\wordat{123.017}{314.344}{zpl-Regular-lf-t1}{10.9090}{35.8037}{residue}
\wordat{161.548}{314.344}{zpl-Regular-lf-t1}{10.9090}{32.5746}{classes}
\wordat{196.850}{314.344}{zpl-Regular-lf-t1}{10.9090}{29.2146}{inside}
\wordat{228.792}{314.344}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{246.814}{314.344}{zpl-Regular-lf-t1}{10.9090}{34.4510}{sample}
\wordat{283.992}{314.344}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\wordat{296.123}{314.344}{zpl-Regular-lf-t1}{10.9090}{30.5237}{obtain}
\wordat{329.374}{314.344}{zpl-Regular-lf-t1}{10.9090}{5.4546}{a}
\wordat{337.556}{314.344}{zpl-Regular-lf-t1}{10.9090}{39.5782}{uniform}
\wordat{379.861}{314.344}{zpl-Regular-lf-t1}{10.9090}{26.5964}{sieve.}
\wordat{79.370}{289.294}{zpl-Bold-lf-t1}{10.9090}{16.3636}{1.1.}
\wordat{101.188}{289.294}{zpl-Bold-lf-t1}{10.9090}{15.1527}{An}
\wordat{119.068}{289.294}{zpl-Bold-lf-t1}{10.9090}{41.8037}{estimate}
\wordat{163.599}{289.294}{zpl-Bold-lf-t1}{10.9090}{14.4436}{for}
\wordat{180.770}{289.294}{zpl-Bold-lf-t1}{10.9090}{30.7309}{excess}
\wordat{214.228}{289.294}{zpl-Bold-lf-t1}{10.9090}{51.8946}{valuations}
\wordat{79.370}{271.217}{zpl-Regular-lf-t1}{10.9090}{15.7562}{Let}
\wordat{97.955}{271.217}{zpl-Regular-lf-t1}{10.9090}{9.9055}{ht}
\glyphat{107.860}{271.217}{pxsys}{10.9091}{185} 
\glyphat{111.853}{271.217}{NewPXMI}{10.9091}{27} 
\glyphat{118.355}{271.217}{pxsys}{10.9091}{186} 
\wordat{124.957}{271.217}{zpl-Regular-lf-t1}{10.9090}{33.4709}{denote}
\wordat{161.265}{271.217}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{179.681}{271.217}{zpl-Regular-lf-t1}{10.9090}{50.7293}{maximum}
\wordat{233.248}{271.217}{zpl-Regular-lf-t1}{10.9090}{41.4157}{absolute}
\wordat{277.490}{271.217}{zpl-Regular-lf-t1}{10.9090}{26.7945}{value}
\wordat{307.122}{271.217}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{319.729}{271.217}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{338.156}{271.217}{zpl-Regular-lf-t1}{10.9090}{57.4390}{coefficients.}
\wordat{399.834}{271.217}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{418.406}{271.217}{zpl-Regular-lf-t1}{10.9090}{49.8168}{normalize}
\glyphat{471.160}{271.217}{NewPXMI}{10.9091}{69} 
\glyphat{477.181}{269.581}{NewPXMI}{7.9701}{63} 
\glyphat{482.062}{271.217}{pxsys}{10.9091}{185} 
\glyphat{486.164}{271.217}{NewPXMI}{10.9091}{63} 
\glyphat{492.164}{271.217}{pxsys}{10.9091}{186} 
\glyphat{499.113}{271.217}{pxmiaX}{10.9091}{61} 
\wordat{509.575}{271.217}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{515.033}{271.217}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{78.945}{257.126}{zpl-Regular-lf-t1}{10.9090}{14.8364}{All}
\wordat{96.509}{257.126}{zpl-Regular-lf-t1}{10.9090}{52.2982}{logarithms}
\wordat{151.534}{257.126}{zpl-Regular-lf-t1}{10.9090}{14.9891}{are}
\wordat{169.251}{257.126}{zpl-Regular-lf-t1}{10.9090}{37.4400}{natural.}
\wordat{210.629}{257.126}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{231.618}{257.126}{zpl-Regular-lf-t1}{10.9090}{22.8327}{term}
\wordat{257.178}{257.126}{zpl-Italic-lf-t1}{10.9090}{39.9273}{separable}
\wordat{299.832}{257.126}{zpl-Regular-lf-t1}{10.9090}{27.1636}{refers}
\wordat{329.723}{257.126}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\wordat{341.854}{257.126}{zpl-Regular-lf-t1}{10.9090}{56.6401}{separability}
\wordat{401.222}{257.126}{zpl-Regular-lf-t1}{10.9090}{20.9454}{over}
\glyphat{424.890}{257.126}{txmiaSTbb}{11.4873}{81} 
\wordat{433.183}{257.126}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
}
\layer{
\wordat{79.010}{235.065}{zpl-Bold-lf-t1}{10.9090}{45.7554}{Theorem}
\wordat{128.048}{235.065}{zpl-Bold-lf-t1}{10.9090}{8.6570}{A}
\wordat{139.988}{235.065}{zpl-Regular-lf-t1}{10.9090}{35.6852}{(Excess}
\wordat{178.955}{235.065}{zpl-Regular-lf-t1}{10.9090}{51.1632}{valuations}
\wordat{233.401}{235.065}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{248.701}{235.065}{zpl-Regular-lf-t1}{10.9090}{36.5197}{residue}
\wordat{288.503}{235.065}{zpl-Regular-lf-t1}{10.9090}{26.8835}{class)}
\wordat{315.387}{235.065}{zpl-Bold-lf-t1}{10.9090}{2.7818}{.}
\wordat{323.076}{235.065}{zpl-Italic-lf-t1}{10.9090}{14.2207}{Let}
\glyphat{340.799}{235.065}{NewPXMI}{10.9091}{27} 
\glyphat{351.108}{235.065}{pxsys}{10.9091}{50} 
\glyphat{361.500}{235.065}{txmiaSTbb}{11.4873}{90} 
\glyphat{368.507}{235.065}{pxsys}{10.9091}{187} 
\glyphat{372.107}{235.065}{NewPXMI}{10.9091}{41} 
\glyphat{379.471}{235.065}{pxsys}{10.9091}{188} 
\wordat{386.574}{235.065}{zpl-Italic-lf-t1}{10.9090}{9.4804}{be}
\wordat{399.337}{235.065}{zpl-Italic-lf-t1}{10.9090}{41.2599}{primitive}
\wordat{443.880}{235.065}{zpl-Italic-lf-t1}{10.9090}{16.6909}{and}
\wordat{463.853}{235.065}{zpl-Italic-lf-t1}{10.9090}{40.7370}{separable}
\wordat{507.873}{235.065}{zpl-Italic-lf-t1}{10.9090}{8.0339}{of}
\wordat{79.370}{220.974}{zpl-Italic-lf-t1}{10.9090}{27.4177}{degree}
\glyphat{109.840}{220.974}{NewPXMI}{10.9091}{51} 
\glyphat{118.655}{220.974}{pxsys}{10.9091}{21} 
\wordat{129.640}{220.974}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{135.090}{220.974}{zpl-Italic-lf-t1}{10.9090}{2.7082}{,}
\wordat{140.528}{220.974}{zpl-Italic-lf-t1}{10.9090}{10.8327}{let}
\glyphat{154.303}{220.974}{NewPXMI}{10.9091}{29} 
\glyphat{166.499}{220.974}{pxsys}{10.9091}{21} 
\wordat{177.485}{220.974}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{185.662}{220.974}{zpl-Italic-lf-t1}{10.9090}{9.2295}{be}
\wordat{197.621}{220.974}{zpl-Italic-lf-t1}{10.9090}{10.8327}{an}
\wordat{211.184}{220.974}{zpl-Italic-lf-t1}{10.9090}{30.2016}{integer}
\wordat{244.115}{220.974}{zpl-Italic-lf-t1}{10.9090}{16.2491}{and}
\wordat{263.094}{220.974}{zpl-Italic-lf-t1}{10.9090}{17.2782}{take}
\glyphat{283.314}{220.974}{NewPXMI}{10.9091}{23} 
\glyphat{293.230}{220.974}{pxsys}{10.9091}{21} 
\wordat{304.216}{220.974}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{324.932}{220.974}{pxsys}{10.9091}{185} 
\wordat{328.707}{220.974}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{334.489}{220.974}{NewPXMI}{10.9091}{150} 
\wordat{339.245}{220.974}{zpl-Regular-lf-t1}{10.9090}{9.9055}{ht}
\glyphat{349.150}{220.974}{pxsys}{10.9091}{185} 
\glyphat{353.143}{220.974}{NewPXMI}{10.9091}{27} 
\glyphat{359.645}{220.974}{pxsys}{10.9091}{186} 
\glyphat{363.419}{220.974}{pxsys}{10.9091}{186} 
\wordat{367.196}{220.974}{zpl-Italic-lf-t1}{10.9090}{2.7082}{.}
\wordat{373.847}{220.974}{zpl-Italic-lf-t1}{10.9090}{14.7108}{For}
\wordat{391.288}{220.974}{zpl-Italic-lf-t1}{10.9090}{23.4745}{every}
\wordat{417.492}{220.974}{zpl-Italic-lf-t1}{10.9090}{25.2836}{prime}
\glyphat{445.828}{220.974}{NewPXMI}{10.9091}{63} 
\wordat{454.556}{220.974}{zpl-Italic-lf-t1}{10.9090}{27.6560}{choose}
\wordat{484.942}{220.974}{zpl-Italic-lf-t1}{10.9090}{16.0758}{any}
\wordat{503.747}{220.974}{zpl-Italic-lf-t1}{10.9090}{12.0352}{set}
\glyphat{206.109}{195.924}{NewPXMI}{10.9091}{40} 
\glyphat{212.523}{194.288}{NewPXMI}{7.9701}{63} 
\glyphat{220.435}{195.924}{pxsys}{10.9091}{18} 
\glyphat{231.420}{195.924}{pxsys}{10.9091}{102} 
\wordat{236.679}{195.924}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{245.166}{195.924}{pxsys}{10.9091}{20} 
\glyphat{256.359}{195.924}{NewPXMI}{10.9091}{61} 
\glyphat{266.002}{195.924}{pxsys}{10.9091}{20} 
\glyphat{277.206}{195.924}{NewPXMI}{10.9091}{29} 
\wordat{289.402}{195.924}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{295.370}{195.924}{NewPXMI}{10.9091}{27} 
\glyphat{301.871}{195.924}{pxsys}{10.9091}{185} 
\glyphat{305.864}{195.924}{NewPXMI}{10.9091}{61} 
\glyphat{312.475}{195.924}{pxsys}{10.9091}{186} 
\glyphat{319.282}{195.924}{pxmiaX}{10.9091}{60} 
\wordat{329.613}{195.924}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{335.395}{195.924}{NewPXMI}{10.9091}{150} 
\glyphat{343.217}{195.924}{NewPXMI}{10.9091}{63} 
\wordat{349.212}{200.430}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{356.725}{195.924}{pxsys}{10.9091}{106} 
\glyphat{363.140}{195.924}{NewPXMI}{10.9091}{27} 
\glyphat{369.641}{195.924}{pxsys}{10.9091}{185} 
\glyphat{373.634}{195.924}{NewPXMI}{10.9091}{61} 
\glyphat{380.245}{195.924}{pxsys}{10.9091}{186} 
\glyphat{384.020}{195.924}{pxsys}{10.9091}{103} 
\wordat{79.370}{170.874}{zpl-Italic-lf-t1}{10.9090}{10.9091}{on}
\wordat{93.006}{170.874}{zpl-Italic-lf-t1}{10.9090}{26.0400}{which}
\wordat{121.774}{170.874}{zpl-Italic-lf-t1}{10.9090}{41.7491}{reduction}
\wordat{166.250}{170.874}{zpl-Italic-lf-t1}{10.9090}{32.7273}{modulo}
\glyphat{202.032}{170.874}{NewPXMI}{10.9091}{63} 
\wordat{208.032}{174.834}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{215.242}{170.874}{zpl-Italic-lf-t1}{10.9090}{7.2764}{is}
\wordat{225.246}{170.874}{zpl-Italic-lf-t1}{10.9090}{39.7419}{injective.}
\wordat{268.926}{170.874}{zpl-Italic-lf-t1}{10.9090}{45.9709}{Uniformly}
\wordat{317.624}{170.874}{zpl-Italic-lf-t1}{10.9090}{9.0982}{in}
\wordat{329.449}{170.874}{zpl-Italic-lf-t1}{10.9090}{21.5455}{these}
\wordat{353.722}{170.874}{zpl-Italic-lf-t1}{10.9090}{33.2073}{choices,}
\glyphat{164.560}{155.859}{txexs}{11.4873}{213} 
\glyphat{170.086}{131.357}{NewPXMI}{7.9701}{63} 
\glyphat{183.185}{155.859}{txexs}{11.4873}{213} 
\glyphat{181.734}{130.748}{NewPXMI}{7.9701}{61} 
\glyphat{186.564}{130.748}{pxsys}{7.9701}{50} 
\glyphat{191.457}{130.748}{NewPXMI}{7.9701}{40} 
\glyphat{196.151}{129.552}{NewPXMI}{6.0772}{63} 
\glyphat{200.910}{152.859}{txexs}{11.4873}{0} 
\glyphat{204.617}{144.099}{NewPXMI}{10.9091}{69} 
\glyphat{210.638}{142.463}{NewPXMI}{7.9701}{63} 
}
\layer{
\glyphat{215.519}{144.099}{pxsys}{10.9091}{185} 
\glyphat{219.512}{144.099}{NewPXMI}{10.9091}{27} 
\glyphat{226.014}{144.099}{pxsys}{10.9091}{185} 
\glyphat{230.006}{144.099}{NewPXMI}{10.9091}{61} 
\glyphat{236.617}{144.099}{pxsys}{10.9091}{186} 
\glyphat{240.392}{144.099}{pxsys}{10.9091}{186} 
\glyphat{246.588}{144.099}{pxsys}{10.9091}{0} 
\wordat{256.308}{144.099}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{261.997}{152.859}{txexs}{11.4873}{1} 
\wordat{268.102}{144.099}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{285.447}{144.099}{NewPXMI}{10.9091}{63} 
\glyphat{294.469}{144.099}{pxsys}{10.9091}{20} 
\wordat{305.455}{144.099}{zpl-Regular-lf-t1}{10.9090}{16.3637}{132}
\glyphat{322.146}{144.099}{NewPXMI}{10.9091}{51} 
\glyphat{327.928}{144.099}{pxsys}{10.9091}{185} 
\glyphat{332.029}{144.099}{NewPXMI}{10.9091}{51} 
\wordat{337.813}{148.604}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{344.721}{144.099}{pxsys}{10.9091}{184} 
\wordat{354.441}{144.099}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{359.896}{144.099}{pxsys}{10.9091}{186} 
\glyphat{363.672}{154.253}{pxsys}{10.9091}{112} 
\glyphat{371.963}{144.099}{NewPXMI}{10.9091}{29} 
\wordat{382.948}{144.099}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{398.145}{144.099}{pxsys}{10.9091}{185} 
\wordat{401.919}{144.099}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{407.592}{144.099}{NewPXMI}{10.9091}{23} 
\glyphat{414.694}{144.099}{NewPXMI}{10.9091}{29} 
\glyphat{423.858}{144.099}{pxsys}{10.9091}{186} 
\glyphat{427.807}{144.099}{NewPXMI}{10.9091}{149} 
\wordat{496.098}{144.099}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(1.2)}
\wordat{78.705}{106.827}{zpl-Italic-lf-t1}{10.9090}{24.5782}{There}
\wordat{106.010}{106.827}{zpl-Italic-lf-t1}{10.9090}{7.2764}{is}
\wordat{116.014}{106.827}{zpl-Italic-lf-t1}{10.9090}{10.9091}{no}
\wordat{129.650}{106.827}{zpl-Italic-lf-t1}{10.9090}{45.1637}{restriction}
\wordat{177.541}{106.827}{zpl-Italic-lf-t1}{10.9090}{10.9091}{on}
\wordat{191.178}{106.827}{zpl-Italic-lf-t1}{10.9090}{13.0582}{the}
\wordat{206.963}{106.827}{zpl-Italic-lf-t1}{10.9090}{32.2909}{relative}
\wordat{241.982}{106.827}{zpl-Italic-lf-t1}{10.9090}{20.6073}{sizes}
\wordat{265.316}{106.827}{zpl-Italic-lf-t1}{10.9090}{7.8763}{of}
\glyphat{276.138}{106.827}{NewPXMI}{10.9091}{23} 
\wordat{285.749}{106.827}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\glyphat{305.058}{106.827}{NewPXMI}{10.9091}{29} 
\wordat{314.222}{106.827}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{295.172}{60.975}{zpl-Regular-lf-t1}{8.9660}{4.4832}{1}
\put(367.961,377.729){\rule{8.880bp}{0.638bp}}
\put(371.745,154.253){\rule{9.382bp}{0.638bp}}
}

\pdfbookmark[0]{Spectral height inequalities and a uniform sieve for power-free polynomial values}{heading0}
\pdfbookmark[1]{1 Introduction}{heading1}
\frontmatterblock
\finishsheet
\startsheet{2}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{4.4832}{2}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{92.387}{751.561}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{112.176}{751.561}{NewPXMI}{10.9091}{63} 
\wordat{118.176}{755.521}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{126.175}{751.561}{pxsys}{10.9091}{21} 
\glyphat{137.859}{751.561}{NewPXMI}{10.9091}{29} 
\wordat{150.102}{751.561}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{171.055}{751.561}{zpl-Regular-lf-t1}{10.9090}{21.1418}{may}
\wordat{195.279}{751.561}{zpl-Regular-lf-t1}{10.9090}{20.5966}{take}
\wordat{218.947}{751.561}{zpl-Regular-lf-t1}{10.9090}{27.1506}{every}
\wordat{249.179}{751.561}{zpl-Regular-lf-t1}{10.9090}{35.9522}{eligible}
\wordat{288.203}{751.561}{zpl-Regular-lf-t1}{10.9090}{30.3663}{index.}
\wordat{323.554}{751.561}{zpl-Regular-lf-t1}{10.9090}{24.3687}{With}
\glyphat{351.213}{751.561}{NewPXMI}{10.9091}{29} 
\glyphat{363.889}{751.561}{pxmiaX}{10.9091}{61} 
\glyphat{374.929}{751.561}{NewPXMI}{10.9091}{45} 
\wordat{383.586}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{389.528}{751.561}{zpl-Regular-lf-t1}{10.9090}{28.0964}{apply}
\wordat{420.700}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{424.333}{751.561}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.2}
\wordat{437.969}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{444.678}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\glyphat{457.567}{751.561}{NewPXMI}{10.9091}{27} 
\glyphat{464.069}{751.561}{pxsys}{10.9091}{185} 
\glyphat{468.062}{751.561}{NewPXMI}{10.9091}{45} 
\glyphat{479.342}{751.561}{pxsys}{10.9091}{184} 
\glyphat{489.040}{751.561}{NewPXMI}{10.9091}{41} 
\glyphat{496.403}{751.561}{pxsys}{10.9091}{186} 
\wordat{500.179}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{506.121}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{79.370}{737.470}{zpl-Regular-lf-t1}{10.9090}{31.3344}{height}
\glyphat{113.863}{737.470}{NewPXMI}{10.9091}{36} 
\glyphat{122.837}{735.833}{NewPXMI}{7.9701}{27} 
\glyphat{128.085}{737.470}{pxsys}{10.9091}{185} 
\glyphat{132.078}{737.470}{NewPXMI}{10.9091}{45} 
\glyphat{140.979}{741.430}{NewPXMI}{7.9701}{51} 
\glyphat{145.701}{737.470}{pxsys}{10.9091}{186} 
\wordat{149.476}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{155.251}{737.470}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{177.027}{737.470}{zpl-Regular-lf-t1}{10.9090}{16.7577}{use}
\wordat{196.729}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{214.074}{737.470}{NewPXMI}{10.9091}{63} 
\glyphat{223.402}{737.470}{pxsys}{10.9091}{21} 
\glyphat{234.671}{737.470}{pxsys}{10.9091}{185} 
\wordat{238.445}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{255.682}{737.470}{NewPXMI}{10.9091}{45} 
\glyphat{264.344}{737.470}{pxsys}{10.9091}{186} 
\glyphat{268.118}{737.470}{pxsys}{10.9091}{157} 
\wordat{273.398}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{281.794}{737.470}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{294.323}{737.470}{zpl-Regular-lf-t1}{10.9090}{31.1341}{obtain}
\wordat{328.403}{737.470}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{332.036}{737.470}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.1}
\wordat{345.672}{737.470}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{349.305}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{356.660}{737.470}{zpl-Regular-lf-t1}{10.9090}{11.8506}{At}
\wordat{371.448}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{389.986}{737.470}{zpl-Regular-lf-t1}{10.9090}{25.9043}{other}
\wordat{418.839}{737.470}{zpl-Regular-lf-t1}{10.9090}{42.3615}{extreme,}
\wordat{464.194}{737.470}{zpl-Regular-lf-t1}{10.9090}{31.2788}{taking}
\wordat{498.410}{737.470}{zpl-Regular-lf-t1}{10.9090}{17.4921}{just}
\wordat{79.370}{723.379}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{100.156}{723.379}{zpl-Regular-lf-t1}{10.9090}{27.5845}{index}
\wordat{130.633}{723.379}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{143.318}{723.379}{zpl-Regular-lf-t1}{10.9090}{42.9958}{maximal}
\wordat{189.207}{723.379}{zpl-Regular-lf-t1}{10.9090}{46.4564}{valuation}
\wordat{238.557}{723.379}{zpl-Regular-lf-t1}{10.9090}{16.4128}{per}
\wordat{257.874}{723.379}{zpl-Regular-lf-t1}{10.9090}{29.4761}{prime}
\wordat{290.243}{723.379}{zpl-Regular-lf-t1}{10.9090}{36.9314}{bounds}
\wordat{330.079}{723.379}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{348.572}{723.379}{zpl-Regular-lf-t1}{10.9090}{48.6039}{difference}
\wordat{400.080}{723.379}{zpl-Regular-lf-t1}{10.9090}{41.0819}{between}
\wordat{444.067}{723.379}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{462.560}{723.379}{zpl-Regular-lf-t1}{10.9090}{53.3442}{logarithms}
\wordat{79.370}{709.288}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{92.333}{709.288}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{111.116}{709.288}{zpl-Regular-lf-t1}{10.9090}{22.3102}{least}
\wordat{136.609}{709.288}{zpl-Regular-lf-t1}{10.9090}{43.2184}{common}
\wordat{183.010}{709.288}{zpl-Regular-lf-t1}{10.9090}{41.8942}{multiple}
\wordat{228.086}{709.288}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{241.061}{709.288}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{259.832}{709.288}{zpl-Regular-lf-t1}{10.9090}{31.5236}{values}
\wordat{294.538}{709.288}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{316.559}{709.288}{zpl-Regular-lf-t1}{10.9090}{11.5835}{its}
\wordat{331.325}{709.288}{zpl-Regular-lf-t1}{10.9090}{33.5710}{radical}
\wordat{368.090}{709.288}{zpl-Regular-lf-t1}{10.9090}{50.9184}{(Corollary}
\wordat{422.190}{709.288}{zpl-Regular-lf-t1}{10.9090}{13.9091}{3.2}
\wordat{436.099}{709.288}{zpl-Regular-lf-t1}{10.9090}{6.4872}{).}
\wordat{447.894}{709.288}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{461.303}{709.288}{zpl-Regular-lf-t1}{10.9090}{33.5376}{degree}
\wordat{498.023}{709.288}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{79.370}{695.197}{zpl-Regular-lf-t1}{10.9090}{18.2265}{this}
\wordat{101.102}{695.197}{zpl-Regular-lf-t1}{10.9090}{31.0006}{choice}
\wordat{135.618}{695.197}{zpl-Regular-lf-t1}{10.9090}{32.8143}{attains}
}
\layer{
\wordat{171.938}{695.197}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{191.043}{695.197}{zpl-Regular-lf-t1}{10.9090}{53.5111}{maximum.}
\wordat{250.841}{695.197}{zpl-Regular-lf-t1}{10.9090}{42.9624}{Example}
\wordat{297.320}{695.197}{zpl-Regular-lf-t1}{10.9090}{13.9091}{3.3}
\wordat{314.734}{695.197}{zpl-Regular-lf-t1}{10.9090}{30.8337}{shows}
\wordat{349.084}{695.197}{zpl-Regular-lf-t1}{10.9090}{19.4505}{that}
\wordat{372.051}{695.197}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{391.156}{695.197}{zpl-Regular-lf-t1}{10.9090}{26.8279}{order}
\wordat{421.501}{695.197}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{434.720}{695.197}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{438.353}{695.197}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.2}
\wordat{451.989}{695.197}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{459.131}{695.197}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{470.592}{695.197}{zpl-Regular-lf-t1}{10.9090}{28.0073}{sharp}
\wordat{502.116}{695.197}{zpl-Regular-lf-t1}{10.9090}{14.0093}{for}
\wordat{79.065}{681.105}{zpl-Regular-lf-t1}{10.9090}{36.6699}{varying}
\wordat{118.440}{681.105}{zpl-Regular-lf-t1}{10.9090}{43.6296}{primitive}
\wordat{164.774}{681.105}{zpl-Regular-lf-t1}{10.9090}{49.5952}{quadratics}
\wordat{217.074}{681.105}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{229.176}{681.105}{zpl-Regular-lf-t1}{10.9090}{30.1056}{height}
\wordat{261.997}{681.105}{zpl-Regular-lf-t1}{10.9090}{55.1223}{comparable}
\wordat{319.824}{681.105}{zpl-Regular-lf-t1}{10.9090}{21.8950}{with}
\glyphat{344.650}{681.105}{NewPXMI}{10.9091}{29} 
\wordat{353.813}{681.105}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{360.420}{681.105}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{381.021}{681.105}{zpl-Regular-lf-t1}{10.9090}{39.8664}{example}
\wordat{423.593}{681.105}{zpl-Regular-lf-t1}{10.9090}{20.6335}{uses}
\wordat{446.931}{681.105}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{454.981}{681.105}{zpl-Regular-lf-t1}{10.9090}{28.3202}{prime}
\wordat{486.006}{681.105}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{498.119}{681.105}{zpl-Regular-lf-t1}{10.9090}{17.7897}{bad}
\wordat{79.370}{667.014}{zpl-Regular-lf-t1}{10.9090}{49.3855}{reduction.}
\wordat{79.370}{642.813}{zpl-Bold-lf-t1}{10.9090}{16.3636}{1.2.}
\wordat{101.188}{642.813}{zpl-Bold-lf-t1}{10.9090}{8.4873}{A}
\wordat{112.403}{642.813}{zpl-Bold-lf-t1}{10.9090}{41.3782}{uniform}
\wordat{156.508}{642.813}{zpl-Bold-lf-t1}{10.9090}{25.1782}{sieve}
\wordat{79.032}{624.737}{zpl-Regular-lf-t1}{10.9090}{18.4992}{The}
\wordat{100.250}{624.737}{zpl-Regular-lf-t1}{10.9090}{51.3094}{conditions}
\wordat{154.278}{624.737}{zpl-Regular-lf-t1}{10.9090}{9.1281}{at}
\wordat{166.124}{624.737}{zpl-Regular-lf-t1}{10.9090}{17.7588}{one}
\wordat{186.602}{624.737}{zpl-Regular-lf-t1}{10.9090}{29.2739}{prime}
\wordat{218.583}{624.737}{zpl-Regular-lf-t1}{10.9090}{16.8637}{can}
\wordat{238.165}{624.737}{zpl-Regular-lf-t1}{10.9090}{35.2083}{involve}
\wordat{276.092}{624.737}{zpl-Regular-lf-t1}{10.9090}{33.9153}{several}
\wordat{312.726}{624.737}{zpl-Regular-lf-t1}{10.9090}{63.3881}{polynomials.}
\wordat{380.048}{624.737}{zpl-Regular-lf-t1}{10.9090}{26.0802}{Their}
\wordat{408.847}{624.737}{zpl-Regular-lf-t1}{10.9090}{22.8975}{local}
\wordat{434.463}{624.737}{zpl-Regular-lf-t1}{10.9090}{54.1826}{probability}
\wordat{491.364}{624.737}{zpl-Regular-lf-t1}{10.9090}{24.5441}{must}
\wordat{79.370}{610.646}{zpl-Regular-lf-t1}{10.9090}{11.4834}{be}
\wordat{93.869}{610.646}{zpl-Regular-lf-t1}{10.9090}{49.7723}{computed}
\wordat{146.657}{610.646}{zpl-Regular-lf-t1}{10.9090}{27.3286}{using}
\wordat{177.001}{610.646}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{185.580}{610.646}{zpl-Regular-lf-t1}{10.9090}{43.2184}{common}
\wordat{231.814}{610.646}{zpl-Regular-lf-t1}{10.9090}{50.7849}{argument.}
\wordat{287.395}{610.646}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{309.037}{610.646}{zpl-Regular-lf-t1}{10.9090}{36.1970}{symbol}
\glyphat{348.253}{610.646}{pxsys}{10.9091}{49} 
\wordat{361.064}{610.646}{zpl-Regular-lf-t1}{10.9090}{29.7989}{below}
\wordat{393.878}{610.646}{zpl-Regular-lf-t1}{10.9090}{31.9130}{means}
\wordat{428.807}{610.646}{zpl-Regular-lf-t1}{10.9090}{19.4616}{that}
\wordat{451.284}{610.646}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{469.900}{610.646}{zpl-Regular-lf-t1}{10.9090}{46.0002}{indicated}
\wordat{79.370}{596.555}{zpl-Regular-lf-t1}{10.9090}{46.0255}{condition}
\wordat{128.123}{596.555}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{138.650}{596.555}{zpl-Regular-lf-t1}{10.9090}{40.4946}{omitted.}
\wordat{79.010}{576.190}{zpl-Bold-lf-t1}{10.9090}{45.7554}{Theorem}
\wordat{127.581}{576.190}{zpl-Bold-lf-t1}{10.9090}{7.4219}{B}
\wordat{137.818}{576.190}{zpl-Regular-lf-t1}{10.9090}{71.0477}{(Simultaneous}
\wordat{211.681}{576.190}{zpl-Regular-lf-t1}{10.9090}{53.1995}{power-free}
\wordat{267.695}{576.190}{zpl-Regular-lf-t1}{10.9090}{35.2178}{values)}
\wordat{302.913}{576.190}{zpl-Bold-lf-t1}{10.9090}{2.7818}{.}
\wordat{310.613}{576.190}{zpl-Italic-lf-t1}{10.9090}{14.3987}{Fix}
\wordat{327.827}{576.190}{zpl-Italic-lf-t1}{10.9090}{11.1273}{an}
\wordat{341.770}{576.190}{zpl-Italic-lf-t1}{10.9090}{31.0451}{integer}
\glyphat{375.843}{576.190}{NewPXMI}{10.9091}{25} 
\glyphat{388.028}{576.190}{pxsys}{10.9091}{21} 
\wordat{399.123}{576.190}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{407.392}{576.190}{zpl-Italic-lf-t1}{10.9090}{16.6909}{and}
\wordat{426.898}{576.190}{zpl-Italic-lf-t1}{10.9090}{16.4128}{real}
\wordat{446.126}{576.190}{zpl-Italic-lf-t1}{10.9090}{39.0568}{numbers}
\glyphat{488.216}{576.190}{NewPXMI}{10.9091}{22} 
\glyphat{499.354}{576.190}{pxsys}{10.9091}{21} 
\wordat{510.449}{576.190}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{79.370}{562.099}{zpl-Italic-lf-t1}{10.9090}{16.6909}{and}
\glyphat{99.850}{562.099}{NewPXMI_gnu}{10.9091}{17} 
\glyphat{109.625}{562.099}{NewPXMI_gnu}{10.9091}{55} 
\wordat{121.210}{562.099}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{126.670}{562.099}{zpl-Italic-lf-t1}{10.9090}{2.7818}{.}
\wordat{135.594}{562.099}{zpl-Italic-lf-t1}{10.9090}{14.2207}{Let}
\glyphat{153.493}{562.099}{NewPXMI}{10.9091}{29} 
\glyphat{166.704}{562.099}{pxsys}{10.9091}{21} 
\wordat{178.715}{562.099}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{187.626}{562.099}{zpl-Italic-lf-t1}{10.9090}{9.4804}{be}
\wordat{200.567}{562.099}{zpl-Italic-lf-t1}{10.9090}{11.1273}{an}
\wordat{215.155}{562.099}{zpl-Italic-lf-t1}{10.9090}{31.0451}{integer}
\wordat{249.661}{562.099}{zpl-Italic-lf-t1}{10.9090}{16.6909}{and}
\wordat{269.812}{562.099}{zpl-Italic-lf-t1}{10.9090}{11.1273}{let}
\wordat{284.403}{562.099}{zpl-Bold-lf-t1}{10.9090}{6.0655}{F}
\glyphat{294.516}{562.099}{pxmiaX}{10.9091}{61} 
}
\layer{
\glyphat{305.861}{562.099}{pxsys}{10.9091}{185} 
\glyphat{309.854}{562.099}{NewPXMI}{10.9091}{27} 
\wordat{315.925}{560.463}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{320.735}{562.099}{NewPXMI}{10.9091}{150} 
\glyphat{325.677}{562.099}{NewPXMI}{10.9091}{149} 
\glyphat{330.575}{562.099}{NewPXMI}{10.9091}{149} 
\glyphat{335.484}{562.099}{NewPXMI}{10.9091}{149} 
\glyphat{340.546}{562.099}{NewPXMI}{10.9091}{150} 
\glyphat{345.520}{562.099}{NewPXMI}{10.9091}{27} 
\glyphat{351.749}{560.463}{NewPXMI}{7.9701}{65} 
\glyphat{355.826}{562.099}{pxsys}{10.9091}{186} 
\wordat{363.062}{562.099}{zpl-Italic-lf-t1}{10.9090}{9.4804}{be}
\wordat{376.003}{562.099}{zpl-Italic-lf-t1}{10.9090}{4.9405}{a}
\wordat{384.404}{562.099}{zpl-Italic-lf-t1}{10.9090}{22.8777}{tuple}
\wordat{410.742}{562.099}{zpl-Italic-lf-t1}{10.9090}{8.0339}{of}
\wordat{422.237}{562.099}{zpl-Italic-lf-t1}{10.9090}{55.4584}{nonconstant}
\wordat{481.156}{562.099}{zpl-Italic-lf-t1}{10.9090}{34.7505}{integral}
\wordat{79.370}{548.008}{zpl-Italic-lf-t1}{10.9090}{55.7891}{polynomials,}
\wordat{137.886}{548.008}{zpl-Italic-lf-t1}{10.9090}{18.7636}{each}
\wordat{159.377}{548.008}{zpl-Italic-lf-t1}{10.9090}{39.9273}{separable}
\wordat{202.032}{548.008}{zpl-Italic-lf-t1}{10.9090}{18.6218}{over}
\glyphat{223.376}{548.008}{txmiaSTbb}{11.4873}{81} 
\wordat{231.670}{548.008}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{237.125}{548.008}{zpl-Italic-lf-t1}{10.9090}{19.7237}{with}
\glyphat{213.929}{533.216}{NewPXMI}{7.9701}{65} 
\glyphat{208.040}{530.914}{txexs}{11.4873}{213} 
\glyphat{209.792}{505.803}{NewPXMI}{7.9701}{56} 
\glyphat{212.406}{505.803}{pxmiaX}{7.9701}{61} 
\wordat{217.738}{505.803}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{225.055}{519.154}{zpl-Regular-lf-t1}{10.9090}{17.9564}{deg}
\glyphat{245.051}{519.154}{NewPXMI}{10.9091}{27} 
\glyphat{251.352}{517.518}{NewPXMI}{7.9701}{56} 
\glyphat{257.495}{519.154}{pxsys}{10.9091}{20} 
\glyphat{268.699}{519.154}{NewPXMI}{10.9091}{25} 
\glyphat{278.059}{519.154}{NewPXMI}{10.9091}{150} 
\wordat{304.633}{519.154}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{313.808}{511.514}{NewPXMI}{7.9701}{56} 
\wordat{327.172}{519.154}{zpl-Regular-lf-t1}{10.9090}{9.9055}{ht}
\glyphat{337.077}{519.154}{pxsys}{10.9091}{185} 
\glyphat{341.070}{519.154}{NewPXMI}{10.9091}{27} 
\glyphat{347.375}{517.518}{NewPXMI}{7.9701}{56} 
\glyphat{350.487}{519.154}{pxsys}{10.9091}{186} 
\glyphat{357.294}{519.154}{pxsys}{10.9091}{20} 
\glyphat{368.498}{519.154}{NewPXMI}{10.9091}{29} 
\glyphat{377.816}{523.660}{NewPXMI}{7.9701}{22} 
\glyphat{384.323}{519.154}{NewPXMI}{10.9091}{149} 
\wordat{78.705}{489.797}{zpl-Italic-lf-t1}{10.9090}{16.6909}{The}
\wordat{98.512}{489.797}{zpl-Italic-lf-t1}{10.9090}{54.1231}{polynomials}
\wordat{155.750}{489.797}{zpl-Italic-lf-t1}{10.9090}{19.1612}{may}
\wordat{178.027}{489.797}{zpl-Italic-lf-t1}{10.9090}{20.0180}{have}
\wordat{201.161}{489.797}{zpl-Italic-lf-t1}{10.9090}{33.3596}{content}
\wordat{237.636}{489.797}{zpl-Italic-lf-t1}{10.9090}{31.0340}{greater}
\wordat{271.786}{489.797}{zpl-Italic-lf-t1}{10.9090}{20.1292}{than}
\wordat{295.030}{489.797}{zpl-Italic-lf-t1}{10.9090}{15.4558}{one}
\wordat{313.602}{489.797}{zpl-Italic-lf-t1}{10.9090}{16.6909}{and}
\wordat{333.408}{489.797}{zpl-Italic-lf-t1}{10.9090}{19.1612}{may}
\wordat{355.685}{489.797}{zpl-Italic-lf-t1}{10.9090}{23.2115}{share}
\wordat{382.012}{489.797}{zpl-Italic-lf-t1}{10.9090}{47.7583}{irreducible}
\wordat{432.886}{489.797}{zpl-Italic-lf-t1}{10.9090}{32.1468}{factors.}
\wordat{470.141}{489.797}{zpl-Italic-lf-t1}{10.9090}{31.5236}{Choose}
\wordat{504.780}{489.797}{zpl-Italic-lf-t1}{10.9090}{11.1273}{an}
\wordat{79.370}{475.706}{zpl-Italic-lf-t1}{10.9090}{22.9126}{array}
\wordat{105.006}{475.706}{zpl-Bold-lf-t1}{10.9090}{6.6655}{k}
\glyphat{114.704}{475.706}{pxmiaX}{10.9091}{61} 
\glyphat{125.035}{475.706}{pxsys}{10.9091}{185} 
\glyphat{129.355}{475.706}{NewPXMI}{10.9091}{58} 
\glyphat{134.762}{474.069}{NewPXMI}{7.9701}{56} 
\glyphat{137.615}{474.069}{NewPXMI}{7.9701}{150} 
\glyphat{140.006}{474.069}{NewPXMI}{7.9701}{63} 
\glyphat{144.888}{475.706}{pxsys}{10.9091}{186} 
\glyphat{148.902}{474.069}{NewPXMI}{7.9701}{56} 
\glyphat{151.755}{474.069}{NewPXMI}{7.9701}{150} 
\glyphat{154.146}{474.069}{NewPXMI}{7.9701}{63} 
\wordat{161.756}{475.706}{zpl-Italic-lf-t1}{10.9090}{19.3489}{with}
\glyphat{184.374}{475.706}{NewPXMI}{10.9091}{58} 
\glyphat{189.784}{474.069}{NewPXMI}{7.9701}{56} 
\glyphat{192.637}{474.069}{NewPXMI}{7.9701}{150} 
\glyphat{195.028}{474.069}{NewPXMI}{7.9701}{63} 
\glyphat{202.941}{475.706}{pxsys}{10.9091}{50} 
\glyphat{212.563}{475.706}{pxsys}{10.9091}{102} 
\wordat{217.821}{475.706}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{223.603}{475.706}{NewPXMI}{10.9091}{150} 
\wordat{228.370}{475.706}{zpl-Regular-lf-t1}{10.9090}{5.4545}{3}
\glyphat{234.152}{475.706}{NewPXMI}{10.9091}{150} 
\glyphat{239.083}{475.706}{NewPXMI}{10.9091}{149} 
\glyphat{243.992}{475.706}{NewPXMI}{10.9091}{149} 
\glyphat{248.901}{475.706}{NewPXMI}{10.9091}{149} 
\glyphat{251.814}{475.706}{pxsys}{10.9091}{103} 
\glyphat{259.494}{475.706}{pxsys}{10.9091}{91} 
\glyphat{269.421}{475.706}{pxsys}{10.9091}{102} 
\glyphat{274.679}{475.706}{pxsys}{10.9091}{49} 
\glyphat{284.476}{475.706}{pxsys}{10.9091}{103} 
\wordat{292.463}{475.706}{zpl-Italic-lf-t1}{10.9090}{11.7292}{for}
\wordat{306.921}{475.706}{zpl-Italic-lf-t1}{10.9090}{18.3965}{each}
\glyphat{328.375}{475.706}{NewPXMI}{10.9091}{56} 
\wordat{334.682}{475.706}{zpl-Italic-lf-t1}{10.9090}{16.0528}{and}
\wordat{353.464}{475.706}{zpl-Italic-lf-t1}{10.9090}{18.4072}{each}
\wordat{374.589}{475.706}{zpl-Italic-lf-t1}{10.9090}{24.9781}{prime}
\glyphat{402.627}{475.706}{NewPXMI}{10.9091}{63} 
\wordat{408.627}{475.706}{zpl-Italic-lf-t1}{10.9090}{2.6754}{.}
}
\layer{
\wordat{415.241}{475.706}{zpl-Italic-lf-t1}{10.9090}{21.3394}{With}
\glyphat{439.309}{475.706}{NewPXMI_gnu}{10.9091}{24} 
\glyphat{446.214}{474.069}{NewPXMI}{7.9701}{63} 
\wordat{453.824}{475.706}{zpl-Italic-lf-t1}{10.9090}{12.7994}{the}
\wordat{469.352}{475.706}{zpl-Italic-lf-t1}{10.9090}{46.5529}{probability}
\wordat{78.945}{461.615}{zpl-Italic-lf-t1}{10.9090}{22.4182}{Haar}
\wordat{104.090}{461.615}{zpl-Italic-lf-t1}{10.9090}{36.0982}{measure}
\wordat{142.916}{461.615}{zpl-Italic-lf-t1}{10.9090}{10.9091}{on}
\glyphat{156.548}{461.615}{txmiaSTbb}{11.4873}{90} 
\glyphat{163.805}{459.978}{NewPXMI}{7.9701}{63} 
\wordat{168.687}{461.615}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{174.142}{461.615}{zpl-Italic-lf-t1}{10.9090}{15.1527}{put}
\glyphat{111.308}{439.118}{pxmiaX}{10.9091}{10} 
\glyphat{120.547}{437.481}{NewPXMI}{7.9701}{63} 
\glyphat{128.459}{439.118}{pxmiaX}{10.9091}{61} 
\glyphat{147.178}{450.878}{txexs}{11.4873}{216} 
\glyphat{139.026}{425.595}{NewPXMI}{7.9701}{56} 
\wordat{141.640}{425.595}{zpl-Regular-lf-t1}{7.9700}{1.9925}{:}
\glyphat{145.362}{425.595}{NewPXMI}{7.9701}{58} 
\glyphat{149.320}{424.287}{NewPXMI}{6.0772}{56} 
\glyphat{151.496}{424.287}{NewPXMI}{6.0772}{150} 
\glyphat{153.319}{424.287}{NewPXMI}{6.0772}{63} 
\glyphat{157.327}{425.595}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{162.834}{425.595}{pxsys}{7.9701}{49} 
\glyphat{169.991}{439.118}{pxsys}{10.9091}{102} 
\glyphat{175.358}{439.118}{NewPXMI}{10.9091}{67} 
\glyphat{182.678}{439.118}{pxsys}{10.9091}{50} 
\glyphat{192.300}{439.118}{txmiaSTbb}{11.4873}{90} 
\glyphat{199.549}{437.481}{NewPXMI}{7.9701}{63} 
\wordat{207.461}{439.118}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{213.548}{439.118}{NewPXMI}{10.9091}{63} 
\glyphat{219.944}{443.623}{NewPXMI}{7.9701}{58} 
\glyphat{223.904}{442.315}{NewPXMI}{6.0772}{56} 
\glyphat{226.080}{442.315}{NewPXMI}{6.0772}{150} 
\glyphat{227.903}{442.315}{NewPXMI}{6.0772}{63} 
\glyphat{235.272}{439.118}{pxsys}{10.9091}{106} 
\glyphat{241.687}{439.118}{NewPXMI}{10.9091}{27} 
\glyphat{247.989}{437.481}{NewPXMI}{7.9701}{56} 
\glyphat{251.101}{439.118}{pxsys}{10.9091}{185} 
\glyphat{254.985}{439.118}{NewPXMI}{10.9091}{67} 
\glyphat{259.272}{439.118}{pxsys}{10.9091}{186} 
\glyphat{263.046}{439.118}{pxsys}{10.9091}{103} 
\glyphat{268.632}{439.118}{NewPXMI}{10.9091}{150} 
\glyphat{295.108}{439.118}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{302.206}{437.481}{NewPXMI}{7.9701}{63} 
\glyphat{310.117}{439.118}{pxmiaX}{10.9091}{61} 
\glyphat{320.448}{439.118}{NewPXMI_gnu}{10.9091}{24} 
\glyphat{327.350}{437.481}{NewPXMI}{7.9701}{63} 
\glyphat{332.232}{439.118}{pxsys}{10.9091}{185} 
\glyphat{336.007}{439.118}{pxmiaX}{10.9091}{10} 
\glyphat{345.246}{437.481}{NewPXMI}{7.9701}{63} 
\glyphat{350.127}{439.118}{pxsys}{10.9091}{186} 
\glyphat{354.229}{439.118}{NewPXMI}{10.9091}{150} 
\glyphat{380.814}{439.118}{pxmiaX}{10.9091}{83} 
\glyphat{389.563}{439.118}{pxsys}{10.9091}{185} 
\wordat{393.338}{439.118}{zpl-Bold-lf-t1}{10.9090}{6.0655}{F}
\glyphat{399.731}{439.118}{NewPXMI}{10.9091}{150} 
\wordat{404.487}{439.118}{zpl-Bold-lf-t1}{10.9090}{6.6655}{k}
\glyphat{411.152}{439.118}{pxsys}{10.9091}{186} 
\glyphat{417.960}{439.118}{pxmiaX}{10.9091}{61} 
\glyphat{428.290}{450.878}{txexs}{11.4873}{214} 
\glyphat{434.001}{426.376}{NewPXMI}{7.9701}{63} 
\glyphat{443.857}{439.118}{pxsys}{10.9091}{185} 
\wordat{447.632}{439.118}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{455.508}{439.118}{pxsys}{10.9091}{0} 
\glyphat{465.119}{439.118}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{472.224}{437.481}{NewPXMI}{7.9701}{63} 
\glyphat{477.106}{439.118}{pxsys}{10.9091}{186} 
\glyphat{481.055}{439.118}{NewPXMI}{10.9091}{149} 
\wordat{78.945}{406.652}{zpl-Italic-lf-t1}{10.9090}{28.8000}{Define}
\glyphat{151.659}{392.561}{NewPXMI}{10.9091}{35} 
\glyphat{161.084}{392.561}{pxsys}{10.9091}{185} 
\wordat{164.859}{392.561}{zpl-Bold-lf-t1}{10.9090}{6.0655}{F}
\glyphat{171.252}{392.561}{NewPXMI}{10.9091}{150} 
\wordat{176.019}{392.561}{zpl-Bold-lf-t1}{10.9090}{6.6655}{k}
\wordat{182.684}{392.561}{zpl-Regular-lf-t1}{10.9090}{2.7273}{;}
\glyphat{187.441}{392.561}{NewPXMI}{10.9091}{29} 
\glyphat{196.605}{392.561}{pxsys}{10.9091}{186} 
\glyphat{203.412}{392.561}{pxmiaX}{10.9091}{61} 
\wordat{213.743}{392.561}{zpl-Regular-lf-t1}{10.9090}{5.4545}{\char35{}}
\glyphat{219.197}{392.561}{pxsys}{10.9091}{102} 
\wordat{224.455}{392.561}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{232.943}{392.561}{pxsys}{10.9091}{20} 
\glyphat{244.135}{392.561}{NewPXMI}{10.9091}{61} 
\glyphat{253.779}{392.561}{pxsys}{10.9091}{20} 
\glyphat{264.983}{392.561}{NewPXMI}{10.9091}{29} 
\wordat{277.179}{392.561}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{285.661}{400.606}{txexs}{11.4873}{206} 
\glyphat{296.755}{390.030}{NewPXMI}{7.9701}{56} 
\glyphat{301.903}{392.561}{NewPXMI}{10.9091}{27} 
\glyphat{308.208}{390.925}{NewPXMI}{7.9701}{56} 
\glyphat{311.320}{392.561}{pxsys}{10.9091}{185} 
\glyphat{315.313}{392.561}{NewPXMI}{10.9091}{61} 
\glyphat{321.924}{392.561}{pxsys}{10.9091}{186} 
\glyphat{328.731}{392.561}{pxmiaX}{10.9091}{60} 
\wordat{339.062}{392.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{344.844}{392.561}{NewPXMI}{10.9091}{150} 
\glyphat{352.545}{392.561}{NewPXMI}{10.9091}{61} 
\glyphat{362.189}{392.561}{pxmiaX}{10.9091}{56} 
\glyphat{371.375}{392.561}{pxmiaX}{10.9091}{10} 
}
\layer{
\glyphat{380.611}{390.925}{NewPXMI}{7.9701}{63} 
\wordat{388.220}{392.561}{zpl-Italic-lf-t1}{10.9090}{11.9564}{for}
\wordat{402.904}{392.561}{zpl-Italic-lf-t1}{10.9090}{23.6401}{every}
\glyphat{429.598}{392.561}{NewPXMI}{10.9091}{63} 
\glyphat{435.598}{392.561}{pxsys}{10.9091}{103} 
\glyphat{441.031}{392.561}{NewPXMI}{10.9091}{149} 
\wordat{78.705}{374.539}{zpl-Italic-lf-t1}{10.9090}{16.3636}{The}
\wordat{97.796}{374.539}{zpl-Italic-lf-t1}{10.9090}{33.9164}{product}
\wordat{134.440}{374.539}{zpl-Italic-lf-t1}{10.9090}{44.9782}{converges,}
\wordat{182.145}{374.539}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\wordat{201.236}{374.539}{zpl-Italic-lf-t1}{10.9090}{43.8219}{uniformly}
\wordat{247.785}{374.539}{zpl-Italic-lf-t1}{10.9090}{9.0982}{in}
\wordat{259.611}{374.539}{zpl-Bold-lf-t1}{10.9090}{6.0655}{F}
\wordat{268.403}{374.539}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\wordat{287.494}{374.539}{zpl-Bold-lf-t1}{10.9090}{6.6655}{k}
\wordat{294.160}{374.539}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{202.310}{354.579}{NewPXMI}{10.9091}{35} 
\glyphat{211.735}{354.579}{pxsys}{10.9091}{185} 
\wordat{215.510}{354.579}{zpl-Bold-lf-t1}{10.9090}{6.0655}{F}
\glyphat{221.903}{354.579}{NewPXMI}{10.9091}{150} 
\wordat{226.670}{354.579}{zpl-Bold-lf-t1}{10.9090}{6.6655}{k}
\wordat{233.336}{354.579}{zpl-Regular-lf-t1}{10.9090}{2.7273}{;}
\glyphat{238.092}{354.579}{NewPXMI}{10.9091}{29} 
\glyphat{247.256}{354.579}{pxsys}{10.9091}{186} 
\glyphat{254.063}{354.579}{pxmiaX}{10.9091}{61} 
\glyphat{264.612}{354.579}{NewPXMI}{10.9091}{29} 
\glyphat{273.776}{354.579}{pxmiaX}{10.9091}{83} 
\glyphat{282.525}{354.579}{pxsys}{10.9091}{185} 
\wordat{286.299}{354.579}{zpl-Bold-lf-t1}{10.9090}{6.0655}{F}
\glyphat{292.692}{354.579}{NewPXMI}{10.9091}{150} 
\wordat{297.459}{354.579}{zpl-Bold-lf-t1}{10.9090}{6.6655}{k}
\glyphat{304.125}{354.579}{pxsys}{10.9091}{186} 
\glyphat{310.321}{354.579}{pxsys}{10.9091}{184} 
\glyphat{320.259}{354.579}{NewPXMI}{10.9091}{36} 
\glyphat{329.232}{352.943}{NewPXMI}{7.9701}{25} 
\glyphat{336.070}{352.943}{NewPXMI}{7.9701}{150} 
\glyphat{338.382}{352.943}{NewPXMI}{7.9701}{22} 
\glyphat{344.455}{352.943}{NewPXMI}{7.9701}{150} 
\glyphat{346.846}{352.943}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{351.361}{354.579}{pxsys}{10.9091}{185} 
\glyphat{355.354}{354.579}{NewPXMI}{10.9091}{29} 
\wordat{364.518}{359.085}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{368.503}{359.085}{pxsys}{7.9701}{157} 
\wordat{372.361}{359.085}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{376.346}{359.085}{pxsys}{7.9701}{184} 
\glyphat{381.917}{359.085}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{386.431}{354.579}{pxsys}{10.9091}{186} 
\glyphat{390.380}{354.579}{NewPXMI}{10.9091}{149} 
\wordat{496.100}{354.579}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(1.3)}
\wordat{79.370}{334.620}{zpl-Italic-lf-t1}{10.9090}{6.6655}{If}
\glyphat{88.654}{334.620}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{95.755}{332.983}{NewPXMI}{7.9701}{63} 
\glyphat{103.896}{334.620}{NewPXMI_gnu}{10.9091}{53} 
\wordat{114.467}{334.620}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{122.649}{334.620}{zpl-Italic-lf-t1}{10.9090}{11.9564}{for}
\wordat{137.332}{334.620}{zpl-Italic-lf-t1}{10.9090}{23.6400}{every}
\glyphat{164.027}{334.620}{NewPXMI}{10.9091}{63} 
\wordat{170.027}{334.620}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{175.482}{334.620}{zpl-Italic-lf-t1}{10.9090}{19.1237}{then}
\glyphat{197.332}{334.620}{pxmiaX}{10.9091}{83} 
\glyphat{206.082}{334.620}{pxsys}{10.9091}{185} 
\wordat{209.856}{334.620}{zpl-Bold-lf-t1}{10.9090}{6.0655}{F}
\glyphat{216.249}{334.620}{NewPXMI}{10.9091}{150} 
\wordat{221.005}{334.620}{zpl-Bold-lf-t1}{10.9090}{6.6655}{k}
\glyphat{227.671}{334.620}{pxsys}{10.9091}{186} 
\glyphat{234.707}{334.620}{NewPXMI_gnu}{10.9091}{55} 
\wordat{245.278}{334.620}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{253.460}{334.620}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\wordat{272.551}{334.620}{zpl-Italic-lf-t1}{10.9090}{13.0582}{the}
\wordat{288.336}{334.620}{zpl-Italic-lf-t1}{10.9090}{32.2909}{relative}
\wordat{323.354}{334.620}{zpl-Italic-lf-t1}{10.9090}{21.6001}{error}
\wordat{347.682}{334.620}{zpl-Italic-lf-t1}{10.9090}{7.2764}{is}
\glyphat{357.904}{334.620}{NewPXMI}{10.9091}{36} 
\glyphat{366.876}{332.983}{NewPXMI}{7.9701}{25} 
\glyphat{373.714}{332.983}{NewPXMI}{7.9701}{150} 
\glyphat{376.026}{332.983}{NewPXMI}{7.9701}{22} 
\glyphat{382.099}{332.983}{NewPXMI}{7.9701}{150} 
\glyphat{384.490}{332.983}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{389.005}{334.620}{pxsys}{10.9091}{185} 
\glyphat{392.998}{334.620}{NewPXMI}{10.9091}{29} 
\glyphat{402.161}{338.580}{pxsys}{7.9701}{0} 
\wordat{407.493}{338.580}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{411.478}{338.580}{pxsys}{7.9701}{157} 
\wordat{415.336}{338.580}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{419.321}{338.580}{pxsys}{7.9701}{184} 
\glyphat{424.892}{338.580}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{429.407}{334.620}{pxsys}{10.9091}{186} 
\wordat{433.182}{334.620}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{310.418}{zpl-Bold-lf-t1}{10.9090}{16.3636}{1.3.}
\wordat{101.188}{310.418}{zpl-Bold-lf-t1}{10.9090}{54.3818}{Squarefree}
\wordat{158.297}{310.418}{zpl-Bold-lf-t1}{10.9090}{31.8982}{values}
\wordat{192.923}{310.418}{zpl-Bold-lf-t1}{10.9090}{18.7855}{and}
\wordat{214.436}{310.418}{zpl-Bold-lf-t1}{10.9090}{12.1200}{an}
\wordat{229.283}{310.418}{zpl-Bold-lf-t1}{10.9090}{46.6582}{unsigned}
\wordat{278.668}{310.418}{zpl-Bold-lf-t1}{10.9090}{16.4618}{tail}
\wordat{79.032}{292.342}{zpl-Regular-lf-t1}{10.9090}{18.0975}{The}
\wordat{99.854}{292.342}{zpl-Regular-lf-t1}{10.9090}{50.2383}{squarefree}
\wordat{152.817}{292.342}{zpl-Regular-lf-t1}{10.9090}{23.6543}{sieve}
\wordat{179.195}{292.342}{zpl-Regular-lf-t1}{10.9090}{13.6001}{for}
\wordat{195.520}{292.342}{zpl-Regular-lf-t1}{10.9090}{17.3732}{one}
}
\layer{
\wordat{215.617}{292.342}{zpl-Regular-lf-t1}{10.9090}{54.7248}{polynomial}
\wordat{273.066}{292.342}{zpl-Regular-lf-t1}{10.9090}{32.8111}{admits}
\wordat{308.602}{292.342}{zpl-Regular-lf-t1}{10.9090}{11.6974}{an}
\wordat{323.024}{292.342}{zpl-Regular-lf-t1}{10.9090}{35.0165}{explicit}
\wordat{360.765}{292.342}{zpl-Regular-lf-t1}{10.9090}{24.6813}{finite}
\wordat{388.170}{292.342}{zpl-Regular-lf-t1}{10.9090}{31.2976}{bound}
\wordat{422.192}{292.342}{zpl-Regular-lf-t1}{10.9090}{22.1407}{with}
\wordat{447.057}{292.342}{zpl-Regular-lf-t1}{10.9090}{15.1677}{the}
\wordat{464.949}{292.342}{zpl-Regular-lf-t1}{10.9090}{28.8003}{actual}
\wordat{496.474}{292.342}{zpl-Regular-lf-t1}{10.9090}{19.4272}{root}
\wordat{79.370}{278.251}{zpl-Regular-lf-t1}{10.9090}{34.1168}{counts.}
\wordat{117.452}{278.251}{zpl-Regular-lf-t1}{10.9090}{15.1833}{We}
\wordat{135.375}{278.251}{zpl-Regular-lf-t1}{10.9090}{19.8898}{give}
\wordat{157.995}{278.251}{zpl-Regular-lf-t1}{10.9090}{6.6299}{it}
\wordat{167.365}{278.251}{zpl-Regular-lf-t1}{10.9090}{48.4728}{separately}
\wordat{218.567}{278.251}{zpl-Regular-lf-t1}{10.9090}{9.3808}{in}
\wordat{230.688}{278.251}{zpl-Regular-lf-t1}{10.9090}{55.3606}{Proposition}
\wordat{288.788}{278.251}{zpl-Regular-lf-t1}{10.9090}{13.4319}{7.1}
\wordat{302.220}{278.251}{zpl-Regular-lf-t1}{10.9090}{2.6864}{,}
\wordat{307.647}{278.251}{zpl-Regular-lf-t1}{10.9090}{9.9288}{as}
\wordat{320.316}{278.251}{zpl-Regular-lf-t1}{10.9090}{6.6299}{it}
\wordat{329.686}{278.251}{zpl-Regular-lf-t1}{10.9090}{18.9228}{also}
\wordat{351.338}{278.251}{zpl-Regular-lf-t1}{10.9090}{34.2458}{applies}
\wordat{388.324}{278.251}{zpl-Regular-lf-t1}{10.9090}{35.2451}{outside}
\wordat{426.309}{278.251}{zpl-Regular-lf-t1}{10.9090}{15.0651}{the}
\wordat{444.114}{278.251}{zpl-Regular-lf-t1}{10.9090}{30.2592}{height}
\wordat{477.113}{278.251}{zpl-Regular-lf-t1}{10.9090}{26.6057}{range}
\wordat{506.459}{278.251}{zpl-Regular-lf-t1}{10.9090}{9.4453}{of}
\wordat{79.032}{264.160}{zpl-Regular-lf-t1}{10.9090}{43.3855}{Theorem}
\wordat{125.145}{264.160}{zpl-Regular-lf-t1}{10.9090}{6.6655}{B}
\wordat{131.810}{264.160}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{250.069}{zpl-Regular-lf-t1}{10.9090}{15.7562}{Let}
\glyphat{111.175}{250.069}{NewPXMI}{10.9091}{27} 
\glyphat{120.830}{250.069}{pxsys}{10.9091}{50} 
\glyphat{130.566}{250.069}{txmiaSTbb}{11.4873}{90} 
\glyphat{137.585}{250.069}{pxsys}{10.9091}{187} 
\glyphat{141.185}{250.069}{NewPXMI}{10.9091}{41} 
\glyphat{148.549}{250.069}{pxsys}{10.9091}{188} 
\wordat{155.180}{250.069}{zpl-Regular-lf-t1}{10.9090}{11.4834}{be}
\wordat{169.479}{250.069}{zpl-Regular-lf-t1}{10.9090}{60.3655}{nonconstant}
\wordat{232.659}{250.069}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{254.313}{250.069}{zpl-Regular-lf-t1}{10.9090}{46.8124}{separable}
\wordat{303.941}{250.069}{zpl-Regular-lf-t1}{10.9090}{21.3755}{over}
\glyphat{328.136}{250.069}{txmiaSTbb}{11.4873}{81} 
\wordat{336.427}{250.069}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{343.404}{250.069}{zpl-Regular-lf-t1}{10.9090}{27.1172}{Write}
\glyphat{373.668}{250.069}{NewPXMI}{10.9091}{51} 
\glyphat{382.603}{250.069}{pxmiaX}{10.9091}{61} 
\wordat{393.053}{250.069}{zpl-Regular-lf-t1}{10.9090}{17.9564}{deg}
\glyphat{413.039}{250.069}{NewPXMI}{10.9091}{27} 
\wordat{422.359}{250.069}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{444.013}{250.069}{zpl-Regular-lf-t1}{10.9090}{12.1955}{let}
\wordat{459.022}{250.069}{zpl-Regular-lf-t1}{10.9090}{9.9055}{ht}
\glyphat{468.927}{250.069}{pxsys}{10.9091}{185} 
\glyphat{472.920}{250.069}{NewPXMI}{10.9091}{27} 
\glyphat{479.422}{250.069}{pxsys}{10.9091}{186} 
\wordat{486.011}{250.069}{zpl-Regular-lf-t1}{10.9090}{11.4833}{be}
\wordat{500.310}{250.069}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{79.370}{235.977}{zpl-Regular-lf-t1}{10.9090}{49.7346}{maximum}
\wordat{131.832}{235.977}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{144.148}{235.977}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{162.170}{235.977}{zpl-Regular-lf-t1}{10.9090}{40.6037}{absolute}
\wordat{205.501}{235.977}{zpl-Regular-lf-t1}{10.9090}{30.8946}{values}
\wordat{239.123}{235.977}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{251.439}{235.977}{zpl-Regular-lf-t1}{10.9090}{11.3564}{its}
\wordat{265.523}{235.977}{zpl-Regular-lf-t1}{10.9090}{56.3127}{coefficients.}
\wordat{325.774}{235.977}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{344.559}{235.977}{zpl-Regular-lf-t1}{10.9090}{5.4546}{a}
\wordat{352.741}{235.977}{zpl-Regular-lf-t1}{10.9090}{37.9964}{positive}
\wordat{393.465}{235.977}{zpl-Regular-lf-t1}{10.9090}{33.6873}{integer}
\glyphat{430.098}{235.977}{NewPXMI}{10.9091}{60} 
\wordat{441.858}{235.977}{zpl-Regular-lf-t1}{10.9090}{16.6909}{put}
\glyphat{192.173}{216.018}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{198.627}{214.381}{NewPXMI}{7.9701}{27} 
\glyphat{203.876}{216.018}{pxsys}{10.9091}{185} 
\glyphat{207.869}{216.018}{NewPXMI}{10.9091}{60} 
\glyphat{216.901}{216.018}{pxsys}{10.9091}{186} 
\glyphat{223.709}{216.018}{pxmiaX}{10.9091}{61} 
\wordat{234.040}{216.018}{zpl-Regular-lf-t1}{10.9090}{5.4545}{\char35{}}
\glyphat{239.494}{216.018}{pxsys}{10.9091}{102} 
\glyphat{244.861}{216.018}{NewPXMI}{10.9091}{68} 
\glyphat{254.494}{216.018}{pxsys}{10.9091}{50} 
\glyphat{264.116}{216.018}{txmiaSTbb}{11.4873}{90} 
\glyphat{271.135}{216.018}{pxsys}{10.9091}{157} 
\glyphat{276.633}{216.018}{NewPXMI}{10.9091}{60} 
\glyphat{285.660}{216.018}{txmiaSTbb}{11.4873}{90} 
\wordat{295.712}{216.018}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{301.679}{216.018}{NewPXMI}{10.9091}{27} 
\glyphat{308.181}{216.018}{pxsys}{10.9091}{185} 
\glyphat{312.064}{216.018}{NewPXMI}{10.9091}{68} 
\glyphat{318.675}{216.018}{pxsys}{10.9091}{186} 
\glyphat{325.482}{216.018}{pxsys}{10.9091}{17} 
\wordat{335.813}{216.018}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{352.177}{216.018}{pxsys}{10.9091}{185} 
\wordat{355.952}{216.018}{zpl-Regular-lf-t1}{10.9090}{22.2545}{mod}
\glyphat{382.057}{216.018}{NewPXMI}{10.9091}{60} 
\glyphat{391.090}{216.018}{pxsys}{10.9091}{186} 
\glyphat{394.864}{216.018}{pxsys}{10.9091}{103} 
\glyphat{400.297}{216.018}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{196.058}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
}
\layer{
\wordat{98.155}{196.058}{zpl-Regular-lf-t1}{10.9090}{17.4873}{any}
\wordat{118.370}{196.058}{zpl-Regular-lf-t1}{10.9090}{13.4073}{set}
\glyphat{134.505}{196.058}{pxsys}{10.9091}{80} 
\wordat{146.330}{196.058}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{158.646}{196.058}{zpl-Regular-lf-t1}{10.9090}{36.2509}{primes,}
\wordat{197.625}{196.058}{zpl-Regular-lf-t1}{10.9090}{24.9055}{finite}
\wordat{225.257}{196.058}{zpl-Regular-lf-t1}{10.9090}{10.2655}{or}
\wordat{238.250}{196.058}{zpl-Regular-lf-t1}{10.9090}{37.1564}{infinite,}
\wordat{278.134}{196.058}{zpl-Regular-lf-t1}{10.9090}{30.0655}{define}
\glyphat{146.536}{176.098}{NewPXMI}{10.9091}{35} 
\glyphat{155.023}{174.462}{pxsys}{7.9701}{80} 
\glyphat{162.168}{176.098}{pxsys}{10.9091}{185} 
\glyphat{166.161}{176.098}{NewPXMI}{10.9091}{27} 
\glyphat{172.990}{176.098}{NewPXMI}{10.9091}{150} 
\glyphat{177.975}{176.098}{NewPXMI}{10.9091}{29} 
\glyphat{187.139}{176.098}{pxsys}{10.9091}{186} 
\glyphat{193.935}{176.098}{pxmiaX}{10.9091}{61} 
\wordat{204.266}{176.098}{zpl-Regular-lf-t1}{10.9090}{5.4545}{\char35{}}
\glyphat{209.721}{176.098}{pxsys}{10.9091}{102} 
\wordat{214.979}{176.098}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{223.466}{176.098}{pxsys}{10.9091}{20} 
\glyphat{234.670}{176.098}{NewPXMI}{10.9091}{61} 
\glyphat{244.314}{176.098}{pxsys}{10.9091}{20} 
\glyphat{255.506}{176.098}{NewPXMI}{10.9091}{29} 
\wordat{267.703}{176.098}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{273.681}{176.098}{NewPXMI}{10.9091}{27} 
\glyphat{280.183}{176.098}{pxsys}{10.9091}{185} 
\glyphat{284.175}{176.098}{NewPXMI}{10.9091}{61} 
\glyphat{290.786}{176.098}{pxsys}{10.9091}{186} 
\glyphat{297.594}{176.098}{pxmiaX}{10.9091}{60} 
\wordat{307.914}{176.098}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{313.695}{176.098}{NewPXMI}{10.9091}{150} 
\glyphat{321.517}{176.098}{NewPXMI}{10.9091}{63} 
\wordat{327.518}{180.603}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\put(335.031,176.098){\scalebox{0.9998}{$\nmid$}}
\glyphat{343.061}{176.098}{NewPXMI}{10.9091}{27} 
\glyphat{349.562}{176.098}{pxsys}{10.9091}{185} 
\glyphat{353.555}{176.098}{NewPXMI}{10.9091}{61} 
\glyphat{360.166}{176.098}{pxsys}{10.9091}{186} 
\wordat{366.668}{176.098}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{383.130}{176.098}{zpl-Regular-lf-t1}{10.9090}{26.6073}{every}
\glyphat{412.791}{176.098}{NewPXMI}{10.9091}{63} 
\glyphat{421.813}{176.098}{pxsys}{10.9091}{50} 
\glyphat{431.435}{176.098}{pxsys}{10.9091}{80} 
\glyphat{440.533}{176.098}{pxsys}{10.9091}{103} 
\glyphat{446.119}{176.098}{NewPXMI}{10.9091}{150} 
\glyphat{160.747}{149.181}{pxmiaX}{10.9091}{83} 
\glyphat{169.496}{147.544}{pxsys}{7.9701}{80} 
\glyphat{176.641}{149.181}{pxsys}{10.9091}{185} 
\glyphat{180.634}{149.181}{NewPXMI}{10.9091}{27} 
\glyphat{187.136}{149.181}{pxsys}{10.9091}{186} 
\glyphat{193.943}{149.181}{pxmiaX}{10.9091}{61} 
\glyphat{204.527}{160.941}{txexs}{11.4873}{214} 
\glyphat{204.508}{135.742}{NewPXMI}{7.9701}{63} 
\glyphat{208.892}{135.742}{pxsys}{7.9701}{50} 
\glyphat{213.706}{135.742}{pxsys}{7.9701}{80} 
\glyphat{223.090}{165.394}{txexs}{11.4873}{18} 
\wordat{227.560}{149.181}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{235.436}{149.181}{pxsys}{10.9091}{0} 
\glyphat{246.465}{157.450}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{252.919}{155.813}{NewPXMI}{7.9701}{27} 
\glyphat{258.168}{157.450}{pxsys}{10.9091}{185} 
\glyphat{262.270}{157.450}{NewPXMI}{10.9091}{63} 
\wordat{268.269}{161.410}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{272.753}{157.450}{pxsys}{10.9091}{186} 
\glyphat{256.364}{141.252}{NewPXMI}{10.9091}{63} 
\wordat{262.364}{144.405}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{277.952}{165.394}{txexs}{11.4873}{19} 
\glyphat{285.104}{149.181}{NewPXMI}{10.9091}{149} 
\wordat{496.097}{149.181}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(1.4)}
\wordat{78.825}{116.056}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{97.474}{116.056}{zpl-Regular-lf-t1}{10.9090}{22.7664}{omit}
\wordat{123.134}{116.056}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{141.639}{116.056}{zpl-Regular-lf-t1}{10.9090}{44.9653}{subscript}
\wordat{189.508}{116.056}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{206.422}{116.056}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{224.915}{116.056}{zpl-Regular-lf-t1}{10.9090}{13.6754}{set}
\wordat{241.484}{116.056}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{254.169}{116.056}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{269.113}{116.056}{zpl-Regular-lf-t1}{10.9090}{36.9759}{primes.}
\wordat{310.539}{116.056}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{323.659}{116.056}{zpl-Regular-lf-t1}{10.9090}{50.3843}{particular,}
\glyphat{377.311}{116.056}{NewPXMI}{10.9091}{35} 
\glyphat{386.736}{116.056}{pxsys}{10.9091}{185} 
\glyphat{390.729}{116.056}{NewPXMI}{10.9091}{27} 
\glyphat{397.558}{116.056}{NewPXMI}{10.9091}{150} 
\glyphat{402.544}{116.056}{NewPXMI}{10.9091}{29} 
\glyphat{411.707}{116.056}{pxsys}{10.9091}{186} 
\glyphat{418.744}{116.056}{pxmiaX}{10.9091}{61} 
\glyphat{429.315}{124.102}{txexs}{11.4873}{205} 
\glyphat{438.599}{121.025}{pxsys}{7.9701}{48} 
\wordat{438.599}{112.856}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{442.584}{112.856}{pxsys}{7.9701}{20} 
\glyphat{448.554}{112.856}{NewPXMI}{7.9701}{61} 
\glyphat{453.384}{112.856}{pxsys}{7.9701}{20} 
\glyphat{459.353}{112.856}{NewPXMI}{7.9701}{29} 
\glyphat{468.364}{116.056}{NewPXMI_gnu}{10.9091}{24} 
\wordat{475.030}{120.016}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{479.513}{116.056}{pxsys}{10.9091}{185} 
\glyphat{483.288}{116.056}{pxsys}{10.9091}{106} 
}
\layer{
\glyphat{486.669}{116.056}{NewPXMI}{10.9091}{27} 
\glyphat{493.171}{116.056}{pxsys}{10.9091}{185} 
\glyphat{497.164}{116.056}{NewPXMI}{10.9091}{61} 
\glyphat{503.775}{116.056}{pxsys}{10.9091}{186} 
\glyphat{507.549}{116.056}{pxsys}{10.9091}{106} 
\glyphat{510.713}{116.056}{pxsys}{10.9091}{186} 
\wordat{514.487}{116.056}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{78.912}{101.965}{zpl-Regular-lf-t1}{10.9090}{30.8114}{where}
\wordat{112.628}{101.965}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{121.096}{101.965}{zpl-Regular-lf-t1}{10.9090}{29.4762}{prime}
\wordat{153.465}{101.965}{zpl-Regular-lf-t1}{10.9090}{12.5516}{on}
\wordat{168.921}{101.965}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{177.388}{101.965}{zpl-Regular-lf-t1}{10.9090}{21.2531}{sum}
\wordat{201.546}{101.965}{zpl-Regular-lf-t1}{10.9090}{27.4844}{omits}
\wordat{231.923}{101.965}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{250.428}{101.965}{zpl-Regular-lf-t1}{10.9090}{26.0823}{zeros}
\wordat{279.414}{101.965}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{292.310}{101.965}{NewPXMI}{10.9091}{27} 
\wordat{298.812}{101.965}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{306.056}{101.965}{zpl-Regular-lf-t1}{10.9090}{32.7587}{Unless}
\wordat{341.708}{101.965}{zpl-Regular-lf-t1}{10.9090}{43.7747}{specified}
\wordat{388.387}{101.965}{zpl-Regular-lf-t1}{10.9090}{51.4748}{otherwise,}
\glyphat{443.022}{101.965}{NewPXMI}{10.9091}{29} 
\wordat{455.087}{101.965}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{465.947}{101.965}{zpl-Regular-lf-t1}{10.9090}{12.0397}{an}
\wordat{480.891}{101.965}{zpl-Regular-lf-t1}{10.9090}{36.3751}{integer,}
\glyphat{79.588}{87.874}{NewPXMI}{10.9091}{29} 
\glyphat{91.784}{87.874}{pxsys}{10.9091}{21} 
\wordat{102.770}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{108.224}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{113.679}{87.874}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{134.875}{87.874}{zpl-Regular-lf-t1}{10.9090}{52.2982}{logarithms}
\wordat{189.901}{87.874}{zpl-Regular-lf-t1}{10.9090}{14.9891}{are}
\wordat{207.617}{87.874}{zpl-Regular-lf-t1}{10.9090}{37.4400}{natural.}
\wordat{248.995}{87.874}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{269.984}{87.874}{zpl-Regular-lf-t1}{10.9090}{33.6873}{integer}
\wordat{306.399}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{314.581}{87.874}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{325.108}{87.874}{zpl-Regular-lf-t1}{10.9090}{53.4218}{squarefree.}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(246.356,151.815){\rule{30.171bp}{0.644bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(423.336,748.197){\hyperlink{sheet1}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(331.040,734.106){\hyperlink{sheet1}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(421.198,705.215){\hyperlink{sheet10}{\linkarea{\rule{15.901bp}{13.043bp}}}}
\put(296.323,691.124){\hyperlink{sheet10}{\linkarea{\rule{15.901bp}{13.043bp}}}}
\put(437.356,691.833){\hyperlink{sheet1}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(287.792,274.178){\hyperlink{sheet17}{\linkarea{\rule{15.425bp}{13.043bp}}}}
\put(124.148,262.929){\hyperlink{sheet2}{\linkarea{\rule{8.658bp}{10.201bp}}}}
}}
\finishsheet
\startsheet{3}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{511.425}{780.751}{zpl-Regular-lf-t1}{8.9660}{4.4832}{3}
\wordat{79.010}{751.561}{zpl-Bold-lf-t1}{10.9090}{45.7554}{Theorem}
\wordat{128.037}{751.561}{zpl-Bold-lf-t1}{10.9090}{13.9091}{1.1}
\wordat{145.217}{751.561}{zpl-Regular-lf-t1}{10.9090}{45.6441}{(Uniform}
\wordat{194.133}{751.561}{zpl-Regular-lf-t1}{10.9090}{51.7085}{squarefree}
\wordat{249.113}{751.561}{zpl-Regular-lf-t1}{10.9090}{28.0630}{sieve)}
\wordat{277.176}{751.561}{zpl-Bold-lf-t1}{10.9090}{2.7818}{.}
\wordat{284.865}{751.561}{zpl-Italic-lf-t1}{10.9090}{14.4098}{Fix}
\wordat{302.546}{751.561}{zpl-Italic-lf-t1}{10.9090}{11.1273}{an}
\wordat{316.945}{751.561}{zpl-Italic-lf-t1}{10.9090}{31.0451}{integer}
\glyphat{351.482}{751.561}{NewPXMI}{10.9091}{25} 
\glyphat{364.300}{751.561}{pxsys}{10.9091}{21} 
\wordat{376.038}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{384.770}{751.561}{zpl-Italic-lf-t1}{10.9090}{16.6909}{and}
\wordat{404.732}{751.561}{zpl-Italic-lf-t1}{10.9090}{16.4239}{real}
\wordat{424.428}{751.561}{zpl-Italic-lf-t1}{10.9090}{39.0568}{numbers}
\glyphat{466.974}{751.561}{NewPXMI}{10.9091}{22} 
\glyphat{478.745}{751.561}{pxsys}{10.9091}{21} 
\wordat{490.483}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{499.215}{751.561}{zpl-Italic-lf-t1}{10.9090}{16.6909}{and}
\glyphat{79.697}{737.470}{NewPXMI_gnu}{10.9091}{17} 
\glyphat{88.457}{737.470}{NewPXMI_gnu}{10.9091}{55} 
\wordat{99.028}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{104.482}{737.470}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{111.148}{737.470}{zpl-Italic-lf-t1}{10.9090}{45.9709}{Uniformly}
\wordat{159.846}{737.470}{zpl-Italic-lf-t1}{10.9090}{11.9564}{for}
\wordat{174.530}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{183.006}{737.470}{pxsys}{10.9091}{20} 
\glyphat{194.319}{737.470}{NewPXMI}{10.9091}{51} 
\glyphat{203.133}{737.470}{pxsys}{10.9091}{20} 
\glyphat{214.337}{737.470}{NewPXMI}{10.9091}{25} 
\wordat{223.370}{737.470}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{228.824}{737.470}{zpl-Regular-lf-t1}{10.9090}{9.9055}{ht}
\glyphat{238.730}{737.470}{pxsys}{10.9091}{185} 
\glyphat{242.723}{737.470}{NewPXMI}{10.9091}{27} 
\glyphat{249.224}{737.470}{pxsys}{10.9091}{186} 
\glyphat{256.021}{737.470}{pxsys}{10.9091}{20} 
\glyphat{267.224}{737.470}{NewPXMI}{10.9091}{29} 
\glyphat{276.549}{741.430}{NewPXMI}{7.9701}{22} 
\wordat{285.609}{737.470}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\wordat{304.700}{737.470}{zpl-Italic-lf-t1}{10.9090}{10.9091}{all}
\glyphat{318.336}{737.470}{pxsys}{10.9091}{80} 
\wordat{327.434}{737.470}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{332.889}{737.470}{zpl-Italic-lf-t1}{10.9090}{15.1527}{one}
\wordat{350.769}{737.470}{zpl-Italic-lf-t1}{10.9090}{14.5418}{has}
\glyphat{206.463}{715.266}{NewPXMI}{10.9091}{35} 
\glyphat{214.950}{713.630}{pxsys}{7.9701}{80} 
\glyphat{222.095}{715.266}{pxsys}{10.9091}{185} 
\glyphat{226.088}{715.266}{NewPXMI}{10.9091}{27} 
\glyphat{232.917}{715.266}{NewPXMI}{10.9091}{150} 
\glyphat{237.902}{715.266}{NewPXMI}{10.9091}{29} 
\glyphat{247.066}{715.266}{pxsys}{10.9091}{186} 
\glyphat{253.862}{715.266}{pxmiaX}{10.9091}{61} 
\glyphat{264.411}{715.266}{NewPXMI}{10.9091}{29} 
\glyphat{273.575}{715.266}{pxmiaX}{10.9091}{83} 
\glyphat{282.326}{713.630}{pxsys}{7.9701}{80} 
\glyphat{289.472}{715.266}{pxsys}{10.9091}{185} 
\glyphat{293.465}{715.266}{NewPXMI}{10.9091}{27} 
\glyphat{299.967}{715.266}{pxsys}{10.9091}{186} 
\glyphat{306.163}{715.266}{pxsys}{10.9091}{184} 
\glyphat{316.101}{715.266}{NewPXMI}{10.9091}{36} 
\glyphat{325.079}{713.630}{NewPXMI}{7.9701}{25} 
\glyphat{331.917}{713.630}{NewPXMI}{7.9701}{150} 
\glyphat{334.229}{713.630}{NewPXMI}{7.9701}{22} 
\glyphat{340.302}{713.630}{NewPXMI}{7.9701}{150} 
\glyphat{342.693}{713.630}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{347.208}{715.266}{pxsys}{10.9091}{185} 
\glyphat{351.201}{715.266}{NewPXMI}{10.9091}{29} 
\wordat{360.365}{719.772}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{364.350}{719.772}{pxsys}{7.9701}{157} 
\wordat{368.208}{719.772}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{372.193}{719.772}{pxsys}{7.9701}{184} 
\glyphat{377.764}{719.772}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{382.278}{715.266}{pxsys}{10.9091}{186} 
\glyphat{386.227}{715.266}{NewPXMI}{10.9091}{149} 
\wordat{496.093}{715.266}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(1.5)}
\wordat{79.370}{693.063}{zpl-Italic-lf-t1}{10.9090}{6.7988}{If}
\wordat{89.663}{693.063}{zpl-Italic-lf-t1}{10.9090}{11.1273}{no}
\glyphat{104.616}{693.063}{NewPXMI}{10.9091}{63} 
\glyphat{114.718}{693.063}{pxsys}{10.9091}{50} 
\glyphat{125.398}{693.063}{pxsys}{10.9091}{80} 
\wordat{137.998}{693.063}{zpl-Italic-lf-t1}{10.9090}{14.8327}{has}
\glyphat{156.654}{693.063}{NewPXMI}{10.9091}{63} 
\wordat{162.654}{697.023}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{171.236}{693.063}{pxsys}{10.9091}{106} 
\glyphat{178.720}{693.063}{NewPXMI}{10.9091}{27} 
\glyphat{185.221}{693.063}{pxsys}{10.9091}{185} 
\glyphat{189.214}{693.063}{NewPXMI}{10.9091}{61} 
\glyphat{195.825}{693.063}{pxsys}{10.9091}{186} 
\wordat{203.093}{693.063}{zpl-Italic-lf-t1}{10.9090}{12.1955}{for}
\wordat{218.794}{693.063}{zpl-Italic-lf-t1}{10.9090}{24.1128}{every}
\wordat{246.400}{693.063}{zpl-Italic-lf-t1}{10.9090}{31.0452}{integer}
\glyphat{281.156}{693.063}{NewPXMI}{10.9091}{61} 
\wordat{287.767}{693.063}{zpl-Italic-lf-t1}{10.9090}{2.7818}{,}
}
\layer{
\wordat{294.243}{693.063}{zpl-Italic-lf-t1}{10.9090}{19.5061}{then}
\glyphat{317.246}{693.063}{pxmiaX}{10.9091}{83} 
\glyphat{325.995}{691.427}{pxsys}{7.9701}{80} 
\glyphat{333.140}{693.063}{pxsys}{10.9091}{185} 
\glyphat{337.133}{693.063}{NewPXMI}{10.9091}{27} 
\glyphat{343.635}{693.063}{pxsys}{10.9091}{186} 
\glyphat{351.740}{693.063}{NewPXMI_gnu}{10.9091}{55} 
\wordat{363.369}{693.063}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{372.325}{693.063}{zpl-Italic-lf-t1}{10.9090}{16.6909}{and}
\wordat{392.510}{693.063}{zpl-Italic-lf-t1}{10.9090}{13.3305}{the}
\wordat{409.334}{693.063}{zpl-Italic-lf-t1}{10.9090}{32.9479}{relative}
\wordat{445.776}{693.063}{zpl-Italic-lf-t1}{10.9090}{22.0321}{error}
\wordat{471.313}{693.063}{zpl-Italic-lf-t1}{10.9090}{9.2802}{in}
\wordat{484.085}{693.063}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{487.718}{693.063}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.5}
\wordat{501.354}{693.063}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{508.484}{693.063}{zpl-Italic-lf-t1}{10.9090}{7.4219}{is}
\glyphat{79.588}{678.972}{NewPXMI}{10.9091}{36} 
\glyphat{88.562}{677.336}{NewPXMI}{7.9701}{25} 
\glyphat{95.400}{677.336}{NewPXMI}{7.9701}{150} 
\glyphat{97.712}{677.336}{NewPXMI}{7.9701}{22} 
\glyphat{103.785}{677.336}{NewPXMI}{7.9701}{150} 
\glyphat{106.176}{677.336}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{110.691}{678.972}{pxsys}{10.9091}{185} 
\glyphat{114.684}{678.972}{NewPXMI}{10.9091}{29} 
\glyphat{123.848}{682.932}{pxsys}{7.9701}{0} 
\wordat{129.180}{682.932}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{133.165}{682.932}{pxsys}{7.9701}{157} 
\wordat{137.023}{682.932}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{141.008}{682.932}{pxsys}{7.9701}{184} 
\glyphat{146.579}{682.932}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{151.093}{678.972}{pxsys}{10.9091}{186} 
\wordat{154.868}{678.972}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.010}{652.357}{zpl-Bold-lf-t1}{10.9090}{44.4994}{Theorem}
\wordat{126.226}{652.357}{zpl-Bold-lf-t1}{10.9090}{7.8134}{C}
\wordat{136.766}{652.357}{zpl-Regular-lf-t1}{10.9090}{18.3214}{(All}
\wordat{157.804}{652.357}{zpl-Regular-lf-t1}{10.9090}{23.7106}{large}
\wordat{184.241}{652.357}{zpl-Regular-lf-t1}{10.9090}{32.0434}{square}
\wordat{219.001}{652.357}{zpl-Regular-lf-t1}{10.9090}{41.9887}{divisors)}
\wordat{260.990}{652.357}{zpl-Bold-lf-t1}{10.9090}{2.7054}{.}
\wordat{268.608}{652.357}{zpl-Italic-lf-t1}{10.9090}{13.8303}{Let}
\glyphat{285.373}{652.357}{NewPXMI}{10.9091}{27} 
\glyphat{294.908}{652.357}{pxsys}{10.9091}{50} 
\glyphat{304.529}{652.357}{txmiaSTbb}{11.4873}{90} 
\glyphat{311.537}{652.357}{pxsys}{10.9091}{187} 
\glyphat{315.137}{652.357}{NewPXMI}{10.9091}{41} 
\glyphat{322.501}{652.357}{pxsys}{10.9091}{188} 
\wordat{329.042}{652.357}{zpl-Italic-lf-t1}{10.9090}{9.2202}{be}
\wordat{340.978}{652.357}{zpl-Italic-lf-t1}{10.9090}{23.4509}{fixed,}
\wordat{367.156}{652.357}{zpl-Italic-lf-t1}{10.9090}{53.9252}{nonconstant}
\wordat{423.798}{652.357}{zpl-Italic-lf-t1}{10.9090}{16.2328}{and}
\wordat{442.758}{652.357}{zpl-Italic-lf-t1}{10.9090}{39.5970}{separable}
\wordat{485.082}{652.357}{zpl-Italic-lf-t1}{10.9090}{18.4729}{over}
\glyphat{506.273}{652.357}{txmiaSTbb}{11.4873}{81} 
\wordat{514.564}{652.357}{zpl-Italic-lf-t1}{10.9090}{2.7054}{,}
\wordat{79.370}{638.266}{zpl-Italic-lf-t1}{10.9090}{19.7237}{with}
\glyphat{102.148}{638.266}{NewPXMI}{10.9091}{66} 
\wordat{109.774}{638.266}{zpl-Italic-lf-t1}{10.9090}{33.3164}{distinct}
\wordat{145.817}{638.266}{zpl-Italic-lf-t1}{10.9090}{54.3601}{nonconstant}
\wordat{202.905}{638.266}{zpl-Italic-lf-t1}{10.9090}{46.8109}{irreducible}
\wordat{252.443}{638.266}{zpl-Italic-lf-t1}{10.9090}{28.7891}{factors}
\wordat{283.959}{638.266}{zpl-Italic-lf-t1}{10.9090}{18.6219}{over}
\glyphat{305.304}{638.266}{txmiaSTbb}{11.4873}{81} 
\wordat{313.597}{638.266}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{320.263}{638.266}{zpl-Italic-lf-t1}{10.9090}{14.8255}{For}
\wordat{337.816}{638.266}{zpl-Italic-lf-t1}{10.9090}{23.6401}{every}
\wordat{364.183}{638.266}{zpl-Italic-lf-t1}{10.9090}{20.9128}{fixed}
\wordat{387.823}{638.266}{zpl-Italic-lf-t1}{10.9090}{16.0909}{real}
\glyphat{406.750}{638.266}{NewPXMI}{10.9091}{68} 
\glyphat{416.394}{638.266}{pxsys}{10.9091}{21} 
\wordat{427.379}{638.266}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{432.834}{638.266}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{208.818}{625.436}{txexs}{11.4873}{213} 
\glyphat{224.014}{622.360}{pxsys}{7.9701}{48} 
\wordat{202.692}{600.325}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{206.677}{600.325}{pxsys}{7.9701}{20} 
\glyphat{212.647}{600.325}{NewPXMI}{7.9701}{61} 
\glyphat{217.477}{600.325}{pxsys}{7.9701}{20} 
\glyphat{223.446}{600.325}{NewPXMI}{7.9701}{29} 
\glyphat{239.803}{625.436}{txexs}{11.4873}{213} 
\glyphat{236.183}{597.973}{NewPXMI}{7.9701}{49} 
\glyphat{240.439}{597.973}{NewPXMI_gnu}{7.9701}{55} 
\glyphat{245.947}{604.987}{pxsys}{7.9701}{112} 
\glyphat{252.004}{597.973}{NewPXMI}{7.9701}{29} 
\glyphat{234.766}{588.583}{NewPXMI}{7.9701}{49} 
\wordat{238.854}{591.476}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{242.391}{588.583}{pxsys}{7.9701}{106} 
\glyphat{244.862}{588.583}{NewPXMI}{7.9701}{27} 
\glyphat{249.612}{588.583}{pxsys}{7.9701}{185} 
\glyphat{252.529}{588.583}{NewPXMI}{7.9701}{61} 
\glyphat{257.359}{588.583}{pxsys}{7.9701}{186} 
\glyphat{262.044}{613.676}{NewPXMI}{10.9091}{68} 
\glyphat{268.894}{618.182}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{274.840}{618.182}{pxsys}{7.9701}{185} 
\glyphat{277.677}{618.182}{NewPXMI}{7.9701}{49} 
\glyphat{281.766}{618.182}{pxsys}{7.9701}{186} 
\glyphat{288.052}{613.676}{pxsys}{10.9091}{28} 
\glyphat{298.913}{612.040}{NewPXMI}{7.9701}{27} 
\glyphat{303.902}{612.040}{NewPXMI}{7.9701}{150} 
\glyphat{306.134}{612.040}{NewPXMI}{7.9701}{68} 
}
\layer{
\glyphat{314.492}{623.830}{pxsys}{10.9091}{112} 
\glyphat{322.783}{613.676}{NewPXMI}{10.9091}{29} 
\glyphat{333.768}{613.676}{pxsys}{10.9091}{185} 
\wordat{337.543}{613.676}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{352.739}{613.676}{pxsys}{10.9091}{185} 
\wordat{356.514}{613.676}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{362.187}{613.676}{NewPXMI}{10.9091}{29} 
\glyphat{371.350}{613.676}{pxsys}{10.9091}{186} 
\glyphat{375.125}{613.676}{pxsys}{10.9091}{186} 
\glyphat{379.134}{618.182}{NewPXMI}{7.9701}{66} 
\glyphat{382.792}{618.182}{NewPXMI}{7.9701}{68} 
\glyphat{388.448}{613.676}{NewPXMI}{10.9091}{150} 
\wordat{496.099}{613.676}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(1.6)}
\wordat{79.370}{568.372}{zpl-Italic-lf-t1}{10.9090}{25.7891}{where}
\glyphat{108.214}{568.372}{NewPXMI_gnu}{10.9091}{36} 
\glyphat{116.352}{568.372}{pxsys}{10.9091}{185} 
\glyphat{120.235}{568.372}{NewPXMI}{10.9091}{49} 
\glyphat{125.832}{568.372}{pxsys}{10.9091}{186} 
\wordat{132.334}{568.372}{zpl-Italic-lf-t1}{10.9090}{29.2909}{counts}
\wordat{164.352}{568.372}{zpl-Italic-lf-t1}{10.9090}{13.0582}{the}
\wordat{180.137}{568.372}{zpl-Italic-lf-t1}{10.9090}{33.3164}{distinct}
\wordat{216.181}{568.372}{zpl-Italic-lf-t1}{10.9090}{25.4618}{prime}
\wordat{244.370}{568.372}{zpl-Italic-lf-t1}{10.9090}{28.7891}{factors}
\wordat{275.887}{568.372}{zpl-Italic-lf-t1}{10.9090}{7.8763}{of}
\glyphat{286.599}{568.372}{NewPXMI}{10.9091}{49} 
\wordat{292.196}{568.372}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{298.861}{568.372}{zpl-Italic-lf-t1}{10.9090}{9.6982}{In}
\wordat{311.286}{568.372}{zpl-Italic-lf-t1}{10.9090}{43.8327}{particular}
\wordat{353.865}{568.372}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{202.125}{544.849}{NewPXMI}{10.9091}{35} 
\glyphat{211.550}{544.849}{pxsys}{10.9091}{185} 
\glyphat{215.543}{544.849}{NewPXMI}{10.9091}{27} 
\glyphat{222.372}{544.849}{NewPXMI}{10.9091}{150} 
\glyphat{227.358}{544.849}{NewPXMI}{10.9091}{29} 
\glyphat{236.521}{544.849}{pxsys}{10.9091}{186} 
\glyphat{243.318}{544.849}{pxmiaX}{10.9091}{61} 
\glyphat{253.867}{544.849}{NewPXMI}{10.9091}{29} 
\glyphat{263.031}{544.849}{pxmiaX}{10.9091}{83} 
\glyphat{271.780}{544.849}{pxsys}{10.9091}{185} 
\glyphat{275.772}{544.849}{NewPXMI}{10.9091}{27} 
\glyphat{282.274}{544.849}{pxsys}{10.9091}{186} 
\glyphat{288.470}{544.849}{pxsys}{10.9091}{184} 
\glyphat{298.420}{544.849}{NewPXMI}{10.9091}{36} 
\glyphat{307.390}{543.213}{NewPXMI}{7.9701}{27} 
\glyphat{313.557}{553.609}{txexs}{11.4873}{0} 
\glyphat{317.155}{555.003}{pxsys}{10.9091}{112} 
\glyphat{325.445}{544.849}{NewPXMI}{10.9091}{29} 
\glyphat{336.430}{544.849}{pxsys}{10.9091}{185} 
\wordat{340.205}{544.849}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{355.401}{544.849}{pxsys}{10.9091}{185} 
\wordat{359.176}{544.849}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{364.849}{544.849}{NewPXMI}{10.9091}{29} 
\glyphat{374.012}{544.849}{pxsys}{10.9091}{186} 
\glyphat{377.787}{544.849}{pxsys}{10.9091}{186} 
\glyphat{381.797}{549.355}{NewPXMI}{7.9701}{66} 
\glyphat{386.104}{553.609}{txexs}{11.4873}{1} 
\glyphat{390.565}{544.849}{NewPXMI}{10.9091}{149} 
\wordat{496.100}{544.849}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(1.7)}
\wordat{92.387}{522.646}{zpl-Regular-lf-t1}{10.9090}{10.2059}{In}
\wordat{105.314}{522.646}{zpl-Regular-lf-t1}{10.9090}{44.1664}{Theorem}
\wordat{152.190}{522.646}{zpl-Regular-lf-t1}{10.9090}{13.8818}{1.1}
\wordat{168.793}{522.646}{zpl-Regular-lf-t1}{10.9090}{15.5699}{the}
\wordat{187.083}{522.646}{zpl-Regular-lf-t1}{10.9090}{56.2159}{polynomial}
\wordat{246.020}{522.646}{zpl-Regular-lf-t1}{10.9090}{21.1004}{may}
\wordat{269.830}{522.646}{zpl-Regular-lf-t1}{10.9090}{34.6935}{change}
\wordat{307.244}{522.646}{zpl-Regular-lf-t1}{10.9090}{9.1731}{at}
\wordat{319.127}{522.646}{zpl-Regular-lf-t1}{10.9090}{27.0974}{every}
\glyphat{349.160}{522.646}{NewPXMI}{10.9091}{29} 
\wordat{358.323}{522.646}{zpl-Regular-lf-t1}{10.9090}{2.7764}{.}
\wordat{365.031}{522.646}{zpl-Regular-lf-t1}{10.9090}{18.5905}{The}
\wordat{386.342}{522.646}{zpl-Regular-lf-t1}{10.9090}{41.2568}{constant}
\wordat{430.320}{522.646}{zpl-Regular-lf-t1}{10.9090}{7.9404}{is}
\wordat{440.981}{522.646}{zpl-Regular-lf-t1}{10.9090}{62.4460}{independent}
\wordat{506.148}{522.646}{zpl-Regular-lf-t1}{10.9090}{9.7617}{of}
\wordat{79.370}{508.555}{zpl-Regular-lf-t1}{10.9090}{15.1416}{the}
\wordat{97.244}{508.555}{zpl-Regular-lf-t1}{10.9090}{39.8304}{splitting}
\wordat{139.796}{508.555}{zpl-Regular-lf-t1}{10.9090}{21.4488}{field}
\wordat{163.977}{508.555}{zpl-Regular-lf-t1}{10.9090}{18.2844}{and}
\wordat{184.994}{508.555}{zpl-Regular-lf-t1}{10.9090}{11.2428}{its}
\wordat{198.959}{508.555}{zpl-Regular-lf-t1}{10.9090}{63.3961}{discriminant.}
\wordat{266.307}{508.555}{zpl-Regular-lf-t1}{10.9090}{15.2604}{We}
\wordat{284.300}{508.555}{zpl-Regular-lf-t1}{10.9090}{26.3088}{allow}
\wordat{313.341}{508.555}{zpl-Regular-lf-t1}{10.9090}{47.1852}{nontrivial}
\wordat{363.259}{508.555}{zpl-Regular-lf-t1}{10.9090}{38.1781}{content.}
\wordat{405.379}{508.555}{zpl-Regular-lf-t1}{10.9090}{15.8868}{For}
\wordat{423.998}{508.555}{zpl-Regular-lf-t1}{10.9090}{42.9733}{example,}
\wordat{469.704}{508.555}{zpl-Regular-lf-t1}{10.9090}{6.7392}{if}
\wordat{479.165}{508.555}{zpl-Regular-lf-t1}{10.9090}{5.4000}{a}
\wordat{487.297}{508.555}{zpl-Regular-lf-t1}{10.9090}{28.6092}{prime}
\wordat{79.370}{494.464}{zpl-Regular-lf-t1}{10.9090}{34.9807}{divides}
\wordat{117.023}{494.464}{zpl-Regular-lf-t1}{10.9090}{14.9994}{the}
\wordat{134.696}{494.464}{zpl-Regular-lf-t1}{10.9090}{35.1197}{content}
\wordat{172.488}{494.464}{zpl-Regular-lf-t1}{10.9090}{33.0029}{exactly}
\wordat{208.163}{494.464}{zpl-Regular-lf-t1}{10.9090}{24.5998}{once,}
\wordat{235.447}{494.464}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{253.119}{494.464}{zpl-Regular-lf-t1}{10.9090}{23.3810}{sieve}
\wordat{279.173}{494.464}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{290.676}{494.464}{zpl-Regular-lf-t1}{10.9090}{18.6984}{that}
\wordat{312.058}{494.464}{zpl-Regular-lf-t1}{10.9090}{28.3202}{prime}
\wordat{343.051}{494.464}{zpl-Regular-lf-t1}{10.9090}{16.3143}{can}
}
\layer{
\wordat{362.038}{494.464}{zpl-Regular-lf-t1}{10.9090}{35.0769}{remove}
\wordat{399.787}{494.464}{zpl-Regular-lf-t1}{10.9090}{11.5676}{an}
\wordat{414.028}{494.464}{zpl-Regular-lf-t1}{10.9090}{27.2832}{entire}
\wordat{443.994}{494.464}{zpl-Regular-lf-t1}{10.9090}{22.2692}{class}
\wordat{468.936}{494.464}{zpl-Regular-lf-t1}{10.9090}{37.2044}{modulo}
\glyphat{509.142}{494.464}{NewPXMI}{10.9091}{63} 
\wordat{515.142}{494.464}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{79.032}{480.373}{zpl-Regular-lf-t1}{10.9090}{20.8364}{This}
\wordat{102.596}{480.373}{zpl-Regular-lf-t1}{10.9090}{24.2291}{issue}
\wordat{129.552}{480.373}{zpl-Regular-lf-t1}{10.9090}{36.3600}{matters}
\wordat{168.639}{480.373}{zpl-Regular-lf-t1}{10.9090}{22.4182}{even}
\wordat{193.785}{480.373}{zpl-Regular-lf-t1}{10.9090}{27.0218}{when}
\wordat{223.534}{480.373}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{241.556}{480.373}{zpl-Regular-lf-t1}{10.9090}{32.8800}{degree}
\wordat{277.163}{480.373}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{287.690}{480.373}{zpl-Regular-lf-t1}{10.9090}{28.7891}{small.}
\wordat{92.387}{466.282}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{112.732}{466.282}{zpl-Regular-lf-t1}{10.9090}{20.4197}{sum}
\wordat{135.589}{466.282}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{147.368}{466.282}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{151.001}{466.282}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.6}
\wordat{164.637}{466.282}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{170.713}{466.282}{zpl-Regular-lf-t1}{10.9090}{31.2709}{counts}
\wordat{204.432}{466.282}{zpl-Regular-lf-t1}{10.9090}{26.0645}{every}
\glyphat{233.049}{466.282}{NewPXMI}{10.9091}{49} 
\wordat{238.645}{466.282}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{243.819}{466.282}{zpl-Regular-lf-t1}{10.9090}{45.4471}{including}
\wordat{291.704}{466.282}{zpl-Regular-lf-t1}{10.9090}{25.3695}{those}
\wordat{319.511}{466.282}{zpl-Regular-lf-t1}{10.9090}{40.5827}{divisible}
\wordat{362.542}{466.282}{zpl-Regular-lf-t1}{10.9090}{11.5248}{by}
\wordat{376.515}{466.282}{zpl-Regular-lf-t1}{10.9090}{21.4994}{high}
\wordat{400.463}{466.282}{zpl-Regular-lf-t1}{10.9090}{37.0120}{powers.}
\wordat{441.323}{466.282}{zpl-Regular-lf-t1}{10.9090}{23.7552}{Thus}
\wordat{467.516}{466.282}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{484.953}{466.282}{zpl-Regular-lf-t1}{10.9090}{30.9502}{bound}
\wordat{79.370}{452.191}{zpl-Regular-lf-t1}{10.9090}{39.5464}{controls}
\wordat{122.077}{452.191}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{140.848}{452.191}{zpl-Regular-lf-t1}{10.9090}{41.4157}{absolute}
\wordat{185.424}{452.191}{zpl-Regular-lf-t1}{10.9090}{19.1946}{cost}
\wordat{207.790}{452.191}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{220.731}{452.191}{zpl-Regular-lf-t1}{10.9090}{52.1870}{discarding}
\wordat{276.089}{452.191}{zpl-Regular-lf-t1}{10.9090}{24.3910}{large}
\wordat{303.640}{452.191}{zpl-Regular-lf-t1}{10.9090}{32.9478}{square}
\wordat{339.748}{452.191}{zpl-Regular-lf-t1}{10.9090}{42.2503}{divisors.}
\wordat{387.251}{452.191}{zpl-Regular-lf-t1}{10.9090}{7.3774}{It}
\wordat{397.799}{452.191}{zpl-Regular-lf-t1}{10.9090}{19.5951}{also}
\wordat{420.555}{452.191}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\wordat{449.040}{452.191}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{457.775}{452.191}{zpl-Regular-lf-t1}{10.9090}{58.1289}{distribution}
\wordat{79.370}{438.100}{zpl-Regular-lf-t1}{10.9090}{40.7820}{theorem}
\wordat{122.882}{438.100}{zpl-Regular-lf-t1}{10.9090}{13.8582}{for}
\wordat{139.481}{438.100}{zpl-Regular-lf-t1}{10.9090}{15.4212}{the}
\wordat{157.643}{438.100}{zpl-Regular-lf-t1}{10.9090}{32.2073}{largest}
\glyphat{192.694}{438.100}{NewPXMI}{10.9091}{49} 
\wordat{201.024}{438.100}{zpl-Regular-lf-t1}{10.9090}{22.5979}{such}
\wordat{226.352}{438.100}{zpl-Regular-lf-t1}{10.9090}{19.2518}{that}
\glyphat{248.447}{438.100}{NewPXMI}{10.9091}{49} 
\wordat{254.044}{442.060}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{261.565}{438.100}{pxsys}{10.9091}{106} 
\glyphat{267.990}{438.100}{NewPXMI}{10.9091}{27} 
\glyphat{274.492}{438.100}{pxsys}{10.9091}{185} 
\glyphat{278.485}{438.100}{NewPXMI}{10.9091}{61} 
\glyphat{285.096}{438.100}{pxsys}{10.9091}{186} 
\wordat{288.866}{438.100}{zpl-Regular-lf-t1}{10.9090}{2.7518}{,}
\wordat{294.348}{438.100}{zpl-Regular-lf-t1}{10.9090}{34.4859}{proved}
\wordat{331.563}{438.100}{zpl-Regular-lf-t1}{10.9090}{9.6094}{in}
\wordat{343.913}{438.100}{zpl-Regular-lf-t1}{10.9090}{46.7039}{Corollary}
\wordat{393.358}{438.100}{zpl-Regular-lf-t1}{10.9090}{13.7591}{8.4}
\wordat{407.117}{438.100}{zpl-Regular-lf-t1}{10.9090}{2.7518}{.}
\wordat{413.821}{438.100}{zpl-Regular-lf-t1}{10.9090}{10.1157}{In}
\wordat{426.666}{438.100}{zpl-Regular-lf-t1}{10.9090}{35.1463}{Section}
\wordat{464.553}{438.100}{zpl-Regular-lf-t1}{10.9090}{5.5036}{9}
\wordat{472.787}{438.100}{zpl-Regular-lf-t1}{10.9090}{14.0123}{we}
\wordat{489.540}{438.100}{zpl-Regular-lf-t1}{10.9090}{26.8248}{allow}
\wordat{79.370}{424.009}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{97.031}{424.009}{zpl-Regular-lf-t1}{10.9090}{54.1174}{polynomial}
\wordat{153.822}{424.009}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\wordat{165.699}{424.009}{zpl-Regular-lf-t1}{10.9090}{21.3925}{vary}
\wordat{189.764}{424.009}{zpl-Regular-lf-t1}{10.9090}{25.8079}{again}
\wordat{218.245}{424.009}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{239.017}{424.009}{zpl-Regular-lf-t1}{10.9090}{27.5077}{retain}
\wordat{269.198}{424.009}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{286.859}{424.009}{zpl-Regular-lf-t1}{10.9090}{30.9930}{prime,}
\wordat{320.536}{424.009}{zpl-Regular-lf-t1}{10.9090}{46.6230}{exponent,}
\wordat{369.842}{424.009}{zpl-Regular-lf-t1}{10.9090}{26.9839}{factor}
\wordat{399.499}{424.009}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{420.261}{424.009}{zpl-Regular-lf-t1}{10.9090}{35.0876}{residue}
\wordat{458.021}{424.009}{zpl-Regular-lf-t1}{10.9090}{22.2692}{class}
\wordat{482.963}{424.009}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{494.466}{424.009}{zpl-Regular-lf-t1}{10.9090}{21.4353}{each}
\wordat{79.370}{409.918}{zpl-Regular-lf-t1}{10.9090}{32.8144}{simple}
\wordat{115.011}{409.918}{zpl-Regular-lf-t1}{10.9090}{20.0068}{root}
\wordat{137.844}{409.918}{zpl-Regular-lf-t1}{10.9090}{31.6126}{giving}
\wordat{172.272}{409.918}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{180.650}{409.918}{zpl-Regular-lf-t1}{10.9090}{32.9479}{square}
\wordat{216.425}{409.918}{zpl-Regular-lf-t1}{10.9090}{36.8758}{divisor.}
\wordat{257.518}{409.918}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{278.960}{409.918}{zpl-Regular-lf-t1}{10.9090}{43.9193}{resulting}
\wordat{325.706}{409.918}{zpl-Regular-lf-t1}{10.9090}{41.0930}{estimate}
\wordat{369.614}{409.918}{zpl-Regular-lf-t1}{10.9090}{14.0204}{for}
}
\layer{
\wordat{386.449}{409.918}{zpl-Regular-lf-t1}{10.9090}{44.3422}{bounded}
\wordat{433.618}{409.918}{zpl-Regular-lf-t1}{10.9090}{21.8540}{tests}
\wordat{458.287}{409.918}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{477.871}{409.918}{zpl-Regular-lf-t1}{10.9090}{38.0331}{optimal}
\wordat{79.043}{395.827}{zpl-Regular-lf-t1}{10.9090}{30.4364}{power}
\wordat{112.207}{395.827}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{124.741}{395.827}{NewPXMI}{10.9091}{29} 
\wordat{133.905}{395.827}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{375.141}{zpl-Bold-lf-t1}{10.9090}{43.6078}{Example}
\wordat{125.760}{375.141}{zpl-Bold-lf-t1}{10.9090}{16.6909}{1.2.}
\wordat{147.447}{375.141}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\glyphat{166.823}{375.141}{NewPXMI}{10.9091}{27} 
\glyphat{173.325}{375.141}{pxsys}{10.9091}{185} 
\glyphat{176.881}{375.141}{NewPXMI}{10.9091}{41} 
\glyphat{184.245}{375.141}{pxsys}{10.9091}{186} 
\glyphat{191.107}{375.141}{pxmiaX}{10.9091}{61} 
\glyphat{201.285}{375.141}{NewPXMI}{10.9091}{41} 
\wordat{208.648}{379.101}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{215.580}{375.141}{pxsys}{10.9091}{184} 
\wordat{225.322}{375.141}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{230.782}{375.141}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{236.346}{375.141}{zpl-Regular-lf-t1}{10.9090}{25.3257}{there}
\wordat{264.442}{375.141}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{275.169}{375.141}{zpl-Regular-lf-t1}{10.9090}{12.5516}{no}
\wordat{290.491}{375.141}{zpl-Regular-lf-t1}{10.9090}{20.0069}{root}
\wordat{313.280}{375.141}{zpl-Regular-lf-t1}{10.9090}{38.7229}{modulo}
\wordat{354.770}{375.141}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\wordat{360.224}{375.141}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{367.078}{375.141}{zpl-Regular-lf-t1}{10.9090}{11.8506}{At}
\wordat{381.700}{375.141}{zpl-Regular-lf-t1}{10.9090}{12.0397}{an}
\wordat{396.510}{375.141}{zpl-Regular-lf-t1}{10.9090}{19.6730}{odd}
\wordat{418.954}{375.141}{zpl-Regular-lf-t1}{10.9090}{29.4761}{prime}
\wordat{451.201}{375.141}{zpl-Regular-lf-t1}{10.9090}{25.3257}{there}
\wordat{479.297}{375.141}{zpl-Regular-lf-t1}{10.9090}{15.2888}{are}
\wordat{497.356}{375.141}{zpl-Regular-lf-t1}{10.9090}{18.5492}{two}
\wordat{79.370}{361.050}{zpl-Regular-lf-t1}{10.9090}{24.2400}{roots}
\wordat{106.337}{361.050}{zpl-Regular-lf-t1}{10.9090}{37.9637}{modulo}
\glyphat{147.356}{361.050}{NewPXMI}{10.9091}{63} 
\wordat{153.355}{365.010}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{160.566}{361.050}{zpl-Regular-lf-t1}{10.9090}{6.8073}{if}
\glyphat{170.428}{361.050}{NewPXMI}{10.9091}{63} 
\glyphat{179.461}{361.050}{pxsys}{10.9091}{17} 
\wordat{189.791}{361.050}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{200.090}{361.050}{pxsys}{10.9091}{185} 
\wordat{203.864}{361.050}{zpl-Regular-lf-t1}{10.9090}{22.2546}{mod}
\wordat{229.752}{361.050}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\glyphat{235.206}{361.050}{pxsys}{10.9091}{186} 
\wordat{241.708}{361.050}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{262.904}{361.050}{zpl-Regular-lf-t1}{10.9090}{23.8800}{none}
\wordat{289.512}{361.050}{zpl-Regular-lf-t1}{10.9090}{50.4655}{otherwise.}
\wordat{343.915}{361.050}{zpl-Regular-lf-t1}{10.9090}{25.3200}{Since}
\glyphat{372.290}{361.050}{NewPXMI}{10.9091}{66} 
\glyphat{380.221}{361.050}{pxmiaX}{10.9091}{61} 
\wordat{390.552}{361.050}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{396.006}{361.050}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{401.461}{361.050}{zpl-Regular-lf-t1}{10.9090}{43.3855}{Theorem}
\wordat{447.573}{361.050}{zpl-Regular-lf-t1}{10.9090}{7.7346}{C}
\wordat{458.035}{361.050}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\glyphat{172.116}{348.865}{txexs}{11.4873}{213} 
\wordat{165.990}{323.754}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{169.975}{323.754}{pxsys}{7.9701}{20} 
\glyphat{175.945}{323.754}{NewPXMI}{7.9701}{61} 
\glyphat{180.775}{323.754}{pxsys}{7.9701}{20} 
\glyphat{186.744}{323.754}{NewPXMI}{7.9701}{29} 
\glyphat{195.257}{337.105}{NewPXMI_gnu}{10.9091}{24} 
\wordat{201.922}{341.611}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{206.405}{337.105}{pxsys}{10.9091}{185} 
\glyphat{210.398}{337.105}{NewPXMI}{10.9091}{61} 
\wordat{217.009}{341.611}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{223.916}{337.105}{pxsys}{10.9091}{184} 
\wordat{233.636}{337.105}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{239.091}{337.105}{pxsys}{10.9091}{186} 
\glyphat{245.898}{337.105}{pxmiaX}{10.9091}{61} 
\glyphat{256.447}{337.105}{NewPXMI}{10.9091}{29} 
\glyphat{272.726}{348.865}{txexs}{11.4873}{214} 
\glyphat{267.665}{323.300}{NewPXMI}{7.9701}{63} 
\glyphat{272.049}{323.300}{pxsys}{7.9701}{17} 
\wordat{277.381}{323.300}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{284.091}{323.300}{pxsys}{7.9701}{185} 
\wordat{286.849}{323.300}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{290.834}{323.300}{pxsys}{7.9701}{186} 
\glyphat{293.594}{337.105}{pxsys}{10.9091}{185} 
\wordat{297.369}{337.105}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{305.245}{337.105}{pxsys}{10.9091}{0} 
\wordat{314.965}{337.105}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{320.419}{337.105}{pxsys}{10.9091}{157} 
\glyphat{326.027}{337.105}{NewPXMI}{10.9091}{63} 
\wordat{332.031}{341.611}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{336.514}{337.105}{pxsys}{10.9091}{186} 
\glyphat{342.710}{337.105}{pxsys}{10.9091}{184} 
\glyphat{352.649}{337.105}{NewPXMI}{10.9091}{36} 
\glyphat{361.790}{337.105}{pxsys}{10.9091}{185} 
\glyphat{365.570}{347.259}{pxsys}{10.9091}{112} 
\glyphat{373.861}{337.105}{NewPXMI}{10.9091}{29} 
\wordat{384.846}{337.105}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{400.043}{337.105}{pxsys}{10.9091}{185} 
\wordat{403.817}{337.105}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{409.490}{337.105}{NewPXMI}{10.9091}{29} 
\glyphat{418.654}{337.105}{pxsys}{10.9091}{186} 
\glyphat{422.428}{337.105}{pxsys}{10.9091}{186} 
}
\layer{
\glyphat{426.377}{337.105}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{302.836}{zpl-Regular-lf-t1}{10.9090}{21.2531}{This}
\wordat{104.135}{302.836}{zpl-Regular-lf-t1}{10.9090}{32.5473}{counts}
\wordat{140.532}{302.836}{zpl-Regular-lf-t1}{10.9090}{51.7085}{squarefree}
\wordat{196.091}{302.836}{zpl-Regular-lf-t1}{10.9090}{39.0901}{integers}
\wordat{239.031}{302.836}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{252.662}{302.836}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{272.101}{302.836}{zpl-Regular-lf-t1}{10.9090}{46.0113}{indicated}
\wordat{321.963}{302.836}{zpl-Regular-lf-t1}{10.9090}{26.7388}{form,}
\wordat{352.830}{302.836}{zpl-Regular-lf-t1}{10.9090}{47.3021}{including}
\wordat{403.982}{302.836}{zpl-Regular-lf-t1}{10.9090}{50.2953}{composite}
\wordat{458.127}{302.836}{zpl-Regular-lf-t1}{10.9090}{34.3054}{values.}
\wordat{499.743}{302.836}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{79.588}{288.745}{NewPXMI}{10.9091}{27} 
\glyphat{86.090}{288.745}{pxsys}{10.9091}{185} 
\glyphat{89.646}{288.745}{NewPXMI}{10.9091}{41} 
\glyphat{97.010}{288.745}{pxsys}{10.9091}{186} 
\glyphat{104.264}{288.745}{pxmiaX}{10.9091}{61} 
\glyphat{114.835}{288.745}{NewPXMI}{10.9091}{41} 
\wordat{122.198}{292.705}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{129.287}{288.745}{pxsys}{10.9091}{184} 
\glyphat{139.411}{288.745}{NewPXMI}{10.9091}{60} 
\wordat{151.497}{288.745}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{177.337}{288.745}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\glyphat{186.501}{288.745}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{197.530}{288.745}{pxsys}{10.9091}{106} 
\glyphat{200.912}{288.745}{NewPXMI}{10.9091}{60} 
\glyphat{209.944}{288.745}{pxsys}{10.9091}{106} 
\glyphat{216.588}{288.745}{pxsys}{10.9091}{20} 
\glyphat{228.250}{288.745}{NewPXMI}{10.9091}{29} 
\glyphat{237.570}{292.705}{NewPXMI}{7.9701}{22} 
\wordat{243.902}{288.745}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{249.822}{288.745}{zpl-Regular-lf-t1}{10.9090}{44.2532}{Theorem}
\wordat{297.124}{288.745}{zpl-Regular-lf-t1}{10.9090}{13.9091}{1.1}
\wordat{314.093}{288.745}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\wordat{342.467}{288.745}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{361.117}{288.745}{zpl-Regular-lf-t1}{10.9090}{71.7932}{corresponding}
\wordat{435.970}{288.745}{zpl-Regular-lf-t1}{10.9090}{39.4573}{formula}
\wordat{478.487}{288.745}{zpl-Regular-lf-t1}{10.9090}{22.7776}{with}
\wordat{504.325}{288.745}{zpl-Regular-lf-t1}{10.9090}{11.5835}{its}
\wordat{79.370}{274.654}{zpl-Regular-lf-t1}{10.9090}{21.1309}{own}
\wordat{103.228}{274.654}{zpl-Regular-lf-t1}{10.9090}{22.6037}{local}
\wordat{128.559}{274.654}{zpl-Regular-lf-t1}{10.9090}{32.1600}{factors}
\wordat{163.446}{274.654}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{184.643}{274.654}{zpl-Regular-lf-t1}{10.9090}{5.4545}{a}
\wordat{192.825}{274.654}{zpl-Regular-lf-t1}{10.9090}{40.5273}{constant}
\wordat{236.079}{274.654}{zpl-Regular-lf-t1}{10.9090}{39.5782}{uniform}
\wordat{278.385}{274.654}{zpl-Regular-lf-t1}{10.9090}{9.5237}{in}
\glyphat{290.854}{274.654}{NewPXMI}{10.9091}{60} 
\wordat{299.887}{274.654}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{250.078}{zpl-Bold-lf-t1}{10.9090}{16.3636}{1.4.}
\wordat{101.188}{250.078}{zpl-Bold-lf-t1}{10.9090}{27.5455}{Short}
\wordat{131.461}{250.078}{zpl-Bold-lf-t1}{10.9090}{43.7891}{intervals}
\wordat{177.977}{250.078}{zpl-Bold-lf-t1}{10.9090}{18.7855}{and}
\wordat{199.490}{250.078}{zpl-Bold-lf-t1}{10.9090}{63.7964}{progressions}
\wordat{78.825}{232.002}{zpl-Regular-lf-t1}{10.9090}{26.7872}{Write}
\glyphat{108.556}{232.002}{NewPXMI}{10.9091}{32} 
\glyphat{116.334}{232.002}{pxsys}{10.9091}{185} 
\glyphat{120.327}{232.002}{NewPXMI}{10.9091}{45} 
\glyphat{128.989}{232.002}{pxsys}{10.9091}{186} 
\glyphat{135.796}{232.002}{pxmiaX}{10.9091}{61} 
\wordat{146.127}{232.002}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{161.323}{232.002}{pxsys}{10.9091}{185} 
\wordat{165.098}{232.002}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{170.771}{232.002}{NewPXMI}{10.9091}{45} 
\glyphat{179.432}{232.002}{pxsys}{10.9091}{186} 
\glyphat{183.207}{232.002}{pxsys}{10.9091}{157} 
\wordat{188.487}{232.002}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{205.494}{232.002}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{220.691}{232.002}{pxsys}{10.9091}{185} 
\wordat{224.465}{232.002}{zpl-Regular-lf-t1}{10.9090}{5.4545}{3}
\glyphat{230.138}{232.002}{NewPXMI}{10.9091}{45} 
\glyphat{238.800}{232.002}{pxsys}{10.9091}{186} 
\wordat{245.297}{232.002}{zpl-Regular-lf-t1}{10.9090}{13.8444}{for}
\glyphat{262.081}{232.002}{NewPXMI}{10.9091}{45} 
\glyphat{273.776}{232.002}{pxsys}{10.9091}{21} 
\wordat{284.761}{232.002}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{290.211}{232.002}{zpl-Regular-lf-t1}{10.9090}{2.7491}{.}
\wordat{296.897}{232.002}{zpl-Regular-lf-t1}{10.9090}{18.4080}{The}
\wordat{318.021}{232.002}{zpl-Regular-lf-t1}{10.9090}{30.9658}{height}
\wordat{351.714}{232.002}{zpl-Regular-lf-t1}{10.9090}{9.6658}{of}
\wordat{364.096}{232.002}{zpl-Regular-lf-t1}{10.9090}{5.4982}{a}
\wordat{372.321}{232.002}{zpl-Regular-lf-t1}{10.9090}{41.8742}{translate}
\glyphat{417.132}{232.002}{NewPXMI}{10.9091}{27} 
\glyphat{423.634}{232.002}{pxsys}{10.9091}{185} 
\glyphat{427.736}{232.002}{NewPXMI}{10.9091}{71} 
\glyphat{436.147}{232.002}{pxsys}{10.9091}{184} 
\glyphat{445.637}{232.002}{NewPXMI}{10.9091}{41} 
\glyphat{453.001}{232.002}{pxsys}{10.9091}{186} 
\wordat{459.495}{232.002}{zpl-Regular-lf-t1}{10.9090}{20.8821}{may}
\wordat{483.104}{232.002}{zpl-Regular-lf-t1}{10.9090}{32.8022}{exceed}
\wordat{79.370}{217.911}{zpl-Regular-lf-t1}{10.9090}{27.1506}{every}
\wordat{110.070}{217.911}{zpl-Regular-lf-t1}{10.9090}{24.3354}{fixed}
\wordat{137.955}{217.911}{zpl-Regular-lf-t1}{10.9090}{31.0563}{power}
\wordat{172.572}{217.911}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{186.120}{217.911}{NewPXMI}{10.9091}{29} 
\wordat{195.283}{217.911}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{204.485}{217.911}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{223.780}{217.911}{zpl-Regular-lf-t1}{10.9090}{31.1341}{obtain}
\wordat{258.475}{217.911}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
}
\layer{
\wordat{277.625}{217.911}{zpl-Regular-lf-t1}{10.9090}{47.0795}{following}
\wordat{328.254}{217.911}{zpl-Regular-lf-t1}{10.9090}{28.0185}{result}
\wordat{359.822}{217.911}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{375.389}{217.911}{zpl-Regular-lf-t1}{10.9090}{27.3286}{using}
\wordat{406.278}{217.911}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{425.428}{217.911}{zpl-Regular-lf-t1}{10.9090}{45.8221}{weighted}
\wordat{474.811}{217.911}{zpl-Regular-lf-t1}{10.9090}{41.0930}{estimate}
\wordat{79.370}{203.820}{zpl-Regular-lf-t1}{10.9090}{33.7964}{behind}
\wordat{115.894}{203.820}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{119.526}{203.820}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.1}
\wordat{133.163}{203.820}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{139.523}{203.820}{zpl-Regular-lf-t1}{10.9090}{21.2728}{only}
\wordat{163.523}{203.820}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{179.985}{203.820}{zpl-Regular-lf-t1}{10.9090}{33.5237}{primes}
\wordat{216.236}{203.820}{zpl-Regular-lf-t1}{10.9090}{28.1237}{above}
\glyphat{247.086}{213.421}{pxsys}{10.9091}{112} 
\glyphat{255.377}{203.820}{NewPXMI}{10.9091}{29} 
\wordat{264.541}{203.820}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.010}{182.707}{zpl-Bold-lf-t1}{10.9090}{45.7554}{Theorem}
\wordat{127.492}{182.707}{zpl-Bold-lf-t1}{10.9090}{9.2690}{D}
\wordat{139.487}{182.707}{zpl-Regular-lf-t1}{10.9090}{55.3694}{(Translated}
\wordat{197.582}{182.707}{zpl-Regular-lf-t1}{10.9090}{46.4675}{intervals)}
\wordat{244.050}{182.707}{zpl-Bold-lf-t1}{10.9090}{2.7818}{.}
\wordat{251.739}{182.707}{zpl-Italic-lf-t1}{10.9090}{14.2207}{Let}
\glyphat{268.908}{182.707}{NewPXMI}{10.9091}{27} 
\glyphat{278.443}{182.707}{pxsys}{10.9091}{50} 
\glyphat{288.064}{182.707}{txmiaSTbb}{11.4873}{90} 
\glyphat{295.072}{182.707}{pxsys}{10.9091}{187} 
\glyphat{298.672}{182.707}{NewPXMI}{10.9091}{41} 
\glyphat{306.036}{182.707}{pxsys}{10.9091}{188} 
\wordat{312.584}{182.707}{zpl-Italic-lf-t1}{10.9090}{9.4804}{be}
\wordat{324.791}{182.707}{zpl-Italic-lf-t1}{10.9090}{24.1128}{fixed,}
\wordat{351.630}{182.707}{zpl-Italic-lf-t1}{10.9090}{8.0339}{of}
\wordat{362.390}{182.707}{zpl-Italic-lf-t1}{10.9090}{28.1743}{degree}
\glyphat{393.617}{182.707}{NewPXMI}{10.9091}{51} 
\glyphat{402.432}{182.707}{pxsys}{10.9091}{21} 
\wordat{413.417}{182.707}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{421.594}{182.707}{zpl-Italic-lf-t1}{10.9090}{16.6909}{and}
\wordat{441.011}{182.707}{zpl-Italic-lf-t1}{10.9090}{40.7370}{separable}
\wordat{484.474}{182.707}{zpl-Italic-lf-t1}{10.9090}{18.9943}{over}
\glyphat{506.196}{182.707}{txmiaSTbb}{11.4873}{81} 
\wordat{514.487}{182.707}{zpl-Italic-lf-t1}{10.9090}{2.7818}{.}
\wordat{79.065}{168.616}{zpl-Italic-lf-t1}{10.9090}{14.8255}{For}
\wordat{96.618}{168.616}{zpl-Italic-lf-t1}{10.9090}{34.5600}{integers}
\wordat{133.905}{168.616}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\glyphat{142.392}{168.616}{pxsys}{10.9091}{20} 
\glyphat{153.705}{168.616}{NewPXMI}{10.9091}{71} 
\glyphat{162.727}{168.616}{pxsys}{10.9091}{20} 
\glyphat{173.931}{168.616}{NewPXMI}{10.9091}{45} 
\wordat{185.320}{168.616}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\wordat{204.411}{168.616}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{212.898}{168.616}{pxsys}{10.9091}{20} 
\glyphat{224.101}{168.616}{NewPXMI}{10.9091}{29} 
\glyphat{236.287}{168.616}{pxsys}{10.9091}{20} 
\glyphat{247.491}{168.616}{NewPXMI}{10.9091}{45} 
\wordat{258.880}{168.616}{zpl-Italic-lf-t1}{10.9090}{15.1527}{put}
\glyphat{155.835}{146.413}{NewPXMI}{10.9091}{35} 
\glyphat{164.482}{144.777}{NewPXMI}{7.9701}{27} 
\glyphat{169.730}{146.413}{pxsys}{10.9091}{185} 
\glyphat{173.832}{146.413}{NewPXMI}{10.9091}{71} 
\glyphat{180.159}{146.413}{NewPXMI}{10.9091}{150} 
\glyphat{185.145}{146.413}{NewPXMI}{10.9091}{29} 
\glyphat{194.308}{146.413}{pxsys}{10.9091}{186} 
\glyphat{201.105}{146.413}{pxmiaX}{10.9091}{61} 
\wordat{211.435}{146.413}{zpl-Regular-lf-t1}{10.9090}{5.4545}{\char35{}}
\glyphat{216.890}{146.413}{pxsys}{10.9091}{102} 
\glyphat{222.475}{146.413}{NewPXMI}{10.9091}{71} 
\glyphat{231.737}{146.413}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{242.526}{146.413}{NewPXMI}{10.9091}{61} 
\glyphat{252.170}{146.413}{pxsys}{10.9091}{20} 
\glyphat{263.472}{146.413}{NewPXMI}{10.9091}{71} 
\glyphat{271.905}{146.413}{pxsys}{10.9091}{184} 
\glyphat{281.843}{146.413}{NewPXMI}{10.9091}{29} 
\wordat{294.039}{146.413}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{300.006}{146.413}{NewPXMI}{10.9091}{27} 
\glyphat{306.508}{146.413}{pxsys}{10.9091}{185} 
\glyphat{310.501}{146.413}{NewPXMI}{10.9091}{61} 
\glyphat{317.112}{146.413}{pxsys}{10.9091}{186} 
\glyphat{323.919}{146.413}{pxmiaX}{10.9091}{60} 
\wordat{334.250}{146.413}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{340.032}{146.413}{NewPXMI}{10.9091}{150} 
\glyphat{347.516}{146.413}{pxsys}{10.9091}{106} 
\glyphat{350.897}{146.413}{NewPXMI}{10.9091}{27} 
\glyphat{357.399}{146.413}{pxsys}{10.9091}{185} 
\glyphat{361.392}{146.413}{NewPXMI}{10.9091}{61} 
\glyphat{368.003}{146.413}{pxsys}{10.9091}{186} 
\glyphat{371.777}{146.413}{pxsys}{10.9091}{106} 
\wordat{377.668}{146.413}{zpl-Italic-lf-t1}{10.9090}{7.2764}{is}
\wordat{387.672}{146.413}{zpl-Italic-lf-t1}{10.9090}{43.7455}{squarefree}
\glyphat{431.417}{146.413}{pxsys}{10.9091}{103} 
\glyphat{436.850}{146.413}{NewPXMI}{10.9091}{149} 
\wordat{78.945}{124.210}{zpl-Italic-lf-t1}{10.9090}{45.9710}{Uniformly}
\wordat{127.643}{124.210}{zpl-Italic-lf-t1}{10.9090}{9.0982}{in}
\glyphat{139.796}{124.210}{NewPXMI}{10.9091}{71} 
\glyphat{146.123}{124.210}{NewPXMI}{10.9091}{150} 
\glyphat{151.109}{124.210}{NewPXMI}{10.9091}{29} 
\glyphat{160.600}{124.210}{NewPXMI}{10.9091}{150} 
\glyphat{165.574}{124.210}{NewPXMI}{10.9091}{45} 
\wordat{176.963}{124.210}{zpl-Italic-lf-t1}{10.9090}{15.1527}{one}
\wordat{194.843}{124.210}{zpl-Italic-lf-t1}{10.9090}{14.5418}{has}
}
\layer{
\glyphat{162.785}{102.805}{txexs}{11.4873}{12} 
\glyphat{162.785}{95.911}{txexs}{11.4873}{12} 
\glyphat{165.774}{92.955}{NewPXMI}{10.9091}{35} 
\glyphat{174.421}{91.318}{NewPXMI}{7.9701}{27} 
\glyphat{179.669}{92.955}{pxsys}{10.9091}{185} 
\glyphat{183.771}{92.955}{NewPXMI}{10.9091}{71} 
\glyphat{190.098}{92.955}{NewPXMI}{10.9091}{150} 
\glyphat{195.084}{92.955}{NewPXMI}{10.9091}{29} 
\glyphat{204.247}{92.955}{pxsys}{10.9091}{186} 
\glyphat{210.444}{92.955}{pxsys}{10.9091}{0} 
\glyphat{220.382}{92.955}{NewPXMI}{10.9091}{29} 
\glyphat{229.545}{92.955}{pxmiaX}{10.9091}{83} 
\glyphat{238.294}{92.955}{pxsys}{10.9091}{185} 
\glyphat{242.287}{92.955}{NewPXMI}{10.9091}{27} 
\glyphat{248.789}{92.955}{pxsys}{10.9091}{186} 
\glyphat{252.565}{102.805}{txexs}{11.4873}{12} 
\glyphat{252.565}{95.911}{txexs}{11.4873}{12} 
\glyphat{258.257}{92.955}{pxsys}{10.9091}{28} 
\glyphat{269.118}{91.318}{NewPXMI}{7.9701}{27} 
\glyphat{277.615}{92.955}{NewPXMI}{10.9091}{29} 
\wordat{286.778}{97.460}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{290.763}{97.460}{pxsys}{7.9701}{157} 
\wordat{294.621}{97.460}{zpl-Regular-lf-t1}{7.9700}{3.9850}{3}
\glyphat{299.104}{92.955}{pxsys}{10.9091}{185} 
\wordat{302.879}{92.955}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{318.075}{92.955}{pxsys}{10.9091}{185} 
\wordat{321.849}{92.955}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{327.522}{92.955}{NewPXMI}{10.9091}{29} 
\glyphat{336.686}{92.955}{pxsys}{10.9091}{186} 
\glyphat{340.460}{92.955}{pxsys}{10.9091}{186} 
\glyphat{344.474}{97.460}{NewPXMI}{7.9701}{51} 
\glyphat{348.698}{97.460}{pxsys}{7.9701}{0} 
\wordat{354.030}{97.460}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{360.937}{92.955}{pxsys}{10.9091}{184} 
\glyphat{371.855}{110.841}{pxsys}{10.9091}{112} 
\glyphat{380.146}{101.240}{NewPXMI}{10.9091}{29} 
\wordat{391.131}{101.240}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{406.328}{101.240}{pxsys}{10.9091}{185} 
\wordat{410.102}{101.240}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{415.775}{101.240}{NewPXMI}{10.9091}{45} 
\glyphat{424.437}{101.240}{pxsys}{10.9091}{186} 
\wordat{386.833}{85.471}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{404.069}{85.471}{NewPXMI}{10.9091}{29} 
\glyphat{429.578}{92.955}{NewPXMI}{10.9091}{149} 
\wordat{496.091}{92.955}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(1.8)}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(251.845,604.988){\rule{6.854bp}{0.466bp}}
\put(322.565,623.830){\rule{9.382bp}{0.638bp}}
\put(325.227,555.003){\rule{9.382bp}{0.638bp}}
\put(373.643,347.259){\rule{9.382bp}{0.638bp}}
\put(255.159,213.421){\rule{9.382bp}{0.638bp}}
\put(379.928,110.841){\rule{9.382bp}{0.638bp}}
\put(371.855,95.589){\rule{56.353bp}{0.644bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(486.722,689.700){\hyperlink{sheet3}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(151.199,518.573){\hyperlink{sheet3}{\linkarea{\rule{15.874bp}{13.044bp}}}}
\put(150.004,462.918){\hyperlink{sheet3}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(392.359,434.027){\hyperlink{sheet22}{\linkarea{\rule{15.752bp}{14.508bp}}}}
\put(463.554,434.027){\hyperlink{sheet23}{\linkarea{\rule{7.496bp}{14.508bp}}}}
\put(446.575,356.978){\hyperlink{sheet3}{\linkarea{\rule{9.727bp}{14.508bp}}}}
\put(296.132,284.672){\hyperlink{sheet3}{\linkarea{\rule{15.902bp}{14.624bp}}}}
\put(118.530,200.456){\hyperlink{sheet1}{\linkarea{\rule{15.629bp}{12.335bp}}}}
}}
\finishsheet
\startsheet{4}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{4.4832}{4}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.370}{751.561}{zpl-Italic-lf-t1}{10.9090}{9.6982}{In}
\wordat{91.795}{751.561}{zpl-Italic-lf-t1}{10.9090}{43.8328}{particular}
\wordat{134.374}{751.561}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{139.828}{751.561}{zpl-Italic-lf-t1}{10.9090}{19.7237}{with}
\glyphat{162.497}{751.561}{NewPXMI}{10.9091}{32} 
\glyphat{170.276}{751.561}{pxsys}{10.9091}{185} 
\glyphat{174.268}{751.561}{NewPXMI}{10.9091}{45} 
\glyphat{182.930}{751.561}{pxsys}{10.9091}{186} 
\glyphat{189.737}{751.561}{pxmiaX}{10.9091}{61} 
\wordat{200.068}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{215.265}{751.561}{pxsys}{10.9091}{185} 
\wordat{219.039}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{224.712}{751.561}{NewPXMI}{10.9091}{45} 
\glyphat{233.374}{751.561}{pxsys}{10.9091}{186} 
\glyphat{237.148}{751.561}{pxsys}{10.9091}{157} 
\wordat{242.428}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{259.436}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{274.632}{751.561}{pxsys}{10.9091}{185} 
\wordat{278.407}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{284.079}{751.561}{NewPXMI}{10.9091}{45} 
\glyphat{292.741}{751.561}{pxsys}{10.9091}{186} 
\wordat{296.516}{751.561}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{301.970}{751.561}{zpl-Italic-lf-t1}{10.9090}{6.0654}{if}
\glyphat{310.981}{751.561}{NewPXMI}{10.9091}{29} 
\glyphat{320.145}{751.561}{pxsys}{10.9091}{157} 
\glyphat{325.643}{751.561}{NewPXMI}{10.9091}{32} 
\glyphat{333.421}{751.561}{pxsys}{10.9091}{185} 
\glyphat{337.414}{751.561}{NewPXMI}{10.9091}{45} 
\glyphat{346.076}{751.561}{pxsys}{10.9091}{186} 
\wordat{349.852}{755.521}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{357.365}{751.561}{pxsys}{10.9091}{33} 
\glyphat{372.147}{751.561}{pxsys}{10.9091}{49} 
\wordat{384.670}{751.561}{zpl-Italic-lf-t1}{10.9090}{9.0873}{as}
\glyphat{396.703}{751.561}{NewPXMI}{10.9091}{45} 
\glyphat{408.398}{751.561}{pxsys}{10.9091}{33} 
\glyphat{423.169}{751.561}{pxsys}{10.9091}{49} 
\wordat{432.965}{751.561}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{438.420}{751.561}{zpl-Italic-lf-t1}{10.9090}{19.1237}{then}
\wordat{218.309}{726.511}{zpl-Regular-lf-t1}{10.9090}{17.7600}{sup}
\wordat{213.831}{715.930}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{217.816}{715.930}{pxsys}{7.9701}{20} 
\glyphat{223.865}{715.930}{NewPXMI}{7.9701}{71} 
\glyphat{228.249}{715.930}{pxsys}{7.9701}{20} 
\glyphat{234.219}{715.930}{NewPXMI}{7.9701}{45} 
\glyphat{242.365}{726.475}{pxsys}{10.9091}{106} 
\glyphat{245.855}{726.511}{NewPXMI}{10.9091}{35} 
\glyphat{254.502}{724.874}{NewPXMI}{7.9701}{27} 
\glyphat{259.750}{726.511}{pxsys}{10.9091}{185} 
\glyphat{263.852}{726.511}{NewPXMI}{10.9091}{71} 
\glyphat{270.179}{726.511}{NewPXMI}{10.9091}{150} 
\glyphat{275.165}{726.511}{NewPXMI}{10.9091}{29} 
\glyphat{284.328}{726.511}{pxsys}{10.9091}{186} 
\glyphat{288.103}{726.511}{pxsys}{10.9091}{157} 
\glyphat{293.601}{726.511}{NewPXMI}{10.9091}{29} 
\glyphat{305.186}{726.511}{pxsys}{10.9091}{0} 
\glyphat{314.906}{726.511}{pxmiaX}{10.9091}{83} 
\glyphat{323.655}{726.511}{pxsys}{10.9091}{185} 
\glyphat{327.648}{726.511}{NewPXMI}{10.9091}{27} 
\glyphat{334.150}{726.511}{pxsys}{10.9091}{186} 
\glyphat{337.926}{726.475}{pxsys}{10.9091}{106} 
\glyphat{344.120}{726.511}{pxmiaX}{10.9091}{61} 
\glyphat{354.778}{726.511}{NewPXMI}{10.9091}{62} 
\glyphat{360.106}{724.874}{NewPXMI}{7.9701}{27} 
\glyphat{365.354}{726.511}{pxsys}{10.9091}{185} 
\wordat{369.129}{726.511}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{374.583}{726.511}{pxsys}{10.9091}{186} 
\glyphat{378.532}{726.511}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{694.060}{zpl-Italic-lf-t1}{10.9090}{6.6655}{If}
\glyphat{88.763}{694.060}{pxmiaX}{10.9091}{83} 
\glyphat{97.512}{694.060}{pxsys}{10.9091}{185} 
\glyphat{101.505}{694.060}{NewPXMI}{10.9091}{27} 
\glyphat{108.006}{694.060}{pxsys}{10.9091}{186} 
\glyphat{115.043}{694.060}{NewPXMI_gnu}{10.9091}{55} 
\wordat{125.614}{694.060}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{131.068}{694.060}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{136.523}{694.060}{zpl-Italic-lf-t1}{10.9090}{13.0582}{the}
\wordat{152.308}{694.060}{zpl-Italic-lf-t1}{10.9090}{32.2909}{relative}
\wordat{187.326}{694.060}{zpl-Italic-lf-t1}{10.9090}{21.6000}{error}
\wordat{211.654}{694.060}{zpl-Italic-lf-t1}{10.9090}{16.9637}{also}
\wordat{231.345}{694.060}{zpl-Italic-lf-t1}{10.9090}{23.4218}{tends}
\wordat{257.494}{694.060}{zpl-Italic-lf-t1}{10.9090}{8.2582}{to}
\wordat{268.479}{694.060}{zpl-Italic-lf-t1}{10.9090}{20.6837}{zero.}
\wordat{92.387}{673.991}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\wordat{110.465}{673.991}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{118.163}{673.991}{zpl-Regular-lf-t1}{10.9090}{38.7225}{reduced}
\wordat{159.227}{673.991}{zpl-Regular-lf-t1}{10.9090}{56.1701}{progression}
\glyphat{218.184}{673.991}{NewPXMI}{10.9091}{48} 
\glyphat{225.155}{673.991}{pxsys}{10.9091}{184} 
\glyphat{234.471}{673.991}{NewPXMI}{10.9091}{64} 
\glyphat{240.177}{673.991}{NewPXMI}{10.9091}{67} 
\wordat{246.807}{673.991}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\glyphat{258.769}{673.991}{NewPXMI}{10.9091}{29} 
\wordat{270.280}{673.991}{zpl-Regular-lf-t1}{10.9090}{37.2258}{positive}
}
\layer{
\wordat{309.858}{673.991}{zpl-Regular-lf-t1}{10.9090}{26.9090}{terms}
\wordat{339.108}{673.991}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{350.291}{673.991}{zpl-Regular-lf-t1}{10.9090}{23.1352}{most}
\glyphat{375.988}{673.991}{NewPXMI}{10.9091}{45} 
\wordat{386.997}{673.991}{zpl-Regular-lf-t1}{10.9090}{13.5988}{we}
\wordat{402.948}{673.991}{zpl-Regular-lf-t1}{10.9090}{32.5859}{obtain,}
\wordat{437.950}{673.991}{zpl-Regular-lf-t1}{10.9090}{21.9057}{with}
\wordat{462.197}{673.991}{zpl-Regular-lf-t1}{10.9090}{11.5676}{an}
\wordat{476.116}{673.991}{zpl-Regular-lf-t1}{10.9090}{39.7916}{absolute}
\wordat{79.370}{659.900}{zpl-Regular-lf-t1}{10.9090}{37.3855}{implied}
\wordat{119.483}{659.900}{zpl-Regular-lf-t1}{10.9090}{43.2546}{constant,}
\glyphat{180.624}{644.868}{txexs}{11.4873}{213} 
\wordat{175.454}{619.757}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{179.439}{619.757}{pxsys}{7.9701}{20} 
\glyphat{185.329}{619.757}{NewPXMI}{7.9701}{67} 
\glyphat{188.629}{619.757}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{194.295}{619.757}{NewPXMI}{7.9701}{29} 
\glyphat{202.809}{633.108}{NewPXMI_gnu}{10.9091}{24} 
\wordat{209.474}{637.614}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{213.957}{633.108}{pxsys}{10.9091}{185} 
\glyphat{218.168}{633.108}{NewPXMI}{10.9091}{48} 
\glyphat{225.979}{633.108}{pxsys}{10.9091}{184} 
\glyphat{236.135}{633.108}{NewPXMI}{10.9091}{64} 
\glyphat{241.841}{633.108}{NewPXMI}{10.9091}{67} 
\glyphat{246.128}{633.108}{pxsys}{10.9091}{186} 
\glyphat{252.935}{633.108}{pxmiaX}{10.9091}{61} 
\glyphat{263.484}{633.108}{NewPXMI}{10.9091}{29} 
\glyphat{274.466}{644.868}{txexs}{11.4873}{214} 
\glyphat{276.228}{619.574}{NewPXMI}{7.9701}{63} 
\put(280.616,619.574){\scalebox{0.7304}{$\nmid$}}
\glyphat{284.418}{619.574}{NewPXMI}{7.9701}{64} 
\glyphat{290.033}{633.108}{pxsys}{10.9091}{185} 
\wordat{293.807}{633.108}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{301.684}{633.108}{pxsys}{10.9091}{0} 
\glyphat{311.731}{633.108}{NewPXMI}{10.9091}{63} 
\glyphat{317.736}{637.614}{pxsys}{7.9701}{0} 
\wordat{323.068}{637.614}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{327.551}{633.108}{pxsys}{10.9091}{186} 
\glyphat{333.747}{633.108}{pxsys}{10.9091}{184} 
\glyphat{343.686}{633.108}{NewPXMI}{10.9091}{36} 
\glyphat{352.827}{633.108}{pxsys}{10.9091}{185} 
\glyphat{356.607}{643.262}{pxsys}{10.9091}{112} 
\glyphat{364.898}{633.108}{NewPXMI}{10.9091}{29} 
\wordat{375.883}{633.108}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{391.080}{633.108}{pxsys}{10.9091}{185} 
\wordat{394.854}{633.108}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{400.527}{633.108}{NewPXMI}{10.9091}{45} 
\glyphat{409.189}{633.108}{pxsys}{10.9091}{186} 
\glyphat{412.963}{633.108}{pxsys}{10.9091}{186} 
\glyphat{416.913}{633.108}{NewPXMI}{10.9091}{149} 
\wordat{78.945}{594.798}{zpl-Regular-lf-t1}{10.9090}{8.6570}{A}
\wordat{90.350}{594.798}{zpl-Regular-lf-t1}{10.9090}{41.0486}{separate}
\wordat{134.147}{594.798}{zpl-Regular-lf-t1}{10.9090}{41.0930}{estimate}
\wordat{177.989}{594.798}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\wordat{206.052}{594.798}{zpl-Regular-lf-t1}{10.9090}{12.0397}{an}
\wordat{220.840}{594.798}{zpl-Regular-lf-t1}{10.9090}{53.7782}{asymptotic}
\wordat{277.367}{594.798}{zpl-Regular-lf-t1}{10.9090}{48.3591}{whenever}
\glyphat{328.689}{594.798}{NewPXMI}{10.9091}{29} 
\glyphat{337.853}{594.798}{pxsys}{10.9091}{157} 
\glyphat{343.351}{594.798}{NewPXMI}{10.9091}{32} 
\glyphat{351.129}{594.798}{pxsys}{10.9091}{185} 
\glyphat{355.122}{594.798}{NewPXMI}{10.9091}{45} 
\glyphat{363.784}{594.798}{pxsys}{10.9091}{186} 
\wordat{367.558}{598.758}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{375.096}{594.798}{pxsys}{10.9091}{33} 
\glyphat{389.900}{594.798}{pxsys}{10.9091}{49} 
\wordat{399.697}{594.798}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{406.474}{594.798}{zpl-Regular-lf-t1}{10.9090}{28.6750}{These}
\wordat{437.897}{594.798}{zpl-Regular-lf-t1}{10.9090}{52.6765}{statements}
\wordat{493.322}{594.798}{zpl-Regular-lf-t1}{10.9090}{22.5884}{hold}
\wordat{79.370}{580.707}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{96.372}{580.707}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{104.929}{580.707}{zpl-Regular-lf-t1}{10.9090}{28.7863}{larger}
\wordat{136.709}{580.707}{zpl-Regular-lf-t1}{10.9090}{23.1781}{class}
\wordat{162.880}{580.707}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{175.654}{580.707}{zpl-Regular-lf-t1}{10.9090}{48.9934}{segments,}
\wordat{227.708}{580.707}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{253.490}{580.707}{zpl-Regular-lf-t1}{10.9090}{22.0209}{joint}
\wordat{278.504}{580.707}{zpl-Regular-lf-t1}{10.9090}{40.8037}{versions}
\wordat{322.301}{580.707}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{339.303}{580.707}{zpl-Regular-lf-t1}{10.9090}{34.1496}{several}
\wordat{376.446}{580.707}{zpl-Regular-lf-t1}{10.9090}{28.2410}{linear}
\wordat{407.680}{580.707}{zpl-Regular-lf-t1}{10.9090}{28.6750}{forms}
\wordat{439.348}{580.707}{zpl-Regular-lf-t1}{10.9090}{52.6765}{(Theorems}
\wordat{495.018}{580.707}{zpl-Regular-lf-t1}{10.9090}{19.4727}{11.1}
\wordat{514.491}{580.707}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{78.825}{566.616}{zpl-Regular-lf-t1}{10.9090}{19.2627}{11.3}
\wordat{100.818}{566.616}{zpl-Regular-lf-t1}{10.9090}{18.6353}{and}
\wordat{122.183}{566.616}{zpl-Regular-lf-t1}{10.9090}{19.2627}{11.4}
\wordat{141.445}{566.616}{zpl-Regular-lf-t1}{10.9090}{6.4172}{).}
\wordat{151.803}{566.616}{zpl-Regular-lf-t1}{10.9090}{24.3811}{They}
\wordat{178.914}{566.616}{zpl-Regular-lf-t1}{10.9090}{20.3745}{give}
\wordat{202.018}{566.616}{zpl-Regular-lf-t1}{10.9090}{11.9099}{an}
\wordat{216.658}{566.616}{zpl-Regular-lf-t1}{10.9090}{45.2510}{exponent}
\wordat{264.639}{566.616}{zpl-Regular-lf-t1}{10.9090}{9.6754}{of}
\wordat{277.044}{566.616}{zpl-Regular-lf-t1}{10.9090}{57.5021}{distribution}
\wordat{337.276}{566.616}{zpl-Regular-lf-t1}{10.9090}{9.6754}{of}
\wordat{349.681}{566.616}{zpl-Regular-lf-t1}{10.9090}{17.6887}{one}
\wordat{370.100}{566.616}{zpl-Regular-lf-t1}{10.9090}{13.8582}{for}
\wordat{386.688}{566.616}{zpl-Regular-lf-t1}{10.9090}{51.0298}{individual}
}
\layer{
\wordat{440.436}{566.616}{zpl-Regular-lf-t1}{10.9090}{39.8684}{reduced}
\wordat{483.035}{566.616}{zpl-Regular-lf-t1}{10.9090}{32.8677}{classes}
\wordat{79.370}{552.525}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{100.566}{552.525}{zpl-Regular-lf-t1}{10.9090}{5.4546}{a}
\wordat{108.748}{552.525}{zpl-Regular-lf-t1}{10.9090}{31.5818}{bound}
\glyphat{143.275}{552.525}{NewPXMI}{10.9091}{36} 
\glyphat{152.417}{552.525}{pxsys}{10.9091}{185} 
\glyphat{156.628}{552.525}{NewPXMI}{10.9091}{64} 
\glyphat{162.443}{552.525}{NewPXMI}{10.9091}{32} 
\glyphat{170.221}{552.525}{pxsys}{10.9091}{185} 
\glyphat{174.432}{552.525}{NewPXMI}{10.9091}{64} 
\glyphat{180.028}{552.525}{pxsys}{10.9091}{186} 
\wordat{183.803}{556.485}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{188.286}{552.525}{pxsys}{10.9091}{186} 
\wordat{194.788}{552.525}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{211.250}{552.525}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{229.272}{552.525}{zpl-Regular-lf-t1}{10.9090}{21.8727}{least}
\wordat{253.872}{552.525}{zpl-Regular-lf-t1}{10.9090}{50.6946}{squarefree}
\wordat{307.293}{552.525}{zpl-Regular-lf-t1}{10.9090}{71.2473}{representative.}
\wordat{79.370}{527.475}{zpl-Bold-lf-t1}{10.9090}{16.3636}{1.5.}
\wordat{101.188}{527.475}{zpl-Bold-lf-t1}{10.9090}{42.3055}{Relation}
\wordat{146.221}{527.475}{zpl-Bold-lf-t1}{10.9090}{9.6982}{to}
\wordat{158.646}{527.475}{zpl-Bold-lf-t1}{10.9090}{32.0073}{earlier}
\wordat{193.381}{527.475}{zpl-Bold-lf-t1}{10.9090}{25.7891}{work}
\wordat{79.032}{509.399}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{101.409}{509.399}{zpl-Regular-lf-t1}{10.9090}{52.2203}{qualitative}
\wordat{157.379}{509.399}{zpl-Regular-lf-t1}{10.9090}{42.2392}{question}
\wordat{203.368}{509.399}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{221.127}{509.399}{zpl-Regular-lf-t1}{10.9090}{24.3354}{fixed}
\glyphat{249.427}{509.399}{NewPXMI}{10.9091}{27} 
\wordat{259.678}{509.399}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{271.384}{509.399}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{284.726}{509.399}{zpl-Regular-lf-t1}{10.9090}{38.6005}{identify}
\wordat{327.076}{509.399}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{346.426}{509.399}{zpl-Regular-lf-t1}{10.9090}{36.3751}{density}
\wordat{386.551}{509.399}{zpl-Regular-lf-t1}{10.9090}{24.0015}{from}
\wordat{414.303}{509.399}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{433.642}{509.399}{zpl-Regular-lf-t1}{10.9090}{20.0180}{root}
\wordat{457.410}{509.399}{zpl-Regular-lf-t1}{10.9090}{35.3291}{counts.}
\wordat{499.738}{509.399}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{79.370}{495.308}{zpl-Regular-lf-t1}{10.9090}{53.7670}{irreducible}
\wordat{136.420}{495.308}{zpl-Regular-lf-t1}{10.9090}{30.7002}{cubics}
\wordat{170.402}{495.308}{zpl-Regular-lf-t1}{10.9090}{39.2014}{without}
\wordat{212.886}{495.308}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{221.732}{495.308}{zpl-Regular-lf-t1}{10.9090}{24.3354}{fixed}
\wordat{249.350}{495.308}{zpl-Regular-lf-t1}{10.9090}{66.1294}{prime-square}
\wordat{318.762}{495.308}{zpl-Regular-lf-t1}{10.9090}{36.7645}{divisor,}
\wordat{358.954}{495.308}{zpl-Regular-lf-t1}{10.9090}{28.6194}{Erd\char174{}s}
\wordat{390.856}{495.308}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{394.565}{495.308}{zpl-Regular-lf-t1}{10.9090}{5.4546}{6}
\wordat{400.019}{495.308}{zpl-Regular-lf-t1}{10.9090}{3.7054}{]}
\wordat{407.007}{495.308}{zpl-Regular-lf-t1}{10.9090}{34.8618}{proved}
\wordat{445.162}{495.308}{zpl-Regular-lf-t1}{10.9090}{48.6262}{infinitude}
\wordat{497.071}{495.308}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{79.370}{481.217}{zpl-Regular-lf-t1}{10.9090}{35.1851}{Hooley}
\wordat{117.285}{481.217}{zpl-Regular-lf-t1}{10.9090}{3.6218}{[}
\wordat{120.911}{481.217}{zpl-Regular-lf-t1}{10.9090}{10.9091}{13}
\wordat{131.820}{481.217}{zpl-Regular-lf-t1}{10.9090}{3.6218}{]}
\wordat{138.172}{481.217}{zpl-Regular-lf-t1}{10.9090}{42.2873}{obtained}
\wordat{183.200}{481.217}{zpl-Regular-lf-t1}{10.9090}{15.2487}{the}
\wordat{201.179}{481.217}{zpl-Regular-lf-t1}{10.9090}{52.5546}{asymptotic}
\wordat{256.463}{481.217}{zpl-Regular-lf-t1}{10.9090}{41.2867}{formula.}
\wordat{301.709}{481.217}{zpl-Regular-lf-t1}{10.9090}{16.0100}{For}
\glyphat{320.240}{481.217}{NewPXMI}{10.9091}{41} 
\wordat{327.603}{485.177}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{334.515}{481.217}{pxsys}{10.9091}{184} 
\wordat{344.246}{481.217}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{349.696}{481.217}{zpl-Regular-lf-t1}{10.9090}{2.7191}{,}
\wordat{355.156}{481.217}{zpl-Regular-lf-t1}{10.9090}{65.3561}{Heath-Brown}
\wordat{423.253}{481.217}{zpl-Regular-lf-t1}{10.9090}{3.6218}{[}
\wordat{426.874}{481.217}{zpl-Regular-lf-t1}{10.9090}{10.9091}{12}
\wordat{437.783}{481.217}{zpl-Regular-lf-t1}{10.9090}{3.6218}{]}
\wordat{444.135}{481.217}{zpl-Regular-lf-t1}{10.9090}{53.7837}{established}
\wordat{500.659}{481.217}{zpl-Regular-lf-t1}{10.9090}{15.2487}{the}
\wordat{79.370}{467.126}{zpl-Regular-lf-t1}{10.9090}{24.0127}{error}
\glyphat{106.317}{467.126}{NewPXMI}{10.9091}{36} 
\glyphat{115.370}{465.489}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{119.886}{467.126}{pxsys}{10.9091}{185} 
\glyphat{123.879}{467.126}{NewPXMI}{10.9091}{29} 
\wordat{133.042}{471.086}{zpl-Regular-lf-t1}{7.9700}{3.9850}{7}
\glyphat{137.027}{471.086}{pxsys}{7.9701}{157} 
\wordat{140.885}{471.086}{zpl-Regular-lf-t1}{7.9700}{7.9701}{12}
\glyphat{148.855}{471.086}{pxsys}{7.9701}{184} 
\glyphat{154.426}{471.086}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{158.941}{467.126}{pxsys}{10.9091}{186} 
\wordat{162.715}{467.126}{zpl-Regular-lf-t1}{10.9090}{2.7164}{.}
\wordat{169.365}{467.126}{zpl-Regular-lf-t1}{10.9090}{15.9940}{For}
\wordat{188.075}{467.126}{zpl-Regular-lf-t1}{10.9090}{5.4327}{a}
\wordat{196.224}{467.126}{zpl-Regular-lf-t1}{10.9090}{23.7519}{fixed}
\wordat{222.692}{467.126}{zpl-Regular-lf-t1}{10.9090}{44.3528}{primitive}
\wordat{269.762}{467.126}{zpl-Regular-lf-t1}{10.9090}{52.5020}{irreducible}
\wordat{324.980}{467.126}{zpl-Regular-lf-t1}{10.9090}{33.8894}{quartic}
\wordat{361.586}{467.126}{zpl-Regular-lf-t1}{10.9090}{22.2525}{with}
\wordat{386.555}{467.126}{zpl-Regular-lf-t1}{10.9090}{37.8336}{positive}
\wordat{427.104}{467.126}{zpl-Regular-lf-t1}{10.9090}{35.9647}{leading}
\wordat{465.785}{467.126}{zpl-Regular-lf-t1}{10.9090}{51.4806}{coefficient,}
\wordat{79.370}{453.035}{zpl-Regular-lf-t1}{10.9090}{38.4416}{OpenAI}
\wordat{120.541}{453.035}{zpl-Regular-lf-t1}{10.9090}{3.5928}{[}
\wordat{124.132}{453.035}{zpl-Regular-lf-t1}{10.9090}{10.9091}{25}
\wordat{135.041}{453.035}{zpl-Regular-lf-t1}{10.9090}{2.6973}{,}
}
\layer{
\wordat{140.468}{453.035}{zpl-Regular-lf-t1}{10.9090}{55.5855}{Proposition}
\wordat{198.783}{453.035}{zpl-Regular-lf-t1}{10.9090}{17.0791}{1.4]}
\wordat{218.581}{453.035}{zpl-Regular-lf-t1}{10.9090}{35.8090}{bounds}
\wordat{257.120}{453.035}{zpl-Regular-lf-t1}{10.9090}{15.1263}{the}
\wordat{274.976}{453.035}{zpl-Regular-lf-t1}{10.9090}{37.7079}{number}
\wordat{315.413}{453.035}{zpl-Regular-lf-t1}{10.9090}{9.4836}{of}
\wordat{327.626}{453.035}{zpl-Regular-lf-t1}{10.9090}{33.6836}{indices}
\wordat{364.040}{453.035}{zpl-Regular-lf-t1}{10.9090}{9.4189}{in}
\glyphat{376.182}{453.035}{pxsys}{10.9091}{185} 
\glyphat{380.175}{453.035}{NewPXMI}{10.9091}{45} 
\glyphat{389.164}{453.035}{NewPXMI}{10.9091}{150} 
\wordat{393.931}{453.035}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{399.604}{453.035}{NewPXMI}{10.9091}{45} 
\glyphat{408.266}{453.035}{pxsys}{10.9091}{188} 
\wordat{414.808}{453.035}{zpl-Regular-lf-t1}{10.9090}{22.0961}{with}
\wordat{439.634}{453.035}{zpl-Regular-lf-t1}{10.9090}{5.3946}{a}
\wordat{447.758}{453.035}{zpl-Regular-lf-t1}{10.9090}{31.9465}{square}
\wordat{482.434}{453.035}{zpl-Regular-lf-t1}{10.9090}{33.6944}{divisor}
\glyphat{79.697}{438.943}{NewPXMI}{10.9091}{63} 
\wordat{85.697}{442.903}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{90.181}{438.943}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{97.262}{438.943}{NewPXMI}{10.9091}{63} 
\glyphat{107.909}{438.943}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{120.073}{438.943}{NewPXMI}{10.9091}{45} 
\wordat{128.738}{438.943}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{135.492}{438.943}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\glyphat{151.448}{438.943}{NewPXMI}{10.9091}{36} 
\glyphat{160.422}{437.307}{NewPXMI}{7.9701}{27} 
\glyphat{165.670}{438.943}{pxsys}{10.9091}{185} 
\glyphat{169.663}{438.943}{NewPXMI}{10.9091}{45} 
\wordat{178.325}{442.903}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{182.310}{442.903}{pxsys}{7.9701}{0} 
\glyphat{187.881}{442.903}{NewPXMI_gnu}{7.9701}{16} 
\glyphat{192.211}{441.596}{NewPXMI}{6.0772}{27} 
\glyphat{196.829}{438.943}{pxsys}{10.9091}{186} 
\wordat{204.327}{438.943}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{222.064}{438.943}{zpl-Regular-lf-t1}{10.9090}{25.9488}{some}
\glyphat{252.063}{438.943}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{257.982}{437.307}{NewPXMI}{7.9701}{27} 
\glyphat{267.874}{438.943}{NewPXMI_gnu}{10.9091}{55} 
\wordat{279.830}{438.943}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{285.281}{438.943}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{294.995}{438.943}{zpl-Regular-lf-t1}{10.9090}{44.7205}{Equation}
\wordat{343.435}{438.943}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{347.068}{438.943}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.1}
\wordat{360.704}{438.943}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{368.060}{438.943}{zpl-Regular-lf-t1}{10.9090}{36.7534}{reaches}
\wordat{408.541}{438.943}{zpl-Regular-lf-t1}{10.9090}{28.3523}{down}
\wordat{440.621}{438.943}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\glyphat{454.264}{438.943}{NewPXMI}{10.9091}{63} 
\glyphat{464.682}{438.943}{pxmiaX}{10.9091}{61} 
\glyphat{476.391}{448.545}{pxsys}{10.9091}{112} 
\glyphat{484.681}{438.943}{NewPXMI}{10.9091}{45} 
\wordat{497.067}{438.943}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{79.370}{424.852}{zpl-Regular-lf-t1}{10.9090}{32.5473}{counts}
\wordat{115.155}{424.852}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{130.433}{424.852}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{149.260}{424.852}{zpl-Regular-lf-t1}{10.9090}{27.3842}{pairs.}
\wordat{182.108}{424.852}{zpl-Regular-lf-t1}{10.9090}{44.2532}{Theorem}
\wordat{229.599}{424.852}{zpl-Regular-lf-t1}{10.9090}{7.8892}{C}
\wordat{240.716}{424.852}{zpl-Regular-lf-t1}{10.9090}{19.5951}{also}
\wordat{263.549}{424.852}{zpl-Regular-lf-t1}{10.9090}{31.0340}{covers}
\wordat{297.821}{424.852}{zpl-Regular-lf-t1}{10.9090}{50.3064}{composite}
\wordat{351.354}{424.852}{zpl-Regular-lf-t1}{10.9090}{32.9478}{square}
\wordat{387.540}{424.852}{zpl-Regular-lf-t1}{10.9090}{42.2503}{divisors.}
\wordat{435.254}{424.852}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{448.718}{424.852}{zpl-Regular-lf-t1}{10.9090}{48.3591}{particular}
\wordat{500.304}{424.852}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{79.370}{410.761}{zpl-Regular-lf-t1}{10.9090}{78.9738}{squarefree-value}
\wordat{160.354}{410.761}{zpl-Regular-lf-t1}{10.9090}{26.7380}{count}
\wordat{189.102}{410.761}{zpl-Regular-lf-t1}{10.9090}{13.4599}{for}
\glyphat{204.354}{410.761}{NewPXMI}{10.9091}{41} 
\wordat{211.717}{414.721}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{217.031}{410.761}{pxsys}{10.9091}{184} 
\wordat{225.158}{410.761}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{232.623}{410.761}{zpl-Regular-lf-t1}{10.9090}{16.1005}{has}
\wordat{250.733}{410.761}{zpl-Regular-lf-t1}{10.9090}{23.6269}{error}
\glyphat{276.589}{410.761}{NewPXMI}{10.9091}{36} 
\glyphat{285.731}{410.761}{pxsys}{10.9091}{185} 
\glyphat{289.505}{420.363}{pxsys}{10.9091}{112} 
\glyphat{297.796}{410.761}{NewPXMI}{10.9091}{29} 
\wordat{308.781}{410.761}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{323.978}{410.761}{pxsys}{10.9091}{185} 
\wordat{327.752}{410.761}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{333.425}{410.761}{NewPXMI}{10.9091}{29} 
\glyphat{342.589}{410.761}{pxsys}{10.9091}{186} 
\glyphat{346.363}{410.761}{pxsys}{10.9091}{186} 
\wordat{350.134}{410.761}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{356.506}{410.761}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\wordat{374.242}{410.761}{zpl-Regular-lf-t1}{10.9090}{63.6324}{simultaneous}
\wordat{439.884}{410.761}{zpl-Regular-lf-t1}{10.9090}{32.9494}{values,}
\wordat{474.983}{410.761}{zpl-Regular-lf-t1}{10.9090}{40.9249}{compare}
\wordat{79.032}{396.670}{zpl-Regular-lf-t1}{10.9090}{44.2532}{Theorem}
\wordat{126.078}{396.670}{zpl-Regular-lf-t1}{10.9090}{6.7988}{B}
\wordat{135.670}{396.670}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{161.251}{396.670}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{164.960}{396.670}{zpl-Regular-lf-t1}{10.9090}{10.9091}{25}
\wordat{175.869}{396.670}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{181.466}{396.670}{zpl-Regular-lf-t1}{10.9090}{47.2131}{Corollary}
\wordat{231.483}{396.670}{zpl-Regular-lf-t1}{10.9090}{20.3963}{1.3].}
}
\layer{
\wordat{256.019}{396.670}{zpl-Regular-lf-t1}{10.9090}{21.9763}{Kerr}
\wordat{280.799}{396.670}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{302.431}{396.670}{zpl-Regular-lf-t1}{10.9090}{98.0981}{Wongcharoenbhorn}
\wordat{403.322}{396.670}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{407.027}{396.670}{zpl-Regular-lf-t1}{10.9090}{10.9091}{16}
\wordat{417.936}{396.670}{zpl-Regular-lf-t1}{10.9090}{3.7054}{]}
\wordat{424.434}{396.670}{zpl-Regular-lf-t1}{10.9090}{22.5439}{treat}
\wordat{449.771}{396.670}{zpl-Regular-lf-t1}{10.9090}{42.1835}{averages}
\wordat{494.748}{396.670}{zpl-Regular-lf-t1}{10.9090}{21.3755}{over}
\wordat{79.043}{382.579}{zpl-Regular-lf-t1}{10.9090}{62.5746}{polynomials.}
\wordat{145.556}{382.579}{zpl-Regular-lf-t1}{10.9090}{19.4618}{Our}
\wordat{167.745}{382.579}{zpl-Regular-lf-t1}{10.9090}{44.9128}{estimates}
\wordat{215.385}{382.579}{zpl-Regular-lf-t1}{10.9090}{29.1273}{under}
\wordat{247.240}{382.579}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{265.261}{382.579}{zpl-Regular-lf-t1}{10.9090}{30.7200}{height}
\wordat{298.709}{382.579}{zpl-Regular-lf-t1}{10.9090}{48.9164}{restriction}
\wordat{350.352}{382.579}{zpl-Regular-lf-t1}{10.9090}{27.5346}{apply}
\wordat{380.614}{382.579}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\wordat{392.745}{382.579}{zpl-Regular-lf-t1}{10.9090}{21.8727}{each}
\wordat{417.345}{382.579}{zpl-Regular-lf-t1}{10.9090}{25.0909}{tuple}
\wordat{445.163}{382.579}{zpl-Regular-lf-t1}{10.9090}{50.9564}{separately.}
\wordat{92.387}{368.488}{zpl-Regular-lf-t1}{10.9090}{43.8969}{Granville}
\wordat{138.957}{368.488}{zpl-Regular-lf-t1}{10.9090}{3.5601}{[}
\wordat{142.517}{368.488}{zpl-Regular-lf-t1}{10.9090}{10.9091}{11}
\wordat{153.426}{368.488}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{158.782}{368.488}{zpl-Regular-lf-t1}{10.9090}{42.5178}{Theorem}
\wordat{203.973}{368.488}{zpl-Regular-lf-t1}{10.9090}{8.9055}{1]}
\wordat{215.551}{368.488}{zpl-Regular-lf-t1}{10.9090}{41.0318}{deduced}
\wordat{259.255}{368.488}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{276.927}{368.488}{zpl-Regular-lf-t1}{10.9090}{45.2974}{predicted}
\wordat{324.898}{368.488}{zpl-Regular-lf-t1}{10.9090}{34.9486}{density}
\wordat{362.519}{368.488}{zpl-Regular-lf-t1}{10.9090}{23.0603}{from}
\wordat{388.252}{368.488}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{405.913}{368.488}{zpl-Regular-lf-t1}{10.9090}{38.5835}{classical}
\glyphat{447.610}{368.488}{NewPXMI}{10.9091}{48} 
\glyphat{453.108}{368.488}{NewPXMI}{10.9091}{49} 
\glyphat{459.032}{368.488}{NewPXMI}{10.9091}{50} 
\wordat{466.691}{368.488}{zpl-Regular-lf-t1}{10.9090}{51.1239}{conjecture.}
\wordat{79.370}{354.397}{zpl-Regular-lf-t1}{10.9090}{31.2788}{Under}
\wordat{113.364}{354.397}{zpl-Regular-lf-t1}{10.9090}{19.4616}{that}
\wordat{135.552}{354.397}{zpl-Regular-lf-t1}{10.9090}{53.1439}{hypothesis}
\wordat{191.422}{354.397}{zpl-Regular-lf-t1}{10.9090}{31.4457}{Murty}
\wordat{225.594}{354.397}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{247.158}{354.397}{zpl-Regular-lf-t1}{10.9090}{31.8351}{Pasten}
\wordat{281.708}{354.397}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{285.418}{354.397}{zpl-Regular-lf-t1}{10.9090}{10.9091}{23}
\wordat{296.327}{354.397}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{301.835}{354.397}{zpl-Regular-lf-t1}{10.9090}{44.2531}{Theorem}
\wordat{348.803}{354.397}{zpl-Regular-lf-t1}{10.9090}{17.6145}{1.1]}
\wordat{369.144}{354.397}{zpl-Regular-lf-t1}{10.9090}{43.2628}{obtained}
\wordat{415.133}{354.397}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{423.423}{354.397}{zpl-Regular-lf-t1}{10.9090}{56.8047}{logarithmic}
\wordat{482.943}{354.397}{zpl-Regular-lf-t1}{10.9090}{34.8729}{saving.}
\wordat{79.370}{340.306}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{93.290}{340.306}{zpl-Regular-lf-t1}{10.9090}{24.0238}{view}
\wordat{121.008}{340.306}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{134.483}{340.306}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{138.188}{340.306}{zpl-Regular-lf-t1}{10.9090}{10.9091}{26}
\wordat{149.097}{340.306}{zpl-Regular-lf-t1}{10.9090}{3.7054}{]}
\wordat{156.497}{340.306}{zpl-Regular-lf-t1}{10.9090}{6.8655}{it}
\wordat{167.056}{340.306}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{178.707}{340.306}{zpl-Regular-lf-t1}{10.9090}{30.4109}{useful}
\wordat{212.812}{340.306}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{226.098}{340.306}{zpl-Regular-lf-t1}{10.9090}{55.2580}{distinguish}
\wordat{285.050}{340.306}{zpl-Regular-lf-t1}{10.9090}{18.2265}{this}
\wordat{306.971}{340.306}{zpl-Regular-lf-t1}{10.9090}{52.2092}{qualitative}
\wordat{362.874}{340.306}{zpl-Regular-lf-t1}{10.9090}{62.5575}{consequence}
\wordat{429.126}{340.306}{zpl-Regular-lf-t1}{10.9090}{24.0015}{from}
\wordat{456.822}{340.306}{zpl-Regular-lf-t1}{10.9090}{59.0859}{quantitative}
\wordat{79.370}{326.215}{zpl-Regular-lf-t1}{10.9090}{34.1254}{results.}
\wordat{117.430}{326.215}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{138.031}{326.215}{zpl-Regular-lf-t1}{10.9090}{31.4634}{formal}
\wordat{172.199}{326.215}{zpl-Regular-lf-t1}{10.9090}{50.6001}{statements}
\wordat{225.504}{326.215}{zpl-Regular-lf-t1}{10.9090}{25.7330}{listed}
\wordat{253.942}{326.215}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{265.980}{326.215}{zpl-Regular-lf-t1}{10.9090}{3.5601}{[}
\wordat{269.543}{326.215}{zpl-Regular-lf-t1}{10.9090}{10.9091}{35}
\wordat{280.452}{326.215}{zpl-Regular-lf-t1}{10.9090}{3.5601}{]}
\wordat{286.717}{326.215}{zpl-Regular-lf-t1}{10.9090}{35.2907}{include}
\wordat{324.712}{326.215}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{332.763}{326.215}{zpl-Regular-lf-t1}{10.9090}{29.8170}{power}
\wordat{365.284}{326.215}{zpl-Regular-lf-t1}{10.9090}{30.8112}{saving}
\wordat{398.800}{326.215}{zpl-Regular-lf-t1}{10.9090}{21.9057}{with}
\wordat{423.411}{326.215}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{431.461}{326.215}{zpl-Regular-lf-t1}{10.9090}{84.4475}{height-dependent}
\wordat{79.370}{312.124}{zpl-Regular-lf-t1}{10.9090}{40.3247}{constant}
\wordat{122.419}{312.124}{zpl-Regular-lf-t1}{10.9090}{18.3767}{and}
\wordat{143.531}{312.124}{zpl-Regular-lf-t1}{10.9090}{65.3987}{short-interval}
\wordat{211.654}{312.124}{zpl-Regular-lf-t1}{10.9090}{36.0263}{bounds}
\wordat{250.416}{312.124}{zpl-Regular-lf-t1}{10.9090}{8.9659}{at}
\wordat{262.106}{312.124}{zpl-Regular-lf-t1}{10.9090}{23.7281}{fixed}
\wordat{288.570}{312.124}{zpl-Regular-lf-t1}{10.9090}{37.7955}{positive}
\wordat{329.101}{312.124}{zpl-Regular-lf-t1}{10.9090}{34.8757}{powers}
\wordat{366.712}{312.124}{zpl-Regular-lf-t1}{10.9090}{9.5411}{of}
\wordat{378.977}{312.124}{zpl-Regular-lf-t1}{10.9090}{15.2181}{the}
\wordat{396.931}{312.124}{zpl-Regular-lf-t1}{10.9090}{40.9868}{location.}
\wordat{441.858}{312.124}{zpl-Regular-lf-t1}{10.9090}{15.6957}{Ma}
\wordat{460.289}{312.124}{zpl-Regular-lf-t1}{10.9090}{3.6146}{[}
\wordat{463.902}{312.124}{zpl-Regular-lf-t1}{10.9090}{10.9091}{20}
\wordat{474.811}{312.124}{zpl-Regular-lf-t1}{10.9090}{3.6146}{]}
}
\layer{
\wordat{481.150}{312.124}{zpl-Regular-lf-t1}{10.9090}{26.5936}{treats}
\wordat{510.479}{312.124}{zpl-Regular-lf-t1}{10.9090}{5.4273}{a}
\wordat{79.370}{298.033}{zpl-Regular-lf-t1}{10.9090}{23.9665}{fixed}
\wordat{106.077}{298.033}{zpl-Regular-lf-t1}{10.9090}{59.4230}{multivariate}
\wordat{168.230}{298.033}{zpl-Regular-lf-t1}{10.9090}{55.4979}{polynomial}
\wordat{226.469}{298.033}{zpl-Regular-lf-t1}{10.9090}{12.3670}{on}
\wordat{241.566}{298.033}{zpl-Regular-lf-t1}{10.9090}{55.5966}{rectangular}
\wordat{299.904}{298.033}{zpl-Regular-lf-t1}{10.9090}{27.0034}{boxes}
\wordat{329.648}{298.033}{zpl-Regular-lf-t1}{10.9090}{29.2729}{under}
\wordat{361.651}{298.033}{zpl-Regular-lf-t1}{10.9090}{5.4818}{a}
\wordat{369.874}{298.033}{zpl-Regular-lf-t1}{10.9090}{46.8806}{truncated}
\wordat{419.484}{298.033}{zpl-Regular-lf-t1}{10.9090}{24.5476}{Vojta}
\wordat{446.762}{298.033}{zpl-Regular-lf-t1}{10.9090}{55.1033}{hypothesis.}
\wordat{505.834}{298.033}{zpl-Regular-lf-t1}{10.9090}{10.0756}{In}
\wordat{78.945}{283.942}{zpl-Regular-lf-t1}{10.9090}{47.6708}{Appendix}
\wordat{129.214}{283.942}{zpl-Regular-lf-t1}{10.9090}{8.3175}{A}
\wordat{140.129}{283.942}{zpl-Regular-lf-t1}{10.9090}{13.5989}{we}
\wordat{156.326}{283.942}{zpl-Regular-lf-t1}{10.9090}{18.8267}{also}
\wordat{177.750}{283.942}{zpl-Regular-lf-t1}{10.9090}{29.7101}{derive}
\wordat{210.058}{283.942}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{217.991}{283.942}{zpl-Regular-lf-t1}{10.9090}{29.8170}{power}
\wordat{250.406}{283.942}{zpl-Regular-lf-t1}{10.9090}{30.8112}{saving}
\wordat{283.815}{283.942}{zpl-Regular-lf-t1}{10.9090}{13.4599}{for}
\wordat{299.873}{283.942}{zpl-Regular-lf-t1}{10.9090}{23.3597}{fixed}
\glyphat{326.047}{283.942}{NewPXMI}{10.9091}{27} 
\wordat{335.145}{283.942}{zpl-Regular-lf-t1}{10.9090}{23.0603}{from}
\wordat{360.803}{283.942}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{378.390}{283.942}{zpl-Regular-lf-t1}{10.9090}{36.3171}{moving}
\wordat{417.305}{283.942}{zpl-Regular-lf-t1}{10.9090}{30.9288}{binary}
\wordat{450.821}{283.942}{zpl-Regular-lf-t1}{10.9090}{23.0069}{form}
\wordat{476.426}{283.942}{zpl-Regular-lf-t1}{10.9090}{39.4815}{estimate}
\wordat{79.370}{269.851}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{92.433}{269.851}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{96.143}{269.851}{zpl-Regular-lf-t1}{10.9090}{10.9091}{26}
\wordat{107.052}{269.851}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{113.339}{269.851}{zpl-Regular-lf-t1}{10.9090}{44.2532}{Theorem}
\wordat{160.953}{269.851}{zpl-Regular-lf-t1}{10.9090}{13.2860}{B].}
\wordat{177.588}{269.851}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{191.167}{269.851}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{194.800}{269.851}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.3}
\wordat{208.436}{269.851}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{215.422}{269.851}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{234.372}{269.851}{zpl-Regular-lf-t1}{10.9090}{41.3378}{constant}
\wordat{279.070}{269.851}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{290.375}{269.851}{zpl-Regular-lf-t1}{10.9090}{40.3698}{uniform}
\wordat{334.094}{269.851}{zpl-Regular-lf-t1}{10.9090}{13.3972}{up}
\wordat{350.852}{269.851}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{363.793}{269.851}{zpl-Regular-lf-t1}{10.9090}{31.3344}{height}
\glyphat{398.702}{269.851}{NewPXMI}{10.9091}{29} 
\glyphat{408.025}{273.811}{NewPXMI}{7.9701}{22} 
\wordat{417.711}{269.851}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{439.899}{269.851}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{458.849}{269.851}{zpl-Regular-lf-t1}{10.9090}{45.7442}{exponent}
\wordat{507.953}{269.851}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{79.370}{255.760}{zpl-Regular-lf-t1}{10.9090}{38.0618}{explicit.}
\wordat{121.370}{255.760}{zpl-Regular-lf-t1}{10.9090}{43.3855}{Theorem}
\wordat{167.483}{255.760}{zpl-Regular-lf-t1}{10.9090}{8.4436}{D}
\wordat{178.654}{255.760}{zpl-Regular-lf-t1}{10.9090}{36.0328}{reaches}
\wordat{217.414}{255.760}{zpl-Regular-lf-t1}{10.9090}{55.6909}{logarithmic}
\wordat{275.832}{255.760}{zpl-Regular-lf-t1}{10.9090}{38.2364}{lengths.}
\wordat{92.387}{241.669}{zpl-Regular-lf-t1}{10.9090}{31.1844}{Cheng}
\wordat{126.295}{241.669}{zpl-Regular-lf-t1}{10.9090}{3.5710}{[}
\wordat{129.866}{241.669}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{135.321}{241.669}{zpl-Regular-lf-t1}{10.9090}{2.6809}{,}
\wordat{140.726}{241.669}{zpl-Regular-lf-t1}{10.9090}{38.7874}{Sections}
\wordat{182.237}{241.669}{zpl-Regular-lf-t1}{10.9090}{35.7419}{3.1\char21{}3.3]}
\wordat{220.703}{241.669}{zpl-Regular-lf-t1}{10.9090}{35.7312}{already}
\wordat{259.158}{241.669}{zpl-Regular-lf-t1}{10.9090}{34.5515}{obtains}
\wordat{296.433}{241.669}{zpl-Regular-lf-t1}{10.9090}{44.0849}{exponent}
\wordat{343.242}{241.669}{zpl-Regular-lf-t1}{10.9090}{17.2329}{one}
\wordat{363.198}{241.669}{zpl-Regular-lf-t1}{10.9090}{28.6321}{under}
\wordat{394.554}{241.669}{zpl-Regular-lf-t1}{10.9090}{15.0453}{the}
\wordat{412.323}{241.669}{zpl-Regular-lf-t1}{10.9090}{47.6344}{respective}
\wordat{462.682}{241.669}{zpl-Regular-lf-t1}{10.9090}{53.2214}{hypotheses}
\wordat{79.370}{227.578}{zpl-Regular-lf-t1}{10.9090}{28.1075}{there.}
\wordat{111.917}{227.578}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{133.437}{227.578}{zpl-Regular-lf-t1}{10.9090}{58.2402}{refinements}
\wordat{194.582}{227.578}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{211.484}{227.578}{zpl-Regular-lf-t1}{10.9090}{63.1807}{progressions}
\wordat{277.558}{227.578}{zpl-Regular-lf-t1}{10.9090}{21.5312}{here}
\wordat{301.982}{227.578}{zpl-Regular-lf-t1}{10.9090}{38.8008}{concern}
\wordat{343.676}{227.578}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{362.170}{227.578}{zpl-Regular-lf-t1}{10.9090}{24.5912}{error}
\wordat{389.654}{227.578}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{402.273}{227.578}{zpl-Regular-lf-t1}{10.9090}{27.9962}{terms}
\wordat{433.173}{227.578}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{445.847}{227.578}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{464.340}{227.578}{zpl-Regular-lf-t1}{10.9090}{38.8898}{number}
\wordat{506.123}{227.578}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{79.370}{213.486}{zpl-Regular-lf-t1}{10.9090}{29.5818}{terms,}
\wordat{111.336}{213.486}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{128.612}{213.486}{zpl-Regular-lf-t1}{10.9090}{54.5771}{logarithmic}
\wordat{185.488}{213.486}{zpl-Regular-lf-t1}{10.9090}{57.1644}{dependence}
\wordat{244.940}{213.486}{zpl-Regular-lf-t1}{10.9090}{12.0594}{on}
\wordat{259.287}{213.486}{zpl-Regular-lf-t1}{10.9090}{22.3226}{their}
\wordat{283.909}{213.486}{zpl-Regular-lf-t1}{10.9090}{20.7831}{size,}
\wordat{307.065}{213.486}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{327.453}{213.486}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{344.740}{213.486}{zpl-Regular-lf-t1}{10.9090}{21.1573}{joint}
\wordat{368.185}{213.486}{zpl-Regular-lf-t1}{10.9090}{16.9986}{law}
}
\layer{
\wordat{387.471}{213.486}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{398.590}{213.486}{zpl-Regular-lf-t1}{10.9090}{40.3154}{different}
\wordat{441.193}{213.486}{zpl-Regular-lf-t1}{10.9090}{35.5259}{primes.}
\wordat{480.514}{213.486}{zpl-Regular-lf-t1}{10.9090}{35.6114}{Further}
\wordat{79.370}{199.395}{zpl-Regular-lf-t1}{10.9090}{61.2655}{comparisons}
\wordat{143.363}{199.395}{zpl-Regular-lf-t1}{10.9090}{33.5564}{appear}
\wordat{179.646}{199.395}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{191.897}{199.395}{zpl-Regular-lf-t1}{10.9090}{39.4582}{Sections}
\wordat{234.083}{199.395}{zpl-Regular-lf-t1}{10.9090}{10.9091}{11}
\wordat{247.719}{199.395}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{268.916}{199.395}{zpl-Regular-lf-t1}{10.9090}{10.9091}{15}
\wordat{279.825}{199.395}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{174.345}{zpl-Bold-lf-t1}{10.9090}{16.3636}{1.6.}
\wordat{101.188}{174.345}{zpl-Bold-lf-t1}{10.9090}{27.2837}{Proof}
\wordat{131.199}{174.345}{zpl-Bold-lf-t1}{10.9090}{39.3928}{strategy}
\wordat{79.032}{156.269}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{100.708}{156.269}{zpl-Regular-lf-t1}{10.9090}{43.2184}{common}
\wordat{146.975}{156.269}{zpl-Regular-lf-t1}{10.9090}{26.5274}{input}
\wordat{176.551}{156.269}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{187.556}{156.269}{zpl-Regular-lf-t1}{10.9090}{47.1797}{OpenAI\char39{}s}
\wordat{237.785}{156.269}{zpl-Regular-lf-t1}{10.9090}{59.5198}{two-column}
\wordat{300.354}{156.269}{zpl-Regular-lf-t1}{10.9090}{38.3335}{spectral}
\wordat{341.747}{156.269}{zpl-Regular-lf-t1}{10.9090}{31.3344}{height}
\wordat{376.130}{156.269}{zpl-Regular-lf-t1}{10.9090}{49.8391}{inequality}
\wordat{429.018}{156.269}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{432.720}{156.269}{zpl-Regular-lf-t1}{10.9090}{10.9091}{28}
\wordat{443.629}{156.269}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{449.461}{156.269}{zpl-Regular-lf-t1}{10.9090}{10.9091}{29}
\wordat{460.370}{156.269}{zpl-Regular-lf-t1}{10.9090}{6.4872}{].}
\wordat{471.764}{156.269}{zpl-Regular-lf-t1}{10.9090}{35.5294}{Section}
\wordat{510.343}{156.269}{zpl-Regular-lf-t1}{10.9090}{5.5637}{2}
\wordat{79.370}{142.178}{zpl-Regular-lf-t1}{10.9090}{35.0555}{records}
\wordat{117.013}{142.178}{zpl-Regular-lf-t1}{10.9090}{14.9994}{the}
\wordat{134.599}{142.178}{zpl-Regular-lf-t1}{10.9090}{33.2808}{precise}
\wordat{170.478}{142.178}{zpl-Regular-lf-t1}{10.9090}{67.5238}{specialization.}
\wordat{241.893}{142.178}{zpl-Regular-lf-t1}{10.9090}{15.1063}{We}
\wordat{259.598}{142.178}{zpl-Regular-lf-t1}{10.9090}{26.9732}{apply}
\wordat{289.169}{142.178}{zpl-Regular-lf-t1}{10.9090}{6.5963}{it}
\wordat{298.363}{142.178}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{310.283}{142.178}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{318.227}{142.178}{zpl-Regular-lf-t1}{10.9090}{39.4281}{splitting}
\wordat{360.252}{142.178}{zpl-Regular-lf-t1}{10.9090}{23.9049}{field,}
\wordat{386.777}{142.178}{zpl-Regular-lf-t1}{10.9090}{48.2160}{separately}
\wordat{437.591}{142.178}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\wordat{449.393}{142.178}{zpl-Regular-lf-t1}{10.9090}{21.4353}{each}
\wordat{473.426}{142.178}{zpl-Regular-lf-t1}{10.9090}{42.4750}{algebraic}
\wordat{79.370}{128.087}{zpl-Regular-lf-t1}{10.9090}{22.7887}{root.}
\wordat{108.090}{128.087}{zpl-Regular-lf-t1}{10.9090}{15.1331}{An}
\wordat{126.616}{128.087}{zpl-Regular-lf-t1}{10.9090}{38.0553}{integral}
\wordat{168.066}{128.087}{zpl-Regular-lf-t1}{10.9090}{32.3915}{matrix}
\wordat{203.851}{128.087}{zpl-Regular-lf-t1}{10.9090}{34.0161}{chosen}
\wordat{241.250}{128.087}{zpl-Regular-lf-t1}{10.9090}{14.0204}{for}
\wordat{258.664}{128.087}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{277.647}{128.087}{zpl-Regular-lf-t1}{10.9090}{38.0441}{interval}
\wordat{319.085}{128.087}{zpl-Regular-lf-t1}{10.9090}{36.9314}{bounds}
\wordat{359.410}{128.087}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{378.393}{128.087}{zpl-Regular-lf-t1}{10.9090}{19.2057}{cost}
\wordat{400.982}{128.087}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{414.156}{128.087}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{429.590}{128.087}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{448.584}{128.087}{zpl-Regular-lf-t1}{10.9090}{24.0238}{rows}
\glyphat{476.003}{128.087}{pxsys}{10.9091}{185} 
\wordat{479.778}{128.087}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{485.559}{128.087}{NewPXMI}{10.9091}{150} 
\glyphat{490.545}{128.087}{NewPXMI}{10.9091}{61} 
\glyphat{497.156}{128.087}{pxsys}{10.9091}{186} 
\wordat{504.318}{128.087}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{79.370}{113.996}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{94.566}{113.996}{pxsys}{10.9091}{185} 
\wordat{98.341}{113.996}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{103.795}{123.597}{pxsys}{10.9091}{112} 
\glyphat{112.086}{113.996}{NewPXMI}{10.9091}{29} 
\glyphat{121.250}{113.996}{pxsys}{10.9091}{186} 
\wordat{125.025}{113.996}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{132.258}{113.996}{zpl-Regular-lf-t1}{10.9090}{49.3050}{Injectivity}
\wordat{184.456}{113.996}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{197.074}{113.996}{zpl-Regular-lf-t1}{10.9090}{44.2532}{Theorem}
\wordat{244.220}{113.996}{zpl-Regular-lf-t1}{10.9090}{8.6570}{A}
\wordat{255.782}{113.996}{zpl-Regular-lf-t1}{10.9090}{37.9217}{permits}
\wordat{296.608}{113.996}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{317.382}{113.996}{zpl-Regular-lf-t1}{10.9090}{23.0557}{local}
\wordat{343.342}{113.996}{zpl-Regular-lf-t1}{10.9090}{31.0006}{choice}
\wordat{377.236}{113.996}{zpl-Regular-lf-t1}{10.9090}{16.4127}{per}
\wordat{396.542}{113.996}{zpl-Regular-lf-t1}{10.9090}{20.0180}{root}
\wordat{419.453}{113.996}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{441.195}{113.996}{zpl-Regular-lf-t1}{10.9090}{28.5415}{place.}
\wordat{474.188}{113.996}{zpl-Regular-lf-t1}{10.9090}{11.8394}{At}
\wordat{488.932}{113.996}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{497.388}{113.996}{zpl-Regular-lf-t1}{10.9090}{18.5158}{bad}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(364.680,643.262){\rule{9.382bp}{0.638bp}}
\put(484.463,448.545){\rule{8.880bp}{0.638bp}}
\put(297.578,420.363){\rule{9.382bp}{0.638bp}}
\put(111.868,123.598){\rule{9.382bp}{0.638bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(494.018,576.634){\hyperlink{sheet27}{\linkarea{\rule{21.466bp}{13.044bp}}}}
\put(77.828,562.543){\hyperlink{sheet28}{\linkarea{\rule{21.256bp}{13.044bp}}}}
\put(121.183,562.543){\hyperlink{sheet28}{\linkarea{\rule{21.256bp}{13.044bp}}}}
\put(393.568,494.077){\hyperlink{sheet48}{\linkarea{\rule{7.447bp}{9.602bp}}}}
\put(119.915,479.986){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.869bp}}}}
\put(425.877,480.166){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.689bp}}}}
\put(123.136,451.804){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.601bp}}}}
\put(346.071,435.580){\hyperlink{sheet1}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(228.599,420.780){\hyperlink{sheet3}{\linkarea{\rule{9.882bp}{13.043bp}}}}
\put(125.084,392.598){\hyperlink{sheet2}{\linkarea{\rule{8.791bp}{13.043bp}}}}
\put(163.964,395.439){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.602bp}}}}
\put(406.031,395.439){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.869bp}}}}
\put(141.521,367.437){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.689bp}}}}
\put(284.421,353.166){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.602bp}}}}
\put(137.192,339.075){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.602bp}}}}
\put(268.547,324.984){\hyperlink{sheet50}{\linkarea{\rule{12.901bp}{9.602bp}}}}
\put(462.906,310.893){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.602bp}}}}
\put(128.215,279.869){\hyperlink{sheet41}{\linkarea{\rule{10.310bp}{13.044bp}}}}
\put(95.146,268.620){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.602bp}}}}
\put(193.804,266.487){\hyperlink{sheet2}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(166.486,251.687){\hyperlink{sheet3}{\linkarea{\rule{10.437bp}{13.043bp}}}}
\put(128.870,240.618){\hyperlink{sheet48}{\linkarea{\rule{7.447bp}{9.421bp}}}}
\put(233.086,195.323){\hyperlink{sheet27}{\linkarea{\rule{12.902bp}{13.043bp}}}}
\put(267.919,195.323){\hyperlink{sheet38}{\linkarea{\rule{12.902bp}{13.043bp}}}}
\put(431.724,155.038){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.602bp}}}}
\put(448.464,155.038){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.602bp}}}}
\put(509.346,152.197){\hyperlink{sheet5}{\linkarea{\rule{7.556bp}{13.043bp}}}}
\put(243.226,109.923){\hyperlink{sheet1}{\linkarea{\rule{10.649bp}{15.947bp}}}}
}}
\finishsheet
\startsheet{5}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{511.425}{780.751}{zpl-Regular-lf-t1}{8.9660}{4.4832}{5}
\wordat{79.043}{751.561}{zpl-Regular-lf-t1}{10.9090}{29.2450}{prime}
\wordat{111.015}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.5200}{a}
\wordat{119.251}{751.561}{zpl-Regular-lf-t1}{10.9090}{43.3431}{resultant}
\wordat{165.321}{751.561}{zpl-Regular-lf-t1}{10.9090}{22.5437}{pays}
\wordat{190.580}{751.561}{zpl-Regular-lf-t1}{10.9090}{13.8994}{for}
\wordat{207.206}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.4781}{the}
\wordat{225.411}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.6024}{loss}
\wordat{246.730}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.6379}{in}
\wordat{259.095}{751.561}{zpl-Regular-lf-t1}{10.9090}{29.5872}{lifting}
\wordat{291.409}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.4781}{the}
\wordat{309.603}{751.561}{zpl-Regular-lf-t1}{10.9090}{22.6209}{root.}
\wordat{336.154}{751.561}{zpl-Regular-lf-t1}{10.9090}{35.2507}{Section}
\wordat{374.131}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.5200}{3}
\wordat{382.378}{751.561}{zpl-Regular-lf-t1}{10.9090}{32.5128}{proves}
\wordat{417.618}{751.561}{zpl-Regular-lf-t1}{10.9090}{43.9061}{Theorem}
\wordat{464.251}{751.561}{zpl-Regular-lf-t1}{10.9090}{8.5891}{A}
\wordat{475.556}{751.561}{zpl-Regular-lf-t1}{10.9090}{40.5720}{together}
\wordat{78.912}{737.470}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\wordat{103.981}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{122.003}{737.470}{zpl-Regular-lf-t1}{10.9090}{57.1746}{good-prime}
\wordat{181.905}{737.470}{zpl-Regular-lf-t1}{10.9090}{40.2873}{estimate}
\glyphat{173.434}{727.329}{txexs}{11.4873}{213} 
\glyphat{188.630}{724.253}{pxsys}{7.9701}{48} 
\glyphat{172.364}{702.218}{NewPXMI}{7.9701}{61} 
\glyphat{177.194}{702.218}{pxsys}{7.9701}{20} 
\glyphat{183.163}{702.218}{NewPXMI}{7.9701}{29} 
\glyphat{214.500}{727.329}{txexs}{11.4873}{213} 
\glyphat{209.660}{702.007}{NewPXMI}{7.9701}{63} 
\wordat{216.769}{702.007}{zpl-Regular-lf-t1}{7.9700}{18.0045}{good}
\glyphat{196.423}{691.277}{NewPXMI}{7.9701}{63} 
\wordat{200.807}{694.170}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{204.344}{691.277}{pxsys}{7.9701}{21} 
\glyphat{210.314}{691.277}{NewPXMI}{7.9701}{29} 
\glyphat{217.248}{691.277}{NewPXMI}{7.9701}{150} 
\glyphat{222.364}{691.277}{NewPXMI}{7.9701}{63} 
\wordat{226.749}{694.170}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{230.286}{691.277}{pxsys}{7.9701}{106} 
\glyphat{232.757}{691.277}{NewPXMI}{7.9701}{27} 
\glyphat{237.507}{691.277}{pxsys}{7.9701}{185} 
\glyphat{240.424}{691.277}{NewPXMI}{7.9701}{61} 
\glyphat{245.254}{691.277}{pxsys}{7.9701}{186} 
\glyphat{248.011}{715.569}{pxsys}{10.9091}{185} 
\glyphat{251.895}{715.569}{NewPXMI}{10.9091}{69} 
\glyphat{257.916}{713.933}{NewPXMI}{7.9701}{63} 
\glyphat{262.797}{715.569}{pxsys}{10.9091}{185} 
\glyphat{266.790}{715.569}{NewPXMI}{10.9091}{27} 
\glyphat{273.292}{715.569}{pxsys}{10.9091}{185} 
\glyphat{277.284}{715.569}{NewPXMI}{10.9091}{61} 
\glyphat{283.895}{715.569}{pxsys}{10.9091}{186} 
\glyphat{287.670}{715.569}{pxsys}{10.9091}{186} 
\glyphat{293.866}{715.569}{pxsys}{10.9091}{0} 
\wordat{303.586}{715.569}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{309.041}{715.569}{pxsys}{10.9091}{186} 
\wordat{314.637}{715.569}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{331.982}{715.569}{NewPXMI}{10.9091}{63} 
\glyphat{341.015}{715.569}{pxsys}{10.9091}{28} 
\glyphat{351.951}{713.852}{NewPXMI}{7.9701}{51} 
\glyphat{359.704}{725.723}{pxsys}{10.9091}{112} 
\glyphat{367.995}{715.569}{NewPXMI}{10.9091}{29} 
\wordat{378.980}{715.569}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{394.177}{715.569}{pxsys}{10.9091}{185} 
\wordat{397.951}{715.569}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{403.624}{715.569}{NewPXMI}{10.9091}{23} 
\glyphat{410.726}{715.569}{NewPXMI}{10.9091}{29} 
\glyphat{419.890}{715.569}{pxsys}{10.9091}{186} 
\wordat{496.090}{715.569}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(1.9)}
\wordat{79.370}{673.289}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{96.306}{673.289}{zpl-Regular-lf-t1}{10.9090}{43.5188}{arbitrary}
\wordat{142.751}{673.289}{zpl-Regular-lf-t1}{10.9090}{36.5531}{content}
\wordat{182.231}{673.289}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{204.213}{673.289}{NewPXMI}{10.9091}{23} 
\glyphat{214.402}{673.289}{pxsys}{10.9091}{21} 
\wordat{225.660}{673.289}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{246.377}{673.289}{pxsys}{10.9091}{185} 
\wordat{250.151}{673.289}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{255.933}{673.289}{NewPXMI}{10.9091}{150} 
\wordat{260.700}{673.289}{zpl-Regular-lf-t1}{10.9090}{9.9055}{ht}
\glyphat{270.606}{673.289}{pxsys}{10.9091}{185} 
\glyphat{274.598}{673.289}{NewPXMI}{10.9091}{27} 
\glyphat{281.100}{673.289}{pxsys}{10.9091}{186} 
\glyphat{284.875}{673.289}{pxsys}{10.9091}{186} 
\wordat{288.646}{673.289}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{295.957}{673.289}{zpl-Regular-lf-t1}{10.9090}{35.5294}{Section}
\wordat{334.413}{673.289}{zpl-Regular-lf-t1}{10.9090}{5.5636}{4}
\wordat{342.903}{673.289}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\wordat{371.155}{673.289}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{379.645}{673.289}{zpl-Regular-lf-t1}{10.9090}{36.3083}{smaller}
\wordat{418.880}{673.289}{zpl-Regular-lf-t1}{10.9090}{36.0413}{explicit}
\wordat{457.847}{673.289}{zpl-Regular-lf-t1}{10.9090}{41.3379}{constant}
\wordat{502.112}{673.289}{zpl-Regular-lf-t1}{10.9090}{14.0093}{for}
\wordat{79.043}{659.198}{zpl-Regular-lf-t1}{10.9090}{64.6691}{progressions.}
\wordat{92.387}{645.107}{zpl-Regular-lf-t1}{10.9090}{8.4873}{A}
\wordat{103.602}{645.107}{zpl-Regular-lf-t1}{10.9090}{32.3018}{square}
}
\layer{
\wordat{138.631}{645.107}{zpl-Regular-lf-t1}{10.9090}{34.0691}{divisor}
\wordat{175.427}{645.107}{zpl-Regular-lf-t1}{10.9090}{28.2109}{larger}
\wordat{206.365}{645.107}{zpl-Regular-lf-t1}{10.9090}{21.8727}{than}
\glyphat{231.183}{645.107}{NewPXMI}{10.9091}{29} 
\wordat{243.063}{645.107}{zpl-Regular-lf-t1}{10.9090}{16.6473}{can}
\wordat{262.438}{645.107}{zpl-Regular-lf-t1}{10.9090}{22.3746}{have}
\wordat{287.540}{645.107}{zpl-Regular-lf-t1}{10.9090}{11.8037}{all}
\wordat{302.071}{645.107}{zpl-Regular-lf-t1}{10.9090}{11.3564}{its}
\wordat{316.154}{645.107}{zpl-Regular-lf-t1}{10.9090}{28.8982}{prime}
\wordat{347.780}{645.107}{zpl-Regular-lf-t1}{10.9090}{32.1600}{factors}
\wordat{382.667}{645.107}{zpl-Regular-lf-t1}{10.9090}{29.2146}{below}
\glyphat{414.606}{654.708}{pxsys}{10.9091}{112} 
\glyphat{422.897}{645.107}{NewPXMI}{10.9091}{29} 
\wordat{432.061}{645.107}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{438.726}{645.107}{zpl-Regular-lf-t1}{10.9090}{34.6801}{Pairing}
\wordat{476.133}{645.107}{zpl-Regular-lf-t1}{10.9090}{27.4582}{terms}
\wordat{506.319}{645.107}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{79.370}{631.016}{zpl-Regular-lf-t1}{10.9090}{15.3099}{the}
\wordat{97.399}{631.016}{zpl-Regular-lf-t1}{10.9090}{23.8930}{sieve}
\wordat{124.011}{631.016}{zpl-Regular-lf-t1}{10.9090}{29.8444}{across}
\wordat{156.564}{631.016}{zpl-Regular-lf-t1}{10.9090}{15.3098}{the}
\wordat{174.592}{631.016}{zpl-Regular-lf-t1}{10.9090}{50.2866}{truncation}
\wordat{227.598}{631.016}{zpl-Regular-lf-t1}{10.9090}{25.6183}{point}
\wordat{255.936}{631.016}{zpl-Regular-lf-t1}{10.9090}{38.5040}{(Section}
\wordat{297.159}{631.016}{zpl-Regular-lf-t1}{10.9090}{5.4600}{5}
\wordat{302.619}{631.016}{zpl-Regular-lf-t1}{10.9090}{3.6364}{)}
\wordat{308.963}{631.016}{zpl-Regular-lf-t1}{10.9090}{37.5103}{reduces}
\wordat{349.192}{631.016}{zpl-Regular-lf-t1}{10.9090}{15.3098}{the}
\wordat{367.221}{631.016}{zpl-Regular-lf-t1}{10.9090}{24.1332}{error}
\wordat{394.074}{631.016}{zpl-Regular-lf-t1}{10.9090}{9.4131}{to}
\wordat{406.195}{631.016}{zpl-Regular-lf-t1}{10.9090}{43.1341}{products}
\glyphat{452.160}{631.016}{NewPXMI}{10.9091}{49} 
\glyphat{460.789}{631.016}{pxsys}{10.9091}{20} 
\glyphat{471.770}{640.617}{pxsys}{10.9091}{112} 
\glyphat{480.061}{631.016}{NewPXMI}{10.9091}{29} 
\glyphat{492.486}{631.016}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{503.166}{631.016}{NewPXMI}{10.9091}{49} 
\glyphat{509.090}{631.016}{NewPXMI}{10.9091}{63} 
\wordat{515.085}{631.016}{zpl-Regular-lf-t1}{10.9090}{2.7300}{.}
\wordat{79.370}{616.925}{zpl-Regular-lf-t1}{10.9090}{15.2072}{On}
\wordat{97.301}{616.925}{zpl-Regular-lf-t1}{10.9090}{5.5582}{a}
\wordat{105.582}{616.925}{zpl-Regular-lf-t1}{10.9090}{23.1554}{class}
\glyphat{131.684}{616.925}{NewPXMI}{10.9091}{61} 
\glyphat{141.328}{616.925}{pxmiaX}{10.9091}{61} 
\glyphat{151.877}{616.925}{NewPXMI}{10.9091}{65} 
\glyphat{159.186}{616.925}{pxsys}{10.9091}{184} 
\glyphat{169.015}{616.925}{NewPXMI}{10.9091}{49} 
\wordat{174.613}{620.885}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{179.205}{616.925}{NewPXMI}{10.9091}{67} 
\wordat{186.217}{616.925}{zpl-Regular-lf-t1}{10.9090}{15.5851}{the}
\wordat{204.526}{616.925}{zpl-Regular-lf-t1}{10.9090}{35.1055}{sample}
\wordat{242.355}{616.925}{zpl-Regular-lf-t1}{10.9090}{31.4704}{length}
\wordat{276.549}{616.925}{zpl-Regular-lf-t1}{10.9090}{7.9482}{is}
\wordat{287.220}{616.925}{zpl-Regular-lf-t1}{10.9090}{9.1821}{at}
\wordat{299.137}{616.925}{zpl-Regular-lf-t1}{10.9090}{24.0558}{most}
\glyphat{325.916}{616.925}{pxsys}{10.9091}{100} 
\glyphat{331.043}{616.925}{NewPXMI}{10.9091}{29} 
\glyphat{340.207}{616.925}{pxsys}{10.9091}{157} 
\glyphat{345.596}{616.925}{NewPXMI}{10.9091}{49} 
\wordat{351.192}{620.885}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{355.676}{616.925}{pxsys}{10.9091}{101} 
\glyphat{363.618}{616.925}{pxsys}{10.9091}{20} 
\glyphat{374.931}{616.925}{NewPXMI}{10.9091}{63} 
\wordat{380.925}{620.885}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{385.408}{616.925}{zpl-Regular-lf-t1}{10.9090}{2.7791}{,}
\wordat{390.911}{616.925}{zpl-Regular-lf-t1}{10.9090}{10.7829}{so}
\wordat{404.421}{616.925}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{408.054}{616.925}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.9}
\wordat{421.690}{616.925}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{428.048}{616.925}{zpl-Regular-lf-t1}{10.9090}{35.4279}{applies}
\wordat{466.199}{616.925}{zpl-Regular-lf-t1}{10.9090}{29.6140}{again.}
\wordat{499.760}{616.925}{zpl-Regular-lf-t1}{10.9090}{16.3633}{For}
\wordat{79.370}{602.834}{zpl-Regular-lf-t1}{10.9090}{39.1928}{unequal}
\wordat{121.293}{602.834}{zpl-Regular-lf-t1}{10.9090}{34.8164}{powers}
\wordat{158.839}{602.834}{zpl-Regular-lf-t1}{10.9090}{13.7901}{we}
\wordat{175.359}{602.834}{zpl-Regular-lf-t1}{10.9090}{39.7020}{truncate}
\wordat{217.802}{602.834}{zpl-Regular-lf-t1}{10.9090}{11.6777}{by}
\wordat{232.220}{602.834}{zpl-Regular-lf-t1}{10.9090}{15.1875}{the}
\wordat{250.137}{602.834}{zpl-Regular-lf-t1}{10.9090}{28.8584}{actual}
\wordat{281.726}{602.834}{zpl-Regular-lf-t1}{10.9090}{45.6166}{modulus,}
\wordat{330.083}{602.834}{zpl-Regular-lf-t1}{10.9090}{10.0095}{as}
\wordat{342.822}{602.834}{zpl-Regular-lf-t1}{10.9090}{9.4570}{in}
\wordat{355.009}{602.834}{zpl-Regular-lf-t1}{10.9090}{34.5889}{Section}
\wordat{392.339}{602.834}{zpl-Regular-lf-t1}{10.9090}{5.4164}{6}
\wordat{397.755}{602.834}{zpl-Regular-lf-t1}{10.9090}{2.7082}{.}
\wordat{404.417}{602.834}{zpl-Regular-lf-t1}{10.9090}{15.9458}{For}
\wordat{423.093}{602.834}{zpl-Regular-lf-t1}{10.9090}{15.1875}{the}
\wordat{441.010}{602.834}{zpl-Regular-lf-t1}{10.9090}{44.7175}{unsigned}
\wordat{488.468}{602.834}{zpl-Regular-lf-t1}{10.9090}{15.2525}{tail}
\wordat{506.451}{602.834}{zpl-Regular-lf-t1}{10.9090}{9.4570}{in}
\wordat{79.370}{588.743}{zpl-Regular-lf-t1}{10.9090}{34.6934}{Section}
\wordat{116.791}{588.743}{zpl-Regular-lf-t1}{10.9090}{5.4327}{8}
\wordat{122.223}{588.743}{zpl-Regular-lf-t1}{10.9090}{2.7164}{,}
\glyphat{127.992}{588.743}{NewPXMI}{10.9091}{63} 
\wordat{136.719}{588.743}{zpl-Regular-lf-t1}{10.9090}{16.5807}{can}
\wordat{156.027}{588.743}{zpl-Regular-lf-t1}{10.9090}{36.2037}{already}
\wordat{194.958}{588.743}{zpl-Regular-lf-t1}{10.9090}{30.9448}{divide}
\glyphat{228.735}{588.743}{NewPXMI}{10.9091}{49} 
\wordat{234.332}{588.743}{zpl-Regular-lf-t1}{10.9090}{2.7164}{.}
\wordat{240.982}{588.743}{zpl-Regular-lf-t1}{10.9090}{15.3638}{We}
}
\layer{
\wordat{259.073}{588.743}{zpl-Regular-lf-t1}{10.9090}{35.6605}{remove}
\wordat{297.460}{588.743}{zpl-Regular-lf-t1}{10.9090}{15.2334}{the}
\wordat{315.421}{588.743}{zpl-Regular-lf-t1}{10.9090}{27.4245}{factor}
\glyphat{345.675}{588.743}{NewPXMI}{10.9091}{49} 
\wordat{351.272}{592.703}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{358.481}{588.743}{zpl-Regular-lf-t1}{10.9090}{23.4368}{from}
\wordat{384.645}{588.743}{zpl-Regular-lf-t1}{10.9090}{15.2334}{the}
\wordat{402.606}{588.743}{zpl-Regular-lf-t1}{10.9090}{55.0010}{polynomial}
\wordat{460.334}{588.743}{zpl-Regular-lf-t1}{10.9090}{12.2563}{on}
\wordat{475.317}{588.743}{zpl-Regular-lf-t1}{10.9090}{15.2334}{the}
\wordat{493.278}{588.743}{zpl-Regular-lf-t1}{10.9090}{22.6328}{class}
\wordat{79.370}{574.651}{zpl-Regular-lf-t1}{10.9090}{30.7017}{before}
\wordat{112.798}{574.651}{zpl-Regular-lf-t1}{10.9090}{51.4724}{estimating}
\wordat{166.997}{574.651}{zpl-Regular-lf-t1}{10.9090}{34.6696}{further}
\wordat{204.394}{574.651}{zpl-Regular-lf-t1}{10.9090}{54.7754}{divisibility.}
\wordat{263.115}{574.651}{zpl-Regular-lf-t1}{10.9090}{35.3901}{Section}
\wordat{301.231}{574.651}{zpl-Regular-lf-t1}{10.9090}{5.5418}{9}
\wordat{309.511}{574.651}{zpl-Regular-lf-t1}{10.9090}{28.0306}{keeps}
\wordat{340.268}{574.651}{zpl-Regular-lf-t1}{10.9090}{15.5393}{the}
\wordat{358.534}{574.651}{zpl-Regular-lf-t1}{10.9090}{22.9653}{local}
\wordat{384.226}{574.651}{zpl-Regular-lf-t1}{10.9090}{21.4690}{data}
\wordat{408.421}{574.651}{zpl-Regular-lf-t1}{10.9090}{35.4566}{instead}
\wordat{446.604}{574.651}{zpl-Regular-lf-t1}{10.9090}{9.7425}{of}
\wordat{459.073}{574.651}{zpl-Regular-lf-t1}{10.9090}{32.9073}{testing}
\wordat{494.718}{574.651}{zpl-Regular-lf-t1}{10.9090}{21.6131}{only}
\wordat{79.370}{560.560}{zpl-Regular-lf-t1}{10.9090}{74.2473}{squarefreeness.}
\wordat{92.387}{546.469}{zpl-Regular-lf-t1}{10.9090}{38.6690}{Sections}
\wordat{133.772}{546.469}{zpl-Regular-lf-t1}{10.9090}{10.6909}{10}
\wordat{144.462}{546.469}{zpl-Regular-lf-t1}{10.9090}{5.3455}{\char21{}}
\wordat{149.808}{546.469}{zpl-Regular-lf-t1}{10.9090}{10.6909}{14}
\wordat{163.214}{546.469}{zpl-Regular-lf-t1}{10.9090}{32.6073}{exploit}
\wordat{198.526}{546.469}{zpl-Regular-lf-t1}{10.9090}{14.9994}{the}
\wordat{216.231}{546.469}{zpl-Regular-lf-t1}{10.9090}{57.1644}{dependence}
\wordat{276.110}{546.469}{zpl-Regular-lf-t1}{10.9090}{12.0594}{on}
\wordat{290.885}{546.469}{zpl-Regular-lf-t1}{10.9090}{30.1056}{height}
\wordat{323.706}{546.469}{zpl-Regular-lf-t1}{10.9090}{13.4492}{for}
\wordat{339.871}{546.469}{zpl-Regular-lf-t1}{10.9090}{47.2431}{translated}
\wordat{389.830}{546.469}{zpl-Regular-lf-t1}{10.9090}{41.0851}{intervals}
\wordat{433.620}{546.469}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{454.435}{546.469}{zpl-Regular-lf-t1}{10.9090}{63.3757}{progressions.}
\wordat{79.370}{532.378}{zpl-Regular-lf-t1}{10.9090}{38.9058}{Sections}
\wordat{120.997}{532.378}{zpl-Regular-lf-t1}{10.9090}{10.7564}{15}
\wordat{134.475}{532.378}{zpl-Regular-lf-t1}{10.9090}{18.2105}{and}
\wordat{155.407}{532.378}{zpl-Regular-lf-t1}{10.9090}{10.7564}{16}
\wordat{168.885}{532.378}{zpl-Regular-lf-t1}{10.9090}{27.1384}{apply}
\wordat{198.744}{532.378}{zpl-Regular-lf-t1}{10.9090}{15.0804}{the}
\wordat{216.546}{532.378}{zpl-Regular-lf-t1}{10.9090}{68.1416}{short-segment}
\wordat{287.409}{532.378}{zpl-Regular-lf-t1}{10.9090}{44.2840}{estimates}
\wordat{334.414}{532.378}{zpl-Regular-lf-t1}{10.9090}{9.2720}{to}
\wordat{346.397}{532.378}{zpl-Regular-lf-t1}{10.9090}{41.6272}{repeated}
\wordat{390.746}{532.378}{zpl-Regular-lf-t1}{10.9090}{39.2500}{patterns}
\wordat{432.706}{532.378}{zpl-Regular-lf-t1}{10.9090}{18.2105}{and}
\wordat{453.638}{532.378}{zpl-Regular-lf-t1}{10.9090}{26.1702}{equal}
\wordat{482.530}{532.378}{zpl-Regular-lf-t1}{10.9090}{33.5921}{divisor}
\wordat{79.370}{518.287}{zpl-Regular-lf-t1}{10.9090}{34.4632}{counts.}
\wordat{117.763}{518.287}{zpl-Regular-lf-t1}{10.9090}{23.7715}{Only}
\wordat{144.259}{518.287}{zpl-Regular-lf-t1}{10.9090}{48.4005}{Appendix}
\wordat{195.373}{518.287}{zpl-Regular-lf-t1}{10.9090}{6.6321}{B}
\wordat{204.718}{518.287}{zpl-Regular-lf-t1}{10.9090}{20.9493}{uses}
\wordat{228.392}{518.287}{zpl-Regular-lf-t1}{10.9090}{15.2181}{the}
\wordat{246.324}{518.287}{zpl-Regular-lf-t1}{10.9090}{60.7747}{higher-order}
\wordat{309.812}{518.287}{zpl-Regular-lf-t1}{10.9090}{37.3939}{spectral}
\wordat{349.920}{518.287}{zpl-Regular-lf-t1}{10.9090}{48.6175}{inequality}
\wordat{401.262}{518.287}{zpl-Regular-lf-t1}{10.9090}{9.5411}{of}
\wordat{413.517}{518.287}{zpl-Regular-lf-t1}{10.9090}{3.6146}{[}
\wordat{417.130}{518.287}{zpl-Regular-lf-t1}{10.9090}{10.9091}{27}
\wordat{428.039}{518.287}{zpl-Regular-lf-t1}{10.9090}{6.3282}{].}
\wordat{438.297}{518.287}{zpl-Regular-lf-t1}{10.9090}{30.5013}{Under}
\wordat{471.522}{518.287}{zpl-Regular-lf-t1}{10.9090}{17.7797}{this}
\wordat{492.016}{518.287}{zpl-Regular-lf-t1}{10.9090}{23.8909}{extra}
\wordat{79.370}{504.196}{zpl-Regular-lf-t1}{10.9090}{52.3103}{hypothesis}
\wordat{134.418}{504.196}{zpl-Regular-lf-t1}{10.9090}{46.4834}{Corollary}
\wordat{183.640}{504.196}{zpl-Regular-lf-t1}{10.9090}{14.9067}{B.4}
\wordat{201.274}{504.196}{zpl-Regular-lf-t1}{10.9090}{24.9284}{gives}
\wordat{228.930}{504.196}{zpl-Regular-lf-t1}{10.9090}{15.3557}{the}
\wordat{247.024}{504.196}{zpl-Regular-lf-t1}{10.9090}{45.0267}{exponent}
\wordat{294.785}{504.196}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{300.240}{504.196}{pxsys}{10.9091}{157} 
\glyphat{306.065}{504.196}{NewPXMI}{10.9091}{58} 
\glyphat{313.941}{504.196}{pxsys}{10.9091}{184} 
\glyphat{323.989}{504.196}{NewPXMI_gnu}{10.9091}{17} 
\wordat{332.226}{504.196}{zpl-Regular-lf-t1}{10.9090}{27.1299}{when}
\wordat{362.094}{504.196}{zpl-Regular-lf-t1}{10.9090}{11.8509}{all}
\wordat{376.683}{504.196}{zpl-Regular-lf-t1}{10.9090}{51.1931}{thresholds}
\wordat{430.614}{504.196}{zpl-Regular-lf-t1}{10.9090}{15.0491}{are}
\wordat{448.402}{504.196}{zpl-Regular-lf-t1}{10.9090}{9.0470}{at}
\wordat{460.187}{504.196}{zpl-Regular-lf-t1}{10.9090}{21.9603}{least}
\glyphat{485.426}{504.196}{NewPXMI}{10.9091}{58} 
\wordat{490.869}{504.196}{zpl-Regular-lf-t1}{10.9090}{2.7382}{.}
\wordat{497.572}{504.196}{zpl-Regular-lf-t1}{10.9090}{18.3348}{The}
\wordat{79.370}{490.105}{zpl-Regular-lf-t1}{10.9090}{24.3894}{main}
\wordat{106.484}{490.105}{zpl-Regular-lf-t1}{10.9090}{44.6383}{theorems}
\wordat{153.846}{490.105}{zpl-Regular-lf-t1}{10.9090}{16.2812}{use}
\wordat{172.841}{490.105}{zpl-Regular-lf-t1}{10.9090}{34.0544}{neither}
\wordat{209.609}{490.105}{zpl-Regular-lf-t1}{10.9090}{18.9083}{that}
\wordat{231.242}{490.105}{zpl-Regular-lf-t1}{10.9090}{49.1789}{additional}
\wordat{283.145}{490.105}{zpl-Regular-lf-t1}{10.9090}{25.7624}{input}
\wordat{311.621}{490.105}{zpl-Regular-lf-t1}{10.9090}{16.4651}{nor}
\glyphat{331.249}{490.105}{NewPXMI}{10.9091}{48} 
\glyphat{336.747}{490.105}{NewPXMI}{10.9091}{49} 
}
\layer{
\glyphat{342.671}{490.105}{NewPXMI}{10.9091}{50} 
\wordat{347.656}{490.105}{zpl-Regular-lf-t1}{10.9090}{2.7027}{.}
\wordat{354.294}{490.105}{zpl-Regular-lf-t1}{10.9090}{48.2059}{Appendix}
\wordat{405.224}{490.105}{zpl-Regular-lf-t1}{10.9090}{7.6649}{C}
\wordat{415.613}{490.105}{zpl-Regular-lf-t1}{10.9090}{40.5085}{specifies}
\wordat{458.836}{490.105}{zpl-Regular-lf-t1}{10.9090}{15.1569}{the}
\wordat{476.717}{490.105}{zpl-Regular-lf-t1}{10.9090}{26.9625}{scope}
\wordat{506.404}{490.105}{zpl-Regular-lf-t1}{10.9090}{9.5028}{of}
\wordat{79.370}{476.014}{zpl-Regular-lf-t1}{10.9090}{32.1055}{formal}
\wordat{114.203}{476.014}{zpl-Regular-lf-t1}{10.9090}{57.0982}{verification.}
\wordat{79.370}{454.701}{zpl-Regular-lf-t1}{9.9630}{27.6064}{Result}
\wordat{199.350}{454.701}{zpl-Regular-lf-t1}{9.9630}{23.1033}{Main}
\wordat{224.944}{454.701}{zpl-Regular-lf-t1}{9.9630}{36.7919}{estimate}
\wordat{264.226}{454.701}{zpl-Regular-lf-t1}{9.9630}{16.8667}{and}
\wordat{283.583}{454.701}{zpl-Regular-lf-t1}{9.9630}{18.0821}{step}
\wordat{471.637}{454.701}{zpl-Regular-lf-t1}{9.9630}{24.1494}{Proof}
\wordat{79.370}{435.179}{zpl-Regular-lf-t1}{9.9630}{39.6213}{Theorem}
\wordat{121.482}{435.179}{zpl-Regular-lf-t1}{9.9630}{7.7509}{A}
\wordat{199.350}{435.179}{zpl-Regular-lf-t1}{9.9630}{35.3274}{Spectral}
\wordat{237.168}{435.179}{zpl-Regular-lf-t1}{9.9630}{23.7409}{input}
\wordat{263.399}{435.179}{zpl-Regular-lf-t1}{9.9630}{12.4532}{2.2}
\wordat{278.343}{435.179}{zpl-Regular-lf-t1}{9.9630}{16.8667}{and}
\wordat{297.700}{435.179}{zpl-Regular-lf-t1}{9.9630}{13.9676}{the}
\wordat{314.159}{435.179}{zpl-Regular-lf-t1}{9.9630}{39.1132}{resultant}
\wordat{471.637}{435.179}{zpl-Regular-lf-t1}{9.9630}{31.8106}{Section}
\wordat{505.939}{435.179}{zpl-Regular-lf-t1}{9.9630}{4.9813}{3}
\wordat{79.370}{421.129}{zpl-Regular-lf-t1}{9.9630}{39.6213}{Theorem}
\wordat{121.482}{421.129}{zpl-Regular-lf-t1}{9.9630}{6.0872}{B}
\wordat{199.350}{421.129}{zpl-Regular-lf-t1}{9.9630}{24.5678}{Good}
\wordat{226.408}{421.129}{zpl-Regular-lf-t1}{9.9630}{30.6151}{primes}
\wordat{259.514}{421.129}{zpl-Regular-lf-t1}{9.9630}{3.3175}{(}
\wordat{262.831}{421.129}{zpl-Regular-lf-t1}{9.9630}{12.4532}{3.2}
\wordat{275.285}{421.129}{zpl-Regular-lf-t1}{9.9630}{3.3175}{)}
\wordat{281.093}{421.129}{zpl-Regular-lf-t1}{9.9630}{16.8667}{and}
\wordat{300.450}{421.129}{zpl-Regular-lf-t1}{9.9630}{45.8778}{truncation}
\wordat{348.819}{421.129}{zpl-Regular-lf-t1}{9.9630}{10.7496}{by}
\wordat{362.059}{421.129}{zpl-Regular-lf-t1}{9.9630}{39.4619}{modulus}
\wordat{471.637}{421.129}{zpl-Regular-lf-t1}{9.9630}{31.8106}{Section}
\wordat{505.939}{421.129}{zpl-Regular-lf-t1}{9.9630}{4.9813}{6}
\wordat{79.370}{407.080}{zpl-Regular-lf-t1}{9.9630}{39.6213}{Theorem}
\wordat{121.482}{407.080}{zpl-Regular-lf-t1}{9.9630}{7.0635}{C}
\wordat{199.350}{407.080}{zpl-Regular-lf-t1}{9.9630}{13.5491}{All}
\wordat{215.389}{407.080}{zpl-Regular-lf-t1}{9.9630}{30.6151}{primes}
\wordat{248.495}{407.080}{zpl-Regular-lf-t1}{9.9630}{3.3176}{(}
\wordat{251.813}{407.080}{zpl-Regular-lf-t1}{9.9630}{12.4533}{3.3}
\wordat{264.266}{407.080}{zpl-Regular-lf-t1}{9.9630}{3.3175}{)}
\wordat{270.074}{407.080}{zpl-Regular-lf-t1}{9.9630}{16.8667}{and}
\wordat{289.431}{407.080}{zpl-Regular-lf-t1}{9.9630}{38.5553}{repeated}
\wordat{330.477}{407.080}{zpl-Regular-lf-t1}{9.9630}{26.3909}{prime}
\wordat{359.359}{407.080}{zpl-Regular-lf-t1}{9.9630}{29.3697}{factors}
\wordat{471.637}{407.080}{zpl-Regular-lf-t1}{9.9630}{31.8106}{Section}
\wordat{505.939}{407.080}{zpl-Regular-lf-t1}{9.9630}{4.9813}{8}
\wordat{79.370}{393.030}{zpl-Regular-lf-t1}{9.9630}{39.6213}{Theorem}
\wordat{121.482}{393.030}{zpl-Regular-lf-t1}{9.9630}{7.7111}{D}
\wordat{199.350}{393.030}{zpl-Regular-lf-t1}{9.9630}{24.5678}{Good}
\wordat{226.408}{393.030}{zpl-Regular-lf-t1}{9.9630}{30.6151}{primes}
\wordat{259.514}{393.030}{zpl-Regular-lf-t1}{9.9630}{3.3175}{(}
\wordat{262.831}{393.030}{zpl-Regular-lf-t1}{9.9630}{12.4532}{3.2}
\wordat{275.285}{393.030}{zpl-Regular-lf-t1}{9.9630}{3.3175}{)}
\wordat{281.093}{393.030}{zpl-Regular-lf-t1}{9.9630}{20.3536}{after}
\wordat{303.937}{393.030}{zpl-Regular-lf-t1}{9.9630}{47.3024}{translation}
\wordat{471.637}{393.030}{zpl-Regular-lf-t1}{9.9630}{31.8106}{Section}
\wordat{505.939}{393.030}{zpl-Regular-lf-t1}{9.9630}{9.9626}{10}
\wordat{79.370}{360.855}{zpl-Bold-lf-t1}{11.9550}{8.9664}{2.}
\wordat{94.553}{360.855}{zpl-Bold-lf-t1}{11.9550}{9.3011}{A}
\wordat{106.843}{360.855}{zpl-Bold-lf-t1}{11.9550}{42.4888}{spectral}
\wordat{152.321}{360.855}{zpl-Bold-lf-t1}{11.9550}{45.8123}{estimate}
\wordat{201.122}{360.855}{zpl-Bold-lf-t1}{11.9550}{15.8287}{for}
\wordat{219.939}{360.855}{zpl-Bold-lf-t1}{11.9550}{42.6801}{integral}
\wordat{265.608}{360.855}{zpl-Bold-lf-t1}{11.9550}{26.3253}{rows}
\wordat{78.825}{339.790}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{97.842}{339.790}{zpl-Regular-lf-t1}{10.9090}{20.6077}{give}
\wordat{121.721}{339.790}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{140.593}{339.790}{zpl-Regular-lf-t1}{10.9090}{67.4981}{specialization}
\wordat{211.362}{339.790}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{224.414}{339.790}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{243.275}{339.790}{zpl-Regular-lf-t1}{10.9090}{38.3446}{spectral}
\wordat{284.891}{339.790}{zpl-Regular-lf-t1}{10.9090}{31.3344}{height}
\wordat{319.497}{339.790}{zpl-Regular-lf-t1}{10.9090}{49.8391}{inequality}
\wordat{372.607}{339.790}{zpl-Regular-lf-t1}{10.9090}{23.5564}{used}
\wordat{399.435}{339.790}{zpl-Regular-lf-t1}{10.9090}{31.6015}{below.}
\wordat{436.600}{339.790}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{450.098}{339.790}{zpl-Regular-lf-t1}{10.9090}{48.3591}{particular}
\wordat{501.728}{339.790}{zpl-Regular-lf-t1}{10.9090}{14.1762}{we}
\wordat{79.370}{325.699}{zpl-Regular-lf-t1}{10.9090}{34.8061}{specify}
\wordat{118.382}{325.699}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{138.189}{325.699}{zpl-Regular-lf-t1}{10.9090}{69.4565}{normalization}
\wordat{211.851}{325.699}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{225.249}{325.699}{zpl-Regular-lf-t1}{10.9090}{41.7273}{ramified}
\wordat{271.182}{325.699}{zpl-Regular-lf-t1}{10.9090}{36.9759}{primes.}
\wordat{316.526}{325.699}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{339.359}{325.699}{zpl-Regular-lf-t1}{10.9090}{39.8690}{external}
\wordat{383.434}{325.699}{zpl-Regular-lf-t1}{10.9090}{41.2154}{theorem}
\wordat{428.856}{325.699}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{441.018}{325.699}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{460.824}{325.699}{zpl-Regular-lf-t1}{10.9090}{55.0800}{declaration}
\wordat{79.370}{311.608}{cmtt10}{9.9630}{210.2193}{OAI.NumberTheory.Beal.Spectral.inequality}
\wordat{292.618}{311.608}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{305.359}{311.608}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{309.068}{311.608}{zpl-Regular-lf-t1}{10.9090}{10.9091}{28}
}
\layer{
\wordat{319.977}{311.608}{zpl-Regular-lf-t1}{10.9090}{6.4872}{].}
\wordat{331.316}{311.608}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{350.087}{311.608}{zpl-Regular-lf-t1}{10.9090}{16.7577}{use}
\wordat{369.883}{311.608}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{388.510}{311.608}{zpl-Regular-lf-t1}{10.9090}{52.7099}{definitions}
\wordat{444.246}{311.608}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{456.987}{311.608}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{460.694}{311.608}{zpl-Regular-lf-t1}{10.9090}{10.9091}{29}
\wordat{471.603}{311.608}{zpl-Regular-lf-t1}{10.9090}{6.4872}{].}
\wordat{482.942}{311.608}{zpl-Regular-lf-t1}{10.9090}{24.3687}{Only}
\wordat{510.337}{311.608}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{79.370}{297.517}{zpl-Regular-lf-t1}{10.9090}{58.3419}{two-column}
\wordat{140.439}{297.517}{zpl-Regular-lf-t1}{10.9090}{31.7564}{matrix}
\wordat{174.923}{297.517}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{196.119}{297.517}{zpl-Regular-lf-t1}{10.9090}{5.4545}{a}
\wordat{204.301}{297.517}{zpl-Regular-lf-t1}{10.9090}{48.8619}{first-order}
\wordat{255.890}{297.517}{zpl-Regular-lf-t1}{10.9090}{22.6037}{local}
\wordat{281.221}{297.517}{zpl-Regular-lf-t1}{10.9090}{40.2873}{estimate}
\wordat{324.236}{297.517}{zpl-Regular-lf-t1}{10.9090}{24.6655}{enter}
\wordat{351.628}{297.517}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{369.650}{297.517}{zpl-Regular-lf-t1}{10.9090}{29.1382}{proof.}
\wordat{79.370}{273.405}{zpl-Bold-lf-t1}{10.9090}{16.3636}{2.1.}
\wordat{101.188}{273.405}{zpl-Bold-lf-t1}{10.9090}{30.8946}{Places}
\wordat{134.810}{273.405}{zpl-Bold-lf-t1}{10.9090}{18.7855}{and}
\wordat{156.323}{273.405}{zpl-Bold-lf-t1}{10.9090}{23.6291}{local}
\wordat{182.679}{273.405}{zpl-Bold-lf-t1}{10.9090}{52.7128}{conditions}
\wordat{79.370}{255.328}{zpl-Regular-lf-t1}{10.9090}{15.7562}{Let}
\glyphat{98.836}{255.328}{NewPXMI}{10.9091}{32} 
\glyphat{106.614}{255.328}{pxsys}{10.9091}{157} 
\glyphat{111.894}{255.328}{txmiaSTbb}{11.4873}{81} 
\wordat{123.677}{255.328}{zpl-Regular-lf-t1}{10.9090}{11.4834}{be}
\wordat{138.654}{255.328}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{147.712}{255.328}{zpl-Regular-lf-t1}{10.9090}{25.4036}{finite}
\wordat{176.598}{255.328}{zpl-Regular-lf-t1}{10.9090}{31.3233}{Galois}
\wordat{211.416}{255.328}{zpl-Regular-lf-t1}{10.9090}{47.0128}{extension}
\wordat{261.922}{255.328}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{288.205}{255.328}{zpl-Regular-lf-t1}{10.9090}{12.5516}{no}
\wordat{304.239}{255.328}{zpl-Regular-lf-t1}{10.9090}{18.5269}{real}
\wordat{326.260}{255.328}{zpl-Regular-lf-t1}{10.9090}{58.9189}{embedding.}
\wordat{391.410}{255.328}{zpl-Regular-lf-t1}{10.9090}{11.8506}{At}
\wordat{406.755}{255.328}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{432.559}{255.328}{zpl-Regular-lf-t1}{10.9090}{25.4036}{finite}
\wordat{461.457}{255.328}{zpl-Regular-lf-t1}{10.9090}{25.7596}{place}
\glyphat{490.812}{255.328}{NewPXMI}{10.9091}{69} 
\glyphat{500.903}{255.328}{pxsys}{10.9091}{106} 
\glyphat{508.485}{255.328}{NewPXMI}{10.9091}{63} 
\wordat{514.487}{255.328}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{79.370}{240.129}{zpl-Regular-lf-t1}{10.9090}{32.9564}{choose}
\wordat{115.054}{240.129}{zpl-Regular-lf-t1}{10.9090}{5.4546}{a}
\wordat{123.235}{240.129}{zpl-Regular-lf-t1}{10.9090}{70.3855}{corresponding}
\wordat{196.348}{240.129}{zpl-Regular-lf-t1}{10.9090}{55.0364}{embedding}
\wordat{254.112}{240.129}{zpl-Regular-lf-t1}{10.9090}{18.9273}{into}
\glyphat{275.766}{240.129}{txmiaSTbb}{11.4873}{81} 
\glyphat{284.296}{237.690}{NewPXMI}{7.9701}{63} 
\wordat{289.178}{240.129}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{294.633}{240.129}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{315.829}{240.129}{zpl-Regular-lf-t1}{10.9090}{20.1927}{take}
\glyphat{187.065}{211.767}{pxsys}{10.9091}{106} 
\glyphat{190.556}{211.767}{NewPXMI}{10.9091}{63} 
\glyphat{196.556}{211.767}{pxsys}{10.9091}{106} 
\glyphat{199.799}{210.130}{NewPXMI}{7.9701}{69} 
\glyphat{207.711}{211.767}{pxmiaX}{10.9091}{61} 
\glyphat{218.369}{211.767}{NewPXMI}{10.9091}{63} 
\glyphat{224.367}{216.272}{pxsys}{7.9701}{0} 
\wordat{229.699}{216.272}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{234.509}{211.767}{NewPXMI}{10.9091}{150} 
\glyphat{261.313}{211.767}{NewPXMI}{10.9091}{61} 
\glyphat{267.673}{210.130}{NewPXMI}{7.9701}{69} 
\glyphat{275.585}{211.767}{pxmiaX}{10.9091}{61} 
\glyphat{287.109}{220.848}{pxsys}{10.9091}{187} 
\glyphat{291.145}{220.848}{NewPXMI}{10.9091}{32} 
\glyphat{298.828}{219.211}{NewPXMI}{7.9701}{69} 
\wordat{306.740}{220.848}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{312.500}{220.848}{txmiaSTbb}{11.4873}{81} 
\glyphat{321.028}{219.211}{NewPXMI}{7.9701}{63} 
\glyphat{325.909}{220.848}{pxsys}{10.9091}{188} 
\glyphat{292.062}{204.190}{pxsys}{10.9091}{187} 
\glyphat{296.098}{204.190}{NewPXMI}{10.9091}{32} 
\wordat{306.909}{204.190}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{312.669}{204.190}{txmiaSTbb}{11.4873}{81} 
\glyphat{320.952}{204.190}{pxsys}{10.9091}{188} 
\glyphat{331.250}{211.767}{NewPXMI}{10.9091}{150} 
\glyphat{357.832}{223.526}{txexs}{11.4873}{213} 
\glyphat{359.811}{197.961}{NewPXMI}{7.9701}{69} 
\glyphat{364.195}{197.961}{pxsys}{7.9701}{106} 
\glyphat{366.745}{197.961}{NewPXMI}{7.9701}{63} 
\glyphat{375.065}{211.767}{NewPXMI}{10.9091}{61} 
\glyphat{381.428}{210.130}{NewPXMI}{7.9701}{69} 
\glyphat{389.340}{211.767}{pxmiaX}{10.9091}{61} 
\wordat{399.671}{211.767}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{405.300}{211.767}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{177.126}{zpl-Regular-lf-t1}{10.9090}{18.7050}{Use}
\wordat{100.935}{177.126}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{119.384}{177.126}{zpl-Regular-lf-t1}{10.9090}{25.4370}{same}
\wordat{147.680}{177.126}{zpl-Regular-lf-t1}{10.9090}{69.4676}{normalization}
\wordat{219.997}{177.126}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\glyphat{232.572}{177.126}{txmiaSTbb}{11.4873}{67} 
\glyphat{240.470}{175.489}{NewPXMI}{7.9701}{63} 
\wordat{245.351}{177.126}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{251.026}{177.126}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
}
\layer{
\wordat{269.475}{177.126}{zpl-Regular-lf-t1}{10.9090}{55.2914}{completion}
\wordat{327.626}{177.126}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{340.266}{177.126}{txmiaSTbb}{11.4873}{81} 
\glyphat{348.796}{174.687}{NewPXMI}{7.9701}{63} 
\wordat{353.678}{177.126}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{360.788}{177.126}{zpl-Regular-lf-t1}{10.9090}{8.6570}{A}
\wordat{372.305}{177.126}{zpl-Regular-lf-t1}{10.9090}{23.0557}{local}
\wordat{398.209}{177.126}{zpl-Regular-lf-t1}{10.9090}{22.0765}{map}
\wordat{423.146}{177.126}{zpl-Regular-lf-t1}{10.9090}{31.9130}{means}
\wordat{457.918}{177.126}{zpl-Regular-lf-t1}{10.9090}{12.0397}{an}
\wordat{472.818}{177.126}{zpl-Regular-lf-t1}{10.9090}{43.5188}{arbitrary}
\wordat{79.370}{160.328}{zpl-Regular-lf-t1}{10.9090}{21.6437}{map}
\glyphat{103.959}{160.328}{NewPXMI}{10.9091}{25} 
\wordat{116.025}{160.328}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{121.780}{160.328}{txmiaSTbb}{11.4873}{81} 
\glyphat{130.310}{157.889}{NewPXMI}{7.9701}{63} 
\glyphat{138.222}{160.328}{pxsys}{10.9091}{33} 
\glyphat{153.004}{160.328}{txmiaSTbb}{11.4873}{67} 
\glyphat{160.898}{158.692}{NewPXMI}{7.9701}{63} 
\wordat{168.507}{160.328}{zpl-Regular-lf-t1}{10.9090}{46.7237}{satisfying}
\glyphat{192.386}{139.463}{pxsys}{10.9091}{106} 
\glyphat{195.768}{139.463}{NewPXMI}{10.9091}{25} 
\glyphat{204.801}{139.463}{pxsys}{10.9091}{185} 
\glyphat{208.684}{139.463}{NewPXMI}{10.9091}{68} 
\glyphat{217.717}{139.463}{pxsys}{10.9091}{184} 
\glyphat{227.982}{139.463}{NewPXMI}{10.9091}{72} 
\glyphat{233.982}{139.463}{pxsys}{10.9091}{186} 
\glyphat{240.190}{139.463}{pxsys}{10.9091}{0} 
\glyphat{250.128}{139.463}{NewPXMI}{10.9091}{25} 
\glyphat{259.161}{139.463}{pxsys}{10.9091}{185} 
\glyphat{263.044}{139.463}{NewPXMI}{10.9091}{68} 
\glyphat{269.655}{139.463}{pxsys}{10.9091}{186} 
\glyphat{275.851}{139.463}{pxsys}{10.9091}{0} 
\glyphat{285.790}{139.463}{NewPXMI}{10.9091}{25} 
\glyphat{294.822}{139.463}{pxsys}{10.9091}{185} 
\glyphat{299.142}{139.463}{NewPXMI}{10.9091}{72} 
\glyphat{305.142}{139.463}{pxsys}{10.9091}{186} 
\glyphat{308.917}{139.463}{pxsys}{10.9091}{106} 
\glyphat{312.323}{137.827}{NewPXMI}{7.9701}{63} 
\glyphat{320.235}{139.463}{pxsys}{10.9091}{20} 
\wordat{331.220}{139.463}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{351.937}{139.463}{pxsys}{10.9091}{185} 
\glyphat{355.711}{139.463}{pxsys}{10.9091}{106} 
\glyphat{358.984}{139.463}{NewPXMI}{10.9091}{68} 
\glyphat{365.595}{139.463}{pxsys}{10.9091}{106} 
\glyphat{368.995}{137.827}{NewPXMI}{7.9701}{63} 
\glyphat{374.204}{139.463}{NewPXMI}{10.9091}{150} 
\glyphat{378.971}{139.463}{pxsys}{10.9091}{106} 
\glyphat{382.680}{139.463}{NewPXMI}{10.9091}{72} 
\glyphat{388.680}{139.463}{pxsys}{10.9091}{106} 
\glyphat{392.079}{137.827}{NewPXMI}{7.9701}{63} 
\glyphat{396.961}{139.463}{pxsys}{10.9091}{186} 
\glyphat{401.063}{139.463}{NewPXMI}{10.9091}{150} 
\wordat{496.092}{139.463}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(2.1)}
\glyphat{191.267}{121.387}{pxsys}{10.9091}{106} 
\glyphat{194.649}{121.387}{NewPXMI}{10.9091}{25} 
\glyphat{203.682}{121.387}{pxsys}{10.9091}{185} 
\glyphat{207.565}{121.387}{NewPXMI}{10.9091}{68} 
\glyphat{214.722}{121.387}{NewPXMI}{10.9091}{72} 
\glyphat{220.722}{121.387}{pxsys}{10.9091}{186} 
\glyphat{226.918}{121.387}{pxsys}{10.9091}{0} 
\glyphat{236.747}{121.387}{NewPXMI}{10.9091}{68} 
\glyphat{243.576}{121.387}{NewPXMI}{10.9091}{25} 
\glyphat{252.609}{121.387}{pxsys}{10.9091}{185} 
\glyphat{256.929}{121.387}{NewPXMI}{10.9091}{72} 
\glyphat{262.929}{121.387}{pxsys}{10.9091}{186} 
\glyphat{269.136}{121.387}{pxsys}{10.9091}{0} 
\glyphat{279.402}{121.387}{NewPXMI}{10.9091}{72} 
\glyphat{285.620}{121.387}{NewPXMI}{10.9091}{25} 
\glyphat{294.652}{121.387}{pxsys}{10.9091}{185} 
\glyphat{298.536}{121.387}{NewPXMI}{10.9091}{68} 
\glyphat{305.147}{121.387}{pxsys}{10.9091}{186} 
\glyphat{308.922}{121.387}{pxsys}{10.9091}{106} 
\glyphat{312.323}{119.751}{NewPXMI}{7.9701}{63} 
\glyphat{320.235}{121.387}{pxsys}{10.9091}{20} 
\glyphat{331.220}{121.387}{pxsys}{10.9091}{106} 
\glyphat{334.493}{121.387}{NewPXMI}{10.9091}{68} 
\glyphat{341.104}{121.387}{pxsys}{10.9091}{106} 
\glyphat{344.504}{119.751}{NewPXMI}{7.9701}{63} 
\glyphat{349.386}{121.387}{pxsys}{10.9091}{106} 
\glyphat{353.095}{121.387}{NewPXMI}{10.9091}{72} 
\glyphat{359.095}{121.387}{pxsys}{10.9091}{106} 
\glyphat{362.498}{119.751}{NewPXMI}{7.9701}{63} 
\wordat{496.095}{121.387}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(2.2)}
\wordat{79.370}{101.965}{zpl-Regular-lf-t1}{10.9090}{13.9955}{for}
\wordat{96.089}{101.965}{zpl-Regular-lf-t1}{10.9090}{12.0279}{all}
\glyphat{110.938}{101.965}{NewPXMI}{10.9091}{68} 
\glyphat{117.876}{101.965}{NewPXMI}{10.9091}{150} 
\glyphat{123.189}{101.965}{NewPXMI}{10.9091}{72} 
\wordat{129.185}{101.965}{zpl-Regular-lf-t1}{10.9090}{2.7791}{.}
\wordat{135.899}{101.965}{zpl-Regular-lf-t1}{10.9090}{14.9737}{No}
\wordat{153.597}{101.965}{zpl-Regular-lf-t1}{10.9090}{50.5461}{continuity}
\wordat{206.855}{101.965}{zpl-Regular-lf-t1}{10.9090}{57.1493}{assumption}
\wordat{266.717}{101.965}{zpl-Regular-lf-t1}{10.9090}{7.9482}{is}
\wordat{277.388}{101.965}{zpl-Regular-lf-t1}{10.9090}{30.2699}{made.}
\wordat{311.582}{101.965}{zpl-Regular-lf-t1}{10.9090}{58.8390}{Expressions}
\glyphat{373.360}{101.965}{NewPXMI}{10.9091}{25} 
\glyphat{382.393}{101.965}{pxsys}{10.9091}{185} 
\glyphat{386.495}{101.965}{NewPXMI}{10.9091}{73} 
\glyphat{391.884}{101.965}{pxsys}{10.9091}{186} 
}
\layer{
\wordat{398.375}{101.965}{zpl-Regular-lf-t1}{10.9090}{13.9955}{for}
\glyphat{415.416}{101.965}{NewPXMI}{10.9091}{73} 
\glyphat{423.838}{101.965}{pxsys}{10.9091}{50} 
\glyphat{433.678}{101.965}{NewPXMI}{10.9091}{32} 
\wordat{444.168}{101.965}{zpl-Regular-lf-t1}{10.9090}{16.7413}{use}
\wordat{463.622}{101.965}{zpl-Regular-lf-t1}{10.9090}{15.5851}{the}
\wordat{481.919}{101.965}{zpl-Regular-lf-t1}{10.9090}{33.9828}{chosen}
\wordat{79.370}{87.874}{zpl-Regular-lf-t1}{10.9090}{55.0364}{embedding}
\wordat{137.134}{87.874}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\glyphat{148.981}{87.874}{NewPXMI}{10.9091}{69} 
\wordat{154.981}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(367.777,725.723){\rule{9.382bp}{0.638bp}}
\put(422.679,654.708){\rule{9.382bp}{0.638bp}}
\put(479.842,640.617){\rule{9.382bp}{0.638bp}}
\put(79.370,467.588){\rule{436.535bp}{0.868bp}}
\put(79.370,448.066){\rule{436.535bp}{0.542bp}}
\put(79.370,386.069){\rule{436.535bp}{0.868bp}}
\put(275.766,249.968){\rule{8.291bp}{0.644bp}}
\put(287.109,214.401){\rule{42.619bp}{0.644bp}}
\put(340.266,186.965){\rule{8.291bp}{0.644bp}}
\put(121.780,170.168){\rule{8.291bp}{0.644bp}}
}

\pdfbookmark[1]{2 A spectral estimate for integral rows}{heading2}
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(373.133,747.488){\hyperlink{sheet7}{\linkarea{\rule{7.513bp}{13.044bp}}}}
\put(463.252,747.488){\hyperlink{sheet1}{\linkarea{\rule{10.581bp}{13.044bp}}}}
\put(333.420,669.216){\hyperlink{sheet11}{\linkarea{\rule{7.556bp}{13.349bp}}}}
\put(296.157,626.943){\hyperlink{sheet13}{\linkarea{\rule{7.453bp}{15.947bp}}}}
\put(407.057,613.561){\hyperlink{sheet5}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(391.338,598.761){\hyperlink{sheet14}{\linkarea{\rule{7.408bp}{13.043bp}}}}
\put(115.793,584.670){\hyperlink{sheet19}{\linkarea{\rule{7.426bp}{14.508bp}}}}
\put(300.239,570.579){\hyperlink{sheet23}{\linkarea{\rule{7.534bp}{13.043bp}}}}
\put(132.773,542.397){\hyperlink{sheet26}{\linkarea{\rule{12.683bp}{13.043bp}}}}
\put(148.809,542.397){\hyperlink{sheet35}{\linkarea{\rule{12.683bp}{13.043bp}}}}
\put(120.000,528.306){\hyperlink{sheet38}{\linkarea{\rule{12.749bp}{13.043bp}}}}
\put(154.407,528.306){\hyperlink{sheet41}{\linkarea{\rule{12.749bp}{13.043bp}}}}
\put(194.376,514.215){\hyperlink{sheet42}{\linkarea{\rule{8.625bp}{13.043bp}}}}
\put(416.133,517.236){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.422bp}}}}
\put(182.639,500.124){\hyperlink{sheet46}{\linkarea{\rule{16.899bp}{13.348bp}}}}
\put(404.226,486.032){\hyperlink{sheet47}{\linkarea{\rule{9.657bp}{13.044bp}}}}
\put(120.486,429.968){\hyperlink{sheet1}{\linkarea{\rule{9.743bp}{16.042bp}}}}
\put(262.405,429.968){\hyperlink{sheet6}{\linkarea{\rule{14.446bp}{16.042bp}}}}
\put(504.947,429.968){\hyperlink{sheet7}{\linkarea{\rule{6.973bp}{16.042bp}}}}
\put(120.486,415.918){\hyperlink{sheet2}{\linkarea{\rule{8.080bp}{16.042bp}}}}
\put(261.837,417.971){\hyperlink{sheet8}{\linkarea{\rule{14.446bp}{11.437bp}}}}
\put(504.947,415.918){\hyperlink{sheet14}{\linkarea{\rule{6.973bp}{16.042bp}}}}
\put(120.486,401.868){\hyperlink{sheet3}{\linkarea{\rule{9.056bp}{16.043bp}}}}
\put(250.818,403.921){\hyperlink{sheet8}{\linkarea{\rule{14.446bp}{11.438bp}}}}
\put(504.947,401.868){\hyperlink{sheet19}{\linkarea{\rule{6.973bp}{16.043bp}}}}
\put(120.486,387.819){\hyperlink{sheet3}{\linkarea{\rule{9.703bp}{16.042bp}}}}
\put(261.837,389.872){\hyperlink{sheet8}{\linkarea{\rule{14.446bp}{11.437bp}}}}
\put(504.947,387.819){\hyperlink{sheet26}{\linkarea{\rule{11.955bp}{16.042bp}}}}
\put(308.072,310.377){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.601bp}}}}
\put(459.698,310.377){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.601bp}}}}
}}
\finishsheet
\startsheet{6}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{4.4832}{6}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.370}{751.561}{zpl-Bold-lf-t1}{10.9090}{36.9709}{Lemma}
\wordat{119.068}{751.561}{zpl-Bold-lf-t1}{10.9090}{16.3637}{2.1.}
\wordat{140.341}{751.561}{zpl-Italic-lf-t1}{10.9090}{14.8255}{For}
\wordat{157.894}{751.561}{zpl-Italic-lf-t1}{10.9090}{16.2000}{any}
\wordat{176.821}{751.561}{zpl-Italic-lf-t1}{10.9090}{19.9855}{such}
\wordat{199.534}{751.561}{zpl-Italic-lf-t1}{10.9090}{21.5127}{map,}
\wordat{223.774}{751.561}{zpl-Italic-lf-t1}{10.9090}{13.0582}{the}
\wordat{239.559}{751.561}{zpl-Italic-lf-t1}{10.9090}{41.0509}{following}
\wordat{283.337}{751.561}{zpl-Italic-lf-t1}{10.9090}{43.6364}{assertions}
\wordat{329.701}{751.561}{zpl-Italic-lf-t1}{10.9090}{21.5127}{hold.}
\wordat{85.839}{733.485}{zpl-Regular-lf-t1}{10.9090}{10.4400}{(i)}
\wordat{101.734}{733.485}{zpl-Italic-lf-t1}{10.9090}{6.6655}{If}
\glyphat{111.344}{733.485}{NewPXMI}{10.9091}{65} 
\glyphat{119.275}{733.485}{pxsys}{10.9091}{50} 
\glyphat{128.897}{733.485}{txmiaSTbb}{11.4873}{81} 
\wordat{139.907}{733.485}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\glyphat{158.998}{733.485}{pxsys}{10.9091}{106} 
\glyphat{162.380}{733.485}{NewPXMI}{10.9091}{65} 
\glyphat{167.278}{733.485}{pxsys}{10.9091}{106} 
\glyphat{170.684}{731.848}{NewPXMI}{7.9701}{63} 
\glyphat{178.596}{733.485}{pxsys}{10.9091}{20} 
\wordat{189.581}{733.485}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{195.036}{733.485}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{200.491}{733.485}{zpl-Italic-lf-t1}{10.9090}{19.1237}{then}
\glyphat{222.342}{733.485}{pxsys}{10.9091}{106} 
\glyphat{225.723}{733.485}{NewPXMI}{10.9091}{25} 
\glyphat{234.756}{733.485}{pxsys}{10.9091}{185} 
\glyphat{238.749}{733.485}{NewPXMI}{10.9091}{65} 
\glyphat{243.647}{733.485}{pxsys}{10.9091}{186} 
\glyphat{247.422}{733.485}{pxsys}{10.9091}{106} 
\glyphat{250.822}{731.848}{NewPXMI}{7.9701}{63} 
\glyphat{258.733}{733.485}{pxsys}{10.9091}{20} 
\wordat{269.718}{733.485}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{275.173}{733.485}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{82.665}{713.190}{zpl-Regular-lf-t1}{10.9090}{13.6145}{(ii)}
\wordat{101.734}{713.190}{zpl-Italic-lf-t1}{10.9090}{6.5855}{If}
\glyphat{111.045}{713.190}{pxsys}{10.9091}{106} 
\glyphat{114.754}{713.190}{NewPXMI}{10.9091}{72} 
\glyphat{120.754}{713.190}{pxsys}{10.9091}{106} 
\glyphat{124.156}{711.553}{NewPXMI}{7.9701}{63} 
\glyphat{132.068}{713.190}{pxsys}{10.9091}{20} 
\wordat{143.053}{713.190}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{151.231}{713.190}{zpl-Italic-lf-t1}{10.9090}{16.1673}{and}
\glyphat{170.342}{713.190}{NewPXMI}{10.9091}{28} 
\glyphat{178.546}{713.190}{pxsys}{10.9091}{185} 
\glyphat{182.866}{713.190}{NewPXMI}{10.9091}{72} 
\glyphat{188.866}{713.190}{pxsys}{10.9091}{186} 
\glyphat{195.673}{713.190}{pxmiaX}{10.9091}{61} 
\wordat{206.004}{713.190}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{214.179}{713.190}{zpl-Italic-lf-t1}{10.9090}{11.8129}{for}
\glyphat{228.933}{713.190}{NewPXMI}{10.9091}{28} 
\glyphat{240.169}{713.190}{pxsys}{10.9091}{50} 
\glyphat{249.791}{713.190}{txmiaSTbb}{11.4873}{90} 
\glyphat{256.799}{713.190}{pxsys}{10.9091}{187} 
\glyphat{260.399}{713.190}{NewPXMI}{10.9091}{41} 
\glyphat{267.763}{713.190}{pxsys}{10.9091}{188} 
\wordat{271.583}{713.190}{zpl-Italic-lf-t1}{10.9090}{2.6945}{,}
\wordat{277.004}{713.190}{zpl-Italic-lf-t1}{10.9090}{18.8942}{then}
\glyphat{298.619}{713.190}{pxsys}{10.9091}{106} 
\glyphat{302.001}{713.190}{NewPXMI}{10.9091}{28} 
\glyphat{310.205}{717.150}{pxsys}{7.9701}{48} 
\glyphat{313.214}{713.190}{pxsys}{10.9091}{185} 
\glyphat{317.534}{713.190}{NewPXMI}{10.9091}{72} 
\glyphat{323.534}{713.190}{pxsys}{10.9091}{186} 
\glyphat{327.527}{713.190}{NewPXMI}{10.9091}{25} 
\glyphat{336.559}{713.190}{pxsys}{10.9091}{185} 
\glyphat{340.879}{713.190}{NewPXMI}{10.9091}{72} 
\glyphat{346.879}{713.190}{pxsys}{10.9091}{186} 
\glyphat{350.654}{713.190}{pxsys}{10.9091}{106} 
\glyphat{354.056}{711.553}{NewPXMI}{7.9701}{63} 
\glyphat{361.968}{713.190}{pxsys}{10.9091}{20} 
\wordat{372.953}{713.190}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{378.406}{713.190}{zpl-Italic-lf-t1}{10.9090}{2.6945}{.}
\wordat{385.035}{713.190}{zpl-Italic-lf-t1}{10.9090}{6.5855}{If}
\glyphat{394.349}{713.190}{pxmiaX}{10.9091}{1} 
\glyphat{404.898}{713.190}{pxmiaX}{10.9091}{61} 
\glyphat{415.229}{713.190}{pxsys}{10.9091}{106} 
\wordat{420.204}{713.190}{zpl-Regular-lf-t1}{10.9090}{16.9200}{Res}
\glyphat{437.124}{713.190}{pxsys}{10.9091}{185} 
\glyphat{441.116}{713.190}{NewPXMI}{10.9091}{28} 
\glyphat{449.647}{713.190}{NewPXMI}{10.9091}{150} 
\glyphat{454.633}{713.190}{NewPXMI}{10.9091}{28} 
\glyphat{462.834}{717.150}{pxsys}{7.9701}{48} 
\glyphat{465.843}{713.190}{pxsys}{10.9091}{186} 
\glyphat{469.618}{713.190}{pxsys}{10.9091}{106} 
\glyphat{475.814}{713.190}{pxmiaX}{10.9091}{60} 
\wordat{486.145}{713.190}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{491.594}{713.190}{zpl-Italic-lf-t1}{10.9090}{2.6945}{,}
\wordat{497.015}{713.190}{zpl-Italic-lf-t1}{10.9090}{18.8942}{then}
\glyphat{101.734}{699.099}{pxsys}{10.9091}{106} 
\glyphat{105.116}{699.099}{NewPXMI}{10.9091}{25} 
\glyphat{114.149}{699.099}{pxsys}{10.9091}{185} 
\glyphat{118.469}{699.099}{NewPXMI}{10.9091}{72} 
}
\layer{
\glyphat{124.469}{699.099}{pxsys}{10.9091}{186} 
\glyphat{128.243}{699.099}{pxsys}{10.9091}{106} 
\glyphat{131.645}{697.462}{NewPXMI}{7.9701}{63} 
\glyphat{139.557}{699.099}{pxsys}{10.9091}{20} 
\glyphat{150.870}{699.099}{NewPXMI}{10.9091}{63} 
\glyphat{156.947}{703.264}{NewPXMI}{7.9701}{69} 
\glyphat{161.354}{702.069}{NewPXMI}{6.0772}{63} 
\glyphat{165.194}{703.264}{pxsys}{7.9701}{185} 
\glyphat{167.952}{703.264}{pxmiaX}{7.9701}{1} 
\glyphat{173.443}{703.264}{pxsys}{7.9701}{186} 
\wordat{176.699}{699.099}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.490}{678.804}{zpl-Regular-lf-t1}{10.9090}{16.7891}{(iii)}
\wordat{101.734}{678.804}{zpl-Italic-lf-t1}{10.9090}{6.6655}{If}
\glyphat{111.126}{678.804}{pxsys}{10.9091}{106} 
\glyphat{114.835}{678.804}{NewPXMI}{10.9091}{72} 
\glyphat{120.835}{678.804}{pxsys}{10.9091}{106} 
\glyphat{124.238}{677.168}{NewPXMI}{7.9701}{63} 
\glyphat{129.447}{678.804}{NewPXMI}{10.9091}{150} 
\glyphat{134.214}{678.804}{pxsys}{10.9091}{106} 
\glyphat{137.596}{678.804}{NewPXMI}{10.9091}{25} 
\glyphat{146.629}{678.804}{pxsys}{10.9091}{185} 
\glyphat{150.949}{678.804}{NewPXMI}{10.9091}{72} 
\glyphat{156.949}{678.804}{pxsys}{10.9091}{186} 
\glyphat{160.723}{678.804}{pxsys}{10.9091}{106} 
\glyphat{164.122}{677.168}{NewPXMI}{7.9701}{63} 
\glyphat{172.034}{678.804}{pxsys}{10.9091}{20} 
\wordat{183.019}{678.804}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{191.201}{678.804}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\glyphat{210.619}{678.804}{NewPXMI}{10.9091}{52} 
\glyphat{218.660}{678.804}{pxsys}{10.9091}{21} 
\wordat{229.634}{678.804}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{237.816}{678.804}{zpl-Italic-lf-t1}{10.9090}{7.2764}{is}
\wordat{247.820}{678.804}{zpl-Italic-lf-t1}{10.9090}{10.9091}{an}
\wordat{261.456}{678.804}{zpl-Italic-lf-t1}{10.9090}{30.4255}{integer}
\wordat{290.627}{678.804}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{296.081}{678.804}{zpl-Italic-lf-t1}{10.9090}{19.1237}{then}
\glyphat{317.932}{678.804}{pxsys}{10.9091}{106} 
\glyphat{321.314}{678.804}{NewPXMI}{10.9091}{25} 
\glyphat{330.347}{678.804}{pxsys}{10.9091}{185} 
\glyphat{334.449}{678.804}{NewPXMI}{10.9091}{63} 
\glyphat{340.691}{682.764}{NewPXMI}{7.9701}{52} 
\glyphat{345.393}{678.804}{NewPXMI}{10.9091}{72} 
\glyphat{351.393}{678.804}{pxsys}{10.9091}{186} 
\glyphat{355.168}{678.804}{pxsys}{10.9091}{106} 
\glyphat{358.570}{677.168}{NewPXMI}{7.9701}{63} 
\glyphat{366.482}{678.804}{pxsys}{10.9091}{20} 
\glyphat{377.795}{678.804}{NewPXMI}{10.9091}{63} 
\wordat{383.792}{682.764}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{387.777}{682.764}{pxsys}{7.9701}{0} 
\glyphat{393.348}{682.764}{NewPXMI}{7.9701}{52} 
\wordat{397.505}{678.804}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{650.313}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.537}{650.313}{zpl-Regular-lf-t1}{10.9090}{29.9559}{Apply}
\wordat{142.906}{650.313}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{146.539}{650.313}{zpl-Regular-lf-t1}{10.9090}{13.6364}{2.1}
\wordat{160.175}{650.313}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{166.226}{650.313}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\wordat{177.857}{650.313}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\glyphat{185.046}{650.313}{pxsys}{10.9091}{184} 
\wordat{194.090}{650.313}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{201.957}{650.313}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{222.475}{650.313}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{226.108}{650.313}{zpl-Regular-lf-t1}{10.9090}{13.6364}{2.2}
\wordat{239.744}{650.313}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{245.795}{650.313}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\wordat{257.426}{650.313}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{264.615}{650.313}{pxsys}{10.9091}{1} 
\wordat{269.306}{650.313}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{277.173}{650.313}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\wordat{288.805}{650.313}{zpl-Regular-lf-t1}{10.9090}{14.3365}{get}
\glyphat{305.773}{650.313}{NewPXMI}{10.9091}{25} 
\glyphat{314.806}{650.313}{pxsys}{10.9091}{185} 
\wordat{318.580}{650.313}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{324.035}{650.313}{pxsys}{10.9091}{186} 
\glyphat{330.842}{650.313}{pxmiaX}{10.9091}{61} 
\wordat{341.173}{650.313}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{349.041}{650.313}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{369.559}{650.313}{pxsys}{10.9091}{106} 
\glyphat{372.941}{650.313}{NewPXMI}{10.9091}{25} 
\glyphat{381.974}{650.313}{pxsys}{10.9091}{185} 
\wordat{385.748}{650.313}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{391.203}{650.313}{pxsys}{10.9091}{186} 
\glyphat{394.977}{650.313}{pxsys}{10.9091}{106} 
\glyphat{398.380}{648.676}{NewPXMI}{7.9701}{63} 
\glyphat{406.292}{650.313}{pxsys}{10.9091}{20} 
\wordat{417.277}{650.313}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{422.729}{650.313}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{429.240}{650.313}{zpl-Regular-lf-t1}{10.9090}{44.0679}{Repeated}
\wordat{475.724}{650.313}{zpl-Regular-lf-t1}{10.9090}{40.1765}{addition}
\wordat{79.370}{636.222}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{100.142}{636.222}{zpl-Regular-lf-t1}{10.9090}{38.8508}{additive}
\wordat{141.666}{636.222}{zpl-Regular-lf-t1}{10.9090}{38.0917}{inverses}
\wordat{182.430}{636.222}{zpl-Regular-lf-t1}{10.9090}{19.7782}{give}
\wordat{204.892}{636.222}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{222.564}{636.222}{zpl-Regular-lf-t1}{10.9090}{30.9502}{bound}
\wordat{256.187}{636.222}{zpl-Regular-lf-t1}{10.9090}{12.0594}{on}
\glyphat{270.925}{636.222}{txmiaSTbb}{11.4873}{90} 
\wordat{277.939}{636.222}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{284.535}{636.222}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\glyphat{303.161}{636.222}{NewPXMI}{10.9091}{65} 
}
\layer{
\glyphat{311.092}{636.222}{pxmiaX}{10.9091}{61} 
\glyphat{321.859}{636.222}{NewPXMI}{10.9091}{48} 
\glyphat{327.248}{636.222}{pxsys}{10.9091}{157} 
\glyphat{332.637}{636.222}{NewPXMI}{10.9091}{49} 
\wordat{340.907}{636.222}{zpl-Regular-lf-t1}{10.9090}{21.8950}{with}
\glyphat{365.919}{636.222}{NewPXMI}{10.9091}{48} 
\glyphat{371.635}{636.222}{NewPXMI}{10.9091}{150} 
\glyphat{376.512}{636.222}{NewPXMI}{10.9091}{49} 
\glyphat{385.130}{636.222}{pxsys}{10.9091}{50} 
\glyphat{394.752}{636.222}{txmiaSTbb}{11.4873}{90} 
\wordat{404.447}{636.222}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{425.552}{636.222}{NewPXMI}{10.9091}{63} 
\put(434.579,636.222){\scalebox{0.9998}{$\nmid$}}
\glyphat{442.500}{636.222}{NewPXMI}{10.9091}{49} 
\wordat{448.096}{636.222}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{453.452}{636.222}{zpl-Regular-lf-t1}{10.9090}{26.9839}{apply}
\wordat{483.112}{636.222}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{486.745}{636.222}{zpl-Regular-lf-t1}{10.9090}{13.6364}{2.2}
\wordat{500.381}{636.222}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{506.692}{636.222}{zpl-Regular-lf-t1}{10.9090}{9.2155}{to}
\glyphat{79.479}{622.131}{NewPXMI}{10.9091}{49} 
\glyphat{85.294}{622.131}{NewPXMI}{10.9091}{65} 
\glyphat{93.224}{622.131}{pxmiaX}{10.9091}{61} 
\glyphat{103.992}{622.131}{NewPXMI}{10.9091}{48} 
\wordat{109.381}{622.131}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{608.039}{zpl-Regular-lf-t1}{10.9090}{14.6252}{On}
\wordat{109.525}{608.039}{zpl-Regular-lf-t1}{10.9090}{36.5629}{integral}
\wordat{148.589}{608.039}{zpl-Regular-lf-t1}{10.9090}{50.6536}{arguments}
\wordat{201.755}{608.039}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{219.256}{608.039}{zpl-Regular-lf-t1}{10.9090}{28.1599}{errors}
\wordat{249.928}{608.039}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{261.774}{608.039}{zpl-Regular-lf-t1}{10.9090}{21.4567}{both}
\wordat{285.732}{608.039}{zpl-Regular-lf-t1}{10.9090}{23.5521}{rules}
\wordat{311.786}{608.039}{zpl-Regular-lf-t1}{10.9090}{32.1476}{belong}
\wordat{346.446}{608.039}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\wordat{358.174}{608.039}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{375.675}{608.039}{zpl-Regular-lf-t1}{10.9090}{44.6132}{valuation}
\wordat{422.800}{608.039}{zpl-Regular-lf-t1}{10.9090}{19.5002}{ring}
\glyphat{444.809}{608.039}{pxsys}{10.9091}{79} 
\glyphat{453.045}{606.311}{txmiaSTbb}{8.3925}{67} 
\glyphat{458.822}{605.115}{NewPXMI}{6.0772}{63} 
\wordat{463.161}{608.039}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{469.704}{608.039}{zpl-Regular-lf-t1}{10.9090}{46.2062}{Induction}
\wordat{79.370}{593.948}{zpl-Regular-lf-t1}{10.9090}{12.5516}{on}
\wordat{96.662}{593.948}{zpl-Regular-lf-t1}{10.9090}{38.5672}{powers,}
\wordat{140.470}{593.948}{zpl-Regular-lf-t1}{10.9090}{42.8734}{followed}
\wordat{188.084}{593.948}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{204.841}{593.948}{zpl-Regular-lf-t1}{10.9090}{44.5981}{addition,}
\wordat{254.691}{593.948}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\glyphat{284.977}{593.948}{NewPXMI}{10.9091}{25} 
\glyphat{294.010}{593.948}{pxsys}{10.9091}{185} 
\glyphat{298.002}{593.948}{NewPXMI}{10.9091}{28} 
\glyphat{306.206}{593.948}{pxsys}{10.9091}{185} 
\glyphat{310.526}{593.948}{NewPXMI}{10.9091}{72} 
\glyphat{316.526}{593.948}{pxsys}{10.9091}{186} 
\glyphat{320.301}{593.948}{pxsys}{10.9091}{186} 
\glyphat{327.621}{593.948}{pxsys}{10.9091}{0} 
\glyphat{338.682}{593.948}{NewPXMI}{10.9091}{28} 
\glyphat{346.885}{597.908}{pxsys}{7.9701}{48} 
\glyphat{349.894}{593.948}{pxsys}{10.9091}{185} 
\glyphat{354.214}{593.948}{NewPXMI}{10.9091}{72} 
\glyphat{360.214}{593.948}{pxsys}{10.9091}{186} 
\glyphat{364.207}{593.948}{NewPXMI}{10.9091}{25} 
\glyphat{373.239}{593.948}{pxsys}{10.9091}{185} 
\glyphat{377.559}{593.948}{NewPXMI}{10.9091}{72} 
\glyphat{383.559}{593.948}{pxsys}{10.9091}{186} 
\glyphat{393.170}{593.948}{pxsys}{10.9091}{50} 
\glyphat{405.585}{593.948}{pxsys}{10.9091}{79} 
\glyphat{413.823}{592.220}{txmiaSTbb}{8.3925}{67} 
\glyphat{419.600}{591.024}{NewPXMI}{6.0772}{63} 
\wordat{423.939}{593.948}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{431.973}{593.948}{zpl-Regular-lf-t1}{10.9090}{24.7025}{since}
\wordat{461.416}{593.948}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{481.756}{593.948}{zpl-Regular-lf-t1}{10.9090}{34.3721}{integer}
\wordat{79.370}{579.857}{zpl-Regular-lf-t1}{10.9090}{54.4964}{coefficients}
\wordat{136.585}{579.857}{zpl-Regular-lf-t1}{10.9090}{22.7660}{have}
\wordat{162.069}{579.857}{zpl-Regular-lf-t1}{10.9090}{37.9434}{integral}
\wordat{202.741}{579.857}{zpl-Regular-lf-t1}{10.9090}{37.3110}{images.}
\wordat{243.991}{579.857}{zpl-Regular-lf-t1}{10.9090}{18.5723}{The}
\wordat{265.281}{579.857}{zpl-Regular-lf-t1}{10.9090}{43.5572}{resultant}
\wordat{311.557}{579.857}{zpl-Regular-lf-t1}{10.9090}{38.4094}{identity}
\glyphat{352.466}{579.857}{NewPXMI}{10.9091}{42} 
\glyphat{362.044}{579.857}{NewPXMI}{10.9091}{28} 
\glyphat{372.659}{579.857}{pxsys}{10.9091}{184} 
\glyphat{382.139}{579.857}{NewPXMI}{10.9091}{43} 
\glyphat{391.128}{579.857}{NewPXMI}{10.9091}{28} 
\glyphat{399.335}{583.817}{pxsys}{7.9701}{48} 
\glyphat{405.374}{579.857}{pxmiaX}{10.9091}{61} 
\glyphat{415.705}{579.857}{pxsys}{10.9091}{6} 
\glyphat{423.003}{579.857}{pxmiaX}{10.9091}{1} 
\wordat{433.236}{579.857}{zpl-Regular-lf-t1}{10.9090}{22.7216}{with}
\glyphat{458.456}{579.857}{NewPXMI}{10.9091}{42} 
\glyphat{468.143}{579.857}{NewPXMI}{10.9091}{150} 
\glyphat{472.692}{579.857}{NewPXMI}{10.9091}{43} 
\glyphat{484.485}{579.857}{pxsys}{10.9091}{50} 
\glyphat{494.107}{579.857}{txmiaSTbb}{11.4873}{90} 
\glyphat{501.126}{579.857}{pxsys}{10.9091}{187} 
\glyphat{504.726}{579.857}{NewPXMI}{10.9091}{41} 
\glyphat{512.089}{579.857}{pxsys}{10.9091}{188} 
\wordat{79.370}{565.766}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
}
\layer{
\glyphat{108.516}{565.766}{pxsys}{10.9091}{106} 
\glyphat{111.898}{565.766}{NewPXMI}{10.9091}{28} 
\glyphat{120.101}{569.726}{pxsys}{7.9701}{48} 
\glyphat{123.110}{565.766}{pxsys}{10.9091}{185} 
\glyphat{127.430}{565.766}{NewPXMI}{10.9091}{72} 
\glyphat{133.430}{565.766}{pxsys}{10.9091}{186} 
\glyphat{137.205}{565.766}{pxsys}{10.9091}{106} 
\glyphat{140.607}{564.130}{NewPXMI}{7.9701}{63} 
\glyphat{150.040}{565.766}{pxsys}{10.9091}{21} 
\glyphat{162.869}{565.766}{NewPXMI}{10.9091}{63} 
\glyphat{168.872}{569.932}{pxsys}{7.9701}{0} 
\glyphat{174.284}{569.932}{NewPXMI}{7.9701}{69} 
\glyphat{178.690}{568.736}{NewPXMI}{6.0772}{63} 
\glyphat{182.530}{569.932}{pxsys}{7.9701}{185} 
\glyphat{185.288}{569.932}{pxmiaX}{7.9701}{1} 
\glyphat{190.779}{569.932}{pxsys}{7.9701}{186} 
\wordat{194.035}{565.766}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{204.038}{565.766}{zpl-Regular-lf-t1}{10.9090}{33.6378}{Finally}
\wordat{236.530}{565.766}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{243.407}{565.766}{zpl-Regular-lf-t1}{10.9090}{47.5803}{induction}
\wordat{294.815}{565.766}{zpl-Regular-lf-t1}{10.9090}{27.3286}{using}
\wordat{325.963}{565.766}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{329.596}{565.766}{zpl-Regular-lf-t1}{10.9090}{13.6364}{2.2}
\wordat{343.232}{565.766}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{350.688}{565.766}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\glyphat{379.833}{565.766}{pxsys}{10.9091}{106} 
\glyphat{383.215}{565.766}{NewPXMI}{10.9091}{25} 
\glyphat{392.248}{565.766}{pxsys}{10.9091}{185} 
\glyphat{396.349}{565.766}{NewPXMI}{10.9091}{63} 
\glyphat{402.589}{569.726}{NewPXMI}{7.9701}{52} 
\glyphat{406.745}{565.766}{pxsys}{10.9091}{186} 
\glyphat{410.520}{565.766}{pxsys}{10.9091}{106} 
\glyphat{413.922}{564.130}{NewPXMI}{7.9701}{63} 
\glyphat{423.355}{565.766}{pxsys}{10.9091}{20} 
\glyphat{436.184}{565.766}{NewPXMI}{10.9091}{63} 
\wordat{442.187}{569.726}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{446.172}{569.726}{pxsys}{7.9701}{0} 
\glyphat{451.743}{569.726}{NewPXMI}{7.9701}{52} 
\wordat{455.899}{565.766}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{465.902}{565.766}{zpl-Regular-lf-t1}{10.9090}{20.5521}{One}
\wordat{490.282}{565.766}{zpl-Regular-lf-t1}{10.9090}{25.6261}{more}
\wordat{79.370}{551.675}{zpl-Regular-lf-t1}{10.9090}{54.2509}{application}
\wordat{136.348}{551.675}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\glyphat{148.806}{551.675}{NewPXMI}{10.9091}{63} 
\glyphat{155.045}{555.635}{NewPXMI}{7.9701}{52} 
\glyphat{159.747}{551.675}{NewPXMI}{10.9091}{72} 
\wordat{168.474}{551.675}{zpl-Regular-lf-t1}{10.9090}{32.1273}{proves}
\wordat{203.329}{551.675}{zpl-Regular-lf-t1}{10.9090}{19.5164}{(iii).}
\put(508.592,551.675){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{526.897}{zpl-Bold-lf-t1}{10.9090}{16.3636}{2.2.}
\wordat{101.188}{526.897}{zpl-Bold-lf-t1}{10.9090}{19.3964}{The}
\wordat{123.312}{526.897}{zpl-Bold-lf-t1}{10.9090}{31.5164}{global}
\wordat{157.556}{526.897}{zpl-Bold-lf-t1}{10.9090}{51.3383}{inequality}
\wordat{79.370}{508.821}{zpl-Regular-lf-t1}{10.9090}{14.9439}{Fix}
\wordat{97.240}{508.821}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{105.719}{508.821}{zpl-Regular-lf-t1}{10.9090}{40.3920}{nonzero}
\wordat{149.027}{508.821}{zpl-Regular-lf-t1}{10.9090}{19.4839}{row}
\glyphat{171.755}{508.821}{NewPXMI}{10.9091}{71} 
\glyphat{181.050}{508.821}{pxsys}{10.9091}{50} 
\glyphat{190.933}{508.821}{pxsys}{10.9091}{79} 
\wordat{199.839}{512.902}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{199.333}{504.701}{NewPXMI}{7.9701}{32} 
\wordat{205.513}{508.821}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{212.812}{508.821}{zpl-Regular-lf-t1}{10.9090}{15.7562}{Let}
\glyphat{231.702}{508.821}{NewPXMI}{10.9091}{33} 
\wordat{240.795}{508.821}{zpl-Regular-lf-t1}{10.9090}{11.4834}{be}
\wordat{255.194}{508.821}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{263.684}{508.821}{zpl-Regular-lf-t1}{10.9090}{32.3915}{matrix}
\wordat{298.991}{508.821}{zpl-Regular-lf-t1}{10.9090}{21.3755}{over}
\glyphat{323.288}{508.821}{pxsys}{10.9091}{79} 
\glyphat{331.683}{507.185}{NewPXMI}{7.9701}{32} 
\wordat{340.783}{508.821}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{366.487}{508.821}{zpl-Regular-lf-t1}{10.9090}{18.5492}{two}
\wordat{387.952}{508.821}{zpl-Regular-lf-t1}{10.9090}{44.7650}{columns.}
\wordat{437.234}{508.821}{zpl-Regular-lf-t1}{10.9090}{37.2207}{Among}
\wordat{477.370}{508.821}{zpl-Regular-lf-t1}{10.9090}{11.5835}{its}
\wordat{491.869}{508.821}{zpl-Regular-lf-t1}{10.9090}{24.0349}{rows}
\wordat{79.370}{494.730}{zpl-Regular-lf-t1}{10.9090}{36.5511}{include}
\glyphat{118.754}{494.730}{NewPXMI_gnu}{10.9091}{31} 
\glyphat{124.863}{494.730}{NewPXMI}{10.9091}{71} 
\wordat{133.587}{494.730}{zpl-Regular-lf-t1}{10.9090}{13.9406}{for}
\wordat{150.251}{494.730}{zpl-Regular-lf-t1}{10.9090}{22.2008}{each}
\glyphat{175.288}{494.730}{NewPXMI_gnu}{10.9091}{31} 
\glyphat{184.103}{494.730}{pxsys}{10.9091}{50} 
\wordat{193.724}{494.730}{zpl-Regular-lf-t1}{10.9090}{16.9527}{Gal}
\glyphat{210.677}{494.730}{pxsys}{10.9091}{185} 
\glyphat{214.670}{494.730}{NewPXMI}{10.9091}{32} 
\glyphat{222.448}{494.730}{pxsys}{10.9091}{157} 
\glyphat{227.728}{494.730}{txmiaSTbb}{11.4873}{81} 
\glyphat{236.011}{494.730}{pxsys}{10.9091}{186} 
\wordat{239.789}{494.730}{zpl-Regular-lf-t1}{10.9090}{2.7682}{.}
\wordat{246.499}{494.730}{zpl-Regular-lf-t1}{10.9090}{53.8246}{Coincident}
\wordat{303.048}{494.730}{zpl-Regular-lf-t1}{10.9090}{51.8094}{conjugates}
\wordat{357.581}{494.730}{zpl-Regular-lf-t1}{10.9090}{21.0271}{may}
\wordat{381.332}{494.730}{zpl-Regular-lf-t1}{10.9090}{16.6755}{use}
\wordat{400.731}{494.730}{zpl-Regular-lf-t1}{10.9090}{15.5240}{the}
\wordat{418.979}{494.730}{zpl-Regular-lf-t1}{10.9090}{25.3123}{same}
\wordat{447.015}{494.730}{zpl-Regular-lf-t1}{10.9090}{21.1711}{row.}
\wordat{472.117}{494.730}{zpl-Regular-lf-t1}{10.9090}{20.4513}{One}
\wordat{495.292}{494.730}{zpl-Regular-lf-t1}{10.9090}{21.0382}{may}
}
\layer{
\wordat{79.370}{480.639}{zpl-Regular-lf-t1}{10.9090}{35.3988}{include}
\wordat{117.482}{480.639}{zpl-Regular-lf-t1}{10.9090}{41.9402}{arbitrary}
\wordat{162.146}{480.639}{zpl-Regular-lf-t1}{10.9090}{33.5436}{further}
\wordat{198.413}{480.639}{zpl-Regular-lf-t1}{10.9090}{25.8225}{rows,}
\wordat{226.960}{480.639}{zpl-Regular-lf-t1}{10.9090}{41.2753}{followed}
\wordat{270.959}{480.639}{zpl-Regular-lf-t1}{10.9090}{11.5601}{by}
\wordat{285.242}{480.639}{zpl-Regular-lf-t1}{10.9090}{17.8549}{two}
\wordat{305.810}{480.639}{zpl-Regular-lf-t1}{10.9090}{20.5894}{zero}
\wordat{329.124}{480.639}{zpl-Regular-lf-t1}{10.9090}{25.8225}{rows.}
\wordat{358.882}{480.639}{zpl-Regular-lf-t1}{10.9090}{15.7852}{For}
\wordat{377.380}{480.639}{zpl-Regular-lf-t1}{10.9090}{40.1064}{complex}
\wordat{420.199}{480.639}{zpl-Regular-lf-t1}{10.9090}{58.6476}{embeddings}
\glyphat{481.895}{480.639}{NewPXMI_gnu}{10.9091}{30} 
\wordat{490.973}{480.639}{zpl-Regular-lf-t1}{10.9090}{24.9325}{write}
\glyphat{185.905}{452.250}{NewPXMI}{10.9091}{34} 
\glyphat{196.551}{450.614}{NewPXMI_gnu}{7.9701}{30} 
\glyphat{204.726}{452.250}{pxmiaX}{10.9091}{61} 
\glyphat{215.275}{452.250}{NewPXMI}{10.9091}{30} 
\wordat{219.015}{450.614}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{225.922}{452.250}{pxsys}{10.9091}{184} 
\glyphat{235.642}{452.250}{pxsys}{10.9091}{185} 
\glyphat{239.744}{452.250}{NewPXMI_gnu}{10.9091}{30} 
\glyphat{246.322}{452.250}{NewPXMI}{10.9091}{33} 
\glyphat{252.497}{452.250}{pxsys}{10.9091}{186} 
\glyphat{256.273}{456.755}{pxsys}{7.9701}{3} 
\glyphat{259.872}{452.250}{pxsys}{10.9091}{185} 
\glyphat{263.974}{452.250}{NewPXMI_gnu}{10.9091}{30} 
\glyphat{270.552}{452.250}{NewPXMI}{10.9091}{33} 
\glyphat{276.727}{452.250}{pxsys}{10.9091}{186} 
\glyphat{280.828}{452.250}{NewPXMI}{10.9091}{150} 
\glyphat{307.741}{452.250}{NewPXMI}{10.9091}{31} 
\glyphat{315.105}{452.250}{pxmiaX}{10.9091}{61} 
\wordat{325.436}{452.250}{zpl-Regular-lf-t1}{10.9090}{13.7236}{Av}
\glyphat{339.400}{450.614}{NewPXMI_gnu}{7.9701}{30} 
\wordat{347.559}{459.635}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{347.559}{444.766}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{356.027}{452.250}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{373.045}{452.250}{zpl-Regular-lf-t1}{10.9090}{15.4473}{det}
\glyphat{390.740}{452.250}{NewPXMI}{10.9091}{34} 
\glyphat{401.390}{450.613}{NewPXMI_gnu}{7.9701}{30} 
\glyphat{406.862}{452.250}{NewPXMI}{10.9091}{150} 
\wordat{78.912}{426.424}{zpl-Regular-lf-t1}{10.9090}{30.8114}{where}
\wordat{112.995}{426.424}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{131.867}{426.424}{zpl-Regular-lf-t1}{10.9090}{18.1486}{star}
\wordat{153.287}{426.424}{zpl-Regular-lf-t1}{10.9090}{38.1888}{denotes}
\wordat{194.747}{426.424}{zpl-Regular-lf-t1}{10.9090}{47.3577}{conjugate}
\wordat{245.376}{426.424}{zpl-Regular-lf-t1}{10.9090}{47.4244}{transpose}
\wordat{296.083}{426.424}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{318.193}{426.424}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{337.065}{426.424}{zpl-Regular-lf-t1}{10.9090}{37.4544}{average}
\wordat{377.791}{426.424}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{389.018}{426.424}{zpl-Regular-lf-t1}{10.9090}{21.3866}{over}
\wordat{413.676}{426.424}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{428.987}{426.424}{zpl-Regular-lf-t1}{10.9090}{60.8550}{embeddings}
\wordat{493.125}{426.424}{zpl-Regular-lf-t1}{10.9090}{22.7776}{with}
\wordat{79.370}{412.333}{zpl-Regular-lf-t1}{10.9090}{26.5418}{equal}
\wordat{108.639}{412.333}{zpl-Regular-lf-t1}{10.9090}{35.7600}{weight.}
\wordat{148.337}{412.333}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{167.123}{412.333}{zpl-Regular-lf-t1}{10.9090}{11.8036}{an}
\wordat{181.654}{412.333}{zpl-Regular-lf-t1}{10.9090}{33.6873}{integer}
\wordat{218.068}{412.333}{zpl-Regular-lf-t1}{10.9090}{19.0909}{row}
\glyphat{240.214}{412.333}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{250.065}{412.333}{pxmiaX}{10.9091}{60} 
\wordat{260.396}{412.333}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{268.577}{412.333}{zpl-Regular-lf-t1}{10.9090}{13.4073}{set}
\glyphat{189.479}{382.076}{NewPXMI}{10.9091}{40} 
\glyphat{195.872}{382.076}{pxsys}{10.9091}{185} 
\glyphat{199.974}{382.076}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{206.792}{382.076}{pxsys}{10.9091}{186} 
\glyphat{213.599}{382.076}{pxmiaX}{10.9091}{61} 
\wordat{223.930}{382.076}{zpl-Regular-lf-t1}{10.9090}{13.7236}{Av}
\glyphat{237.887}{380.440}{NewPXMI_gnu}{7.9701}{30} 
\glyphat{245.769}{398.290}{txexs}{11.4873}{18} 
\wordat{251.435}{389.462}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{251.435}{374.592}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\wordat{259.903}{382.076}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{276.921}{382.076}{zpl-Regular-lf-t1}{10.9090}{15.4473}{det}
\glyphat{294.616}{382.076}{NewPXMI}{10.9091}{34} 
\glyphat{305.265}{380.440}{NewPXMI_gnu}{7.9701}{30} 
\glyphat{312.834}{382.076}{pxsys}{10.9091}{184} 
\wordat{323.752}{389.462}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{323.752}{374.592}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{332.220}{382.076}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{347.416}{382.076}{pxsys}{10.9091}{185} 
\glyphat{351.518}{382.076}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{358.773}{382.076}{NewPXMI}{10.9091}{34} 
\glyphat{369.726}{386.582}{pxsys}{7.9701}{0} 
\wordat{375.058}{386.582}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{369.419}{379.382}{NewPXMI_gnu}{7.9701}{30} 
\glyphat{379.868}{382.076}{NewPXMI_gnu}{10.9091}{13} 
\wordat{386.686}{386.582}{cmss10}{7.9700}{4.5775}{T}
\glyphat{391.837}{382.076}{pxsys}{10.9091}{186} 
\glyphat{395.841}{398.290}{txexs}{11.4873}{19} 
\glyphat{402.993}{382.076}{NewPXMI}{10.9091}{149} 
\wordat{496.091}{382.076}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(2.3)}
\wordat{79.370}{352.833}{zpl-Regular-lf-t1}{10.9090}{22.5273}{Both}
\wordat{104.625}{352.833}{zpl-Regular-lf-t1}{10.9090}{52.2982}{logarithms}
\wordat{159.650}{352.833}{zpl-Regular-lf-t1}{10.9090}{14.9891}{are}
\wordat{177.366}{352.833}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{189.683}{352.833}{zpl-Regular-lf-t1}{10.9090}{37.9964}{positive}
}
\layer{
\wordat{230.407}{352.833}{zpl-Regular-lf-t1}{10.9090}{25.5164}{reals.}
\wordat{92.387}{338.742}{zpl-Regular-lf-t1}{10.9090}{11.6073}{At}
\wordat{106.722}{338.742}{zpl-Regular-lf-t1}{10.9090}{21.8727}{each}
\wordat{131.322}{338.742}{zpl-Regular-lf-t1}{10.9090}{24.9055}{finite}
\wordat{158.954}{338.742}{zpl-Regular-lf-t1}{10.9090}{25.2546}{place}
\wordat{186.936}{338.742}{zpl-Regular-lf-t1}{10.9090}{32.9564}{choose}
\wordat{222.620}{338.742}{zpl-Regular-lf-t1}{10.9090}{33.6873}{integer}
\wordat{259.034}{338.742}{zpl-Regular-lf-t1}{10.9090}{23.5527}{rows}
\glyphat{285.642}{338.742}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{292.539}{337.106}{NewPXMI}{7.9701}{69} 
\glyphat{297.748}{338.742}{NewPXMI}{10.9091}{150} 
\glyphat{302.624}{338.742}{NewPXMI_gnu}{10.9091}{14} 
\glyphat{308.624}{337.106}{NewPXMI}{7.9701}{69} 
\wordat{316.233}{338.742}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\wordat{341.302}{338.742}{zpl-Regular-lf-t1}{10.9090}{15.4473}{det}
\glyphat{356.749}{338.742}{pxsys}{10.9091}{185} 
\glyphat{360.851}{338.742}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{367.749}{337.106}{NewPXMI}{7.9701}{69} 
\glyphat{372.957}{338.742}{NewPXMI}{10.9091}{150} 
\glyphat{377.833}{338.742}{NewPXMI_gnu}{10.9091}{14} 
\glyphat{383.834}{337.106}{NewPXMI}{7.9701}{69} 
\glyphat{388.715}{338.742}{pxsys}{10.9091}{186} 
\glyphat{395.522}{338.742}{pxmiaX}{10.9091}{61} 
\wordat{405.853}{338.742}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{411.308}{338.742}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{416.762}{338.742}{zpl-Regular-lf-t1}{10.9090}{33.4146}{subject}
\wordat{452.904}{338.742}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\glyphat{195.700}{315.324}{NewPXMI}{10.9091}{49} 
\glyphat{201.158}{313.687}{NewPXMI}{7.9701}{69} 
\glyphat{209.070}{315.324}{pxmiaX}{10.9091}{61} 
\wordat{219.401}{315.324}{zpl-Regular-lf-t1}{10.9090}{15.4473}{det}
\glyphat{234.848}{315.324}{pxsys}{10.9091}{185} 
\glyphat{238.950}{315.324}{NewPXMI}{10.9091}{71} 
\glyphat{245.277}{315.324}{NewPXMI}{10.9091}{150} 
\glyphat{250.143}{315.324}{NewPXMI_gnu}{10.9091}{14} 
\glyphat{256.151}{313.687}{NewPXMI}{7.9701}{69} 
\glyphat{261.032}{315.324}{pxsys}{10.9091}{186} 
\glyphat{267.839}{315.324}{pxmiaX}{10.9091}{60} 
\wordat{278.170}{315.324}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{283.952}{315.324}{NewPXMI}{10.9091}{150} 
\glyphat{310.854}{315.324}{NewPXMI}{10.9091}{73} 
\glyphat{316.107}{313.687}{NewPXMI}{7.9701}{69} 
\glyphat{324.019}{315.324}{pxmiaX}{10.9091}{61} 
\wordat{334.350}{315.324}{zpl-Regular-lf-t1}{10.9090}{15.4473}{det}
\glyphat{349.797}{315.324}{pxsys}{10.9091}{185} 
\glyphat{353.899}{315.324}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{360.794}{313.687}{NewPXMI}{7.9701}{69} 
\glyphat{366.003}{315.324}{NewPXMI}{10.9091}{150} 
\glyphat{371.098}{315.324}{NewPXMI}{10.9091}{71} 
\glyphat{377.098}{315.324}{pxsys}{10.9091}{186} 
\glyphat{380.872}{315.324}{pxsys}{10.9091}{157} 
\glyphat{386.261}{315.324}{NewPXMI}{10.9091}{49} 
\glyphat{391.716}{313.687}{NewPXMI}{7.9701}{69} 
\glyphat{396.772}{315.324}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{291.905}{zpl-Regular-lf-t1}{10.9090}{35.4530}{Choose}
\wordat{117.542}{291.905}{zpl-Regular-lf-t1}{10.9090}{58.6172}{nonnegative}
\wordat{178.878}{291.905}{zpl-Regular-lf-t1}{10.9090}{42.2825}{numbers}
\glyphat{223.997}{291.905}{NewPXMI}{10.9091}{70} 
\glyphat{232.280}{290.269}{NewPXMI}{7.9701}{69} 
\glyphat{237.489}{291.905}{NewPXMI}{10.9091}{150} 
\glyphat{242.147}{291.905}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{249.085}{290.269}{NewPXMI}{7.9701}{69} 
\wordat{256.691}{291.905}{zpl-Regular-lf-t1}{10.9090}{22.0961}{with}
\glyphat{281.622}{291.905}{NewPXMI}{10.9091}{70} 
\glyphat{289.905}{290.269}{NewPXMI}{7.9701}{69} 
\glyphat{294.678}{291.905}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{301.619}{290.269}{NewPXMI}{7.9701}{69} 
\glyphat{309.531}{291.905}{pxmiaX}{10.9091}{61} 
\wordat{319.862}{291.905}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{325.314}{291.905}{zpl-Regular-lf-t1}{10.9090}{2.6973}{,}
\wordat{330.741}{291.905}{zpl-Regular-lf-t1}{10.9090}{11.6738}{all}
\wordat{345.134}{291.905}{zpl-Regular-lf-t1}{10.9090}{20.7151}{zero}
\wordat{368.578}{291.905}{zpl-Regular-lf-t1}{10.9090}{35.3882}{outside}
\wordat{406.685}{291.905}{zpl-Regular-lf-t1}{10.9090}{5.3946}{a}
\wordat{414.799}{291.905}{zpl-Regular-lf-t1}{10.9090}{24.6315}{finite}
\wordat{442.160}{291.905}{zpl-Regular-lf-t1}{10.9090}{15.9571}{set.}
\wordat{462.055}{291.905}{zpl-Regular-lf-t1}{10.9090}{15.2450}{We}
\wordat{480.030}{291.905}{zpl-Regular-lf-t1}{10.9090}{37.2439}{require,}
\wordat{79.370}{277.814}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{95.832}{277.814}{zpl-Regular-lf-t1}{10.9090}{26.6073}{every}
\wordat{125.166}{277.814}{zpl-Regular-lf-t1}{10.9090}{22.6037}{local}
\wordat{150.497}{277.814}{zpl-Regular-lf-t1}{10.9090}{21.6436}{map}
\wordat{174.868}{277.814}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\glyphat{186.716}{277.814}{NewPXMI}{10.9091}{69} 
\wordat{192.716}{277.814}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{210.176}{254.396}{pxsys}{10.9091}{106} 
\glyphat{213.667}{254.396}{NewPXMI}{10.9091}{73} 
\glyphat{218.917}{252.759}{NewPXMI}{7.9701}{69} 
\glyphat{223.799}{254.396}{pxsys}{10.9091}{106} 
\glyphat{227.042}{252.759}{NewPXMI}{7.9701}{69} 
\glyphat{234.954}{254.396}{pxsys}{10.9091}{20} 
\glyphat{246.267}{254.396}{NewPXMI}{10.9091}{52} 
\glyphat{251.272}{258.901}{pxsys}{7.9701}{0} 
\glyphat{256.684}{258.901}{NewPXMI}{7.9701}{70} 
\glyphat{262.738}{257.706}{NewPXMI}{6.0772}{69} 
\glyphat{267.404}{254.396}{NewPXMI}{10.9091}{150} 
\glyphat{293.989}{254.396}{pxsys}{10.9091}{106} 
\glyphat{297.371}{254.396}{NewPXMI}{10.9091}{25} 
\glyphat{306.404}{254.396}{pxsys}{10.9091}{185} 
\glyphat{310.506}{254.396}{NewPXMI}{10.9091}{73} 
}
\layer{
\glyphat{315.753}{252.759}{NewPXMI}{7.9701}{69} 
\glyphat{320.634}{254.396}{pxsys}{10.9091}{186} 
\glyphat{324.409}{254.396}{pxsys}{10.9091}{106} 
\glyphat{327.811}{252.759}{NewPXMI}{7.9701}{63} 
\glyphat{335.723}{254.396}{pxsys}{10.9091}{20} 
\glyphat{347.036}{254.396}{NewPXMI}{10.9091}{52} 
\glyphat{352.041}{258.901}{pxsys}{7.9701}{0} 
\glyphat{357.453}{258.901}{NewPXMI}{7.9701}{70} 
\glyphat{363.507}{257.706}{NewPXMI}{6.0772}{69} 
\glyphat{367.347}{258.901}{pxsys}{7.9701}{184} 
\glyphat{372.599}{258.901}{NewPXMI_gnu}{7.9701}{23} 
\glyphat{377.674}{257.706}{NewPXMI}{6.0772}{69} 
\glyphat{382.187}{254.396}{NewPXMI}{10.9091}{149} 
\wordat{496.100}{254.396}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(2.4)}
\wordat{79.370}{230.977}{zpl-Regular-lf-t1}{10.9090}{16.7236}{Put}
\glyphat{98.603}{230.977}{NewPXMI}{10.9091}{44} 
\glyphat{112.981}{230.977}{pxmiaX}{10.9091}{61} 
\glyphat{123.307}{239.023}{txexs}{11.4873}{205} 
\glyphat{132.670}{228.446}{NewPXMI}{7.9701}{69} 
\glyphat{139.588}{230.977}{NewPXMI}{10.9091}{61} 
\glyphat{145.952}{229.341}{NewPXMI}{7.9701}{69} 
\glyphat{150.942}{230.977}{NewPXMI}{10.9091}{70} 
\glyphat{159.226}{229.341}{NewPXMI}{7.9701}{69} 
\wordat{166.835}{230.977}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{188.031}{230.977}{pxmiaX}{10.9091}{3} 
\glyphat{199.290}{230.977}{pxmiaX}{10.9091}{61} 
\glyphat{209.615}{239.023}{txexs}{11.4873}{205} 
\glyphat{218.978}{228.446}{NewPXMI}{7.9701}{69} 
\glyphat{225.896}{230.977}{NewPXMI}{10.9091}{61} 
\glyphat{232.260}{229.341}{NewPXMI}{7.9701}{69} 
\glyphat{237.032}{230.977}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{243.974}{229.341}{NewPXMI}{7.9701}{69} 
\wordat{248.855}{230.977}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{209.460}{zpl-Bold-lf-t1}{10.9090}{40.3492}{Spectral}
\wordat{122.441}{209.460}{zpl-Bold-lf-t1}{10.9090}{26.8814}{input}
\wordat{152.044}{209.460}{zpl-Bold-lf-t1}{10.9090}{13.5546}{2.2}
\wordat{168.331}{209.460}{zpl-Regular-lf-t1}{10.9090}{10.2581}{(T}
\wordat{177.440}{209.460}{zpl-Regular-lf-t1}{10.9090}{54.4568}{wo-column}
\wordat{234.618}{209.460}{zpl-Regular-lf-t1}{10.9090}{65.7775}{specialization}
\wordat{303.118}{209.460}{zpl-Regular-lf-t1}{10.9090}{9.5316}{of}
\wordat{315.371}{209.460}{zpl-Regular-lf-t1}{10.9090}{3.6109}{[}
\wordat{318.986}{209.460}{zpl-Regular-lf-t1}{10.9090}{10.9091}{28}
\wordat{329.895}{209.460}{zpl-Regular-lf-t1}{10.9090}{7.2219}{])}
\wordat{337.117}{209.460}{zpl-Bold-lf-t1}{10.9090}{2.7109}{.}
\wordat{344.740}{209.460}{zpl-Italic-lf-t1}{10.9090}{13.8582}{Let}
\glyphat{361.101}{209.460}{NewPXMI}{10.9091}{41} 
\glyphat{371.497}{209.460}{pxsys}{10.9091}{21} 
\wordat{382.483}{209.460}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{387.932}{209.460}{zpl-Italic-lf-t1}{10.9090}{2.7109}{,}
\glyphat{393.586}{209.460}{NewPXMI}{10.9091}{39} 
\glyphat{404.222}{209.460}{pxmiaX}{10.9091}{61} 
\glyphat{414.335}{209.460}{NewPXMI}{10.9091}{41} 
\glyphat{424.110}{209.460}{pxsys}{10.9091}{0} 
\wordat{433.830}{209.460}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{439.282}{209.460}{zpl-Italic-lf-t1}{10.9090}{2.7109}{.}
\wordat{445.929}{209.460}{zpl-Italic-lf-t1}{10.9090}{36.1526}{Suppose}
\wordat{484.804}{209.460}{zpl-Italic-lf-t1}{10.9090}{21.1451}{there}
\wordat{508.670}{209.460}{zpl-Italic-lf-t1}{10.9090}{7.2327}{is}
\wordat{79.370}{195.369}{zpl-Italic-lf-t1}{10.9090}{4.8436}{a}
\wordat{86.941}{195.369}{zpl-Italic-lf-t1}{10.9090}{34.1564}{number}
\glyphat{123.934}{195.369}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{133.490}{195.369}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{144.279}{195.369}{NewPXMI}{10.9091}{39} 
\wordat{154.610}{195.369}{zpl-Italic-lf-t1}{10.9090}{19.9855}{such}
\wordat{177.323}{195.369}{zpl-Italic-lf-t1}{10.9090}{17.2909}{that}
\wordat{197.341}{195.369}{zpl-Italic-lf-t1}{10.9090}{11.9564}{for}
\wordat{212.025}{195.369}{zpl-Italic-lf-t1}{10.9090}{23.6400}{every}
\wordat{238.392}{195.369}{zpl-Italic-lf-t1}{10.9090}{72.1309}{one-dimensional}
\glyphat{313.468}{195.369}{NewPXMI}{10.9091}{32} 
\wordat{321.247}{195.369}{zpl-Italic-lf-t1}{10.9090}{42.2182}{-subspace}
\glyphat{365.974}{195.369}{NewPXMI}{10.9091}{42} 
\wordat{378.061}{195.369}{zpl-Italic-lf-t1}{10.9090}{7.8763}{of}
\glyphat{388.883}{195.369}{NewPXMI}{10.9091}{32} 
\wordat{396.655}{199.329}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{401.138}{195.369}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{241.850}{170.225}{NewPXMI}{10.9091}{44} 
\glyphat{253.195}{170.225}{pxsys}{10.9091}{157} 
\wordat{258.475}{170.225}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{266.352}{170.225}{pxsys}{10.9091}{0} 
\glyphat{282.014}{181.985}{txexs}{11.4873}{213} 
\glyphat{276.157}{156.874}{NewPXMI}{7.9701}{69} 
\wordat{280.541}{156.874}{zpl-Regular-lf-t1}{7.9700}{1.9925}{:}
\glyphat{282.772}{156.874}{NewPXMI_gnu}{7.9701}{13} 
\glyphat{287.814}{155.678}{NewPXMI}{6.0772}{69} 
\glyphat{291.655}{156.874}{pxsys}{7.9701}{50} 
\glyphat{296.310}{156.874}{NewPXMI}{7.9701}{42} 
\glyphat{305.184}{170.225}{NewPXMI}{10.9091}{61} 
\glyphat{311.547}{168.589}{NewPXMI}{7.9701}{69} 
\glyphat{316.538}{170.225}{NewPXMI}{10.9091}{70} 
\glyphat{324.821}{168.589}{NewPXMI}{7.9701}{69} 
\glyphat{332.733}{170.225}{pxsys}{10.9091}{21} 
\glyphat{343.828}{170.225}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{350.297}{170.225}{NewPXMI}{10.9091}{149} 
\wordat{496.097}{170.225}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(2.5)}
\wordat{78.945}{136.232}{zpl-Italic-lf-t1}{10.9090}{28.2218}{Under}
\wordat{109.894}{136.232}{zpl-Italic-lf-t1}{10.9090}{13.0582}{the}
\wordat{125.680}{136.232}{zpl-Italic-lf-t1}{10.9090}{42.3600}{preceding}
\wordat{170.767}{136.232}{zpl-Italic-lf-t1}{10.9090}{49.5600}{hypotheses,}
\glyphat{188.817}{122.924}{txexs}{11.4873}{213} 
\glyphat{194.263}{98.423}{NewPXMI}{7.9701}{69} 
}
\layer{
\glyphat{206.050}{111.164}{NewPXMI}{10.9091}{61} 
\glyphat{212.413}{109.528}{NewPXMI}{7.9701}{69} 
\glyphat{217.404}{111.164}{NewPXMI}{10.9091}{70} 
\glyphat{225.687}{109.528}{NewPXMI}{7.9701}{69} 
\glyphat{231.488}{119.924}{txexs}{11.4873}{0} 
\wordat{236.903}{111.164}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{253.703}{111.164}{NewPXMI}{10.9091}{41} 
\glyphat{263.488}{111.164}{pxsys}{10.9091}{0} 
\glyphat{273.318}{111.164}{NewPXMI}{10.9091}{40} 
\glyphat{279.710}{111.164}{pxsys}{10.9091}{185} 
\glyphat{283.812}{111.164}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{290.711}{109.528}{NewPXMI}{7.9701}{69} 
\glyphat{295.593}{111.164}{pxsys}{10.9091}{186} 
\glyphat{299.597}{119.924}{txexs}{11.4873}{1} 
\glyphat{306.914}{111.164}{pxsys}{10.9091}{20} 
\glyphat{318.118}{111.164}{NewPXMI}{10.9091}{39} 
\glyphat{326.638}{119.924}{txexs}{11.4873}{0} 
\glyphat{330.562}{111.164}{NewPXMI}{10.9091}{31} 
\glyphat{337.326}{111.164}{pxsys}{10.9091}{184} 
\wordat{347.046}{111.164}{zpl-Regular-lf-t1}{10.9090}{5.4546}{6}
\wordat{354.322}{111.164}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{371.122}{111.164}{NewPXMI}{10.9091}{41} 
\glyphat{380.907}{111.164}{pxsys}{10.9091}{184} 
\glyphat{390.627}{111.164}{pxmiaX}{10.9091}{3} 
\glyphat{399.085}{119.924}{txexs}{11.4873}{1} 
\glyphat{403.546}{111.164}{NewPXMI}{10.9091}{149} 
\wordat{496.099}{111.164}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(2.6)}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(347.559,454.884){\rule{5.455bp}{0.644bp}}
\put(251.435,384.710){\rule{5.455bp}{0.644bp}}
\put(323.752,384.710){\rule{5.455bp}{0.644bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(145.542,646.949){\hyperlink{sheet5}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(225.111,646.949){\hyperlink{sheet5}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(485.749,632.858){\hyperlink{sheet5}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(328.600,562.403){\hyperlink{sheet5}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(317.990,208.229){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.602bp}}}}
}}
\finishsheet
\startsheet{7}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{511.425}{780.751}{zpl-Regular-lf-t1}{8.9660}{4.4832}{7}
\wordat{79.370}{751.561}{zpl-Italic-lf-t1}{10.9090}{45.0546}{Reduction}
\wordat{127.152}{751.561}{zpl-Italic-lf-t1}{10.9090}{8.2582}{to}
\wordat{138.137}{751.561}{zpl-Italic-lf-t1}{10.9090}{13.0582}{the}
\wordat{153.923}{751.561}{zpl-Italic-lf-t1}{10.9090}{20.5855}{cited}
\wordat{177.236}{751.561}{zpl-Italic-lf-t1}{10.9090}{37.3309}{theorem.}
\wordat{220.021}{751.561}{zpl-Regular-lf-t1}{10.9090}{17.9714}{Use}
\wordat{239.842}{751.561}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{256.680}{751.561}{zpl-Regular-lf-t1}{10.9090}{24.0118}{band}
\glyphat{282.546}{751.561}{pxsys}{10.9091}{187} 
\wordat{286.364}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{291.819}{751.561}{pxsys}{10.9091}{157} 
\glyphat{296.881}{751.561}{NewPXMI}{10.9091}{41} 
\glyphat{304.571}{751.561}{NewPXMI}{10.9091}{150} 
\wordat{309.339}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{314.793}{751.561}{pxsys}{10.9091}{186} 
\wordat{318.564}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{323.257}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{334.504}{751.561}{zpl-Regular-lf-t1}{10.9090}{54.5771}{logarithmic}
\wordat{390.941}{751.561}{zpl-Regular-lf-t1}{10.9090}{30.2660}{length}
\wordat{423.056}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{439.856}{751.561}{NewPXMI}{10.9091}{41} 
\wordat{449.066}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{469.015}{751.561}{zpl-Regular-lf-t1}{10.9090}{46.8904}{reciprocal}
\wordat{78.912}{737.470}{zpl-Regular-lf-t1}{10.9090}{28.4271}{width}
\glyphat{109.823}{737.470}{NewPXMI}{10.9091}{39} 
\wordat{117.426}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{123.883}{737.470}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{144.046}{737.470}{zpl-Regular-lf-t1}{10.9090}{24.3326}{three}
\wordat{170.635}{737.470}{zpl-Regular-lf-t1}{10.9090}{53.1018}{parameters}
\wordat{226.003}{737.470}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{237.592}{737.470}{zpl-Regular-lf-t1}{10.9090}{14.9994}{the}
\wordat{254.847}{737.470}{zpl-Regular-lf-t1}{10.9090}{22.9962}{cited}
\wordat{280.110}{737.470}{zpl-Regular-lf-t1}{10.9090}{46.1099}{definition}
\wordat{328.486}{737.470}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{340.139}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{347.751}{737.470}{zpl-Regular-lf-t1}{10.9090}{17.7897}{flag}
\wordat{367.797}{737.470}{zpl-Regular-lf-t1}{10.9090}{14.6893}{are}
\glyphat{384.752}{737.470}{pxsys}{10.9091}{185} 
\glyphat{388.636}{737.470}{NewPXMI}{10.9091}{70} 
\glyphat{397.385}{737.470}{NewPXMI}{10.9091}{150} 
\glyphat{402.479}{737.470}{NewPXMI}{10.9091}{50} 
\glyphat{407.792}{737.470}{NewPXMI}{10.9091}{150} 
\glyphat{412.876}{737.470}{NewPXMI}{10.9091}{51} 
\glyphat{418.658}{737.470}{pxsys}{10.9091}{186} 
\glyphat{425.465}{737.470}{pxmiaX}{10.9091}{61} 
\glyphat{435.796}{737.470}{pxsys}{10.9091}{185} 
\glyphat{439.679}{737.470}{NewPXMI}{10.9091}{70} 
\glyphat{447.961}{735.833}{NewPXMI}{7.9701}{69} 
\glyphat{453.170}{737.470}{NewPXMI}{10.9091}{150} 
\glyphat{458.046}{737.470}{NewPXMI}{10.9091}{70} 
\glyphat{466.326}{735.833}{NewPXMI}{7.9701}{69} 
\glyphat{471.535}{737.470}{NewPXMI}{10.9091}{150} 
\glyphat{476.411}{737.470}{NewPXMI}{10.9091}{70} 
\glyphat{484.691}{735.833}{NewPXMI}{7.9701}{69} 
\glyphat{490.964}{737.470}{pxsys}{10.9091}{0} 
\glyphat{499.549}{737.470}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{506.486}{735.833}{NewPXMI}{7.9701}{69} 
\glyphat{511.367}{737.470}{pxsys}{10.9091}{186} 
\wordat{515.142}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{79.370}{723.379}{zpl-Regular-lf-t1}{10.9090}{25.9902}{Local}
\wordat{108.098}{723.379}{zpl-Regular-lf-t1}{10.9090}{49.2749}{exponents}
\wordat{160.100}{723.379}{zpl-Regular-lf-t1}{10.9090}{14.9291}{are}
\wordat{177.768}{723.379}{zpl-Regular-lf-t1}{10.9090}{37.5836}{divided}
\wordat{218.089}{723.379}{zpl-Regular-lf-t1}{10.9090}{11.7238}{by}
\wordat{232.544}{723.379}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{249.889}{723.379}{NewPXMI}{10.9091}{63} 
\wordat{255.885}{723.379}{zpl-Regular-lf-t1}{10.9090}{2.7164}{,}
\wordat{261.339}{723.379}{zpl-Regular-lf-t1}{10.9090}{10.5395}{so}
\wordat{274.617}{723.379}{zpl-Regular-lf-t1}{10.9090}{19.0037}{that}
\glyphat{296.679}{723.379}{NewPXMI}{10.9091}{63} 
\glyphat{302.679}{727.339}{pxsys}{7.9701}{0} 
\glyphat{308.250}{727.339}{NewPXMI}{7.9701}{50} 
\glyphat{311.892}{727.339}{pxsys}{7.9701}{157} 
\wordat{315.750}{727.339}{zpl-Regular-lf-t1}{7.9700}{11.1024}{log}
\glyphat{328.422}{727.339}{NewPXMI}{7.9701}{63} 
\glyphat{336.342}{723.379}{pxmiaX}{10.9091}{61} 
\glyphat{347.011}{723.379}{NewPXMI}{10.9091}{52} 
\glyphat{352.015}{727.339}{pxsys}{7.9701}{0} 
\glyphat{357.586}{727.339}{NewPXMI}{7.9701}{50} 
\wordat{364.461}{723.379}{zpl-Regular-lf-t1}{10.9090}{18.3952}{and}
\wordat{385.594}{723.379}{zpl-Regular-lf-t1}{10.9090}{39.3874}{likewise}
\wordat{427.709}{723.379}{zpl-Regular-lf-t1}{10.9090}{13.6796}{for}
\glyphat{444.453}{723.379}{NewPXMI}{10.9091}{51} 
\wordat{450.235}{723.379}{zpl-Regular-lf-t1}{10.9090}{2.7164}{.}
\wordat{456.917}{723.379}{zpl-Regular-lf-t1}{10.9090}{18.1888}{The}
\wordat{477.833}{723.379}{zpl-Regular-lf-t1}{10.9090}{38.4963}{stability}
\wordat{79.370}{709.288}{zpl-Regular-lf-t1}{10.9090}{45.8414}{condition}
\wordat{127.939}{709.288}{zpl-Regular-lf-t1}{10.9090}{9.4855}{in}
\wordat{140.151}{709.288}{zpl-Regular-lf-t1}{10.9090}{3.6182}{[}
\wordat{143.772}{709.288}{zpl-Regular-lf-t1}{10.9090}{10.9091}{29}
\wordat{154.681}{709.288}{zpl-Regular-lf-t1}{10.9090}{3.6182}{]}
\wordat{161.026}{709.288}{zpl-Regular-lf-t1}{10.9090}{34.7804}{assigns}
\glyphat{198.536}{709.288}{pxsys}{10.9091}{0} 
}
\layer{
\glyphat{205.943}{709.288}{NewPXMI}{10.9091}{70} 
\glyphat{214.226}{707.651}{NewPXMI}{7.9701}{69} 
\glyphat{219.108}{709.288}{pxsys}{10.9091}{157} 
\wordat{224.388}{709.288}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{232.571}{709.288}{zpl-Regular-lf-t1}{10.9090}{12.2562}{on}
\wordat{247.554}{709.288}{zpl-Regular-lf-t1}{10.9090}{15.2334}{the}
\wordat{265.515}{709.288}{zpl-Regular-lf-t1}{10.9090}{17.8520}{line}
\wordat{286.094}{709.288}{zpl-Regular-lf-t1}{10.9090}{9.5508}{of}
\glyphat{298.704}{709.288}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{305.602}{707.651}{NewPXMI}{7.9701}{69} 
\wordat{313.212}{709.288}{zpl-Regular-lf-t1}{10.9090}{18.3952}{and}
\glyphat{334.445}{709.288}{NewPXMI}{10.9091}{70} 
\glyphat{342.728}{707.651}{NewPXMI}{7.9701}{69} 
\glyphat{347.610}{709.288}{pxsys}{10.9091}{157} 
\wordat{352.890}{709.288}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{361.073}{709.288}{zpl-Regular-lf-t1}{10.9090}{50.8721}{elsewhere.}
\wordat{415.889}{709.288}{zpl-Regular-lf-t1}{10.9090}{11.8108}{Its}
\wordat{430.427}{709.288}{zpl-Regular-lf-t1}{10.9090}{20.7531}{sum}
\wordat{453.908}{709.288}{zpl-Regular-lf-t1}{10.9090}{7.7688}{is}
\wordat{464.404}{709.288}{zpl-Regular-lf-t1}{10.9090}{33.5417}{exactly}
\wordat{500.673}{709.288}{zpl-Regular-lf-t1}{10.9090}{15.2334}{the}
\wordat{79.370}{695.197}{zpl-Regular-lf-t1}{10.9090}{15.6982}{left}
\wordat{97.795}{695.197}{zpl-Regular-lf-t1}{10.9090}{19.6909}{side}
\wordat{120.214}{695.197}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{132.617}{695.197}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{136.250}{695.197}{zpl-Regular-lf-t1}{10.9090}{13.6364}{2.5}
\wordat{149.886}{695.197}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\wordat{92.387}{681.105}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{111.172}{681.105}{zpl-Regular-lf-t1}{10.9090}{30.5782}{clarity}
\wordat{140.605}{681.105}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{146.060}{681.105}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{164.082}{681.105}{zpl-Regular-lf-t1}{10.9090}{48.8618}{inequality}
\wordat{215.671}{681.105}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{227.922}{681.105}{zpl-Regular-lf-t1}{10.9090}{3.6327}{[}
\wordat{231.554}{681.105}{zpl-Regular-lf-t1}{10.9090}{10.9091}{28}
\wordat{242.463}{681.105}{zpl-Regular-lf-t1}{10.9090}{3.6327}{]}
\wordat{248.823}{681.105}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\wordat{273.893}{681.105}{zpl-Regular-lf-t1}{10.9090}{17.8691}{this}
\wordat{294.489}{681.105}{zpl-Regular-lf-t1}{10.9090}{24.5019}{band}
\wordat{321.718}{681.105}{zpl-Regular-lf-t1}{10.9090}{26.2800}{reads}
\glyphat{165.778}{667.046}{txexs}{11.4873}{213} 
\glyphat{171.225}{642.545}{NewPXMI}{7.9701}{69} 
\glyphat{183.011}{655.286}{NewPXMI}{10.9091}{61} 
\glyphat{189.374}{653.650}{NewPXMI}{7.9701}{69} 
\glyphat{195.175}{664.046}{txexs}{11.4873}{0} 
\glyphat{198.663}{655.286}{pxmiaX}{10.9091}{9} 
\glyphat{208.245}{653.650}{NewPXMI}{7.9701}{69} 
\glyphat{215.551}{655.286}{pxsys}{10.9091}{184} 
\wordat{225.271}{655.286}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{230.944}{655.286}{NewPXMI}{10.9091}{39} 
\glyphat{238.875}{655.286}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{244.717}{653.650}{NewPXMI}{7.9701}{69} 
\glyphat{252.022}{655.286}{pxsys}{10.9091}{0} 
\glyphat{261.851}{655.286}{NewPXMI}{10.9091}{70} 
\glyphat{270.137}{653.650}{NewPXMI}{7.9701}{69} 
\glyphat{275.128}{655.286}{NewPXMI}{10.9091}{40} 
\glyphat{281.521}{655.286}{pxsys}{10.9091}{185} 
\glyphat{285.623}{655.286}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{292.520}{653.650}{NewPXMI}{7.9701}{69} 
\glyphat{297.402}{655.286}{pxsys}{10.9091}{186} 
\glyphat{301.406}{664.046}{txexs}{11.4873}{1} 
\glyphat{308.723}{655.286}{pxsys}{10.9091}{20} 
\glyphat{319.927}{655.286}{NewPXMI}{10.9091}{39} 
\glyphat{328.447}{664.046}{txexs}{11.4873}{0} 
\glyphat{332.371}{655.286}{NewPXMI}{10.9091}{31} 
\glyphat{339.135}{655.286}{pxsys}{10.9091}{184} 
\wordat{348.855}{655.286}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{356.131}{655.286}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{372.931}{655.286}{NewPXMI}{10.9091}{41} 
\glyphat{382.716}{655.286}{pxsys}{10.9091}{184} 
\wordat{392.436}{655.286}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{398.109}{655.286}{pxmiaX}{10.9091}{2} 
\glyphat{407.011}{655.286}{pxsys}{10.9091}{185} 
\glyphat{410.567}{655.286}{NewPXMI}{10.9091}{41} 
\glyphat{417.931}{655.286}{pxsys}{10.9091}{186} 
\glyphat{421.938}{664.046}{txexs}{11.4873}{1} 
\glyphat{426.552}{655.286}{NewPXMI}{10.9091}{150} 
\wordat{496.098}{655.286}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(2.7)}
\wordat{78.912}{622.061}{zpl-Regular-lf-t1}{10.9090}{30.2073}{where}
\glyphat{112.174}{622.061}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{118.013}{620.424}{NewPXMI}{7.9701}{69} 
\glyphat{125.925}{622.061}{pxmiaX}{10.9091}{61} 
\glyphat{136.256}{622.061}{pxsys}{10.9091}{0} 
\wordat{145.365}{622.061}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{162.383}{622.061}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{183.340}{620.424}{NewPXMI}{7.9701}{56} 
\glyphat{188.270}{622.061}{pxsys}{10.9091}{106} 
\glyphat{191.761}{622.061}{NewPXMI}{10.9091}{71} 
\glyphat{197.782}{620.424}{NewPXMI}{7.9701}{56} 
\glyphat{200.894}{622.061}{pxsys}{10.9091}{106} 
\glyphat{204.138}{620.424}{NewPXMI}{7.9701}{69} 
\wordat{211.747}{622.061}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{207.294}{589.890}{pxmiaX}{10.9091}{9} 
\glyphat{216.875}{588.254}{NewPXMI}{7.9701}{69} 
\glyphat{224.787}{589.890}{pxmiaX}{10.9091}{61} 
\glyphat{235.116}{605.523}{txexs}{11.4873}{185} 
\wordat{248.665}{602.447}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{241.661}{579.772}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{245.646}{579.772}{pxsys}{7.9701}{157} 
\glyphat{249.344}{579.772}{NewPXMI}{7.9701}{41} 
}
\layer{
\wordat{257.040}{589.890}{zpl-Regular-lf-t1}{10.9090}{19.1564}{min}
\glyphat{276.196}{589.890}{pxsys}{10.9091}{102} 
\glyphat{281.564}{589.890}{NewPXMI}{10.9091}{70} 
\glyphat{289.847}{588.254}{NewPXMI}{7.9701}{69} 
\glyphat{295.056}{589.890}{NewPXMI}{10.9091}{150} 
\wordat{301.634}{589.890}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{307.416}{589.890}{NewPXMI}{10.9091}{50} 
\glyphat{312.401}{589.890}{pxsys}{10.9091}{157} 
\glyphat{317.791}{589.890}{NewPXMI}{10.9091}{68} 
\glyphat{326.834}{589.890}{pxsys}{10.9091}{0} 
\glyphat{336.663}{589.890}{NewPXMI}{10.9091}{70} 
\glyphat{344.944}{588.254}{NewPXMI}{7.9701}{69} 
\glyphat{350.153}{589.890}{NewPXMI}{10.9091}{150} 
\glyphat{357.058}{589.890}{NewPXMI}{10.9091}{51} 
\glyphat{362.840}{589.890}{pxsys}{10.9091}{157} 
\glyphat{368.229}{589.890}{NewPXMI}{10.9091}{68} 
\glyphat{374.840}{589.890}{pxsys}{10.9091}{103} 
\wordat{384.934}{597.276}{zpl-Regular-lf-t1}{10.9090}{6.6655}{d}
\glyphat{391.709}{597.276}{NewPXMI}{10.9091}{68} 
\glyphat{387.467}{582.407}{NewPXMI}{10.9091}{68} 
\glyphat{399.842}{589.891}{NewPXMI}{10.9091}{150} 
\wordat{192.488}{556.880}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{198.161}{556.880}{pxmiaX}{10.9091}{2} 
\glyphat{207.063}{556.880}{pxsys}{10.9091}{185} 
\glyphat{210.619}{556.880}{NewPXMI}{10.9091}{41} 
\glyphat{217.983}{556.880}{pxsys}{10.9091}{186} 
\glyphat{224.790}{556.880}{pxmiaX}{10.9091}{61} 
\glyphat{236.093}{565.166}{NewPXMI}{10.9091}{41} 
\wordat{245.278}{565.166}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{262.068}{565.166}{NewPXMI}{10.9091}{41} 
\glyphat{240.281}{549.397}{NewPXMI}{10.9091}{41} 
\glyphat{250.066}{549.397}{pxsys}{10.9091}{0} 
\wordat{259.786}{549.397}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{273.054}{556.880}{pxsys}{10.9091}{0} 
\wordat{282.774}{556.880}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{297.970}{556.880}{pxsys}{10.9091}{185} 
\glyphat{301.527}{556.880}{NewPXMI}{10.9091}{41} 
\glyphat{311.312}{556.880}{pxsys}{10.9091}{0} 
\wordat{321.043}{556.880}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{326.498}{556.880}{pxsys}{10.9091}{186} 
\glyphat{332.694}{556.880}{pxsys}{10.9091}{0} 
\glyphat{342.741}{556.880}{NewPXMI_gnu}{10.9091}{15} 
\glyphat{351.840}{556.880}{pxsys}{10.9091}{0} 
\wordat{361.570}{556.880}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{376.767}{556.880}{pxsys}{10.9091}{185} 
\wordat{380.541}{556.880}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{385.996}{556.880}{NewPXMI_gnu}{10.9091}{27} 
\glyphat{393.240}{556.880}{pxsys}{10.9091}{186} 
\glyphat{397.189}{556.880}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{530.336}{zpl-Regular-lf-t1}{10.9090}{24.3131}{Here}
\glyphat{107.170}{530.336}{NewPXMI_gnu}{10.9091}{15} 
\wordat{117.005}{530.336}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{128.121}{530.336}{zpl-Regular-lf-t1}{10.9090}{34.0050}{Euler\char39{}s}
\wordat{165.286}{530.336}{zpl-Regular-lf-t1}{10.9090}{44.1308}{constant.}
\wordat{214.647}{530.336}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{236.434}{530.336}{zpl-Regular-lf-t1}{10.9090}{41.8719}{measure}
\wordat{281.466}{530.336}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{294.340}{530.336}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{313.090}{530.336}{zpl-Regular-lf-t1}{10.9090}{32.1689}{source}
\wordat{348.419}{530.336}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{359.535}{530.336}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{378.296}{530.336}{zpl-Regular-lf-t1}{10.9090}{29.9212}{image}
\wordat{411.377}{530.336}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{424.318}{530.336}{zpl-Regular-lf-t1}{10.9090}{46.5565}{Lebesgue}
\wordat{474.035}{530.336}{zpl-Regular-lf-t1}{10.9090}{41.8719}{measure}
\wordat{79.370}{516.245}{zpl-Regular-lf-t1}{10.9090}{29.7098}{under}
\wordat{112.741}{516.245}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{132.013}{516.245}{zpl-Regular-lf-t1}{10.9090}{57.7840}{exponential}
\wordat{193.458}{516.245}{zpl-Regular-lf-t1}{10.9090}{24.8584}{map.}
\wordat{225.071}{516.245}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{245.227}{516.245}{NewPXMI}{10.9091}{70} 
\glyphat{253.511}{514.609}{NewPXMI}{7.9701}{69} 
\glyphat{262.955}{516.245}{NewPXMI_gnu}{10.9091}{55} 
\wordat{274.824}{516.245}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{283.946}{516.245}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{303.207}{516.245}{zpl-Regular-lf-t1}{10.9090}{49.1380}{minimum}
\wordat{356.017}{516.245}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\glyphat{367.743}{516.245}{NewPXMI}{10.9091}{70} 
\glyphat{376.026}{514.609}{NewPXMI}{7.9701}{69} 
\wordat{384.573}{516.245}{zpl-Regular-lf-t1}{10.9090}{59.3084}{throughout.}
\wordat{450.636}{516.245}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{470.790}{516.245}{NewPXMI}{10.9091}{70} 
\glyphat{479.074}{514.609}{NewPXMI}{7.9701}{69} 
\glyphat{488.289}{516.245}{pxmiaX}{10.9091}{61} 
\wordat{499.918}{516.245}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{509.040}{516.245}{zpl-Regular-lf-t1}{10.9090}{6.8656}{it}
\wordat{79.370}{502.154}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\glyphat{90.885}{502.154}{pxsys}{10.9091}{0} 
\glyphat{98.074}{502.154}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{105.016}{500.518}{NewPXMI}{7.9701}{69} 
\glyphat{109.897}{502.154}{pxsys}{10.9091}{157} 
\glyphat{115.286}{502.154}{NewPXMI}{10.9091}{68} 
\wordat{121.897}{502.154}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{131.110}{502.154}{zpl-Regular-lf-t1}{10.9090}{24.7248}{Thus}
\glyphat{159.286}{502.154}{pxmiaX}{10.9091}{9} 
\glyphat{168.868}{500.518}{NewPXMI}{7.9701}{69} 
\glyphat{177.935}{502.154}{pxmiaX}{10.9091}{61} 
\glyphat{189.531}{502.154}{NewPXMI}{10.9091}{70} 
\glyphat{197.811}{500.518}{NewPXMI}{7.9701}{69} 
\wordat{204.511}{502.154}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
}
\layer{
\glyphat{221.311}{502.154}{NewPXMI}{10.9091}{41} 
\glyphat{231.555}{502.154}{pxsys}{10.9091}{0} 
\glyphat{241.962}{502.154}{NewPXMI}{10.9091}{39} 
\glyphat{249.457}{502.154}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{256.395}{500.518}{NewPXMI}{7.9701}{69} 
\wordat{261.277}{502.154}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{270.490}{502.154}{zpl-Regular-lf-t1}{10.9090}{25.8264}{Since}
\glyphat{300.204}{502.154}{NewPXMI}{10.9091}{71} 
\wordat{309.763}{502.154}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{321.280}{502.154}{zpl-Regular-lf-t1}{10.9090}{40.8371}{integral,}
\glyphat{366.209}{502.154}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{372.049}{500.518}{NewPXMI}{7.9701}{69} 
\glyphat{381.116}{502.154}{pxsys}{10.9091}{21} 
\wordat{393.258}{502.154}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{398.708}{502.154}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{405.262}{502.154}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{427.650}{502.154}{zpl-Regular-lf-t1}{10.9090}{14.0204}{for}
\glyphat{445.007}{502.154}{NewPXMI}{10.9091}{41} 
\glyphat{456.560}{502.154}{pxsys}{10.9091}{21} 
\wordat{468.691}{502.154}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{477.707}{502.154}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{499.149}{502.154}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\glyphat{79.588}{488.063}{pxmiaX}{10.9091}{2} 
\glyphat{88.490}{488.063}{pxsys}{10.9091}{185} 
\glyphat{92.046}{488.063}{NewPXMI}{10.9091}{41} 
\glyphat{99.410}{488.063}{pxsys}{10.9091}{186} 
\glyphat{106.217}{488.063}{pxsys}{10.9091}{20} 
\wordat{117.203}{488.063}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{133.992}{488.063}{NewPXMI}{10.9091}{41} 
\wordat{141.355}{488.063}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{148.021}{488.063}{zpl-Regular-lf-t1}{10.9090}{58.7019}{Substitution}
\wordat{209.450}{488.063}{zpl-Regular-lf-t1}{10.9090}{28.9309}{yields}
\wordat{241.108}{488.063}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{244.741}{488.063}{zpl-Regular-lf-t1}{10.9090}{13.6364}{2.6}
\wordat{258.377}{488.063}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\put(508.601,488.063){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{463.175}{zpl-Bold-lf-t1}{10.9090}{16.3636}{2.3.}
\wordat{101.188}{463.175}{zpl-Bold-lf-t1}{10.9090}{8.4873}{A}
\wordat{112.403}{463.175}{zpl-Bold-lf-t1}{10.9090}{31.7237}{metric}
\wordat{146.854}{463.175}{zpl-Bold-lf-t1}{10.9090}{39.9928}{adapted}
\wordat{189.574}{463.175}{zpl-Bold-lf-t1}{10.9090}{9.6982}{to}
\wordat{201.999}{463.175}{zpl-Bold-lf-t1}{10.9090}{12.1200}{an}
\wordat{216.847}{463.175}{zpl-Bold-lf-t1}{10.9090}{38.9455}{interval}
\wordat{79.032}{445.099}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{102.333}{445.099}{zpl-Regular-lf-t1}{10.9090}{47.0795}{following}
\wordat{154.086}{445.099}{zpl-Regular-lf-t1}{10.9090}{57.8285}{observation}
\wordat{216.587}{445.099}{zpl-Regular-lf-t1}{10.9090}{45.7665}{separates}
\wordat{267.027}{445.099}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{287.290}{445.099}{zpl-Regular-lf-t1}{10.9090}{31.5013}{length}
\wordat{323.465}{445.099}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{337.919}{445.099}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{358.182}{445.099}{zpl-Regular-lf-t1}{10.9090}{38.0553}{interval}
\wordat{400.911}{445.099}{zpl-Regular-lf-t1}{10.9090}{24.0015}{from}
\wordat{429.575}{445.099}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{449.849}{445.099}{zpl-Regular-lf-t1}{10.9090}{31.3344}{height}
\wordat{485.856}{445.099}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{500.311}{445.099}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{79.370}{431.008}{zpl-Regular-lf-t1}{10.9090}{56.3128}{coefficients.}
\wordat{79.370}{409.271}{zpl-Bold-lf-t1}{10.9090}{36.2315}{Lemma}
\wordat{118.018}{409.271}{zpl-Bold-lf-t1}{10.9090}{16.0364}{2.3.}
\wordat{138.961}{409.271}{zpl-Italic-lf-t1}{10.9090}{35.6435}{Suppose}
\glyphat{177.463}{409.271}{NewPXMI}{10.9091}{34} 
\glyphat{188.109}{407.634}{NewPXMI_gnu}{7.9701}{30} 
\glyphat{196.284}{409.271}{pxmiaX}{10.9091}{61} 
\glyphat{206.833}{409.271}{NewPXMI}{10.9091}{24} 
\glyphat{214.564}{407.634}{NewPXMI_gnu}{7.9701}{30} 
\wordat{221.527}{409.271}{zpl-Regular-lf-t1}{10.9090}{21.3600}{diag}
\glyphat{242.887}{409.271}{pxsys}{10.9091}{185} 
\wordat{246.662}{409.271}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{252.443}{409.271}{NewPXMI}{10.9091}{150} 
\wordat{257.211}{409.271}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{264.400}{409.271}{pxsys}{10.9091}{184} 
\glyphat{273.651}{409.271}{NewPXMI}{10.9091}{29} 
\wordat{282.816}{413.231}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{287.299}{409.271}{pxsys}{10.9091}{186} 
\wordat{293.491}{409.271}{zpl-Italic-lf-t1}{10.9090}{16.0364}{and}
\wordat{311.944}{409.271}{zpl-Italic-lf-t1}{10.9090}{10.6909}{all}
\wordat{325.051}{409.271}{zpl-Italic-lf-t1}{10.9090}{65.5995}{positive-weight}
\wordat{393.066}{409.271}{zpl-Italic-lf-t1}{10.9090}{20.3982}{rows}
\glyphat{416.212}{409.271}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{423.110}{407.634}{NewPXMI}{7.9701}{69} 
\wordat{430.409}{409.271}{zpl-Italic-lf-t1}{10.9090}{12.7970}{are}
\wordat{445.622}{409.271}{zpl-Italic-lf-t1}{10.9090}{7.7188}{of}
\wordat{455.757}{409.271}{zpl-Italic-lf-t1}{10.9090}{12.7863}{the}
\wordat{470.970}{409.271}{zpl-Italic-lf-t1}{10.9090}{20.0241}{form}
\glyphat{493.415}{409.271}{pxsys}{10.9091}{185} 
\wordat{497.190}{409.271}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{502.971}{409.271}{NewPXMI}{10.9091}{150} 
\glyphat{507.848}{409.271}{NewPXMI}{10.9091}{67} 
\glyphat{512.135}{409.271}{pxsys}{10.9091}{186} 
\wordat{79.370}{395.180}{zpl-Italic-lf-t1}{10.9090}{19.7237}{with}
\glyphat{101.821}{395.180}{pxsys}{10.9091}{106} 
\glyphat{105.094}{395.180}{NewPXMI}{10.9091}{67} 
\glyphat{109.381}{395.180}{pxsys}{10.9091}{106} 
\glyphat{115.577}{395.180}{pxsys}{10.9091}{20} 
\glyphat{126.781}{395.180}{NewPXMI}{10.9091}{29} 
\wordat{135.945}{395.180}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{142.610}{395.180}{zpl-Italic-lf-t1}{10.9090}{35.1600}{Assume}
\wordat{180.497}{395.180}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{184.130}{395.180}{zpl-Regular-lf-t1}{10.9090}{13.6364}{2.4}
}
\layer{
\wordat{197.766}{395.180}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{201.399}{395.180}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{208.065}{395.180}{zpl-Italic-lf-t1}{10.9090}{13.9418}{Let}
\glyphat{224.952}{395.180}{NewPXMI}{10.9091}{47} 
\glyphat{235.686}{395.180}{pxsys}{10.9091}{21} 
\glyphat{246.890}{395.180}{NewPXMI}{10.9091}{29} 
\wordat{258.781}{395.180}{zpl-Italic-lf-t1}{10.9090}{28.4836}{satisfy}
\glyphat{128.484}{369.453}{NewPXMI}{10.9091}{31} 
\glyphat{135.859}{369.453}{pxsys}{10.9091}{20} 
\wordat{146.844}{369.453}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{154.109}{369.453}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{169.306}{369.453}{pxsys}{10.9091}{185} 
\wordat{173.080}{369.453}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{178.753}{369.453}{NewPXMI}{10.9091}{47} 
\glyphat{186.466}{369.453}{pxsys}{10.9091}{186} 
\glyphat{190.568}{369.453}{NewPXMI}{10.9091}{150} 
\glyphat{217.153}{369.453}{pxmiaX}{10.9091}{3} 
\glyphat{228.411}{369.453}{pxsys}{10.9091}{20} 
\wordat{239.386}{369.453}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{256.622}{369.453}{NewPXMI}{10.9091}{47} 
\glyphat{264.662}{369.453}{NewPXMI}{10.9091}{150} 
\glyphat{297.181}{381.213}{txexs}{11.4873}{213} 
\glyphat{291.324}{356.102}{NewPXMI}{7.9701}{69} 
\wordat{295.708}{356.102}{zpl-Regular-lf-t1}{7.9700}{1.9925}{:}
\glyphat{297.939}{356.102}{NewPXMI_gnu}{7.9701}{13} 
\glyphat{302.981}{354.907}{NewPXMI}{6.0772}{69} 
\glyphat{306.822}{356.102}{pxsys}{7.9701}{50} 
\glyphat{311.477}{356.102}{NewPXMI}{7.9701}{42} 
\glyphat{320.351}{369.453}{NewPXMI}{10.9091}{61} 
\glyphat{326.714}{367.817}{NewPXMI}{7.9701}{69} 
\glyphat{331.705}{369.453}{NewPXMI}{10.9091}{70} 
\glyphat{339.988}{367.817}{NewPXMI}{7.9701}{69} 
\glyphat{347.900}{369.453}{pxsys}{10.9091}{20} 
\wordat{358.885}{369.453}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{376.111}{369.453}{NewPXMI}{10.9091}{47} 
\wordat{394.733}{369.453}{zpl-Italic-lf-t1}{10.9090}{11.9564}{for}
\wordat{409.416}{369.453}{zpl-Italic-lf-t1}{10.9090}{23.6401}{every}
\wordat{435.784}{369.453}{zpl-Italic-lf-t1}{10.9090}{16.3745}{line}
\glyphat{454.667}{369.453}{NewPXMI}{10.9091}{42} 
\glyphat{464.202}{369.453}{NewPXMI}{10.9091}{149} 
\wordat{78.705}{331.843}{zpl-Italic-lf-t1}{10.9090}{22.4291}{Then}
\glyphat{103.643}{331.843}{NewPXMI}{10.9091}{44} 
\glyphat{118.021}{331.843}{pxsys}{10.9091}{20} 
\wordat{129.007}{331.843}{zpl-Regular-lf-t1}{10.9090}{16.3636}{128}
\glyphat{145.365}{341.444}{pxsys}{10.9091}{112} 
\glyphat{153.656}{331.843}{NewPXMI}{10.9091}{29} 
\wordat{164.641}{331.843}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{179.838}{331.843}{pxsys}{10.9091}{185} 
\wordat{183.612}{331.843}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{189.285}{331.843}{NewPXMI}{10.9091}{47} 
\glyphat{196.998}{331.843}{pxsys}{10.9091}{186} 
\wordat{200.772}{331.843}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{303.132}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.625}{303.132}{zpl-Regular-lf-t1}{10.9090}{22.4509}{Take}
\glyphat{135.585}{303.132}{NewPXMI}{10.9091}{41} 
\glyphat{145.981}{303.132}{pxmiaX}{10.9091}{61} 
\wordat{156.312}{303.132}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\glyphat{161.761}{312.734}{pxsys}{10.9091}{112} 
\glyphat{170.052}{303.132}{NewPXMI}{10.9091}{29} 
\wordat{179.216}{303.132}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{185.881}{303.132}{zpl-Regular-lf-t1}{10.9090}{23.8800}{With}
\glyphat{212.707}{303.132}{NewPXMI}{10.9091}{25} 
\wordat{221.194}{301.496}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{228.707}{303.132}{pxmiaX}{10.9091}{61} 
\wordat{239.038}{303.132}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{246.914}{303.132}{pxsys}{10.9091}{184} 
\glyphat{256.852}{303.132}{NewPXMI}{10.9091}{29} 
\wordat{266.019}{307.092}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{270.502}{303.132}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{275.957}{303.132}{zpl-Regular-lf-t1}{10.9090}{57.5564}{cancellation}
\wordat{336.240}{303.132}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{348.775}{303.132}{NewPXMI}{10.9091}{24} 
\glyphat{356.508}{301.496}{NewPXMI_gnu}{7.9701}{30} 
\wordat{364.380}{303.132}{zpl-Regular-lf-t1}{10.9090}{9.5237}{in}
\wordat{376.631}{303.132}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{380.264}{303.132}{zpl-Regular-lf-t1}{10.9090}{13.6364}{2.3}
\wordat{393.900}{303.132}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{400.260}{303.132}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\glyphat{166.427}{279.055}{NewPXMI}{10.9091}{40} 
\glyphat{172.820}{279.055}{pxsys}{10.9091}{185} 
\glyphat{176.594}{279.055}{pxsys}{10.9091}{185} 
\wordat{180.369}{279.055}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{186.151}{279.055}{NewPXMI}{10.9091}{150} 
\glyphat{191.027}{279.055}{NewPXMI}{10.9091}{67} 
\glyphat{195.314}{279.055}{pxsys}{10.9091}{186} 
\glyphat{199.089}{279.055}{pxsys}{10.9091}{186} 
\glyphat{205.885}{279.055}{pxmiaX}{10.9091}{61} 
\wordat{217.414}{283.353}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{217.414}{275.291}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\wordat{224.413}{279.055}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{241.649}{279.055}{NewPXMI}{10.9091}{25} 
\wordat{250.132}{277.418}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{257.040}{279.055}{pxsys}{10.9091}{184} 
\wordat{267.958}{283.353}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{267.958}{275.291}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{274.956}{279.055}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{290.152}{279.055}{pxsys}{10.9091}{185} 
\wordat{293.927}{279.055}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{301.803}{279.055}{pxsys}{10.9091}{184} 
\glyphat{311.632}{279.055}{NewPXMI}{10.9091}{67} 
}
\layer{
\wordat{315.925}{283.560}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{320.408}{279.055}{pxsys}{10.9091}{157} 
\glyphat{325.906}{279.055}{NewPXMI}{10.9091}{25} 
\wordat{334.393}{277.418}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{338.877}{279.055}{pxsys}{10.9091}{186} 
\glyphat{345.684}{279.055}{pxsys}{10.9091}{20} 
\wordat{356.670}{279.055}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{373.677}{279.055}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{381.553}{279.055}{pxsys}{10.9091}{184} 
\wordat{392.475}{283.353}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{392.475}{275.291}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{399.474}{279.055}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{416.710}{279.055}{NewPXMI}{10.9091}{29} 
\glyphat{426.049}{279.055}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{254.977}{zpl-Regular-lf-t1}{10.9090}{7.2579}{If}
\glyphat{89.134}{254.977}{NewPXMI}{10.9091}{44} 
\glyphat{103.512}{254.977}{pxsys}{10.9091}{20} 
\wordat{114.498}{254.977}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{119.952}{254.977}{pxsys}{10.9091}{185} 
\glyphat{123.945}{254.977}{NewPXMI}{10.9091}{39} 
\glyphat{133.960}{254.977}{pxsys}{10.9091}{184} 
\wordat{143.680}{254.977}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{160.916}{254.977}{NewPXMI}{10.9091}{47} 
\glyphat{168.629}{254.977}{pxsys}{10.9091}{186} 
\wordat{175.122}{254.977}{zpl-Regular-lf-t1}{10.9090}{15.1875}{the}
\wordat{193.039}{254.977}{zpl-Regular-lf-t1}{10.9090}{26.0961}{claim}
\wordat{221.854}{254.977}{zpl-Regular-lf-t1}{10.9090}{34.7731}{follows}
\wordat{259.347}{254.977}{zpl-Regular-lf-t1}{10.9090}{62.0066}{immediately.}
\wordat{325.296}{254.977}{zpl-Regular-lf-t1}{10.9090}{50.1664}{Otherwise}
\glyphat{378.297}{254.977}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{387.624}{254.977}{pxmiaX}{10.9091}{61} 
\glyphat{397.737}{254.977}{NewPXMI}{10.9091}{44} 
\glyphat{409.082}{254.977}{pxsys}{10.9091}{157} 
\wordat{414.362}{254.977}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{422.228}{254.977}{pxsys}{10.9091}{0} 
\wordat{431.948}{254.977}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{449.184}{254.977}{NewPXMI}{10.9091}{47} 
\glyphat{460.148}{254.977}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{470.937}{254.977}{NewPXMI}{10.9091}{39} 
\wordat{481.266}{254.977}{zpl-Regular-lf-t1}{10.9090}{34.6431}{verifies}
\wordat{79.370}{240.886}{zpl-Regular-lf-t1}{10.9090}{23.9018}{strict}
\wordat{105.999}{240.886}{zpl-Regular-lf-t1}{10.9090}{40.3964}{stability.}
\wordat{150.334}{240.886}{zpl-Regular-lf-t1}{10.9090}{25.3200}{Since}
\wordat{178.381}{240.886}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{195.181}{240.886}{NewPXMI}{10.9091}{41} 
\glyphat{205.566}{240.886}{pxsys}{10.9091}{20} 
\wordat{216.552}{240.886}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{223.828}{240.886}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{239.025}{240.886}{pxsys}{10.9091}{185} 
\wordat{242.799}{240.886}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{248.472}{240.886}{NewPXMI}{10.9091}{47} 
\glyphat{256.185}{240.886}{pxsys}{10.9091}{186} 
\wordat{259.959}{240.886}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{265.414}{240.886}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{269.047}{240.886}{zpl-Regular-lf-t1}{10.9090}{13.6364}{2.6}
\wordat{282.683}{240.886}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{289.043}{240.886}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\glyphat{181.284}{215.397}{NewPXMI}{10.9091}{44} 
\wordat{194.451}{215.397}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{211.459}{215.397}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{219.946}{215.397}{pxsys}{10.9091}{20} 
\glyphat{231.149}{215.397}{NewPXMI}{10.9091}{39} 
\glyphat{238.753}{215.397}{pxsys}{10.9091}{185} 
\wordat{242.528}{215.397}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{250.404}{215.397}{pxsys}{10.9091}{184} 
\wordat{260.124}{215.397}{zpl-Regular-lf-t1}{10.9090}{10.9091}{12}
\glyphat{273.455}{215.397}{pxsys}{10.9091}{184} 
\wordat{283.186}{215.397}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{288.640}{215.397}{pxsys}{10.9091}{186} 
\wordat{294.226}{215.397}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{309.422}{215.397}{pxsys}{10.9091}{185} 
\wordat{313.197}{215.397}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{318.870}{215.397}{NewPXMI}{10.9091}{47} 
\glyphat{326.582}{215.397}{pxsys}{10.9091}{186} 
\glyphat{333.390}{215.397}{pxsys}{10.9091}{20} 
\wordat{344.375}{215.397}{zpl-Regular-lf-t1}{10.9090}{10.9091}{60}
\glyphat{355.283}{225.551}{pxsys}{10.9091}{112} 
\glyphat{363.574}{215.397}{NewPXMI}{10.9091}{29} 
\wordat{374.559}{215.397}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{389.756}{215.397}{pxsys}{10.9091}{185} 
\wordat{393.530}{215.397}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{399.203}{215.397}{NewPXMI}{10.9091}{47} 
\glyphat{406.916}{215.397}{pxsys}{10.9091}{186} 
\glyphat{410.865}{215.397}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{191.320}{zpl-Regular-lf-t1}{10.9090}{18.3382}{Use}
\wordat{100.435}{191.320}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{117.454}{191.320}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{125.930}{191.320}{pxsys}{10.9091}{21} 
\wordat{136.915}{191.320}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{142.370}{191.320}{pxsys}{10.9091}{157} 
\wordat{147.650}{191.320}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{153.105}{191.320}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(508.595,191.320){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{161.198}{zpl-Bold-lf-t1}{11.9550}{8.9664}{3.}
\wordat{94.553}{161.198}{zpl-Bold-lf-t1}{11.9550}{35.0048}{Excess}
\wordat{132.547}{161.198}{zpl-Bold-lf-t1}{11.9550}{56.8709}{valuations}
\wordat{192.406}{161.198}{zpl-Bold-lf-t1}{11.9550}{11.2977}{of}
\wordat{206.693}{161.198}{zpl-Bold-lf-t1}{11.9550}{62.8604}{polynomial}
\wordat{272.542}{161.198}{zpl-Bold-lf-t1}{11.9550}{34.9570}{values}
\wordat{79.032}{140.134}{zpl-Regular-lf-t1}{10.9090}{59.5532}{Throughout}
}
\layer{
\wordat{142.224}{140.134}{zpl-Regular-lf-t1}{10.9090}{18.2153}{this}
\wordat{164.078}{140.134}{zpl-Regular-lf-t1}{10.9090}{34.4055}{section}
\glyphat{202.335}{140.134}{NewPXMI}{10.9091}{27} 
\glyphat{213.124}{140.134}{pxsys}{10.9091}{50} 
\glyphat{224.010}{140.134}{txmiaSTbb}{11.4873}{90} 
\glyphat{231.017}{140.134}{pxsys}{10.9091}{187} 
\glyphat{234.617}{140.134}{NewPXMI}{10.9091}{41} 
\glyphat{241.981}{140.134}{pxsys}{10.9091}{188} 
\wordat{249.436}{140.134}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{261.031}{140.134}{zpl-Regular-lf-t1}{10.9090}{46.8124}{separable}
\wordat{311.482}{140.134}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{324.890}{140.134}{zpl-Regular-lf-t1}{10.9090}{33.5376}{degree}
\glyphat{362.388}{140.134}{NewPXMI}{10.9091}{51} 
\glyphat{372.457}{140.134}{pxsys}{10.9091}{21} 
\wordat{384.697}{140.134}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{390.157}{140.134}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{397.018}{140.134}{NewPXMI}{10.9091}{29} 
\glyphat{410.469}{140.134}{pxsys}{10.9091}{21} 
\wordat{422.709}{140.134}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{431.803}{140.134}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{443.398}{140.134}{zpl-Regular-lf-t1}{10.9090}{12.0397}{an}
\wordat{459.065}{140.134}{zpl-Regular-lf-t1}{10.9090}{34.3721}{integer}
\wordat{497.064}{140.134}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{79.588}{126.043}{NewPXMI}{10.9091}{23} 
\glyphat{90.312}{126.043}{pxsys}{10.9091}{21} 
\wordat{102.093}{126.043}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{122.810}{126.043}{pxsys}{10.9091}{185} 
\wordat{126.584}{126.043}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{132.366}{126.043}{NewPXMI}{10.9091}{150} 
\wordat{137.133}{126.043}{zpl-Regular-lf-t1}{10.9090}{9.9055}{ht}
\glyphat{147.039}{126.043}{pxsys}{10.9091}{185} 
\glyphat{151.032}{126.043}{NewPXMI}{10.9091}{27} 
\glyphat{157.534}{126.043}{pxsys}{10.9091}{186} 
\glyphat{161.308}{126.043}{pxsys}{10.9091}{186} 
\wordat{165.084}{126.043}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{173.552}{126.043}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{192.602}{126.043}{zpl-Regular-lf-t1}{10.9090}{49.8168}{normalize}
\glyphat{245.834}{126.043}{NewPXMI}{10.9091}{69} 
\glyphat{251.855}{124.406}{NewPXMI}{7.9701}{63} 
\glyphat{256.737}{126.043}{pxsys}{10.9091}{185} 
\glyphat{260.839}{126.043}{NewPXMI}{10.9091}{63} 
\glyphat{266.839}{126.043}{pxsys}{10.9091}{186} 
\glyphat{274.453}{126.043}{pxmiaX}{10.9091}{61} 
\wordat{285.581}{126.043}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{291.040}{126.043}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{299.508}{126.043}{zpl-Regular-lf-t1}{10.9090}{48.4927}{Changing}
\wordat{351.305}{126.043}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{370.211}{126.043}{zpl-Regular-lf-t1}{10.9090}{20.6188}{sign}
\wordat{394.134}{126.043}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{407.442}{126.043}{NewPXMI}{10.9091}{27} 
\wordat{417.252}{126.043}{zpl-Regular-lf-t1}{10.9090}{6.9434}{if}
\wordat{427.500}{126.043}{zpl-Regular-lf-t1}{10.9090}{47.8250}{necessary}
\wordat{474.179}{126.043}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{480.410}{126.043}{zpl-Regular-lf-t1}{10.9090}{20.6077}{take}
\wordat{504.323}{126.043}{zpl-Regular-lf-t1}{10.9090}{11.5835}{its}
\wordat{79.370}{111.951}{zpl-Regular-lf-t1}{10.9090}{36.1091}{leading}
\wordat{118.206}{111.951}{zpl-Regular-lf-t1}{10.9090}{48.9601}{coefficient}
\glyphat{170.330}{111.951}{NewPXMI}{10.9091}{48} 
\wordat{178.446}{111.951}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\wordat{190.577}{111.951}{zpl-Regular-lf-t1}{10.9090}{11.2582}{be}
\wordat{204.563}{111.951}{zpl-Regular-lf-t1}{10.9090}{40.7237}{positive.}
\wordat{249.225}{111.951}{zpl-Regular-lf-t1}{10.9090}{16.7236}{Put}
\glyphat{183.675}{87.874}{pxmiaX}{10.9091}{6} 
\glyphat{191.148}{87.874}{pxsys}{10.9091}{185} 
\glyphat{195.140}{87.874}{NewPXMI}{10.9091}{27} 
\glyphat{201.642}{87.874}{pxsys}{10.9091}{186} 
\glyphat{208.450}{87.874}{pxmiaX}{10.9091}{61} 
\glyphat{218.781}{87.874}{pxsys}{10.9091}{102} 
\glyphat{224.366}{87.874}{NewPXMI}{10.9091}{63} 
\wordat{233.388}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{239.475}{87.874}{NewPXMI}{10.9091}{63} 
\glyphat{248.508}{87.874}{pxsys}{10.9091}{106} 
\glyphat{255.141}{87.874}{NewPXMI}{10.9091}{48} 
\wordat{262.341}{87.874}{zpl-Regular-lf-t1}{10.9090}{16.9200}{Res}
\glyphat{279.261}{87.874}{pxsys}{10.9091}{185} 
\glyphat{283.253}{87.874}{NewPXMI}{10.9091}{27} 
\glyphat{290.082}{87.874}{NewPXMI}{10.9091}{150} 
\glyphat{295.068}{87.874}{NewPXMI}{10.9091}{27} 
\glyphat{301.569}{92.379}{pxsys}{7.9701}{48} 
\glyphat{304.578}{87.874}{pxsys}{10.9091}{186} 
\glyphat{308.353}{87.874}{pxsys}{10.9091}{103} 
\glyphat{313.938}{87.874}{NewPXMI}{10.9091}{150} 
\glyphat{340.742}{87.874}{NewPXMI}{10.9091}{24} 
\glyphat{348.471}{86.157}{NewPXMI}{7.9701}{51} 
\glyphat{356.224}{87.874}{pxmiaX}{10.9091}{61} 
\glyphat{366.882}{87.874}{NewPXMI}{10.9091}{51} 
\glyphat{372.664}{87.874}{pxsys}{10.9091}{185} 
\glyphat{376.766}{87.874}{NewPXMI}{10.9091}{51} 
\wordat{382.545}{92.379}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{389.452}{87.874}{pxsys}{10.9091}{184} 
\wordat{399.172}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{404.627}{87.874}{pxsys}{10.9091}{186} 
\glyphat{408.576}{87.874}{NewPXMI}{10.9091}{149} 
\wordat{496.099}{87.874}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(3.1)}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(383.116,592.525){\rule{15.204bp}{0.644bp}}
\put(236.311,559.515){\rule{33.123bp}{0.644bp}}
\put(153.438,341.445){\rule{9.382bp}{0.638bp}}
\put(169.834,312.734){\rule{9.382bp}{0.638bp}}
\put(217.414,281.689){\rule{3.985bp}{0.644bp}}
}
\layer{
\put(267.958,281.689){\rule{3.985bp}{0.644bp}}
\put(392.475,281.689){\rule{3.985bp}{0.644bp}}
\put(363.356,225.551){\rule{9.382bp}{0.638bp}}
}

\pdfbookmark[1]{3 Excess valuations of polynomial values}{heading3}
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(142.775,708.057){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.601bp}}}}
\put(135.254,691.833){\hyperlink{sheet6}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(230.557,679.875){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.601bp}}}}
\put(243.747,484.699){\hyperlink{sheet6}{\linkarea{\rule{15.628bp}{12.335bp}}}}
\put(183.129,391.816){\hyperlink{sheet6}{\linkarea{\rule{15.628bp}{12.334bp}}}}
\put(379.267,299.769){\hyperlink{sheet6}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(268.048,237.523){\hyperlink{sheet6}{\linkarea{\rule{15.629bp}{12.334bp}}}}
}}
\finishsheet
\startsheet{8}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{4.4832}{8}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{78.825}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.4255}{We}
\wordat{96.978}{751.561}{zpl-Regular-lf-t1}{10.9090}{16.6473}{call}
\wordat{116.352}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{134.374}{751.561}{zpl-Regular-lf-t1}{10.9090}{33.5237}{primes}
\wordat{170.625}{751.561}{zpl-Regular-lf-t1}{10.9090}{35.7819}{outside}
\glyphat{209.025}{751.561}{pxmiaX}{10.9091}{6} 
\glyphat{216.498}{751.561}{pxsys}{10.9091}{185} 
\glyphat{220.491}{751.561}{NewPXMI}{10.9091}{27} 
\glyphat{226.992}{751.561}{pxsys}{10.9091}{186} 
\wordat{233.494}{751.561}{zpl-Regular-lf-t1}{10.9090}{24.6437}{good}
\wordat{260.865}{751.561}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\glyphat{277.545}{751.561}{NewPXMI}{10.9091}{27} 
\wordat{284.047}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{737.470}{zpl-Regular-lf-t1}{10.9090}{27.1172}{Write}
\glyphat{123.138}{737.470}{pxsys}{10.9091}{87} 
\glyphat{137.571}{737.470}{pxsys}{10.9091}{185} 
\glyphat{141.563}{737.470}{NewPXMI}{10.9091}{27} 
\glyphat{148.393}{737.470}{NewPXMI}{10.9091}{150} 
\glyphat{153.378}{737.470}{NewPXMI}{10.9091}{29} 
\glyphat{162.542}{737.470}{pxsys}{10.9091}{186} 
\wordat{169.945}{737.470}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{187.593}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{206.821}{737.470}{zpl-Regular-lf-t1}{10.9090}{50.7293}{maximum}
\wordat{261.178}{737.470}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{274.597}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{293.825}{737.470}{zpl-Regular-lf-t1}{10.9090}{16.0121}{left}
\wordat{313.465}{737.470}{zpl-Regular-lf-t1}{10.9090}{20.0847}{side}
\wordat{337.188}{737.470}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{350.688}{737.470}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{354.321}{737.470}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.2}
\wordat{367.957}{737.470}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{375.223}{737.470}{zpl-Regular-lf-t1}{10.9090}{21.3755}{over}
\wordat{400.237}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{419.465}{737.470}{zpl-Regular-lf-t1}{10.9090}{46.0113}{indicated}
\wordat{469.104}{737.470}{zpl-Regular-lf-t1}{10.9090}{21.1752}{sets.}
\wordat{496.944}{737.470}{zpl-Regular-lf-t1}{10.9090}{7.3774}{It}
\wordat{507.949}{737.470}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{79.370}{723.379}{zpl-Regular-lf-t1}{10.9090}{39.1998}{attained}
\wordat{121.292}{723.379}{zpl-Regular-lf-t1}{10.9090}{11.7003}{by}
\wordat{135.714}{723.379}{zpl-Regular-lf-t1}{10.9090}{30.4815}{taking}
\wordat{168.917}{723.379}{zpl-Regular-lf-t1}{10.9090}{5.4218}{a}
\wordat{177.060}{723.379}{zpl-Regular-lf-t1}{10.9090}{25.4392}{point}
\wordat{205.221}{723.379}{zpl-Regular-lf-t1}{10.9090}{9.5316}{of}
\wordat{217.475}{723.379}{zpl-Regular-lf-t1}{10.9090}{31.7285}{largest}
\wordat{251.925}{723.379}{zpl-Regular-lf-t1}{10.9090}{45.2505}{valuation}
\wordat{299.897}{723.379}{zpl-Regular-lf-t1}{10.9090}{9.4665}{in}
\wordat{312.085}{723.379}{zpl-Regular-lf-t1}{10.9090}{26.4476}{every}
\wordat{341.255}{723.379}{zpl-Regular-lf-t1}{10.9090}{56.9291}{represented}
\wordat{400.906}{723.379}{zpl-Regular-lf-t1}{10.9090}{19.4969}{root}
\wordat{423.124}{723.379}{zpl-Regular-lf-t1}{10.9090}{25.2982}{class,}
\wordat{451.144}{723.379}{zpl-Regular-lf-t1}{10.9090}{41.2167}{omitting}
\wordat{495.083}{723.379}{zpl-Regular-lf-t1}{10.9090}{20.8198}{zero}
\wordat{79.065}{709.288}{zpl-Regular-lf-t1}{10.9090}{31.1108}{values}
\wordat{112.911}{709.288}{zpl-Regular-lf-t1}{10.9090}{58.5525}{throughout.}
\wordat{175.419}{709.288}{zpl-Regular-lf-t1}{10.9090}{23.4759}{Each}
\wordat{201.630}{709.288}{zpl-Regular-lf-t1}{10.9090}{29.1005}{prime}
\wordat{233.466}{709.288}{zpl-Regular-lf-t1}{10.9090}{16.7638}{can}
\wordat{252.965}{709.288}{zpl-Regular-lf-t1}{10.9090}{49.9290}{contribute}
\wordat{305.618}{709.288}{zpl-Regular-lf-t1}{10.9090}{33.7144}{several}
\wordat{342.068}{709.288}{zpl-Regular-lf-t1}{10.9090}{29.1444}{times.}
\wordat{375.167}{709.288}{zpl-Regular-lf-t1}{10.9090}{16.1706}{For}
\glyphat{394.399}{709.288}{NewPXMI}{10.9091}{63} 
\wordat{400.399}{713.248}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{407.921}{709.288}{pxsys}{10.9091}{21} 
\glyphat{419.136}{709.288}{NewPXMI}{10.9091}{29} 
\wordat{431.028}{709.288}{zpl-Regular-lf-t1}{10.9090}{11.8863}{all}
\wordat{445.650}{709.288}{zpl-Regular-lf-t1}{10.9090}{15.4016}{the}
\wordat{463.787}{709.288}{zpl-Regular-lf-t1}{10.9090}{34.2966}{indices}
\wordat{500.808}{709.288}{zpl-Regular-lf-t1}{10.9090}{15.0941}{are}
\wordat{79.370}{695.197}{zpl-Regular-lf-t1}{10.9090}{35.3524}{distinct}
\wordat{117.460}{695.197}{zpl-Regular-lf-t1}{10.9090}{37.5081}{modulo}
\glyphat{158.024}{695.197}{NewPXMI}{10.9091}{63} 
\wordat{164.024}{699.157}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{168.508}{695.197}{zpl-Regular-lf-t1}{10.9090}{2.6945}{,}
\wordat{173.940}{695.197}{zpl-Regular-lf-t1}{10.9090}{45.8181}{including}
\wordat{222.496}{695.197}{zpl-Regular-lf-t1}{10.9090}{26.6976}{when}
\glyphat{252.250}{695.197}{NewPXMI}{10.9091}{63} 
\wordat{258.250}{699.157}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{265.773}{695.197}{pxmiaX}{10.9091}{61} 
\glyphat{276.333}{695.197}{NewPXMI}{10.9091}{29} 
\wordat{285.493}{695.197}{zpl-Regular-lf-t1}{10.9090}{2.6945}{.}
\wordat{292.143}{695.197}{zpl-Regular-lf-t1}{10.9090}{15.2404}{We}
\wordat{310.110}{695.197}{zpl-Regular-lf-t1}{10.9090}{19.9504}{give}
\wordat{332.788}{695.197}{zpl-Regular-lf-t1}{10.9090}{15.1218}{the}
\wordat{350.636}{695.197}{zpl-Regular-lf-t1}{10.9090}{35.7728}{bounds}
\wordat{389.147}{695.197}{zpl-Regular-lf-t1}{10.9090}{13.5697}{for}
\wordat{405.443}{695.197}{zpl-Regular-lf-t1}{10.9090}{17.6655}{this}
\wordat{425.836}{695.197}{zpl-Regular-lf-t1}{10.9090}{26.6976}{range}
\wordat{455.271}{695.197}{zpl-Regular-lf-t1}{10.9090}{48.6096}{separately}
\wordat{506.618}{695.197}{zpl-Regular-lf-t1}{10.9090}{9.2908}{to}
\wordat{79.370}{681.105}{zpl-Regular-lf-t1}{10.9090}{31.1455}{record}
\wordat{113.243}{681.105}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{131.265}{681.105}{zpl-Regular-lf-t1}{10.9090}{45.1528}{constants}
}
\layer{
\wordat{179.145}{681.105}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{200.341}{681.105}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{218.363}{681.105}{zpl-Regular-lf-t1}{10.9090}{35.3673}{version}
\wordat{256.457}{681.105}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{272.919}{681.105}{zpl-Regular-lf-t1}{10.9090}{24.6436}{good}
\wordat{300.290}{681.105}{zpl-Regular-lf-t1}{10.9090}{33.5237}{primes}
\wordat{336.541}{681.105}{zpl-Regular-lf-t1}{10.9090}{38.4327}{without}
\wordat{377.701}{681.105}{zpl-Regular-lf-t1}{10.9090}{5.4546}{a}
\wordat{385.883}{681.105}{zpl-Regular-lf-t1}{10.9090}{52.5382}{primitivity}
\wordat{441.148}{681.105}{zpl-Regular-lf-t1}{10.9090}{58.8000}{assumption.}
\wordat{79.010}{659.808}{zpl-Bold-lf-t1}{10.9090}{43.9611}{Theorem}
\wordat{125.526}{659.808}{zpl-Bold-lf-t1}{10.9090}{13.3636}{3.1}
\wordat{141.456}{659.808}{zpl-Regular-lf-t1}{10.9090}{30.3943}{(Large}
\wordat{174.416}{659.808}{zpl-Regular-lf-t1}{10.9090}{28.3203}{prime}
\wordat{205.291}{659.808}{zpl-Regular-lf-t1}{10.9090}{39.7488}{squares)}
\wordat{245.040}{659.808}{zpl-Bold-lf-t1}{10.9090}{2.6727}{.}
\wordat{252.620}{659.808}{zpl-Italic-lf-t1}{10.9090}{14.5289}{For}
\wordat{269.706}{659.808}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{278.193}{659.808}{pxsys}{10.9091}{20} 
\glyphat{289.397}{659.808}{NewPXMI}{10.9091}{61} 
\glyphat{299.030}{659.808}{pxsys}{10.9091}{20} 
\glyphat{310.233}{659.808}{NewPXMI}{10.9091}{29} 
\wordat{321.958}{659.808}{zpl-Italic-lf-t1}{10.9090}{19.3185}{with}
\glyphat{344.060}{659.808}{NewPXMI}{10.9091}{27} 
\glyphat{350.562}{659.808}{pxsys}{10.9091}{185} 
\glyphat{354.555}{659.808}{NewPXMI}{10.9091}{61} 
\glyphat{361.165}{659.808}{pxsys}{10.9091}{186} 
\glyphat{367.973}{659.808}{pxmiaX}{10.9091}{60} 
\wordat{378.304}{659.808}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{386.313}{659.808}{zpl-Italic-lf-t1}{10.9090}{10.6909}{let}
\glyphat{399.564}{659.808}{pxsys}{10.9091}{76} 
\glyphat{408.935}{659.808}{pxsys}{10.9091}{185} 
\glyphat{412.928}{659.808}{NewPXMI}{10.9091}{61} 
\glyphat{419.539}{659.808}{pxsys}{10.9091}{186} 
\glyphat{426.346}{659.808}{pxmiaX}{10.9091}{61} 
\glyphat{436.677}{659.808}{pxsys}{10.9091}{102} 
\glyphat{442.262}{659.808}{NewPXMI}{10.9091}{63} 
\wordat{451.284}{659.808}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{457.371}{659.808}{NewPXMI}{10.9091}{63} 
\wordat{463.372}{663.768}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{470.886}{659.808}{pxsys}{10.9091}{21} 
\glyphat{482.090}{659.808}{NewPXMI}{10.9091}{29} 
\glyphat{491.581}{659.808}{NewPXMI}{10.9091}{150} 
\glyphat{499.228}{659.808}{NewPXMI}{10.9091}{63} 
\wordat{505.228}{663.768}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{512.742}{659.808}{pxsys}{10.9091}{106} 
\glyphat{79.588}{645.717}{NewPXMI}{10.9091}{27} 
\glyphat{86.090}{645.717}{pxsys}{10.9091}{185} 
\glyphat{90.083}{645.717}{NewPXMI}{10.9091}{61} 
\glyphat{96.693}{645.717}{pxsys}{10.9091}{186} 
\glyphat{100.468}{645.717}{pxsys}{10.9091}{103} 
\wordat{105.726}{645.717}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{112.392}{645.717}{zpl-Italic-lf-t1}{10.9090}{22.4291}{Then}
\glyphat{163.915}{641.687}{txexs}{11.4873}{213} 
\glyphat{179.111}{638.611}{pxsys}{7.9701}{48} 
\wordat{157.789}{616.576}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{161.774}{616.576}{pxsys}{7.9701}{20} 
\glyphat{167.744}{616.576}{NewPXMI}{7.9701}{61} 
\glyphat{172.574}{616.576}{pxsys}{7.9701}{20} 
\glyphat{178.543}{616.576}{NewPXMI}{7.9701}{29} 
\glyphat{205.410}{641.687}{txexs}{11.4873}{213} 
\glyphat{190.022}{616.122}{NewPXMI}{7.9701}{63} 
\glyphat{194.406}{616.122}{pxsys}{7.9701}{50} 
\glyphat{199.219}{616.122}{pxsys}{7.9701}{76} 
\glyphat{206.066}{616.122}{pxsys}{7.9701}{185} 
\glyphat{208.983}{616.122}{NewPXMI}{7.9701}{61} 
\glyphat{213.813}{616.122}{pxsys}{7.9701}{186} 
\glyphat{216.570}{616.122}{pxsys}{7.9701}{110} 
\glyphat{220.348}{616.122}{pxmiaX}{7.9701}{6} 
\glyphat{225.808}{616.122}{pxsys}{7.9701}{185} 
\glyphat{228.725}{616.122}{NewPXMI}{7.9701}{27} 
\glyphat{233.475}{616.122}{pxsys}{7.9701}{186} 
\glyphat{236.233}{629.927}{pxsys}{10.9091}{185} 
\glyphat{240.117}{629.927}{NewPXMI}{10.9091}{69} 
\glyphat{246.137}{628.291}{NewPXMI}{7.9701}{63} 
\glyphat{251.019}{629.927}{pxsys}{10.9091}{185} 
\glyphat{255.012}{629.927}{NewPXMI}{10.9091}{27} 
\glyphat{261.514}{629.927}{pxsys}{10.9091}{185} 
\glyphat{265.506}{629.927}{NewPXMI}{10.9091}{61} 
\glyphat{272.117}{629.927}{pxsys}{10.9091}{186} 
\glyphat{275.892}{629.927}{pxsys}{10.9091}{186} 
\glyphat{282.088}{629.927}{pxsys}{10.9091}{0} 
\wordat{291.808}{629.927}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{297.263}{629.927}{pxsys}{10.9091}{186} 
\wordat{302.859}{629.927}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{320.204}{629.927}{NewPXMI}{10.9091}{63} 
\glyphat{329.237}{629.927}{pxsys}{10.9091}{20} 
\wordat{340.212}{629.927}{zpl-Regular-lf-t1}{10.9090}{16.3637}{128}
\glyphat{356.794}{629.927}{NewPXMI}{10.9091}{24} 
\glyphat{364.530}{628.210}{NewPXMI}{7.9701}{51} 
\glyphat{369.253}{640.081}{pxsys}{10.9091}{112} 
\glyphat{377.544}{629.927}{NewPXMI}{10.9091}{29} 
\wordat{388.529}{629.927}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{403.726}{629.927}{pxsys}{10.9091}{185} 
\wordat{407.500}{629.927}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{413.173}{629.927}{NewPXMI}{10.9091}{23} 
\glyphat{420.275}{629.927}{NewPXMI}{10.9091}{29} 
\glyphat{429.439}{629.927}{pxsys}{10.9091}{186} 
\glyphat{433.388}{629.927}{NewPXMI}{10.9091}{149} 
\wordat{496.093}{629.927}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(3.2)}
}
\layer{
\wordat{79.370}{598.494}{zpl-Italic-lf-t1}{10.9090}{6.6655}{If}
\glyphat{88.981}{598.494}{NewPXMI}{10.9091}{27} 
\wordat{98.210}{598.494}{zpl-Italic-lf-t1}{10.9090}{7.2764}{is}
\wordat{108.214}{598.494}{zpl-Italic-lf-t1}{10.9090}{43.1782}{primitive,}
\wordat{154.119}{598.494}{zpl-Italic-lf-t1}{10.9090}{19.1237}{then}
\wordat{175.970}{598.494}{zpl-Italic-lf-t1}{10.9090}{16.9637}{also}
\glyphat{199.000}{585.110}{txexs}{11.4873}{213} 
\glyphat{214.197}{582.033}{pxsys}{7.9701}{48} 
\wordat{192.874}{559.999}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{196.859}{559.999}{pxsys}{7.9701}{20} 
\glyphat{202.829}{559.999}{NewPXMI}{7.9701}{61} 
\glyphat{207.659}{559.999}{pxsys}{7.9701}{20} 
\glyphat{213.628}{559.999}{NewPXMI}{7.9701}{29} 
\glyphat{230.664}{585.110}{txexs}{11.4873}{213} 
\glyphat{225.107}{559.544}{NewPXMI}{7.9701}{63} 
\glyphat{229.491}{559.544}{pxsys}{7.9701}{50} 
\glyphat{234.304}{559.544}{pxsys}{7.9701}{76} 
\glyphat{241.151}{559.544}{pxsys}{7.9701}{185} 
\glyphat{244.068}{559.544}{NewPXMI}{7.9701}{61} 
\glyphat{248.898}{559.544}{pxsys}{7.9701}{186} 
\wordat{253.474}{573.350}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{270.819}{573.350}{NewPXMI}{10.9091}{63} 
\glyphat{279.841}{573.350}{pxsys}{10.9091}{20} 
\wordat{290.827}{573.350}{zpl-Regular-lf-t1}{10.9090}{16.3637}{130}
\glyphat{307.409}{573.350}{NewPXMI}{10.9091}{24} 
\glyphat{315.144}{571.633}{NewPXMI}{7.9701}{51} 
\glyphat{319.867}{583.504}{pxsys}{10.9091}{112} 
\glyphat{328.157}{573.350}{NewPXMI}{10.9091}{29} 
\wordat{339.142}{573.350}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{354.339}{573.350}{pxsys}{10.9091}{185} 
\wordat{358.113}{573.350}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{363.786}{573.350}{NewPXMI}{10.9091}{23} 
\glyphat{370.888}{573.350}{NewPXMI}{10.9091}{29} 
\glyphat{380.052}{573.350}{pxsys}{10.9091}{186} 
\glyphat{384.153}{573.350}{NewPXMI}{10.9091}{150} 
\wordat{496.092}{573.350}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(3.3)}
\glyphat{223.599}{546.085}{txexs}{11.4873}{213} 
\glyphat{238.795}{543.008}{pxsys}{7.9701}{48} 
\wordat{217.472}{520.973}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{221.457}{520.973}{pxsys}{7.9701}{20} 
\glyphat{227.427}{520.973}{NewPXMI}{7.9701}{61} 
\glyphat{232.257}{520.973}{pxsys}{7.9701}{20} 
\glyphat{238.226}{520.973}{NewPXMI}{7.9701}{29} 
\glyphat{246.739}{534.325}{pxsys}{10.9091}{106} 
\glyphat{249.903}{534.325}{pxsys}{10.9091}{76} 
\glyphat{259.274}{534.325}{pxsys}{10.9091}{185} 
\glyphat{263.266}{534.325}{NewPXMI}{10.9091}{61} 
\glyphat{269.877}{534.325}{pxsys}{10.9091}{186} 
\glyphat{273.652}{534.325}{pxsys}{10.9091}{106} 
\glyphat{279.848}{534.325}{pxsys}{10.9091}{20} 
\wordat{290.834}{534.325}{zpl-Regular-lf-t1}{10.9090}{16.3637}{520}
\glyphat{307.415}{534.325}{NewPXMI}{10.9091}{24} 
\glyphat{315.144}{532.608}{NewPXMI}{7.9701}{51} 
\glyphat{319.867}{544.478}{pxsys}{10.9091}{112} 
\glyphat{328.157}{534.325}{NewPXMI}{10.9091}{29} 
\glyphat{340.058}{550.538}{txexs}{11.4873}{18} 
\wordat{344.528}{534.325}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{352.404}{534.325}{pxsys}{10.9091}{184} 
\wordat{364.465}{542.610}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{381.701}{542.610}{NewPXMI}{10.9091}{23} 
\wordat{363.325}{526.841}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{380.561}{526.841}{NewPXMI}{10.9091}{29} 
\glyphat{391.146}{550.538}{txexs}{11.4873}{19} 
\glyphat{398.298}{534.325}{NewPXMI}{10.9091}{149} 
\wordat{496.098}{534.325}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(3.4)}
\wordat{79.370}{499.810}{zpl-Bold-lf-t1}{10.9090}{16.3636}{3.1.}
\wordat{101.188}{499.810}{zpl-Bold-lf-t1}{10.9090}{50.9019}{Assigning}
\wordat{154.817}{499.810}{zpl-Bold-lf-t1}{10.9090}{51.8946}{valuations}
\wordat{209.439}{499.810}{zpl-Bold-lf-t1}{10.9090}{9.6982}{to}
\wordat{221.865}{499.810}{zpl-Bold-lf-t1}{10.9090}{45.2837}{algebraic}
\wordat{269.876}{499.810}{zpl-Bold-lf-t1}{10.9090}{24.8509}{roots}
\wordat{79.370}{481.734}{zpl-Italic-lf-t1}{10.9090}{23.4109}{Proof}
\wordat{105.508}{481.734}{zpl-Italic-lf-t1}{10.9090}{7.8764}{of}
\wordat{116.112}{481.734}{zpl-Italic-lf-t1}{10.9090}{42.1527}{Theorems}
\wordat{160.992}{481.734}{zpl-Italic-lf-t1}{10.9090}{7.8764}{A}
\wordat{171.596}{481.734}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\wordat{190.686}{481.734}{zpl-Italic-lf-t1}{10.9090}{13.6364}{3.1}
\wordat{204.323}{481.734}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{212.504}{481.734}{zpl-Regular-lf-t1}{10.9090}{37.6774}{Initially}
\wordat{252.898}{481.734}{zpl-Regular-lf-t1}{10.9090}{26.6918}{allow}
\glyphat{282.530}{481.734}{NewPXMI}{10.9091}{27} 
\wordat{291.750}{481.734}{zpl-Regular-lf-t1}{10.9090}{9.4413}{to}
\wordat{303.908}{481.734}{zpl-Regular-lf-t1}{10.9090}{22.4750}{have}
\wordat{329.099}{481.734}{zpl-Regular-lf-t1}{10.9090}{42.8362}{arbitrary}
\wordat{374.651}{481.734}{zpl-Regular-lf-t1}{10.9090}{35.9797}{content}
\wordat{413.347}{481.734}{zpl-Regular-lf-t1}{10.9090}{18.5430}{and}
\wordat{434.607}{481.734}{zpl-Regular-lf-t1}{10.9090}{20.2735}{take}
\wordat{457.596}{481.734}{zpl-Regular-lf-t1}{10.9090}{18.1049}{sets}
\glyphat{478.534}{481.734}{NewPXMI}{10.9091}{40} 
\glyphat{484.947}{480.098}{NewPXMI}{7.9701}{63} 
\wordat{492.547}{481.734}{zpl-Regular-lf-t1}{10.9090}{25.1694}{satis-}
\wordat{79.370}{467.643}{zpl-Regular-lf-t1}{10.9090}{25.4896}{fying}
\wordat{107.587}{467.643}{zpl-Regular-lf-t1}{10.9090}{15.4169}{the}
\wordat{125.731}{467.643}{zpl-Regular-lf-t1}{10.9090}{36.0901}{residue}
\wordat{164.548}{467.643}{zpl-Regular-lf-t1}{10.9090}{46.3937}{condition}
\wordat{213.669}{467.643}{zpl-Regular-lf-t1}{10.9090}{9.6658}{of}
\wordat{226.062}{467.643}{zpl-Regular-lf-t1}{10.9090}{43.7326}{Theorem}
\wordat{272.521}{467.643}{zpl-Regular-lf-t1}{10.9090}{8.5552}{A}
\wordat{281.076}{467.643}{zpl-Regular-lf-t1}{10.9090}{2.7491}{.}
\wordat{286.553}{467.643}{zpl-Regular-lf-t1}{10.9090}{15.5489}{We}
}
\layer{
\wordat{304.829}{467.643}{zpl-Regular-lf-t1}{10.9090}{19.0787}{first}
\wordat{326.634}{467.643}{zpl-Regular-lf-t1}{10.9090}{40.6096}{estimate}
\wordat{369.971}{467.643}{zpl-Regular-lf-t1}{10.9090}{15.4169}{the}
\wordat{388.115}{467.643}{zpl-Regular-lf-t1}{10.9090}{20.0354}{part}
\wordat{410.878}{467.643}{zpl-Regular-lf-t1}{10.9090}{9.6658}{of}
\wordat{423.271}{467.643}{zpl-Regular-lf-t1}{10.9090}{22.0478}{each}
\wordat{448.046}{467.643}{zpl-Regular-lf-t1}{10.9090}{45.8989}{valuation}
\wordat{496.672}{467.643}{zpl-Regular-lf-t1}{10.9090}{19.2327}{that}
\wordat{79.370}{453.552}{zpl-Regular-lf-t1}{10.9090}{16.6473}{can}
\wordat{98.745}{453.552}{zpl-Regular-lf-t1}{10.9090}{11.2582}{be}
\wordat{112.730}{453.552}{zpl-Regular-lf-t1}{10.9090}{42.1855}{assigned}
\wordat{157.643}{453.552}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\wordat{169.774}{453.552}{zpl-Regular-lf-t1}{10.9090}{5.4545}{a}
\wordat{177.956}{453.552}{zpl-Regular-lf-t1}{10.9090}{28.6146}{single}
\wordat{209.297}{453.552}{zpl-Regular-lf-t1}{10.9090}{22.3419}{root.}
\wordat{235.577}{453.552}{zpl-Regular-lf-t1}{10.9090}{52.5710}{Primitivity}
\wordat{290.876}{453.552}{zpl-Regular-lf-t1}{10.9090}{18.6219}{will}
\wordat{312.225}{453.552}{zpl-Regular-lf-t1}{10.9090}{24.6655}{enter}
\wordat{339.618}{453.552}{zpl-Regular-lf-t1}{10.9090}{21.2727}{only}
\wordat{363.618}{453.552}{zpl-Regular-lf-t1}{10.9090}{27.0218}{when}
\wordat{393.367}{453.552}{zpl-Regular-lf-t1}{10.9090}{13.8873}{we}
\wordat{409.981}{453.552}{zpl-Regular-lf-t1}{10.9090}{31.5818}{bound}
\wordat{444.290}{453.552}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{462.312}{453.552}{zpl-Regular-lf-t1}{10.9090}{52.4182}{remainder.}
\wordat{79.370}{436.854}{zpl-Italic-lf-t1}{10.9090}{35.3625}{Integral}
\wordat{117.959}{436.854}{zpl-Italic-lf-t1}{10.9090}{24.6469}{roots.}
\wordat{148.059}{436.854}{zpl-Regular-lf-t1}{10.9090}{15.7562}{Let}
\glyphat{167.152}{436.854}{NewPXMI_gnu}{10.9091}{26} 
\wordat{173.131}{435.218}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{177.941}{436.854}{NewPXMI}{10.9091}{150} 
\glyphat{182.883}{436.854}{NewPXMI}{10.9091}{149} 
\glyphat{187.781}{436.854}{NewPXMI}{10.9091}{149} 
\glyphat{192.690}{436.854}{NewPXMI}{10.9091}{149} 
\glyphat{197.752}{436.854}{NewPXMI}{10.9091}{150} 
\glyphat{202.617}{436.854}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{208.838}{435.137}{NewPXMI}{7.9701}{51} 
\wordat{216.790}{436.854}{zpl-Regular-lf-t1}{10.9090}{11.4834}{be}
\wordat{231.500}{436.854}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{250.328}{436.854}{zpl-Regular-lf-t1}{10.9090}{36.4975}{distinct}
\wordat{290.063}{436.854}{zpl-Regular-lf-t1}{10.9090}{24.7248}{roots}
\wordat{318.015}{436.854}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{331.243}{436.854}{NewPXMI}{10.9091}{27} 
\wordat{337.745}{436.854}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{345.968}{436.854}{zpl-Regular-lf-t1}{10.9090}{22.9222}{Take}
\wordat{372.117}{436.854}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{380.908}{436.854}{zpl-Regular-lf-t1}{10.9090}{25.4036}{finite}
\wordat{409.549}{436.854}{zpl-Regular-lf-t1}{10.9090}{31.3233}{Galois}
\wordat{444.099}{436.854}{zpl-Regular-lf-t1}{10.9090}{47.0127}{extension}
\glyphat{494.556}{436.854}{NewPXMI}{10.9091}{32} 
\glyphat{502.334}{436.854}{pxsys}{10.9091}{157} 
\glyphat{507.614}{436.854}{txmiaSTbb}{11.4873}{81} 
\wordat{79.370}{422.763}{zpl-Regular-lf-t1}{10.9090}{51.2728}{containing}
\wordat{133.370}{422.763}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{151.392}{422.763}{zpl-Regular-lf-t1}{10.9090}{24.2400}{roots}
\wordat{178.359}{422.763}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{199.555}{432.367}{pxsys}{10.9091}{112} 
\glyphat{207.628}{422.763}{pxsys}{10.9091}{0} 
\wordat{214.926}{422.763}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{220.381}{422.763}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{227.046}{422.763}{zpl-Regular-lf-t1}{10.9090}{23.3127}{Each}
\glyphat{253.632}{422.763}{NewPXMI}{10.9091}{72} 
\glyphat{259.753}{421.127}{NewPXMI}{7.9701}{57} 
\glyphat{265.896}{422.763}{pxmiaX}{10.9091}{61} 
\glyphat{276.663}{422.763}{NewPXMI}{10.9091}{48} 
\glyphat{282.161}{422.763}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{288.695}{421.127}{NewPXMI}{7.9701}{57} 
\wordat{294.534}{422.763}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{305.061}{422.763}{zpl-Regular-lf-t1}{10.9090}{37.3091}{integral}
\wordat{345.098}{422.763}{zpl-Regular-lf-t1}{10.9090}{24.2182}{since}
\glyphat{219.879}{388.254}{NewPXMI}{10.9091}{28} 
\glyphat{228.083}{388.254}{pxsys}{10.9091}{185} 
\glyphat{231.639}{388.254}{NewPXMI}{10.9091}{46} 
\glyphat{239.439}{388.254}{pxsys}{10.9091}{186} 
\glyphat{246.246}{388.254}{pxmiaX}{10.9091}{61} 
\glyphat{257.014}{388.254}{NewPXMI}{10.9091}{48} 
\glyphat{262.637}{392.759}{NewPXMI}{7.9701}{51} 
\glyphat{266.861}{392.759}{pxsys}{7.9701}{0} 
\wordat{272.193}{392.759}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{276.894}{388.254}{NewPXMI}{10.9091}{27} 
\glyphat{283.396}{388.254}{pxsys}{10.9091}{185} 
\glyphat{286.952}{388.254}{NewPXMI}{10.9091}{46} 
\glyphat{294.752}{388.254}{pxsys}{10.9091}{157} 
\glyphat{300.469}{388.254}{NewPXMI}{10.9091}{48} 
\glyphat{305.858}{388.254}{pxsys}{10.9091}{186} 
\glyphat{312.665}{388.254}{pxmiaX}{10.9091}{61} 
\glyphat{328.782}{402.316}{NewPXMI}{7.9701}{51} 
\glyphat{322.991}{400.014}{txexs}{11.4873}{214} 
\glyphat{325.088}{374.903}{NewPXMI}{7.9701}{57} 
\glyphat{327.702}{374.903}{pxmiaX}{7.9701}{61} 
\wordat{333.034}{374.903}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{338.558}{388.254}{pxsys}{10.9091}{185} 
\glyphat{342.114}{388.254}{NewPXMI}{10.9091}{46} 
\glyphat{352.336}{388.254}{pxsys}{10.9091}{0} 
\glyphat{362.602}{388.254}{NewPXMI}{10.9091}{72} 
\glyphat{368.728}{386.618}{NewPXMI}{7.9701}{57} 
\glyphat{371.840}{388.254}{pxsys}{10.9091}{186} 
\wordat{79.370}{353.578}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{90.953}{353.578}{zpl-Regular-lf-t1}{10.9090}{30.5555}{monic}
\wordat{125.137}{353.578}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\glyphat{138.475}{353.578}{txmiaSTbb}{11.4873}{90} 
}
\layer{
\glyphat{145.494}{353.578}{pxsys}{10.9091}{187} 
\glyphat{149.094}{353.578}{NewPXMI}{10.9091}{46} 
\glyphat{156.894}{353.578}{pxsys}{10.9091}{188} 
\wordat{160.707}{353.578}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{170.121}{353.578}{zpl-Regular-lf-t1}{10.9090}{11.8506}{At}
\wordat{185.599}{353.578}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{211.536}{353.578}{zpl-Regular-lf-t1}{10.9090}{41.6160}{complex}
\wordat{256.780}{353.578}{zpl-Regular-lf-t1}{10.9090}{56.1371}{embedding}
\glyphat{316.545}{353.578}{pxsys}{10.9091}{106} 
\glyphat{320.036}{353.578}{NewPXMI_gnu}{10.9091}{30} 
\glyphat{326.505}{353.578}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{333.041}{351.942}{NewPXMI}{7.9701}{57} 
\glyphat{336.154}{353.578}{pxsys}{10.9091}{106} 
\glyphat{343.594}{353.578}{pxsys}{10.9091}{20} 
\wordat{355.823}{353.578}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{364.201}{353.578}{pxsys}{10.9091}{184} 
\glyphat{374.641}{353.578}{NewPXMI}{10.9091}{23} 
\glyphat{381.525}{353.578}{pxsys}{10.9091}{157} 
\glyphat{387.241}{353.578}{NewPXMI}{10.9091}{48} 
\wordat{396.261}{353.578}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{418.726}{353.578}{pxsys}{10.9091}{106} 
\glyphat{422.217}{353.578}{NewPXMI_gnu}{10.9091}{30} 
\glyphat{429.122}{353.578}{NewPXMI}{10.9091}{72} 
\glyphat{435.244}{351.942}{NewPXMI}{7.9701}{57} 
\glyphat{438.356}{353.578}{pxsys}{10.9091}{106} 
\glyphat{445.796}{353.578}{pxsys}{10.9091}{20} 
\wordat{458.025}{353.578}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{463.698}{353.578}{NewPXMI}{10.9091}{23} 
\wordat{470.587}{353.578}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{480.001}{353.578}{zpl-Regular-lf-t1}{10.9090}{37.2652}{Indeed,}
\wordat{79.370}{339.487}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{97.479}{339.487}{pxsys}{10.9091}{106} 
\glyphat{100.970}{339.487}{NewPXMI}{10.9091}{73} 
\glyphat{106.359}{339.487}{pxsys}{10.9091}{106} 
\glyphat{114.683}{339.487}{NewPXMI_gnu}{10.9091}{55} 
\wordat{127.152}{339.487}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{135.792}{339.487}{pxsys}{10.9091}{184} 
\glyphat{146.494}{339.487}{NewPXMI}{10.9091}{23} 
\glyphat{153.377}{339.487}{pxsys}{10.9091}{157} 
\glyphat{159.094}{339.487}{NewPXMI}{10.9091}{48} 
\wordat{168.577}{339.487}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{188.272}{339.487}{zpl-Regular-lf-t1}{10.9090}{36.8313}{leading}
\wordat{229.198}{339.487}{zpl-Regular-lf-t1}{10.9090}{23.2894}{term}
\wordat{256.583}{339.487}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{270.676}{339.487}{NewPXMI}{10.9091}{27} 
\glyphat{277.178}{339.487}{pxsys}{10.9091}{185} 
\glyphat{281.280}{339.487}{NewPXMI}{10.9091}{73} 
\glyphat{286.669}{339.487}{pxsys}{10.9091}{186} 
\wordat{294.539}{339.487}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{315.392}{339.487}{zpl-Regular-lf-t1}{10.9090}{44.0751}{modulus}
\wordat{363.561}{339.487}{zpl-Regular-lf-t1}{10.9090}{34.9952}{greater}
\wordat{402.652}{339.487}{zpl-Regular-lf-t1}{10.9090}{22.3102}{than}
\glyphat{429.273}{339.487}{NewPXMI}{10.9091}{23} 
\glyphat{437.975}{347.532}{txexs}{11.4873}{205} 
\glyphat{447.498}{336.956}{NewPXMI}{7.9701}{56} 
\glyphat{450.280}{336.956}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{456.026}{336.956}{NewPXMI}{7.9701}{51} 
\glyphat{462.566}{339.487}{pxsys}{10.9091}{106} 
\glyphat{466.057}{339.487}{NewPXMI}{10.9091}{73} 
\glyphat{471.446}{339.487}{pxsys}{10.9091}{106} 
\glyphat{474.849}{343.447}{NewPXMI}{7.9701}{56} 
\wordat{477.961}{339.487}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{488.788}{339.487}{zpl-Regular-lf-t1}{10.9090}{27.1172}{Write}
\glyphat{79.588}{325.396}{NewPXMI}{10.9091}{39} 
\glyphat{87.351}{323.760}{NewPXMI}{7.9701}{27} 
\glyphat{95.630}{325.396}{pxmiaX}{10.9091}{61} 
\glyphat{105.961}{325.396}{pxsys}{10.9091}{106} 
\wordat{110.935}{325.396}{zpl-Regular-lf-t1}{10.9090}{16.9200}{Res}
\glyphat{127.855}{325.396}{pxsys}{10.9091}{185} 
\glyphat{131.848}{325.396}{NewPXMI}{10.9091}{27} 
\glyphat{138.677}{325.396}{NewPXMI}{10.9091}{150} 
\glyphat{143.663}{325.396}{NewPXMI}{10.9091}{27} 
\glyphat{150.165}{329.356}{pxsys}{7.9701}{48} 
\glyphat{153.174}{325.396}{pxsys}{10.9091}{186} 
\glyphat{156.949}{325.396}{pxsys}{10.9091}{106} 
\wordat{162.839}{325.396}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{184.036}{325.396}{pxmiaX}{10.9091}{1} 
\glyphat{194.585}{325.396}{pxmiaX}{10.9091}{61} 
\glyphat{204.916}{325.396}{pxsys}{10.9091}{106} 
\wordat{209.890}{325.396}{zpl-Regular-lf-t1}{10.9090}{16.9200}{Res}
\glyphat{226.810}{325.396}{pxsys}{10.9091}{185} 
\glyphat{230.803}{325.396}{NewPXMI}{10.9091}{28} 
\glyphat{239.334}{325.396}{NewPXMI}{10.9091}{150} 
\glyphat{244.320}{325.396}{NewPXMI}{10.9091}{28} 
\glyphat{252.522}{329.356}{pxsys}{7.9701}{48} 
\glyphat{255.530}{325.396}{pxsys}{10.9091}{186} 
\glyphat{259.305}{325.396}{pxsys}{10.9091}{106} 
\wordat{262.468}{325.396}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{269.134}{325.396}{zpl-Regular-lf-t1}{10.9090}{24.6109}{Then}
\wordat{157.970}{302.638}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{166.457}{302.638}{pxsys}{10.9091}{20} 
\glyphat{177.443}{302.638}{pxmiaX}{10.9091}{1} 
\glyphat{187.981}{302.638}{pxmiaX}{10.9091}{61} 
\glyphat{198.313}{314.398}{txexs}{11.4873}{214} 
\glyphat{200.043}{289.115}{NewPXMI}{7.9701}{57} 
\glyphat{202.825}{289.115}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{208.730}{289.115}{NewPXMI}{7.9701}{58} 
\glyphat{215.698}{302.638}{pxsys}{10.9091}{106} 
\glyphat{219.407}{302.638}{NewPXMI}{10.9091}{72} 
\glyphat{225.529}{301.001}{NewPXMI}{7.9701}{57} 
}
\layer{
\glyphat{231.066}{302.638}{pxsys}{10.9091}{0} 
\glyphat{241.331}{302.638}{NewPXMI}{10.9091}{72} 
\glyphat{247.295}{300.921}{NewPXMI}{7.9701}{58} 
\glyphat{251.771}{302.638}{pxsys}{10.9091}{106} 
\wordat{254.934}{307.143}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{262.448}{302.638}{pxsys}{10.9091}{20} 
\glyphat{273.433}{302.638}{pxsys}{10.9091}{185} 
\wordat{277.208}{302.638}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{282.881}{302.638}{NewPXMI}{10.9091}{23} 
\glyphat{289.764}{302.638}{pxsys}{10.9091}{186} 
\glyphat{293.775}{307.143}{NewPXMI}{7.9701}{51} 
\glyphat{297.999}{307.143}{pxsys}{7.9701}{185} 
\glyphat{300.996}{307.143}{NewPXMI}{7.9701}{51} 
\glyphat{305.220}{307.143}{pxsys}{7.9701}{0} 
\wordat{310.552}{307.143}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{314.537}{307.143}{pxsys}{7.9701}{186} 
\glyphat{318.120}{302.638}{NewPXMI}{10.9091}{150} 
\glyphat{344.596}{302.638}{pxmiaX}{10.9091}{6} 
\glyphat{352.069}{302.638}{pxsys}{10.9091}{185} 
\glyphat{356.062}{302.638}{NewPXMI}{10.9091}{27} 
\glyphat{362.564}{302.638}{pxsys}{10.9091}{186} 
\glyphat{369.360}{302.638}{pxmiaX}{10.9091}{61} 
\glyphat{379.691}{302.638}{pxsys}{10.9091}{102} 
\glyphat{385.276}{302.638}{NewPXMI}{10.9091}{63} 
\wordat{394.309}{302.638}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{400.396}{302.638}{NewPXMI}{10.9091}{63} 
\glyphat{409.429}{302.638}{pxsys}{10.9091}{106} 
\glyphat{416.051}{302.638}{NewPXMI}{10.9091}{48} 
\glyphat{421.440}{302.638}{pxmiaX}{10.9091}{1} 
\glyphat{428.956}{302.638}{pxsys}{10.9091}{103} 
\glyphat{434.389}{302.638}{NewPXMI}{10.9091}{149} 
\wordat{496.091}{302.638}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(3.5)}
\wordat{79.370}{266.061}{zpl-Regular-lf-t1}{10.9090}{9.8250}{In}
\wordat{91.921}{266.061}{zpl-Regular-lf-t1}{10.9090}{17.0199}{fact}
\glyphat{111.886}{266.061}{NewPXMI}{10.9091}{39} 
\glyphat{119.649}{264.425}{NewPXMI}{7.9701}{27} 
\glyphat{127.927}{266.061}{pxmiaX}{10.9091}{61} 
\glyphat{138.694}{266.061}{NewPXMI}{10.9091}{48} 
\wordat{144.081}{270.021}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{148.305}{270.021}{NewPXMI}{7.9701}{51} 
\glyphat{152.529}{270.021}{pxsys}{7.9701}{0} 
\wordat{157.861}{270.021}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{164.163}{274.106}{txexs}{11.4873}{206} 
\glyphat{175.575}{263.530}{NewPXMI}{7.9701}{57} 
\glyphat{178.357}{263.530}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{184.262}{263.530}{NewPXMI}{7.9701}{58} 
\glyphat{190.556}{266.061}{pxsys}{10.9091}{106} 
\glyphat{193.829}{266.061}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{200.365}{264.425}{NewPXMI}{7.9701}{57} 
\glyphat{205.890}{266.061}{pxsys}{10.9091}{0} 
\glyphat{215.708}{266.061}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{222.086}{264.344}{NewPXMI}{7.9701}{58} 
\glyphat{226.561}{266.061}{pxsys}{10.9091}{106} 
\wordat{229.725}{270.021}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{237.238}{266.061}{pxmiaX}{10.9091}{61} 
\glyphat{248.005}{266.061}{NewPXMI}{10.9091}{48} 
\wordat{253.392}{270.021}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{257.377}{270.021}{pxsys}{7.9701}{0} 
\glyphat{262.709}{270.021}{pxsys}{7.9701}{185} 
\glyphat{265.706}{270.021}{NewPXMI}{7.9701}{51} 
\glyphat{269.930}{270.021}{pxsys}{7.9701}{0} 
\wordat{275.262}{270.021}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{279.247}{270.021}{pxsys}{7.9701}{186} 
\glyphat{282.005}{270.021}{pxsys}{7.9701}{185} 
\glyphat{285.001}{270.021}{NewPXMI}{7.9701}{51} 
\glyphat{289.226}{270.021}{pxsys}{7.9701}{0} 
\wordat{294.558}{270.021}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{298.543}{270.021}{pxsys}{7.9701}{186} 
\glyphat{301.798}{266.061}{pxmiaX}{10.9091}{1} 
\wordat{309.315}{266.061}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{315.922}{266.061}{zpl-Regular-lf-t1}{10.9090}{23.7552}{Thus}
\glyphat{342.619}{266.061}{NewPXMI}{10.9091}{39} 
\glyphat{350.382}{264.425}{NewPXMI}{7.9701}{27} 
\glyphat{358.661}{266.061}{pxsys}{10.9091}{20} 
\glyphat{370.083}{266.061}{NewPXMI}{10.9091}{48} 
\glyphat{375.472}{266.061}{pxmiaX}{10.9091}{1} 
\wordat{385.708}{266.061}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{406.534}{266.061}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{424.238}{266.061}{zpl-Regular-lf-t1}{10.9090}{17.8111}{two}
\wordat{444.765}{266.061}{zpl-Regular-lf-t1}{10.9090}{46.5055}{resultants}
\wordat{493.996}{266.061}{zpl-Regular-lf-t1}{10.9090}{21.9057}{have}
\wordat{79.370}{251.970}{zpl-Regular-lf-t1}{10.9090}{26.5418}{equal}
\wordat{108.639}{251.970}{zpl-Regular-lf-t1}{10.9090}{50.1600}{valuations}
\wordat{161.526}{251.970}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\glyphat{173.592}{251.970}{NewPXMI}{10.9091}{63} 
\put(182.619,251.970){\scalebox{0.9998}{$\nmid$}}
\glyphat{190.867}{251.970}{NewPXMI}{10.9091}{48} 
\wordat{196.256}{251.970}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{202.921}{251.970}{zpl-Regular-lf-t1}{10.9090}{32.0400}{Empty}
\wordat{237.689}{251.970}{zpl-Regular-lf-t1}{10.9090}{43.0909}{products}
\wordat{283.507}{251.970}{zpl-Regular-lf-t1}{10.9090}{14.9891}{are}
\wordat{301.223}{251.970}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{306.678}{251.970}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.065}{235.272}{zpl-Italic-lf-t1}{10.9090}{31.0340}{Lifting}
\wordat{113.025}{235.272}{zpl-Italic-lf-t1}{10.9090}{8.6459}{at}
\wordat{124.598}{235.272}{zpl-Italic-lf-t1}{10.9090}{11.1273}{an}
\wordat{138.652}{235.272}{zpl-Italic-lf-t1}{10.9090}{40.2807}{arbitrary}
\wordat{181.859}{235.272}{zpl-Italic-lf-t1}{10.9090}{28.7529}{prime.}
\wordat{216.064}{235.272}{zpl-Regular-lf-t1}{10.9090}{17.0581}{Put}
\glyphat{236.704}{235.272}{NewPXMI}{10.9091}{17} 
}
\layer{
\glyphat{242.725}{233.636}{NewPXMI}{7.9701}{63} 
\glyphat{250.917}{235.272}{pxmiaX}{10.9091}{61} 
\glyphat{261.630}{235.272}{NewPXMI}{10.9091}{69} 
\glyphat{267.655}{233.636}{NewPXMI}{7.9701}{63} 
\glyphat{272.537}{235.272}{pxsys}{10.9091}{185} 
\glyphat{276.530}{235.272}{NewPXMI}{10.9091}{39} 
\glyphat{284.293}{233.636}{NewPXMI}{7.9701}{27} 
\glyphat{289.541}{235.272}{pxsys}{10.9091}{186} 
\wordat{293.315}{235.272}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{300.637}{235.272}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\glyphat{320.171}{235.272}{NewPXMI}{10.9091}{61} 
\glyphat{330.087}{235.272}{pxsys}{10.9091}{50} 
\glyphat{340.102}{235.272}{NewPXMI}{10.9091}{40} 
\glyphat{346.514}{233.636}{NewPXMI}{7.9701}{63} 
\wordat{354.324}{235.272}{zpl-Regular-lf-t1}{10.9090}{25.8709}{write}
\glyphat{383.451}{235.272}{NewPXMI}{10.9091}{52} 
\glyphat{391.764}{235.272}{pxmiaX}{10.9091}{61} 
\glyphat{402.487}{235.272}{NewPXMI}{10.9091}{69} 
\glyphat{408.507}{233.636}{NewPXMI}{7.9701}{63} 
\glyphat{413.388}{235.272}{pxsys}{10.9091}{185} 
\glyphat{417.381}{235.272}{NewPXMI}{10.9091}{27} 
\glyphat{423.883}{235.272}{pxsys}{10.9091}{185} 
\glyphat{427.875}{235.272}{NewPXMI}{10.9091}{61} 
\glyphat{434.486}{235.272}{pxsys}{10.9091}{186} 
\glyphat{438.261}{235.272}{pxsys}{10.9091}{186} 
\wordat{442.035}{235.272}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{449.357}{235.272}{zpl-Regular-lf-t1}{10.9090}{7.4553}{If}
\glyphat{460.071}{235.272}{NewPXMI}{10.9091}{52} 
\glyphat{468.384}{235.272}{pxsys}{10.9091}{20} 
\wordat{479.653}{235.272}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{485.762}{235.272}{NewPXMI}{10.9091}{17} 
\glyphat{491.781}{233.636}{NewPXMI}{7.9701}{63} 
\glyphat{499.199}{235.272}{pxsys}{10.9091}{184} 
\wordat{509.028}{235.272}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{514.487}{235.272}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{79.370}{221.181}{zpl-Regular-lf-t1}{10.9090}{13.6754}{set}
\glyphat{97.907}{221.181}{NewPXMI}{10.9091}{49} 
\glyphat{103.444}{219.544}{NewPXMI}{7.9701}{61} 
\glyphat{108.513}{219.544}{NewPXMI}{7.9701}{150} 
\glyphat{110.904}{219.544}{NewPXMI}{7.9701}{63} 
\glyphat{121.628}{221.181}{pxmiaX}{10.9091}{61} 
\wordat{134.773}{221.181}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{140.224}{221.181}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{153.020}{221.181}{zpl-Regular-lf-t1}{10.9090}{51.5193}{Otherwise}
\wordat{209.291}{221.181}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{229.643}{221.181}{zpl-Regular-lf-t1}{10.9090}{38.5226}{identity}
\glyphat{272.698}{221.181}{NewPXMI}{10.9091}{42} 
\glyphat{282.276}{221.181}{NewPXMI}{10.9091}{27} 
\glyphat{292.323}{221.181}{pxsys}{10.9091}{184} 
\glyphat{302.960}{221.181}{NewPXMI}{10.9091}{43} 
\glyphat{311.949}{221.181}{NewPXMI}{10.9091}{27} 
\glyphat{318.447}{225.141}{pxsys}{7.9701}{48} 
\glyphat{327.298}{221.181}{pxmiaX}{10.9091}{61} 
\glyphat{340.443}{221.181}{pxsys}{10.9091}{6} 
\glyphat{347.960}{221.181}{NewPXMI}{10.9091}{39} 
\glyphat{355.718}{219.544}{NewPXMI}{7.9701}{27} 
\wordat{365.719}{221.181}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{393.038}{221.181}{NewPXMI}{10.9091}{42} 
\glyphat{402.725}{221.181}{NewPXMI}{10.9091}{150} 
\glyphat{407.274}{221.181}{NewPXMI}{10.9091}{43} 
\glyphat{421.882}{221.181}{pxsys}{10.9091}{50} 
\glyphat{434.318}{221.181}{txmiaSTbb}{11.4873}{90} 
\glyphat{441.326}{221.181}{pxsys}{10.9091}{187} 
\glyphat{444.926}{221.181}{NewPXMI}{10.9091}{41} 
\glyphat{452.289}{221.181}{pxsys}{10.9091}{188} 
\wordat{460.864}{221.181}{zpl-Regular-lf-t1}{10.9090}{30.8337}{shows}
\wordat{496.449}{221.181}{zpl-Regular-lf-t1}{10.9090}{19.4616}{that}
\glyphat{79.697}{207.090}{NewPXMI}{10.9091}{66} 
\glyphat{87.628}{207.090}{pxmiaX}{10.9091}{61} 
\glyphat{98.068}{207.090}{NewPXMI}{10.9091}{69} 
\glyphat{104.084}{205.453}{NewPXMI}{7.9701}{63} 
\glyphat{108.966}{207.090}{pxsys}{10.9091}{185} 
\glyphat{112.959}{207.090}{NewPXMI}{10.9091}{27} 
\glyphat{119.460}{211.050}{pxsys}{7.9701}{48} 
\glyphat{122.469}{207.090}{pxsys}{10.9091}{185} 
\glyphat{126.462}{207.090}{NewPXMI}{10.9091}{61} 
\glyphat{133.073}{207.090}{pxsys}{10.9091}{186} 
\glyphat{136.847}{207.090}{pxsys}{10.9091}{186} 
\glyphat{143.654}{207.090}{pxsys}{10.9091}{20} 
\glyphat{155.294}{207.090}{NewPXMI}{10.9091}{17} 
\glyphat{161.310}{205.453}{NewPXMI}{7.9701}{63} 
\wordat{166.192}{207.090}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{172.857}{207.090}{zpl-Regular-lf-t1}{10.9090}{10.0255}{In}
\wordat{185.610}{207.090}{zpl-Regular-lf-t1}{10.9090}{17.8691}{this}
\wordat{206.207}{207.090}{zpl-Regular-lf-t1}{10.9090}{20.1491}{case}
\wordat{229.083}{207.090}{zpl-Regular-lf-t1}{10.9090}{16.6909}{put}
\glyphat{248.719}{207.090}{NewPXMI}{10.9091}{60} 
\glyphat{260.785}{207.090}{pxmiaX}{10.9091}{61} 
\glyphat{271.443}{207.090}{NewPXMI}{10.9091}{52} 
\glyphat{278.872}{207.090}{pxsys}{10.9091}{0} 
\glyphat{288.919}{207.090}{NewPXMI}{10.9091}{66} 
\wordat{296.545}{207.090}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{317.850}{207.090}{NewPXMI}{10.9091}{49} 
\glyphat{323.387}{205.453}{NewPXMI}{7.9701}{61} 
\glyphat{328.456}{205.453}{NewPXMI}{7.9701}{150} 
\glyphat{330.847}{205.453}{NewPXMI}{7.9701}{63} 
\glyphat{338.759}{207.090}{pxmiaX}{10.9091}{61} 
\glyphat{349.308}{207.090}{NewPXMI}{10.9091}{60} 
\glyphat{360.763}{207.090}{pxsys}{10.9091}{0} 
\wordat{370.483}{207.090}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
}
\layer{
\wordat{375.937}{207.090}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{382.603}{207.090}{zpl-Regular-lf-t1}{10.9090}{10.0255}{In}
\wordat{395.355}{207.090}{zpl-Regular-lf-t1}{10.9090}{21.8946}{both}
\wordat{419.977}{207.090}{zpl-Regular-lf-t1}{10.9090}{24.7746}{cases}
\wordat{244.313}{184.331}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\glyphat{252.800}{184.331}{pxsys}{10.9091}{20} 
\glyphat{264.113}{184.331}{NewPXMI}{10.9091}{52} 
\glyphat{271.542}{184.331}{pxsys}{10.9091}{0} 
\wordat{281.262}{184.331}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{289.139}{184.331}{pxsys}{10.9091}{0} 
\glyphat{298.968}{184.331}{NewPXMI}{10.9091}{49} 
\glyphat{304.509}{182.695}{NewPXMI}{7.9701}{61} 
\glyphat{309.578}{182.695}{NewPXMI}{7.9701}{150} 
\glyphat{311.969}{182.695}{NewPXMI}{7.9701}{63} 
\glyphat{319.881}{184.331}{pxsys}{10.9091}{20} 
\wordat{330.867}{184.331}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{336.976}{184.331}{NewPXMI}{10.9091}{17} 
\glyphat{342.994}{182.695}{NewPXMI}{7.9701}{63} 
\glyphat{348.050}{184.331}{NewPXMI}{10.9091}{149} 
\wordat{496.097}{184.331}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(3.6)}
\wordat{79.370}{161.573}{zpl-Regular-lf-t1}{10.9090}{41.2255}{Suppose}
\glyphat{123.432}{161.573}{NewPXMI}{10.9091}{49} 
\glyphat{128.969}{159.937}{NewPXMI}{7.9701}{61} 
\glyphat{134.038}{159.937}{NewPXMI}{7.9701}{150} 
\glyphat{136.429}{159.937}{NewPXMI}{7.9701}{63} 
\glyphat{144.570}{161.573}{NewPXMI_gnu}{10.9091}{55} 
\wordat{155.141}{161.573}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{160.596}{161.573}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{167.261}{161.573}{zpl-Regular-lf-t1}{10.9090}{24.6109}{Then}
\glyphat{194.817}{161.573}{NewPXMI}{10.9091}{60} 
\glyphat{206.883}{161.573}{pxsys}{10.9091}{21} 
\wordat{217.857}{161.573}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{226.039}{161.573}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{223.285}{138.815}{NewPXMI}{10.9091}{37} 
\glyphat{230.496}{138.815}{pxsys}{10.9091}{185} 
\glyphat{234.052}{138.815}{NewPXMI}{10.9091}{42} 
\glyphat{243.412}{138.815}{pxsys}{10.9091}{186} 
\glyphat{250.220}{138.815}{pxmiaX}{10.9091}{61} 
\glyphat{260.878}{138.815}{NewPXMI}{10.9091}{63} 
\glyphat{266.872}{143.320}{pxsys}{7.9701}{0} 
\glyphat{272.443}{143.320}{NewPXMI}{7.9701}{52} 
\glyphat{276.818}{138.815}{NewPXMI}{10.9091}{27} 
\glyphat{283.320}{138.815}{pxsys}{10.9091}{185} 
\glyphat{287.313}{138.815}{NewPXMI}{10.9091}{61} 
\glyphat{296.345}{138.815}{pxsys}{10.9091}{184} 
\glyphat{306.393}{138.815}{NewPXMI}{10.9091}{63} 
\glyphat{312.557}{143.320}{NewPXMI}{7.9701}{60} 
\glyphat{319.436}{138.815}{NewPXMI}{10.9091}{42} 
\glyphat{328.796}{138.815}{pxsys}{10.9091}{186} 
\glyphat{335.603}{138.815}{pxsys}{10.9091}{50} 
\glyphat{345.225}{138.815}{txmiaSTbb}{11.4873}{90} 
\glyphat{352.233}{138.815}{pxsys}{10.9091}{187} 
\glyphat{355.833}{138.815}{NewPXMI}{10.9091}{42} 
\glyphat{365.193}{138.815}{pxsys}{10.9091}{188} 
\glyphat{369.186}{138.815}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{116.056}{zpl-Regular-lf-t1}{10.9090}{37.2653}{Indeed,}
\wordat{120.775}{116.056}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{140.225}{116.056}{zpl-Regular-lf-t1}{10.9090}{41.3378}{constant}
\wordat{185.424}{116.056}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{208.113}{116.056}{zpl-Regular-lf-t1}{10.9090}{28.2410}{linear}
\wordat{240.204}{116.056}{zpl-Regular-lf-t1}{10.9090}{54.6572}{coefficients}
\wordat{298.722}{116.056}{zpl-Regular-lf-t1}{10.9090}{15.2888}{are}
\glyphat{318.189}{116.056}{NewPXMI}{10.9091}{63} 
\wordat{324.189}{116.056}{zpl-Regular-lf-t1}{10.9090}{24.2463}{-adic}
\wordat{352.285}{116.056}{zpl-Regular-lf-t1}{10.9090}{27.5511}{units.}
\wordat{387.158}{116.056}{zpl-Regular-lf-t1}{10.9090}{15.1331}{All}
\wordat{406.153}{116.056}{zpl-Regular-lf-t1}{10.9090}{32.1022}{higher}
\wordat{442.105}{116.056}{zpl-Regular-lf-t1}{10.9090}{54.6572}{coefficients}
\wordat{500.612}{116.056}{zpl-Regular-lf-t1}{10.9090}{15.2888}{are}
\wordat{79.370}{101.965}{zpl-Regular-lf-t1}{10.9090}{40.5827}{divisible}
\wordat{122.444}{101.965}{zpl-Regular-lf-t1}{10.9090}{11.5248}{by}
\glyphat{136.793}{101.965}{NewPXMI}{10.9091}{63} 
\wordat{142.793}{101.965}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{147.999}{101.965}{zpl-Regular-lf-t1}{10.9090}{23.7338}{since}
\wordat{174.231}{101.965}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{179.904}{101.965}{NewPXMI}{10.9091}{60} 
\glyphat{190.835}{101.965}{pxsys}{10.9091}{0} 
\glyphat{200.369}{101.965}{NewPXMI}{10.9091}{52} 
\glyphat{208.398}{101.965}{pxmiaX}{10.9091}{61} 
\glyphat{219.056}{101.965}{NewPXMI}{10.9091}{52} 
\glyphat{225.962}{101.965}{pxsys}{10.9091}{0} 
\wordat{235.169}{101.965}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{240.951}{101.965}{NewPXMI}{10.9091}{66} 
\glyphat{249.100}{101.965}{NewPXMI_gnu}{10.9091}{55} 
\wordat{259.671}{101.965}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{265.128}{101.965}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{271.660}{101.965}{zpl-Regular-lf-t1}{10.9090}{23.7552}{Thus}
\glyphat{298.017}{101.965}{NewPXMI}{10.9091}{37} 
\wordat{307.720}{101.965}{zpl-Regular-lf-t1}{10.9090}{36.7233}{reduces}
\wordat{346.934}{101.965}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\wordat{358.641}{101.965}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{366.477}{101.965}{zpl-Regular-lf-t1}{10.9090}{27.1335}{linear}
\wordat{396.102}{101.965}{zpl-Regular-lf-t1}{10.9090}{54.1174}{polynomial}
\wordat{452.710}{101.965}{zpl-Regular-lf-t1}{10.9090}{21.8950}{with}
\wordat{477.096}{101.965}{zpl-Regular-lf-t1}{10.9090}{38.8080}{nonzero}
\wordat{79.370}{87.874}{zpl-Regular-lf-t1}{10.9090}{40.5273}{constant}
\wordat{122.625}{87.874}{zpl-Regular-lf-t1}{10.9090}{25.5600}{term.}
\wordat{152.123}{87.874}{zpl-Regular-lf-t1}{10.9090}{41.0619}{Hensel\char39{}s}
\wordat{195.912}{87.874}{zpl-Regular-lf-t1}{10.9090}{33.1200}{lemma}
\wordat{231.759}{87.874}{zpl-Regular-lf-t1}{10.9090}{40.5164}{supplies}
}
\layer{
\wordat{275.003}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.4546}{a}
\wordat{283.185}{87.874}{zpl-Regular-lf-t1}{10.9090}{19.6582}{unit}
\glyphat{305.679}{87.874}{NewPXMI}{10.9091}{68} 
\glyphat{315.323}{87.874}{pxsys}{10.9091}{50} 
\glyphat{324.945}{87.874}{txmiaSTbb}{11.4873}{90} 
\glyphat{332.193}{86.238}{NewPXMI}{7.9701}{63} 
\wordat{339.802}{87.874}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\glyphat{364.980}{87.874}{NewPXMI}{10.9091}{37} 
\glyphat{372.191}{87.874}{pxsys}{10.9091}{185} 
\glyphat{376.075}{87.874}{NewPXMI}{10.9091}{68} 
\glyphat{382.686}{87.874}{pxsys}{10.9091}{186} 
\glyphat{389.493}{87.874}{pxmiaX}{10.9091}{61} 
\wordat{399.824}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{408.006}{87.874}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{429.202}{87.874}{pxsys}{10.9091}{106} 
\glyphat{432.475}{87.874}{NewPXMI}{10.9091}{37} 
\glyphat{439.680}{91.834}{pxsys}{7.9701}{48} 
\glyphat{442.689}{87.874}{pxsys}{10.9091}{185} 
\glyphat{446.573}{87.874}{NewPXMI}{10.9091}{68} 
\glyphat{453.184}{87.874}{pxsys}{10.9091}{186} 
\glyphat{456.958}{87.874}{pxsys}{10.9091}{106} 
\glyphat{460.361}{86.238}{NewPXMI}{7.9701}{63} 
\glyphat{468.273}{87.874}{pxmiaX}{10.9091}{61} 
\wordat{478.604}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{484.058}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(377.325,640.081){\rule{9.382bp}{0.638bp}}
\put(327.939,583.504){\rule{9.382bp}{0.638bp}}
\put(327.939,544.478){\rule{9.382bp}{0.638bp}}
\put(363.325,536.959){\rule{26.396bp}{0.644bp}}
\put(207.628,432.367){\rule{12.753bp}{0.638bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(353.325,734.106){\hyperlink{sheet1}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(159.995,477.754){\hyperlink{sheet1}{\linkarea{\rule{9.869bp}{12.897bp}}}}
\put(189.690,477.754){\hyperlink{sheet8}{\linkarea{\rule{15.629bp}{12.897bp}}}}
\put(271.522,463.571){\hyperlink{sheet1}{\linkarea{\rule{10.547bp}{13.043bp}}}}
}}
\finishsheet
\startsheet{9}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{511.425}{780.751}{zpl-Regular-lf-t1}{8.9660}{4.4832}{9}
\wordat{92.387}{751.392}{zpl-Regular-lf-t1}{10.9090}{15.9940}{For}
\wordat{111.097}{751.392}{zpl-Regular-lf-t1}{10.9090}{21.7853}{each}
\glyphat{135.717}{751.392}{NewPXMI}{10.9091}{69} 
\glyphat{144.750}{751.392}{pxsys}{10.9091}{106} 
\glyphat{151.273}{751.392}{NewPXMI}{10.9091}{63} 
\wordat{157.268}{751.392}{zpl-Regular-lf-t1}{10.9090}{2.7164}{,}
\wordat{162.712}{751.392}{zpl-Regular-lf-t1}{10.9090}{15.2334}{the}
\wordat{180.661}{751.392}{zpl-Regular-lf-t1}{10.9090}{29.2172}{image}
\wordat{212.606}{751.392}{zpl-Regular-lf-t1}{10.9090}{9.5507}{of}
\glyphat{225.091}{751.392}{NewPXMI}{10.9091}{32} 
\wordat{235.591}{751.392}{zpl-Regular-lf-t1}{10.9090}{29.0108}{under}
\wordat{267.329}{751.392}{zpl-Regular-lf-t1}{10.9090}{15.2334}{the}
\wordat{285.279}{751.392}{zpl-Regular-lf-t1}{10.9090}{33.2158}{chosen}
\wordat{321.222}{751.392}{zpl-Regular-lf-t1}{10.9090}{54.8163}{embedding}
\wordat{378.754}{751.392}{zpl-Regular-lf-t1}{10.9090}{18.8516}{into}
\glyphat{400.327}{751.392}{txmiaSTbb}{11.4873}{81} 
\glyphat{408.857}{748.954}{NewPXMI}{7.9701}{63} 
\wordat{416.460}{751.392}{zpl-Regular-lf-t1}{10.9090}{40.1479}{contains}
\wordat{459.324}{751.392}{zpl-Regular-lf-t1}{10.9090}{11.7564}{all}
\wordat{473.808}{751.392}{zpl-Regular-lf-t1}{10.9090}{15.2334}{the}
\wordat{491.769}{751.392}{zpl-Regular-lf-t1}{10.9090}{24.1322}{roots}
\wordat{79.370}{737.301}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\glyphat{91.509}{737.301}{NewPXMI}{10.9091}{27} 
\wordat{98.011}{737.301}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{104.554}{737.301}{zpl-Regular-lf-t1}{10.9090}{32.6608}{Assign}
\glyphat{139.739}{737.301}{pxsys}{10.9091}{185} 
\glyphat{143.732}{737.301}{NewPXMI}{10.9091}{61} 
\glyphat{150.670}{737.301}{NewPXMI}{10.9091}{150} 
\glyphat{155.764}{737.301}{NewPXMI}{10.9091}{63} 
\glyphat{161.764}{737.301}{pxsys}{10.9091}{186} 
\wordat{168.059}{737.301}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\glyphat{179.522}{737.301}{NewPXMI}{10.9091}{69} 
\wordat{188.046}{737.301}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\wordat{199.785}{737.301}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{217.296}{737.301}{zpl-Regular-lf-t1}{10.9090}{33.3343}{unique}
\glyphat{253.920}{737.301}{NewPXMI}{10.9091}{57} 
\wordat{260.022}{737.301}{zpl-Regular-lf-t1}{10.9090}{13.4599}{for}
\wordat{276.005}{737.301}{zpl-Regular-lf-t1}{10.9090}{29.2183}{which}
\glyphat{307.853}{737.301}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{314.390}{735.665}{NewPXMI}{7.9701}{57} 
\wordat{320.026}{737.301}{zpl-Regular-lf-t1}{10.9090}{25.7437}{maps}
\wordat{348.293}{737.301}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\glyphat{360.248}{737.301}{NewPXMI}{10.9091}{61} 
\glyphat{368.833}{737.301}{pxsys}{10.9091}{184} 
\glyphat{378.433}{737.301}{NewPXMI}{10.9091}{63} 
\glyphat{384.588}{741.261}{NewPXMI}{7.9701}{60} 
\glyphat{391.794}{737.301}{NewPXMI}{10.9091}{68} 
\wordat{398.405}{737.301}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{404.948}{737.301}{zpl-Regular-lf-t1}{10.9090}{11.3644}{At}
\wordat{418.835}{737.301}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{426.704}{737.301}{zpl-Regular-lf-t1}{10.9090}{24.1508}{good}
\wordat{453.378}{737.301}{zpl-Regular-lf-t1}{10.9090}{28.3202}{prime}
\glyphat{484.881}{737.301}{NewPXMI}{10.9091}{17} 
\glyphat{490.902}{735.665}{NewPXMI}{7.9701}{63} 
\glyphat{498.813}{737.301}{pxmiaX}{10.9091}{61} 
\wordat{509.144}{737.301}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{514.596}{737.301}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{79.370}{723.210}{zpl-Regular-lf-t1}{10.9090}{10.5818}{so}
\glyphat{92.897}{723.210}{NewPXMI}{10.9091}{60} 
\glyphat{104.963}{723.210}{pxmiaX}{10.9091}{61} 
\glyphat{115.621}{723.210}{NewPXMI}{10.9091}{52} 
\wordat{123.355}{723.210}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{144.552}{723.210}{zpl-Regular-lf-t1}{10.9090}{17.8691}{this}
\wordat{165.148}{723.210}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\glyphat{218.746}{709.119}{pxsys}{10.9091}{106} 
\glyphat{222.019}{709.119}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{228.555}{707.483}{NewPXMI}{7.9701}{57} 
\glyphat{234.091}{709.119}{pxsys}{10.9091}{0} 
\glyphat{244.029}{709.119}{NewPXMI}{10.9091}{61} 
\glyphat{250.640}{709.119}{pxsys}{10.9091}{106} 
\glyphat{253.886}{707.483}{NewPXMI}{7.9701}{69} 
\glyphat{261.798}{709.119}{pxmiaX}{10.9091}{61} 
\glyphat{272.456}{709.119}{NewPXMI}{10.9091}{63} 
\glyphat{278.454}{713.625}{pxsys}{7.9701}{0} 
\glyphat{284.025}{713.625}{NewPXMI}{7.9701}{52} 
\glyphat{288.508}{709.119}{NewPXMI}{10.9091}{150} 
\glyphat{315.421}{709.119}{NewPXMI}{10.9091}{52} 
\glyphat{323.450}{709.119}{pxmiaX}{10.9091}{61} 
\glyphat{333.890}{709.119}{NewPXMI}{10.9091}{69} 
\glyphat{339.913}{707.483}{NewPXMI}{7.9701}{63} 
\glyphat{344.795}{709.119}{pxsys}{10.9091}{185} 
\glyphat{348.788}{709.119}{NewPXMI}{10.9091}{27} 
\glyphat{355.290}{709.119}{pxsys}{10.9091}{185} 
\glyphat{359.282}{709.119}{NewPXMI}{10.9091}{61} 
\glyphat{365.893}{709.119}{pxsys}{10.9091}{186} 
\glyphat{369.668}{709.119}{pxsys}{10.9091}{186} 
\glyphat{373.617}{709.119}{NewPXMI}{10.9091}{149} 
\wordat{496.093}{709.119}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(3.7)}
\wordat{78.945}{688.942}{zpl-Regular-lf-t1}{10.9090}{11.7001}{At}
\wordat{93.372}{688.942}{zpl-Regular-lf-t1}{10.9090}{26.8202}{every}
\wordat{122.920}{688.942}{zpl-Regular-lf-t1}{10.9090}{42.5230}{assigned}
\wordat{168.159}{688.942}{zpl-Regular-lf-t1}{10.9090}{25.4566}{place}
\glyphat{196.343}{688.942}{pxsys}{10.9091}{106} 
}
\layer{
\glyphat{199.616}{688.942}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{206.152}{687.306}{NewPXMI}{7.9701}{57} 
\glyphat{211.679}{688.942}{pxsys}{10.9091}{0} 
\glyphat{221.606}{688.942}{NewPXMI}{10.9091}{61} 
\glyphat{228.217}{688.942}{pxsys}{10.9091}{106} 
\glyphat{231.464}{687.306}{NewPXMI}{7.9701}{69} 
\glyphat{239.376}{688.942}{pxmiaX}{10.9091}{61} 
\glyphat{250.034}{688.942}{NewPXMI}{10.9091}{63} 
\glyphat{256.032}{692.902}{pxsys}{7.9701}{0} 
\glyphat{261.523}{692.902}{NewPXMI}{7.9701}{60} 
\glyphat{271.651}{688.942}{pxsys}{10.9091}{20} 
\glyphat{282.964}{688.942}{NewPXMI}{10.9091}{63} 
\glyphat{288.961}{692.902}{pxsys}{7.9701}{0} 
\wordat{294.293}{692.902}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{298.776}{688.942}{zpl-Regular-lf-t1}{10.9090}{2.7491}{.}
\wordat{305.462}{688.942}{zpl-Regular-lf-t1}{10.9090}{67.2099}{Consequently}
\wordat{375.399}{688.942}{zpl-Regular-lf-t1}{10.9090}{5.4982}{a}
\wordat{383.613}{688.942}{zpl-Regular-lf-t1}{10.9090}{26.7652}{given}
\glyphat{413.099}{688.942}{pxsys}{10.9091}{185} 
\glyphat{417.637}{688.942}{NewPXMI}{10.9091}{57} 
\glyphat{421.543}{688.942}{NewPXMI}{10.9091}{150} 
\glyphat{426.419}{688.942}{NewPXMI}{10.9091}{69} 
\glyphat{432.419}{688.942}{pxsys}{10.9091}{186} 
\wordat{438.912}{688.942}{zpl-Regular-lf-t1}{10.9090}{38.6633}{receives}
\wordat{480.302}{688.942}{zpl-Regular-lf-t1}{10.9090}{9.0830}{at}
\wordat{492.113}{688.942}{zpl-Regular-lf-t1}{10.9090}{23.7962}{most}
\wordat{79.370}{674.851}{zpl-Regular-lf-t1}{10.9090}{17.5134}{one}
\wordat{99.608}{674.851}{zpl-Regular-lf-t1}{10.9090}{29.7411}{index,}
\wordat{132.074}{674.851}{zpl-Regular-lf-t1}{10.9090}{24.1940}{since}
\wordat{159.003}{674.851}{zpl-Regular-lf-t1}{10.9090}{18.1564}{two}
\wordat{179.884}{674.851}{zpl-Regular-lf-t1}{10.9090}{9.5795}{of}
\wordat{192.188}{674.851}{zpl-Regular-lf-t1}{10.9090}{24.9024}{them}
\wordat{219.815}{674.851}{zpl-Regular-lf-t1}{10.9090}{31.0054}{would}
\wordat{253.556}{674.851}{zpl-Regular-lf-t1}{10.9090}{40.1926}{coincide}
\wordat{296.473}{674.851}{zpl-Regular-lf-t1}{10.9090}{37.9257}{modulo}
\glyphat{337.452}{674.851}{NewPXMI}{10.9091}{63} 
\wordat{343.452}{678.811}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{347.935}{674.851}{zpl-Regular-lf-t1}{10.9090}{2.7245}{.}
\wordat{354.594}{674.851}{zpl-Regular-lf-t1}{10.9090}{20.8156}{This}
\wordat{378.145}{674.851}{zpl-Regular-lf-t1}{10.9090}{7.7922}{is}
\wordat{388.662}{674.851}{zpl-Regular-lf-t1}{10.9090}{15.2793}{the}
\wordat{406.665}{674.851}{zpl-Regular-lf-t1}{10.9090}{16.4127}{use}
\wordat{425.803}{674.851}{zpl-Regular-lf-t1}{10.9090}{9.5795}{of}
\wordat{438.117}{674.851}{zpl-Regular-lf-t1}{10.9090}{47.7886}{injectivity}
\wordat{488.631}{674.851}{zpl-Regular-lf-t1}{10.9090}{12.2932}{on}
\glyphat{503.758}{674.851}{NewPXMI}{10.9091}{40} 
\glyphat{510.172}{673.215}{NewPXMI}{7.9701}{63} 
\wordat{515.054}{674.851}{zpl-Regular-lf-t1}{10.9090}{2.7245}{.}
\wordat{78.977}{657.901}{zpl-Italic-lf-t1}{10.9090}{8.0339}{A}
\wordat{90.071}{657.901}{zpl-Italic-lf-t1}{10.9090}{30.2885}{matrix}
\wordat{123.419}{657.901}{zpl-Italic-lf-t1}{10.9090}{12.2066}{for}
\wordat{138.686}{657.901}{zpl-Italic-lf-t1}{10.9090}{15.4558}{one}
\wordat{157.202}{657.901}{zpl-Italic-lf-t1}{10.9090}{20.3184}{root.}
\wordat{182.973}{657.901}{zpl-Regular-lf-t1}{10.9090}{14.9439}{Fix}
\glyphat{201.747}{657.901}{NewPXMI}{10.9091}{57} 
\wordat{208.388}{657.901}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{230.286}{657.901}{zpl-Regular-lf-t1}{10.9090}{20.5966}{take}
\glyphat{254.277}{657.901}{NewPXMI}{10.9091}{71} 
\glyphat{263.768}{657.901}{pxmiaX}{10.9091}{61} 
\glyphat{274.568}{657.901}{pxsys}{10.9091}{185} 
\glyphat{278.779}{657.901}{NewPXMI}{10.9091}{48} 
\glyphat{284.495}{657.901}{NewPXMI}{10.9091}{150} 
\glyphat{289.808}{657.901}{NewPXMI}{10.9091}{72} 
\glyphat{295.925}{656.265}{NewPXMI}{7.9701}{57} 
\glyphat{299.037}{657.901}{pxsys}{10.9091}{186} 
\wordat{302.812}{657.901}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{310.534}{657.901}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{329.985}{657.901}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\glyphat{355.903}{657.901}{NewPXMI}{10.9091}{72} 
\wordat{364.965}{657.901}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{377.739}{657.901}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{396.400}{657.901}{zpl-Regular-lf-t1}{10.9090}{14.6546}{list}
\glyphat{414.667}{657.901}{NewPXMI}{10.9091}{72} 
\wordat{420.231}{656.265}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{425.041}{657.901}{NewPXMI}{10.9091}{150} 
\glyphat{429.983}{657.901}{NewPXMI}{10.9091}{149} 
\glyphat{434.881}{657.901}{NewPXMI}{10.9091}{149} 
\glyphat{439.790}{657.901}{NewPXMI}{10.9091}{149} 
\glyphat{444.852}{657.901}{NewPXMI}{10.9091}{150} 
\glyphat{450.154}{657.901}{NewPXMI}{10.9091}{72} 
\glyphat{455.960}{656.184}{NewPXMI}{7.9701}{51} 
\wordat{463.745}{657.901}{zpl-Regular-lf-t1}{10.9090}{17.0247}{put}
\wordat{483.830}{657.901}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{502.490}{657.901}{zpl-Regular-lf-t1}{10.9090}{13.6977}{six}
\wordat{79.370}{643.810}{zpl-Regular-lf-t1}{10.9090}{23.5527}{rows}
\glyphat{180.418}{629.719}{pxsys}{10.9091}{185} 
\glyphat{184.629}{629.719}{NewPXMI}{10.9091}{48} 
\glyphat{190.345}{629.719}{NewPXMI}{10.9091}{150} 
\glyphat{195.658}{629.719}{NewPXMI}{10.9091}{72} 
\glyphat{201.658}{629.719}{pxsys}{10.9091}{186} 
\glyphat{205.760}{629.719}{NewPXMI}{10.9091}{150} 
\glyphat{221.425}{629.719}{pxsys}{10.9091}{185} 
\glyphat{225.636}{629.719}{NewPXMI}{10.9091}{48} 
\glyphat{231.353}{629.719}{NewPXMI}{10.9091}{150} 
\glyphat{236.120}{629.719}{pxsys}{10.9091}{0} 
\glyphat{243.964}{629.719}{NewPXMI}{10.9091}{72} 
\glyphat{249.964}{629.719}{pxsys}{10.9091}{186} 
\glyphat{254.065}{629.719}{NewPXMI}{10.9091}{150} 
\glyphat{269.742}{629.719}{pxsys}{10.9091}{185} 
\glyphat{274.062}{629.719}{NewPXMI}{10.9091}{72} 
}
\layer{
\glyphat{280.389}{629.719}{NewPXMI}{10.9091}{150} 
\wordat{285.145}{629.719}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{290.600}{629.719}{pxsys}{10.9091}{186} 
\glyphat{294.702}{629.719}{NewPXMI}{10.9091}{150} 
\glyphat{310.378}{629.719}{pxsys}{10.9091}{185} 
\glyphat{314.698}{629.719}{NewPXMI}{10.9091}{72} 
\glyphat{321.025}{629.719}{NewPXMI}{10.9091}{150} 
\wordat{325.793}{629.719}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{331.247}{629.719}{pxsys}{10.9091}{186} 
\glyphat{335.349}{629.719}{NewPXMI}{10.9091}{150} 
\glyphat{351.014}{629.719}{pxsys}{10.9091}{185} 
\wordat{354.789}{629.719}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{360.571}{629.719}{NewPXMI}{10.9091}{150} 
\glyphat{365.774}{629.719}{NewPXMI}{10.9091}{48} 
\glyphat{371.164}{629.719}{pxsys}{10.9091}{186} 
\glyphat{375.265}{629.719}{NewPXMI}{10.9091}{150} 
\glyphat{390.942}{629.719}{pxsys}{10.9091}{185} 
\wordat{394.716}{629.719}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{400.498}{629.719}{NewPXMI}{10.9091}{150} 
\glyphat{405.691}{629.719}{NewPXMI}{10.9091}{48} 
\glyphat{411.080}{629.719}{pxsys}{10.9091}{186} 
\wordat{79.370}{609.542}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\glyphat{92.319}{609.542}{NewPXMI}{10.9091}{33} 
\wordat{98.493}{609.542}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{106.082}{609.542}{zpl-Regular-lf-t1}{10.9090}{28.6750}{These}
\wordat{137.772}{609.542}{zpl-Regular-lf-t1}{10.9090}{36.7312}{include}
\wordat{177.519}{609.542}{zpl-Regular-lf-t1}{10.9090}{27.1506}{every}
\wordat{207.685}{609.542}{zpl-Regular-lf-t1}{10.9090}{31.3233}{Galois}
\wordat{242.024}{609.542}{zpl-Regular-lf-t1}{10.9090}{47.3466}{conjugate}
\wordat{292.386}{609.542}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{305.515}{609.542}{NewPXMI}{10.9091}{71} 
\wordat{311.515}{609.542}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{319.104}{609.542}{zpl-Regular-lf-t1}{10.9090}{21.8762}{Add}
\wordat{343.996}{609.542}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{364.893}{609.542}{zpl-Regular-lf-t1}{10.9090}{19.4727}{row}
\glyphat{387.385}{609.542}{pxsys}{10.9091}{185} 
\wordat{391.160}{609.542}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{396.941}{609.542}{NewPXMI}{10.9091}{150} 
\glyphat{401.927}{609.542}{NewPXMI}{10.9091}{29} 
\glyphat{411.090}{609.542}{pxsys}{10.9091}{186} 
\wordat{417.878}{609.542}{zpl-Regular-lf-t1}{10.9090}{21.6203}{and,}
\wordat{442.592}{609.542}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{459.616}{609.542}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\glyphat{485.488}{609.542}{NewPXMI}{10.9091}{72} 
\wordat{491.488}{609.542}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{497.363}{609.542}{zpl-Regular-lf-t1}{10.9090}{18.5380}{two}
\wordat{79.370}{595.451}{zpl-Regular-lf-t1}{10.9090}{30.9895}{copies}
\wordat{113.264}{595.451}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{138.489}{595.451}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{151.172}{595.451}{pxsys}{10.9091}{185} 
\wordat{154.947}{595.451}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\glyphat{160.728}{595.451}{NewPXMI}{10.9091}{150} 
\glyphat{165.932}{595.451}{NewPXMI}{10.9091}{48} 
\glyphat{171.539}{595.451}{NewPXMI}{10.9091}{29} 
\glyphat{180.703}{595.451}{pxsys}{10.9091}{186} 
\wordat{187.380}{595.451}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{209.126}{595.451}{pxsys}{10.9091}{185} 
\wordat{212.901}{595.451}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\glyphat{218.682}{595.451}{NewPXMI}{10.9091}{150} 
\glyphat{223.995}{595.451}{NewPXMI}{10.9091}{72} 
\glyphat{230.213}{595.451}{NewPXMI}{10.9091}{29} 
\glyphat{239.377}{595.451}{pxsys}{10.9091}{186} 
\wordat{243.148}{595.451}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{250.403}{595.451}{zpl-Regular-lf-t1}{10.9090}{33.6378}{Finally}
\wordat{286.956}{595.451}{zpl-Regular-lf-t1}{10.9090}{36.7311}{include}
\wordat{326.591}{595.451}{zpl-Regular-lf-t1}{10.9090}{18.5492}{two}
\wordat{348.045}{595.451}{zpl-Regular-lf-t1}{10.9090}{21.3643}{zero}
\wordat{372.313}{595.451}{zpl-Regular-lf-t1}{10.9090}{26.8167}{rows.}
\wordat{403.603}{595.451}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{425.135}{595.451}{zpl-Regular-lf-t1}{10.9090}{59.8536}{off-diagonal}
\wordat{487.904}{595.451}{zpl-Regular-lf-t1}{10.9090}{28.0073}{terms}
\wordat{79.370}{581.360}{zpl-Regular-lf-t1}{10.9090}{23.5309}{from}
\glyphat{105.628}{581.360}{pxsys}{10.9091}{185} 
\glyphat{109.839}{581.360}{NewPXMI}{10.9091}{48} 
\glyphat{115.555}{581.360}{NewPXMI}{10.9091}{150} 
\glyphat{120.323}{581.360}{pxsys}{10.9091}{6} 
\glyphat{128.166}{581.360}{NewPXMI}{10.9091}{72} 
\glyphat{134.166}{581.360}{pxsys}{10.9091}{186} 
\wordat{140.668}{581.360}{zpl-Regular-lf-t1}{10.9090}{29.8909}{cancel}
\wordat{173.286}{581.360}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{133.368}{546.150}{NewPXMI}{10.9091}{34} 
\glyphat{144.015}{544.514}{NewPXMI_gnu}{7.9701}{30} 
\glyphat{152.190}{546.150}{pxmiaX}{10.9091}{61} 
\glyphat{162.739}{546.150}{NewPXMI}{10.9091}{24} 
\glyphat{170.470}{544.514}{NewPXMI_gnu}{7.9701}{30} 
\wordat{177.433}{546.150}{zpl-Regular-lf-t1}{10.9090}{21.3600}{diag}
\glyphat{198.793}{546.150}{pxsys}{10.9091}{185} 
\wordat{202.568}{546.150}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{208.349}{546.150}{NewPXMI}{10.9091}{150} 
\wordat{213.117}{546.150}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{220.993}{546.150}{pxsys}{10.9091}{184} 
\glyphat{230.931}{546.150}{NewPXMI}{10.9091}{29} 
\wordat{240.096}{550.656}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{244.579}{546.150}{pxsys}{10.9091}{186} 
\glyphat{248.681}{546.150}{NewPXMI}{10.9091}{150} 
\glyphat{275.484}{546.150}{NewPXMI}{10.9091}{24} 
\glyphat{283.214}{544.514}{NewPXMI_gnu}{7.9701}{30} 
\glyphat{291.389}{546.150}{pxmiaX}{10.9091}{61} 
\wordat{301.720}{546.150}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{309.596}{546.150}{pxsys}{10.9091}{184} 
}
\layer{
\wordat{319.316}{546.150}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{332.197}{560.212}{NewPXMI}{7.9701}{51} 
\glyphat{326.591}{557.910}{txexs}{11.4873}{213} 
\glyphat{327.502}{532.799}{NewPXMI}{7.9701}{18} 
\glyphat{331.320}{532.799}{pxmiaX}{7.9701}{61} 
\wordat{336.652}{532.799}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{341.788}{546.150}{pxsys}{10.9091}{185} 
\glyphat{345.999}{546.150}{NewPXMI}{10.9091}{48} 
\wordat{351.388}{550.656}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{358.295}{546.150}{pxsys}{10.9091}{184} 
\glyphat{368.015}{546.150}{pxsys}{10.9091}{106} 
\glyphat{371.506}{546.150}{NewPXMI_gnu}{10.9091}{30} 
\glyphat{378.411}{546.150}{NewPXMI}{10.9091}{72} 
\glyphat{383.738}{544.514}{NewPXMI}{7.9701}{18} 
\glyphat{388.054}{546.150}{pxsys}{10.9091}{106} 
\wordat{391.218}{550.656}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{395.701}{546.150}{pxsys}{10.9091}{186} 
\glyphat{402.508}{546.150}{pxsys}{10.9091}{20} 
\wordat{413.494}{546.150}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{421.370}{546.150}{pxsys}{10.9091}{184} 
\wordat{431.090}{546.150}{zpl-Regular-lf-t1}{10.9090}{10.9091}{10}
\glyphat{442.327}{546.150}{NewPXMI}{10.9091}{51} 
\glyphat{447.890}{546.150}{NewPXMI}{10.9091}{23} 
\wordat{454.773}{550.656}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{459.431}{546.150}{NewPXMI}{10.9091}{149} 
\wordat{78.825}{509.291}{zpl-Regular-lf-t1}{10.9090}{26.5746}{Write}
\glyphat{107.909}{509.291}{NewPXMI}{10.9091}{46} 
\glyphat{118.741}{509.291}{pxmiaX}{10.9091}{61} 
\wordat{129.072}{509.291}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{134.745}{509.291}{NewPXMI}{10.9091}{23} 
\glyphat{141.847}{509.291}{NewPXMI}{10.9091}{29} 
\wordat{153.738}{509.291}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{175.152}{509.291}{NewPXMI}{10.9091}{47} 
\glyphat{185.887}{509.291}{pxmiaX}{10.9091}{61} 
\glyphat{196.000}{509.291}{NewPXMI}{10.9091}{46} 
\glyphat{204.039}{513.251}{NewPXMI}{7.9701}{51} 
\wordat{208.263}{516.144}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{211.800}{513.251}{pxsys}{7.9701}{184} 
\wordat{217.132}{513.251}{zpl-Regular-lf-t1}{7.9700}{3.9850}{3}
\wordat{221.615}{509.291}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{228.281}{509.291}{zpl-Regular-lf-t1}{10.9090}{25.3200}{Since}
\glyphat{256.110}{509.291}{NewPXMI}{10.9091}{46} 
\glyphat{266.942}{509.291}{pxsys}{10.9091}{21} 
\wordat{277.928}{509.291}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{283.601}{509.291}{NewPXMI}{10.9091}{23} 
\wordat{293.212}{509.291}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{314.735}{509.291}{NewPXMI}{10.9091}{51} 
\glyphat{322.939}{509.291}{pxsys}{10.9091}{184} 
\wordat{332.659}{509.291}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{341.146}{509.291}{pxsys}{10.9091}{20} 
\wordat{352.132}{509.291}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{357.820}{513.251}{NewPXMI}{7.9701}{51} 
\wordat{362.542}{509.291}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{131.473}{485.020}{NewPXMI}{10.9091}{24} 
\glyphat{139.207}{483.384}{NewPXMI_gnu}{7.9701}{30} 
\glyphat{147.382}{485.020}{pxsys}{10.9091}{20} 
\glyphat{158.368}{485.020}{pxsys}{10.9091}{185} 
\glyphat{162.469}{485.020}{NewPXMI}{10.9091}{51} 
\glyphat{170.673}{485.020}{pxsys}{10.9091}{184} 
\wordat{180.393}{485.020}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{185.848}{485.020}{pxsys}{10.9091}{186} 
\glyphat{189.404}{485.020}{NewPXMI}{10.9091}{46} 
\wordat{197.206}{489.526}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{204.719}{485.020}{pxsys}{10.9091}{20} 
\glyphat{215.923}{485.020}{NewPXMI}{10.9091}{47} 
\glyphat{223.963}{485.020}{NewPXMI}{10.9091}{150} 
\glyphat{240.065}{485.020}{NewPXMI}{10.9091}{48} 
\glyphat{245.454}{485.020}{pxmiaX}{10.9091}{1} 
\glyphat{256.003}{485.020}{pxsys}{10.9091}{20} 
\glyphat{267.206}{485.020}{NewPXMI}{10.9091}{47} 
\glyphat{275.246}{485.020}{NewPXMI}{10.9091}{150} 
\glyphat{290.923}{485.020}{pxsys}{10.9091}{106} 
\glyphat{294.305}{485.020}{NewPXMI}{10.9091}{27} 
\glyphat{300.806}{485.020}{pxsys}{10.9091}{185} 
\glyphat{304.799}{485.020}{NewPXMI}{10.9091}{61} 
\glyphat{311.410}{485.020}{pxsys}{10.9091}{186} 
\glyphat{315.185}{485.020}{pxsys}{10.9091}{106} 
\glyphat{321.370}{485.020}{pxsys}{10.9091}{20} 
\glyphat{332.355}{485.020}{pxsys}{10.9091}{106} 
\glyphat{335.737}{485.020}{NewPXMI}{10.9091}{28} 
\glyphat{343.941}{485.020}{pxsys}{10.9091}{185} 
\glyphat{348.152}{485.020}{NewPXMI}{10.9091}{48} 
\glyphat{353.759}{485.020}{NewPXMI}{10.9091}{61} 
\glyphat{360.370}{485.020}{pxsys}{10.9091}{186} 
\glyphat{364.145}{485.020}{pxsys}{10.9091}{106} 
\glyphat{370.341}{485.020}{pxsys}{10.9091}{20} 
\glyphat{381.326}{485.020}{pxsys}{10.9091}{185} 
\glyphat{385.428}{485.020}{NewPXMI}{10.9091}{51} 
\glyphat{393.632}{485.020}{pxsys}{10.9091}{184} 
\wordat{403.352}{485.020}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{408.806}{485.020}{pxsys}{10.9091}{186} 
\glyphat{412.799}{485.020}{NewPXMI}{10.9091}{23} 
\glyphat{419.924}{489.526}{NewPXMI}{7.9701}{51} 
\glyphat{424.864}{485.020}{NewPXMI}{10.9091}{29} 
\glyphat{434.267}{489.526}{NewPXMI}{7.9701}{51} 
\glyphat{442.019}{485.020}{pxsys}{10.9091}{20} 
\glyphat{453.223}{485.020}{NewPXMI}{10.9091}{47} 
\glyphat{461.110}{485.020}{NewPXMI}{10.9091}{149} 
\wordat{496.095}{485.020}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(3.8)}
\wordat{79.370}{460.749}{zpl-Regular-lf-t1}{10.9090}{66.6764}{Consequently}
}
\layer{
\glyphat{149.101}{460.749}{NewPXMI}{10.9091}{31} 
\glyphat{156.476}{460.749}{pxsys}{10.9091}{20} 
\wordat{167.461}{460.749}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{182.657}{460.749}{pxsys}{10.9091}{185} 
\wordat{186.432}{460.749}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{192.105}{460.749}{NewPXMI}{10.9091}{47} 
\glyphat{200.036}{460.749}{NewPXMI}{10.9091}{29} 
\glyphat{209.199}{460.749}{pxsys}{10.9091}{186} 
\glyphat{215.996}{460.749}{pxsys}{10.9091}{20} 
\wordat{226.981}{460.749}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{234.257}{460.749}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{249.454}{460.749}{pxsys}{10.9091}{185} 
\wordat{253.228}{460.749}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{258.901}{460.749}{NewPXMI}{10.9091}{47} 
\glyphat{266.614}{460.749}{pxsys}{10.9091}{186} 
\wordat{270.388}{460.749}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{78.705}{443.799}{zpl-Italic-lf-t1}{10.9090}{16.3636}{The}
\wordat{97.796}{443.799}{zpl-Italic-lf-t1}{10.9090}{37.5818}{assigned}
\wordat{138.105}{443.799}{zpl-Italic-lf-t1}{10.9090}{28.9855}{places.}
\wordat{172.545}{443.799}{zpl-Regular-lf-t1}{10.9090}{7.3091}{If}
\glyphat{182.582}{443.799}{pxsys}{10.9091}{185} 
\glyphat{186.574}{443.799}{NewPXMI}{10.9091}{61} 
\glyphat{193.512}{443.799}{NewPXMI}{10.9091}{150} 
\glyphat{198.607}{443.799}{NewPXMI}{10.9091}{63} 
\glyphat{204.607}{443.799}{pxsys}{10.9091}{186} 
\wordat{211.109}{443.799}{zpl-Regular-lf-t1}{10.9090}{18.8509}{was}
\wordat{232.687}{443.799}{zpl-Regular-lf-t1}{10.9090}{42.1855}{assigned}
\wordat{277.600}{443.799}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\glyphat{290.494}{443.799}{NewPXMI}{10.9091}{57} 
\wordat{296.800}{443.799}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\glyphat{308.647}{443.799}{NewPXMI}{10.9091}{69} 
\wordat{314.647}{443.799}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{320.102}{443.799}{zpl-Regular-lf-t1}{10.9090}{16.4291}{use}
\glyphat{156.758}{419.529}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{163.656}{417.892}{NewPXMI}{7.9701}{69} 
\glyphat{171.568}{419.529}{pxmiaX}{10.9091}{61} 
\glyphat{181.899}{419.529}{pxsys}{10.9091}{185} 
\wordat{185.674}{419.529}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{191.455}{419.529}{NewPXMI}{10.9091}{150} 
\glyphat{196.430}{419.529}{NewPXMI}{10.9091}{61} 
\glyphat{203.041}{419.529}{pxsys}{10.9091}{186} 
\glyphat{207.143}{419.529}{NewPXMI}{10.9091}{150} 
\glyphat{233.837}{419.529}{NewPXMI_gnu}{10.9091}{14} 
\glyphat{239.842}{417.892}{NewPXMI}{7.9701}{69} 
\glyphat{247.753}{419.529}{pxmiaX}{10.9091}{61} 
\glyphat{258.084}{419.529}{pxsys}{10.9091}{185} 
\wordat{261.859}{419.529}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{267.640}{419.529}{NewPXMI}{10.9091}{150} 
\wordat{272.397}{419.529}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{277.851}{419.529}{pxsys}{10.9091}{186} 
\glyphat{281.953}{419.529}{NewPXMI}{10.9091}{150} 
\glyphat{308.648}{419.529}{NewPXMI}{10.9091}{70} 
\glyphat{316.932}{417.892}{NewPXMI}{7.9701}{69} 
\glyphat{324.844}{419.529}{pxmiaX}{10.9091}{61} 
\glyphat{335.284}{419.529}{NewPXMI}{10.9091}{49} 
\glyphat{340.819}{417.892}{NewPXMI}{7.9701}{61} 
\glyphat{345.888}{417.892}{NewPXMI}{7.9701}{150} 
\glyphat{348.279}{417.892}{NewPXMI}{7.9701}{63} 
\wordat{354.979}{419.529}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{372.325}{419.529}{NewPXMI}{10.9091}{63} 
\glyphat{378.652}{419.529}{NewPXMI}{10.9091}{150} 
\glyphat{405.117}{419.529}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{412.062}{417.892}{NewPXMI}{7.9701}{69} 
\glyphat{419.974}{419.529}{pxmiaX}{10.9091}{61} 
\wordat{430.305}{419.529}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{435.934}{419.529}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{395.258}{zpl-Regular-lf-t1}{10.9090}{24.3131}{Here}
\glyphat{107.565}{395.258}{NewPXMI}{10.9091}{49} 
\glyphat{113.023}{393.621}{NewPXMI}{7.9701}{69} 
\glyphat{122.387}{395.258}{pxmiaX}{10.9091}{61} 
\glyphat{134.605}{395.258}{NewPXMI}{10.9091}{48} 
\wordat{143.765}{395.258}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{166.703}{395.258}{NewPXMI}{10.9091}{73} 
\glyphat{171.954}{393.621}{NewPXMI}{7.9701}{69} 
\glyphat{181.318}{395.258}{pxmiaX}{10.9091}{61} 
\glyphat{193.209}{395.258}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{199.743}{393.621}{NewPXMI}{7.9701}{57} 
\glyphat{205.860}{395.258}{pxsys}{10.9091}{0} 
\glyphat{216.376}{395.258}{NewPXMI}{10.9091}{61} 
\wordat{226.765}{395.258}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{247.295}{395.258}{zpl-Regular-lf-t1}{10.9090}{29.9212}{image}
\glyphat{281.321}{395.258}{NewPXMI}{10.9091}{63} 
\glyphat{287.480}{399.218}{NewPXMI}{7.9701}{60} 
\glyphat{294.687}{395.258}{NewPXMI}{10.9091}{68} 
\wordat{301.298}{395.258}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{311.157}{395.258}{zpl-Regular-lf-t1}{10.9090}{19.8622}{Part}
\wordat{334.802}{395.258}{zpl-Regular-lf-t1}{10.9090}{13.8868}{(ii)}
\wordat{352.461}{395.258}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{366.014}{395.258}{zpl-Regular-lf-t1}{10.9090}{37.3431}{Lemma}
\wordat{407.130}{395.258}{zpl-Regular-lf-t1}{10.9090}{13.9091}{2.1}
\wordat{424.811}{395.258}{zpl-Regular-lf-t1}{10.9090}{37.5434}{applied}
\wordat{466.126}{395.258}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\glyphat{479.599}{395.258}{NewPXMI}{10.9091}{37} 
\wordat{490.582}{395.258}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\glyphat{79.370}{381.167}{pxsys}{10.9091}{106} 
\glyphat{82.752}{381.167}{NewPXMI}{10.9091}{25} 
\glyphat{91.785}{381.167}{pxsys}{10.9091}{185} 
\glyphat{95.668}{381.167}{NewPXMI}{10.9091}{68} 
\glyphat{102.279}{381.167}{pxsys}{10.9091}{186} 
\glyphat{106.054}{381.167}{pxsys}{10.9091}{106} 
}
\layer{
\glyphat{109.456}{379.530}{NewPXMI}{7.9701}{63} 
\glyphat{117.368}{381.167}{pxsys}{10.9091}{20} 
\wordat{128.353}{381.167}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{133.808}{381.167}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{140.473}{381.167}{zpl-Regular-lf-t1}{10.9090}{19.4727}{Part}
\wordat{162.673}{381.167}{zpl-Regular-lf-t1}{10.9090}{16.7891}{(iii)}
\wordat{182.190}{381.167}{zpl-Regular-lf-t1}{10.9090}{21.6436}{then}
\wordat{206.561}{381.167}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\glyphat{234.106}{381.167}{pxsys}{10.9091}{106} 
\glyphat{237.488}{381.167}{NewPXMI}{10.9091}{25} 
\glyphat{246.521}{381.167}{pxsys}{10.9091}{185} 
\glyphat{250.623}{381.167}{NewPXMI}{10.9091}{73} 
\glyphat{255.871}{379.530}{NewPXMI}{7.9701}{69} 
\glyphat{260.752}{381.167}{pxsys}{10.9091}{186} 
\glyphat{264.527}{381.167}{pxsys}{10.9091}{106} 
\glyphat{267.930}{379.530}{NewPXMI}{7.9701}{63} 
\glyphat{275.842}{381.167}{pxsys}{10.9091}{20} 
\glyphat{287.155}{381.167}{NewPXMI}{10.9091}{63} 
\wordat{293.152}{385.127}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{297.137}{385.127}{pxsys}{7.9701}{0} 
\glyphat{302.628}{385.127}{NewPXMI}{7.9701}{60} 
\glyphat{312.756}{381.167}{pxmiaX}{10.9091}{61} 
\glyphat{323.414}{381.167}{NewPXMI}{10.9091}{52} 
\glyphat{328.419}{385.127}{pxsys}{7.9701}{0} 
\glyphat{333.831}{385.127}{NewPXMI}{7.9701}{70} 
\glyphat{339.885}{383.931}{NewPXMI}{6.0772}{69} 
\wordat{344.223}{381.167}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{349.678}{381.167}{zpl-Regular-lf-t1}{10.9090}{38.3018}{proving}
\wordat{390.707}{381.167}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{394.339}{381.167}{zpl-Regular-lf-t1}{10.9090}{13.6364}{2.4}
\wordat{407.976}{381.167}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\wordat{78.977}{364.217}{zpl-Italic-lf-t1}{10.9090}{14.2207}{All}
\wordat{96.235}{364.217}{zpl-Italic-lf-t1}{10.9090}{46.1003}{remaining}
\wordat{145.374}{364.217}{zpl-Italic-lf-t1}{10.9090}{29.5652}{places.}
\wordat{180.391}{364.217}{zpl-Regular-lf-t1}{10.9090}{11.8506}{At}
\glyphat{195.384}{364.217}{NewPXMI}{10.9091}{69} 
\glyphat{204.842}{364.217}{pxsys}{10.9091}{106} 
\glyphat{211.791}{364.217}{NewPXMI}{10.9091}{63} 
\wordat{220.824}{364.217}{zpl-Regular-lf-t1}{10.9090}{25.8709}{write}
\glyphat{249.947}{364.217}{NewPXMI}{10.9091}{65} 
\glyphat{258.303}{364.217}{pxmiaX}{10.9091}{61} 
\glyphat{269.169}{364.217}{NewPXMI}{10.9091}{69} 
\glyphat{275.188}{362.580}{NewPXMI}{7.9701}{63} 
\glyphat{280.069}{364.217}{pxsys}{10.9091}{185} 
\glyphat{284.280}{364.217}{NewPXMI}{10.9091}{48} 
\glyphat{289.669}{364.217}{pxsys}{10.9091}{186} 
\wordat{293.444}{364.217}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{299.664}{364.217}{NewPXMI}{10.9091}{66} 
\glyphat{304.474}{362.580}{NewPXMI}{7.9701}{63} 
\glyphat{312.813}{364.217}{pxmiaX}{10.9091}{61} 
\glyphat{323.678}{364.217}{NewPXMI}{10.9091}{69} 
\glyphat{329.698}{362.580}{NewPXMI}{7.9701}{63} 
\glyphat{334.580}{364.217}{pxsys}{10.9091}{185} 
\glyphat{338.355}{364.217}{pxmiaX}{10.9091}{1} 
\glyphat{345.871}{364.217}{pxsys}{10.9091}{186} 
\wordat{349.645}{364.217}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{357.289}{364.217}{zpl-Regular-lf-t1}{10.9090}{12.9855}{By}
\wordat{373.313}{364.217}{zpl-Regular-lf-t1}{10.9090}{37.3431}{Lemma}
\wordat{413.682}{364.217}{zpl-Regular-lf-t1}{10.9090}{13.9091}{2.1}
\wordat{427.592}{364.217}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{433.487}{364.217}{pxsys}{10.9091}{106} 
\glyphat{436.869}{364.217}{NewPXMI}{10.9091}{25} 
\glyphat{445.902}{364.217}{pxsys}{10.9091}{185} 
\glyphat{450.221}{364.217}{NewPXMI}{10.9091}{72} 
\glyphat{456.343}{362.580}{NewPXMI}{7.9701}{57} 
\glyphat{459.456}{364.217}{pxsys}{10.9091}{186} 
\glyphat{463.231}{364.217}{pxsys}{10.9091}{106} 
\glyphat{466.633}{362.580}{NewPXMI}{7.9701}{63} 
\glyphat{474.972}{364.217}{pxsys}{10.9091}{20} 
\glyphat{486.710}{364.217}{NewPXMI}{10.9091}{63} 
\glyphat{492.948}{368.382}{NewPXMI}{7.9701}{66} 
\glyphat{496.470}{367.187}{NewPXMI}{6.0772}{63} 
\wordat{500.808}{364.217}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{508.452}{364.217}{zpl-Regular-lf-t1}{10.9090}{7.4553}{If}
\glyphat{79.370}{350.126}{pxsys}{10.9091}{106} 
\glyphat{82.970}{350.126}{NewPXMI}{10.9091}{48} 
\glyphat{88.359}{350.126}{pxsys}{10.9091}{106} 
\glyphat{91.602}{348.489}{NewPXMI}{7.9701}{69} 
\glyphat{99.881}{350.126}{pxsys}{10.9091}{21} 
\glyphat{111.226}{350.126}{pxsys}{10.9091}{106} 
\glyphat{114.936}{350.126}{NewPXMI}{10.9091}{72} 
\glyphat{121.061}{348.489}{NewPXMI}{7.9701}{57} 
\glyphat{124.174}{350.126}{pxsys}{10.9091}{106} 
\glyphat{127.417}{348.489}{NewPXMI}{7.9701}{69} 
\wordat{132.299}{350.126}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{138.141}{350.126}{zpl-Regular-lf-t1}{10.9090}{20.5966}{take}
\wordat{161.731}{350.126}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{180.313}{350.126}{zpl-Regular-lf-t1}{10.9090}{43.6189}{standard}
\wordat{226.925}{350.126}{zpl-Regular-lf-t1}{10.9090}{27.1728}{basis,}
\wordat{257.147}{350.126}{zpl-Regular-lf-t1}{10.9090}{31.6126}{giving}
\glyphat{292.083}{350.126}{NewPXMI}{10.9091}{73} 
\glyphat{297.333}{348.489}{NewPXMI}{7.9701}{69} 
\glyphat{305.612}{350.126}{pxmiaX}{10.9091}{61} 
\glyphat{316.848}{350.126}{NewPXMI}{10.9091}{72} 
\glyphat{322.974}{348.489}{NewPXMI}{7.9701}{57} 
\glyphat{326.087}{350.126}{pxsys}{10.9091}{157} 
\glyphat{331.803}{350.126}{NewPXMI}{10.9091}{48} 
\wordat{337.192}{350.126}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{344.703}{350.126}{zpl-Regular-lf-t1}{10.9090}{51.5193}{Otherwise}
\wordat{399.215}{350.126}{zpl-Regular-lf-t1}{10.9090}{16.7577}{use}
}
\layer{
\glyphat{418.967}{350.126}{pxsys}{10.9091}{185} 
\wordat{422.742}{350.126}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{428.523}{350.126}{NewPXMI}{10.9091}{150} 
\wordat{433.291}{350.126}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{438.745}{350.126}{pxsys}{10.9091}{186} 
\glyphat{442.847}{350.126}{NewPXMI}{10.9091}{150} 
\glyphat{447.603}{350.126}{pxsys}{10.9091}{185} 
\glyphat{451.378}{350.126}{pxsys}{10.9091}{0} 
\wordat{458.676}{350.126}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{464.458}{350.126}{NewPXMI}{10.9091}{150} 
\wordat{469.225}{350.126}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{474.680}{350.126}{pxsys}{10.9091}{186} 
\wordat{478.454}{350.126}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{484.296}{350.126}{zpl-Regular-lf-t1}{10.9090}{31.6126}{giving}
\glyphat{79.697}{336.035}{NewPXMI}{10.9091}{73} 
\glyphat{84.948}{334.398}{NewPXMI}{7.9701}{69} 
\glyphat{94.009}{336.035}{pxmiaX}{10.9091}{61} 
\glyphat{105.485}{336.035}{pxsys}{10.9091}{0} 
\glyphat{113.220}{336.035}{NewPXMI}{10.9091}{48} 
\glyphat{118.609}{336.035}{pxsys}{10.9091}{157} 
\glyphat{124.434}{336.035}{NewPXMI}{10.9091}{72} 
\glyphat{130.557}{334.398}{NewPXMI}{7.9701}{57} 
\wordat{133.670}{336.035}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{142.872}{336.035}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{156.648}{336.035}{zpl-Regular-lf-t1}{10.9090}{28.5637}{either}
\wordat{188.772}{336.035}{zpl-Regular-lf-t1}{10.9090}{20.5521}{case}
\glyphat{212.874}{336.035}{pxsys}{10.9091}{106} 
\glyphat{216.365}{336.035}{NewPXMI}{10.9091}{73} 
\glyphat{221.616}{334.398}{NewPXMI}{7.9701}{69} 
\glyphat{226.497}{336.035}{pxsys}{10.9091}{106} 
\glyphat{229.741}{334.398}{NewPXMI}{7.9701}{69} 
\glyphat{238.802}{336.035}{pxsys}{10.9091}{20} 
\wordat{250.933}{336.035}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{259.943}{336.035}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{282.331}{336.035}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{301.492}{336.035}{zpl-Regular-lf-t1}{10.9090}{63.7704}{denominator}
\glyphat{368.924}{336.035}{NewPXMI}{10.9091}{49} 
\glyphat{374.382}{334.398}{NewPXMI}{7.9701}{69} 
\wordat{382.819}{336.035}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{403.126}{336.035}{zpl-Regular-lf-t1}{10.9090}{26.8835}{norm}
\wordat{433.570}{336.035}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{446.311}{336.035}{zpl-Regular-lf-t1}{10.9090}{22.3102}{least}
\glyphat{472.508}{336.035}{NewPXMI}{10.9091}{63} 
\glyphat{478.508}{339.995}{pxsys}{7.9701}{0} 
\glyphat{483.999}{339.995}{NewPXMI}{7.9701}{65} 
\wordat{488.076}{336.035}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{497.278}{336.035}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{79.370}{321.944}{zpl-Regular-lf-t1}{10.9090}{50.0656}{numerator}
\wordat{131.873}{321.944}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{152.400}{321.944}{zpl-Regular-lf-t1}{10.9090}{61.2696}{denominator}
\wordat{216.096}{321.944}{zpl-Regular-lf-t1}{10.9090}{21.4567}{both}
\wordat{239.980}{321.944}{zpl-Regular-lf-t1}{10.9090}{21.9164}{have}
\wordat{264.323}{321.944}{zpl-Regular-lf-t1}{10.9090}{33.2809}{images}
\wordat{300.031}{321.944}{zpl-Regular-lf-t1}{10.9090}{28.5447}{under}
\glyphat{331.222}{321.944}{NewPXMI}{10.9091}{25} 
\wordat{342.684}{321.944}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{354.508}{321.944}{zpl-Regular-lf-t1}{10.9090}{25.8293}{norm}
\wordat{382.775}{321.944}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{394.033}{321.944}{zpl-Regular-lf-t1}{10.9090}{23.1352}{most}
\glyphat{419.921}{321.944}{NewPXMI}{10.9091}{63} 
\glyphat{426.160}{326.109}{NewPXMI}{7.9701}{66} 
\glyphat{429.682}{324.914}{NewPXMI}{6.0772}{63} 
\wordat{434.021}{321.944}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{440.532}{321.944}{zpl-Regular-lf-t1}{10.9090}{15.7370}{For}
\wordat{458.696}{321.944}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{476.111}{321.944}{zpl-Regular-lf-t1}{10.9090}{39.7916}{negative}
\wordat{79.370}{307.853}{zpl-Regular-lf-t1}{10.9090}{19.8103}{sign}
\wordat{101.789}{307.853}{zpl-Regular-lf-t1}{10.9090}{17.5117}{this}
\wordat{121.909}{307.853}{zpl-Regular-lf-t1}{10.9090}{34.3071}{follows}
\wordat{158.825}{307.853}{zpl-Regular-lf-t1}{10.9090}{23.0603}{from}
\wordat{184.487}{307.853}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{188.120}{307.853}{zpl-Regular-lf-t1}{10.9090}{13.6364}{2.1}
\wordat{201.756}{307.853}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{205.389}{307.853}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{211.964}{307.853}{zpl-Regular-lf-t1}{10.9090}{45.2226}{Applying}
\wordat{259.794}{307.853}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{263.427}{307.853}{zpl-Regular-lf-t1}{10.9090}{13.6364}{2.2}
\wordat{277.063}{307.853}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{283.302}{307.853}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\glyphat{295.231}{307.853}{NewPXMI}{10.9091}{49} 
\glyphat{300.689}{306.216}{NewPXMI}{7.9701}{69} 
\glyphat{305.898}{307.853}{NewPXMI}{10.9091}{73} 
\glyphat{311.148}{306.216}{NewPXMI}{7.9701}{69} 
\wordat{318.636}{307.853}{zpl-Regular-lf-t1}{10.9090}{28.3523}{yields}
\glyphat{349.595}{307.853}{pxsys}{10.9091}{106} 
\glyphat{352.977}{307.853}{NewPXMI}{10.9091}{25} 
\glyphat{362.010}{307.853}{pxsys}{10.9091}{185} 
\glyphat{366.111}{307.853}{NewPXMI}{10.9091}{73} 
\glyphat{371.362}{306.216}{NewPXMI}{7.9701}{69} 
\glyphat{376.244}{307.853}{pxsys}{10.9091}{186} 
\glyphat{380.019}{307.853}{pxsys}{10.9091}{106} 
\glyphat{383.421}{306.216}{NewPXMI}{7.9701}{63} 
\glyphat{391.333}{307.853}{pxsys}{10.9091}{20} 
\glyphat{402.646}{307.853}{NewPXMI}{10.9091}{63} 
\glyphat{408.803}{312.018}{NewPXMI}{7.9701}{65} 
\glyphat{412.382}{312.018}{pxsys}{7.9701}{184} 
\glyphat{417.953}{312.018}{NewPXMI}{7.9701}{66} 
\glyphat{421.474}{310.823}{NewPXMI}{6.0772}{63} 
\wordat{425.813}{307.853}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{432.388}{307.853}{zpl-Regular-lf-t1}{10.9090}{15.0956}{We}
}
\layer{
\wordat{450.092}{307.853}{zpl-Regular-lf-t1}{10.9090}{20.2914}{may}
\wordat{472.992}{307.853}{zpl-Regular-lf-t1}{10.9090}{42.9133}{therefore}
\wordat{79.043}{293.761}{zpl-Regular-lf-t1}{10.9090}{16.6909}{put}
\glyphat{224.173}{279.670}{NewPXMI}{10.9091}{70} 
\glyphat{232.457}{278.034}{NewPXMI}{7.9701}{69} 
\glyphat{240.369}{279.670}{pxmiaX}{10.9091}{61} 
\wordat{250.700}{279.670}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{256.482}{279.670}{NewPXMI}{10.9091}{150} 
\glyphat{282.947}{279.670}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{289.893}{278.034}{NewPXMI}{7.9701}{69} 
\glyphat{297.805}{279.670}{pxmiaX}{10.9091}{61} 
\glyphat{308.136}{279.670}{pxsys}{10.9091}{185} 
\glyphat{312.129}{279.670}{NewPXMI}{10.9091}{65} 
\glyphat{319.449}{279.670}{pxsys}{10.9091}{184} 
\glyphat{329.496}{279.670}{NewPXMI}{10.9091}{66} 
\glyphat{334.308}{278.034}{NewPXMI}{7.9701}{63} 
\glyphat{339.190}{279.670}{pxsys}{10.9091}{186} 
\wordat{344.786}{279.670}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{362.121}{279.670}{NewPXMI}{10.9091}{63} 
\glyphat{368.295}{279.670}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{259.493}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{100.021}{259.493}{zpl-Regular-lf-t1}{10.9090}{37.6582}{weights}
\wordat{140.407}{259.493}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{161.603}{259.493}{zpl-Regular-lf-t1}{10.9090}{28.2328}{losses}
\wordat{192.563}{259.493}{zpl-Regular-lf-t1}{10.9090}{22.3745}{have}
\wordat{217.665}{259.493}{zpl-Regular-lf-t1}{10.9090}{24.9055}{finite}
\wordat{245.298}{259.493}{zpl-Regular-lf-t1}{10.9090}{38.1382}{support}
\wordat{286.163}{259.493}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{307.359}{259.493}{pxmiaX}{10.9091}{3} 
\glyphat{318.618}{259.493}{pxsys}{10.9091}{20} 
\wordat{329.603}{259.493}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{344.799}{259.493}{pxsys}{10.9091}{185} 
\glyphat{349.010}{259.493}{NewPXMI}{10.9091}{48} 
\glyphat{354.399}{259.493}{pxmiaX}{10.9091}{1} 
\glyphat{361.916}{259.493}{pxsys}{10.9091}{186} 
\glyphat{368.712}{259.493}{pxsys}{10.9091}{20} 
\wordat{379.698}{259.493}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{396.934}{259.493}{NewPXMI}{10.9091}{47} 
\wordat{404.647}{259.493}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.065}{242.543}{zpl-Italic-lf-t1}{10.9090}{44.1385}{Summing}
\wordat{125.939}{242.543}{zpl-Italic-lf-t1}{10.9090}{18.8267}{over}
\wordat{147.501}{242.543}{zpl-Italic-lf-t1}{10.9090}{13.2018}{the}
\wordat{163.438}{242.543}{zpl-Italic-lf-t1}{10.9090}{24.4184}{roots.}
\wordat{193.315}{242.543}{zpl-Regular-lf-t1}{10.9090}{16.2348}{For}
\wordat{212.285}{242.543}{zpl-Regular-lf-t1}{10.9090}{18.0657}{this}
\glyphat{233.844}{242.543}{NewPXMI}{10.9091}{57} 
\wordat{237.422}{242.543}{zpl-Regular-lf-t1}{10.9090}{2.7573}{,}
\wordat{242.914}{242.543}{zpl-Regular-lf-t1}{10.9090}{25.6427}{write}
\glyphat{271.071}{242.543}{NewPXMI}{10.9091}{44} 
\glyphat{281.382}{240.907}{NewPXMI}{7.9701}{57} 
\glyphat{287.533}{242.543}{pxmiaX}{10.9091}{61} 
\glyphat{297.869}{250.589}{txexs}{11.4873}{205} 
\glyphat{307.233}{240.012}{NewPXMI}{7.9701}{69} 
\glyphat{314.151}{242.543}{NewPXMI}{10.9091}{61} 
\glyphat{320.514}{240.907}{NewPXMI}{7.9701}{69} 
\glyphat{325.505}{242.543}{NewPXMI}{10.9091}{70} 
\glyphat{333.788}{240.907}{NewPXMI}{7.9701}{69} 
\wordat{338.670}{242.543}{zpl-Regular-lf-t1}{10.9090}{2.7573}{.}
\wordat{345.387}{242.543}{zpl-Regular-lf-t1}{10.9090}{28.4661}{Every}
\wordat{376.588}{242.543}{zpl-Regular-lf-t1}{10.9090}{18.1208}{line}
\wordat{397.444}{242.543}{zpl-Regular-lf-t1}{10.9090}{41.1717}{carrying}
\wordat{441.351}{242.543}{zpl-Regular-lf-t1}{10.9090}{38.4254}{positive}
\wordat{482.501}{242.543}{zpl-Regular-lf-t1}{10.9090}{33.4071}{weight}
\wordat{79.370}{228.452}{zpl-Regular-lf-t1}{10.9090}{54.0982}{determines}
\wordat{136.196}{228.452}{zpl-Regular-lf-t1}{10.9090}{5.4545}{a}
\wordat{144.377}{228.452}{zpl-Regular-lf-t1}{10.9090}{28.6146}{single}
\glyphat{175.937}{228.452}{NewPXMI}{10.9091}{61} 
\wordat{182.548}{228.452}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{189.214}{228.452}{zpl-Regular-lf-t1}{10.9090}{11.8582}{Its}
\wordat{203.799}{228.452}{zpl-Regular-lf-t1}{10.9090}{24.3382}{mass}
\wordat{230.865}{228.452}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{241.392}{228.452}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{253.130}{228.452}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\glyphat{208.343}{214.200}{txexs}{11.4873}{213} 
\glyphat{205.006}{188.634}{NewPXMI}{7.9701}{63} 
\glyphat{209.390}{188.634}{pxsys}{7.9701}{106} 
\glyphat{211.860}{188.634}{NewPXMI}{7.9701}{27} 
\glyphat{216.610}{188.634}{pxsys}{7.9701}{185} 
\glyphat{219.528}{188.634}{NewPXMI}{7.9701}{61} 
\glyphat{224.357}{188.634}{pxsys}{7.9701}{186} 
\glyphat{229.042}{202.440}{NewPXMI}{10.9091}{69} 
\glyphat{235.063}{200.804}{NewPXMI}{7.9701}{63} 
\glyphat{239.945}{202.440}{pxsys}{10.9091}{185} 
\glyphat{243.938}{202.440}{NewPXMI}{10.9091}{27} 
\glyphat{250.440}{202.440}{pxsys}{10.9091}{185} 
\glyphat{254.432}{202.440}{NewPXMI}{10.9091}{61} 
\glyphat{261.043}{202.440}{pxsys}{10.9091}{186} 
\glyphat{264.818}{202.440}{pxsys}{10.9091}{186} 
\wordat{270.414}{202.440}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{287.749}{202.440}{NewPXMI}{10.9091}{63} 
\glyphat{296.781}{202.440}{pxmiaX}{10.9091}{61} 
\wordat{307.112}{202.440}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{324.130}{202.440}{pxsys}{10.9091}{106} 
\glyphat{327.512}{202.440}{NewPXMI}{10.9091}{27} 
\glyphat{334.014}{202.440}{pxsys}{10.9091}{185} 
\glyphat{338.007}{202.440}{NewPXMI}{10.9091}{61} 
\glyphat{344.607}{202.440}{pxsys}{10.9091}{186} 
\glyphat{348.381}{202.440}{pxsys}{10.9091}{106} 
\glyphat{354.578}{202.440}{pxsys}{10.9091}{20} 
\wordat{365.563}{202.440}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
}
\layer{
\glyphat{382.800}{202.440}{NewPXMI}{10.9091}{47} 
\wordat{79.370}{163.200}{zpl-Regular-lf-t1}{10.9090}{38.7452}{because}
\glyphat{121.453}{171.245}{txexs}{11.4873}{205} 
\glyphat{130.817}{160.668}{NewPXMI}{7.9701}{69} 
\glyphat{135.201}{160.668}{pxsys}{7.9701}{106} 
\glyphat{137.751}{160.668}{NewPXMI}{7.9701}{63} 
\glyphat{144.669}{163.200}{NewPXMI}{10.9091}{61} 
\glyphat{151.032}{161.563}{NewPXMI}{7.9701}{69} 
\glyphat{159.793}{163.200}{pxmiaX}{10.9091}{61} 
\wordat{170.975}{163.200}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{176.424}{163.200}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{184.981}{163.200}{zpl-Regular-lf-t1}{10.9090}{37.3432}{Lemma}
\wordat{225.662}{163.200}{zpl-Regular-lf-t1}{10.9090}{13.9091}{2.3}
\wordat{242.910}{163.200}{zpl-Regular-lf-t1}{10.9090}{25.3145}{gives}
\glyphat{271.349}{163.200}{NewPXMI}{10.9091}{44} 
\glyphat{281.659}{161.563}{NewPXMI}{7.9701}{57} 
\glyphat{288.651}{163.200}{pxsys}{10.9091}{20} 
\wordat{300.487}{163.200}{zpl-Regular-lf-t1}{10.9090}{16.3637}{128}
\glyphat{316.846}{172.801}{pxsys}{10.9091}{112} 
\glyphat{325.137}{163.200}{NewPXMI}{10.9091}{29} 
\wordat{336.122}{163.200}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{351.319}{163.200}{pxsys}{10.9091}{185} 
\wordat{355.093}{163.200}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{360.766}{163.200}{NewPXMI}{10.9091}{47} 
\glyphat{368.479}{163.200}{pxsys}{10.9091}{186} 
\wordat{372.249}{163.200}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{380.806}{163.200}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{400.523}{163.200}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{426.172}{163.200}{zpl-Regular-lf-t1}{10.9090}{19.8844}{pair}
\wordat{449.394}{163.200}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{475.629}{163.200}{NewPXMI}{10.9091}{49} 
\glyphat{481.166}{161.563}{NewPXMI}{7.9701}{61} 
\glyphat{486.235}{161.563}{NewPXMI}{7.9701}{150} 
\glyphat{488.626}{161.563}{NewPXMI}{7.9701}{63} 
\glyphat{497.616}{163.200}{NewPXMI_gnu}{10.9091}{55} 
\wordat{509.038}{163.200}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{514.487}{163.200}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{79.370}{149.109}{zpl-Regular-lf-t1}{10.9090}{26.0645}{every}
\glyphat{108.008}{149.109}{NewPXMI}{10.9091}{69} 
\glyphat{117.041}{149.109}{pxsys}{10.9091}{106} 
\glyphat{123.564}{149.109}{NewPXMI}{10.9091}{63} 
\wordat{132.020}{149.109}{zpl-Regular-lf-t1}{10.9090}{34.2216}{assigns}
\wordat{168.701}{149.109}{zpl-Regular-lf-t1}{10.9090}{18.7091}{that}
\wordat{189.869}{149.109}{zpl-Regular-lf-t1}{10.9090}{19.1047}{pair}
\wordat{211.432}{149.109}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\wordat{223.107}{149.109}{zpl-Regular-lf-t1}{10.9090}{32.9922}{exactly}
\wordat{258.568}{149.109}{zpl-Regular-lf-t1}{10.9090}{17.1803}{one}
\glyphat{278.969}{149.109}{NewPXMI}{10.9091}{57} 
\wordat{282.547}{149.109}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{287.732}{149.109}{zpl-Regular-lf-t1}{10.9090}{39.1395}{possibly}
\wordat{329.330}{149.109}{zpl-Regular-lf-t1}{10.9090}{40.3154}{different}
\wordat{372.105}{149.109}{zpl-Regular-lf-t1}{10.9090}{13.4492}{for}
\wordat{388.024}{149.109}{zpl-Regular-lf-t1}{10.9090}{40.3047}{different}
\glyphat{430.902}{149.109}{NewPXMI}{10.9091}{69} 
\wordat{436.902}{149.109}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{443.423}{149.109}{zpl-Regular-lf-t1}{10.9090}{28.1278}{Using}
\wordat{474.010}{149.109}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{491.468}{149.109}{zpl-Regular-lf-t1}{10.9090}{24.4395}{same}
\wordat{79.370}{135.017}{zpl-Regular-lf-t1}{10.9090}{68.1055}{normalization}
\wordat{150.203}{135.017}{zpl-Regular-lf-t1}{10.9090}{26.3345}{again}
\wordat{179.265}{135.017}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\glyphat{134.658}{111.552}{txexs}{11.4873}{213} 
\glyphat{140.184}{87.050}{NewPXMI}{7.9701}{63} 
\glyphat{153.283}{111.552}{txexs}{11.4873}{213} 
\glyphat{151.832}{86.440}{NewPXMI}{7.9701}{61} 
\glyphat{156.662}{86.440}{pxsys}{7.9701}{50} 
\glyphat{161.556}{86.440}{NewPXMI}{7.9701}{40} 
\glyphat{166.249}{85.245}{NewPXMI}{6.0772}{63} 
\glyphat{172.017}{99.792}{NewPXMI}{10.9091}{49} 
\glyphat{177.554}{98.155}{NewPXMI}{7.9701}{61} 
\glyphat{182.623}{98.155}{NewPXMI}{7.9701}{150} 
\glyphat{185.014}{98.155}{NewPXMI}{7.9701}{63} 
\wordat{191.714}{99.792}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{209.059}{99.792}{NewPXMI}{10.9091}{63} 
\glyphat{218.081}{99.792}{pxmiaX}{10.9091}{61} 
\glyphat{234.020}{113.853}{NewPXMI}{7.9701}{51} 
\glyphat{228.415}{111.552}{txexs}{11.4873}{213} 
\glyphat{230.326}{86.440}{NewPXMI}{7.9701}{57} 
\glyphat{232.940}{86.440}{pxmiaX}{7.9701}{61} 
\wordat{238.272}{86.440}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{245.211}{99.792}{NewPXMI}{10.9091}{44} 
\glyphat{255.521}{98.155}{NewPXMI}{7.9701}{57} 
\glyphat{261.664}{99.792}{pxsys}{10.9091}{20} 
\wordat{272.649}{99.792}{zpl-Regular-lf-t1}{10.9090}{16.3637}{128}
\glyphat{289.340}{99.792}{NewPXMI}{10.9091}{51} 
\glyphat{295.120}{109.945}{pxsys}{10.9091}{112} 
\glyphat{303.411}{99.792}{NewPXMI}{10.9091}{29} 
\wordat{314.396}{99.792}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{329.593}{99.792}{pxsys}{10.9091}{185} 
\wordat{333.367}{99.792}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{339.040}{99.792}{NewPXMI}{10.9091}{47} 
\glyphat{346.753}{99.792}{pxsys}{10.9091}{186} 
\glyphat{353.549}{99.792}{pxsys}{10.9091}{20} 
\wordat{364.535}{99.792}{zpl-Regular-lf-t1}{10.9090}{16.3637}{128}
\glyphat{381.117}{99.792}{NewPXMI}{10.9091}{24} 
\glyphat{388.852}{98.075}{NewPXMI}{7.9701}{51} 
\glyphat{393.574}{109.945}{pxsys}{10.9091}{112} 
\glyphat{401.865}{99.792}{NewPXMI}{10.9091}{29} 
\wordat{412.850}{99.792}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{428.047}{99.792}{pxsys}{10.9091}{185} 
}
\layer{
\wordat{431.821}{99.792}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{437.494}{99.792}{NewPXMI}{10.9091}{23} 
\glyphat{444.596}{99.792}{NewPXMI}{10.9091}{29} 
\glyphat{453.760}{99.792}{pxsys}{10.9091}{186} 
\glyphat{457.709}{99.792}{NewPXMI}{10.9091}{149} 
\wordat{496.098}{99.792}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(3.9)}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(400.327,761.232){\rule{8.291bp}{0.644bp}}
\put(324.918,172.801){\rule{9.382bp}{0.638bp}}
\put(303.192,109.945){\rule{9.382bp}{0.638bp}}
\put(401.647,109.945){\rule{9.382bp}{0.638bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(406.129,390.390){\hyperlink{sheet6}{\linkarea{\rule{15.902bp}{13.839bp}}}}
\put(393.343,377.803){\hyperlink{sheet6}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(412.689,359.349){\hyperlink{sheet6}{\linkarea{\rule{15.901bp}{14.144bp}}}}
\put(187.124,304.489){\hyperlink{sheet5}{\linkarea{\rule{15.628bp}{12.334bp}}}}
\put(262.430,304.489){\hyperlink{sheet5}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(224.662,157.436){\hyperlink{sheet7}{\linkarea{\rule{15.902bp}{17.638bp}}}}
}}
\finishsheet
\startsheet{10}
\layer{
\wordat{78.922}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{10}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.648}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{78.945}{751.561}{zpl-Regular-lf-t1}{10.9090}{11.4912}{At}
\wordat{93.158}{751.561}{zpl-Regular-lf-t1}{10.9090}{24.3972}{good}
\wordat{120.287}{751.561}{zpl-Regular-lf-t1}{10.9090}{33.1884}{primes}
\glyphat{156.308}{751.561}{NewPXMI}{10.9091}{49} 
\glyphat{161.845}{749.924}{NewPXMI}{7.9701}{61} 
\glyphat{166.914}{749.924}{NewPXMI}{7.9701}{150} 
\glyphat{169.305}{749.924}{NewPXMI}{7.9701}{63} 
\glyphat{177.217}{751.561}{pxmiaX}{10.9091}{61} 
\glyphat{187.875}{751.561}{NewPXMI}{10.9091}{52} 
\glyphat{195.304}{751.561}{pxsys}{10.9091}{0} 
\wordat{205.024}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{210.481}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7000}{.}
\wordat{217.123}{751.561}{zpl-Regular-lf-t1}{10.9090}{32.5836}{Taking}
\wordat{252.428}{751.561}{zpl-Regular-lf-t1}{10.9090}{11.6856}{all}
\wordat{266.846}{751.561}{zpl-Regular-lf-t1}{10.9090}{23.8788}{pairs}
\wordat{293.447}{751.561}{zpl-Regular-lf-t1}{10.9090}{23.2956}{from}
\wordat{319.474}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{323.107}{751.561}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.2}
\wordat{336.743}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{343.103}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.2844}{and}
\wordat{364.120}{751.561}{zpl-Regular-lf-t1}{10.9090}{12.1824}{no}
\wordat{379.024}{751.561}{zpl-Regular-lf-t1}{10.9090}{29.7216}{others}
\wordat{411.478}{751.561}{zpl-Regular-lf-t1}{10.9090}{31.7952}{proves}
\wordat{445.995}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.9000}{that}
\wordat{467.616}{751.561}{zpl-Regular-lf-t1}{10.9090}{50.0905}{inequality.}
\wordat{79.010}{734.481}{zpl-Italic-lf-t1}{10.9090}{43.4632}{Restoring}
\wordat{125.210}{734.481}{zpl-Italic-lf-t1}{10.9090}{11.1273}{all}
\wordat{139.075}{734.481}{zpl-Italic-lf-t1}{10.9090}{49.5943}{valuations.}
\wordat{194.133}{734.481}{zpl-Regular-lf-t1}{10.9090}{24.0015}{Now}
\wordat{220.872}{734.481}{zpl-Regular-lf-t1}{10.9090}{12.1955}{let}
\glyphat{236.022}{734.481}{NewPXMI}{10.9091}{27} 
\wordat{245.263}{734.481}{zpl-Regular-lf-t1}{10.9090}{11.4833}{be}
\wordat{259.484}{734.481}{zpl-Regular-lf-t1}{10.9090}{48.2145}{primitive.}
\wordat{311.671}{734.481}{zpl-Regular-lf-t1}{10.9090}{12.0954}{Its}
\wordat{326.503}{734.481}{zpl-Regular-lf-t1}{10.9090}{47.5914}{reduction}
\wordat{376.832}{734.481}{zpl-Regular-lf-t1}{10.9090}{38.7229}{modulo}
\glyphat{418.625}{734.481}{NewPXMI}{10.9091}{63} 
\wordat{427.364}{734.481}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{438.057}{734.481}{zpl-Regular-lf-t1}{10.9090}{40.3920}{nonzero}
\wordat{481.187}{734.481}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{506.713}{734.481}{zpl-Regular-lf-t1}{10.9090}{9.1912}{at}
\wordat{79.370}{720.390}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{106.551}{720.390}{NewPXMI}{10.9091}{51} 
\wordat{115.105}{720.390}{zpl-Regular-lf-t1}{10.9090}{27.5066}{roots.}
\wordat{146.684}{720.390}{zpl-Regular-lf-t1}{10.9090}{23.7790}{Each}
\wordat{173.234}{720.390}{zpl-Regular-lf-t1}{10.9090}{20.0069}{root}
\wordat{196.023}{720.390}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{215.551}{720.390}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{227.513}{720.390}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{254.690}{720.390}{NewPXMI}{10.9091}{63} 
\wordat{263.462}{720.390}{zpl-Regular-lf-t1}{10.9090}{33.2260}{classes}
\wordat{299.459}{720.390}{zpl-Regular-lf-t1}{10.9090}{28.6972}{above}
\wordat{330.927}{720.390}{zpl-Regular-lf-t1}{10.9090}{6.8655}{it}
\wordat{340.563}{720.390}{zpl-Regular-lf-t1}{10.9090}{38.7229}{modulo}
\glyphat{382.389}{720.390}{NewPXMI}{10.9091}{63} 
\wordat{388.389}{724.350}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{395.644}{720.390}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{417.253}{720.390}{zpl-Regular-lf-t1}{10.9090}{43.0515}{accounts}
\wordat{463.075}{720.390}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{479.855}{720.390}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{491.828}{720.390}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{79.370}{706.299}{pxsys}{10.9091}{100} 
\glyphat{84.497}{706.299}{NewPXMI}{10.9091}{29} 
\glyphat{93.661}{706.299}{pxsys}{10.9091}{157} 
\glyphat{99.268}{706.299}{NewPXMI}{10.9091}{63} 
\glyphat{105.268}{706.299}{pxsys}{10.9091}{101} 
\wordat{112.905}{706.299}{zpl-Regular-lf-t1}{10.9090}{34.4509}{sample}
\wordat{150.083}{706.299}{zpl-Regular-lf-t1}{10.9090}{32.9455}{points.}
\wordat{186.966}{706.299}{zpl-Regular-lf-t1}{10.9090}{30.7200}{Hence}
\glyphat{220.277}{679.837}{pxsys}{10.9091}{106} 
\glyphat{223.550}{679.837}{NewPXMI}{10.9091}{40} 
\glyphat{229.963}{678.201}{NewPXMI}{7.9701}{63} 
\glyphat{234.845}{679.837}{pxsys}{10.9091}{106} 
\glyphat{241.041}{679.837}{pxsys}{10.9091}{20} 
\glyphat{252.354}{679.837}{NewPXMI}{10.9091}{51} 
\wordat{259.947}{679.837}{zpl-Regular-lf-t1}{10.9090}{19.1564}{min}
\glyphat{279.103}{679.837}{pxsys}{10.9091}{185} 
\glyphat{283.205}{679.837}{NewPXMI}{10.9091}{63} 
\glyphat{289.532}{679.837}{NewPXMI}{10.9091}{150} 
\glyphat{294.300}{679.837}{pxsys}{10.9091}{100} 
\glyphat{299.427}{679.837}{NewPXMI}{10.9091}{29} 
\glyphat{308.590}{679.837}{pxsys}{10.9091}{157} 
\glyphat{314.198}{679.837}{NewPXMI}{10.9091}{63} 
\glyphat{320.198}{679.837}{pxsys}{10.9091}{101} 
\glyphat{325.107}{679.837}{pxsys}{10.9091}{186} 
\glyphat{331.914}{679.837}{pxsys}{10.9091}{20} 
\wordat{342.889}{679.837}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{348.670}{679.837}{NewPXMI}{10.9091}{51} 
\glyphat{354.457}{689.991}{pxsys}{10.9091}{112} 
\glyphat{362.748}{679.837}{NewPXMI}{10.9091}{29} 
\glyphat{372.086}{679.837}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{654.787}{zpl-Regular-lf-t1}{10.9090}{12.7309}{By}
\wordat{94.828}{654.787}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
}
\layer{
\wordat{98.461}{654.787}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.6}
\wordat{112.097}{654.787}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{118.457}{654.787}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{136.479}{654.787}{zpl-Regular-lf-t1}{10.9090}{21.4255}{total}
\wordat{160.632}{654.787}{zpl-Regular-lf-t1}{10.9090}{33.0327}{weight}
\wordat{196.392}{654.787}{zpl-Regular-lf-t1}{10.9090}{37.7673}{omitted}
\wordat{236.887}{654.787}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{249.137}{654.787}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{252.770}{654.787}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.9}
\wordat{266.407}{654.787}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{272.767}{654.787}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{283.294}{654.787}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{295.032}{654.787}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\wordat{181.693}{627.996}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\glyphat{187.475}{627.996}{NewPXMI}{10.9091}{51} 
\glyphat{193.257}{638.149}{pxsys}{10.9091}{112} 
\glyphat{201.548}{627.996}{NewPXMI}{10.9091}{29} 
\glyphat{212.530}{639.756}{txexs}{11.4873}{213} 
\glyphat{218.056}{615.254}{NewPXMI}{7.9701}{63} 
\glyphat{230.199}{627.996}{NewPXMI}{10.9091}{17} 
\glyphat{236.220}{626.359}{NewPXMI}{7.9701}{63} 
\wordat{242.920}{627.996}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{260.265}{627.996}{NewPXMI}{10.9091}{63} 
\glyphat{269.287}{627.996}{pxmiaX}{10.9091}{61} 
\wordat{279.618}{627.996}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{285.400}{627.996}{NewPXMI}{10.9091}{51} 
\glyphat{291.184}{638.149}{pxsys}{10.9091}{112} 
\glyphat{299.474}{627.996}{NewPXMI}{10.9091}{29} 
\wordat{310.459}{627.996}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{327.685}{627.996}{NewPXMI}{10.9091}{39} 
\glyphat{335.452}{626.359}{NewPXMI}{7.9701}{27} 
\glyphat{343.730}{627.996}{pxsys}{10.9091}{20} 
\wordat{354.715}{627.996}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{360.497}{627.996}{NewPXMI}{10.9091}{51} 
\glyphat{366.277}{638.149}{pxsys}{10.9091}{112} 
\glyphat{374.568}{627.996}{NewPXMI}{10.9091}{29} 
\wordat{385.553}{627.996}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{402.779}{627.996}{NewPXMI}{10.9091}{47} 
\glyphat{410.666}{627.996}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{591.943}{zpl-Regular-lf-t1}{10.9090}{21.0447}{This}
\wordat{102.798}{591.943}{zpl-Regular-lf-t1}{10.9090}{32.4596}{proves}
\wordat{137.985}{591.943}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{141.618}{591.943}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.2}
\wordat{155.254}{591.943}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{158.887}{591.943}{zpl-Regular-lf-t1}{10.9090}{2.7545}{.}
\wordat{165.575}{591.943}{zpl-Regular-lf-t1}{10.9090}{16.2298}{For}
\wordat{184.526}{591.943}{zpl-Regular-lf-t1}{10.9090}{15.4475}{the}
\wordat{202.695}{591.943}{zpl-Regular-lf-t1}{10.9090}{33.3741}{weight}
\wordat{238.793}{591.943}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{256.138}{591.943}{NewPXMI}{10.9091}{63} 
\wordat{264.862}{591.943}{zpl-Regular-lf-t1}{10.9090}{9.6189}{in}
\wordat{277.207}{591.943}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{280.840}{591.943}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.3}
\wordat{294.476}{591.943}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{298.109}{591.943}{zpl-Regular-lf-t1}{10.9090}{2.7545}{,}
\wordat{303.585}{591.943}{zpl-Regular-lf-t1}{10.9090}{15.4475}{the}
\wordat{321.765}{591.943}{zpl-Regular-lf-t1}{10.9090}{60.4348}{contribution}
\wordat{384.921}{591.943}{zpl-Regular-lf-t1}{10.9090}{9.6850}{of}
\wordat{397.339}{591.943}{zpl-Regular-lf-t1}{10.9090}{11.9217}{all}
\wordat{411.982}{591.943}{zpl-Regular-lf-t1}{10.9090}{18.3343}{bad}
\wordat{433.049}{591.943}{zpl-Regular-lf-t1}{10.9090}{33.8589}{primes}
\wordat{469.629}{591.943}{zpl-Regular-lf-t1}{10.9090}{7.8780}{is}
\wordat{480.229}{591.943}{zpl-Regular-lf-t1}{10.9090}{9.1010}{at}
\wordat{492.062}{591.943}{zpl-Regular-lf-t1}{10.9090}{23.8433}{most}
\wordat{79.370}{577.852}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{85.152}{577.852}{NewPXMI}{10.9091}{51} 
\glyphat{90.934}{587.454}{pxsys}{10.9091}{112} 
\glyphat{99.225}{577.852}{NewPXMI}{10.9091}{29} 
\wordat{110.210}{577.852}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{125.407}{577.852}{pxsys}{10.9091}{185} 
\glyphat{129.618}{577.852}{NewPXMI}{10.9091}{48} 
\glyphat{135.007}{577.852}{pxmiaX}{10.9091}{1} 
\glyphat{142.523}{577.852}{pxsys}{10.9091}{186} 
\wordat{146.294}{577.852}{zpl-Regular-lf-t1}{10.9090}{2.7191}{.}
\wordat{152.961}{577.852}{zpl-Regular-lf-t1}{10.9090}{54.3057}{Combining}
\wordat{209.997}{577.852}{zpl-Regular-lf-t1}{10.9090}{17.8264}{this}
\wordat{230.553}{577.852}{zpl-Regular-lf-t1}{10.9090}{22.2748}{with}
\wordat{255.557}{577.852}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{259.190}{577.852}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.2}
\wordat{272.826}{577.852}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{279.191}{577.852}{zpl-Regular-lf-t1}{10.9090}{24.7437}{gives}
\wordat{306.665}{577.852}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{310.298}{577.852}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.3}
\wordat{323.934}{577.852}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{327.567}{577.852}{zpl-Regular-lf-t1}{10.9090}{2.7191}{.}
\wordat{334.234}{577.852}{zpl-Regular-lf-t1}{10.9090}{32.8684}{Finally}
\wordat{365.961}{577.852}{zpl-Regular-lf-t1}{10.9090}{2.7191}{,}
\wordat{371.412}{577.852}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{388.757}{577.852}{NewPXMI}{10.9091}{63} 
\glyphat{397.790}{577.852}{pxsys}{10.9091}{21} 
\glyphat{408.776}{577.852}{pxsys}{10.9091}{185} 
\wordat{412.550}{577.852}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{429.787}{577.852}{NewPXMI}{10.9091}{29} 
\glyphat{438.950}{577.852}{pxsys}{10.9091}{186} 
\glyphat{442.725}{577.852}{pxsys}{10.9091}{157} 
\wordat{448.005}{577.852}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{456.191}{577.852}{zpl-Regular-lf-t1}{10.9090}{9.4951}{in}
\wordat{468.416}{577.852}{zpl-Regular-lf-t1}{10.9090}{17.8155}{this}
\wordat{488.962}{577.852}{zpl-Regular-lf-t1}{10.9090}{26.9408}{range}
\wordat{79.370}{563.761}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
}
\layer{
\wordat{100.566}{563.761}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{115.763}{563.761}{pxsys}{10.9091}{185} 
\wordat{119.537}{563.761}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{125.210}{563.761}{NewPXMI}{10.9091}{23} 
\glyphat{132.312}{563.761}{NewPXMI}{10.9091}{29} 
\glyphat{141.476}{563.761}{pxsys}{10.9091}{186} 
\glyphat{148.283}{563.761}{pxsys}{10.9091}{20} 
\wordat{159.268}{563.761}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{164.723}{563.761}{pxsys}{10.9091}{185} 
\wordat{168.497}{563.761}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{185.723}{563.761}{NewPXMI}{10.9091}{23} 
\glyphat{195.028}{563.761}{pxsys}{10.9091}{184} 
\wordat{204.759}{563.761}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{221.985}{563.761}{NewPXMI}{10.9091}{29} 
\glyphat{231.148}{563.761}{pxsys}{10.9091}{186} 
\wordat{234.923}{563.761}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{240.377}{563.761}{zpl-Regular-lf-t1}{10.9090}{29.8146}{which}
\wordat{272.919}{563.761}{zpl-Regular-lf-t1}{10.9090}{32.1273}{proves}
\wordat{307.774}{563.761}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{311.406}{563.761}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.4}
\wordat{325.043}{563.761}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\put(508.594,563.761){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{538.711}{zpl-Bold-lf-t1}{10.9090}{16.3636}{3.2.}
\wordat{101.188}{538.711}{zpl-Bold-lf-t1}{10.9090}{26.0509}{Least}
\wordat{129.966}{538.711}{zpl-Bold-lf-t1}{10.9090}{43.0364}{common}
\wordat{175.730}{538.711}{zpl-Bold-lf-t1}{10.9090}{47.8583}{multiples}
\wordat{226.316}{538.711}{zpl-Bold-lf-t1}{10.9090}{18.7855}{and}
\wordat{247.828}{538.711}{zpl-Bold-lf-t1}{10.9090}{49.9528}{sharpness}
\wordat{79.370}{520.635}{zpl-Bold-lf-t1}{10.9090}{48.6040}{Corollary}
\wordat{133.204}{520.635}{zpl-Bold-lf-t1}{10.9090}{13.9091}{3.2}
\wordat{152.343}{520.635}{zpl-Regular-lf-t1}{10.9090}{29.5763}{(Least}
\wordat{187.149}{520.635}{zpl-Regular-lf-t1}{10.9090}{43.2184}{common}
\wordat{235.597}{520.635}{zpl-Regular-lf-t1}{10.9090}{50.3175}{multiples)}
\wordat{285.915}{520.635}{zpl-Bold-lf-t1}{10.9090}{2.7818}{.}
\wordat{293.615}{520.635}{zpl-Italic-lf-t1}{10.9090}{28.7863}{Under}
\wordat{327.631}{520.635}{zpl-Italic-lf-t1}{10.9090}{13.3194}{the}
\wordat{346.180}{520.635}{zpl-Italic-lf-t1}{10.9090}{47.7805}{hypotheses}
\wordat{399.190}{520.635}{zpl-Italic-lf-t1}{10.9090}{8.0339}{of}
\wordat{412.454}{520.635}{zpl-Italic-lf-t1}{10.9090}{38.6784}{Theorem}
\wordat{456.351}{520.635}{zpl-Italic-lf-t1}{10.9090}{8.0339}{A}
\wordat{469.615}{520.635}{zpl-Italic-lf-t1}{10.9090}{15.4558}{put}
\glyphat{490.520}{520.635}{NewPXMI}{10.9091}{33} 
\glyphat{496.854}{518.999}{NewPXMI}{7.9701}{27} 
\glyphat{508.607}{520.635}{pxmiaX}{10.9091}{61} 
\wordat{79.370}{506.544}{zpl-Regular-lf-t1}{10.9090}{17.6509}{lcm}
\wordat{97.021}{504.544}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{101.006}{504.544}{pxsys}{7.9701}{20} 
\glyphat{106.976}{504.544}{NewPXMI}{7.9701}{61} 
\glyphat{111.806}{504.544}{pxsys}{7.9701}{20} 
\glyphat{117.775}{504.544}{NewPXMI}{7.9701}{29} 
\glyphat{124.709}{504.544}{NewPXMI}{7.9701}{150} 
\glyphat{128.351}{504.544}{NewPXMI}{7.9701}{27} 
\glyphat{133.102}{504.544}{pxsys}{7.9701}{185} 
\glyphat{136.019}{504.544}{NewPXMI}{7.9701}{61} 
\glyphat{140.849}{504.544}{pxsys}{7.9701}{186} 
\glyphat{143.606}{504.544}{pxmiaX}{7.9701}{60} 
\wordat{148.938}{504.544}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{155.237}{506.544}{pxsys}{10.9091}{106} 
\glyphat{158.619}{506.544}{NewPXMI}{10.9091}{27} 
\glyphat{165.121}{506.544}{pxsys}{10.9091}{185} 
\glyphat{169.113}{506.544}{NewPXMI}{10.9091}{61} 
\glyphat{175.724}{506.544}{pxsys}{10.9091}{186} 
\glyphat{179.499}{506.544}{pxsys}{10.9091}{106} 
\wordat{182.662}{506.544}{zpl-Italic-lf-t1}{10.9090}{2.6891}{,}
\wordat{188.072}{506.544}{zpl-Italic-lf-t1}{10.9090}{27.3212}{taking}
\wordat{218.115}{506.544}{zpl-Italic-lf-t1}{10.9090}{10.7564}{an}
\wordat{231.593}{506.544}{zpl-Italic-lf-t1}{10.9090}{26.5682}{empty}
\wordat{260.882}{506.544}{zpl-Italic-lf-t1}{10.9090}{19.5013}{least}
\wordat{283.105}{506.544}{zpl-Italic-lf-t1}{10.9090}{36.6469}{common}
\wordat{322.473}{506.544}{zpl-Italic-lf-t1}{10.9090}{36.4641}{multiple}
\wordat{361.659}{506.544}{zpl-Italic-lf-t1}{10.9090}{8.1426}{to}
\wordat{372.523}{506.544}{zpl-Italic-lf-t1}{10.9090}{9.1644}{be}
\wordat{384.406}{506.544}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{389.861}{506.544}{zpl-Italic-lf-t1}{10.9090}{2.6891}{.}
\wordat{396.487}{506.544}{zpl-Italic-lf-t1}{10.9090}{21.4482}{With}
\wordat{420.658}{506.544}{zpl-Regular-lf-t1}{10.9090}{16.2655}{rad}
\glyphat{439.182}{506.544}{NewPXMI}{10.9091}{34} 
\glyphat{453.156}{506.544}{pxmiaX}{10.9091}{61} 
\glyphat{463.490}{514.589}{txexs}{11.4873}{206} 
\glyphat{474.583}{504.013}{NewPXMI}{7.9701}{63} 
\glyphat{478.967}{504.013}{pxsys}{7.9701}{106} 
\glyphat{481.597}{504.013}{NewPXMI}{7.9701}{34} 
\glyphat{492.243}{506.544}{NewPXMI}{10.9091}{63} 
\wordat{500.965}{506.544}{zpl-Italic-lf-t1}{10.9090}{14.9406}{one}
\wordat{79.370}{492.453}{zpl-Italic-lf-t1}{10.9090}{14.5418}{has}
\wordat{200.016}{476.282}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{227.486}{483.668}{NewPXMI}{10.9091}{33} 
\glyphat{233.820}{482.031}{NewPXMI}{7.9701}{27} 
\wordat{218.226}{468.799}{zpl-Regular-lf-t1}{10.9090}{16.2655}{rad}
\glyphat{236.531}{468.799}{NewPXMI}{10.9091}{33} 
\glyphat{242.861}{467.162}{NewPXMI}{7.9701}{27} 
\glyphat{252.335}{476.282}{pxsys}{10.9091}{20} 
\glyphat{263.320}{476.282}{pxsys}{10.9091}{87} 
\glyphat{277.753}{476.282}{pxsys}{10.9091}{185} 
\glyphat{281.746}{476.282}{NewPXMI}{10.9091}{27} 
\glyphat{288.575}{476.282}{NewPXMI}{10.9091}{150} 
\glyphat{293.550}{476.282}{NewPXMI}{10.9091}{29} 
\glyphat{302.713}{476.282}{pxsys}{10.9091}{186} 
\glyphat{309.520}{476.282}{pxsys}{10.9091}{28} 
\glyphat{320.464}{474.565}{NewPXMI}{7.9701}{51} 
}
\layer{
\glyphat{328.216}{486.436}{pxsys}{10.9091}{112} 
\glyphat{336.507}{476.282}{NewPXMI}{10.9091}{29} 
\wordat{347.492}{476.282}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{362.689}{476.282}{pxsys}{10.9091}{185} 
\wordat{366.463}{476.282}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{372.136}{476.282}{NewPXMI}{10.9091}{23} 
\glyphat{379.238}{476.282}{NewPXMI}{10.9091}{29} 
\glyphat{388.402}{476.282}{pxsys}{10.9091}{186} 
\glyphat{392.351}{476.282}{NewPXMI}{10.9091}{149} 
\wordat{490.642}{476.282}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(3.10)}
\wordat{79.370}{451.335}{zpl-Italic-lf-t1}{10.9090}{6.7988}{If}
\glyphat{90.119}{451.335}{NewPXMI}{10.9091}{27} 
\glyphat{96.621}{451.335}{pxsys}{10.9091}{185} 
\glyphat{100.177}{451.335}{NewPXMI}{10.9091}{41} 
\glyphat{107.541}{451.335}{pxsys}{10.9091}{186} 
\glyphat{115.744}{451.335}{pxmiaX}{10.9091}{61} 
\glyphat{127.897}{451.335}{NewPXMI}{10.9091}{48} 
\wordat{133.073}{449.698}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{140.539}{451.335}{pxsys}{10.9091}{184} 
\glyphat{151.252}{451.335}{NewPXMI}{10.9091}{64} 
\glyphat{156.848}{451.335}{pxsys}{10.9091}{185} 
\glyphat{160.404}{451.335}{NewPXMI}{10.9091}{41} 
\glyphat{170.757}{451.335}{pxsys}{10.9091}{0} 
\wordat{181.034}{451.335}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{186.488}{451.335}{pxsys}{10.9091}{186} 
\wordat{193.997}{451.335}{zpl-Italic-lf-t1}{10.9090}{12.1955}{for}
\wordat{209.931}{451.335}{zpl-Italic-lf-t1}{10.9090}{35.4404}{coprime}
\wordat{249.099}{451.335}{zpl-Italic-lf-t1}{10.9090}{34.4501}{positive}
\wordat{287.288}{451.335}{zpl-Italic-lf-t1}{10.9090}{35.2624}{integers}
\glyphat{326.718}{451.335}{NewPXMI}{10.9091}{48} 
\wordat{331.889}{449.698}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{336.699}{451.335}{NewPXMI}{10.9091}{150} 
\glyphat{341.903}{451.335}{NewPXMI}{10.9091}{64} 
\wordat{351.228}{451.335}{zpl-Italic-lf-t1}{10.9090}{16.6909}{and}
\glyphat{372.088}{451.335}{NewPXMI}{10.9091}{48} 
\wordat{377.259}{449.698}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{384.724}{451.335}{pxsys}{10.9091}{184} 
\glyphat{395.437}{451.335}{NewPXMI}{10.9091}{64} 
\glyphat{401.033}{451.335}{pxsys}{10.9091}{185} 
\glyphat{405.026}{451.335}{NewPXMI}{10.9091}{29} 
\glyphat{417.179}{451.335}{pxsys}{10.9091}{0} 
\wordat{427.455}{451.335}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{432.909}{451.335}{pxsys}{10.9091}{186} 
\glyphat{441.113}{451.335}{pxsys}{10.9091}{20} 
\glyphat{453.713}{451.335}{NewPXMI}{10.9091}{45} 
\wordat{462.372}{451.335}{zpl-Italic-lf-t1}{10.9090}{2.7818}{,}
\wordat{469.137}{451.335}{zpl-Italic-lf-t1}{10.9090}{19.5061}{then}
\glyphat{492.599}{451.335}{NewPXMI}{10.9091}{33} 
\glyphat{498.933}{449.698}{NewPXMI}{7.9701}{27} 
\glyphat{508.607}{451.335}{pxmiaX}{10.9091}{61} 
\wordat{79.370}{437.243}{zpl-Regular-lf-t1}{10.9090}{17.6509}{lcm}
\wordat{97.021}{435.607}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{101.006}{435.607}{pxsys}{7.9701}{20} 
\glyphat{106.896}{435.607}{NewPXMI}{7.9701}{67} 
\glyphat{110.196}{435.607}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{115.862}{435.607}{NewPXMI}{7.9701}{29} 
\glyphat{123.055}{437.243}{pxsys}{10.9091}{185} 
\glyphat{127.266}{437.243}{NewPXMI}{10.9091}{48} 
\wordat{132.437}{435.607}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{139.345}{437.243}{pxsys}{10.9091}{184} 
\glyphat{149.501}{437.243}{NewPXMI}{10.9091}{64} 
\glyphat{155.207}{437.243}{NewPXMI}{10.9091}{67} 
\glyphat{159.494}{437.243}{pxsys}{10.9091}{186} 
\wordat{165.996}{437.243}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\wordat{206.544}{418.144}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{234.014}{425.529}{NewPXMI}{10.9091}{33} 
\glyphat{240.348}{423.893}{NewPXMI}{7.9701}{27} 
\wordat{224.754}{410.660}{zpl-Regular-lf-t1}{10.9090}{16.2655}{rad}
\glyphat{243.059}{410.660}{NewPXMI}{10.9091}{33} 
\glyphat{249.389}{409.024}{NewPXMI}{7.9701}{27} 
\glyphat{258.863}{418.144}{pxmiaX}{10.9091}{61} 
\glyphat{269.194}{418.144}{pxsys}{10.9091}{87} 
\glyphat{283.627}{418.144}{pxsys}{10.9091}{185} 
\glyphat{287.619}{418.144}{NewPXMI}{10.9091}{27} 
\glyphat{294.448}{418.144}{NewPXMI}{10.9091}{150} 
\glyphat{299.423}{418.144}{NewPXMI}{10.9091}{29} 
\glyphat{308.587}{418.144}{pxsys}{10.9091}{186} 
\glyphat{315.394}{418.144}{pxsys}{10.9091}{28} 
\glyphat{329.292}{428.297}{pxsys}{10.9091}{112} 
\glyphat{337.583}{418.144}{NewPXMI}{10.9091}{29} 
\wordat{348.568}{418.144}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{363.765}{418.144}{pxsys}{10.9091}{185} 
\wordat{367.539}{418.144}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{373.212}{418.144}{NewPXMI}{10.9091}{45} 
\glyphat{381.874}{418.144}{pxsys}{10.9091}{186} 
\glyphat{385.823}{418.144}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{384.230}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.963}{384.230}{zpl-Regular-lf-t1}{10.9090}{15.9458}{For}
\wordat{129.628}{384.230}{zpl-Regular-lf-t1}{10.9090}{21.7197}{each}
\glyphat{154.389}{384.230}{NewPXMI}{10.9091}{63} 
\wordat{163.107}{384.230}{zpl-Regular-lf-t1}{10.9090}{22.1855}{with}
\glyphat{188.120}{384.230}{NewPXMI}{10.9091}{69} 
\glyphat{194.141}{382.593}{NewPXMI}{7.9701}{63} 
\glyphat{199.023}{384.230}{pxsys}{10.9091}{185} 
\glyphat{203.016}{384.230}{NewPXMI}{10.9091}{33} 
\glyphat{209.350}{382.593}{NewPXMI}{7.9701}{27} 
\glyphat{214.598}{384.230}{pxsys}{10.9091}{186} 
\glyphat{221.405}{384.230}{pxsys}{10.9091}{21} 
\wordat{232.391}{384.230}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{237.840}{384.230}{zpl-Regular-lf-t1}{10.9090}{2.7082}{,}
}
\layer{
\wordat{243.267}{384.230}{zpl-Regular-lf-t1}{10.9090}{20.0514}{take}
\wordat{266.038}{384.230}{zpl-Regular-lf-t1}{10.9090}{17.0290}{just}
\wordat{285.786}{384.230}{zpl-Regular-lf-t1}{10.9090}{17.4082}{one}
\wordat{305.913}{384.230}{zpl-Regular-lf-t1}{10.9090}{26.8543}{index}
\wordat{335.475}{384.230}{zpl-Regular-lf-t1}{10.9090}{8.9478}{at}
\wordat{347.142}{384.230}{zpl-Regular-lf-t1}{10.9090}{29.6059}{which}
\wordat{379.467}{384.230}{zpl-Regular-lf-t1}{10.9090}{17.7440}{this}
\wordat{399.930}{384.230}{zpl-Regular-lf-t1}{10.9090}{45.2158}{valuation}
\wordat{447.865}{384.230}{zpl-Regular-lf-t1}{10.9090}{7.7454}{is}
\wordat{458.329}{384.230}{zpl-Regular-lf-t1}{10.9090}{41.8685}{attained.}
\wordat{504.130}{384.230}{zpl-Regular-lf-t1}{10.9090}{11.7752}{Its}
\wordat{79.370}{370.138}{zpl-Regular-lf-t1}{10.9090}{61.0331}{contribution}
\wordat{143.641}{370.138}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\glyphat{154.826}{370.138}{pxsys}{10.9091}{185} 
\glyphat{158.710}{370.138}{NewPXMI}{10.9091}{69} 
\glyphat{164.731}{368.502}{NewPXMI}{7.9701}{63} 
\glyphat{169.613}{370.138}{pxsys}{10.9091}{185} 
\glyphat{173.606}{370.138}{NewPXMI}{10.9091}{33} 
\glyphat{179.939}{368.502}{NewPXMI}{7.9701}{27} 
\glyphat{185.188}{370.138}{pxsys}{10.9091}{186} 
\glyphat{191.668}{370.138}{pxsys}{10.9091}{0} 
\wordat{201.672}{370.138}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{207.126}{370.138}{pxsys}{10.9091}{186} 
\wordat{212.723}{370.138}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{230.057}{370.138}{NewPXMI}{10.9091}{63} 
\wordat{236.060}{370.138}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{244.294}{370.138}{zpl-Regular-lf-t1}{10.9090}{21.2531}{This}
\wordat{268.785}{370.138}{zpl-Regular-lf-t1}{10.9090}{32.7809}{proves}
\wordat{304.804}{370.138}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{308.437}{370.138}{zpl-Regular-lf-t1}{10.9090}{19.0909}{3.10}
\wordat{327.528}{370.138}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{331.160}{370.138}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{339.394}{370.138}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{352.858}{370.138}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{371.686}{370.138}{zpl-Regular-lf-t1}{10.9090}{28.2410}{linear}
\wordat{403.165}{370.138}{zpl-Regular-lf-t1}{10.9090}{20.5521}{case}
\wordat{426.955}{370.138}{zpl-Regular-lf-t1}{10.9090}{34.1941}{primes}
\wordat{464.376}{370.138}{zpl-Regular-lf-t1}{10.9090}{42.2614}{dividing}
\glyphat{510.309}{370.138}{NewPXMI}{10.9091}{64} 
\wordat{79.370}{356.047}{zpl-Regular-lf-t1}{10.9090}{12.6723}{do}
\wordat{94.770}{356.047}{zpl-Regular-lf-t1}{10.9090}{15.7610}{not}
\wordat{113.269}{356.047}{zpl-Regular-lf-t1}{10.9090}{26.6370}{occur}
\wordat{142.633}{356.047}{zpl-Regular-lf-t1}{10.9090}{18.5430}{and}
\wordat{163.903}{356.047}{zpl-Regular-lf-t1}{10.9090}{21.9602}{each}
\wordat{188.602}{356.047}{zpl-Regular-lf-t1}{10.9090}{25.4980}{other}
\wordat{216.827}{356.047}{zpl-Regular-lf-t1}{10.9090}{29.0138}{prime}
\wordat{248.579}{356.047}{zpl-Regular-lf-t1}{10.9090}{16.4948}{has}
\wordat{267.801}{356.047}{zpl-Regular-lf-t1}{10.9090}{5.4764}{a}
\wordat{276.004}{356.047}{zpl-Regular-lf-t1}{10.9090}{28.7290}{single}
\wordat{307.472}{356.047}{zpl-Regular-lf-t1}{10.9090}{19.6930}{root}
\wordat{329.892}{356.047}{zpl-Regular-lf-t1}{10.9090}{22.8145}{class}
\wordat{355.434}{356.047}{zpl-Regular-lf-t1}{10.9090}{38.1155}{modulo}
\glyphat{396.611}{356.047}{NewPXMI}{10.9091}{63} 
\wordat{402.611}{360.007}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{407.095}{356.047}{zpl-Regular-lf-t1}{10.9090}{2.7382}{,}
\wordat{412.560}{356.047}{zpl-Regular-lf-t1}{10.9090}{10.6241}{so}
\wordat{425.923}{356.047}{zpl-Regular-lf-t1}{10.9090}{17.9406}{this}
\wordat{446.591}{356.047}{zpl-Regular-lf-t1}{10.9090}{30.5143}{choice}
\wordat{479.832}{356.047}{zpl-Regular-lf-t1}{10.9090}{36.4945}{already}
\wordat{79.370}{341.956}{zpl-Regular-lf-t1}{10.9090}{52.0037}{maximizes}
\wordat{134.101}{341.956}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{152.123}{341.956}{zpl-Regular-lf-t1}{10.9090}{23.5637}{sum.}
\wordat{179.625}{341.956}{zpl-Regular-lf-t1}{10.9090}{25.3200}{Since}
\glyphat{207.890}{341.956}{NewPXMI}{10.9091}{29} 
\glyphat{220.086}{341.956}{pxsys}{10.9091}{20} 
\glyphat{231.290}{341.956}{NewPXMI}{10.9091}{45} 
\wordat{242.679}{341.956}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{263.876}{341.956}{zpl-Regular-lf-t1}{10.9090}{9.9055}{ht}
\glyphat{273.781}{341.956}{pxsys}{10.9091}{185} 
\glyphat{277.774}{341.956}{NewPXMI}{10.9091}{27} 
\glyphat{284.276}{341.956}{pxsys}{10.9091}{186} 
\glyphat{291.072}{341.956}{pxsys}{10.9091}{20} 
\glyphat{302.276}{341.956}{NewPXMI}{10.9091}{45} 
\wordat{310.937}{341.956}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{316.392}{341.956}{zpl-Regular-lf-t1}{10.9090}{17.5309}{one}
\wordat{336.650}{341.956}{zpl-Regular-lf-t1}{10.9090}{16.6473}{can}
\wordat{356.025}{341.956}{zpl-Regular-lf-t1}{10.9090}{20.1927}{take}
\glyphat{379.163}{341.956}{NewPXMI}{10.9091}{23} 
\glyphat{389.079}{341.956}{pxmiaX}{10.9091}{61} 
\glyphat{399.628}{341.956}{NewPXMI}{10.9091}{45} 
\wordat{408.290}{341.956}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(508.602,341.956){\scalebox{0.9998}{$\square$}}
\wordat{92.387}{318.899}{zpl-Regular-lf-t1}{10.9090}{23.5491}{Even}
\wordat{118.671}{318.899}{zpl-Regular-lf-t1}{10.9090}{6.6916}{if}
\glyphat{128.099}{318.899}{pxsys}{10.9091}{185} 
\glyphat{132.310}{318.899}{NewPXMI}{10.9091}{48} 
\wordat{137.481}{317.263}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{142.292}{318.899}{NewPXMI}{10.9091}{150} 
\glyphat{147.496}{318.899}{NewPXMI}{10.9091}{64} 
\glyphat{153.092}{318.899}{pxsys}{10.9091}{186} 
\glyphat{160.128}{318.899}{NewPXMI_gnu}{10.9091}{55} 
\wordat{170.710}{318.899}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{176.164}{318.899}{zpl-Regular-lf-t1}{10.9090}{2.6809}{,}
\wordat{181.579}{318.899}{zpl-Regular-lf-t1}{10.9090}{15.0346}{the}
\wordat{199.349}{318.899}{zpl-Regular-lf-t1}{10.9090}{24.5143}{same}
\wordat{226.597}{318.899}{zpl-Regular-lf-t1}{10.9090}{39.6024}{estimate}
\wordat{268.934}{318.899}{zpl-Regular-lf-t1}{10.9090}{26.3158}{holds}
\wordat{297.985}{318.899}{zpl-Regular-lf-t1}{10.9090}{13.5011}{for}
\wordat{314.220}{318.899}{zpl-Regular-lf-t1}{10.9090}{15.0345}{the}
\wordat{331.989}{318.899}{zpl-Regular-lf-t1}{10.9090}{20.4821}{sum}
}
\layer{
\wordat{355.206}{318.899}{zpl-Regular-lf-t1}{10.9090}{44.5567}{restricted}
\wordat{402.497}{318.899}{zpl-Regular-lf-t1}{10.9090}{9.2438}{to}
\glyphat{414.798}{318.899}{NewPXMI}{10.9091}{63} 
\put(423.837,318.899){\scalebox{0.9998}{$\nmid$}}
\glyphat{432.095}{318.899}{NewPXMI}{10.9091}{64} 
\wordat{437.689}{318.899}{zpl-Regular-lf-t1}{10.9090}{2.6809}{,}
\wordat{443.104}{318.899}{zpl-Regular-lf-t1}{10.9090}{11.5708}{by}
\wordat{457.410}{318.899}{zpl-Regular-lf-t1}{10.9090}{40.7284}{dividing}
\wordat{500.873}{318.899}{zpl-Regular-lf-t1}{10.9090}{15.0345}{the}
\wordat{79.043}{304.808}{zpl-Regular-lf-t1}{10.9090}{54.1067}{polynomial}
\wordat{135.780}{304.808}{zpl-Regular-lf-t1}{10.9090}{11.5355}{by}
\wordat{149.945}{304.808}{zpl-Regular-lf-t1}{10.9090}{11.1292}{its}
\wordat{163.704}{304.808}{zpl-Regular-lf-t1}{10.9090}{37.7924}{content.}
\wordat{205.399}{304.808}{zpl-Regular-lf-t1}{10.9090}{8.3175}{A}
\wordat{216.346}{304.808}{zpl-Regular-lf-t1}{10.9090}{39.4281}{separate}
\wordat{258.405}{304.808}{zpl-Regular-lf-t1}{10.9090}{29.7849}{choice}
\wordat{290.819}{304.808}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{302.847}{304.808}{zpl-Regular-lf-t1}{10.9090}{31.1212}{matrix}
\wordat{336.598}{304.808}{zpl-Regular-lf-t1}{10.9090}{13.4599}{for}
\wordat{352.688}{304.808}{zpl-Regular-lf-t1}{10.9090}{17.5117}{this}
\wordat{372.829}{304.808}{zpl-Regular-lf-t1}{10.9090}{56.1701}{progression}
\wordat{431.630}{304.808}{zpl-Regular-lf-t1}{10.9090}{24.3112}{gives}
\wordat{458.571}{304.808}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{476.189}{304.808}{zpl-Regular-lf-t1}{10.9090}{39.7167}{constant}
\wordat{79.097}{290.717}{zpl-Regular-lf-t1}{10.9090}{16.3637}{128}
\wordat{98.188}{290.717}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{110.439}{290.717}{zpl-Regular-lf-t1}{10.9090}{43.3855}{Theorem}
\wordat{156.552}{290.717}{zpl-Regular-lf-t1}{10.9090}{13.6364}{4.1}
\wordat{170.188}{290.717}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{267.659}{zpl-Bold-lf-t1}{10.9090}{41.8870}{Example}
\wordat{123.876}{267.659}{zpl-Bold-lf-t1}{10.9090}{13.3636}{3.3}
\wordat{139.849}{267.659}{zpl-Regular-lf-t1}{10.9090}{51.9685}{(Sharpness}
\wordat{194.426}{267.659}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{206.378}{267.659}{zpl-Regular-lf-t1}{10.9090}{40.7858}{families)}
\wordat{247.164}{267.659}{zpl-Bold-lf-t1}{10.9090}{2.6727}{.}
\wordat{254.712}{267.659}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\wordat{273.057}{267.659}{zpl-Regular-lf-t1}{10.9090}{11.5676}{an}
\wordat{287.233}{267.659}{zpl-Regular-lf-t1}{10.9090}{18.9016}{odd}
\wordat{308.754}{267.659}{zpl-Regular-lf-t1}{10.9090}{28.3202}{prime}
\glyphat{339.358}{267.659}{NewPXMI}{10.9091}{18} 
\wordat{347.198}{267.659}{zpl-Regular-lf-t1}{10.9090}{19.7889}{take}
\glyphat{369.816}{267.659}{NewPXMI}{10.9091}{27} 
\glyphat{375.642}{266.023}{NewPXMI}{7.9701}{18} 
\glyphat{379.958}{267.659}{pxsys}{10.9091}{185} 
\glyphat{383.514}{267.659}{NewPXMI}{10.9091}{41} 
\glyphat{390.878}{267.659}{pxsys}{10.9091}{186} 
\glyphat{397.685}{267.659}{pxmiaX}{10.9091}{61} 
\glyphat{407.798}{267.659}{NewPXMI}{10.9091}{41} 
\wordat{415.157}{271.619}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{421.812}{267.659}{pxsys}{10.9091}{184} 
\glyphat{430.954}{267.659}{NewPXMI}{10.9091}{18} 
\wordat{436.181}{271.619}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{440.664}{267.659}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\glyphat{446.191}{267.659}{NewPXMI}{10.9091}{29} 
\glyphat{458.387}{267.659}{pxmiaX}{10.9091}{61} 
\glyphat{468.391}{267.659}{NewPXMI}{10.9091}{18} 
\wordat{473.612}{271.619}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{480.267}{267.659}{pxsys}{10.9091}{0} 
\wordat{489.736}{267.659}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{497.806}{267.659}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{79.588}{253.568}{NewPXMI}{10.9091}{23} 
\glyphat{89.504}{253.568}{pxmiaX}{10.9091}{61} 
\glyphat{99.508}{253.568}{NewPXMI}{10.9091}{18} 
\wordat{104.729}{257.528}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{109.212}{253.568}{zpl-Regular-lf-t1}{10.9090}{2.7491}{.}
\wordat{115.898}{253.568}{zpl-Regular-lf-t1}{10.9090}{18.4079}{The}
\wordat{137.022}{253.568}{zpl-Regular-lf-t1}{10.9090}{55.6746}{polynomial}
\wordat{195.413}{253.568}{zpl-Regular-lf-t1}{10.9090}{7.8624}{is}
\wordat{206.002}{253.568}{zpl-Regular-lf-t1}{10.9090}{44.8872}{primitive}
\wordat{253.616}{253.568}{zpl-Regular-lf-t1}{10.9090}{18.6169}{and}
\wordat{274.949}{253.568}{zpl-Regular-lf-t1}{10.9090}{49.0109}{separable,}
\wordat{326.687}{253.568}{zpl-Regular-lf-t1}{10.9090}{18.6169}{and}
\glyphat{348.241}{253.568}{NewPXMI}{10.9091}{27} 
\glyphat{354.067}{251.932}{NewPXMI}{7.9701}{18} 
\glyphat{358.383}{253.568}{pxsys}{10.9091}{185} 
\wordat{362.158}{253.568}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{367.612}{253.568}{pxsys}{10.9091}{186} 
\wordat{374.109}{253.568}{zpl-Regular-lf-t1}{10.9090}{18.6169}{and}
\glyphat{395.665}{253.568}{NewPXMI}{10.9091}{27} 
\glyphat{401.492}{251.932}{NewPXMI}{7.9701}{18} 
\glyphat{405.807}{253.568}{pxsys}{10.9091}{185} 
\wordat{409.582}{253.568}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{415.036}{253.568}{pxsys}{10.9091}{186} 
\wordat{421.533}{253.568}{zpl-Regular-lf-t1}{10.9090}{15.1090}{are}
\wordat{439.358}{253.568}{zpl-Regular-lf-t1}{10.9090}{42.7649}{coprime.}
\wordat{486.060}{253.568}{zpl-Regular-lf-t1}{10.9090}{11.7111}{At}
\wordat{500.487}{253.568}{zpl-Regular-lf-t1}{10.9090}{15.4169}{the}
\wordat{79.370}{239.477}{zpl-Regular-lf-t1}{10.9090}{18.5158}{bad}
\wordat{100.612}{239.477}{zpl-Regular-lf-t1}{10.9090}{29.4762}{prime}
\glyphat{132.484}{239.477}{NewPXMI}{10.9091}{18} 
\wordat{140.434}{239.477}{zpl-Regular-lf-t1}{10.9090}{29.4650}{alone,}
\wordat{172.625}{239.477}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{190.952}{239.477}{zpl-Regular-lf-t1}{10.9090}{34.7394}{indices}
\glyphat{228.083}{239.477}{NewPXMI}{10.9091}{18} 
\glyphat{233.636}{239.477}{NewPXMI}{10.9091}{150} 
\wordat{238.403}{239.477}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{243.530}{239.477}{NewPXMI}{10.9091}{18} 
\glyphat{249.083}{239.477}{NewPXMI}{10.9091}{150} 
\glyphat{254.014}{239.477}{NewPXMI}{10.9091}{149} 
\glyphat{258.923}{239.477}{NewPXMI}{10.9091}{149} 
}
\layer{
\glyphat{263.832}{239.477}{NewPXMI}{10.9091}{149} 
\glyphat{268.883}{239.477}{NewPXMI}{10.9091}{150} 
\glyphat{273.650}{239.477}{pxsys}{10.9091}{185} 
\glyphat{277.098}{239.477}{NewPXMI}{10.9091}{18} 
\glyphat{284.745}{239.477}{pxsys}{10.9091}{0} 
\wordat{294.454}{239.477}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{299.908}{239.477}{pxsys}{10.9091}{186} 
\glyphat{303.356}{239.477}{NewPXMI}{10.9091}{18} 
\wordat{311.311}{239.477}{zpl-Regular-lf-t1}{10.9090}{15.2888}{are}
\wordat{329.326}{239.477}{zpl-Regular-lf-t1}{10.9090}{36.4975}{distinct}
\wordat{368.550}{239.477}{zpl-Regular-lf-t1}{10.9090}{38.7229}{modulo}
\glyphat{409.670}{239.477}{NewPXMI}{10.9091}{18} 
\wordat{414.896}{243.437}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{422.104}{239.477}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{443.669}{239.477}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{458.435}{239.477}{zpl-Regular-lf-t1}{10.9090}{23.2226}{their}
\wordat{484.383}{239.477}{zpl-Regular-lf-t1}{10.9090}{31.5236}{values}
\wordat{79.370}{225.386}{zpl-Regular-lf-t1}{10.9090}{14.9891}{are}
\wordat{97.086}{225.386}{zpl-Regular-lf-t1}{10.9090}{41.4109}{divisible}
\wordat{141.225}{225.386}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\glyphat{155.396}{225.386}{NewPXMI}{10.9091}{18} 
\wordat{160.621}{229.346}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{165.104}{225.386}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{171.769}{225.386}{zpl-Regular-lf-t1}{10.9090}{30.7200}{Hence}
\glyphat{200.079}{198.925}{pxsys}{10.9091}{87} 
\glyphat{214.512}{198.925}{pxsys}{10.9091}{185} 
\glyphat{218.504}{198.925}{NewPXMI}{10.9091}{27} 
\glyphat{224.330}{197.288}{NewPXMI}{7.9701}{18} 
\glyphat{228.973}{198.925}{NewPXMI}{10.9091}{150} 
\glyphat{233.958}{198.925}{NewPXMI}{10.9091}{29} 
\glyphat{243.122}{198.925}{pxsys}{10.9091}{186} 
\glyphat{249.918}{198.925}{pxsys}{10.9091}{21} 
\glyphat{260.904}{198.925}{pxsys}{10.9091}{185} 
\glyphat{264.351}{198.925}{NewPXMI}{10.9091}{18} 
\glyphat{271.999}{198.925}{pxsys}{10.9091}{0} 
\wordat{281.729}{198.925}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{287.184}{198.925}{pxsys}{10.9091}{186} 
\wordat{292.769}{198.925}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{309.460}{198.925}{NewPXMI}{10.9091}{18} 
\glyphat{317.719}{198.925}{pxsys}{10.9091}{16} 
\glyphat{328.153}{209.078}{pxsys}{10.9091}{112} 
\glyphat{336.444}{198.925}{NewPXMI}{10.9091}{29} 
\wordat{347.429}{198.925}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{362.626}{198.925}{pxsys}{10.9091}{185} 
\wordat{366.400}{198.925}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{372.073}{198.925}{NewPXMI}{10.9091}{23} 
\glyphat{379.175}{198.925}{NewPXMI}{10.9091}{29} 
\glyphat{388.339}{198.925}{pxsys}{10.9091}{186} 
\glyphat{392.288}{198.925}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{173.875}{zpl-Regular-lf-t1}{10.9090}{20.4197}{This}
\wordat{102.135}{173.875}{zpl-Regular-lf-t1}{10.9090}{31.4741}{proves}
\wordat{136.293}{173.875}{zpl-Regular-lf-t1}{10.9090}{47.3180}{sharpness}
\wordat{186.294}{173.875}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{198.375}{173.875}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{216.057}{173.875}{zpl-Regular-lf-t1}{10.9090}{25.7651}{order}
\wordat{244.506}{173.875}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{256.526}{173.875}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{260.159}{173.875}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.2}
\wordat{273.795}{173.875}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{280.111}{173.875}{zpl-Regular-lf-t1}{10.9090}{13.4599}{for}
\wordat{296.254}{173.875}{zpl-Regular-lf-t1}{10.9090}{36.6591}{varying}
\wordat{335.608}{173.875}{zpl-Regular-lf-t1}{10.9090}{52.5031}{coefficients}
\wordat{390.805}{173.875}{zpl-Regular-lf-t1}{10.9090}{21.8950}{with}
\glyphat{415.600}{173.875}{NewPXMI}{10.9091}{23} 
\glyphat{425.516}{173.875}{pxsys}{10.9091}{16} 
\glyphat{436.175}{173.875}{NewPXMI}{10.9091}{29} 
\wordat{448.017}{173.875}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{468.800}{173.875}{zpl-Regular-lf-t1}{10.9090}{11.5676}{all}
\wordat{483.051}{173.875}{zpl-Regular-lf-t1}{10.9090}{32.8532}{primes}
\wordat{79.370}{159.784}{zpl-Regular-lf-t1}{10.9090}{39.9820}{allowed.}
\wordat{123.290}{159.784}{zpl-Regular-lf-t1}{10.9090}{7.0953}{It}
\wordat{133.104}{159.784}{zpl-Regular-lf-t1}{10.9090}{28.4883}{leaves}
\wordat{164.310}{159.784}{zpl-Regular-lf-t1}{10.9090}{23.6296}{open}
\wordat{190.669}{159.784}{zpl-Regular-lf-t1}{10.9090}{15.0040}{the}
\wordat{208.391}{159.784}{zpl-Regular-lf-t1}{10.9090}{36.5788}{optimal}
\wordat{247.688}{159.784}{zpl-Regular-lf-t1}{10.9090}{30.3397}{orders}
\wordat{280.757}{159.784}{zpl-Regular-lf-t1}{10.9090}{13.4629}{for}
\wordat{296.949}{159.784}{zpl-Regular-lf-t1}{10.9090}{5.3509}{a}
\wordat{305.018}{159.784}{zpl-Regular-lf-t1}{10.9090}{23.3942}{fixed}
\wordat{331.131}{159.784}{zpl-Regular-lf-t1}{10.9090}{56.8481}{polynomial,}
\wordat{390.697}{159.784}{zpl-Regular-lf-t1}{10.9090}{13.4736}{for}
\wordat{406.889}{159.784}{zpl-Regular-lf-t1}{10.9090}{24.1754}{good}
\wordat{433.793}{159.784}{zpl-Regular-lf-t1}{10.9090}{32.8867}{primes}
\wordat{469.398}{159.784}{zpl-Regular-lf-t1}{10.9090}{25.6630}{alone}
\wordat{497.790}{159.784}{zpl-Regular-lf-t1}{10.9090}{18.1182}{and}
\wordat{79.370}{145.693}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{95.832}{145.693}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{113.854}{145.693}{zpl-Regular-lf-t1}{10.9090}{24.1091}{error}
\wordat{140.690}{145.693}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{152.941}{145.693}{zpl-Regular-lf-t1}{10.9090}{50.6946}{squarefree}
\wordat{206.363}{145.693}{zpl-Regular-lf-t1}{10.9090}{45.6000}{counting.}
\wordat{92.387}{122.635}{zpl-Regular-lf-t1}{10.9090}{51.5195}{Primitivity}
\wordat{146.547}{122.635}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{156.821}{122.635}{zpl-Regular-lf-t1}{10.9090}{40.5827}{essential}
\wordat{200.045}{122.635}{zpl-Regular-lf-t1}{10.9090}{13.4492}{for}
\wordat{216.135}{122.635}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{219.768}{122.635}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.2}
\wordat{233.404}{122.635}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{237.037}{122.635}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{243.623}{122.635}{zpl-Regular-lf-t1}{10.9090}{23.3917}{With}
}
\layer{
\glyphat{269.872}{122.635}{NewPXMI}{10.9091}{27} 
\glyphat{276.374}{122.635}{pxsys}{10.9091}{185} 
\glyphat{279.930}{122.635}{NewPXMI}{10.9091}{41} 
\glyphat{287.294}{122.635}{pxsys}{10.9091}{186} 
\glyphat{294.101}{122.635}{pxmiaX}{10.9091}{61} 
\glyphat{304.759}{122.635}{NewPXMI}{10.9091}{63} 
\wordat{310.754}{126.595}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{315.238}{122.635}{pxsys}{10.9091}{185} 
\glyphat{318.794}{122.635}{NewPXMI}{10.9091}{41} 
\glyphat{328.383}{122.635}{pxsys}{10.9091}{184} 
\wordat{337.896}{122.635}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{343.351}{122.635}{pxsys}{10.9091}{186} 
\wordat{349.766}{122.635}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{370.721}{122.635}{NewPXMI}{10.9091}{23} 
\glyphat{380.637}{122.635}{pxmiaX}{10.9091}{61} 
\glyphat{391.186}{122.635}{NewPXMI}{10.9091}{29} 
\glyphat{403.372}{122.635}{pxmiaX}{10.9091}{61} 
\glyphat{414.030}{122.635}{NewPXMI}{10.9091}{63} 
\wordat{420.031}{126.595}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{427.150}{122.635}{zpl-Regular-lf-t1}{10.9090}{17.1803}{one}
\wordat{446.971}{122.635}{zpl-Regular-lf-t1}{10.9090}{20.2914}{may}
\wordat{469.892}{122.635}{zpl-Regular-lf-t1}{10.9090}{19.7889}{take}
\wordat{492.322}{122.635}{zpl-Regular-lf-t1}{10.9090}{11.5676}{all}
\glyphat{506.742}{122.635}{NewPXMI}{10.9091}{29} 
\wordat{79.370}{108.544}{zpl-Regular-lf-t1}{10.9090}{33.5473}{indices}
\wordat{115.636}{108.544}{zpl-Regular-lf-t1}{10.9090}{13.5285}{for}
\wordat{131.883}{108.544}{zpl-Regular-lf-t1}{10.9090}{15.0651}{the}
\wordat{149.667}{108.544}{zpl-Regular-lf-t1}{10.9090}{28.4647}{prime}
\glyphat{181.184}{108.544}{NewPXMI}{10.9091}{63} 
\wordat{187.184}{108.544}{zpl-Regular-lf-t1}{10.9090}{2.6864}{,}
\wordat{192.589}{108.544}{zpl-Regular-lf-t1}{10.9090}{30.5278}{giving}
\wordat{225.835}{108.544}{zpl-Regular-lf-t1}{10.9090}{5.3727}{a}
\wordat{233.937}{108.544}{zpl-Regular-lf-t1}{10.9090}{58.9388}{contribution}
\wordat{295.595}{108.544}{zpl-Regular-lf-t1}{10.9090}{8.8758}{at}
\wordat{307.189}{108.544}{zpl-Regular-lf-t1}{10.9090}{21.5446}{least}
\glyphat{331.668}{108.544}{NewPXMI}{10.9091}{29} 
\wordat{342.653}{108.544}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{359.988}{108.544}{NewPXMI}{10.9091}{63} 
\wordat{365.992}{108.544}{zpl-Regular-lf-t1}{10.9090}{2.6864}{.}
\wordat{372.611}{108.544}{zpl-Regular-lf-t1}{10.9090}{20.5238}{This}
\wordat{395.854}{108.544}{zpl-Regular-lf-t1}{10.9090}{18.9228}{also}
\wordat{417.506}{108.544}{zpl-Regular-lf-t1}{10.9090}{23.6615}{rules}
\wordat{443.886}{108.544}{zpl-Regular-lf-t1}{10.9090}{15.8496}{out}
\wordat{462.454}{108.544}{zpl-Regular-lf-t1}{10.9090}{15.0651}{the}
\wordat{480.238}{108.544}{zpl-Regular-lf-t1}{10.9090}{35.6642}{bounds}
\wordat{79.010}{94.453}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{82.643}{94.453}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.3}
\wordat{96.279}{94.453}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{102.639}{94.453}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{123.835}{94.453}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{127.468}{94.453}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.4}
\wordat{141.105}{94.453}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{147.465}{94.453}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{163.926}{94.453}{zpl-Regular-lf-t1}{10.9090}{42.6655}{arbitrary}
\wordat{209.319}{94.453}{zpl-Regular-lf-t1}{10.9090}{38.5637}{content.}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(362.529,689.991){\rule{9.382bp}{0.638bp}}
\put(201.330,638.150){\rule{9.382bp}{0.638bp}}
\put(299.256,638.150){\rule{9.382bp}{0.638bp}}
\put(374.350,638.150){\rule{9.382bp}{0.638bp}}
\put(99.006,587.454){\rule{9.382bp}{0.638bp}}
\put(218.226,478.917){\rule{29.884bp}{0.644bp}}
\put(336.289,486.436){\rule{9.382bp}{0.638bp}}
\put(224.754,420.778){\rule{29.884bp}{0.644bp}}
\put(337.365,428.297){\rule{9.382bp}{0.638bp}}
\put(336.226,209.078){\rule{9.382bp}{0.638bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(322.110,748.197){\hyperlink{sheet8}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(97.465,651.424){\hyperlink{sheet8}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(251.773,651.424){\hyperlink{sheet9}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(140.622,588.580){\hyperlink{sheet1}{\linkarea{\rule{15.628bp}{12.334bp}}}}
\put(279.843,588.580){\hyperlink{sheet8}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(258.194,574.489){\hyperlink{sheet8}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(309.302,574.489){\hyperlink{sheet8}{\linkarea{\rule{15.628bp}{12.334bp}}}}
\put(310.413,560.398){\hyperlink{sheet8}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(455.360,516.562){\hyperlink{sheet1}{\linkarea{\rule{10.026bp}{13.044bp}}}}
\put(307.440,366.775){\hyperlink{sheet10}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(155.556,289.486){\hyperlink{sheet11}{\linkarea{\rule{15.628bp}{10.202bp}}}}
\put(259.162,170.511){\hyperlink{sheet1}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(218.772,119.272){\hyperlink{sheet1}{\linkarea{\rule{15.628bp}{12.334bp}}}}
\put(81.647,91.089){\hyperlink{sheet8}{\linkarea{\rule{15.628bp}{12.335bp}}}}
\put(126.472,91.089){\hyperlink{sheet8}{\linkarea{\rule{15.629bp}{12.335bp}}}}
}}
\finishsheet
\startsheet{11}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{11}
\wordat{79.370}{751.561}{zpl-Bold-lf-t1}{10.9090}{16.3636}{3.3.}
\wordat{101.188}{751.561}{zpl-Bold-lf-t1}{10.9090}{24.6764}{Pairs}
\wordat{128.592}{751.561}{zpl-Bold-lf-t1}{10.9090}{18.7855}{and}
\wordat{150.105}{751.561}{zpl-Bold-lf-t1}{10.9090}{46.0473}{positions}
\wordat{79.032}{733.485}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{100.608}{733.485}{zpl-Regular-lf-t1}{10.9090}{48.6151}{difference}
\wordat{152.171}{733.485}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{155.804}{733.485}{zpl-Regular-lf-t1}{10.9090}{19.0909}{3.10}
\wordat{174.895}{733.485}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{181.480}{733.485}{zpl-Regular-lf-t1}{10.9090}{16.9802}{can}
\wordat{201.409}{733.485}{zpl-Regular-lf-t1}{10.9090}{19.5952}{also}
\wordat{223.964}{733.485}{zpl-Regular-lf-t1}{10.9090}{11.4834}{be}
\wordat{238.396}{733.485}{zpl-Regular-lf-t1}{10.9090}{23.5565}{used}
\wordat{264.901}{733.485}{zpl-Regular-lf-t1}{10.9090}{9.6028}{to}
\wordat{277.453}{733.485}{zpl-Regular-lf-t1}{10.9090}{37.8772}{transfer}
\wordat{318.290}{733.485}{zpl-Regular-lf-t1}{10.9090}{36.9314}{bounds}
\wordat{358.170}{733.485}{zpl-Regular-lf-t1}{10.9090}{41.0930}{between}
\wordat{402.212}{733.485}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{420.761}{733.485}{zpl-Regular-lf-t1}{10.9090}{48.6262}{logarithm}
\wordat{472.347}{733.485}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{485.077}{733.485}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{493.589}{733.485}{zpl-Regular-lf-t1}{10.9090}{22.3213}{least}
\wordat{79.370}{719.394}{zpl-Regular-lf-t1}{10.9090}{42.2438}{common}
\wordat{124.344}{719.394}{zpl-Regular-lf-t1}{10.9090}{40.9495}{multiple}
\wordat{168.012}{719.394}{zpl-Regular-lf-t1}{10.9090}{18.4137}{and}
\wordat{189.156}{719.394}{zpl-Regular-lf-t1}{10.9090}{19.0228}{that}
\wordat{210.909}{719.394}{zpl-Regular-lf-t1}{10.9090}{9.5603}{of}
\wordat{223.188}{719.394}{zpl-Regular-lf-t1}{10.9090}{11.3223}{its}
\wordat{237.241}{719.394}{zpl-Regular-lf-t1}{10.9090}{35.5331}{radical.}
\wordat{276.711}{719.394}{zpl-Regular-lf-t1}{10.9090}{16.0100}{For}
\wordat{295.440}{719.394}{zpl-Regular-lf-t1}{10.9090}{24.5915}{work}
\wordat{322.762}{719.394}{zpl-Regular-lf-t1}{10.9090}{12.2686}{on}
\wordat{337.749}{719.394}{zpl-Regular-lf-t1}{10.9090}{26.9734}{lower}
\wordat{367.453}{719.394}{zpl-Regular-lf-t1}{10.9090}{36.0987}{bounds}
\wordat{406.270}{719.394}{zpl-Regular-lf-t1}{10.9090}{13.6934}{for}
\wordat{422.694}{719.394}{zpl-Regular-lf-t1}{10.9090}{25.0700}{these}
\wordat{450.494}{719.394}{zpl-Regular-lf-t1}{10.9090}{47.6602}{quantities}
\wordat{500.873}{719.394}{zpl-Regular-lf-t1}{10.9090}{15.0312}{see}
\wordat{79.370}{705.303}{zpl-Regular-lf-t1}{10.9090}{3.6327}{[}
\wordat{83.003}{705.303}{zpl-Regular-lf-t1}{10.9090}{10.9091}{33}
\wordat{93.912}{705.303}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{99.366}{705.303}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\wordat{104.821}{705.303}{zpl-Regular-lf-t1}{10.9090}{6.3600}{].}
\wordat{115.119}{705.303}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{136.108}{705.303}{zpl-Regular-lf-t1}{10.9090}{47.6510}{difference}
\wordat{186.486}{705.303}{zpl-Regular-lf-t1}{10.9090}{26.1600}{alone}
\wordat{215.374}{705.303}{zpl-Regular-lf-t1}{10.9090}{22.4728}{does}
\wordat{240.574}{705.303}{zpl-Regular-lf-t1}{10.9090}{15.6982}{not}
\wordat{258.999}{705.303}{zpl-Regular-lf-t1}{10.9090}{20.1927}{give}
\wordat{281.919}{705.303}{zpl-Regular-lf-t1}{10.9090}{11.8036}{an}
\wordat{296.450}{705.303}{zpl-Regular-lf-t1}{10.9090}{52.7128}{asymptotic}
\wordat{351.890}{705.303}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{368.352}{705.303}{zpl-Regular-lf-t1}{10.9090}{28.0037}{either}
\wordat{399.083}{705.303}{zpl-Regular-lf-t1}{10.9090}{20.2582}{one.}
\wordat{92.387}{691.211}{zpl-Regular-lf-t1}{10.9090}{41.9676}{Suppose}
\glyphat{137.296}{691.211}{NewPXMI}{10.9091}{27} 
\wordat{146.521}{691.211}{zpl-Regular-lf-t1}{10.9090}{7.9404}{is}
\wordat{157.182}{691.211}{zpl-Regular-lf-t1}{10.9090}{45.3436}{primitive}
\wordat{205.247}{691.211}{zpl-Regular-lf-t1}{10.9090}{18.8015}{and}
\wordat{226.769}{691.211}{zpl-Regular-lf-t1}{10.9090}{46.7318}{separable}
\wordat{276.222}{691.211}{zpl-Regular-lf-t1}{10.9090}{22.7440}{with}
\wordat{301.686}{691.211}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{310.173}{691.211}{pxsys}{10.9091}{20} 
\glyphat{321.486}{691.211}{NewPXMI}{10.9091}{51} 
\glyphat{330.290}{691.211}{pxsys}{10.9091}{20} 
\glyphat{341.493}{691.211}{NewPXMI}{10.9091}{25} 
\wordat{353.251}{691.211}{zpl-Regular-lf-t1}{10.9090}{18.8015}{and}
\wordat{374.776}{691.211}{zpl-Regular-lf-t1}{10.9090}{9.9055}{ht}
\glyphat{384.681}{691.211}{pxsys}{10.9091}{185} 
\glyphat{388.674}{691.211}{NewPXMI}{10.9091}{27} 
\glyphat{395.176}{691.211}{pxsys}{10.9091}{186} 
\glyphat{401.983}{691.211}{pxsys}{10.9091}{20} 
\glyphat{413.187}{691.211}{NewPXMI}{10.9091}{23} 
\wordat{420.066}{691.211}{zpl-Regular-lf-t1}{10.9090}{2.7764}{,}
\glyphat{425.785}{691.211}{NewPXMI}{10.9091}{23} 
\glyphat{435.701}{691.211}{pxsys}{10.9091}{21} 
\wordat{446.687}{691.211}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{452.136}{691.211}{zpl-Regular-lf-t1}{10.9090}{2.7764}{.}
\wordat{458.844}{691.211}{zpl-Regular-lf-t1}{10.9090}{16.3583}{For}
\wordat{477.923}{691.211}{zpl-Regular-lf-t1}{10.9090}{37.9807}{integral}
\glyphat{79.588}{677.120}{NewPXMI}{10.9091}{29} 
\glyphat{91.784}{677.120}{pxsys}{10.9091}{21} 
\wordat{102.770}{677.120}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{110.952}{677.120}{zpl-Regular-lf-t1}{10.9090}{30.0655}{define}
\glyphat{106.598}{652.070}{pxsys}{10.9091}{65} 
\glyphat{120.387}{652.070}{pxmiaX}{10.9091}{61} 
\glyphat{130.718}{652.070}{pxsys}{10.9091}{102} 
\glyphat{135.976}{652.070}{pxsys}{10.9091}{185} 
\glyphat{140.078}{652.070}{NewPXMI}{10.9091}{63} 
\glyphat{146.405}{652.070}{NewPXMI}{10.9091}{150} 
\glyphat{151.271}{652.070}{NewPXMI}{10.9091}{67} 
\glyphat{155.558}{652.070}{pxsys}{10.9091}{186} 
\wordat{162.365}{652.070}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
}
\layer{
\wordat{168.125}{652.070}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{176.613}{652.070}{pxsys}{10.9091}{20} 
\glyphat{187.696}{652.070}{NewPXMI}{10.9091}{67} 
\glyphat{195.016}{652.070}{pxsys}{10.9091}{20} 
\glyphat{206.220}{652.070}{NewPXMI}{10.9091}{29} 
\glyphat{215.711}{652.070}{NewPXMI}{10.9091}{150} 
\glyphat{223.424}{652.070}{NewPXMI}{10.9091}{27} 
\glyphat{229.925}{652.070}{pxsys}{10.9091}{185} 
\glyphat{233.809}{652.070}{NewPXMI}{10.9091}{67} 
\glyphat{238.096}{652.070}{pxsys}{10.9091}{186} 
\glyphat{244.893}{652.070}{pxmiaX}{10.9091}{60} 
\wordat{255.224}{652.070}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{261.005}{652.070}{NewPXMI}{10.9091}{150} 
\glyphat{268.827}{652.070}{NewPXMI}{10.9091}{63} 
\wordat{274.824}{656.576}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{282.566}{652.070}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{293.355}{652.070}{NewPXMI}{10.9091}{29} 
\glyphat{302.846}{652.070}{NewPXMI}{10.9091}{150} 
\glyphat{310.657}{652.070}{NewPXMI}{10.9091}{63} 
\wordat{316.662}{656.576}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{324.175}{652.070}{pxsys}{10.9091}{106} 
\glyphat{330.590}{652.070}{NewPXMI}{10.9091}{27} 
\glyphat{337.091}{652.070}{pxsys}{10.9091}{185} 
\glyphat{340.975}{652.070}{NewPXMI}{10.9091}{67} 
\glyphat{345.262}{652.070}{pxsys}{10.9091}{186} 
\glyphat{349.037}{652.070}{pxsys}{10.9091}{103} 
\glyphat{354.622}{652.070}{NewPXMI}{10.9091}{150} 
\glyphat{370.288}{652.070}{pxsys}{10.9091}{74} 
\glyphat{383.804}{652.070}{pxmiaX}{10.9091}{61} 
\glyphat{394.135}{652.070}{pxsys}{10.9091}{102} 
\glyphat{399.502}{652.070}{NewPXMI}{10.9091}{67} 
\wordat{406.822}{652.070}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{412.582}{652.070}{pxsys}{10.9091}{57} 
\glyphat{419.750}{652.070}{NewPXMI}{10.9091}{63} 
\glyphat{426.077}{652.070}{NewPXMI}{10.9091}{150} 
\glyphat{433.561}{652.070}{pxsys}{10.9091}{185} 
\glyphat{437.662}{652.070}{NewPXMI}{10.9091}{63} 
\glyphat{443.990}{652.070}{NewPXMI}{10.9091}{150} 
\glyphat{448.866}{652.070}{NewPXMI}{10.9091}{67} 
\glyphat{453.153}{652.070}{pxsys}{10.9091}{186} 
\glyphat{459.961}{652.070}{pxsys}{10.9091}{50} 
\glyphat{469.571}{652.070}{pxsys}{10.9091}{65} 
\glyphat{480.328}{652.070}{pxsys}{10.9091}{103} 
\glyphat{485.761}{652.070}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{627.020}{zpl-Regular-lf-t1}{10.9090}{49.3637}{Removing}
\wordat{131.461}{627.020}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{149.483}{627.020}{zpl-Regular-lf-t1}{10.9090}{39.3382}{equality}
\wordat{191.548}{627.020}{zpl-Regular-lf-t1}{10.9090}{20.1491}{case}
\wordat{214.425}{627.020}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{226.676}{627.020}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{230.308}{627.020}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.4}
\wordat{243.945}{627.020}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{250.305}{627.020}{zpl-Regular-lf-t1}{10.9090}{27.5455}{gives,}
\wordat{280.577}{627.020}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\wordat{305.647}{627.020}{zpl-Regular-lf-t1}{10.9090}{12.3055}{no}
\wordat{320.679}{627.020}{zpl-Regular-lf-t1}{10.9090}{48.9164}{restriction}
\wordat{372.323}{627.020}{zpl-Regular-lf-t1}{10.9090}{12.3055}{on}
\wordat{387.356}{627.020}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{405.377}{627.020}{zpl-Regular-lf-t1}{10.9090}{36.2509}{primes,}
\glyphat{208.818}{595.132}{pxsys}{10.9091}{106} 
\glyphat{211.982}{595.132}{pxsys}{10.9091}{65} 
\glyphat{222.738}{595.132}{pxsys}{10.9091}{106} 
\glyphat{228.934}{595.132}{pxsys}{10.9091}{20} 
\wordat{239.920}{595.132}{zpl-Regular-lf-t1}{10.9090}{16.3636}{520}
\glyphat{256.502}{595.132}{NewPXMI}{10.9091}{25} 
\glyphat{265.534}{595.132}{pxsys}{10.9091}{185} 
\glyphat{269.527}{595.132}{NewPXMI}{10.9091}{25} 
\wordat{278.555}{599.637}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{285.462}{595.132}{pxsys}{10.9091}{184} 
\wordat{295.182}{595.132}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{300.637}{595.132}{pxsys}{10.9091}{186} 
\glyphat{304.413}{605.285}{pxsys}{10.9091}{112} 
\glyphat{312.704}{595.132}{NewPXMI}{10.9091}{29} 
\glyphat{324.605}{611.345}{txexs}{11.4873}{18} 
\wordat{329.075}{595.132}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{336.951}{595.132}{pxsys}{10.9091}{184} 
\wordat{349.012}{603.417}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{366.248}{603.417}{NewPXMI}{10.9091}{23} 
\wordat{347.872}{587.648}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{365.108}{587.648}{NewPXMI}{10.9091}{29} 
\glyphat{375.693}{611.345}{txexs}{11.4873}{19} 
\glyphat{382.998}{595.132}{NewPXMI}{10.9091}{150} 
\wordat{503.140}{595.132}{zpl-Regular-lf-t1}{10.9090}{13.8546}{(P)}
\glyphat{209.091}{562.349}{pxsys}{10.9091}{106} 
\glyphat{212.255}{562.349}{pxsys}{10.9091}{74} 
\glyphat{222.738}{562.349}{pxsys}{10.9091}{106} 
\glyphat{228.935}{562.349}{pxsys}{10.9091}{20} 
\wordat{239.920}{562.349}{zpl-Regular-lf-t1}{10.9090}{21.8182}{8320}
\glyphat{261.733}{572.502}{pxsys}{10.9091}{112} 
\glyphat{270.024}{562.349}{NewPXMI}{10.9091}{29} 
\glyphat{281.924}{578.562}{txexs}{11.4873}{18} 
\wordat{286.394}{562.349}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{294.270}{562.349}{pxsys}{10.9091}{184} 
\wordat{306.331}{570.634}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{323.567}{570.634}{NewPXMI}{10.9091}{23} 
\wordat{305.191}{554.865}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{322.427}{554.865}{NewPXMI}{10.9091}{29} 
\glyphat{333.013}{578.562}{txexs}{11.4873}{19} 
\glyphat{350.899}{562.349}{pxsys}{10.9091}{185} 
\glyphat{355.001}{562.349}{NewPXMI}{10.9091}{51} 
}
\layer{
\glyphat{363.815}{562.349}{pxmiaX}{10.9091}{61} 
\wordat{374.146}{562.349}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{379.601}{562.349}{pxsys}{10.9091}{186} 
\glyphat{383.550}{562.349}{NewPXMI}{10.9091}{149} 
\wordat{504.008}{562.349}{zpl-Regular-lf-t1}{10.9090}{12.9927}{(S)}
\wordat{79.032}{530.009}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{101.398}{530.009}{zpl-Regular-lf-t1}{10.9090}{34.3388}{second}
\wordat{139.475}{530.009}{zpl-Regular-lf-t1}{10.9090}{49.8391}{inequality}
\wordat{193.053}{530.009}{zpl-Regular-lf-t1}{10.9090}{35.7297}{follows}
\wordat{232.522}{530.009}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{248.278}{530.009}{zpl-Regular-lf-t1}{10.9090}{49.4497}{projection}
\wordat{301.466}{530.009}{zpl-Regular-lf-t1}{10.9090}{22.7776}{with}
\glyphat{328.206}{530.009}{NewPXMI}{10.9091}{25} 
\glyphat{341.679}{530.009}{pxmiaX}{10.9091}{61} 
\wordat{353.406}{530.009}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{358.862}{530.009}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{368.621}{530.009}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{388.959}{530.009}{NewPXMI}{10.9091}{27} 
\glyphat{399.901}{530.009}{pxmiaX}{10.9091}{61} 
\glyphat{412.064}{530.009}{NewPXMI}{10.9091}{48} 
\glyphat{417.235}{530.009}{NewPXMI}{10.9091}{41} 
\wordat{424.600}{533.969}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{432.070}{530.009}{pxsys}{10.9091}{184} 
\glyphat{442.466}{530.009}{NewPXMI}{10.9091}{49} 
\glyphat{447.845}{530.009}{NewPXMI}{10.9091}{41} 
\glyphat{458.186}{530.009}{pxsys}{10.9091}{184} 
\glyphat{468.801}{530.009}{NewPXMI}{10.9091}{50} 
\wordat{477.527}{530.009}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{499.147}{530.009}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{79.370}{515.918}{zpl-Regular-lf-t1}{10.9090}{16.9200}{Res}
\glyphat{96.290}{515.918}{pxsys}{10.9091}{185} 
\glyphat{100.283}{515.918}{NewPXMI}{10.9091}{27} 
\glyphat{107.112}{515.918}{NewPXMI}{10.9091}{150} 
\glyphat{112.097}{515.918}{NewPXMI}{10.9091}{27} 
\glyphat{118.595}{519.878}{pxsys}{7.9701}{48} 
\glyphat{121.604}{515.918}{pxsys}{10.9091}{186} 
\glyphat{128.575}{515.918}{pxmiaX}{10.9091}{61} 
\glyphat{139.059}{515.918}{pxsys}{10.9091}{0} 
\glyphat{146.793}{515.918}{NewPXMI}{10.9091}{48} 
\glyphat{152.182}{515.918}{pxsys}{10.9091}{185} 
\glyphat{156.066}{515.918}{NewPXMI}{10.9091}{49} 
\wordat{161.662}{519.878}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{168.634}{515.918}{pxsys}{10.9091}{0} 
\wordat{178.419}{515.918}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\glyphat{184.310}{515.918}{NewPXMI}{10.9091}{48} 
\glyphat{190.027}{515.918}{NewPXMI}{10.9091}{50} 
\glyphat{195.012}{515.918}{pxsys}{10.9091}{186} 
\wordat{198.788}{515.918}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{205.854}{515.918}{zpl-Regular-lf-t1}{10.9090}{24.3576}{With}
\wordat{233.060}{515.918}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{241.461}{515.918}{zpl-Regular-lf-t1}{10.9090}{18.5269}{real}
\wordat{262.837}{515.918}{zpl-Regular-lf-t1}{10.9090}{28.1743}{cutoff}
\glyphat{293.635}{515.918}{NewPXMI}{10.9091}{43} 
\glyphat{305.591}{515.918}{pxsys}{10.9091}{21} 
\wordat{316.741}{515.918}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{325.038}{515.918}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{337.590}{515.918}{zpl-Regular-lf-t1}{10.9090}{25.7596}{place}
\wordat{366.198}{515.918}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{379.039}{515.918}{NewPXMI}{10.9091}{29} 
\wordat{388.203}{515.918}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{393.856}{515.918}{zpl-Regular-lf-t1}{10.9090}{22.3325}{both}
\wordat{419.037}{515.918}{zpl-Regular-lf-t1}{10.9090}{45.8110}{estimates}
\wordat{467.685}{515.918}{zpl-Regular-lf-t1}{10.9090}{22.5884}{hold}
\wordat{493.122}{515.918}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{79.370}{501.827}{zpl-Regular-lf-t1}{10.9090}{40.2982}{doubled}
\wordat{122.395}{501.827}{zpl-Regular-lf-t1}{10.9090}{47.8800}{constants.}
\wordat{174.214}{501.827}{zpl-Regular-lf-t1}{10.9090}{33.8073}{Indeed}
\glyphat{210.966}{501.827}{NewPXMI}{10.9091}{29} 
\glyphat{223.163}{501.827}{pxmiaX}{10.9091}{61} 
\glyphat{233.494}{501.827}{pxsys}{10.9091}{98} 
\glyphat{238.512}{501.827}{NewPXMI}{10.9091}{43} 
\glyphat{247.283}{501.827}{pxsys}{10.9091}{99} 
\wordat{254.919}{501.827}{zpl-Regular-lf-t1}{10.9090}{29.0509}{leaves}
\wordat{286.697}{501.827}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{304.719}{501.827}{zpl-Regular-lf-t1}{10.9090}{18.0327}{sets}
\wordat{325.479}{501.827}{zpl-Regular-lf-t1}{10.9090}{53.6619}{unchanged}
\wordat{381.868}{501.827}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{403.283}{501.827}{NewPXMI}{10.9091}{29} 
\glyphat{415.468}{501.827}{pxsys}{10.9091}{20} 
\glyphat{426.236}{501.827}{NewPXMI}{10.9091}{43} 
\glyphat{438.268}{501.827}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{449.058}{501.827}{NewPXMI}{10.9091}{29} 
\glyphat{460.643}{501.827}{pxsys}{10.9091}{184} 
\wordat{470.363}{501.827}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{478.850}{501.827}{pxsys}{10.9091}{20} 
\glyphat{490.054}{501.827}{NewPXMI}{10.9091}{29} 
\wordat{499.212}{505.787}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{503.696}{501.827}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{478.770}{zpl-Bold-lf-t1}{10.9090}{43.6078}{Example}
\wordat{126.338}{478.770}{zpl-Bold-lf-t1}{10.9090}{16.6909}{3.4.}
\wordat{148.292}{478.770}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{167.807}{478.770}{NewPXMI}{10.9091}{41} 
\wordat{175.171}{482.730}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{182.424}{478.770}{pxsys}{10.9091}{184} 
\wordat{192.493}{478.770}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{201.298}{478.770}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{220.248}{478.770}{zpl-Regular-lf-t1}{10.9090}{29.4762}{prime}
\wordat{253.071}{478.770}{zpl-Regular-lf-t1}{10.9090}{5.4545}{5}
\wordat{261.876}{478.770}{zpl-Regular-lf-t1}{10.9090}{55.2914}{contributes}
\wordat{320.517}{478.770}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
}
\layer{
\wordat{333.059}{478.770}{zpl-Regular-lf-t1}{10.9090}{5.4546}{7}
\wordat{341.864}{478.770}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{364.053}{478.770}{zpl-Regular-lf-t1}{10.9090}{10.9091}{18}
\wordat{378.312}{478.770}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{395.893}{478.770}{NewPXMI}{10.9091}{29} 
\glyphat{408.951}{478.770}{pxmiaX}{10.9091}{61} 
\wordat{420.144}{478.770}{zpl-Regular-lf-t1}{10.9090}{10.9091}{20}
\wordat{431.055}{478.770}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{439.645}{478.770}{zpl-Regular-lf-t1}{10.9090}{11.8506}{At}
\glyphat{455.061}{478.770}{NewPXMI}{10.9091}{29} 
\glyphat{468.119}{478.770}{pxmiaX}{10.9091}{61} 
\wordat{479.312}{478.770}{zpl-Regular-lf-t1}{10.9090}{10.9091}{25}
\wordat{493.573}{478.770}{zpl-Regular-lf-t1}{10.9090}{22.3325}{both}
\wordat{79.043}{464.679}{zpl-Regular-lf-t1}{10.9090}{24.6024}{pairs}
\wordat{106.527}{464.679}{zpl-Regular-lf-t1}{10.9090}{15.2889}{are}
\wordat{124.687}{464.679}{zpl-Regular-lf-t1}{10.9090}{39.9581}{counted}
\wordat{167.527}{464.679}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{180.119}{464.679}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{183.752}{464.679}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.4}
\wordat{197.388}{464.679}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{203.899}{464.679}{zpl-Regular-lf-t1}{10.9090}{16.4906}{but}
\wordat{223.272}{464.679}{zpl-Regular-lf-t1}{10.9090}{35.0287}{neither}
\wordat{261.182}{464.679}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{273.775}{464.679}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{277.408}{464.679}{zpl-Regular-lf-t1}{10.9090}{6.5891}{P}
\wordat{283.997}{464.679}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{287.629}{464.679}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{294.806}{464.679}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{313.847}{464.679}{NewPXMI}{10.9091}{41} 
\glyphat{323.720}{464.679}{pxsys}{10.9091}{184} 
\wordat{333.527}{464.679}{zpl-Regular-lf-t1}{10.9090}{21.8182}{1224}
\wordat{358.221}{464.679}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{380.156}{464.679}{NewPXMI}{10.9091}{29} 
\glyphat{392.560}{464.679}{pxmiaX}{10.9091}{61} 
\wordat{403.098}{464.679}{zpl-Regular-lf-t1}{10.9090}{10.9091}{20}
\wordat{414.007}{464.679}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{419.704}{464.679}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{438.175}{464.679}{zpl-Regular-lf-t1}{10.9090}{26.8056}{value}
\wordat{467.863}{464.679}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{479.928}{464.679}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{488.261}{464.679}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{499.095}{464.679}{zpl-Regular-lf-t1}{10.9090}{10.9091}{35}
\wordat{510.004}{468.639}{zpl-Regular-lf-t1}{7.9700}{3.9851}{2}
\wordat{514.487}{464.679}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{79.370}{450.588}{zpl-Regular-lf-t1}{10.9090}{59.9455}{contributing}
\wordat{142.043}{450.588}{zpl-Regular-lf-t1}{10.9090}{18.1746}{two}
\wordat{162.945}{450.588}{zpl-Regular-lf-t1}{10.9090}{24.1200}{pairs}
\wordat{189.792}{450.588}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{210.988}{450.588}{zpl-Regular-lf-t1}{10.9090}{17.5309}{one}
\wordat{231.247}{450.588}{zpl-Regular-lf-t1}{10.9090}{42.0764}{position.}
\wordat{79.370}{420.142}{zpl-Bold-lf-t1}{11.9550}{8.9664}{4.}
\wordat{94.553}{420.142}{zpl-Bold-lf-t1}{11.9550}{35.0048}{Excess}
\wordat{132.547}{420.142}{zpl-Bold-lf-t1}{11.9550}{56.8709}{valuations}
\wordat{192.406}{420.142}{zpl-Bold-lf-t1}{11.9550}{11.2977}{of}
\wordat{206.693}{420.142}{zpl-Bold-lf-t1}{11.9550}{5.9776}{a}
\wordat{215.659}{420.142}{zpl-Bold-lf-t1}{11.9550}{64.6059}{progression}
\wordat{79.370}{399.077}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{98.155}{399.077}{zpl-Regular-lf-t1}{10.9090}{37.9964}{positive}
\wordat{138.879}{399.077}{zpl-Regular-lf-t1}{10.9090}{38.3128}{integers}
\glyphat{180.356}{399.077}{NewPXMI}{10.9091}{48} 
\glyphat{186.072}{399.077}{NewPXMI}{10.9091}{150} 
\glyphat{191.276}{399.077}{NewPXMI}{10.9091}{64} 
\glyphat{197.199}{399.077}{NewPXMI}{10.9091}{150} 
\glyphat{202.174}{399.077}{NewPXMI}{10.9091}{29} 
\wordat{211.337}{399.077}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{216.792}{399.077}{zpl-Regular-lf-t1}{10.9090}{11.9564}{let}
\glyphat{231.694}{399.077}{NewPXMI}{10.9091}{60} 
\glyphat{240.373}{397.441}{NewPXMI}{7.9701}{67} 
\glyphat{247.034}{399.077}{pxmiaX}{10.9091}{61} 
\glyphat{257.801}{399.077}{NewPXMI}{10.9091}{48} 
\glyphat{265.612}{399.077}{pxsys}{10.9091}{184} 
\glyphat{275.769}{399.077}{NewPXMI}{10.9091}{64} 
\glyphat{281.474}{399.077}{NewPXMI}{10.9091}{67} 
\wordat{288.489}{399.077}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{304.950}{399.077}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{313.438}{399.077}{pxsys}{10.9091}{20} 
\glyphat{324.532}{399.077}{NewPXMI}{10.9091}{67} 
\glyphat{332.070}{399.077}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{342.859}{399.077}{NewPXMI}{10.9091}{29} 
\wordat{354.750}{399.077}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{375.947}{399.077}{zpl-Regular-lf-t1}{10.9090}{16.6909}{put}
\glyphat{119.436}{372.286}{NewPXMI}{10.9091}{52} 
\glyphat{124.137}{370.649}{NewPXMI}{7.9701}{63} 
\glyphat{132.049}{372.286}{pxmiaX}{10.9091}{61} 
\wordat{144.791}{372.286}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\wordat{142.377}{364.645}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{146.362}{364.645}{pxsys}{7.9701}{20} 
\glyphat{152.252}{364.645}{NewPXMI}{7.9701}{67} 
\glyphat{155.552}{364.645}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{161.218}{364.645}{NewPXMI}{7.9701}{29} 
\glyphat{169.841}{372.286}{NewPXMI}{10.9091}{69} 
\glyphat{175.862}{370.649}{NewPXMI}{7.9701}{63} 
\glyphat{180.743}{372.286}{pxsys}{10.9091}{185} 
\glyphat{184.736}{372.286}{NewPXMI}{10.9091}{60} 
\glyphat{193.412}{370.649}{NewPXMI}{7.9701}{67} 
\glyphat{197.043}{372.286}{pxsys}{10.9091}{186} 
\glyphat{201.145}{372.286}{NewPXMI}{10.9091}{150} 
\glyphat{227.730}{372.286}{pxsys}{10.9091}{87} 
\glyphat{242.163}{372.286}{pxsys}{10.9091}{185} 
\glyphat{246.374}{372.286}{NewPXMI}{10.9091}{48} 
}
\layer{
\glyphat{252.090}{372.286}{NewPXMI}{10.9091}{150} 
\glyphat{257.283}{372.286}{NewPXMI}{10.9091}{64} 
\glyphat{263.207}{372.286}{NewPXMI}{10.9091}{150} 
\glyphat{268.192}{372.286}{NewPXMI}{10.9091}{29} 
\glyphat{277.356}{372.286}{pxsys}{10.9091}{186} 
\glyphat{284.163}{372.286}{pxmiaX}{10.9091}{61} 
\glyphat{294.488}{384.046}{txexs}{11.4873}{213} 
\glyphat{296.065}{358.751}{NewPXMI}{7.9701}{63} 
\put(300.444,358.751){\scalebox{0.7304}{$\nmid$}}
\glyphat{304.255}{358.751}{NewPXMI}{7.9701}{64} 
\glyphat{309.685}{372.286}{pxsys}{10.9091}{185} 
\glyphat{313.787}{372.286}{NewPXMI}{10.9091}{52} 
\glyphat{318.487}{370.649}{NewPXMI}{7.9701}{63} 
\glyphat{325.793}{372.286}{pxsys}{10.9091}{0} 
\wordat{335.513}{372.286}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{340.968}{372.286}{pxsys}{10.9091}{186} 
\glyphat{344.745}{370.649}{pxsys}{7.9701}{184} 
\wordat{352.393}{372.286}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{369.738}{372.286}{NewPXMI}{10.9091}{63} 
\glyphat{376.066}{372.286}{NewPXMI}{10.9091}{150} 
\glyphat{402.968}{372.286}{NewPXMI}{10.9091}{71} 
\glyphat{408.753}{370.649}{pxsys}{7.9701}{184} 
\glyphat{417.613}{372.286}{pxmiaX}{10.9091}{61} 
\wordat{427.944}{372.286}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{448.660}{372.286}{pxsys}{10.9091}{185} 
\glyphat{452.762}{372.286}{NewPXMI}{10.9091}{71} 
\glyphat{459.089}{372.286}{NewPXMI}{10.9091}{150} 
\wordat{463.846}{372.286}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{469.300}{372.286}{pxsys}{10.9091}{186} 
\glyphat{473.249}{372.286}{NewPXMI}{10.9091}{149} 
\wordat{78.825}{335.135}{zpl-Regular-lf-t1}{10.9090}{15.1063}{We}
\wordat{96.540}{335.135}{zpl-Regular-lf-t1}{10.9090}{16.1005}{use}
\glyphat{115.370}{335.135}{NewPXMI}{10.9091}{69} 
\glyphat{121.391}{333.498}{NewPXMI}{7.9701}{63} 
\glyphat{126.272}{335.135}{pxsys}{10.9091}{185} 
\glyphat{130.374}{335.135}{NewPXMI}{10.9091}{63} 
\glyphat{136.374}{335.135}{pxsys}{10.9091}{186} 
\glyphat{143.181}{335.135}{pxmiaX}{10.9091}{61} 
\wordat{153.512}{335.135}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{158.962}{335.135}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{165.537}{335.135}{zpl-Regular-lf-t1}{10.9090}{7.1629}{If}
\glyphat{175.315}{335.135}{pxsys}{10.9091}{185} 
\glyphat{179.526}{335.135}{NewPXMI}{10.9091}{48} 
\glyphat{185.242}{335.135}{NewPXMI}{10.9091}{150} 
\glyphat{190.446}{335.135}{NewPXMI}{10.9091}{64} 
\glyphat{196.042}{335.135}{pxsys}{10.9091}{186} 
\glyphat{202.839}{335.135}{pxmiaX}{10.9091}{61} 
\wordat{213.170}{335.135}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{221.243}{335.135}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{242.395}{335.135}{NewPXMI}{10.9091}{34} 
\glyphat{256.380}{335.135}{pxmiaX}{10.9091}{61} 
\wordat{266.711}{335.135}{zpl-Regular-lf-t1}{10.9090}{17.6509}{lcm}
\wordat{284.357}{333.498}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{288.342}{333.498}{pxsys}{7.9701}{20} 
\glyphat{294.232}{333.498}{NewPXMI}{7.9701}{67} 
\glyphat{297.532}{333.498}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{303.198}{333.498}{NewPXMI}{7.9701}{29} 
\glyphat{312.428}{335.135}{NewPXMI}{10.9091}{60} 
\glyphat{321.104}{333.498}{NewPXMI}{7.9701}{67} 
\wordat{324.734}{335.135}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{330.047}{335.135}{zpl-Regular-lf-t1}{10.9090}{17.5117}{this}
\wordat{350.178}{335.135}{zpl-Regular-lf-t1}{10.9090}{20.4197}{sum}
\wordat{373.217}{335.135}{zpl-Regular-lf-t1}{10.9090}{30.5439}{equals}
\wordat{406.373}{335.135}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{421.569}{335.135}{pxsys}{10.9091}{185} 
\glyphat{425.780}{335.135}{NewPXMI}{10.9091}{34} 
\glyphat{436.733}{335.135}{pxsys}{10.9091}{157} 
\wordat{442.013}{335.135}{zpl-Regular-lf-t1}{10.9090}{16.2655}{rad}
\glyphat{458.278}{335.135}{pxsys}{10.9091}{185} 
\glyphat{462.489}{335.135}{NewPXMI}{10.9091}{34} 
\glyphat{473.442}{335.135}{pxsys}{10.9091}{186} 
\glyphat{477.217}{335.135}{pxsys}{10.9091}{186} 
\wordat{480.991}{335.135}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{486.304}{335.135}{zpl-Regular-lf-t1}{10.9090}{29.6031}{where}
\wordat{79.370}{321.044}{zpl-Regular-lf-t1}{10.9090}{16.2655}{rad}
\glyphat{95.635}{321.044}{pxsys}{10.9091}{185} 
\glyphat{99.846}{321.044}{NewPXMI}{10.9091}{34} 
\glyphat{110.799}{321.044}{pxsys}{10.9091}{186} 
\glyphat{117.606}{321.044}{pxmiaX}{10.9091}{61} 
\glyphat{127.932}{329.089}{txexs}{11.4873}{206} 
\glyphat{139.026}{318.512}{NewPXMI}{7.9701}{63} 
\glyphat{143.410}{318.512}{pxsys}{7.9701}{106} 
\glyphat{146.040}{318.512}{NewPXMI}{7.9701}{34} 
\glyphat{156.685}{321.044}{NewPXMI}{10.9091}{63} 
\wordat{162.685}{321.044}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{169.350}{321.044}{zpl-Regular-lf-t1}{10.9090}{32.9236}{Taking}
\wordat{205.001}{321.044}{zpl-Regular-lf-t1}{10.9090}{5.4545}{a}
\wordat{213.183}{321.044}{zpl-Regular-lf-t1}{10.9090}{49.7346}{maximum}
\wordat{265.645}{321.044}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{282.107}{321.044}{zpl-Regular-lf-t1}{10.9090}{21.8727}{each}
\wordat{306.707}{321.044}{zpl-Regular-lf-t1}{10.9090}{28.8982}{prime}
\wordat{338.332}{321.044}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{348.860}{321.044}{zpl-Regular-lf-t1}{10.9090}{48.3273}{important}
\wordat{399.914}{321.044}{zpl-Regular-lf-t1}{10.9090}{9.5237}{in}
\wordat{412.165}{321.044}{zpl-Regular-lf-t1}{10.9090}{17.8691}{this}
\wordat{432.761}{321.044}{zpl-Regular-lf-t1}{10.9090}{39.5128}{identity.}
\wordat{79.010}{298.982}{zpl-Bold-lf-t1}{10.9090}{44.8582}{Theorem}
\wordat{126.595}{298.982}{zpl-Bold-lf-t1}{10.9090}{13.6364}{4.1}
\wordat{142.959}{298.982}{zpl-Regular-lf-t1}{10.9090}{34.9746}{(Excess}
\wordat{180.661}{298.982}{zpl-Regular-lf-t1}{10.9090}{53.7928}{valuations)}
}
\layer{
\wordat{234.454}{298.982}{zpl-Bold-lf-t1}{10.9090}{2.7273}{.}
\wordat{242.090}{298.982}{zpl-Italic-lf-t1}{10.9090}{14.8255}{For}
\wordat{259.643}{298.982}{zpl-Italic-lf-t1}{10.9090}{33.7746}{positive}
\wordat{296.145}{298.982}{zpl-Italic-lf-t1}{10.9090}{34.5601}{integers}
\glyphat{333.868}{298.982}{NewPXMI}{10.9091}{48} 
\glyphat{339.585}{298.982}{NewPXMI}{10.9091}{150} 
\glyphat{344.788}{298.982}{NewPXMI}{10.9091}{64} 
\glyphat{350.712}{298.982}{NewPXMI}{10.9091}{150} 
\glyphat{355.687}{298.982}{NewPXMI}{10.9091}{29} 
\glyphat{365.178}{298.982}{NewPXMI}{10.9091}{150} 
\glyphat{370.163}{298.982}{NewPXMI}{10.9091}{45} 
\wordat{381.552}{298.982}{zpl-Italic-lf-t1}{10.9090}{19.7236}{with}
\glyphat{404.439}{298.982}{NewPXMI}{10.9091}{48} 
\glyphat{412.250}{298.982}{pxsys}{10.9091}{184} 
\glyphat{422.407}{298.982}{NewPXMI}{10.9091}{64} 
\glyphat{428.003}{298.982}{pxsys}{10.9091}{185} 
\glyphat{431.996}{298.982}{NewPXMI}{10.9091}{29} 
\glyphat{443.592}{298.982}{pxsys}{10.9091}{0} 
\wordat{453.312}{298.982}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{458.767}{298.982}{pxsys}{10.9091}{186} 
\glyphat{465.574}{298.982}{pxsys}{10.9091}{20} 
\glyphat{476.767}{298.982}{NewPXMI}{10.9091}{45} 
\wordat{485.428}{298.982}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{226.028}{272.537}{pxsys}{10.9091}{87} 
\glyphat{240.461}{272.537}{pxsys}{10.9091}{185} 
\glyphat{244.672}{272.537}{NewPXMI}{10.9091}{48} 
\glyphat{250.388}{272.537}{NewPXMI}{10.9091}{150} 
\glyphat{255.592}{272.537}{NewPXMI}{10.9091}{64} 
\glyphat{261.515}{272.537}{NewPXMI}{10.9091}{150} 
\glyphat{266.490}{272.537}{NewPXMI}{10.9091}{29} 
\glyphat{275.654}{272.537}{pxsys}{10.9091}{186} 
\glyphat{282.461}{272.537}{pxsys}{10.9091}{20} 
\wordat{293.446}{272.537}{zpl-Regular-lf-t1}{10.9090}{16.3637}{128}
\glyphat{309.808}{282.691}{pxsys}{10.9091}{112} 
\glyphat{318.099}{272.537}{NewPXMI}{10.9091}{29} 
\wordat{329.084}{272.537}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{344.281}{272.537}{pxsys}{10.9091}{185} 
\wordat{348.055}{272.537}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{353.728}{272.537}{NewPXMI}{10.9091}{45} 
\glyphat{362.390}{272.537}{pxsys}{10.9091}{186} 
\glyphat{366.339}{272.537}{NewPXMI}{10.9091}{149} 
\wordat{496.092}{272.537}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(4.1)}
\wordat{79.370}{247.487}{zpl-Italic-lf-t1}{10.9090}{13.0582}{No}
\wordat{95.155}{247.487}{zpl-Italic-lf-t1}{10.9090}{50.4982}{coprimality}
\wordat{148.381}{247.487}{zpl-Italic-lf-t1}{10.9090}{9.0873}{or}
\wordat{160.196}{247.487}{zpl-Italic-lf-t1}{10.9090}{56.5746}{admissibility}
\wordat{219.497}{247.487}{zpl-Italic-lf-t1}{10.9090}{7.2764}{is}
\wordat{229.501}{247.487}{zpl-Italic-lf-t1}{10.9090}{38.5964}{required.}
\wordat{92.387}{227.419}{zpl-Regular-lf-t1}{10.9090}{7.1629}{If}
\glyphat{101.774}{227.419}{NewPXMI}{10.9091}{63} 
\put(110.801,227.419){\scalebox{0.9998}{$\nmid$}}
\glyphat{119.049}{227.419}{NewPXMI}{10.9091}{64} 
\wordat{126.542}{227.419}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{146.866}{227.419}{NewPXMI}{10.9091}{63} 
\wordat{152.866}{231.379}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{160.379}{227.419}{pxsys}{10.9091}{21} 
\glyphat{171.583}{227.419}{NewPXMI}{10.9091}{29} 
\wordat{180.744}{227.419}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{185.480}{227.419}{zpl-Regular-lf-t1}{10.9090}{24.3326}{there}
\wordat{211.716}{227.419}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{221.252}{227.419}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{231.986}{227.419}{zpl-Regular-lf-t1}{10.9090}{23.1245}{most}
\wordat{257.013}{227.419}{zpl-Regular-lf-t1}{10.9090}{17.1803}{one}
\glyphat{276.196}{227.419}{NewPXMI}{10.9091}{67} 
\wordat{282.381}{227.419}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{293.606}{227.419}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{310.498}{227.419}{zpl-Regular-lf-t1}{10.9090}{39.8664}{segment}
\wordat{352.268}{227.419}{zpl-Regular-lf-t1}{10.9090}{21.8950}{with}
\glyphat{376.385}{227.419}{NewPXMI}{10.9091}{63} 
\wordat{382.385}{231.379}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{389.899}{227.419}{pxsys}{10.9091}{106} 
\glyphat{396.314}{227.419}{NewPXMI}{10.9091}{60} 
\glyphat{404.987}{225.782}{NewPXMI}{7.9701}{67} 
\wordat{408.617}{227.419}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{413.353}{227.419}{zpl-Regular-lf-t1}{10.9090}{23.7338}{since}
\wordat{438.979}{227.419}{zpl-Regular-lf-t1}{10.9090}{17.8111}{two}
\wordat{458.683}{227.419}{zpl-Regular-lf-t1}{10.9090}{21.9485}{such}
\wordat{482.523}{227.419}{zpl-Regular-lf-t1}{10.9090}{33.3770}{indices}
\wordat{79.370}{213.328}{zpl-Regular-lf-t1}{10.9090}{25.4872}{differ}
\wordat{107.434}{213.328}{zpl-Regular-lf-t1}{10.9090}{11.5355}{by}
\wordat{121.546}{213.328}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{129.478}{213.328}{zpl-Regular-lf-t1}{10.9090}{40.2513}{multiple}
\wordat{172.317}{213.328}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\glyphat{184.622}{213.328}{NewPXMI}{10.9091}{63} 
\wordat{190.622}{217.288}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{195.105}{213.328}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{201.669}{213.328}{zpl-Regular-lf-t1}{10.9090}{9.8250}{In}
\wordat{214.081}{213.328}{zpl-Regular-lf-t1}{10.9090}{48.3657}{particular,}
\wordat{265.056}{213.328}{zpl-Regular-lf-t1}{10.9090}{21.9057}{with}
\glyphat{289.543}{213.328}{pxsys}{10.9091}{66} 
\glyphat{301.543}{213.328}{pxmiaX}{10.9091}{61} 
\glyphat{311.874}{213.328}{pxsys}{10.9091}{102} 
\glyphat{317.132}{213.328}{pxsys}{10.9091}{185} 
\glyphat{321.016}{213.328}{NewPXMI}{10.9091}{67} 
\glyphat{325.630}{213.328}{NewPXMI}{10.9091}{150} 
\glyphat{330.714}{213.328}{NewPXMI}{10.9091}{63} 
\glyphat{336.714}{213.328}{pxsys}{10.9091}{186} 
\wordat{343.521}{213.328}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\wordat{349.281}{213.328}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{357.758}{213.328}{pxsys}{10.9091}{20} 
}
\layer{
\glyphat{368.852}{213.328}{NewPXMI}{10.9091}{67} 
\glyphat{376.401}{213.328}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{387.190}{213.328}{NewPXMI}{10.9091}{29} 
\glyphat{396.681}{213.328}{NewPXMI}{10.9091}{150} 
\glyphat{404.350}{213.328}{NewPXMI}{10.9091}{63} 
\put(413.389,213.328){\scalebox{0.9998}{$\nmid$}}
\glyphat{421.626}{213.328}{NewPXMI}{10.9091}{64} 
\glyphat{427.549}{213.328}{NewPXMI}{10.9091}{150} 
\glyphat{435.229}{213.328}{NewPXMI}{10.9091}{63} 
\wordat{441.226}{217.288}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{448.740}{213.328}{pxsys}{10.9091}{21} 
\glyphat{459.944}{213.328}{NewPXMI}{10.9091}{29} 
\glyphat{469.435}{213.328}{NewPXMI}{10.9091}{150} 
\glyphat{477.104}{213.328}{NewPXMI}{10.9091}{63} 
\wordat{483.106}{217.288}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{490.620}{213.328}{pxsys}{10.9091}{106} 
\glyphat{497.035}{213.328}{NewPXMI}{10.9091}{60} 
\glyphat{505.708}{211.691}{NewPXMI}{7.9701}{67} 
\glyphat{509.338}{213.328}{pxsys}{10.9091}{103} 
\wordat{514.596}{213.328}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{79.032}{199.237}{zpl-Regular-lf-t1}{10.9090}{43.3855}{Theorem}
\wordat{125.145}{199.237}{zpl-Regular-lf-t1}{10.9090}{13.6364}{4.1}
\wordat{141.508}{199.237}{zpl-Regular-lf-t1}{10.9090}{35.3455}{implies}
\glyphat{171.201}{184.205}{txexs}{11.4873}{213} 
\glyphat{165.246}{158.639}{pxsys}{7.9701}{185} 
\glyphat{168.083}{158.639}{NewPXMI}{7.9701}{67} 
\glyphat{171.455}{158.639}{NewPXMI}{7.9701}{150} 
\glyphat{173.846}{158.639}{NewPXMI}{7.9701}{63} 
\glyphat{178.229}{158.639}{pxsys}{7.9701}{186} 
\glyphat{180.987}{158.639}{pxsys}{7.9701}{50} 
\glyphat{185.801}{158.639}{pxsys}{7.9701}{66} 
\wordat{194.171}{172.445}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{211.516}{172.445}{NewPXMI}{10.9091}{63} 
\glyphat{220.538}{172.445}{pxsys}{10.9091}{20} 
\glyphat{237.481}{184.205}{txexs}{11.4873}{213} 
\glyphat{231.526}{158.639}{pxsys}{7.9701}{185} 
\glyphat{234.363}{158.639}{NewPXMI}{7.9701}{67} 
\glyphat{237.735}{158.639}{NewPXMI}{7.9701}{150} 
\glyphat{240.126}{158.639}{NewPXMI}{7.9701}{63} 
\glyphat{244.509}{158.639}{pxsys}{7.9701}{186} 
\glyphat{247.267}{158.639}{pxsys}{7.9701}{50} 
\glyphat{252.081}{158.639}{pxsys}{7.9701}{66} 
\glyphat{258.632}{172.445}{pxsys}{10.9091}{185} 
\glyphat{262.516}{172.445}{NewPXMI}{10.9091}{69} 
\glyphat{268.536}{170.809}{NewPXMI}{7.9701}{63} 
\glyphat{273.418}{172.445}{pxsys}{10.9091}{185} 
\glyphat{277.411}{172.445}{NewPXMI}{10.9091}{60} 
\glyphat{286.087}{170.809}{NewPXMI}{7.9701}{67} 
\glyphat{289.717}{172.445}{pxsys}{10.9091}{186} 
\glyphat{295.913}{172.445}{pxsys}{10.9091}{0} 
\wordat{305.633}{172.445}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{311.088}{172.445}{pxsys}{10.9091}{186} 
\wordat{316.684}{172.445}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{334.030}{172.445}{NewPXMI}{10.9091}{63} 
\glyphat{343.062}{172.445}{pxsys}{10.9091}{20} 
\wordat{354.037}{172.445}{zpl-Regular-lf-t1}{10.9090}{16.3637}{128}
\glyphat{370.404}{182.599}{pxsys}{10.9091}{112} 
\glyphat{378.695}{172.445}{NewPXMI}{10.9091}{29} 
\wordat{389.680}{172.445}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{404.877}{172.445}{pxsys}{10.9091}{185} 
\wordat{408.651}{172.445}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{414.324}{172.445}{NewPXMI}{10.9091}{45} 
\glyphat{422.986}{172.445}{pxsys}{10.9091}{186} 
\glyphat{427.088}{172.445}{NewPXMI}{10.9091}{150} 
\wordat{496.099}{172.445}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(4.2)}
\glyphat{202.218}{131.114}{pxsys}{10.9091}{106} 
\glyphat{205.382}{131.114}{pxsys}{10.9091}{66} 
\glyphat{214.349}{131.114}{pxsys}{10.9091}{106} 
\glyphat{220.545}{131.114}{pxsys}{10.9091}{20} 
\wordat{232.721}{139.399}{zpl-Regular-lf-t1}{10.9090}{16.3636}{256}
\glyphat{249.085}{149.001}{pxsys}{10.9091}{112} 
\glyphat{257.376}{139.399}{NewPXMI}{10.9091}{29} 
\wordat{268.361}{139.399}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{283.558}{139.399}{pxsys}{10.9091}{185} 
\wordat{287.332}{139.399}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{293.005}{139.399}{NewPXMI}{10.9091}{45} 
\glyphat{301.667}{139.399}{pxsys}{10.9091}{186} 
\wordat{255.881}{123.630}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{273.117}{123.630}{NewPXMI}{10.9091}{29} 
\glyphat{328.451}{131.114}{pxsys}{10.9091}{185} 
\glyphat{332.444}{131.114}{NewPXMI}{10.9091}{29} 
\glyphat{344.640}{131.114}{pxsys}{10.9091}{21} 
\wordat{355.626}{131.114}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{361.080}{131.114}{pxsys}{10.9091}{186} 
\glyphat{365.029}{131.114}{NewPXMI}{10.9091}{149} 
\wordat{496.091}{131.114}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(4.3)}
\wordat{79.032}{99.159}{zpl-Regular-lf-t1}{10.9090}{28.1127}{These}
\wordat{109.872}{99.159}{zpl-Regular-lf-t1}{10.9090}{36.2073}{bounds}
\wordat{148.807}{99.159}{zpl-Regular-lf-t1}{10.9090}{36.0109}{include}
\glyphat{187.872}{99.159}{NewPXMI}{10.9091}{63} 
\wordat{193.872}{103.119}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{201.385}{99.159}{pxmiaX}{10.9091}{61} 
\glyphat{211.934}{99.159}{NewPXMI}{10.9091}{29} 
\wordat{221.098}{99.159}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(312.486,605.285){\rule{9.382bp}{0.638bp}}
\put(347.872,597.766){\rule{26.396bp}{0.644bp}}
\put(269.805,572.502){\rule{9.382bp}{0.638bp}}
\put(305.191,564.983){\rule{26.396bp}{0.644bp}}
\put(317.881,282.691){\rule{9.382bp}{0.638bp}}
}
\layer{
\put(378.477,182.599){\rule{9.382bp}{0.638bp}}
\put(257.157,149.001){\rule{9.382bp}{0.638bp}}
\put(232.721,133.748){\rule{72.716bp}{0.644bp}}
}

\pdfbookmark[1]{4 Excess valuations of a progression}{heading4}
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(154.808,730.121){\hyperlink{sheet10}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(82.007,704.072){\hyperlink{sheet50}{\linkarea{\rule{12.901bp}{9.601bp}}}}
\put(98.370,704.252){\hyperlink{sheet48}{\linkarea{\rule{7.447bp}{9.689bp}}}}
\put(229.312,623.657){\hyperlink{sheet8}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(182.755,461.315){\hyperlink{sheet8}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(276.411,461.315){\hyperlink{sheet11}{\linkarea{\rule{8.582bp}{12.335bp}}}}
\put(124.148,195.164){\hyperlink{sheet11}{\linkarea{\rule{15.629bp}{13.043bp}}}}
}}
\finishsheet
\startsheet{12}
\layer{
\wordat{78.922}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{12}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.648}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.370}{751.561}{zpl-Bold-lf-t1}{10.9090}{16.3636}{4.1.}
\wordat{101.188}{751.561}{zpl-Bold-lf-t1}{10.9090}{42.5237}{Rational}
\wordat{146.439}{751.561}{zpl-Bold-lf-t1}{10.9090}{24.0218}{rows}
\wordat{78.825}{733.485}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{97.574}{733.485}{zpl-Regular-lf-t1}{10.9090}{47.8473}{specialize}
\wordat{148.426}{733.485}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{167.031}{733.485}{zpl-Regular-lf-t1}{10.9090}{26.5163}{input}
\wordat{196.563}{733.485}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{209.348}{733.485}{zpl-Regular-lf-t1}{10.9090}{35.5294}{Section}
\wordat{247.882}{733.485}{zpl-Regular-lf-t1}{10.9090}{5.5636}{2}
\wordat{256.450}{733.485}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{269.046}{733.485}{zpl-Regular-lf-t1}{10.9090}{31.1341}{obtain}
\wordat{303.184}{733.485}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{321.789}{733.485}{zpl-Regular-lf-t1}{10.9090}{36.0413}{explicit}
\wordat{360.835}{733.485}{zpl-Regular-lf-t1}{10.9090}{41.3379}{constant}
\wordat{405.177}{733.485}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{422.202}{733.485}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{440.795}{733.485}{zpl-Regular-lf-t1}{10.9090}{28.2410}{linear}
\wordat{472.041}{733.485}{zpl-Regular-lf-t1}{10.9090}{23.3339}{case.}
\wordat{500.148}{733.485}{zpl-Regular-lf-t1}{10.9090}{15.7563}{Let}
\glyphat{79.697}{719.394}{NewPXMI}{10.9091}{71} 
\glyphat{88.730}{719.394}{pxsys}{10.9091}{50} 
\glyphat{98.352}{719.394}{txmiaSTbb}{11.4873}{90} 
\wordat{105.361}{723.354}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{112.566}{719.394}{zpl-Regular-lf-t1}{10.9090}{11.1906}{be}
\wordat{126.478}{719.394}{zpl-Regular-lf-t1}{10.9090}{5.4218}{a}
\wordat{134.622}{719.394}{zpl-Regular-lf-t1}{10.9090}{39.3624}{nonzero}
\wordat{176.706}{719.394}{zpl-Regular-lf-t1}{10.9090}{18.9764}{row}
\wordat{198.404}{719.394}{zpl-Regular-lf-t1}{10.9090}{18.3583}{and}
\wordat{219.484}{719.394}{zpl-Regular-lf-t1}{10.9090}{11.8846}{let}
\glyphat{234.304}{719.394}{NewPXMI}{10.9091}{33} 
\wordat{243.200}{719.394}{zpl-Regular-lf-t1}{10.9090}{11.1906}{be}
\wordat{257.112}{719.394}{zpl-Regular-lf-t1}{10.9090}{11.7328}{an}
\wordat{271.567}{719.394}{zpl-Regular-lf-t1}{10.9090}{37.0852}{integral}
\wordat{311.374}{719.394}{zpl-Regular-lf-t1}{10.9090}{31.5658}{matrix}
\wordat{345.661}{719.394}{zpl-Regular-lf-t1}{10.9090}{22.2078}{with}
\wordat{370.591}{719.394}{zpl-Regular-lf-t1}{10.9090}{18.0655}{two}
\wordat{391.378}{719.394}{zpl-Regular-lf-t1}{10.9090}{40.9131}{columns}
\wordat{435.013}{719.394}{zpl-Regular-lf-t1}{10.9090}{50.9651}{containing}
\glyphat{489.022}{719.394}{NewPXMI}{10.9091}{71} 
\wordat{497.743}{719.394}{zpl-Regular-lf-t1}{10.9090}{10.0195}{as}
\wordat{510.484}{719.394}{zpl-Regular-lf-t1}{10.9090}{5.4218}{a}
\wordat{79.370}{705.303}{zpl-Regular-lf-t1}{10.9090}{19.0909}{row}
\wordat{97.315}{705.303}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{102.770}{705.303}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\wordat{127.839}{705.303}{zpl-Regular-lf-t1}{10.9090}{42.6655}{arbitrary}
\wordat{173.232}{705.303}{zpl-Regular-lf-t1}{10.9090}{49.6255}{additional}
\wordat{225.585}{705.303}{zpl-Regular-lf-t1}{10.9090}{23.5528}{rows}
\wordat{251.865}{705.303}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{273.061}{705.303}{zpl-Regular-lf-t1}{10.9090}{18.1745}{two}
\wordat{293.963}{705.303}{zpl-Regular-lf-t1}{10.9090}{21.5782}{final}
\wordat{318.268}{705.303}{zpl-Regular-lf-t1}{10.9090}{20.9455}{zero}
\wordat{341.941}{705.303}{zpl-Regular-lf-t1}{10.9090}{26.2800}{rows.}
\wordat{372.159}{705.303}{zpl-Regular-lf-t1}{10.9090}{16.7237}{Put}
\glyphat{126.873}{685.782}{NewPXMI}{10.9091}{34} 
\glyphat{140.858}{685.782}{pxmiaX}{10.9091}{61} 
\glyphat{151.408}{685.782}{NewPXMI}{10.9091}{30} 
\wordat{155.145}{684.146}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{162.052}{685.782}{pxsys}{10.9091}{184} 
\glyphat{171.990}{685.782}{NewPXMI}{10.9091}{33} 
\wordat{178.167}{690.287}{cmss10}{7.9700}{4.5775}{T}
\glyphat{183.536}{685.782}{NewPXMI}{10.9091}{33} 
\glyphat{190.038}{685.782}{NewPXMI}{10.9091}{150} 
\glyphat{206.042}{685.782}{NewPXMI}{10.9091}{31} 
\glyphat{213.405}{685.782}{pxmiaX}{10.9091}{61} 
\wordat{224.934}{690.080}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{224.934}{682.018}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{231.932}{685.782}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{248.950}{685.782}{zpl-Regular-lf-t1}{10.9090}{15.4473}{det}
\glyphat{266.645}{685.782}{NewPXMI}{10.9091}{34} 
\glyphat{277.925}{685.782}{NewPXMI}{10.9091}{150} 
\glyphat{293.710}{685.782}{NewPXMI}{10.9091}{40} 
\glyphat{300.103}{685.782}{pxsys}{10.9091}{185} 
\glyphat{304.205}{685.782}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{311.023}{685.782}{pxsys}{10.9091}{186} 
\glyphat{317.830}{685.782}{pxmiaX}{10.9091}{61} 
\wordat{329.352}{690.080}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{329.352}{682.018}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\wordat{336.351}{685.782}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{353.369}{685.782}{zpl-Regular-lf-t1}{10.9090}{15.4473}{det}
\glyphat{371.064}{685.782}{NewPXMI}{10.9091}{34} 
\glyphat{384.438}{685.782}{pxsys}{10.9091}{184} 
\wordat{395.362}{690.080}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{395.362}{682.018}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{402.360}{685.782}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{417.556}{685.782}{pxsys}{10.9091}{185} 
\glyphat{421.658}{685.782}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{428.913}{685.782}{NewPXMI}{10.9091}{34} 
\glyphat{439.866}{690.287}{pxsys}{7.9701}{0} 
\wordat{445.198}{690.287}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{450.008}{685.782}{NewPXMI_gnu}{10.9091}{13} 
\wordat{456.826}{690.287}{cmss10}{7.9700}{4.5775}{T}
\glyphat{461.977}{685.782}{pxsys}{10.9091}{186} 
}
\layer{
\glyphat{465.926}{685.782}{NewPXMI}{10.9091}{149} 
\wordat{496.090}{685.782}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(4.4)}
\wordat{78.945}{666.261}{zpl-Regular-lf-t1}{10.9090}{11.6073}{At}
\wordat{93.280}{666.261}{zpl-Regular-lf-t1}{10.9090}{21.8727}{each}
\wordat{117.880}{666.261}{zpl-Regular-lf-t1}{10.9090}{28.8982}{prime}
\glyphat{149.832}{666.261}{NewPXMI}{10.9091}{63} 
\wordat{158.560}{666.261}{zpl-Regular-lf-t1}{10.9090}{32.9564}{choose}
\wordat{194.243}{666.261}{zpl-Regular-lf-t1}{10.9090}{18.1746}{two}
\wordat{215.145}{666.261}{zpl-Regular-lf-t1}{10.9090}{33.6873}{integer}
\wordat{251.560}{666.261}{zpl-Regular-lf-t1}{10.9090}{23.5527}{rows}
\glyphat{278.167}{666.261}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{285.223}{664.625}{NewPXMI}{7.9701}{63} 
\glyphat{290.432}{666.261}{NewPXMI}{10.9091}{150} 
\glyphat{295.308}{666.261}{NewPXMI_gnu}{10.9091}{14} 
\glyphat{301.468}{664.625}{NewPXMI}{7.9701}{63} 
\wordat{309.077}{666.261}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{321.393}{666.261}{zpl-Regular-lf-t1}{10.9090}{59.6073}{determinant}
\wordat{383.728}{666.261}{zpl-Regular-lf-t1}{10.9090}{20.2582}{one,}
\wordat{406.713}{666.261}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\wordat{201.532}{638.603}{zpl-Regular-lf-t1}{10.9090}{15.4473}{det}
\glyphat{216.979}{638.603}{pxsys}{10.9091}{185} 
\glyphat{221.081}{638.603}{NewPXMI}{10.9091}{71} 
\glyphat{227.408}{638.603}{NewPXMI}{10.9091}{150} 
\glyphat{232.285}{638.603}{NewPXMI_gnu}{10.9091}{14} 
\glyphat{238.444}{636.966}{NewPXMI}{7.9701}{63} 
\glyphat{243.325}{638.603}{pxsys}{10.9091}{186} 
\glyphat{250.132}{638.603}{pxmiaX}{10.9091}{60} 
\wordat{260.463}{638.603}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{266.245}{638.603}{NewPXMI}{10.9091}{150} 
\glyphat{293.147}{638.603}{NewPXMI}{10.9091}{73} 
\glyphat{298.559}{636.966}{NewPXMI}{7.9701}{63} 
\glyphat{306.471}{638.603}{pxmiaX}{10.9091}{61} 
\wordat{317.995}{647.684}{zpl-Regular-lf-t1}{10.9090}{15.4473}{det}
\glyphat{333.442}{647.684}{pxsys}{10.9091}{185} 
\glyphat{337.544}{647.684}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{344.602}{646.047}{NewPXMI}{7.9701}{63} 
\glyphat{349.811}{647.684}{NewPXMI}{10.9091}{150} 
\glyphat{354.906}{647.684}{NewPXMI}{10.9091}{71} 
\glyphat{360.906}{647.684}{pxsys}{10.9091}{186} 
\wordat{318.552}{631.026}{zpl-Regular-lf-t1}{10.9090}{15.4473}{det}
\glyphat{333.999}{631.026}{pxsys}{10.9091}{185} 
\glyphat{338.101}{631.026}{NewPXMI}{10.9091}{71} 
\glyphat{344.428}{631.026}{NewPXMI}{10.9091}{150} 
\glyphat{349.305}{631.026}{NewPXMI_gnu}{10.9091}{14} 
\glyphat{355.463}{629.390}{NewPXMI}{7.9701}{63} 
\glyphat{360.345}{631.026}{pxsys}{10.9091}{186} 
\glyphat{368.902}{638.603}{pxsys}{10.9091}{50} 
\glyphat{378.524}{638.603}{txmiaSTbb}{11.4873}{90} 
\glyphat{385.775}{636.966}{NewPXMI}{7.9701}{63} 
\glyphat{390.831}{638.603}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{610.797}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\wordat{97.309}{610.797}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{104.857}{610.797}{zpl-Regular-lf-t1}{10.9090}{24.4074}{finite}
\wordat{131.467}{610.797}{zpl-Regular-lf-t1}{10.9090}{13.1391}{set}
\glyphat{146.925}{610.797}{NewPXMI}{10.9091}{37} 
\wordat{156.341}{610.797}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{167.941}{610.797}{zpl-Regular-lf-t1}{10.9090}{32.8532}{primes}
\wordat{203.007}{610.797}{zpl-Regular-lf-t1}{10.9090}{32.2973}{choose}
\wordat{237.506}{610.797}{zpl-Regular-lf-t1}{10.9090}{37.5358}{integers}
\glyphat{277.798}{610.797}{NewPXMI}{10.9091}{58} 
\glyphat{283.208}{609.160}{NewPXMI}{7.9701}{63} 
\glyphat{291.120}{610.797}{pxsys}{10.9091}{21} 
\wordat{302.105}{610.797}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{309.763}{610.797}{zpl-Regular-lf-t1}{10.9090}{21.9485}{such}
\wordat{333.914}{610.797}{zpl-Regular-lf-t1}{10.9090}{18.7091}{that}
\glyphat{355.152}{610.797}{NewPXMI}{10.9091}{73} 
\glyphat{360.562}{609.160}{NewPXMI}{7.9701}{63} 
\glyphat{368.474}{610.797}{pxsys}{10.9091}{50} 
\glyphat{378.423}{610.797}{NewPXMI}{10.9091}{63} 
\glyphat{384.819}{614.962}{NewPXMI}{7.9701}{58} 
\glyphat{388.779}{613.767}{NewPXMI}{6.0772}{63} 
\glyphat{393.118}{610.797}{txmiaSTbb}{11.4873}{90} 
\glyphat{400.371}{609.160}{NewPXMI}{7.9701}{63} 
\wordat{405.253}{610.797}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{411.689}{610.797}{zpl-Regular-lf-t1}{10.9090}{16.3892}{Put}
\glyphat{430.394}{610.797}{NewPXMI}{10.9091}{70} 
\glyphat{438.837}{609.160}{NewPXMI}{7.9701}{63} 
\glyphat{446.749}{610.797}{pxmiaX}{10.9091}{61} 
\glyphat{457.080}{610.797}{pxsys}{10.9091}{185} 
\glyphat{461.400}{610.797}{NewPXMI}{10.9091}{58} 
\glyphat{466.807}{609.160}{NewPXMI}{7.9701}{63} 
\glyphat{472.954}{610.797}{pxsys}{10.9091}{0} 
\wordat{481.518}{610.797}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{486.972}{610.797}{pxsys}{10.9091}{186} 
\wordat{492.569}{610.797}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{509.903}{610.797}{NewPXMI}{10.9091}{63} 
\wordat{79.370}{596.706}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\glyphat{96.159}{596.706}{NewPXMI}{10.9091}{63} 
\glyphat{105.192}{596.706}{pxsys}{10.9091}{50} 
\glyphat{114.923}{596.706}{NewPXMI}{10.9091}{37} 
\wordat{124.861}{596.706}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{146.166}{596.706}{NewPXMI}{10.9091}{70} 
\glyphat{154.604}{595.069}{NewPXMI}{7.9701}{63} 
\glyphat{162.516}{596.706}{pxmiaX}{10.9091}{61} 
\wordat{172.847}{596.706}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{181.029}{596.706}{zpl-Regular-lf-t1}{10.9090}{50.4655}{otherwise.}
\wordat{235.432}{596.706}{zpl-Regular-lf-t1}{10.9090}{26.5746}{Write}
\glyphat{264.516}{596.706}{NewPXMI}{10.9091}{44} 
\glyphat{278.894}{596.706}{pxmiaX}{10.9091}{61} 
\glyphat{289.217}{604.751}{txexs}{11.4873}{205} 
}
\layer{
\glyphat{298.740}{594.174}{NewPXMI}{7.9701}{63} 
\glyphat{305.549}{596.706}{NewPXMI}{10.9091}{70} 
\glyphat{313.992}{595.069}{NewPXMI}{7.9701}{63} 
\wordat{318.873}{596.706}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{576.488}{zpl-Bold-lf-t1}{10.9090}{40.5522}{Spectral}
\wordat{122.647}{576.488}{zpl-Bold-lf-t1}{10.9090}{27.0166}{input}
\wordat{152.377}{576.488}{zpl-Bold-lf-t1}{10.9090}{13.6227}{4.2}
\wordat{168.724}{576.488}{zpl-Regular-lf-t1}{10.9090}{43.9960}{(Rational}
\wordat{215.434}{576.488}{zpl-Regular-lf-t1}{10.9090}{20.1290}{case}
\wordat{238.287}{576.488}{zpl-Regular-lf-t1}{10.9090}{9.5795}{of}
\wordat{250.581}{576.488}{zpl-Regular-lf-t1}{10.9090}{3.6291}{[}
\wordat{254.211}{576.488}{zpl-Regular-lf-t1}{10.9090}{10.9091}{28}
\wordat{265.120}{576.488}{zpl-Regular-lf-t1}{10.9090}{7.2582}{])}
\wordat{272.378}{576.488}{zpl-Bold-lf-t1}{10.9090}{2.7245}{.}
\wordat{280.007}{576.488}{zpl-Italic-lf-t1}{10.9090}{13.9279}{Let}
\glyphat{296.441}{576.488}{NewPXMI}{10.9091}{41} 
\glyphat{306.837}{576.488}{pxsys}{10.9091}{21} 
\wordat{317.823}{576.488}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{325.992}{576.488}{zpl-Italic-lf-t1}{10.9090}{16.3473}{and}
\glyphat{345.276}{576.488}{NewPXMI}{10.9091}{39} 
\glyphat{355.912}{576.488}{pxmiaX}{10.9091}{61} 
\glyphat{366.025}{576.488}{NewPXMI}{10.9091}{41} 
\glyphat{375.789}{576.488}{pxsys}{10.9091}{0} 
\wordat{385.498}{576.488}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{390.950}{576.488}{zpl-Italic-lf-t1}{10.9090}{2.7245}{.}
\wordat{397.609}{576.488}{zpl-Italic-lf-t1}{10.9090}{36.3346}{Suppose}
\wordat{436.668}{576.488}{zpl-Italic-lf-t1}{10.9090}{21.2515}{there}
\wordat{460.633}{576.488}{zpl-Italic-lf-t1}{10.9090}{24.4992}{exists}
\glyphat{487.961}{576.488}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{497.517}{576.488}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{508.306}{576.488}{NewPXMI}{10.9091}{39} 
\wordat{79.370}{562.397}{zpl-Italic-lf-t1}{10.9090}{19.9855}{such}
\wordat{102.083}{562.397}{zpl-Italic-lf-t1}{10.9090}{17.2909}{that}
\wordat{122.101}{562.397}{zpl-Italic-lf-t1}{10.9090}{11.9564}{for}
\wordat{136.785}{562.397}{zpl-Italic-lf-t1}{10.9090}{23.6400}{every}
\wordat{163.152}{562.397}{zpl-Italic-lf-t1}{10.9090}{34.2655}{rational}
\wordat{200.145}{562.397}{zpl-Italic-lf-t1}{10.9090}{16.3746}{line}
\glyphat{219.028}{562.397}{NewPXMI}{10.9091}{42} 
\wordat{231.116}{562.397}{zpl-Italic-lf-t1}{10.9090}{34.6582}{through}
\wordat{268.501}{562.397}{zpl-Italic-lf-t1}{10.9090}{13.0582}{the}
\wordat{284.287}{562.397}{zpl-Italic-lf-t1}{10.9090}{29.4000}{origin,}
\glyphat{247.362}{541.227}{NewPXMI}{10.9091}{44} 
\glyphat{258.707}{541.227}{pxsys}{10.9091}{157} 
\wordat{263.987}{541.227}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{271.864}{541.227}{pxsys}{10.9091}{0} 
\glyphat{287.666}{552.987}{txexs}{11.4873}{213} 
\glyphat{281.827}{527.876}{NewPXMI}{7.9701}{63} 
\wordat{286.211}{527.876}{zpl-Regular-lf-t1}{7.9700}{1.9925}{:}
\glyphat{288.442}{527.876}{NewPXMI_gnu}{7.9701}{13} 
\glyphat{293.606}{526.680}{NewPXMI}{6.0772}{63} 
\glyphat{297.447}{527.876}{pxsys}{7.9701}{50} 
\glyphat{302.102}{527.876}{NewPXMI}{7.9701}{42} 
\glyphat{310.867}{541.227}{NewPXMI}{10.9091}{70} 
\glyphat{319.310}{539.591}{NewPXMI}{7.9701}{63} 
\glyphat{327.222}{541.227}{pxsys}{10.9091}{21} 
\glyphat{338.317}{541.227}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{344.786}{541.227}{NewPXMI}{10.9091}{149} 
\wordat{496.095}{541.227}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(4.5)}
\wordat{78.705}{509.484}{zpl-Italic-lf-t1}{10.9090}{22.4291}{Then}
\glyphat{204.575}{507.153}{txexs}{11.4873}{213} 
\glyphat{205.020}{482.042}{NewPXMI}{7.9701}{63} 
\glyphat{209.404}{482.042}{pxsys}{7.9701}{50} 
\glyphat{214.297}{482.042}{NewPXMI}{7.9701}{37} 
\glyphat{221.699}{495.393}{NewPXMI}{10.9091}{70} 
\glyphat{230.141}{493.757}{NewPXMI}{7.9701}{63} 
\glyphat{235.942}{504.153}{txexs}{11.4873}{0} 
\wordat{241.358}{495.393}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{258.158}{495.393}{NewPXMI}{10.9091}{41} 
\glyphat{267.943}{495.393}{pxsys}{10.9091}{0} 
\glyphat{277.773}{495.393}{NewPXMI}{10.9091}{40} 
\glyphat{284.165}{495.393}{pxsys}{10.9091}{185} 
\glyphat{288.267}{495.393}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{295.325}{493.757}{NewPXMI}{7.9701}{63} 
\glyphat{300.207}{495.393}{pxsys}{10.9091}{186} 
\glyphat{304.211}{504.153}{txexs}{11.4873}{1} 
\glyphat{311.528}{495.393}{pxsys}{10.9091}{20} 
\glyphat{322.732}{495.393}{NewPXMI}{10.9091}{39} 
\glyphat{331.251}{504.153}{txexs}{11.4873}{0} 
\glyphat{335.176}{495.393}{NewPXMI}{10.9091}{31} 
\glyphat{341.940}{495.393}{pxsys}{10.9091}{184} 
\wordat{351.660}{495.393}{zpl-Regular-lf-t1}{10.9090}{5.4546}{6}
\wordat{358.936}{495.393}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{375.736}{495.393}{NewPXMI}{10.9091}{41} 
\glyphat{383.327}{504.153}{txexs}{11.4873}{1} 
\glyphat{387.788}{495.393}{NewPXMI}{10.9091}{149} 
\wordat{496.094}{495.393}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(4.6)}
\wordat{79.370}{457.629}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.625}{457.629}{zpl-Regular-lf-t1}{10.9090}{21.9805}{Take}
\glyphat{134.706}{457.629}{NewPXMI}{10.9091}{32} 
\glyphat{145.517}{457.629}{pxmiaX}{10.9091}{61} 
\glyphat{155.848}{457.629}{txmiaSTbb}{11.4873}{81} 
\glyphat{164.131}{457.629}{pxsys}{10.9091}{185} 
\glyphat{168.232}{457.629}{NewPXMI}{10.9091}{56} 
\glyphat{171.811}{457.629}{pxsys}{10.9091}{186} 
\wordat{175.588}{457.629}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{181.917}{457.629}{zpl-Regular-lf-t1}{10.9090}{14.5396}{All}
\wordat{198.338}{457.629}{zpl-Regular-lf-t1}{10.9090}{50.0228}{conjugates}
\wordat{250.243}{457.629}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\glyphat{261.845}{457.629}{NewPXMI}{10.9091}{71} 
\wordat{269.726}{457.629}{zpl-Regular-lf-t1}{10.9090}{20.2914}{may}
}
\layer{
\wordat{291.899}{457.629}{zpl-Regular-lf-t1}{10.9090}{16.1005}{use}
\wordat{309.881}{457.629}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{317.108}{457.629}{zpl-Regular-lf-t1}{10.9090}{28.0423}{single}
\wordat{347.032}{457.629}{zpl-Regular-lf-t1}{10.9090}{18.7091}{row}
\wordat{367.623}{457.629}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\glyphat{379.115}{457.629}{NewPXMI}{10.9091}{33} 
\wordat{385.289}{457.629}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{391.618}{457.629}{zpl-Regular-lf-t1}{10.9090}{22.0768}{Both}
\wordat{415.576}{457.629}{zpl-Regular-lf-t1}{10.9090}{39.9840}{complex}
\wordat{457.442}{457.629}{zpl-Regular-lf-t1}{10.9090}{58.4687}{embeddings}
\wordat{79.370}{443.538}{zpl-Regular-lf-t1}{10.9090}{20.0110}{give}
\wordat{102.105}{443.538}{zpl-Regular-lf-t1}{10.9090}{15.1569}{the}
\wordat{119.987}{443.538}{zpl-Regular-lf-t1}{10.9090}{31.4706}{matrix}
\wordat{154.182}{443.538}{zpl-Regular-lf-t1}{10.9090}{9.4379}{in}
\wordat{166.346}{443.538}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{169.979}{443.538}{zpl-Regular-lf-t1}{10.9090}{13.6364}{4.4}
\wordat{183.615}{443.538}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{187.248}{443.538}{zpl-Regular-lf-t1}{10.9090}{2.7027}{.}
\wordat{193.886}{443.538}{zpl-Regular-lf-t1}{10.9090}{11.5028}{At}
\wordat{208.113}{443.538}{zpl-Regular-lf-t1}{10.9090}{21.6759}{each}
\glyphat{232.623}{443.538}{NewPXMI}{10.9091}{69} 
\glyphat{241.656}{443.538}{pxsys}{10.9091}{106} 
\glyphat{248.179}{443.538}{NewPXMI}{10.9091}{63} 
\wordat{256.900}{443.538}{zpl-Regular-lf-t1}{10.9090}{16.2812}{use}
\wordat{275.906}{443.538}{zpl-Regular-lf-t1}{10.9090}{15.1569}{the}
\wordat{293.787}{443.538}{zpl-Regular-lf-t1}{10.9090}{44.7031}{indicated}
\wordat{341.214}{443.538}{zpl-Regular-lf-t1}{10.9090}{26.0435}{rows,}
\glyphat{370.093}{443.538}{NewPXMI}{10.9091}{70} 
\glyphat{378.377}{441.902}{NewPXMI}{7.9701}{69} 
\glyphat{386.289}{443.538}{pxmiaX}{10.9091}{61} 
\glyphat{396.729}{443.538}{NewPXMI}{10.9091}{70} 
\glyphat{405.169}{441.902}{NewPXMI}{7.9701}{63} 
\wordat{412.776}{443.538}{zpl-Regular-lf-t1}{10.9090}{18.3029}{and}
\glyphat{433.695}{443.538}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{440.637}{441.902}{NewPXMI}{7.9701}{69} 
\glyphat{448.549}{443.538}{pxmiaX}{10.9091}{61} 
\wordat{458.880}{443.538}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{464.332}{443.538}{zpl-Regular-lf-t1}{10.9090}{2.7027}{.}
\wordat{470.970}{443.538}{zpl-Regular-lf-t1}{10.9090}{15.9137}{For}
\glyphat{489.936}{443.538}{NewPXMI}{10.9091}{63} 
\glyphat{498.969}{443.538}{pxsys}{10.9091}{50} 
\glyphat{508.700}{443.538}{NewPXMI}{10.9091}{37} 
\wordat{78.912}{429.447}{zpl-Regular-lf-t1}{10.9090}{24.8564}{write}
\glyphat{106.613}{429.447}{NewPXMI}{10.9091}{73} 
\glyphat{112.023}{427.810}{NewPXMI}{7.9701}{63} 
\glyphat{119.935}{429.447}{pxmiaX}{10.9091}{61} 
\glyphat{130.593}{429.447}{NewPXMI}{10.9091}{63} 
\glyphat{136.989}{433.612}{NewPXMI}{7.9701}{58} 
\glyphat{140.949}{432.417}{NewPXMI}{6.0772}{63} 
\glyphat{145.833}{429.447}{NewPXMI}{10.9091}{72} 
\wordat{154.351}{429.447}{zpl-Regular-lf-t1}{10.9090}{21.8950}{with}
\glyphat{179.312}{429.447}{NewPXMI}{10.9091}{72} 
\glyphat{188.345}{429.447}{pxsys}{10.9091}{50} 
\glyphat{197.967}{429.447}{txmiaSTbb}{11.4873}{81} 
\glyphat{208.213}{429.447}{pxsys}{10.9091}{92} 
\glyphat{217.671}{429.447}{txmiaSTbb}{11.4873}{90} 
\glyphat{224.927}{427.810}{NewPXMI}{7.9701}{63} 
\wordat{229.809}{429.447}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{236.352}{429.447}{zpl-Regular-lf-t1}{10.9090}{23.6056}{Parts}
\wordat{262.470}{429.447}{zpl-Regular-lf-t1}{10.9090}{10.2312}{(i)}
\wordat{275.224}{429.447}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{295.836}{429.447}{zpl-Regular-lf-t1}{10.9090}{16.4533}{(iii)}
\wordat{314.813}{429.447}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{326.722}{429.447}{zpl-Regular-lf-t1}{10.9090}{35.8788}{Lemma}
\wordat{365.124}{429.447}{zpl-Regular-lf-t1}{10.9090}{13.3636}{2.1}
\wordat{381.000}{429.447}{zpl-Regular-lf-t1}{10.9090}{19.7782}{give}
\glyphat{403.301}{429.447}{pxsys}{10.9091}{106} 
\glyphat{406.683}{429.447}{NewPXMI}{10.9091}{25} 
\glyphat{415.716}{429.447}{pxsys}{10.9091}{185} 
\glyphat{419.817}{429.447}{NewPXMI}{10.9091}{73} 
\glyphat{425.227}{427.810}{NewPXMI}{7.9701}{63} 
\glyphat{430.109}{429.447}{pxsys}{10.9091}{186} 
\glyphat{433.884}{429.447}{pxsys}{10.9091}{106} 
\glyphat{437.286}{427.810}{NewPXMI}{7.9701}{63} 
\glyphat{445.198}{429.447}{pxsys}{10.9091}{20} 
\glyphat{456.511}{429.447}{NewPXMI}{10.9091}{63} 
\wordat{462.508}{433.612}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{466.493}{433.612}{pxsys}{7.9701}{0} 
\glyphat{472.224}{433.612}{NewPXMI}{7.9701}{58} 
\glyphat{476.184}{432.417}{NewPXMI}{6.0772}{63} 
\glyphat{483.553}{429.447}{pxmiaX}{10.9091}{61} 
\glyphat{494.211}{429.447}{NewPXMI}{10.9091}{52} 
\glyphat{499.216}{433.612}{pxsys}{7.9701}{0} 
\glyphat{504.628}{433.612}{NewPXMI}{7.9701}{70} 
\glyphat{510.803}{432.417}{NewPXMI}{6.0772}{63} 
\wordat{515.142}{429.447}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{79.370}{415.356}{zpl-Regular-lf-t1}{10.9090}{49.6896}{Elsewhere}
\wordat{131.792}{415.356}{zpl-Regular-lf-t1}{10.9090}{19.8366}{part}
\wordat{154.372}{415.356}{zpl-Regular-lf-t1}{10.9090}{10.4191}{(i)}
\wordat{167.524}{415.356}{zpl-Regular-lf-t1}{10.9090}{35.6123}{suffices}
\wordat{205.869}{415.356}{zpl-Regular-lf-t1}{10.9090}{13.7071}{for}
\wordat{222.316}{415.356}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{225.949}{415.356}{zpl-Regular-lf-t1}{10.9090}{13.6364}{2.4}
\wordat{239.585}{415.356}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{243.218}{415.356}{zpl-Regular-lf-t1}{10.9090}{2.7218}{.}
\wordat{249.903}{415.356}{zpl-Regular-lf-t1}{10.9090}{28.1000}{Every}
\glyphat{280.959}{415.356}{NewPXMI}{10.9091}{32} 
\wordat{288.738}{415.356}{zpl-Regular-lf-t1}{10.9090}{21.5133}{-line}
\wordat{312.984}{415.356}{zpl-Regular-lf-t1}{10.9090}{9.5699}{of}
\wordat{325.297}{415.356}{zpl-Regular-lf-t1}{10.9090}{37.9204}{positive}
}
\layer{
\wordat{365.951}{415.356}{zpl-Regular-lf-t1}{10.9090}{32.9667}{weight}
\wordat{401.650}{415.356}{zpl-Regular-lf-t1}{10.9090}{7.7844}{is}
\wordat{412.178}{415.356}{zpl-Regular-lf-t1}{10.9090}{41.1430}{spanned}
\wordat{456.054}{415.356}{zpl-Regular-lf-t1}{10.9090}{11.7473}{by}
\wordat{470.534}{415.356}{zpl-Regular-lf-t1}{10.9090}{5.4436}{a}
\wordat{478.710}{415.356}{zpl-Regular-lf-t1}{10.9090}{37.1910}{rational}
\wordat{79.370}{401.265}{zpl-Regular-lf-t1}{10.9090}{18.7473}{row}
\wordat{96.971}{401.265}{zpl-Regular-lf-t1}{10.9090}{2.6782}{,}
\wordat{102.370}{401.265}{zpl-Regular-lf-t1}{10.9090}{10.3913}{so}
\wordat{115.491}{401.265}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{119.124}{401.265}{zpl-Regular-lf-t1}{10.9090}{13.6364}{4.5}
\wordat{132.760}{401.265}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{139.120}{401.265}{zpl-Regular-lf-t1}{10.9090}{34.7093}{implies}
\wordat{176.552}{401.265}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{180.185}{401.265}{zpl-Regular-lf-t1}{10.9090}{13.6364}{2.5}
\wordat{193.821}{401.265}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{200.182}{401.265}{zpl-Regular-lf-t1}{10.9090}{11.5483}{by}
\glyphat{214.462}{409.310}{txexs}{11.4873}{205} 
\glyphat{223.825}{398.733}{NewPXMI}{7.9701}{69} 
\glyphat{228.209}{398.733}{pxsys}{7.9701}{106} 
\glyphat{230.759}{398.733}{NewPXMI}{7.9701}{63} 
\glyphat{237.677}{401.265}{NewPXMI}{10.9091}{61} 
\glyphat{244.041}{399.628}{NewPXMI}{7.9701}{69} 
\glyphat{251.953}{401.265}{pxmiaX}{10.9091}{61} 
\wordat{262.284}{401.265}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{267.735}{401.265}{zpl-Regular-lf-t1}{10.9090}{2.6782}{.}
\wordat{274.355}{401.265}{zpl-Regular-lf-t1}{10.9090}{25.5713}{Lines}
\wordat{302.648}{401.265}{zpl-Regular-lf-t1}{10.9090}{9.4165}{of}
\wordat{314.796}{401.265}{zpl-Regular-lf-t1}{10.9090}{20.5685}{zero}
\wordat{338.086}{401.265}{zpl-Regular-lf-t1}{10.9090}{32.4381}{weight}
\wordat{373.245}{401.265}{zpl-Regular-lf-t1}{10.9090}{18.8651}{also}
\wordat{394.842}{401.265}{zpl-Regular-lf-t1}{10.9090}{30.5741}{satisfy}
\wordat{428.137}{401.265}{zpl-Regular-lf-t1}{10.9090}{9.2879}{it.}
\wordat{441.367}{401.265}{zpl-Regular-lf-t1}{10.9090}{30.0171}{Apply}
\wordat{474.106}{401.265}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{477.739}{401.265}{zpl-Regular-lf-t1}{10.9090}{13.6364}{2.6}
\wordat{491.375}{401.265}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{495.008}{401.265}{zpl-Regular-lf-t1}{10.9090}{2.6782}{.}
\put(508.596,401.265){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{375.601}{zpl-Bold-lf-t1}{10.9090}{16.3636}{4.2.}
\wordat{101.188}{375.601}{zpl-Bold-lf-t1}{10.9090}{34.5382}{Choice}
\wordat{138.454}{375.601}{zpl-Bold-lf-t1}{10.9090}{10.3091}{of}
\wordat{151.490}{375.601}{zpl-Bold-lf-t1}{10.9090}{15.9709}{the}
\wordat{170.188}{375.601}{zpl-Bold-lf-t1}{10.9090}{19.1782}{row}
\wordat{192.094}{375.601}{zpl-Bold-lf-t1}{10.9090}{18.7855}{and}
\wordat{213.606}{375.601}{zpl-Bold-lf-t1}{10.9090}{15.9709}{the}
\wordat{232.305}{375.601}{zpl-Bold-lf-t1}{10.9090}{31.7236}{metric}
\wordat{79.370}{357.524}{zpl-Italic-lf-t1}{10.9090}{23.4109}{Proof}
\wordat{105.508}{357.524}{zpl-Italic-lf-t1}{10.9090}{7.8764}{of}
\wordat{116.112}{357.524}{zpl-Italic-lf-t1}{10.9090}{37.9091}{Theorem}
\wordat{156.748}{357.524}{zpl-Italic-lf-t1}{10.9090}{13.6364}{4.1}
\wordat{170.385}{357.524}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{178.566}{357.524}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\glyphat{198.836}{357.524}{NewPXMI}{10.9091}{29} 
\glyphat{212.331}{357.524}{pxmiaX}{10.9091}{61} 
\wordat{223.971}{357.524}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{233.089}{357.524}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{252.350}{357.524}{zpl-Regular-lf-t1}{10.9090}{21.2531}{sum}
\wordat{277.275}{357.524}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{288.892}{357.524}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{301.755}{357.524}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\wordat{329.503}{357.524}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{346.958}{357.524}{NewPXMI}{10.9091}{48} 
\wordat{352.343}{357.524}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{361.879}{357.524}{zpl-Regular-lf-t1}{10.9090}{39.9580}{Assume}
\glyphat{405.724}{357.524}{NewPXMI}{10.9091}{29} 
\glyphat{419.219}{357.524}{pxsys}{10.9091}{21} 
\wordat{431.513}{357.524}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{436.965}{357.524}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{443.652}{357.524}{zpl-Regular-lf-t1}{10.9090}{10.7935}{so}
\glyphat{458.545}{357.524}{NewPXMI}{10.9091}{48} 
\glyphat{464.261}{357.524}{NewPXMI}{10.9091}{150} 
\glyphat{469.465}{357.524}{NewPXMI}{10.9091}{64} 
\glyphat{475.389}{357.524}{NewPXMI}{10.9091}{150} 
\glyphat{480.363}{357.524}{NewPXMI}{10.9091}{29} 
\glyphat{493.869}{357.524}{pxsys}{10.9091}{20} 
\glyphat{506.371}{357.524}{NewPXMI}{10.9091}{45} 
\wordat{515.033}{357.524}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{79.370}{343.433}{zpl-Regular-lf-t1}{10.9090}{35.8473}{Choose}
\glyphat{118.272}{343.433}{NewPXMI}{10.9091}{71} 
\glyphat{127.305}{343.433}{pxmiaX}{10.9091}{61} 
\glyphat{137.636}{343.433}{pxsys}{10.9091}{185} 
\glyphat{141.846}{343.433}{NewPXMI}{10.9091}{64} 
\glyphat{147.770}{343.433}{NewPXMI}{10.9091}{150} 
\glyphat{152.526}{343.433}{pxsys}{10.9091}{0} 
\glyphat{160.261}{343.433}{NewPXMI}{10.9091}{48} 
\glyphat{165.650}{343.433}{pxsys}{10.9091}{186} 
\wordat{172.152}{343.433}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{193.348}{343.433}{zpl-Regular-lf-t1}{10.9090}{20.1927}{take}
\wordat{216.268}{343.433}{zpl-Regular-lf-t1}{10.9090}{10.0800}{as}
\wordat{229.076}{343.433}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{247.097}{343.433}{zpl-Regular-lf-t1}{10.9090}{39.6000}{nonzero}
\wordat{289.425}{343.433}{zpl-Regular-lf-t1}{10.9090}{23.5527}{rows}
\wordat{315.705}{343.433}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{328.239}{343.433}{NewPXMI}{10.9091}{33} 
\glyphat{188.804}{323.913}{pxsys}{10.9091}{185} 
\glyphat{193.015}{323.913}{NewPXMI}{10.9091}{64} 
\glyphat{198.939}{323.913}{NewPXMI}{10.9091}{150} 
\glyphat{203.706}{323.913}{pxsys}{10.9091}{0} 
\glyphat{211.440}{323.913}{NewPXMI}{10.9091}{48} 
}
\layer{
\glyphat{216.830}{323.913}{pxsys}{10.9091}{186} 
\glyphat{220.931}{323.913}{NewPXMI}{10.9091}{150} 
\glyphat{236.597}{323.913}{pxsys}{10.9091}{185} 
\glyphat{240.808}{323.913}{NewPXMI}{10.9091}{48} 
\glyphat{246.524}{323.913}{NewPXMI}{10.9091}{150} 
\glyphat{251.728}{323.913}{NewPXMI}{10.9091}{64} 
\glyphat{257.324}{323.913}{pxsys}{10.9091}{186} 
\glyphat{261.426}{323.913}{NewPXMI}{10.9091}{150} 
\glyphat{277.102}{323.913}{pxsys}{10.9091}{185} 
\wordat{280.877}{323.913}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{286.659}{323.913}{NewPXMI}{10.9091}{150} 
\glyphat{291.633}{323.913}{NewPXMI}{10.9091}{29} 
\glyphat{300.797}{323.913}{pxsys}{10.9091}{186} 
\glyphat{304.899}{323.913}{NewPXMI}{10.9091}{150} 
\glyphat{320.575}{323.913}{pxsys}{10.9091}{185} 
\wordat{324.350}{323.913}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{330.131}{323.913}{NewPXMI}{10.9091}{150} 
\glyphat{335.335}{323.913}{NewPXMI}{10.9091}{48} 
\glyphat{340.942}{323.913}{NewPXMI}{10.9091}{29} 
\glyphat{350.106}{323.913}{pxsys}{10.9091}{186} 
\glyphat{354.208}{323.913}{NewPXMI}{10.9091}{150} 
\glyphat{369.873}{323.913}{pxsys}{10.9091}{185} 
\wordat{373.648}{323.913}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{379.430}{323.913}{NewPXMI}{10.9091}{150} 
\glyphat{384.633}{323.913}{NewPXMI}{10.9091}{64} 
\glyphat{390.448}{323.913}{NewPXMI}{10.9091}{29} 
\glyphat{399.611}{323.913}{pxsys}{10.9091}{186} 
\glyphat{403.560}{323.913}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{304.392}{zpl-Regular-lf-t1}{10.9090}{14.5091}{Set}
\glyphat{96.825}{304.392}{NewPXMI}{10.9091}{24} 
\glyphat{107.788}{304.392}{pxmiaX}{10.9091}{61} 
\wordat{118.119}{304.392}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{125.995}{304.392}{pxsys}{10.9091}{184} 
\glyphat{136.152}{304.392}{NewPXMI}{10.9091}{48} 
\wordat{141.541}{308.352}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{148.448}{304.392}{pxsys}{10.9091}{184} 
\glyphat{158.604}{304.392}{NewPXMI}{10.9091}{64} 
\wordat{164.203}{308.352}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{168.686}{304.392}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{174.359}{304.392}{NewPXMI}{10.9091}{25} 
\wordat{182.846}{302.756}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{190.360}{304.392}{pxmiaX}{10.9091}{61} 
\wordat{200.691}{304.392}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{208.567}{304.392}{pxsys}{10.9091}{184} 
\glyphat{218.505}{304.392}{NewPXMI}{10.9091}{29} 
\wordat{227.671}{308.352}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{234.881}{304.392}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{256.296}{304.392}{NewPXMI}{10.9091}{22} 
\glyphat{264.441}{302.756}{NewPXMI}{7.9701}{45} 
\glyphat{274.297}{304.392}{pxmiaX}{10.9091}{61} 
\wordat{284.628}{304.392}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{299.824}{304.392}{pxsys}{10.9091}{185} 
\wordat{303.599}{304.392}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{309.272}{304.392}{NewPXMI}{10.9091}{45} 
\glyphat{317.933}{304.392}{pxsys}{10.9091}{186} 
\wordat{321.708}{304.392}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{328.373}{304.392}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{349.362}{304.392}{zpl-Regular-lf-t1}{10.9090}{24.3600}{cross}
\wordat{376.450}{304.392}{zpl-Regular-lf-t1}{10.9090}{27.4582}{terms}
\wordat{406.635}{304.392}{zpl-Regular-lf-t1}{10.9090}{32.6182}{cancel,}
\wordat{441.981}{304.392}{zpl-Regular-lf-t1}{10.9090}{30.9928}{giving}
\glyphat{159.141}{282.983}{NewPXMI}{10.9091}{34} 
\glyphat{173.126}{282.983}{pxmiaX}{10.9091}{61} 
\wordat{183.457}{282.983}{zpl-Regular-lf-t1}{10.9090}{21.3600}{diag}
\glyphat{204.817}{282.983}{pxsys}{10.9091}{185} 
\glyphat{208.810}{282.983}{NewPXMI}{10.9091}{24} 
\glyphat{217.068}{282.983}{NewPXMI}{10.9091}{150} 
\glyphat{222.043}{282.983}{NewPXMI}{10.9091}{24} 
\glyphat{230.192}{282.983}{NewPXMI}{10.9091}{25} 
\wordat{238.681}{281.347}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{243.164}{282.983}{pxsys}{10.9091}{186} 
\glyphat{247.266}{282.983}{NewPXMI}{10.9091}{150} 
\glyphat{274.179}{282.983}{NewPXMI}{10.9091}{31} 
\glyphat{281.542}{282.983}{pxmiaX}{10.9091}{61} 
\wordat{291.873}{282.983}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{307.070}{282.983}{pxsys}{10.9091}{185} 
\glyphat{311.062}{282.983}{NewPXMI}{10.9091}{24} 
\glyphat{318.996}{293.603}{txexs}{11.4873}{112} 
\glyphat{327.625}{282.984}{NewPXMI}{10.9091}{25} 
\wordat{336.112}{281.347}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{340.595}{282.984}{pxsys}{10.9091}{186} 
\glyphat{347.402}{282.984}{pxsys}{10.9091}{20} 
\wordat{358.388}{282.984}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{373.584}{282.984}{pxsys}{10.9091}{185} 
\wordat{377.359}{282.984}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{383.031}{282.984}{NewPXMI}{10.9091}{24} 
\glyphat{391.180}{282.984}{NewPXMI}{10.9091}{29} 
\glyphat{400.344}{282.984}{pxsys}{10.9091}{186} 
\glyphat{407.140}{282.984}{pxsys}{10.9091}{20} 
\wordat{418.126}{282.984}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{423.799}{282.984}{NewPXMI}{10.9091}{22} 
\glyphat{431.945}{281.347}{NewPXMI}{7.9701}{45} 
\glyphat{439.098}{282.984}{NewPXMI}{10.9091}{150} 
\wordat{496.098}{282.984}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(4.7)}
\glyphat{133.661}{263.790}{NewPXMI}{10.9091}{40} 
\glyphat{140.054}{263.790}{pxsys}{10.9091}{185} 
\glyphat{143.828}{263.790}{pxsys}{10.9091}{185} 
\wordat{147.603}{263.790}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{153.385}{263.790}{NewPXMI}{10.9091}{150} 
\glyphat{158.261}{263.790}{NewPXMI}{10.9091}{67} 
}
\layer{
\glyphat{162.548}{263.790}{pxsys}{10.9091}{186} 
\glyphat{166.323}{263.790}{pxsys}{10.9091}{186} 
\glyphat{173.119}{263.790}{pxmiaX}{10.9091}{61} 
\wordat{184.648}{268.088}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{184.648}{260.026}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\wordat{191.647}{263.790}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{208.883}{263.790}{NewPXMI}{10.9091}{25} 
\wordat{217.367}{262.154}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{224.274}{263.790}{pxsys}{10.9091}{184} 
\wordat{235.192}{268.088}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{235.192}{260.026}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{242.191}{263.790}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{257.387}{263.790}{pxsys}{10.9091}{185} 
\wordat{261.162}{263.790}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{269.038}{263.790}{pxsys}{10.9091}{184} 
\glyphat{278.867}{263.790}{NewPXMI}{10.9091}{67} 
\wordat{283.159}{268.295}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{287.642}{263.790}{pxsys}{10.9091}{157} 
\glyphat{293.140}{263.790}{NewPXMI}{10.9091}{25} 
\wordat{301.627}{262.154}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{306.111}{263.790}{pxsys}{10.9091}{186} 
\glyphat{312.918}{263.790}{pxsys}{10.9091}{20} 
\wordat{323.904}{263.790}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{340.911}{263.790}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{348.787}{263.790}{pxsys}{10.9091}{184} 
\wordat{359.709}{268.088}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{359.709}{260.026}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{366.708}{263.790}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{383.944}{263.790}{NewPXMI}{10.9091}{29} 
\glyphat{404.017}{263.790}{pxsys}{10.9091}{185} 
\wordat{407.792}{263.790}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{416.268}{263.790}{pxsys}{10.9091}{20} 
\glyphat{427.363}{263.790}{NewPXMI}{10.9091}{67} 
\glyphat{434.912}{263.790}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{445.701}{263.790}{NewPXMI}{10.9091}{29} 
\glyphat{454.864}{263.790}{pxsys}{10.9091}{186} 
\glyphat{458.814}{263.790}{NewPXMI}{10.9091}{149} 
\wordat{496.090}{263.790}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(4.8)}
\wordat{79.032}{244.269}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{100.021}{244.269}{zpl-Regular-lf-t1}{10.9090}{23.3237}{scale}
\glyphat{126.290}{244.269}{NewPXMI}{10.9091}{24} 
\wordat{136.948}{244.269}{zpl-Regular-lf-t1}{10.9090}{34.5164}{cancels}
\wordat{174.192}{244.269}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{186.443}{244.269}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{204.465}{244.269}{zpl-Regular-lf-t1}{10.9090}{16.6473}{last}
\wordat{223.839}{244.269}{zpl-Regular-lf-t1}{10.9090}{20.6509}{line.}
\wordat{92.387}{230.178}{zpl-Regular-lf-t1}{10.9090}{22.9222}{Take}
\glyphat{118.457}{230.178}{NewPXMI}{10.9091}{37} 
\glyphat{129.137}{230.178}{pxmiaX}{10.9091}{61} 
\glyphat{139.904}{230.178}{pxsys}{10.9091}{102} 
\glyphat{145.490}{230.178}{NewPXMI}{10.9091}{63} 
\wordat{154.959}{230.178}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{161.472}{230.178}{NewPXMI}{10.9091}{63} 
\put(170.947,230.178){\scalebox{0.9998}{$\nmid$}}
\glyphat{179.620}{230.178}{NewPXMI}{10.9091}{64} 
\glyphat{185.544}{230.178}{NewPXMI}{10.9091}{150} 
\glyphat{193.682}{230.178}{NewPXMI}{10.9091}{52} 
\glyphat{198.382}{228.542}{NewPXMI}{7.9701}{63} 
\glyphat{206.731}{230.178}{pxsys}{10.9091}{21} 
\wordat{218.153}{230.178}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{223.607}{230.178}{pxsys}{10.9091}{103} 
\wordat{228.864}{230.178}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{236.531}{230.178}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{256.282}{230.178}{NewPXMI}{10.9091}{63} 
\glyphat{265.751}{230.178}{pxsys}{10.9091}{50} 
\glyphat{275.918}{230.178}{NewPXMI}{10.9091}{37} 
\wordat{286.167}{230.178}{zpl-Regular-lf-t1}{10.9090}{33.6155}{choose}
\wordat{322.820}{230.178}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{331.433}{230.178}{zpl-Regular-lf-t1}{10.9090}{58.8966}{maximizing}
\wordat{393.367}{230.178}{zpl-Regular-lf-t1}{10.9090}{27.5845}{index}
\glyphat{424.105}{230.178}{NewPXMI}{10.9091}{67} 
\glyphat{428.195}{228.542}{NewPXMI}{7.9701}{63} 
\wordat{433.076}{230.178}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{438.973}{230.178}{zpl-Regular-lf-t1}{10.9090}{17.0247}{put}
\glyphat{459.591}{230.178}{NewPXMI}{10.9091}{58} 
\glyphat{465.001}{228.542}{NewPXMI}{7.9701}{63} 
\glyphat{473.350}{230.178}{pxmiaX}{10.9091}{61} 
\glyphat{484.445}{230.178}{NewPXMI}{10.9091}{52} 
\glyphat{489.143}{228.542}{NewPXMI}{7.9701}{63} 
\wordat{497.067}{230.178}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{79.370}{216.087}{zpl-Regular-lf-t1}{10.9090}{20.5966}{take}
\glyphat{103.567}{216.087}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{110.624}{214.451}{NewPXMI}{7.9701}{63} 
\glyphat{119.291}{216.087}{pxmiaX}{10.9091}{61} 
\glyphat{130.375}{216.087}{pxsys}{10.9091}{185} 
\wordat{134.149}{216.087}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{139.931}{216.087}{NewPXMI}{10.9091}{150} 
\glyphat{144.807}{216.087}{NewPXMI}{10.9091}{67} 
\glyphat{148.893}{214.451}{NewPXMI}{7.9701}{63} 
\glyphat{153.775}{216.087}{pxsys}{10.9091}{186} 
\wordat{157.550}{216.087}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{163.847}{216.087}{NewPXMI_gnu}{10.9091}{14} 
\glyphat{170.010}{214.451}{NewPXMI}{7.9701}{63} 
\glyphat{178.677}{216.087}{pxmiaX}{10.9091}{61} 
\glyphat{189.761}{216.087}{pxsys}{10.9091}{185} 
\wordat{193.535}{216.087}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\glyphat{199.317}{216.087}{NewPXMI}{10.9091}{150} 
\wordat{204.084}{216.087}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{209.539}{216.087}{pxsys}{10.9091}{186} 
\wordat{213.309}{216.087}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
}
\layer{
\wordat{221.654}{216.087}{zpl-Regular-lf-t1}{10.9090}{25.1031}{Then}
\glyphat{250.361}{216.087}{NewPXMI}{10.9091}{73} 
\glyphat{255.771}{214.451}{NewPXMI}{7.9701}{63} 
\glyphat{264.438}{216.087}{pxmiaX}{10.9091}{61} 
\glyphat{275.522}{216.087}{pxsys}{10.9091}{0} 
\glyphat{282.820}{216.087}{pxsys}{10.9091}{185} 
\glyphat{287.031}{216.087}{NewPXMI}{10.9091}{48} 
\glyphat{295.147}{216.087}{pxsys}{10.9091}{184} 
\glyphat{305.609}{216.087}{NewPXMI}{10.9091}{64} 
\glyphat{311.314}{216.087}{NewPXMI}{10.9091}{67} 
\glyphat{315.402}{214.451}{NewPXMI}{7.9701}{63} 
\glyphat{320.283}{216.087}{pxsys}{10.9091}{186} 
\glyphat{324.058}{216.087}{pxsys}{10.9091}{157} 
\glyphat{329.774}{216.087}{NewPXMI}{10.9091}{64} 
\wordat{338.641}{216.087}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{358.670}{216.087}{zpl-Regular-lf-t1}{10.9090}{46.4564}{valuation}
\glyphat{408.720}{216.087}{NewPXMI}{10.9091}{52} 
\glyphat{413.421}{214.451}{NewPXMI}{7.9701}{63} 
\wordat{418.302}{216.087}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{426.647}{216.087}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{446.309}{216.087}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{465.181}{216.087}{zpl-Regular-lf-t1}{10.9090}{50.7292}{remaining}
\wordat{79.043}{201.996}{zpl-Regular-lf-t1}{10.9090}{34.1941}{primes}
\wordat{116.019}{201.996}{zpl-Regular-lf-t1}{10.9090}{16.7577}{use}
\wordat{135.547}{201.996}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{153.919}{201.996}{zpl-Regular-lf-t1}{10.9090}{43.6189}{standard}
\wordat{200.319}{201.996}{zpl-Regular-lf-t1}{10.9090}{24.3910}{basis}
\wordat{227.481}{201.996}{zpl-Regular-lf-t1}{10.9090}{27.5623}{when}
\glyphat{257.822}{201.996}{pxsys}{10.9091}{106} 
\glyphat{261.422}{201.996}{NewPXMI}{10.9091}{64} 
\glyphat{267.018}{201.996}{pxsys}{10.9091}{106} 
\glyphat{270.421}{200.360}{NewPXMI}{7.9701}{63} 
\glyphat{278.402}{201.996}{pxsys}{10.9091}{21} 
\glyphat{289.453}{201.996}{pxsys}{10.9091}{106} 
\glyphat{293.053}{201.996}{NewPXMI}{10.9091}{48} 
\glyphat{298.442}{201.996}{pxsys}{10.9091}{106} 
\glyphat{301.846}{200.360}{NewPXMI}{7.9701}{63} 
\wordat{306.727}{201.996}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{312.302}{201.996}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{333.911}{201.996}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{352.293}{201.996}{zpl-Regular-lf-t1}{10.9090}{24.3910}{basis}
\glyphat{379.456}{201.996}{pxsys}{10.9091}{185} 
\wordat{383.231}{201.996}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{389.012}{201.996}{NewPXMI}{10.9091}{150} 
\wordat{393.780}{201.996}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{399.234}{201.996}{pxsys}{10.9091}{186} 
\glyphat{403.336}{201.996}{NewPXMI}{10.9091}{150} 
\glyphat{408.092}{201.996}{pxsys}{10.9091}{185} 
\glyphat{411.867}{201.996}{pxsys}{10.9091}{0} 
\wordat{419.165}{201.996}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{424.947}{201.996}{NewPXMI}{10.9091}{150} 
\wordat{429.714}{201.996}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{435.169}{201.996}{pxsys}{10.9091}{186} 
\wordat{441.721}{201.996}{zpl-Regular-lf-t1}{10.9090}{51.4748}{otherwise.}
\wordat{497.279}{201.996}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{79.370}{187.905}{zpl-Regular-lf-t1}{10.9090}{70.3855}{corresponding}
\wordat{152.483}{187.905}{zpl-Regular-lf-t1}{10.9090}{26.9128}{ratios}
\glyphat{182.123}{187.905}{pxsys}{10.9091}{0} 
\glyphat{189.857}{187.905}{NewPXMI}{10.9091}{48} 
\glyphat{195.246}{187.905}{pxsys}{10.9091}{157} 
\glyphat{200.963}{187.905}{NewPXMI}{10.9091}{64} 
\wordat{209.286}{187.905}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{230.919}{187.905}{NewPXMI}{10.9091}{64} 
\glyphat{236.516}{187.905}{pxsys}{10.9091}{157} 
\glyphat{242.232}{187.905}{NewPXMI}{10.9091}{48} 
\wordat{250.348}{187.905}{zpl-Regular-lf-t1}{10.9090}{14.9891}{are}
\glyphat{268.392}{187.905}{NewPXMI}{10.9091}{63} 
\wordat{274.392}{187.905}{zpl-Regular-lf-t1}{10.9090}{43.6691}{-integral.}
\wordat{321.999}{187.905}{zpl-Regular-lf-t1}{10.9090}{24.2400}{Thus}
\glyphat{348.748}{187.905}{NewPXMI}{10.9091}{44} 
\glyphat{363.127}{187.905}{pxmiaX}{10.9091}{61} 
\glyphat{373.458}{187.905}{pxsys}{10.9091}{87} 
\glyphat{387.890}{187.905}{pxsys}{10.9091}{185} 
\glyphat{392.101}{187.905}{NewPXMI}{10.9091}{48} 
\glyphat{397.818}{187.905}{NewPXMI}{10.9091}{150} 
\glyphat{403.010}{187.905}{NewPXMI}{10.9091}{64} 
\glyphat{408.934}{187.905}{NewPXMI}{10.9091}{150} 
\glyphat{413.919}{187.905}{NewPXMI}{10.9091}{29} 
\glyphat{423.083}{187.905}{pxsys}{10.9091}{186} 
\wordat{426.858}{187.905}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{173.814}{zpl-Regular-lf-t1}{10.9090}{22.8465}{Each}
\wordat{117.489}{173.814}{zpl-Regular-lf-t1}{10.9090}{17.5652}{line}
\wordat{137.300}{173.814}{zpl-Regular-lf-t1}{10.9090}{21.8950}{with}
\wordat{161.450}{173.814}{zpl-Regular-lf-t1}{10.9090}{37.2258}{positive}
\wordat{200.932}{173.814}{zpl-Regular-lf-t1}{10.9090}{32.3614}{weight}
\wordat{235.538}{173.814}{zpl-Regular-lf-t1}{10.9090}{53.0270}{determines}
\wordat{290.810}{173.814}{zpl-Regular-lf-t1}{10.9090}{17.1803}{one}
\wordat{310.247}{173.814}{zpl-Regular-lf-t1}{10.9090}{26.5028}{index}
\glyphat{339.105}{173.814}{NewPXMI}{10.9091}{67} 
\wordat{343.392}{173.814}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{349.849}{173.814}{zpl-Regular-lf-t1}{10.9090}{11.6210}{Its}
\wordat{363.715}{173.814}{zpl-Regular-lf-t1}{10.9090}{23.8515}{mass}
\wordat{389.823}{173.814}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{399.712}{173.814}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{410.798}{173.814}{zpl-Regular-lf-t1}{10.9090}{23.1245}{most}
\glyphat{436.178}{181.860}{txexs}{11.4873}{205} 
\glyphat{445.700}{171.283}{NewPXMI}{7.9701}{63} 
\wordat{450.084}{171.283}{zpl-Regular-lf-t1}{7.9700}{1.9925}{:}
\glyphat{452.156}{171.283}{NewPXMI}{7.9701}{67} 
\glyphat{455.152}{170.087}{NewPXMI}{6.0772}{63} 
}
\layer{
\glyphat{458.993}{171.283}{pxmiaX}{7.9701}{61} 
\glyphat{464.405}{171.283}{NewPXMI}{7.9701}{67} 
\glyphat{470.180}{173.814}{NewPXMI}{10.9091}{52} 
\glyphat{474.881}{172.178}{NewPXMI}{7.9701}{63} 
\wordat{481.581}{173.814}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{498.926}{173.814}{NewPXMI}{10.9091}{63} 
\glyphat{507.948}{173.814}{pxsys}{10.9091}{20} 
\wordat{79.370}{156.509}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{96.606}{156.509}{NewPXMI}{10.9091}{60} 
\glyphat{105.279}{154.872}{NewPXMI}{7.9701}{67} 
\glyphat{113.457}{156.509}{pxsys}{10.9091}{20} 
\wordat{125.959}{156.509}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{143.195}{156.509}{NewPXMI}{10.9091}{45} 
\wordat{151.852}{156.509}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{161.855}{156.509}{zpl-Regular-lf-t1}{10.9090}{14.7993}{Set}
\glyphat{180.251}{156.509}{NewPXMI}{10.9091}{41} 
\glyphat{192.164}{156.509}{pxmiaX}{10.9091}{61} 
\wordat{204.011}{156.509}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\glyphat{209.463}{166.110}{pxsys}{10.9091}{112} 
\glyphat{217.754}{156.509}{NewPXMI}{10.9091}{29} 
\wordat{226.918}{156.509}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{236.910}{156.509}{zpl-Regular-lf-t1}{10.9090}{7.4553}{If}
\glyphat{247.973}{156.509}{NewPXMI}{10.9091}{44} 
\glyphat{263.868}{156.509}{pxsys}{10.9091}{20} 
\wordat{276.369}{156.509}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{281.824}{156.509}{pxsys}{10.9091}{185} 
\glyphat{285.380}{156.509}{NewPXMI}{10.9091}{41} 
\glyphat{295.777}{156.509}{pxsys}{10.9091}{0} 
\wordat{306.097}{156.509}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{314.584}{156.509}{pxsys}{10.9091}{184} 
\wordat{324.915}{156.509}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{342.151}{156.509}{NewPXMI}{10.9091}{45} 
\glyphat{350.813}{156.509}{pxsys}{10.9091}{186} 
\wordat{354.586}{156.509}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{361.461}{156.509}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{365.094}{156.509}{zpl-Regular-lf-t1}{10.9090}{13.6364}{4.1}
\wordat{378.730}{156.509}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{386.183}{156.509}{zpl-Regular-lf-t1}{10.9090}{37.0760}{already}
\wordat{427.076}{156.509}{zpl-Regular-lf-t1}{10.9090}{30.0882}{holds.}
\wordat{464.385}{156.509}{zpl-Regular-lf-t1}{10.9090}{51.5193}{Otherwise}
\glyphat{79.479}{142.418}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{88.806}{142.418}{pxmiaX}{10.9091}{61} 
\glyphat{98.919}{142.418}{NewPXMI}{10.9091}{44} 
\glyphat{110.264}{142.418}{pxsys}{10.9091}{157} 
\wordat{115.544}{142.418}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{123.432}{142.418}{pxsys}{10.9091}{0} 
\wordat{133.152}{142.418}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{150.388}{142.418}{NewPXMI}{10.9091}{45} 
\glyphat{162.312}{142.418}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{172.665}{142.418}{NewPXMI}{10.9091}{41} 
\glyphat{182.450}{142.418}{pxsys}{10.9091}{0} 
\wordat{192.181}{142.418}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{200.363}{142.418}{zpl-Regular-lf-t1}{10.9090}{24.5700}{gives}
\wordat{227.659}{142.418}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{231.292}{142.418}{zpl-Regular-lf-t1}{10.9090}{13.6364}{4.5}
\wordat{244.928}{142.418}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{248.561}{142.418}{zpl-Regular-lf-t1}{10.9090}{2.7000}{.}
\wordat{255.203}{142.418}{zpl-Regular-lf-t1}{10.9090}{12.6036}{By}
\wordat{270.542}{142.418}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{274.175}{142.418}{zpl-Regular-lf-t1}{10.9090}{13.6364}{4.8}
\wordat{287.811}{142.418}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{294.174}{142.418}{zpl-Regular-lf-t1}{10.9090}{26.3412}{every}
\wordat{323.237}{142.418}{zpl-Regular-lf-t1}{10.9090}{38.1565}{selected}
\wordat{364.126}{142.418}{zpl-Regular-lf-t1}{10.9090}{18.9000}{row}
\wordat{385.758}{142.418}{zpl-Regular-lf-t1}{10.9090}{53.6653}{contributes}
\wordat{442.156}{142.418}{zpl-Regular-lf-t1}{10.9090}{8.9208}{at}
\wordat{453.798}{142.418}{zpl-Regular-lf-t1}{10.9090}{21.6540}{least}
\glyphat{478.294}{142.418}{NewPXMI}{10.9091}{70} 
\glyphat{486.737}{140.781}{NewPXMI}{7.9701}{63} 
\wordat{493.437}{142.418}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{510.455}{142.418}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{79.370}{128.327}{zpl-Regular-lf-t1}{10.9090}{12.3055}{on}
\wordat{94.403}{128.327}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{112.425}{128.327}{zpl-Regular-lf-t1}{10.9090}{15.6982}{left}
\wordat{130.850}{128.327}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{143.254}{128.327}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{146.886}{128.327}{zpl-Regular-lf-t1}{10.9090}{13.6364}{4.6}
\wordat{160.523}{128.327}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\wordat{170.821}{128.327}{zpl-Regular-lf-t1}{10.9090}{25.3200}{Since}
\wordat{198.868}{128.327}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{215.668}{128.327}{NewPXMI}{10.9091}{41} 
\glyphat{226.054}{128.327}{pxsys}{10.9091}{20} 
\wordat{237.039}{128.327}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{242.712}{128.327}{NewPXMI}{10.9091}{22} 
\glyphat{250.859}{126.690}{NewPXMI}{7.9701}{45} 
\wordat{257.685}{128.327}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{263.140}{128.327}{zpl-Regular-lf-t1}{10.9090}{17.8691}{this}
\wordat{283.736}{128.327}{zpl-Regular-lf-t1}{10.9090}{28.9310}{yields}
\glyphat{189.436}{107.395}{NewPXMI}{10.9091}{44} 
\wordat{202.603}{107.395}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{219.611}{107.395}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{228.098}{107.395}{pxsys}{10.9091}{20} 
\glyphat{239.083}{107.395}{pxsys}{10.9091}{185} 
\glyphat{242.640}{107.395}{NewPXMI}{10.9091}{41} 
\glyphat{252.425}{107.395}{pxsys}{10.9091}{0} 
\wordat{262.145}{107.395}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{267.600}{107.395}{pxsys}{10.9091}{186} 
\glyphat{271.374}{107.395}{pxsys}{10.9091}{185} 
\wordat{275.149}{107.395}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{280.822}{107.395}{NewPXMI}{10.9091}{22} 
}
\layer{
\glyphat{288.970}{105.758}{NewPXMI}{7.9701}{45} 
\glyphat{298.220}{107.395}{pxsys}{10.9091}{184} 
\wordat{307.940}{107.395}{zpl-Regular-lf-t1}{10.9090}{5.4546}{6}
\wordat{315.216}{107.395}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{332.016}{107.395}{NewPXMI}{10.9091}{41} 
\glyphat{339.380}{107.395}{pxsys}{10.9091}{186} 
\glyphat{346.176}{107.395}{pxsys}{10.9091}{20} 
\wordat{357.162}{107.395}{zpl-Regular-lf-t1}{10.9090}{10.9091}{60}
\glyphat{368.072}{117.548}{pxsys}{10.9091}{112} 
\glyphat{376.363}{107.395}{NewPXMI}{10.9091}{29} 
\glyphat{387.567}{107.395}{NewPXMI}{10.9091}{22} 
\glyphat{395.708}{105.758}{NewPXMI}{7.9701}{45} 
\glyphat{402.709}{107.395}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{87.874}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{100.021}{87.874}{zpl-Regular-lf-t1}{10.9090}{48.8618}{inequality}
\wordat{151.610}{87.874}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{168.628}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{177.105}{87.874}{pxsys}{10.9091}{21} 
\wordat{188.090}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{193.545}{87.874}{pxsys}{10.9091}{157} 
\wordat{198.825}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{207.007}{87.874}{zpl-Regular-lf-t1}{10.9090}{48.5782}{completes}
\wordat{258.312}{87.874}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{276.334}{87.874}{zpl-Regular-lf-t1}{10.9090}{29.1382}{proof.}
\put(508.602,87.874){\scalebox{0.9998}{$\square$}}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(224.934,688.416){\rule{3.985bp}{0.644bp}}
\put(329.352,688.416){\rule{3.985bp}{0.644bp}}
\put(395.362,688.416){\rule{3.985bp}{0.644bp}}
\put(317.995,641.237){\rule{46.681bp}{0.644bp}}
\put(327.407,293.603){\rule{13.189bp}{0.644bp}}
\put(184.648,266.424){\rule{3.985bp}{0.644bp}}
\put(235.192,266.424){\rule{3.985bp}{0.644bp}}
\put(359.709,266.424){\rule{3.985bp}{0.644bp}}
\put(217.536,166.110){\rule{9.382bp}{0.638bp}}
\put(376.145,117.548){\rule{9.382bp}{0.638bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(246.882,729.412){\hyperlink{sheet5}{\linkarea{\rule{7.556bp}{13.043bp}}}}
\put(253.215,575.257){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.601bp}}}}
\put(168.982,440.174){\hyperlink{sheet12}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(364.126,424.579){\hyperlink{sheet6}{\linkarea{\rule{15.356bp}{15.796bp}}}}
\put(224.953,411.992){\hyperlink{sheet6}{\linkarea{\rule{15.628bp}{12.335bp}}}}
\put(118.127,397.901){\hyperlink{sheet12}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(179.189,397.901){\hyperlink{sheet6}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(476.743,397.901){\hyperlink{sheet6}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(155.752,353.545){\hyperlink{sheet11}{\linkarea{\rule{15.629bp}{12.896bp}}}}
\put(364.097,153.145){\hyperlink{sheet11}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(230.296,139.054){\hyperlink{sheet12}{\linkarea{\rule{15.628bp}{12.335bp}}}}
\put(273.178,139.054){\hyperlink{sheet12}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(145.890,124.963){\hyperlink{sheet12}{\linkarea{\rule{15.629bp}{12.334bp}}}}
}}
\finishsheet
\startsheet{13}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{13}
\wordat{79.370}{751.561}{zpl-Bold-lf-t1}{11.9550}{8.9664}{5.}
\wordat{94.553}{751.561}{zpl-Bold-lf-t1}{11.9550}{60.0151}{Truncating}
\wordat{157.557}{751.561}{zpl-Bold-lf-t1}{11.9550}{108.7086}{inclusion\char21{}exclusion}
\wordat{269.254}{751.561}{zpl-Bold-lf-t1}{11.9550}{13.7126}{by}
\wordat{285.956}{751.561}{zpl-Bold-lf-t1}{11.9550}{37.4915}{weight}
\wordat{79.370}{730.496}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{99.822}{730.496}{zpl-Regular-lf-t1}{10.9090}{42.9847}{instance,}
\wordat{147.201}{730.496}{zpl-Regular-lf-t1}{10.9090}{10.9091}{15}
\wordat{158.110}{734.456}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{167.706}{730.496}{NewPXMI_gnu}{10.9091}{55} 
\wordat{180.131}{730.496}{zpl-Regular-lf-t1}{10.9090}{16.3636}{100}
\wordat{200.554}{730.496}{zpl-Regular-lf-t1}{10.9090}{27.5623}{while}
\wordat{232.179}{730.496}{zpl-Regular-lf-t1}{10.9090}{5.4545}{3}
\wordat{237.633}{734.456}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{242.444}{730.496}{NewPXMI}{10.9091}{150} 
\wordat{247.211}{730.496}{zpl-Regular-lf-t1}{10.9090}{5.4545}{5}
\wordat{252.662}{734.456}{zpl-Regular-lf-t1}{7.9700}{3.9851}{2}
\glyphat{262.258}{730.496}{NewPXMI_gnu}{10.9091}{53} 
\wordat{274.683}{730.496}{zpl-Regular-lf-t1}{10.9090}{16.3637}{100}
\wordat{291.044}{730.496}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{301.771}{730.496}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{324.459}{730.496}{zpl-Regular-lf-t1}{10.9090}{19.3058}{first}
\wordat{347.827}{730.496}{zpl-Regular-lf-t1}{10.9090}{33.7824}{lemma}
\wordat{385.670}{730.496}{zpl-Regular-lf-t1}{10.9090}{41.9053}{localizes}
\wordat{431.637}{730.496}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{451.299}{730.496}{zpl-Regular-lf-t1}{10.9090}{51.3523}{remainder}
\wordat{506.713}{730.496}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{79.043}{716.405}{zpl-Regular-lf-t1}{10.9090}{43.9528}{products}
\wordat{127.091}{716.405}{zpl-Regular-lf-t1}{10.9090}{40.7481}{crossing}
\wordat{171.934}{716.405}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{191.618}{716.405}{zpl-Regular-lf-t1}{10.9090}{30.9672}{cutoff.}
\wordat{230.619}{716.405}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{250.459}{716.405}{zpl-Regular-lf-t1}{10.9090}{20.6077}{give}
\wordat{275.161}{716.405}{zpl-Regular-lf-t1}{10.9090}{11.5835}{its}
\wordat{290.840}{716.405}{zpl-Regular-lf-t1}{10.9090}{34.7505}{divisor}
\wordat{329.685}{716.405}{zpl-Regular-lf-t1}{10.9090}{40.9929}{notation}
\wordat{374.773}{716.405}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{392.877}{716.405}{zpl-Regular-lf-t1}{10.9090}{22.1544}{later}
\wordat{419.126}{716.405}{zpl-Regular-lf-t1}{10.9090}{16.7577}{use}
\wordat{439.979}{716.405}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{462.912}{716.405}{zpl-Regular-lf-t1}{10.9090}{33.3039}{extend}
\wordat{500.311}{716.405}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{79.370}{702.314}{zpl-Regular-lf-t1}{10.9090}{47.0619}{argument}
\wordat{129.159}{702.314}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\wordat{141.290}{702.314}{zpl-Regular-lf-t1}{10.9090}{42.6655}{arbitrary}
\wordat{186.683}{702.314}{zpl-Regular-lf-t1}{10.9090}{21.4255}{tests}
\wordat{210.836}{702.314}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{223.152}{702.314}{zpl-Regular-lf-t1}{10.9090}{22.6037}{local}
\wordat{248.483}{702.314}{zpl-Regular-lf-t1}{10.9090}{23.8582}{data.}
\wordat{79.370}{677.757}{zpl-Bold-lf-t1}{10.9090}{16.3636}{5.1.}
\wordat{101.188}{677.757}{zpl-Bold-lf-t1}{10.9090}{8.4873}{A}
\wordat{112.403}{677.757}{zpl-Bold-lf-t1}{10.9090}{46.3310}{weighted}
\wordat{161.461}{677.757}{zpl-Bold-lf-t1}{10.9090}{99.1965}{inclusion\char21{}exclusion}
\wordat{263.385}{677.757}{zpl-Bold-lf-t1}{10.9090}{39.3818}{identity}
\wordat{79.370}{659.681}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{98.155}{659.681}{zpl-Regular-lf-t1}{10.9090}{5.4546}{a}
\wordat{106.337}{659.681}{zpl-Regular-lf-t1}{10.9090}{24.9055}{finite}
\wordat{133.970}{659.681}{zpl-Regular-lf-t1}{10.9090}{13.4073}{set}
\glyphat{149.886}{659.681}{NewPXMI}{10.9091}{42} 
\wordat{161.974}{659.681}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{174.290}{659.681}{zpl-Regular-lf-t1}{10.9090}{33.5237}{primes}
\wordat{210.541}{659.681}{zpl-Regular-lf-t1}{10.9090}{25.3637}{write}
\glyphat{238.741}{659.681}{NewPXMI}{10.9091}{49} 
\glyphat{244.337}{659.681}{pxsys}{10.9091}{185} 
\glyphat{247.894}{659.681}{NewPXMI}{10.9091}{42} 
\glyphat{257.254}{659.681}{pxsys}{10.9091}{186} 
\glyphat{264.061}{659.681}{pxmiaX}{10.9091}{61} 
\glyphat{274.386}{667.727}{txexs}{11.4873}{206} 
\glyphat{285.480}{657.150}{NewPXMI}{7.9701}{63} 
\glyphat{289.864}{657.150}{pxsys}{7.9701}{50} 
\glyphat{294.518}{657.150}{NewPXMI}{7.9701}{42} 
\glyphat{304.000}{659.681}{NewPXMI}{10.9091}{63} 
\wordat{310.000}{659.681}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{315.455}{659.681}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\glyphat{340.633}{659.681}{NewPXMI}{10.9091}{49} 
\glyphat{346.229}{659.681}{pxsys}{10.9091}{185} 
\glyphat{350.004}{659.681}{pxsys}{10.9091}{156} 
\glyphat{358.000}{659.681}{pxsys}{10.9091}{186} 
\glyphat{364.807}{659.681}{pxmiaX}{10.9091}{61} 
\wordat{375.138}{659.681}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{380.593}{659.681}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{638.607}{zpl-Bold-lf-t1}{10.9090}{36.9709}{Lemma}
\wordat{119.068}{638.607}{zpl-Bold-lf-t1}{10.9090}{16.3636}{5.1.}
\wordat{140.341}{638.607}{zpl-Italic-lf-t1}{10.9090}{14.8255}{For}
\wordat{157.894}{638.607}{zpl-Italic-lf-t1}{10.9090}{4.8436}{a}
\wordat{165.465}{638.607}{zpl-Italic-lf-t1}{10.9090}{22.5164}{finite}
\wordat{190.708}{638.607}{zpl-Italic-lf-t1}{10.9090}{12.1200}{set}
\glyphat{205.665}{638.607}{NewPXMI}{10.9091}{40} 
\wordat{214.785}{638.607}{zpl-Italic-lf-t1}{10.9090}{7.8764}{of}
\wordat{225.388}{638.607}{zpl-Italic-lf-t1}{10.9090}{29.7055}{primes}
\wordat{257.821}{638.607}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\glyphat{276.694}{638.607}{NewPXMI}{10.9091}{46} 
\glyphat{287.756}{638.607}{NewPXMI_gnu}{10.9091}{55} 
}
\layer{
\wordat{298.327}{638.607}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{303.781}{638.607}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{167.750}{596.095}{pxsys}{10.9091}{185} 
\wordat{171.525}{596.095}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{188.325}{596.095}{NewPXMI}{10.9091}{46} 
\glyphat{196.125}{596.095}{pxsys}{10.9091}{186} 
\glyphat{201.714}{626.630}{txexs}{11.4873}{12} 
\glyphat{201.714}{619.735}{txexs}{11.4873}{12} 
\glyphat{201.714}{612.841}{txexs}{11.4873}{12} 
\glyphat{201.714}{605.946}{txexs}{11.4873}{12} 
\glyphat{201.714}{599.052}{txexs}{11.4873}{12} 
\glyphat{201.714}{592.157}{txexs}{11.4873}{12} 
\glyphat{201.714}{585.263}{txexs}{11.4873}{12} 
\glyphat{201.714}{578.368}{txexs}{11.4873}{12} 
\wordat{204.376}{596.095}{zpl-Bold-lf-t1}{10.9090}{5.4545}{1}
\glyphat{209.910}{594.459}{NewPXMI}{7.9701}{40} 
\glyphat{214.580}{594.459}{pxmiaX}{7.9701}{61} 
\glyphat{219.912}{594.459}{pxsys}{7.9701}{156} 
\glyphat{228.677}{596.095}{pxsys}{10.9091}{0} 
\glyphat{244.657}{607.855}{txexs}{11.4873}{213} 
\glyphat{243.476}{582.744}{NewPXMI}{7.9701}{42} 
\glyphat{250.314}{582.744}{pxsys}{7.9701}{18} 
\glyphat{256.204}{582.744}{NewPXMI}{7.9701}{40} 
\glyphat{238.479}{574.794}{NewPXMI}{7.9701}{49} 
\glyphat{242.568}{574.794}{pxsys}{7.9701}{185} 
\glyphat{245.166}{574.794}{NewPXMI}{7.9701}{42} 
\glyphat{252.004}{574.794}{pxsys}{7.9701}{186} 
\glyphat{254.762}{574.794}{pxsys}{7.9701}{20} 
\glyphat{260.413}{574.794}{NewPXMI}{7.9701}{46} 
\glyphat{266.111}{596.095}{pxsys}{10.9091}{185} 
\glyphat{269.886}{596.095}{pxsys}{10.9091}{0} 
\wordat{277.184}{596.095}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{282.638}{596.095}{pxsys}{10.9091}{186} 
\glyphat{286.413}{600.601}{pxsys}{7.9701}{106} 
\glyphat{288.565}{600.601}{NewPXMI}{7.9701}{42} 
\glyphat{295.403}{600.601}{pxsys}{7.9701}{106} 
\glyphat{298.213}{626.630}{txexs}{11.4873}{12} 
\glyphat{298.213}{619.735}{txexs}{11.4873}{12} 
\glyphat{298.213}{612.841}{txexs}{11.4873}{12} 
\glyphat{298.213}{605.946}{txexs}{11.4873}{12} 
\glyphat{298.213}{599.052}{txexs}{11.4873}{12} 
\glyphat{298.213}{592.157}{txexs}{11.4873}{12} 
\glyphat{298.213}{585.263}{txexs}{11.4873}{12} 
\glyphat{298.213}{578.368}{txexs}{11.4873}{12} 
\glyphat{303.905}{596.095}{pxsys}{10.9091}{20} 
\glyphat{314.888}{607.855}{txexs}{11.4873}{213} 
\glyphat{315.632}{582.744}{NewPXMI}{7.9701}{63} 
\glyphat{320.016}{582.744}{pxsys}{7.9701}{50} 
\glyphat{324.909}{582.744}{NewPXMI}{7.9701}{40} 
\glyphat{330.084}{596.095}{pxsys}{10.9091}{185} 
\wordat{333.858}{596.095}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{351.204}{596.095}{NewPXMI}{10.9091}{63} 
\glyphat{357.204}{596.095}{pxsys}{10.9091}{186} 
\glyphat{382.381}{607.855}{txexs}{11.4873}{213} 
\glyphat{373.118}{582.290}{NewPXMI}{7.9701}{42} 
\glyphat{379.956}{582.290}{pxsys}{7.9701}{18} 
\glyphat{385.846}{582.290}{NewPXMI}{7.9701}{40} 
\glyphat{390.517}{582.290}{pxsys}{7.9701}{110} 
\glyphat{394.374}{582.290}{pxsys}{7.9701}{102} 
\glyphat{398.455}{582.290}{NewPXMI}{7.9701}{63} 
\glyphat{402.838}{582.290}{pxsys}{7.9701}{103} 
\glyphat{362.873}{572.594}{NewPXMI}{7.9701}{49} 
\glyphat{366.962}{572.594}{pxsys}{7.9701}{185} 
\glyphat{369.560}{572.594}{NewPXMI}{7.9701}{42} 
\glyphat{376.398}{572.594}{pxsys}{7.9701}{186} 
\glyphat{379.156}{572.594}{pxsys}{7.9701}{20} 
\glyphat{384.807}{572.594}{NewPXMI}{7.9701}{46} 
\glyphat{390.673}{572.594}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{396.419}{572.594}{NewPXMI}{7.9701}{63} 
\glyphat{400.882}{572.594}{NewPXMI}{7.9701}{49} 
\glyphat{404.971}{572.594}{pxsys}{7.9701}{185} 
\glyphat{407.569}{572.594}{NewPXMI}{7.9701}{42} 
\glyphat{414.408}{572.594}{pxsys}{7.9701}{186} 
\wordat{418.983}{596.095}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{424.612}{596.095}{NewPXMI}{10.9091}{149} 
\wordat{496.099}{596.095}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(5.1)}
\wordat{79.370}{543.466}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.963}{543.466}{zpl-Regular-lf-t1}{10.9090}{7.4553}{If}
\glyphat{121.600}{543.466}{NewPXMI}{10.9091}{49} 
\glyphat{127.196}{543.466}{pxsys}{10.9091}{185} 
\glyphat{131.080}{543.466}{NewPXMI}{10.9091}{40} 
\glyphat{137.473}{543.466}{pxsys}{10.9091}{186} 
\glyphat{144.760}{543.466}{pxsys}{10.9091}{20} 
\glyphat{156.007}{543.466}{NewPXMI}{10.9091}{46} 
\wordat{163.803}{543.466}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{169.745}{543.466}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{188.417}{543.466}{zpl-Regular-lf-t1}{10.9090}{16.8912}{full}
\wordat{208.379}{543.466}{zpl-Regular-lf-t1}{10.9090}{53.8894}{alternating}
\wordat{265.339}{543.466}{zpl-Regular-lf-t1}{10.9090}{21.2531}{sum}
\wordat{289.664}{543.466}{zpl-Regular-lf-t1}{10.9090}{31.7906}{equals}
\wordat{324.525}{543.466}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{343.197}{543.466}{zpl-Regular-lf-t1}{10.9090}{46.3674}{indicator.}
\wordat{394.549}{543.466}{zpl-Regular-lf-t1}{10.9090}{54.3011}{Otherwise,}
\wordat{452.011}{543.466}{zpl-Regular-lf-t1}{10.9090}{12.4737}{fix}
\glyphat{467.882}{543.466}{NewPXMI}{10.9091}{63} 
\glyphat{477.395}{543.466}{pxsys}{10.9091}{50} 
\glyphat{487.606}{543.466}{NewPXMI}{10.9091}{40} 
\wordat{497.067}{543.466}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{79.043}{529.375}{zpl-Regular-lf-t1}{10.9090}{19.7870}{pair}
\glyphat{101.332}{529.375}{NewPXMI}{10.9091}{42} 
}
\layer{
\wordat{113.412}{529.375}{zpl-Regular-lf-t1}{10.9090}{22.6770}{with}
\glyphat{138.588}{529.375}{NewPXMI}{10.9091}{42} 
\glyphat{150.359}{529.375}{pxsys}{10.9091}{91} 
\glyphat{160.275}{529.375}{pxsys}{10.9091}{102} 
\glyphat{165.861}{529.375}{NewPXMI}{10.9091}{63} 
\glyphat{171.861}{529.375}{pxsys}{10.9091}{103} 
\wordat{177.114}{529.375}{zpl-Regular-lf-t1}{10.9090}{2.7682}{.}
\wordat{183.813}{529.375}{zpl-Regular-lf-t1}{10.9090}{22.8652}{Both}
\wordat{209.402}{529.375}{zpl-Regular-lf-t1}{10.9090}{27.8701}{terms}
\wordat{239.996}{529.375}{zpl-Regular-lf-t1}{10.9090}{30.3393}{cancel}
\wordat{273.048}{529.375}{zpl-Regular-lf-t1}{10.9090}{27.4272}{when}
\wordat{303.199}{529.375}{zpl-Regular-lf-t1}{10.9090}{15.5240}{the}
\wordat{321.436}{529.375}{zpl-Regular-lf-t1}{10.9090}{25.6555}{latter}
\wordat{349.815}{529.375}{zpl-Regular-lf-t1}{10.9090}{7.9170}{is}
\wordat{360.456}{529.375}{zpl-Regular-lf-t1}{10.9090}{43.3276}{retained.}
\wordat{407.715}{529.375}{zpl-Regular-lf-t1}{10.9090}{18.5358}{The}
\wordat{428.974}{529.375}{zpl-Regular-lf-t1}{10.9090}{21.1489}{sum}
\wordat{452.836}{529.375}{zpl-Regular-lf-t1}{10.9090}{7.9170}{is}
\wordat{463.477}{529.375}{zpl-Regular-lf-t1}{10.9090}{34.1926}{exactly}
\wordat{500.383}{529.375}{zpl-Regular-lf-t1}{10.9090}{15.5240}{the}
\wordat{79.370}{515.284}{zpl-Regular-lf-t1}{10.9090}{20.5238}{sum}
\wordat{102.623}{515.284}{zpl-Regular-lf-t1}{10.9090}{9.4453}{of}
\glyphat{114.790}{515.284}{pxsys}{10.9091}{185} 
\glyphat{118.565}{515.284}{pxsys}{10.9091}{0} 
\wordat{125.863}{515.284}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{131.317}{515.284}{pxsys}{10.9091}{186} 
\glyphat{135.092}{519.244}{pxsys}{7.9701}{106} 
\glyphat{137.244}{519.244}{NewPXMI}{7.9701}{42} 
\glyphat{144.082}{519.244}{pxsys}{7.9701}{106} 
\wordat{149.617}{515.284}{zpl-Regular-lf-t1}{10.9090}{20.6205}{over}
\wordat{172.967}{515.284}{zpl-Regular-lf-t1}{10.9090}{15.0651}{the}
\wordat{190.761}{515.284}{zpl-Regular-lf-t1}{10.9090}{25.0262}{inner}
\wordat{218.506}{515.284}{zpl-Regular-lf-t1}{10.9090}{26.6165}{range}
\wordat{247.841}{515.284}{zpl-Regular-lf-t1}{10.9090}{12.1209}{on}
\wordat{262.691}{515.284}{zpl-Regular-lf-t1}{10.9090}{15.0651}{the}
\wordat{280.486}{515.284}{zpl-Regular-lf-t1}{10.9090}{25.7891}{right.}
\wordat{310.208}{515.284}{zpl-Regular-lf-t1}{10.9090}{22.1034}{Take}
\wordat{335.041}{515.284}{zpl-Regular-lf-t1}{10.9090}{39.9946}{absolute}
\wordat{377.754}{515.284}{zpl-Regular-lf-t1}{10.9090}{33.1176}{values,}
\wordat{413.590}{515.284}{zpl-Regular-lf-t1}{10.9090}{41.0154}{multiply}
\wordat{457.335}{515.284}{zpl-Regular-lf-t1}{10.9090}{11.5836}{by}
\wordat{471.646}{515.284}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{488.991}{515.284}{NewPXMI}{10.9091}{63} 
\wordat{497.713}{515.284}{zpl-Regular-lf-t1}{10.9090}{18.1921}{and}
\wordat{79.370}{501.193}{zpl-Regular-lf-t1}{10.9090}{20.8364}{sum}
\wordat{102.934}{501.193}{zpl-Regular-lf-t1}{10.9090}{20.9455}{over}
\glyphat{126.934}{501.193}{NewPXMI}{10.9091}{63} 
\glyphat{135.966}{501.193}{pxsys}{10.9091}{50} 
\glyphat{145.697}{501.193}{NewPXMI}{10.9091}{40} 
\wordat{152.090}{501.193}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{158.756}{501.193}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{179.745}{501.193}{zpl-Regular-lf-t1}{10.9090}{48.5564}{multiplier}
\wordat{231.028}{501.193}{zpl-Regular-lf-t1}{10.9090}{12.3055}{on}
\wordat{246.061}{501.193}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{264.083}{501.193}{zpl-Regular-lf-t1}{10.9090}{15.6982}{left}
\wordat{282.508}{501.193}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{293.036}{501.193}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{310.152}{501.193}{NewPXMI}{10.9091}{49} 
\glyphat{315.748}{501.193}{pxsys}{10.9091}{185} 
\glyphat{319.632}{501.193}{NewPXMI}{10.9091}{40} 
\glyphat{326.025}{501.193}{pxsys}{10.9091}{186} 
\glyphat{333.061}{501.193}{NewPXMI_gnu}{10.9091}{55} 
\wordat{343.632}{501.193}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{360.421}{501.193}{NewPXMI}{10.9091}{46} 
\wordat{368.221}{501.193}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(508.601,501.193){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{471.646}{zpl-Bold-lf-t1}{10.9090}{37.7104}{Lemma}
\wordat{120.051}{471.646}{zpl-Bold-lf-t1}{10.9090}{13.9091}{5.2}
\wordat{136.920}{471.646}{zpl-Regular-lf-t1}{10.9090}{39.0901}{(Pairing}
\wordat{178.981}{471.646}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{191.144}{471.646}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{209.704}{471.646}{zpl-Regular-lf-t1}{10.9090}{31.8797}{cutoff)}
\wordat{241.583}{471.646}{zpl-Bold-lf-t1}{10.9090}{2.7818}{.}
\wordat{249.284}{471.646}{zpl-Italic-lf-t1}{10.9090}{14.2207}{Let}
\glyphat{266.576}{471.646}{NewPXMI}{10.9091}{40} 
\wordat{275.937}{471.646}{zpl-Italic-lf-t1}{10.9090}{9.4804}{be}
\wordat{288.388}{471.646}{zpl-Italic-lf-t1}{10.9090}{4.9405}{a}
\wordat{296.289}{471.646}{zpl-Italic-lf-t1}{10.9090}{22.9778}{finite}
\wordat{322.238}{471.646}{zpl-Italic-lf-t1}{10.9090}{12.3624}{set}
\wordat{337.560}{471.646}{zpl-Italic-lf-t1}{10.9090}{8.0339}{of}
\wordat{348.565}{471.646}{zpl-Italic-lf-t1}{10.9090}{33.0814}{primes,}
\glyphat{384.784}{471.646}{NewPXMI}{10.9091}{38} 
\glyphat{397.286}{471.646}{pxmiaX}{10.9091}{61} 
\glyphat{407.953}{479.692}{txexs}{11.4873}{206} 
\glyphat{419.047}{469.115}{NewPXMI}{7.9701}{63} 
\glyphat{423.431}{469.115}{pxsys}{7.9701}{50} 
\glyphat{428.324}{469.115}{NewPXMI}{7.9701}{40} 
\glyphat{435.638}{471.646}{NewPXMI}{10.9091}{63} 
\wordat{441.638}{471.646}{zpl-Italic-lf-t1}{10.9090}{2.7818}{,}
\glyphat{447.230}{471.646}{NewPXMI}{10.9091}{46} 
\glyphat{458.619}{471.646}{NewPXMI_gnu}{10.9091}{55} 
\wordat{469.528}{471.646}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{474.981}{471.646}{zpl-Italic-lf-t1}{10.9090}{2.7818}{,}
\wordat{480.789}{471.646}{zpl-Italic-lf-t1}{10.9090}{16.6909}{and}
\wordat{500.451}{471.646}{zpl-Italic-lf-t1}{10.9090}{15.4558}{put}
\glyphat{79.588}{457.555}{NewPXMI}{10.9091}{22} 
\glyphat{87.414}{455.919}{NewPXMI}{7.9701}{46} 
\glyphat{93.611}{457.555}{pxsys}{10.9091}{185} 
\glyphat{97.495}{457.555}{NewPXMI}{10.9091}{40} 
\glyphat{103.887}{457.555}{pxsys}{10.9091}{186} 
}
\layer{
\glyphat{110.695}{457.555}{pxmiaX}{10.9091}{61} 
\glyphat{121.021}{465.601}{txexs}{11.4873}{205} 
\glyphat{130.384}{455.024}{NewPXMI}{7.9701}{49} 
\glyphat{134.473}{455.024}{pxsys}{7.9701}{106} 
\glyphat{136.864}{455.024}{NewPXMI}{7.9701}{38} 
\glyphat{143.782}{455.024}{NewPXMI}{7.9701}{150} 
\glyphat{148.739}{455.024}{NewPXMI}{7.9701}{49} 
\glyphat{152.828}{455.024}{pxsys}{7.9701}{20} 
\glyphat{158.479}{455.024}{NewPXMI}{7.9701}{46} 
\glyphat{166.495}{457.555}{NewPXMI_gnu}{10.9091}{24} 
\glyphat{173.160}{457.555}{pxsys}{10.9091}{185} 
\glyphat{177.044}{457.555}{NewPXMI}{10.9091}{49} 
\glyphat{182.640}{457.555}{pxsys}{10.9091}{186} 
\wordat{186.415}{457.555}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{193.080}{457.555}{zpl-Italic-lf-t1}{10.9090}{22.4291}{Then}
\wordat{202.753}{432.593}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{219.553}{432.593}{NewPXMI}{10.9091}{46} 
\glyphat{229.164}{432.593}{pxsys}{10.9091}{106} 
\wordat{232.328}{432.593}{zpl-Bold-lf-t1}{10.9090}{5.4545}{1}
\glyphat{237.865}{430.956}{NewPXMI}{7.9701}{40} 
\glyphat{242.535}{430.956}{pxmiaX}{7.9701}{61} 
\glyphat{247.867}{430.956}{pxsys}{7.9701}{156} 
\glyphat{256.632}{432.593}{pxsys}{10.9091}{0} 
\glyphat{266.570}{432.593}{NewPXMI}{10.9091}{22} 
\glyphat{274.399}{430.956}{NewPXMI}{7.9701}{46} 
\glyphat{280.595}{432.593}{pxsys}{10.9091}{185} 
\glyphat{284.479}{432.593}{NewPXMI}{10.9091}{40} 
\glyphat{290.871}{432.593}{pxsys}{10.9091}{186} 
\glyphat{294.646}{432.593}{pxsys}{10.9091}{106} 
\glyphat{300.842}{432.593}{pxsys}{10.9091}{20} 
\glyphat{311.823}{444.352}{txexs}{11.4873}{213} 
\glyphat{312.567}{419.241}{NewPXMI}{7.9701}{63} 
\glyphat{316.951}{419.241}{pxsys}{7.9701}{50} 
\glyphat{321.844}{419.241}{NewPXMI}{7.9701}{40} 
\wordat{328.838}{432.592}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{346.183}{432.592}{NewPXMI}{10.9091}{63} 
\glyphat{359.573}{444.352}{txexs}{11.4873}{213} 
\glyphat{356.391}{418.787}{NewPXMI}{7.9701}{49} 
\glyphat{360.480}{418.787}{pxsys}{7.9701}{106} 
\glyphat{362.871}{418.787}{NewPXMI}{7.9701}{38} 
\glyphat{369.550}{418.787}{pxsys}{7.9701}{157} 
\glyphat{373.646}{418.787}{NewPXMI}{7.9701}{63} 
\glyphat{352.259}{409.374}{NewPXMI}{7.9701}{49} 
\glyphat{356.348}{409.374}{pxsys}{7.9701}{20} 
\glyphat{361.998}{409.374}{NewPXMI}{7.9701}{46} 
\glyphat{367.864}{409.374}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{373.452}{409.374}{NewPXMI}{7.9701}{49} 
\glyphat{377.779}{409.374}{NewPXMI}{7.9701}{63} 
\wordat{383.981}{432.592}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{389.610}{432.592}{NewPXMI}{10.9091}{149} 
\wordat{496.094}{432.592}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(5.2)}
\wordat{79.370}{378.517}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.537}{378.517}{zpl-Regular-lf-t1}{10.9090}{46.8681}{Associate}
\glyphat{160.453}{378.517}{NewPXMI}{10.9091}{42} 
\glyphat{173.588}{378.517}{pxsys}{10.9091}{18} 
\glyphat{185.435}{378.517}{NewPXMI}{10.9091}{40} 
\wordat{195.093}{378.517}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{221.142}{378.517}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{240.003}{378.517}{zpl-Regular-lf-t1}{10.9090}{34.7505}{divisor}
\glyphat{278.134}{378.517}{NewPXMI}{10.9091}{49} 
\glyphat{287.505}{378.517}{pxmiaX}{10.9091}{61} 
\glyphat{298.698}{378.517}{NewPXMI}{10.9091}{49} 
\glyphat{304.294}{378.517}{pxsys}{10.9091}{185} 
\glyphat{307.850}{378.517}{NewPXMI}{10.9091}{42} 
\glyphat{317.210}{378.517}{pxsys}{10.9091}{186} 
\wordat{324.249}{378.517}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{337.405}{378.517}{NewPXMI}{10.9091}{38} 
\wordat{346.547}{378.517}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{354.881}{378.517}{zpl-Regular-lf-t1}{10.9090}{25.1031}{Then}
\glyphat{383.254}{378.517}{pxsys}{10.9091}{185} 
\glyphat{387.029}{378.517}{pxsys}{10.9091}{0} 
\wordat{394.327}{378.517}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{399.781}{378.517}{pxsys}{10.9091}{186} 
\glyphat{403.556}{382.477}{pxsys}{7.9701}{106} 
\glyphat{405.708}{382.477}{NewPXMI}{7.9701}{42} 
\glyphat{412.546}{382.477}{pxsys}{7.9701}{106} 
\glyphat{419.135}{378.517}{pxmiaX}{10.9091}{61} 
\glyphat{430.208}{378.517}{NewPXMI_gnu}{10.9091}{24} 
\glyphat{436.873}{378.517}{pxsys}{10.9091}{185} 
\glyphat{440.757}{378.517}{NewPXMI}{10.9091}{49} 
\glyphat{446.353}{378.517}{pxsys}{10.9091}{186} 
\wordat{453.398}{378.517}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{475.830}{378.517}{NewPXMI}{10.9091}{63} 
\glyphat{485.605}{378.517}{pxmiaX}{10.9091}{56} 
\glyphat{495.325}{378.517}{NewPXMI}{10.9091}{42} 
\wordat{507.950}{378.517}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{79.370}{364.426}{zpl-Regular-lf-t1}{10.9090}{50.6837}{equivalent}
\wordat{132.781}{364.426}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\glyphat{145.021}{364.426}{NewPXMI}{10.9091}{49} 
\glyphat{153.650}{364.426}{pxsys}{10.9091}{106} 
\glyphat{159.956}{364.426}{NewPXMI}{10.9091}{38} 
\glyphat{169.097}{364.426}{pxsys}{10.9091}{157} 
\glyphat{174.705}{364.426}{NewPXMI}{10.9091}{63} 
\wordat{180.705}{364.426}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{187.370}{364.426}{zpl-Regular-lf-t1}{10.9090}{20.8364}{This}
\wordat{210.934}{364.426}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\wordat{238.479}{364.426}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{242.112}{364.426}{zpl-Regular-lf-t1}{10.9090}{13.6364}{5.1}
\wordat{255.748}{364.426}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{262.108}{364.426}{zpl-Regular-lf-t1}{10.9090}{9.5237}{in}
}
\layer{
\wordat{274.359}{364.426}{zpl-Regular-lf-t1}{10.9090}{34.0691}{divisor}
\wordat{311.156}{364.426}{zpl-Regular-lf-t1}{10.9090}{42.9164}{notation.}
\put(508.599,364.426){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{339.870}{zpl-Bold-lf-t1}{10.9090}{16.3636}{5.2.}
\wordat{101.188}{339.870}{zpl-Bold-lf-t1}{10.9090}{8.4873}{A}
\wordat{112.403}{339.870}{zpl-Bold-lf-t1}{10.9090}{46.3310}{weighted}
\wordat{161.461}{339.870}{zpl-Bold-lf-t1}{10.9090}{51.7746}{truncation}
\wordat{215.963}{339.870}{zpl-Bold-lf-t1}{10.9090}{33.9382}{lemma}
\wordat{79.370}{321.794}{zpl-Regular-lf-t1}{10.9090}{15.1383}{Let}
\glyphat{97.342}{321.794}{NewPXMI}{10.9091}{40} 
\wordat{106.458}{321.794}{zpl-Regular-lf-t1}{10.9090}{11.0330}{be}
\wordat{120.217}{321.794}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{128.289}{321.794}{zpl-Regular-lf-t1}{10.9090}{24.4074}{finite}
\wordat{155.412}{321.794}{zpl-Regular-lf-t1}{10.9090}{15.8119}{set,}
\wordat{173.950}{321.794}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{194.776}{321.794}{zpl-Regular-lf-t1}{10.9090}{11.7173}{let}
\glyphat{209.218}{321.794}{pxsys}{10.9091}{73} 
\glyphat{220.323}{321.794}{pxsys}{10.9091}{18} 
\wordat{231.309}{321.794}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{236.839}{325.754}{NewPXMI}{7.9701}{40} 
\wordat{244.731}{321.794}{zpl-Regular-lf-t1}{10.9090}{11.0330}{be}
\wordat{258.490}{321.794}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{266.562}{321.794}{zpl-Regular-lf-t1}{10.9090}{30.1270}{family}
\wordat{299.415}{321.794}{zpl-Regular-lf-t1}{10.9090}{50.2473}{containing}
\glyphat{352.384}{321.794}{pxsys}{10.9091}{156} 
\wordat{363.104}{321.794}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{383.930}{321.794}{zpl-Regular-lf-t1}{10.9090}{29.8811}{closed}
\wordat{416.537}{321.794}{zpl-Regular-lf-t1}{10.9090}{28.5447}{under}
\wordat{447.797}{321.794}{zpl-Regular-lf-t1}{10.9090}{30.0522}{taking}
\wordat{480.576}{321.794}{zpl-Regular-lf-t1}{10.9090}{37.2365}{subsets.}
\wordat{79.370}{307.703}{zpl-Regular-lf-t1}{10.9090}{22.9111}{Give}
\wordat{105.764}{307.703}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\glyphat{131.889}{307.703}{NewPXMI}{10.9091}{63} 
\glyphat{141.969}{307.703}{pxsys}{10.9091}{50} 
\glyphat{152.758}{307.703}{NewPXMI}{10.9091}{40} 
\wordat{162.636}{307.703}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{171.682}{307.703}{zpl-Regular-lf-t1}{10.9090}{33.7045}{weight}
\glyphat{208.983}{307.703}{NewPXMI}{10.9091}{70} 
\glyphat{217.426}{306.066}{NewPXMI}{7.9701}{63} 
\glyphat{226.621}{307.703}{NewPXMI_gnu}{10.9091}{55} 
\wordat{238.239}{307.703}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{247.185}{307.703}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{269.506}{307.703}{zpl-Regular-lf-t1}{10.9090}{13.6754}{set}
\glyphat{286.781}{307.703}{NewPXMI}{10.9091}{70} 
\glyphat{295.203}{307.703}{pxsys}{10.9091}{185} 
\glyphat{298.759}{307.703}{NewPXMI}{10.9091}{42} 
\glyphat{308.119}{307.703}{pxsys}{10.9091}{186} 
\glyphat{315.974}{307.703}{pxmiaX}{10.9091}{61} 
\glyphat{327.361}{315.748}{txexs}{11.4873}{205} 
\glyphat{336.884}{305.171}{NewPXMI}{7.9701}{63} 
\glyphat{341.268}{305.171}{pxsys}{7.9701}{50} 
\glyphat{345.922}{305.171}{NewPXMI}{7.9701}{42} 
\glyphat{355.186}{307.703}{NewPXMI}{10.9091}{70} 
\glyphat{363.629}{306.066}{NewPXMI}{7.9701}{63} 
\wordat{368.510}{307.703}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{377.512}{307.703}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{398.143}{307.703}{NewPXMI}{10.9091}{54} 
\wordat{408.223}{307.703}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\wordat{415.041}{307.703}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{420.573}{311.663}{NewPXMI}{7.9701}{40} 
\glyphat{429.827}{307.703}{pxsys}{10.9091}{33} 
\glyphat{445.666}{307.703}{txmiaSTbb}{11.4873}{67} 
\wordat{456.805}{307.703}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{479.126}{307.703}{zpl-Regular-lf-t1}{10.9090}{36.7757}{disjoint}
\glyphat{79.152}{293.612}{NewPXMI}{10.9091}{42} 
\glyphat{88.839}{293.612}{NewPXMI}{10.9091}{150} 
\glyphat{93.388}{293.612}{NewPXMI}{10.9091}{43} 
\glyphat{105.181}{293.612}{pxsys}{10.9091}{18} 
\glyphat{116.276}{293.612}{NewPXMI}{10.9091}{40} 
\wordat{125.396}{293.612}{zpl-Regular-lf-t1}{10.9090}{16.6909}{put}
\glyphat{212.060}{277.779}{pxmiaX}{10.9091}{1} 
\glyphat{219.417}{276.143}{NewPXMI}{7.9701}{42} 
\glyphat{227.517}{277.779}{NewPXMI}{10.9091}{54} 
\glyphat{233.517}{277.779}{pxsys}{10.9091}{185} 
\glyphat{237.073}{277.779}{NewPXMI}{10.9091}{43} 
\glyphat{245.844}{277.779}{pxsys}{10.9091}{186} 
\glyphat{252.652}{277.779}{pxmiaX}{10.9091}{61} 
\glyphat{265.689}{289.539}{txexs}{11.4873}{213} 
\glyphat{262.818}{264.428}{NewPXMI}{7.9701}{44} 
\glyphat{271.107}{264.428}{pxsys}{7.9701}{18} 
\glyphat{276.758}{264.428}{NewPXMI}{7.9701}{42} 
\glyphat{283.596}{277.779}{pxsys}{10.9091}{185} 
\glyphat{287.371}{277.779}{pxsys}{10.9091}{0} 
\wordat{294.669}{277.779}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{300.123}{277.779}{pxsys}{10.9091}{186} 
\glyphat{303.898}{282.284}{pxsys}{7.9701}{106} 
\glyphat{306.050}{282.284}{NewPXMI}{7.9701}{42} 
\glyphat{312.888}{282.284}{pxsys}{7.9701}{106} 
\glyphat{315.200}{282.284}{pxsys}{7.9701}{0} 
\glyphat{320.532}{282.284}{pxsys}{7.9701}{106} 
\glyphat{322.684}{282.284}{NewPXMI}{7.9701}{44} 
\glyphat{330.973}{282.284}{pxsys}{7.9701}{106} 
\glyphat{334.545}{277.779}{NewPXMI}{10.9091}{54} 
\glyphat{340.545}{277.779}{pxsys}{10.9091}{185} 
\glyphat{344.101}{277.779}{NewPXMI}{10.9091}{43} 
\glyphat{355.294}{277.779}{pxsys}{10.9091}{91} 
\glyphat{365.003}{277.779}{NewPXMI}{10.9091}{44} 
\glyphat{376.349}{277.779}{pxsys}{10.9091}{186} 
\glyphat{380.298}{277.779}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{248.521}{zpl-Regular-lf-t1}{10.9090}{9.8250}{In}
}
\layer{
\wordat{91.109}{248.521}{zpl-Regular-lf-t1}{10.9090}{46.4627}{particular}
\glyphat{139.479}{248.521}{pxmiaX}{10.9091}{1} 
\glyphat{146.995}{246.884}{pxsys}{7.9701}{156} 
\glyphat{154.099}{248.521}{NewPXMI}{10.9091}{54} 
\glyphat{160.099}{248.521}{pxsys}{10.9091}{185} 
\glyphat{163.655}{248.521}{NewPXMI}{10.9091}{43} 
\glyphat{172.426}{248.521}{pxsys}{10.9091}{186} 
\glyphat{179.234}{248.521}{pxmiaX}{10.9091}{61} 
\glyphat{190.328}{248.521}{NewPXMI}{10.9091}{54} 
\glyphat{196.328}{248.521}{pxsys}{10.9091}{185} 
\glyphat{199.885}{248.521}{NewPXMI}{10.9091}{43} 
\glyphat{208.655}{248.521}{pxsys}{10.9091}{186} 
\wordat{212.425}{248.521}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{218.765}{248.521}{zpl-Regular-lf-t1}{10.9090}{46.2168}{Summing}
\wordat{266.895}{248.521}{zpl-Regular-lf-t1}{10.9090}{20.5052}{over}
\wordat{289.314}{248.521}{zpl-Regular-lf-t1}{10.9090}{11.5676}{all}
\glyphat{302.574}{248.521}{NewPXMI}{10.9091}{42} 
\glyphat{314.967}{248.521}{pxsys}{10.9091}{18} 
\glyphat{326.061}{248.521}{NewPXMI}{10.9091}{40} 
\wordat{334.360}{248.521}{zpl-Regular-lf-t1}{10.9090}{24.3112}{gives}
\glyphat{360.583}{256.566}{txexs}{11.4873}{205} 
\glyphat{369.708}{245.989}{NewPXMI}{7.9701}{42} 
\glyphat{378.862}{248.521}{pxmiaX}{10.9091}{1} 
\glyphat{386.219}{246.884}{NewPXMI}{7.9701}{42} 
\glyphat{394.319}{248.521}{NewPXMI}{10.9091}{54} 
\glyphat{400.319}{248.521}{pxsys}{10.9091}{185} 
\glyphat{404.094}{248.521}{pxsys}{10.9091}{156} 
\glyphat{412.090}{248.521}{pxsys}{10.9091}{186} 
\glyphat{418.897}{248.521}{pxmiaX}{10.9091}{61} 
\glyphat{429.992}{248.521}{NewPXMI}{10.9091}{54} 
\glyphat{435.992}{248.521}{pxsys}{10.9091}{185} 
\glyphat{439.875}{248.521}{NewPXMI}{10.9091}{40} 
\glyphat{446.268}{248.521}{pxsys}{10.9091}{186} 
\wordat{450.038}{248.521}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{454.785}{248.521}{zpl-Regular-lf-t1}{10.9090}{11.5248}{by}
\wordat{468.223}{248.521}{zpl-Regular-lf-t1}{10.9090}{47.6814}{cancelling}
\wordat{79.370}{234.430}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{97.919}{234.430}{zpl-Regular-lf-t1}{10.9090}{49.9392}{coefficient}
\wordat{150.818}{234.430}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{163.559}{234.430}{zpl-Regular-lf-t1}{10.9090}{27.1395}{every}
\wordat{193.658}{234.430}{zpl-Regular-lf-t1}{10.9090}{33.5710}{proper}
\wordat{230.178}{234.430}{zpl-Regular-lf-t1}{10.9090}{34.0384}{subset.}
\wordat{268.845}{234.430}{zpl-Regular-lf-t1}{10.9090}{27.1172}{Write}
\glyphat{298.698}{234.430}{NewPXMI}{10.9091}{42} 
\glyphat{310.611}{234.430}{pxsys}{10.9091}{184} 
\glyphat{320.789}{234.430}{NewPXMI}{10.9091}{63} 
\wordat{329.741}{234.430}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{346.491}{234.430}{NewPXMI}{10.9091}{42} 
\glyphat{358.404}{234.430}{pxsys}{10.9091}{91} 
\glyphat{368.462}{234.430}{pxsys}{10.9091}{102} 
\glyphat{374.047}{234.430}{NewPXMI}{10.9091}{63} 
\glyphat{380.047}{234.430}{pxsys}{10.9091}{103} 
\wordat{388.257}{234.430}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{410.269}{234.430}{NewPXMI}{10.9091}{22} 
\glyphat{420.807}{234.430}{pxsys}{10.9091}{0} 
\glyphat{430.985}{234.430}{NewPXMI}{10.9091}{63} 
\wordat{439.937}{234.430}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{457.124}{234.430}{NewPXMI}{10.9091}{22} 
\glyphat{467.662}{234.430}{pxsys}{10.9091}{110} 
\glyphat{475.495}{234.430}{pxsys}{10.9091}{102} 
\glyphat{481.080}{234.430}{NewPXMI}{10.9091}{63} 
\glyphat{487.080}{234.430}{pxsys}{10.9091}{103} 
\wordat{492.334}{234.430}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{499.734}{234.430}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\glyphat{79.588}{220.339}{NewPXMI}{10.9091}{22} 
\glyphat{90.606}{220.339}{pxsys}{10.9091}{18} 
\glyphat{101.701}{220.339}{NewPXMI}{10.9091}{40} 
\wordat{110.821}{220.339}{zpl-Regular-lf-t1}{10.9090}{30.0655}{define}
\glyphat{169.217}{206.247}{NewPXMI_gnu}{10.9091}{37} 
\glyphat{175.402}{206.247}{NewPXMI}{10.9091}{22} 
\glyphat{186.421}{206.247}{pxmiaX}{10.9091}{61} 
\glyphat{196.752}{206.247}{pxsys}{10.9091}{102} 
\glyphat{202.010}{206.247}{pxsys}{10.9091}{185} 
\glyphat{205.566}{206.247}{NewPXMI}{10.9091}{42} 
\glyphat{215.253}{206.247}{NewPXMI}{10.9091}{150} 
\glyphat{220.337}{206.247}{NewPXMI}{10.9091}{63} 
\glyphat{226.337}{206.247}{pxsys}{10.9091}{186} 
\wordat{233.144}{206.247}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{238.686}{206.247}{NewPXMI}{10.9091}{42} 
\glyphat{251.079}{206.247}{pxsys}{10.9091}{18} 
\glyphat{262.272}{206.247}{NewPXMI}{10.9091}{22} 
\glyphat{270.584}{206.247}{NewPXMI}{10.9091}{150} 
\glyphat{277.861}{206.247}{NewPXMI}{10.9091}{42} 
\glyphat{290.253}{206.247}{pxsys}{10.9091}{50} 
\glyphat{299.875}{206.247}{pxsys}{10.9091}{73} 
\glyphat{308.275}{206.247}{NewPXMI}{10.9091}{150} 
\glyphat{316.086}{206.247}{NewPXMI}{10.9091}{63} 
\glyphat{325.119}{206.247}{pxsys}{10.9091}{50} 
\glyphat{334.959}{206.247}{NewPXMI}{10.9091}{22} 
\glyphat{345.366}{206.247}{pxsys}{10.9091}{110} 
\glyphat{352.850}{206.247}{NewPXMI}{10.9091}{42} 
\glyphat{362.537}{206.247}{NewPXMI}{10.9091}{150} 
\glyphat{369.814}{206.247}{NewPXMI}{10.9091}{42} 
\glyphat{381.595}{206.247}{pxsys}{10.9091}{184} 
\glyphat{391.643}{206.247}{NewPXMI}{10.9091}{63} 
\glyphat{400.675}{206.247}{pxmiaX}{10.9091}{56} 
\glyphat{409.861}{206.247}{pxsys}{10.9091}{73} 
\glyphat{417.934}{206.247}{pxsys}{10.9091}{103} 
\glyphat{423.366}{206.247}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{187.161}{zpl-Regular-lf-t1}{10.9090}{23.8364}{Here}
}
\layer{
\wordat{105.934}{187.161}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{123.955}{187.161}{zpl-Regular-lf-t1}{10.9090}{47.5746}{boundary}
\wordat{174.257}{187.161}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{184.785}{187.161}{zpl-Regular-lf-t1}{10.9090}{33.1091}{always}
\wordat{220.621}{187.161}{zpl-Regular-lf-t1}{10.9090}{35.8473}{relative}
\wordat{259.196}{187.161}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\wordat{271.326}{187.161}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{289.348}{187.161}{zpl-Regular-lf-t1}{10.9090}{23.8473}{fixed}
\wordat{315.923}{187.161}{zpl-Regular-lf-t1}{10.9090}{30.7527}{family}
\glyphat{349.403}{187.161}{pxsys}{10.9091}{73} 
\wordat{357.476}{187.161}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{166.087}{zpl-Bold-lf-t1}{10.9090}{36.9709}{Lemma}
\wordat{119.068}{166.087}{zpl-Bold-lf-t1}{10.9090}{13.6364}{5.3}
\wordat{135.432}{166.087}{zpl-Regular-lf-t1}{10.9090}{50.0946}{(Weighted}
\wordat{188.254}{166.087}{zpl-Regular-lf-t1}{10.9090}{53.8691}{truncation)}
\wordat{242.123}{166.087}{zpl-Bold-lf-t1}{10.9090}{2.7273}{.}
\wordat{249.759}{166.087}{zpl-Italic-lf-t1}{10.9090}{36.3710}{Suppose}
\glyphat{288.857}{166.087}{pxsys}{10.9091}{106} 
\glyphat{292.021}{166.087}{pxmiaX}{10.9091}{1} 
\glyphat{299.377}{164.451}{NewPXMI}{7.9701}{42} 
\glyphat{307.478}{166.087}{NewPXMI}{10.9091}{54} 
\glyphat{313.478}{166.087}{pxsys}{10.9091}{185} 
\glyphat{317.034}{166.087}{NewPXMI}{10.9091}{43} 
\glyphat{325.805}{166.087}{pxsys}{10.9091}{186} 
\glyphat{329.580}{166.087}{pxsys}{10.9091}{106} 
\glyphat{335.776}{166.087}{pxsys}{10.9091}{20} 
\glyphat{347.198}{166.087}{NewPXMI}{10.9091}{34} 
\glyphat{358.151}{166.087}{pxsys}{10.9091}{185} 
\glyphat{361.707}{166.087}{NewPXMI}{10.9091}{42} 
\glyphat{371.067}{166.087}{pxsys}{10.9091}{186} 
\wordat{377.569}{166.087}{zpl-Italic-lf-t1}{10.9090}{11.9564}{for}
\wordat{392.253}{166.087}{zpl-Italic-lf-t1}{10.9090}{10.9091}{all}
\wordat{405.889}{166.087}{zpl-Italic-lf-t1}{10.9090}{33.3273}{disjoint}
\glyphat{441.725}{166.087}{NewPXMI}{10.9091}{42} 
\glyphat{451.413}{166.087}{NewPXMI}{10.9091}{150} 
\glyphat{455.962}{166.087}{NewPXMI}{10.9091}{43} 
\wordat{464.732}{166.087}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{471.398}{166.087}{zpl-Italic-lf-t1}{10.9090}{22.4291}{Then}
\glyphat{177.965}{154.017}{txexs}{11.4873}{12} 
\glyphat{177.965}{147.123}{txexs}{11.4873}{12} 
\glyphat{177.965}{140.228}{txexs}{11.4873}{12} 
\glyphat{177.965}{133.334}{txexs}{11.4873}{12} 
\glyphat{177.965}{126.439}{txexs}{11.4873}{12} 
\glyphat{181.390}{133.824}{NewPXMI}{10.9091}{54} 
\glyphat{187.390}{133.824}{pxsys}{10.9091}{185} 
\glyphat{191.274}{133.824}{NewPXMI}{10.9091}{40} 
\glyphat{197.666}{133.824}{pxsys}{10.9091}{186} 
\glyphat{203.863}{133.824}{pxsys}{10.9091}{0} 
\glyphat{214.685}{145.584}{txexs}{11.4873}{213} 
\glyphat{213.428}{120.385}{NewPXMI}{7.9701}{42} 
\glyphat{220.266}{120.385}{pxsys}{7.9701}{50} 
\glyphat{225.080}{120.385}{pxsys}{7.9701}{73} 
\glyphat{232.796}{133.824}{pxmiaX}{10.9091}{1} 
\glyphat{240.153}{132.188}{NewPXMI}{7.9701}{42} 
\glyphat{248.254}{133.824}{NewPXMI}{10.9091}{54} 
\glyphat{254.254}{133.824}{pxsys}{10.9091}{185} 
\glyphat{258.029}{133.824}{pxsys}{10.9091}{156} 
\glyphat{266.025}{133.824}{pxsys}{10.9091}{186} 
\glyphat{269.799}{154.017}{txexs}{11.4873}{12} 
\glyphat{269.799}{147.123}{txexs}{11.4873}{12} 
\glyphat{269.799}{140.228}{txexs}{11.4873}{12} 
\glyphat{269.799}{133.333}{txexs}{11.4873}{12} 
\glyphat{269.799}{126.439}{txexs}{11.4873}{12} 
\glyphat{275.491}{133.824}{pxsys}{10.9091}{20} 
\glyphat{295.521}{145.584}{txexs}{11.4873}{213} 
\glyphat{286.474}{120.015}{pxsys}{7.9701}{185} 
\glyphat{289.072}{120.015}{NewPXMI}{7.9701}{42} 
\glyphat{296.150}{120.015}{NewPXMI}{7.9701}{150} 
\glyphat{298.541}{120.015}{NewPXMI}{7.9701}{63} 
\glyphat{302.924}{120.015}{pxsys}{7.9701}{186} 
\glyphat{305.682}{120.015}{pxsys}{7.9701}{50} 
\glyphat{310.655}{120.015}{NewPXMI_gnu}{7.9701}{37} 
\glyphat{315.095}{120.015}{NewPXMI}{7.9701}{40} 
\glyphat{338.019}{142.905}{NewPXMI}{10.9091}{70} 
\glyphat{346.462}{141.269}{NewPXMI}{7.9701}{63} 
\glyphat{322.888}{126.248}{NewPXMI}{10.9091}{70} 
\glyphat{331.310}{126.248}{pxsys}{10.9091}{185} 
\glyphat{334.866}{126.248}{NewPXMI}{10.9091}{42} 
\glyphat{346.648}{126.248}{pxsys}{10.9091}{184} 
\glyphat{356.695}{126.248}{NewPXMI}{10.9091}{63} 
\glyphat{362.695}{126.248}{pxsys}{10.9091}{186} 
\glyphat{368.106}{133.825}{NewPXMI}{10.9091}{34} 
\glyphat{379.059}{133.825}{pxsys}{10.9091}{185} 
\glyphat{382.615}{133.825}{NewPXMI}{10.9091}{42} 
\glyphat{394.397}{133.825}{pxsys}{10.9091}{184} 
\glyphat{404.444}{133.825}{NewPXMI}{10.9091}{63} 
\glyphat{410.444}{133.825}{pxsys}{10.9091}{186} 
\glyphat{414.393}{133.825}{NewPXMI}{10.9091}{149} 
\wordat{496.092}{133.825}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(5.3)}
\wordat{79.370}{98.125}{zpl-Italic-lf-t1}{10.9090}{6.5455}{If}
\wordat{88.647}{98.125}{zpl-Italic-lf-t1}{10.9090}{23.2145}{every}
\wordat{114.583}{98.125}{zpl-Italic-lf-t1}{10.9090}{11.9018}{set}
\wordat{129.216}{98.125}{zpl-Italic-lf-t1}{10.9090}{30.9491}{outside}
\glyphat{162.890}{98.125}{pxsys}{10.9091}{73} 
\wordat{173.690}{98.125}{zpl-Italic-lf-t1}{10.9090}{14.2801}{has}
\wordat{190.702}{98.125}{zpl-Italic-lf-t1}{10.9090}{28.9886}{weight}
\wordat{222.422}{98.125}{zpl-Italic-lf-t1}{10.9090}{8.3238}{at}
\wordat{233.467}{98.125}{zpl-Italic-lf-t1}{10.9090}{19.4222}{least}
\glyphat{255.399}{98.125}{NewPXMI}{10.9091}{41} 
\glyphat{266.024}{98.125}{NewPXMI_gnu}{10.9091}{55} 
}
\layer{
\wordat{276.595}{98.125}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{282.045}{98.125}{zpl-Italic-lf-t1}{10.9090}{2.6782}{,}
\wordat{287.455}{98.125}{zpl-Italic-lf-t1}{10.9090}{12.8124}{the}
\wordat{302.999}{98.125}{zpl-Italic-lf-t1}{10.9090}{21.4255}{right}
\wordat{327.146}{98.125}{zpl-Italic-lf-t1}{10.9090}{16.6690}{side}
\wordat{346.546}{98.125}{zpl-Italic-lf-t1}{10.9090}{7.1454}{is}
\wordat{356.413}{98.125}{zpl-Italic-lf-t1}{10.9090}{8.3238}{at}
\wordat{367.468}{98.125}{zpl-Italic-lf-t1}{10.9090}{20.6113}{most}
\glyphat{390.585}{98.125}{NewPXMI}{10.9091}{41} 
\glyphat{397.948}{102.085}{pxsys}{7.9701}{0} 
\wordat{403.280}{102.085}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{409.582}{106.170}{txexs}{11.4873}{205} 
\glyphat{418.865}{95.594}{pxsys}{7.9701}{185} 
\glyphat{421.463}{95.594}{NewPXMI}{7.9701}{42} 
\glyphat{428.541}{95.594}{NewPXMI}{7.9701}{150} 
\glyphat{430.932}{95.594}{NewPXMI}{7.9701}{63} 
\glyphat{435.315}{95.594}{pxsys}{7.9701}{186} 
\glyphat{438.073}{95.594}{pxsys}{7.9701}{50} 
\glyphat{443.046}{95.594}{NewPXMI_gnu}{7.9701}{37} 
\glyphat{447.486}{95.594}{NewPXMI}{7.9701}{40} 
\glyphat{454.582}{98.125}{NewPXMI}{10.9091}{70} 
\glyphat{463.024}{96.489}{NewPXMI}{7.9701}{63} 
\glyphat{468.342}{98.125}{NewPXMI}{10.9091}{34} 
\glyphat{479.295}{98.125}{pxsys}{10.9091}{185} 
\glyphat{482.851}{98.125}{NewPXMI}{10.9091}{42} 
\glyphat{494.633}{98.125}{pxsys}{10.9091}{184} 
\glyphat{504.680}{98.125}{NewPXMI}{10.9091}{63} 
\glyphat{510.680}{98.125}{pxsys}{10.9091}{186} 
\wordat{514.460}{98.125}{zpl-Italic-lf-t1}{10.9090}{2.6782}{.}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(322.779,136.459){\rule{43.696bp}{0.644bp}}
}

\pdfbookmark[1]{5 Truncating inclusion--exclusion by weight}{heading5}
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(241.110,361.063){\hyperlink{sheet13}{\linkarea{\rule{15.629bp}{12.334bp}}}}
}}
\finishsheet
\startsheet{14}
\layer{
\wordat{78.922}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{14}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.648}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.370}{751.561}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.963}{751.561}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{129.748}{751.561}{zpl-Regular-lf-t1}{10.9090}{36.0546}{disjoint}
\glyphat{168.748}{751.561}{NewPXMI}{10.9091}{22} 
\glyphat{177.061}{751.561}{NewPXMI}{10.9091}{150} 
\glyphat{181.610}{751.561}{NewPXMI}{10.9091}{43} 
\glyphat{193.403}{751.561}{pxsys}{10.9091}{18} 
\glyphat{204.497}{751.561}{NewPXMI}{10.9091}{40} 
\wordat{213.617}{751.561}{zpl-Regular-lf-t1}{10.9090}{11.9564}{let}
\glyphat{206.527}{725.073}{NewPXMI}{10.9091}{39} 
\glyphat{214.131}{725.073}{pxsys}{10.9091}{185} 
\glyphat{218.123}{725.073}{NewPXMI}{10.9091}{22} 
\glyphat{226.436}{725.073}{NewPXMI}{10.9091}{150} 
\glyphat{230.985}{725.073}{NewPXMI}{10.9091}{43} 
\glyphat{239.756}{725.073}{pxsys}{10.9091}{186} 
\glyphat{246.553}{725.073}{pxmiaX}{10.9091}{61} 
\glyphat{257.647}{725.073}{NewPXMI}{10.9091}{54} 
\glyphat{263.647}{725.073}{pxsys}{10.9091}{185} 
\glyphat{267.640}{725.073}{NewPXMI}{10.9091}{22} 
\glyphat{278.047}{725.073}{pxsys}{10.9091}{91} 
\glyphat{287.767}{725.073}{NewPXMI}{10.9091}{43} 
\glyphat{296.538}{725.073}{pxsys}{10.9091}{186} 
\glyphat{302.734}{725.073}{pxsys}{10.9091}{0} 
\glyphat{314.099}{736.833}{txexs}{11.4873}{213} 
\glyphat{312.296}{711.722}{NewPXMI}{7.9701}{42} 
\glyphat{319.134}{711.722}{pxsys}{7.9701}{18} 
\glyphat{325.104}{711.722}{NewPXMI}{7.9701}{22} 
\glyphat{312.842}{704.138}{NewPXMI}{7.9701}{42} 
\glyphat{319.680}{704.138}{pxsys}{7.9701}{50} 
\glyphat{324.494}{704.138}{pxsys}{7.9701}{73} 
\glyphat{332.756}{725.073}{pxmiaX}{10.9091}{1} 
\glyphat{340.113}{723.437}{NewPXMI}{7.9701}{42} 
\glyphat{348.213}{725.073}{NewPXMI}{10.9091}{54} 
\glyphat{354.213}{725.073}{pxsys}{10.9091}{185} 
\glyphat{357.769}{725.073}{NewPXMI}{10.9091}{43} 
\glyphat{366.540}{725.073}{pxsys}{10.9091}{186} 
\glyphat{370.642}{725.073}{NewPXMI}{10.9091}{150} 
\glyphat{220.891}{683.457}{NewPXMI}{10.9091}{23} 
\glyphat{227.775}{683.457}{pxsys}{10.9091}{185} 
\glyphat{231.767}{683.457}{NewPXMI}{10.9091}{22} 
\glyphat{239.753}{683.457}{pxsys}{10.9091}{186} 
\glyphat{246.560}{683.457}{pxmiaX}{10.9091}{61} 
\glyphat{266.555}{695.217}{txexs}{11.4873}{213} 
\glyphat{256.886}{669.648}{pxsys}{7.9701}{185} 
\glyphat{259.484}{669.648}{NewPXMI}{7.9701}{42} 
\glyphat{266.562}{669.648}{NewPXMI}{7.9701}{150} 
\glyphat{268.953}{669.648}{NewPXMI}{7.9701}{63} 
\glyphat{273.336}{669.648}{pxsys}{7.9701}{186} 
\glyphat{276.094}{669.648}{pxsys}{7.9701}{50} 
\glyphat{281.067}{669.648}{NewPXMI_gnu}{7.9701}{37} 
\glyphat{285.586}{669.648}{NewPXMI}{7.9701}{22} 
\glyphat{309.674}{692.538}{NewPXMI}{10.9091}{70} 
\glyphat{318.117}{690.902}{NewPXMI}{7.9701}{63} 
\glyphat{294.543}{675.881}{NewPXMI}{10.9091}{70} 
\glyphat{302.965}{675.881}{pxsys}{10.9091}{185} 
\glyphat{306.521}{675.881}{NewPXMI}{10.9091}{42} 
\glyphat{318.303}{675.881}{pxsys}{10.9091}{184} 
\glyphat{328.350}{675.881}{NewPXMI}{10.9091}{63} 
\glyphat{334.350}{675.881}{pxsys}{10.9091}{186} 
\glyphat{339.762}{683.457}{NewPXMI}{10.9091}{34} 
\glyphat{350.715}{683.457}{pxsys}{10.9091}{185} 
\glyphat{354.271}{683.457}{NewPXMI}{10.9091}{42} 
\glyphat{366.053}{683.457}{pxsys}{10.9091}{184} 
\glyphat{376.100}{683.457}{NewPXMI}{10.9091}{63} 
\glyphat{382.100}{683.457}{pxsys}{10.9091}{186} 
\glyphat{386.049}{683.457}{NewPXMI}{10.9091}{149} 
\wordat{78.825}{646.335}{zpl-Regular-lf-t1}{10.9090}{15.1063}{We}
\wordat{96.583}{646.335}{zpl-Regular-lf-t1}{10.9090}{25.2306}{show}
\glyphat{124.473}{646.335}{pxsys}{10.9091}{106} 
\glyphat{127.855}{646.335}{NewPXMI}{10.9091}{39} 
\glyphat{135.458}{646.335}{pxsys}{10.9091}{185} 
\glyphat{139.451}{646.335}{NewPXMI}{10.9091}{22} 
\glyphat{147.764}{646.335}{NewPXMI}{10.9091}{150} 
\glyphat{152.313}{646.335}{NewPXMI}{10.9091}{43} 
\glyphat{161.084}{646.335}{pxsys}{10.9091}{186} 
\glyphat{164.859}{646.335}{pxsys}{10.9091}{106} 
\glyphat{171.044}{646.335}{pxsys}{10.9091}{20} 
\glyphat{182.248}{646.335}{NewPXMI}{10.9091}{23} 
\glyphat{189.131}{646.335}{pxsys}{10.9091}{185} 
\glyphat{193.124}{646.335}{NewPXMI}{10.9091}{22} 
\glyphat{201.109}{646.335}{pxsys}{10.9091}{186} 
\wordat{207.542}{646.335}{zpl-Regular-lf-t1}{10.9090}{11.5248}{by}
\wordat{221.729}{646.335}{zpl-Regular-lf-t1}{10.9090}{45.7144}{induction}
\wordat{270.095}{646.335}{zpl-Regular-lf-t1}{10.9090}{12.0594}{on}
\glyphat{284.810}{646.335}{pxsys}{10.9091}{106} 
\glyphat{288.192}{646.335}{NewPXMI}{10.9091}{22} 
\glyphat{296.177}{646.335}{pxsys}{10.9091}{106} 
\wordat{299.341}{646.335}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{305.927}{646.335}{zpl-Regular-lf-t1}{10.9090}{15.7370}{For}
\glyphat{324.532}{646.335}{NewPXMI}{10.9091}{22} 
\glyphat{335.550}{646.335}{pxmiaX}{10.9091}{61} 
\glyphat{345.881}{646.335}{pxsys}{10.9091}{156} 
\wordat{356.528}{646.335}{zpl-Regular-lf-t1}{10.9090}{21.4567}{both}
}
\layer{
\wordat{380.636}{646.335}{zpl-Regular-lf-t1}{10.9090}{23.8301}{sides}
\wordat{407.128}{646.335}{zpl-Regular-lf-t1}{10.9090}{14.6893}{are}
\wordat{424.469}{646.335}{zpl-Regular-lf-t1}{10.9090}{23.1993}{zero.}
\wordat{451.581}{646.335}{zpl-Regular-lf-t1}{10.9090}{15.7370}{For}
\glyphat{470.297}{646.335}{NewPXMI}{10.9091}{63} 
\glyphat{479.330}{646.335}{pxsys}{10.9091}{50} 
\glyphat{489.170}{646.335}{NewPXMI}{10.9091}{22} 
\wordat{499.805}{646.335}{zpl-Regular-lf-t1}{10.9090}{16.1005}{use}
\glyphat{79.370}{632.244}{pxmiaX}{10.9091}{1} 
\glyphat{86.727}{630.608}{NewPXMI}{7.9701}{42} 
\glyphat{94.827}{632.244}{NewPXMI}{10.9091}{54} 
\glyphat{100.827}{632.244}{pxsys}{10.9091}{185} 
\glyphat{104.383}{632.244}{NewPXMI}{10.9091}{43} 
\glyphat{115.576}{632.244}{pxsys}{10.9091}{184} 
\glyphat{125.634}{632.244}{NewPXMI}{10.9091}{63} 
\glyphat{131.634}{632.244}{pxsys}{10.9091}{186} 
\glyphat{138.431}{632.244}{pxmiaX}{10.9091}{61} 
\glyphat{148.762}{632.244}{pxmiaX}{10.9091}{1} 
\glyphat{156.121}{630.608}{NewPXMI}{7.9701}{42} 
\glyphat{164.221}{632.244}{NewPXMI}{10.9091}{54} 
\glyphat{170.221}{632.244}{pxsys}{10.9091}{185} 
\glyphat{173.777}{632.244}{NewPXMI}{10.9091}{43} 
\glyphat{182.548}{632.244}{pxsys}{10.9091}{186} 
\glyphat{188.745}{632.244}{pxsys}{10.9091}{184} 
\glyphat{198.465}{632.244}{pxmiaX}{10.9091}{1} 
\glyphat{205.827}{630.608}{NewPXMI}{7.9701}{42} 
\glyphat{212.665}{630.608}{pxsys}{7.9701}{184} 
\glyphat{218.236}{630.608}{NewPXMI}{7.9701}{63} 
\glyphat{223.881}{632.244}{NewPXMI}{10.9091}{54} 
\glyphat{229.881}{632.244}{pxsys}{10.9091}{185} 
\glyphat{233.437}{632.244}{NewPXMI}{10.9091}{43} 
\glyphat{242.208}{632.244}{pxsys}{10.9091}{186} 
\wordat{248.711}{632.244}{zpl-Regular-lf-t1}{10.9090}{27.0759}{when}
\glyphat{278.842}{632.244}{NewPXMI}{10.9091}{63} 
\glyphat{287.875}{632.244}{pxmiaX}{10.9091}{56} 
\glyphat{296.842}{632.244}{NewPXMI}{10.9091}{42} 
\wordat{306.199}{632.244}{zpl-Regular-lf-t1}{10.9090}{2.7327}{.}
\wordat{312.867}{632.244}{zpl-Regular-lf-t1}{10.9090}{38.6954}{Because}
\wordat{354.295}{632.244}{zpl-Regular-lf-t1}{10.9090}{15.3251}{the}
\wordat{372.342}{632.244}{zpl-Regular-lf-t1}{10.9090}{40.0399}{retained}
\wordat{415.115}{632.244}{zpl-Regular-lf-t1}{10.9090}{18.0688}{sets}
\wordat{435.916}{632.244}{zpl-Regular-lf-t1}{10.9090}{15.0191}{are}
\wordat{453.657}{632.244}{zpl-Regular-lf-t1}{10.9090}{30.5519}{closed}
\wordat{486.942}{632.244}{zpl-Regular-lf-t1}{10.9090}{29.1855}{under}
\wordat{79.370}{618.153}{zpl-Regular-lf-t1}{10.9090}{30.6655}{taking}
\wordat{112.763}{618.153}{zpl-Regular-lf-t1}{10.9090}{37.9964}{subsets,}
\glyphat{180.935}{602.320}{NewPXMI}{10.9091}{39} 
\glyphat{188.539}{602.320}{pxsys}{10.9091}{185} 
\glyphat{192.531}{602.320}{NewPXMI}{10.9091}{22} 
\glyphat{200.844}{602.320}{NewPXMI}{10.9091}{150} 
\glyphat{205.393}{602.320}{NewPXMI}{10.9091}{43} 
\glyphat{214.164}{602.320}{pxsys}{10.9091}{186} 
\glyphat{220.961}{602.320}{pxmiaX}{10.9091}{61} 
\glyphat{231.510}{602.320}{NewPXMI}{10.9091}{39} 
\glyphat{239.113}{602.320}{pxsys}{10.9091}{185} 
\glyphat{243.106}{602.320}{NewPXMI}{10.9091}{22} 
\glyphat{253.513}{602.320}{pxsys}{10.9091}{0} 
\glyphat{263.571}{602.320}{NewPXMI}{10.9091}{63} 
\glyphat{269.899}{602.320}{NewPXMI}{10.9091}{150} 
\glyphat{274.437}{602.320}{NewPXMI}{10.9091}{43} 
\glyphat{285.641}{602.320}{pxsys}{10.9091}{184} 
\glyphat{295.688}{602.320}{NewPXMI}{10.9091}{63} 
\glyphat{301.688}{602.320}{pxsys}{10.9091}{186} 
\glyphat{307.884}{602.320}{pxsys}{10.9091}{184} 
\glyphat{332.275}{614.080}{txexs}{11.4873}{213} 
\glyphat{317.446}{588.511}{NewPXMI}{7.9701}{42} 
\wordat{324.284}{588.511}{zpl-Regular-lf-t1}{7.9700}{1.9925}{:}
\glyphat{327.608}{588.511}{pxsys}{7.9701}{185} 
\glyphat{330.206}{588.511}{NewPXMI}{7.9701}{42} 
\glyphat{337.284}{588.511}{NewPXMI}{7.9701}{150} 
\glyphat{339.675}{588.511}{NewPXMI}{7.9701}{63} 
\glyphat{344.058}{588.511}{pxsys}{7.9701}{186} 
\glyphat{346.816}{588.511}{pxsys}{7.9701}{50} 
\glyphat{351.789}{588.511}{NewPXMI_gnu}{7.9701}{37} 
\glyphat{356.308}{588.511}{NewPXMI}{7.9701}{22} 
\glyphat{363.958}{602.320}{pxmiaX}{10.9091}{1} 
\glyphat{371.315}{600.684}{NewPXMI}{7.9701}{42} 
\glyphat{378.153}{600.684}{pxsys}{7.9701}{184} 
\glyphat{383.724}{600.684}{NewPXMI}{7.9701}{63} 
\glyphat{389.370}{602.320}{NewPXMI}{10.9091}{54} 
\glyphat{395.370}{602.320}{pxsys}{10.9091}{185} 
\glyphat{398.926}{602.320}{NewPXMI}{10.9091}{43} 
\glyphat{407.697}{602.320}{pxsys}{10.9091}{186} 
\glyphat{411.646}{602.320}{NewPXMI}{10.9091}{149} 
\wordat{496.094}{602.320}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(5.4)}
\wordat{78.945}{569.835}{zpl-Regular-lf-t1}{10.9090}{25.8264}{After}
\wordat{107.909}{569.835}{zpl-Regular-lf-t1}{10.9090}{31.2788}{taking}
\wordat{142.337}{569.835}{zpl-Regular-lf-t1}{10.9090}{41.4157}{absolute}
\wordat{186.891}{569.835}{zpl-Regular-lf-t1}{10.9090}{34.3054}{values,}
\wordat{224.445}{569.835}{zpl-Regular-lf-t1}{10.9090}{42.4728}{multiply}
\wordat{270.067}{569.835}{zpl-Regular-lf-t1}{10.9090}{12.0063}{by}
\glyphat{285.327}{569.835}{NewPXMI}{10.9091}{70} 
\glyphat{293.770}{568.199}{NewPXMI}{7.9701}{63} 
\wordat{301.795}{569.835}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{323.771}{569.835}{zpl-Regular-lf-t1}{10.9090}{21.2531}{sum}
\wordat{348.173}{569.835}{zpl-Regular-lf-t1}{10.9090}{21.3755}{over}
\glyphat{373.022}{569.835}{NewPXMI}{10.9091}{63} 
\glyphat{382.633}{569.835}{pxsys}{10.9091}{50} 
\glyphat{393.040}{569.835}{NewPXMI}{10.9091}{22} 
\wordat{401.031}{569.835}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
}
\layer{
\wordat{408.998}{569.835}{zpl-Regular-lf-t1}{10.9090}{48.0921}{Induction}
\wordat{460.239}{569.835}{zpl-Regular-lf-t1}{10.9090}{36.9314}{bounds}
\wordat{500.309}{569.835}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{79.370}{555.744}{zpl-Regular-lf-t1}{10.9090}{27.4691}{result}
\wordat{109.566}{555.744}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\glyphat{165.034}{539.911}{NewPXMI}{10.9091}{70} 
\glyphat{173.456}{539.911}{pxsys}{10.9091}{185} 
\glyphat{177.449}{539.911}{NewPXMI}{10.9091}{22} 
\glyphat{185.434}{539.911}{pxsys}{10.9091}{186} 
\glyphat{189.209}{539.911}{pxsys}{10.9091}{106} 
\glyphat{192.590}{539.911}{NewPXMI}{10.9091}{39} 
\glyphat{200.194}{539.911}{pxsys}{10.9091}{185} 
\glyphat{204.187}{539.911}{NewPXMI}{10.9091}{22} 
\glyphat{212.500}{539.911}{NewPXMI}{10.9091}{150} 
\glyphat{217.049}{539.911}{NewPXMI}{10.9091}{43} 
\glyphat{225.820}{539.911}{pxsys}{10.9091}{186} 
\glyphat{229.594}{539.911}{pxsys}{10.9091}{106} 
\glyphat{235.780}{539.911}{pxsys}{10.9091}{20} 
\glyphat{246.884}{551.671}{txexs}{11.4873}{213} 
\glyphat{247.006}{526.560}{NewPXMI}{7.9701}{63} 
\glyphat{251.390}{526.560}{pxsys}{7.9701}{50} 
\glyphat{256.363}{526.560}{NewPXMI}{7.9701}{22} 
\glyphat{264.124}{539.911}{NewPXMI}{10.9091}{70} 
\glyphat{272.567}{538.275}{NewPXMI}{7.9701}{63} 
\glyphat{277.667}{539.911}{NewPXMI}{10.9091}{23} 
\glyphat{284.551}{539.911}{pxsys}{10.9091}{185} 
\glyphat{288.543}{539.911}{NewPXMI}{10.9091}{22} 
\glyphat{298.951}{539.911}{pxsys}{10.9091}{0} 
\glyphat{308.998}{539.911}{NewPXMI}{10.9091}{63} 
\glyphat{314.998}{539.911}{pxsys}{10.9091}{186} 
\glyphat{321.205}{539.911}{pxsys}{10.9091}{184} 
\glyphat{340.593}{551.671}{txexs}{11.4873}{213} 
\glyphat{330.924}{526.102}{pxsys}{7.9701}{185} 
\glyphat{333.522}{526.102}{NewPXMI}{7.9701}{42} 
\glyphat{340.600}{526.102}{NewPXMI}{7.9701}{150} 
\glyphat{342.991}{526.102}{NewPXMI}{7.9701}{63} 
\glyphat{347.374}{526.102}{pxsys}{7.9701}{186} 
\glyphat{350.132}{526.102}{pxsys}{7.9701}{50} 
\glyphat{355.105}{526.102}{NewPXMI_gnu}{7.9701}{37} 
\glyphat{359.624}{526.102}{NewPXMI}{7.9701}{22} 
\glyphat{367.385}{539.911}{NewPXMI}{10.9091}{70} 
\glyphat{375.828}{538.275}{NewPXMI}{7.9701}{63} 
\glyphat{381.146}{539.911}{NewPXMI}{10.9091}{34} 
\glyphat{392.099}{539.911}{pxsys}{10.9091}{185} 
\glyphat{395.655}{539.911}{NewPXMI}{10.9091}{42} 
\glyphat{407.437}{539.911}{pxsys}{10.9091}{184} 
\glyphat{417.484}{539.911}{NewPXMI}{10.9091}{63} 
\glyphat{423.484}{539.911}{pxsys}{10.9091}{186} 
\glyphat{427.433}{539.911}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{507.115}{zpl-Regular-lf-t1}{10.9090}{14.3579}{Fix}
\glyphat{96.428}{507.115}{pxsys}{10.9091}{185} 
\glyphat{99.984}{507.115}{NewPXMI}{10.9091}{42} 
\glyphat{109.672}{507.115}{NewPXMI}{10.9091}{150} 
\glyphat{114.875}{507.115}{NewPXMI}{10.9091}{64} 
\glyphat{120.472}{507.115}{pxsys}{10.9091}{186} 
\glyphat{127.268}{507.115}{pxsys}{10.9091}{50} 
\glyphat{137.108}{507.115}{NewPXMI_gnu}{10.9091}{37} 
\glyphat{143.294}{507.115}{NewPXMI}{10.9091}{22} 
\wordat{151.281}{507.115}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{157.888}{507.115}{zpl-Regular-lf-t1}{10.9090}{7.0881}{It}
\wordat{167.681}{507.115}{zpl-Regular-lf-t1}{10.9090}{30.5332}{occurs}
\wordat{200.919}{507.115}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\glyphat{213.172}{507.115}{NewPXMI}{10.9091}{23} 
\glyphat{220.056}{507.115}{pxsys}{10.9091}{185} 
\glyphat{224.048}{507.115}{NewPXMI}{10.9091}{22} 
\glyphat{234.412}{507.115}{pxsys}{10.9091}{0} 
\glyphat{244.405}{507.115}{NewPXMI}{10.9091}{63} 
\glyphat{250.405}{507.115}{pxsys}{10.9091}{186} 
\wordat{256.887}{507.115}{zpl-Regular-lf-t1}{10.9090}{33.0028}{exactly}
\wordat{292.595}{507.115}{zpl-Regular-lf-t1}{10.9090}{26.4814}{when}
\glyphat{322.103}{507.115}{NewPXMI}{10.9091}{63} 
\glyphat{331.136}{507.115}{pxmiaX}{10.9091}{56} 
\glyphat{340.103}{507.115}{NewPXMI}{10.9091}{42} 
\glyphat{351.830}{507.115}{pxsys}{10.9091}{184} 
\glyphat{361.943}{507.115}{NewPXMI}{10.9091}{64} 
\wordat{367.537}{507.115}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{374.144}{507.115}{zpl-Regular-lf-t1}{10.9090}{23.7552}{Thus}
\wordat{400.604}{507.115}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{418.297}{507.115}{zpl-Regular-lf-t1}{10.9090}{46.9225}{combined}
\wordat{467.925}{507.115}{zpl-Regular-lf-t1}{10.9090}{47.9808}{coefficient}
\wordat{79.370}{493.024}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{91.686}{493.024}{zpl-Regular-lf-t1}{10.9090}{11.3564}{its}
\wordat{105.770}{493.024}{zpl-Regular-lf-t1}{10.9090}{22.8327}{term}
\glyphat{131.766}{493.024}{NewPXMI}{10.9091}{34} 
\glyphat{142.719}{493.024}{pxsys}{10.9091}{185} 
\glyphat{146.275}{493.024}{NewPXMI}{10.9091}{42} 
\glyphat{158.057}{493.024}{pxsys}{10.9091}{184} 
\glyphat{168.214}{493.024}{NewPXMI}{10.9091}{64} 
\glyphat{173.810}{493.024}{pxsys}{10.9091}{186} 
\wordat{180.312}{493.024}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\glyphat{175.108}{464.033}{pxsys}{10.9091}{185} 
\glyphat{178.992}{464.033}{NewPXMI}{10.9091}{70} 
\glyphat{187.413}{464.033}{pxsys}{10.9091}{185} 
\glyphat{191.406}{464.033}{NewPXMI}{10.9091}{22} 
\glyphat{199.392}{464.033}{pxsys}{10.9091}{186} 
\glyphat{205.588}{464.033}{pxsys}{10.9091}{0} 
\glyphat{215.417}{464.033}{NewPXMI}{10.9091}{70} 
\glyphat{223.839}{464.033}{pxsys}{10.9091}{185} 
\glyphat{227.395}{464.033}{NewPXMI}{10.9091}{42} 
\glyphat{239.188}{464.033}{pxsys}{10.9091}{184} 
}
\layer{
\glyphat{249.344}{464.033}{NewPXMI}{10.9091}{64} 
\glyphat{254.941}{464.033}{pxsys}{10.9091}{186} 
\glyphat{258.715}{464.033}{pxsys}{10.9091}{186} 
\glyphat{278.885}{473.114}{NewPXMI}{10.9091}{70} 
\glyphat{287.407}{471.478}{NewPXMI}{7.9701}{64} 
\glyphat{263.793}{456.457}{NewPXMI}{10.9091}{70} 
\glyphat{272.215}{456.457}{pxsys}{10.9091}{185} 
\glyphat{275.771}{456.457}{NewPXMI}{10.9091}{42} 
\glyphat{287.553}{456.457}{pxsys}{10.9091}{184} 
\glyphat{297.709}{456.457}{NewPXMI}{10.9091}{64} 
\glyphat{303.306}{456.457}{pxsys}{10.9091}{186} 
\glyphat{310.705}{464.033}{pxsys}{10.9091}{184} 
\glyphat{320.534}{464.033}{NewPXMI}{10.9091}{70} 
\glyphat{329.059}{462.397}{NewPXMI}{7.9701}{64} 
\glyphat{336.676}{464.033}{pxmiaX}{10.9091}{61} 
\glyphat{347.116}{464.033}{NewPXMI}{10.9091}{70} 
\glyphat{355.538}{464.033}{pxsys}{10.9091}{185} 
\glyphat{359.531}{464.033}{NewPXMI}{10.9091}{22} 
\glyphat{367.516}{464.033}{pxsys}{10.9091}{186} 
\glyphat{387.684}{473.114}{NewPXMI}{10.9091}{70} 
\glyphat{396.206}{471.478}{NewPXMI}{7.9701}{64} 
\glyphat{372.592}{456.457}{NewPXMI}{10.9091}{70} 
\glyphat{381.014}{456.457}{pxsys}{10.9091}{185} 
\glyphat{384.570}{456.457}{NewPXMI}{10.9091}{42} 
\glyphat{396.352}{456.457}{pxsys}{10.9091}{184} 
\glyphat{406.508}{456.457}{NewPXMI}{10.9091}{64} 
\glyphat{412.105}{456.457}{pxsys}{10.9091}{186} 
\glyphat{417.254}{464.033}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{433.466}{zpl-Regular-lf-t1}{10.9090}{42.6060}{Dividing}
\wordat{124.697}{433.466}{zpl-Regular-lf-t1}{10.9090}{11.6061}{by}
\glyphat{139.134}{433.466}{NewPXMI}{10.9091}{70} 
\glyphat{147.556}{433.466}{pxsys}{10.9091}{185} 
\glyphat{151.549}{433.466}{NewPXMI}{10.9091}{22} 
\glyphat{159.534}{433.466}{pxsys}{10.9091}{186} 
\glyphat{166.570}{433.466}{NewPXMI_gnu}{10.9091}{55} 
\wordat{177.141}{433.466}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{185.315}{433.466}{zpl-Regular-lf-t1}{10.9090}{47.8981}{completes}
\wordat{235.934}{433.466}{zpl-Regular-lf-t1}{10.9090}{15.0804}{the}
\wordat{253.736}{433.466}{zpl-Regular-lf-t1}{10.9090}{48.6834}{induction.}
\wordat{306.356}{433.466}{zpl-Regular-lf-t1}{10.9090}{22.1258}{Take}
\glyphat{331.426}{433.466}{NewPXMI}{10.9091}{22} 
\glyphat{342.444}{433.466}{pxmiaX}{10.9091}{61} 
\glyphat{352.884}{433.466}{NewPXMI}{10.9091}{40} 
\wordat{359.272}{433.466}{zpl-Regular-lf-t1}{10.9090}{2.6891}{,}
\glyphat{364.467}{433.466}{NewPXMI}{10.9091}{43} 
\glyphat{376.271}{433.466}{pxmiaX}{10.9091}{61} 
\glyphat{386.602}{433.466}{pxsys}{10.9091}{156} 
\wordat{397.317}{433.466}{zpl-Regular-lf-t1}{10.9090}{18.2105}{and}
\wordat{418.249}{433.466}{zpl-Regular-lf-t1}{10.9090}{21.3407}{then}
\wordat{442.322}{433.466}{zpl-Regular-lf-t1}{10.9090}{16.1991}{use}
\glyphat{461.351}{433.466}{NewPXMI}{10.9091}{70} 
\glyphat{469.773}{433.466}{pxsys}{10.9091}{185} 
\glyphat{473.329}{433.466}{NewPXMI}{10.9091}{42} 
\glyphat{485.111}{433.466}{pxsys}{10.9091}{184} 
\glyphat{495.147}{433.466}{NewPXMI}{10.9091}{63} 
\glyphat{501.147}{433.466}{pxsys}{10.9091}{186} 
\glyphat{507.955}{433.466}{pxsys}{10.9091}{21} 
\glyphat{79.152}{419.375}{NewPXMI}{10.9091}{41} 
\wordat{86.516}{419.375}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(508.596,419.375){\scalebox{0.9998}{$\square$}}
\wordat{92.387}{396.368}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{112.764}{396.368}{zpl-Regular-lf-t1}{10.9090}{24.4394}{same}
\wordat{139.673}{396.368}{zpl-Regular-lf-t1}{10.9090}{25.8827}{proof}
\wordat{168.036}{396.368}{zpl-Regular-lf-t1}{10.9090}{28.8013}{works}
\wordat{199.318}{396.368}{zpl-Regular-lf-t1}{10.9090}{13.4492}{for}
\wordat{215.247}{396.368}{zpl-Regular-lf-t1}{10.9090}{44.1642}{functions}
\wordat{261.891}{396.368}{zpl-Regular-lf-t1}{10.9090}{32.2652}{valued}
\wordat{296.637}{396.368}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{308.450}{396.368}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{316.276}{396.368}{zpl-Regular-lf-t1}{10.9090}{37.4824}{normed}
\wordat{356.239}{396.368}{zpl-Regular-lf-t1}{10.9090}{28.8975}{vector}
\wordat{387.617}{396.368}{zpl-Regular-lf-t1}{10.9090}{28.8441}{space,}
\wordat{418.994}{396.368}{zpl-Regular-lf-t1}{10.9090}{21.8950}{with}
\wordat{443.370}{396.368}{zpl-Regular-lf-t1}{10.9090}{39.7916}{absolute}
\wordat{485.631}{396.368}{zpl-Regular-lf-t1}{10.9090}{30.2767}{values}
\wordat{79.370}{382.277}{zpl-Regular-lf-t1}{10.9090}{41.6204}{replaced}
\wordat{123.718}{382.277}{zpl-Regular-lf-t1}{10.9090}{11.8180}{by}
\wordat{138.263}{382.277}{zpl-Regular-lf-t1}{10.9090}{33.8440}{norms.}
\wordat{176.061}{382.277}{zpl-Regular-lf-t1}{10.9090}{18.3349}{The}
\wordat{197.123}{382.277}{zpl-Regular-lf-t1}{10.9090}{16.6263}{full}
\wordat{216.476}{382.277}{zpl-Regular-lf-t1}{10.9090}{49.5173}{expansion}
\wordat{268.721}{382.277}{zpl-Regular-lf-t1}{10.9090}{7.8312}{is}
\wordat{279.279}{382.277}{zpl-Regular-lf-t1}{10.9090}{15.3557}{the}
\wordat{297.362}{382.277}{zpl-Regular-lf-t1}{10.9090}{45.3333}{anchored}
\wordat{345.434}{382.277}{zpl-Regular-lf-t1}{10.9090}{71.7404}{decomposition}
\wordat{419.901}{382.277}{zpl-Regular-lf-t1}{10.9090}{9.6274}{of}
\wordat{432.256}{382.277}{zpl-Regular-lf-t1}{10.9090}{3.6472}{[}
\wordat{435.902}{382.277}{zpl-Regular-lf-t1}{10.9090}{10.9091}{17}
\wordat{446.811}{382.277}{zpl-Regular-lf-t1}{10.9090}{2.7382}{,}
\wordat{452.276}{382.277}{zpl-Regular-lf-t1}{10.9090}{43.5590}{Theorem}
\wordat{498.563}{382.277}{zpl-Regular-lf-t1}{10.9090}{17.3382}{2.1]}
\wordat{79.370}{368.186}{zpl-Regular-lf-t1}{10.9090}{12.3055}{on}
\wordat{94.392}{368.186}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{112.392}{368.186}{zpl-Regular-lf-t1}{10.9090}{38.7818}{Boolean}
\wordat{153.890}{368.186}{zpl-Regular-lf-t1}{10.9090}{22.6800}{cube}
\wordat{179.276}{368.186}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\wordat{204.334}{368.186}{zpl-Regular-lf-t1}{10.9090}{33.2618}{anchor}
\wordat{240.312}{368.186}{zpl-Regular-lf-t1}{10.9090}{23.6727}{zero.}
\wordat{267.912}{368.186}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{286.686}{368.186}{zpl-Regular-lf-t1}{10.9090}{25.3964}{other}
}
\layer{
\wordat{314.788}{368.186}{zpl-Regular-lf-t1}{10.9090}{57.0982}{refinements}
\wordat{374.603}{368.186}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{386.908}{368.186}{zpl-Regular-lf-t1}{10.9090}{94.9637}{inclusion\char21{}exclusion}
\wordat{484.577}{368.186}{zpl-Regular-lf-t1}{10.9090}{15.0764}{see}
\wordat{502.370}{368.186}{zpl-Regular-lf-t1}{10.9090}{3.6327}{[}
\wordat{506.003}{368.186}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\wordat{511.458}{368.186}{zpl-Regular-lf-t1}{10.9090}{6.3600}{].}
\wordat{79.370}{346.226}{zpl-Bold-lf-t1}{10.9090}{58.0037}{Proposition}
\wordat{140.104}{346.226}{zpl-Bold-lf-t1}{10.9090}{13.5955}{5.4}
\wordat{156.429}{346.226}{zpl-Regular-lf-t1}{10.9090}{52.8592}{(Sharpness}
\wordat{212.018}{346.226}{zpl-Regular-lf-t1}{10.9090}{9.5603}{of}
\wordat{224.309}{346.226}{zpl-Regular-lf-t1}{10.9090}{15.2487}{the}
\wordat{242.287}{346.226}{zpl-Regular-lf-t1}{10.9090}{42.2439}{common}
\wordat{287.261}{346.226}{zpl-Regular-lf-t1}{10.9090}{52.0326}{multiplier)}
\wordat{339.294}{346.226}{zpl-Bold-lf-t1}{10.9090}{2.7191}{.}
\wordat{346.918}{346.226}{zpl-Italic-lf-t1}{10.9090}{36.2618}{Suppose}
\glyphat{386.016}{346.226}{NewPXMI}{10.9091}{40} 
\wordat{395.138}{346.226}{zpl-Italic-lf-t1}{10.9090}{7.2545}{is}
\wordat{405.122}{346.226}{zpl-Italic-lf-t1}{10.9090}{43.7882}{nonempty}
\wordat{451.641}{346.226}{zpl-Italic-lf-t1}{10.9090}{16.3145}{and}
\glyphat{470.681}{346.226}{pxsys}{10.9091}{73} 
\wordat{481.483}{346.226}{zpl-Italic-lf-t1}{10.9090}{34.4237}{consists}
\wordat{79.370}{332.135}{zpl-Italic-lf-t1}{10.9090}{8.0339}{of}
\wordat{90.175}{332.135}{zpl-Italic-lf-t1}{10.9090}{11.1273}{all}
\wordat{104.073}{332.135}{zpl-Italic-lf-t1}{10.9090}{11.1273}{its}
\wordat{117.971}{332.135}{zpl-Italic-lf-t1}{10.9090}{28.8308}{proper}
\wordat{149.572}{332.135}{zpl-Italic-lf-t1}{10.9090}{35.1399}{subsets.}
\wordat{188.785}{332.135}{zpl-Italic-lf-t1}{10.9090}{15.1220}{For}
\wordat{206.677}{332.135}{zpl-Italic-lf-t1}{10.9090}{24.1128}{every}
\wordat{233.561}{332.135}{zpl-Italic-lf-t1}{10.9090}{12.3624}{set}
\wordat{248.694}{332.135}{zpl-Italic-lf-t1}{10.9090}{8.0339}{of}
\wordat{259.498}{332.135}{zpl-Italic-lf-t1}{10.9090}{34.4501}{positive}
\wordat{296.719}{332.135}{zpl-Italic-lf-t1}{10.9090}{37.2319}{weights,}
\wordat{336.733}{332.135}{zpl-Italic-lf-t1}{10.9090}{35.9077}{equality}
\wordat{375.411}{332.135}{zpl-Italic-lf-t1}{10.9090}{23.4897}{holds}
\wordat{401.660}{332.135}{zpl-Italic-lf-t1}{10.9090}{9.2802}{in}
\wordat{413.716}{332.135}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{417.349}{332.135}{zpl-Regular-lf-t1}{10.9090}{13.6364}{5.3}
\wordat{430.985}{332.135}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{437.387}{332.135}{zpl-Italic-lf-t1}{10.9090}{12.1955}{for}
\wordat{452.353}{332.135}{zpl-Italic-lf-t1}{10.9090}{22.2546}{some}
\wordat{477.378}{332.135}{zpl-Italic-lf-t1}{10.9090}{15.6339}{test}
\wordat{495.783}{332.135}{zpl-Italic-lf-t1}{10.9090}{20.1182}{with}
\glyphat{79.806}{318.044}{NewPXMI}{10.9091}{34} 
\glyphat{93.791}{318.044}{pxsys}{10.9091}{17} 
\wordat{104.122}{318.044}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{109.577}{318.044}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{116.242}{318.044}{zpl-Italic-lf-t1}{10.9090}{19.3964}{This}
\wordat{138.366}{318.044}{zpl-Italic-lf-t1}{10.9090}{16.9637}{also}
\wordat{158.057}{318.044}{zpl-Italic-lf-t1}{10.9090}{23.0291}{holds}
\wordat{183.813}{318.044}{zpl-Italic-lf-t1}{10.9090}{19.7237}{with}
\wordat{206.264}{318.044}{zpl-Italic-lf-t1}{10.9090}{37.1673}{common}
\wordat{246.159}{318.044}{zpl-Italic-lf-t1}{10.9090}{55.5382}{denominator}
\glyphat{304.206}{318.044}{NewPXMI}{10.9091}{41} 
\glyphat{314.592}{318.044}{pxmiaX}{10.9091}{61} 
\glyphat{325.032}{318.044}{NewPXMI}{10.9091}{70} 
\glyphat{333.453}{318.044}{pxsys}{10.9091}{185} 
\glyphat{337.337}{318.044}{NewPXMI}{10.9091}{40} 
\glyphat{343.730}{318.044}{pxsys}{10.9091}{186} 
\wordat{347.504}{318.044}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{289.110}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.625}{289.110}{zpl-Regular-lf-t1}{10.9090}{22.9222}{Take}
\glyphat{137.770}{289.110}{NewPXMI}{10.9091}{54} 
\glyphat{143.770}{289.110}{pxsys}{10.9091}{185} 
\glyphat{147.763}{289.110}{NewPXMI}{10.9091}{22} 
\glyphat{155.748}{289.110}{pxsys}{10.9091}{186} 
\glyphat{163.570}{289.110}{pxmiaX}{10.9091}{61} 
\wordat{174.926}{289.110}{zpl-Bold-lf-t1}{10.9090}{5.4545}{1}
\glyphat{180.536}{287.473}{NewPXMI}{7.9701}{22} 
\glyphat{186.370}{287.473}{pxmiaX}{7.9701}{61} 
\glyphat{191.782}{287.473}{NewPXMI}{7.9701}{40} 
\wordat{196.950}{289.110}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{205.874}{289.110}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{225.725}{289.110}{zpl-Regular-lf-t1}{10.9090}{36.7757}{disjoint}
\glyphat{265.740}{289.110}{NewPXMI}{10.9091}{42} 
\glyphat{275.427}{289.110}{NewPXMI}{10.9091}{150} 
\glyphat{279.976}{289.110}{NewPXMI}{10.9091}{43} 
\wordat{292.205}{289.110}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{304.857}{289.110}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\wordat{332.408}{289.110}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\glyphat{353.528}{289.110}{NewPXMI}{10.9091}{44} 
\glyphat{368.921}{289.110}{pxsys}{10.9091}{18} 
\glyphat{380.713}{289.110}{NewPXMI}{10.9091}{42} 
\wordat{393.531}{289.110}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\glyphat{413.532}{289.110}{NewPXMI}{10.9091}{43} 
\glyphat{425.139}{289.110}{pxsys}{10.9091}{91} 
\glyphat{435.252}{289.110}{NewPXMI}{10.9091}{44} 
\glyphat{450.656}{289.110}{pxmiaX}{10.9091}{61} 
\glyphat{462.110}{289.110}{NewPXMI}{10.9091}{40} 
\wordat{468.501}{289.110}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{474.933}{289.110}{zpl-Regular-lf-t1}{10.9090}{10.7935}{so}
\wordat{489.187}{289.110}{zpl-Regular-lf-t1}{10.9090}{27.1394}{every}
\wordat{79.370}{275.019}{zpl-Regular-lf-t1}{10.9090}{48.6040}{difference}
\wordat{130.689}{275.019}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{150.162}{275.019}{zpl-Regular-lf-t1}{10.9090}{44.0752}{modulus}
\wordat{196.952}{275.019}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{208.847}{275.019}{zpl-Regular-lf-t1}{10.9090}{24.0906}{most}
\wordat{235.642}{275.019}{zpl-Regular-lf-t1}{10.9090}{20.6634}{one.}
\wordat{260.244}{275.019}{zpl-Regular-lf-t1}{10.9090}{15.1331}{All}
\wordat{278.092}{275.019}{zpl-Regular-lf-t1}{10.9090}{40.7592}{retained}
}
\layer{
\wordat{321.555}{275.019}{zpl-Regular-lf-t1}{10.9090}{53.3330}{differences}
\wordat{377.603}{275.019}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{389.498}{275.019}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{407.814}{275.019}{zpl-Regular-lf-t1}{10.9090}{31.2231}{empty}
\wordat{441.741}{275.019}{zpl-Regular-lf-t1}{10.9090}{13.6754}{set}
\wordat{458.131}{275.019}{zpl-Regular-lf-t1}{10.9090}{35.2178}{vanish.}
\wordat{497.277}{275.019}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{79.370}{260.928}{zpl-Regular-lf-t1}{10.9090}{47.5746}{boundary}
\wordat{129.672}{260.928}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{140.199}{260.928}{zpl-Regular-lf-t1}{10.9090}{26.9782}{made}
\wordat{169.905}{260.928}{zpl-Regular-lf-t1}{10.9090}{13.1346}{up}
\wordat{185.766}{260.928}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{198.083}{260.928}{pxsys}{10.9091}{185} 
\glyphat{201.966}{260.928}{NewPXMI}{10.9091}{40} 
\glyphat{210.781}{260.928}{pxsys}{10.9091}{0} 
\glyphat{220.828}{260.928}{NewPXMI}{10.9091}{63} 
\glyphat{227.156}{260.928}{NewPXMI}{10.9091}{150} 
\glyphat{232.250}{260.928}{NewPXMI}{10.9091}{63} 
\glyphat{238.250}{260.928}{pxsys}{10.9091}{186} 
\wordat{242.025}{260.928}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{247.479}{260.928}{zpl-Regular-lf-t1}{10.9090}{31.2545}{whose}
\wordat{281.461}{260.928}{zpl-Regular-lf-t1}{10.9090}{53.5855}{coefficients}
\wordat{337.774}{260.928}{zpl-Regular-lf-t1}{10.9090}{20.8364}{sum}
\wordat{361.337}{260.928}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\glyphat{373.469}{268.973}{txexs}{11.4873}{205} 
\glyphat{382.991}{258.396}{NewPXMI}{7.9701}{63} 
\glyphat{389.800}{260.928}{NewPXMI}{10.9091}{70} 
\glyphat{398.243}{259.291}{NewPXMI}{7.9701}{63} 
\glyphat{403.125}{260.928}{pxsys}{10.9091}{157} 
\glyphat{408.514}{260.928}{NewPXMI}{10.9091}{70} 
\glyphat{416.936}{260.928}{pxsys}{10.9091}{185} 
\glyphat{420.820}{260.928}{NewPXMI}{10.9091}{40} 
\glyphat{427.212}{260.928}{pxsys}{10.9091}{186} 
\glyphat{434.020}{260.928}{pxmiaX}{10.9091}{61} 
\wordat{444.350}{260.928}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{449.805}{260.928}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(508.602,260.928){\scalebox{0.9998}{$\square$}}
\wordat{92.387}{237.921}{zpl-Regular-lf-t1}{10.9090}{21.2531}{This}
\wordat{118.425}{237.921}{zpl-Regular-lf-t1}{10.9090}{52.9436}{establishes}
\wordat{176.153}{237.921}{zpl-Regular-lf-t1}{10.9090}{49.2494}{sharpness}
\wordat{230.187}{237.921}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{244.753}{237.921}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{265.127}{237.921}{zpl-Regular-lf-t1}{10.9090}{33.2594}{overall}
\wordat{303.171}{237.921}{zpl-Regular-lf-t1}{10.9090}{30.2217}{factor.}
\wordat{343.496}{237.921}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{366.908}{237.921}{zpl-Regular-lf-t1}{10.9090}{51.5861}{individual}
\wordat{423.279}{237.921}{zpl-Regular-lf-t1}{10.9090}{54.6572}{coefficients}
\wordat{482.721}{237.921}{zpl-Regular-lf-t1}{10.9090}{22.8332}{have}
\wordat{510.339}{237.921}{zpl-Regular-lf-t1}{10.9090}{5.5637}{a}
\wordat{79.043}{223.830}{zpl-Regular-lf-t1}{10.9090}{58.7038}{probabilistic}
\wordat{140.313}{223.830}{zpl-Regular-lf-t1}{10.9090}{68.2509}{interpretation.}
\wordat{212.444}{223.830}{zpl-Regular-lf-t1}{10.9090}{30.2339}{Delete}
\wordat{245.244}{223.830}{zpl-Regular-lf-t1}{10.9090}{17.1803}{one}
\wordat{264.990}{223.830}{zpl-Regular-lf-t1}{10.9090}{37.6213}{element}
\wordat{305.177}{223.830}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{316.574}{223.830}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{324.474}{223.830}{zpl-Regular-lf-t1}{10.9090}{23.8300}{time,}
\wordat{350.902}{223.830}{zpl-Regular-lf-t1}{10.9090}{21.9057}{with}
\wordat{375.374}{223.830}{zpl-Regular-lf-t1}{10.9090}{52.4175}{probability}
\wordat{430.346}{223.830}{zpl-Regular-lf-t1}{10.9090}{60.0829}{proportional}
\wordat{492.995}{223.830}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\wordat{504.777}{223.830}{zpl-Regular-lf-t1}{10.9090}{11.1292}{its}
\wordat{78.912}{209.739}{zpl-Regular-lf-t1}{10.9090}{33.2970}{weight}
\wordat{114.947}{209.739}{zpl-Regular-lf-t1}{10.9090}{33.7259}{among}
\wordat{151.400}{209.739}{zpl-Regular-lf-t1}{10.9090}{26.0834}{those}
\wordat{180.222}{209.739}{zpl-Regular-lf-t1}{10.9090}{52.8816}{remaining.}
\wordat{237.051}{209.739}{zpl-Regular-lf-t1}{10.9090}{41.5333}{Iterating}
\wordat{281.317}{209.739}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{284.950}{209.739}{zpl-Regular-lf-t1}{10.9090}{13.6364}{5.4}
\wordat{298.586}{209.739}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{304.951}{209.739}{zpl-Regular-lf-t1}{10.9090}{32.1644}{counts}
\wordat{339.842}{209.739}{zpl-Regular-lf-t1}{10.9090}{5.4982}{a}
\wordat{348.079}{209.739}{zpl-Regular-lf-t1}{10.9090}{47.9552}{boundary}
\wordat{398.761}{209.739}{zpl-Regular-lf-t1}{10.9090}{19.6505}{pair}
\glyphat{421.146}{209.739}{pxsys}{10.9091}{185} 
\glyphat{424.702}{209.739}{NewPXMI}{10.9091}{42} 
\glyphat{434.390}{209.739}{NewPXMI}{10.9091}{150} 
\glyphat{439.484}{209.739}{NewPXMI}{10.9091}{63} 
\glyphat{445.484}{209.739}{pxsys}{10.9091}{186} 
\wordat{451.988}{209.739}{zpl-Regular-lf-t1}{10.9090}{33.9458}{exactly}
\wordat{488.672}{209.739}{zpl-Regular-lf-t1}{10.9090}{27.2380}{when}
\glyphat{79.697}{195.648}{NewPXMI}{10.9091}{63} 
\wordat{88.422}{195.648}{zpl-Regular-lf-t1}{10.9090}{7.9170}{is}
\wordat{99.063}{195.648}{zpl-Regular-lf-t1}{10.9090}{15.5240}{the}
\wordat{117.311}{195.648}{zpl-Regular-lf-t1}{10.9090}{19.2112}{first}
\wordat{139.246}{195.648}{zpl-Regular-lf-t1}{10.9090}{40.6591}{member}
\wordat{182.629}{195.648}{zpl-Regular-lf-t1}{10.9090}{9.7329}{of}
\glyphat{194.872}{195.648}{NewPXMI}{10.9091}{42} 
\glyphat{206.654}{195.648}{pxsys}{10.9091}{184} 
\glyphat{216.690}{195.648}{NewPXMI}{10.9091}{63} 
\wordat{225.420}{195.648}{zpl-Regular-lf-t1}{10.9090}{39.0425}{deleted.}
\wordat{268.404}{195.648}{zpl-Regular-lf-t1}{10.9090}{24.7254}{Until}
\wordat{295.854}{195.648}{zpl-Regular-lf-t1}{10.9090}{18.1371}{this}
\wordat{316.715}{195.648}{zpl-Regular-lf-t1}{10.9090}{19.2112}{first}
\wordat{338.650}{195.648}{zpl-Regular-lf-t1}{10.9090}{39.9172}{deletion}
\wordat{381.291}{195.648}{zpl-Regular-lf-t1}{10.9090}{15.5240}{the}
\wordat{399.539}{195.648}{zpl-Regular-lf-t1}{10.9090}{55.4744}{conditional}
\wordat{457.737}{195.648}{zpl-Regular-lf-t1}{10.9090}{58.1651}{proportions}
\wordat{78.912}{181.557}{zpl-Regular-lf-t1}{10.9090}{31.2282}{within}
\glyphat{112.555}{181.557}{NewPXMI}{10.9091}{42} 
}
\layer{
\glyphat{124.119}{181.557}{pxsys}{10.9091}{184} 
\glyphat{133.959}{181.557}{NewPXMI}{10.9091}{63} 
\wordat{142.583}{181.557}{zpl-Regular-lf-t1}{10.9090}{18.7091}{stay}
\wordat{163.922}{181.557}{zpl-Regular-lf-t1}{10.9090}{26.0324}{fixed,}
\wordat{192.606}{181.557}{zpl-Regular-lf-t1}{10.9090}{10.3702}{so}
\wordat{205.606}{181.557}{zpl-Regular-lf-t1}{10.9090}{11.1292}{its}
\wordat{219.365}{181.557}{zpl-Regular-lf-t1}{10.9090}{52.4176}{probability}
\wordat{274.413}{181.557}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\glyphat{284.795}{181.557}{NewPXMI}{10.9091}{70} 
\glyphat{293.237}{179.920}{NewPXMI}{7.9701}{63} 
\glyphat{298.119}{181.557}{pxsys}{10.9091}{157} 
\glyphat{303.508}{181.557}{NewPXMI}{10.9091}{70} 
\glyphat{311.930}{181.557}{pxsys}{10.9091}{185} 
\glyphat{315.486}{181.557}{NewPXMI}{10.9091}{42} 
\glyphat{327.050}{181.557}{pxsys}{10.9091}{184} 
\glyphat{336.890}{181.557}{NewPXMI}{10.9091}{63} 
\glyphat{342.890}{181.557}{pxsys}{10.9091}{186} 
\wordat{346.660}{181.557}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{353.235}{181.557}{zpl-Regular-lf-t1}{10.9090}{32.2545}{Taking}
\wordat{388.119}{181.557}{zpl-Regular-lf-t1}{10.9090}{58.9497}{expectations}
\wordat{449.699}{181.557}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{461.726}{181.557}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{479.345}{181.557}{zpl-Regular-lf-t1}{10.9090}{36.5629}{triangle}
\wordat{79.370}{167.466}{zpl-Regular-lf-t1}{10.9090}{48.8618}{inequality}
\wordat{130.959}{167.466}{zpl-Regular-lf-t1}{10.9090}{39.9491}{recovers}
\wordat{173.636}{167.466}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{177.268}{167.466}{zpl-Regular-lf-t1}{10.9090}{13.6364}{5.3}
\wordat{190.905}{167.466}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\wordat{79.370}{137.121}{zpl-Bold-lf-t1}{11.9550}{8.9664}{6.}
\wordat{94.553}{137.121}{zpl-Bold-lf-t1}{11.9550}{9.3011}{A}
\wordat{106.843}{137.121}{zpl-Bold-lf-t1}{11.9550}{45.3461}{uniform}
\wordat{155.178}{137.121}{zpl-Bold-lf-t1}{11.9550}{27.5926}{sieve}
\wordat{185.759}{137.121}{zpl-Bold-lf-t1}{11.9550}{15.8287}{for}
\wordat{204.577}{137.121}{zpl-Bold-lf-t1}{11.9550}{73.8233}{simultaneous}
\wordat{281.389}{137.121}{zpl-Bold-lf-t1}{11.9550}{59.4174}{power-free}
\wordat{343.795}{137.121}{zpl-Bold-lf-t1}{11.9550}{34.9570}{values}
\wordat{78.825}{116.056}{zpl-Regular-lf-t1}{10.9090}{28.8616}{When}
\wordat{110.406}{116.056}{zpl-Regular-lf-t1}{10.9090}{11.8154}{all}
\glyphat{125.484}{116.056}{NewPXMI}{10.9091}{58} 
\glyphat{130.894}{114.420}{NewPXMI}{7.9701}{56} 
\glyphat{133.747}{114.420}{NewPXMI}{7.9701}{150} 
\glyphat{136.138}{114.420}{NewPXMI}{7.9701}{63} 
\wordat{143.739}{116.056}{zpl-Regular-lf-t1}{10.9090}{26.5684}{equal}
\wordat{173.026}{116.056}{zpl-Regular-lf-t1}{10.9090}{5.4600}{a}
\wordat{181.206}{116.056}{zpl-Regular-lf-t1}{10.9090}{23.8711}{fixed}
\glyphat{208.340}{116.056}{NewPXMI}{10.9091}{58} 
\wordat{213.784}{116.056}{zpl-Regular-lf-t1}{10.9090}{2.7300}{,}
\wordat{219.233}{116.056}{zpl-Regular-lf-t1}{10.9090}{15.3099}{the}
\wordat{237.262}{116.056}{zpl-Regular-lf-t1}{10.9090}{22.6263}{local}
\wordat{262.607}{116.056}{zpl-Regular-lf-t1}{10.9090}{35.6975}{density}
\wordat{301.024}{116.056}{zpl-Regular-lf-t1}{10.9090}{42.5116}{removed}
\wordat{346.255}{116.056}{zpl-Regular-lf-t1}{10.9090}{7.8078}{is}
\wordat{356.782}{116.056}{zpl-Regular-lf-t1}{10.9090}{15.3098}{the}
\wordat{374.810}{116.056}{zpl-Regular-lf-t1}{10.9090}{52.7327}{proportion}
\wordat{430.262}{116.056}{zpl-Regular-lf-t1}{10.9090}{9.5987}{of}
\wordat{442.580}{116.056}{zpl-Regular-lf-t1}{10.9090}{32.6072}{classes}
\wordat{477.906}{116.056}{zpl-Regular-lf-t1}{10.9090}{38.0016}{modulo}
\glyphat{79.697}{101.965}{NewPXMI}{10.9091}{63} 
\glyphat{86.096}{105.925}{NewPXMI}{7.9701}{58} 
\wordat{93.308}{101.965}{zpl-Regular-lf-t1}{10.9090}{12.1086}{on}
\wordat{108.154}{101.965}{zpl-Regular-lf-t1}{10.9090}{29.3375}{which}
\wordat{140.229}{101.965}{zpl-Regular-lf-t1}{10.9090}{8.8667}{at}
\wordat{151.833}{101.965}{zpl-Regular-lf-t1}{10.9090}{21.5228}{least}
\wordat{176.093}{101.965}{zpl-Regular-lf-t1}{10.9090}{17.2504}{one}
\glyphat{196.295}{101.965}{NewPXMI}{10.9091}{27} 
\glyphat{202.599}{100.329}{NewPXMI}{7.9701}{56} 
\wordat{208.449}{101.965}{zpl-Regular-lf-t1}{10.9090}{43.6467}{vanishes.}
\wordat{256.067}{101.965}{zpl-Regular-lf-t1}{10.9090}{15.8012}{For}
\wordat{274.606}{101.965}{zpl-Regular-lf-t1}{10.9090}{5.3673}{a}
\wordat{282.711}{101.965}{zpl-Regular-lf-t1}{10.9090}{23.4550}{fixed}
\wordat{308.903}{101.965}{zpl-Regular-lf-t1}{10.9090}{24.6895}{tuple}
\wordat{336.330}{101.965}{zpl-Regular-lf-t1}{10.9090}{30.7545}{whose}
\wordat{369.821}{101.965}{zpl-Regular-lf-t1}{10.9090}{51.8693}{irreducible}
\wordat{424.428}{101.965}{zpl-Regular-lf-t1}{10.9090}{31.6455}{factors}
\wordat{458.811}{101.965}{zpl-Regular-lf-t1}{10.9090}{22.0058}{have}
\wordat{483.554}{101.965}{zpl-Regular-lf-t1}{10.9090}{32.3539}{degree}
\wordat{79.370}{87.874}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{91.643}{87.874}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{119.355}{87.874}{NewPXMI}{10.9091}{58} 
\glyphat{127.417}{87.874}{pxsys}{10.9091}{184} 
\wordat{137.344}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{142.795}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{148.748}{87.874}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{167.431}{87.874}{zpl-Regular-lf-t1}{10.9090}{71.7932}{corresponding}
\wordat{242.306}{87.874}{zpl-Regular-lf-t1}{10.9090}{53.7782}{asymptotic}
\wordat{299.167}{87.874}{zpl-Regular-lf-t1}{10.9090}{29.7098}{under}
\wordat{331.959}{87.874}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{350.641}{87.874}{zpl-Regular-lf-t1}{10.9090}{23.0557}{local}
\wordat{376.779}{87.874}{zpl-Regular-lf-t1}{10.9090}{46.9460}{condition}
\wordat{426.808}{87.874}{zpl-Regular-lf-t1}{10.9090}{19.2390}{was}
\wordat{449.129}{87.874}{zpl-Regular-lf-t1}{10.9090}{34.8618}{proved}
\wordat{487.073}{87.874}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{499.869}{87.874}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{503.578}{87.874}{zpl-Regular-lf-t1}{10.9090}{10.9091}{25}
\wordat{514.487}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(294.434,686.092){\rule{43.696bp}{0.644bp}}
\put(263.684,466.668){\rule{43.401bp}{0.644bp}}
\put(372.483,466.668){\rule{43.401bp}{0.644bp}}
}

\pdfbookmark[1]{6 A uniform sieve for simultaneous power-free values}{heading6}
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(434.906,381.226){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.689bp}}}}
\put(505.004,366.955){\hyperlink{sheet48}{\linkarea{\rule{7.447bp}{9.601bp}}}}
\put(416.352,328.771){\hyperlink{sheet13}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(283.954,206.375){\hyperlink{sheet14}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(176.272,164.102){\hyperlink{sheet13}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(502.582,86.643){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.602bp}}}}
}}
\finishsheet
\startsheet{15}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{15}
\wordat{79.370}{751.561}{zpl-Regular-lf-t1}{10.9090}{45.7889}{Corollary}
\wordat{127.889}{751.561}{zpl-Regular-lf-t1}{10.9090}{19.7764}{1.3].}
\wordat{151.592}{751.561}{zpl-Regular-lf-t1}{10.9090}{42.9083}{Theorem}
\wordat{197.230}{751.561}{zpl-Regular-lf-t1}{10.9090}{6.5921}{B}
\wordat{206.541}{751.561}{zpl-Regular-lf-t1}{10.9090}{44.3756}{separates}
\wordat{253.646}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.1263}{the}
\wordat{271.492}{751.561}{zpl-Regular-lf-t1}{10.9090}{32.5183}{degree}
\wordat{306.739}{751.561}{zpl-Regular-lf-t1}{10.9090}{31.2344}{bound}
\wordat{340.693}{751.561}{zpl-Regular-lf-t1}{10.9090}{23.2721}{from}
\glyphat{367.236}{751.561}{NewPXMI}{10.9091}{58} 
\wordat{375.403}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.2660}{and}
\wordat{396.388}{751.561}{zpl-Regular-lf-t1}{10.9090}{24.5452}{gives}
\wordat{423.652}{751.561}{zpl-Regular-lf-t1}{10.9090}{11.6738}{an}
\wordat{438.055}{751.561}{zpl-Regular-lf-t1}{10.9090}{23.8439}{error}
\wordat{464.618}{751.561}{zpl-Regular-lf-t1}{10.9090}{39.1428}{uniform}
\wordat{506.491}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.4189}{in}
\wordat{79.370}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.4016}{the}
\wordat{97.496}{737.470}{zpl-Regular-lf-t1}{10.9090}{53.9606}{coefficients}
\wordat{154.181}{737.470}{zpl-Regular-lf-t1}{10.9090}{18.5984}{and}
\wordat{175.515}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.4016}{the}
\wordat{193.641}{737.470}{zpl-Regular-lf-t1}{10.9090}{54.1034}{thresholds.}
\wordat{251.677}{737.470}{zpl-Regular-lf-t1}{10.9090}{33.1651}{Taking}
\wordat{287.567}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.4016}{the}
\wordat{305.693}{737.470}{zpl-Regular-lf-t1}{10.9090}{28.6062}{union}
\wordat{337.034}{737.470}{zpl-Regular-lf-t1}{10.9090}{9.6562}{of}
\wordat{349.415}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.4016}{the}
\wordat{367.541}{737.470}{zpl-Regular-lf-t1}{10.9090}{48.1823}{forbidden}
\wordat{418.459}{737.470}{zpl-Regular-lf-t1}{10.9090}{32.8026}{classes}
\wordat{453.986}{737.470}{zpl-Regular-lf-t1}{10.9090}{36.6146}{matters}
\wordat{493.324}{737.470}{zpl-Regular-lf-t1}{10.9090}{22.5861}{even}
\wordat{79.370}{723.379}{zpl-Regular-lf-t1}{10.9090}{13.8307}{for}
\glyphat{96.478}{723.379}{NewPXMI}{10.9091}{58} 
\glyphat{104.954}{723.379}{pxmiaX}{10.9091}{61} 
\wordat{115.285}{723.379}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{120.744}{723.379}{zpl-Regular-lf-t1}{10.9090}{2.7464}{.}
\wordat{127.434}{723.379}{zpl-Regular-lf-t1}{10.9090}{11.6995}{At}
\glyphat{142.079}{723.379}{NewPXMI}{10.9091}{61} 
\glyphat{151.723}{723.379}{pxmiaX}{10.9091}{61} 
\wordat{162.054}{723.379}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{170.242}{723.379}{zpl-Regular-lf-t1}{10.9090}{15.4016}{the}
\wordat{188.368}{723.379}{zpl-Regular-lf-t1}{10.9090}{60.2773}{polynomials}
\glyphat{251.154}{723.379}{NewPXMI}{10.9091}{41} 
\wordat{261.248}{723.379}{zpl-Regular-lf-t1}{10.9090}{18.5984}{and}
\glyphat{282.359}{723.379}{NewPXMI}{10.9091}{41} 
\glyphat{289.723}{723.379}{pxsys}{10.9091}{185} 
\glyphat{293.279}{723.379}{NewPXMI}{10.9091}{41} 
\glyphat{303.064}{723.379}{pxsys}{10.9091}{184} 
\wordat{312.795}{723.379}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{318.250}{723.379}{pxsys}{10.9091}{186} 
\wordat{324.752}{723.379}{zpl-Regular-lf-t1}{10.9090}{20.3341}{take}
\wordat{347.821}{723.379}{zpl-Regular-lf-t1}{10.9090}{51.0494}{squarefree}
\wordat{401.595}{723.379}{zpl-Regular-lf-t1}{10.9090}{31.1108}{values}
\wordat{435.441}{723.379}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{443.626}{723.379}{zpl-Regular-lf-t1}{10.9090}{18.5984}{and}
\wordat{464.955}{723.379}{zpl-Regular-lf-t1}{10.9090}{5.4546}{6}
\wordat{470.410}{723.379}{zpl-Regular-lf-t1}{10.9090}{2.7464}{,}
\wordat{475.892}{723.379}{zpl-Regular-lf-t1}{10.9090}{14.5667}{yet}
\wordat{493.183}{723.379}{zpl-Regular-lf-t1}{10.9090}{22.9377}{their}
\wordat{79.043}{709.288}{zpl-Regular-lf-t1}{10.9090}{38.4655}{product}
\wordat{120.236}{709.288}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{130.763}{709.288}{zpl-Regular-lf-t1}{10.9090}{41.4109}{divisible}
\wordat{174.901}{709.288}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\wordat{189.399}{709.288}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\wordat{194.854}{709.288}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{684.238}{zpl-Bold-lf-t1}{10.9090}{16.3636}{6.1.}
\wordat{101.188}{684.238}{zpl-Bold-lf-t1}{10.9090}{19.3964}{The}
\wordat{123.312}{684.238}{zpl-Bold-lf-t1}{10.9090}{23.6291}{local}
\wordat{149.668}{684.238}{zpl-Bold-lf-t1}{10.9090}{33.9164}{classes}
\wordat{79.370}{664.153}{zpl-Bold-lf-t1}{10.9090}{37.7104}{Lemma}
\wordat{120.007}{664.153}{zpl-Bold-lf-t1}{10.9090}{16.6909}{6.1.}
\wordat{141.605}{664.153}{zpl-Italic-lf-t1}{10.9090}{14.2207}{Let}
\glyphat{158.868}{664.153}{NewPXMI}{10.9091}{37} 
\glyphat{169.395}{664.153}{pxsys}{10.9091}{50} 
\glyphat{179.293}{664.153}{txmiaSTbb}{11.4873}{90} 
\glyphat{186.301}{664.153}{pxsys}{10.9091}{187} 
\glyphat{189.901}{664.153}{NewPXMI}{10.9091}{41} 
\glyphat{197.264}{664.153}{pxsys}{10.9091}{188} 
\wordat{204.016}{664.153}{zpl-Italic-lf-t1}{10.9090}{20.0180}{have}
\wordat{226.960}{664.153}{zpl-Italic-lf-t1}{10.9090}{35.6296}{nonzero}
\wordat{265.528}{664.153}{zpl-Italic-lf-t1}{10.9090}{42.5841}{reduction}
\glyphat{311.150}{664.153}{NewPXMI}{10.9091}{37} 
\wordat{321.290}{664.153}{zpl-Italic-lf-t1}{10.9090}{33.3818}{modulo}
\glyphat{357.929}{664.153}{NewPXMI}{10.9091}{63} 
\wordat{363.929}{664.153}{zpl-Italic-lf-t1}{10.9090}{2.7818}{.}
\wordat{371.251}{664.153}{zpl-Italic-lf-t1}{10.9090}{15.1331}{For}
\wordat{389.310}{664.153}{zpl-Italic-lf-t1}{10.9090}{24.1128}{every}
\glyphat{417.118}{664.153}{NewPXMI}{10.9091}{57} 
\glyphat{424.002}{664.153}{pxsys}{10.9091}{21} 
\wordat{435.271}{664.153}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{443.654}{664.153}{zpl-Italic-lf-t1}{10.9090}{13.3305}{the}
\wordat{459.911}{664.153}{zpl-Italic-lf-t1}{10.9090}{12.3624}{set}
\wordat{475.200}{664.153}{zpl-Italic-lf-t1}{10.9090}{8.0339}{of}
\glyphat{486.272}{664.153}{NewPXMI}{10.9091}{67} 
}
\layer{
\glyphat{493.876}{664.153}{pxsys}{10.9091}{50} 
\glyphat{503.773}{664.153}{txmiaSTbb}{11.4873}{90} 
\glyphat{511.024}{662.516}{NewPXMI}{7.9701}{63} 
\wordat{79.370}{648.408}{zpl-Italic-lf-t1}{10.9090}{19.5858}{such}
\wordat{101.468}{648.408}{zpl-Italic-lf-t1}{10.9090}{16.9344}{that}
\glyphat{121.247}{648.408}{NewPXMI}{10.9091}{63} 
\glyphat{127.805}{652.368}{NewPXMI}{7.9701}{57} 
\glyphat{133.948}{648.408}{pxsys}{10.9091}{106} 
\glyphat{140.253}{648.408}{NewPXMI}{10.9091}{37} 
\glyphat{147.464}{648.408}{pxsys}{10.9091}{185} 
\glyphat{151.348}{648.408}{NewPXMI}{10.9091}{67} 
\glyphat{155.635}{648.408}{pxsys}{10.9091}{186} 
\wordat{161.921}{648.408}{zpl-Italic-lf-t1}{10.9090}{7.1308}{is}
\wordat{171.564}{648.408}{zpl-Italic-lf-t1}{10.9090}{4.7468}{a}
\wordat{178.823}{648.408}{zpl-Italic-lf-t1}{10.9090}{32.6714}{disjoint}
\wordat{214.018}{648.408}{zpl-Italic-lf-t1}{10.9090}{25.5513}{union}
\wordat{242.081}{648.408}{zpl-Italic-lf-t1}{10.9090}{7.7188}{of}
\wordat{252.313}{648.408}{zpl-Italic-lf-t1}{10.9090}{8.3069}{at}
\wordat{263.132}{648.408}{zpl-Italic-lf-t1}{10.9090}{20.5693}{most}
\wordat{286.214}{648.408}{zpl-Regular-lf-t1}{10.9090}{17.9564}{deg}
\glyphat{306.097}{648.408}{NewPXMI}{10.9091}{37} 
\wordat{315.823}{648.408}{zpl-Italic-lf-t1}{10.9090}{31.3778}{classes,}
\wordat{349.756}{648.408}{zpl-Italic-lf-t1}{10.9090}{18.3884}{each}
\wordat{370.657}{648.408}{zpl-Italic-lf-t1}{10.9090}{7.7188}{of}
\wordat{380.888}{648.408}{zpl-Italic-lf-t1}{10.9090}{37.4289}{modulus}
\glyphat{421.160}{648.408}{NewPXMI}{10.9091}{63} 
\glyphat{426.921}{652.368}{NewPXMI}{7.9701}{18} 
\wordat{433.751}{648.408}{zpl-Italic-lf-t1}{10.9090}{11.7172}{for}
\wordat{447.981}{648.408}{zpl-Italic-lf-t1}{10.9090}{21.3818}{some}
\wordat{471.876}{648.408}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{480.363}{648.408}{pxsys}{10.9091}{20} 
\glyphat{491.011}{648.408}{NewPXMI}{10.9091}{18} 
\glyphat{499.269}{648.408}{pxsys}{10.9091}{20} 
\glyphat{511.018}{648.408}{NewPXMI}{10.9091}{57} 
\wordat{514.596}{648.408}{zpl-Italic-lf-t1}{10.9090}{2.6727}{.}
\wordat{79.370}{619.373}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.963}{619.373}{zpl-Regular-lf-t1}{10.9090}{18.7050}{Use}
\wordat{132.639}{619.373}{zpl-Regular-lf-t1}{10.9090}{47.5802}{induction}
\wordat{183.179}{619.373}{zpl-Regular-lf-t1}{10.9090}{12.5516}{on}
\glyphat{199.468}{619.373}{NewPXMI}{10.9091}{57} 
\wordat{203.046}{619.373}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{210.490}{619.373}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{232.088}{619.373}{zpl-Regular-lf-t1}{10.9090}{20.5521}{case}
\glyphat{256.368}{619.373}{NewPXMI}{10.9091}{57} 
\glyphat{263.306}{619.373}{pxmiaX}{10.9091}{61} 
\wordat{273.975}{619.373}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{282.396}{619.373}{zpl-Regular-lf-t1}{10.9090}{35.7297}{follows}
\wordat{321.097}{619.373}{zpl-Regular-lf-t1}{10.9090}{12.0063}{by}
\wordat{336.074}{619.373}{zpl-Regular-lf-t1}{10.9090}{43.7302}{counting}
\wordat{382.775}{619.373}{zpl-Regular-lf-t1}{10.9090}{24.7248}{roots}
\wordat{410.471}{619.373}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\glyphat{423.153}{619.373}{txmiaSTbb}{11.4873}{70} 
\glyphat{429.774}{617.737}{NewPXMI}{7.9701}{63} 
\wordat{434.655}{619.373}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{442.099}{619.373}{zpl-Regular-lf-t1}{10.9090}{15.7562}{Let}
\glyphat{461.259}{619.373}{NewPXMI}{10.9091}{48} 
\wordat{469.616}{619.373}{zpl-Regular-lf-t1}{10.9090}{46.2895}{represent}
\wordat{79.370}{605.282}{zpl-Regular-lf-t1}{10.9090}{21.9485}{such}
\wordat{103.831}{605.282}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{111.678}{605.282}{zpl-Regular-lf-t1}{10.9090}{19.2223}{root}
\wordat{133.413}{605.282}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{145.312}{605.282}{zpl-Regular-lf-t1}{10.9090}{55.5286}{multiplicity}
\glyphat{203.568}{605.282}{NewPXMI}{10.9091}{60} 
\wordat{215.109}{605.282}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{235.721}{605.282}{zpl-Regular-lf-t1}{10.9090}{24.8564}{write}
\glyphat{263.191}{605.282}{NewPXMI}{10.9091}{37} 
\glyphat{270.402}{605.282}{pxsys}{10.9091}{185} 
\glyphat{274.613}{605.282}{NewPXMI}{10.9091}{48} 
\glyphat{281.944}{605.282}{pxsys}{10.9091}{184} 
\glyphat{290.955}{605.282}{NewPXMI}{10.9091}{41} 
\glyphat{298.318}{605.282}{pxsys}{10.9091}{186} 
\glyphat{305.126}{605.282}{pxmiaX}{10.9091}{61} 
\glyphat{315.453}{613.327}{txexs}{11.4873}{205} 
\glyphat{324.817}{602.751}{NewPXMI}{7.9701}{68} 
\glyphat{332.290}{605.282}{NewPXMI}{10.9091}{50} 
\glyphat{337.137}{603.646}{NewPXMI}{7.9701}{68} 
\glyphat{342.247}{605.282}{NewPXMI}{10.9091}{41} 
\glyphat{349.690}{609.242}{NewPXMI}{7.9701}{68} 
\wordat{355.018}{605.282}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{361.561}{605.282}{zpl-Regular-lf-t1}{10.9090}{24.1187}{Then}
\glyphat{388.510}{605.282}{NewPXMI}{10.9091}{63} 
\glyphat{397.543}{605.282}{pxsys}{10.9091}{106} 
\glyphat{404.066}{605.282}{NewPXMI}{10.9091}{50} 
\glyphat{408.909}{603.646}{NewPXMI}{7.9701}{68} 
\wordat{416.745}{605.282}{zpl-Regular-lf-t1}{10.9090}{13.4599}{for}
\glyphat{432.819}{605.282}{NewPXMI}{10.9091}{68} 
\glyphat{442.692}{605.282}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{453.481}{605.282}{NewPXMI}{10.9091}{60} 
\wordat{465.017}{605.282}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{485.952}{605.282}{NewPXMI}{10.9091}{63} 
\put(494.979,605.282){\scalebox{0.9998}{$\nmid$}}
\glyphat{503.118}{605.282}{NewPXMI}{10.9091}{50} 
\glyphat{508.045}{603.646}{NewPXMI}{7.9701}{60} 
\wordat{515.142}{605.282}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{79.032}{591.191}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{100.530}{591.191}{zpl-Regular-lf-t1}{10.9090}{32.5695}{largest}
\wordat{135.959}{591.191}{zpl-Regular-lf-t1}{10.9090}{31.0674}{power}
\glyphat{170.216}{591.191}{NewPXMI}{10.9091}{63} 
\glyphat{176.455}{595.151}{NewPXMI}{7.9701}{66} 
\wordat{183.399}{591.191}{zpl-Regular-lf-t1}{10.9090}{42.2614}{dividing}
}
\layer{
\wordat{228.531}{591.191}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{243.431}{591.191}{zpl-Regular-lf-t1}{10.9090}{54.6572}{coefficients}
\wordat{300.959}{591.191}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{313.716}{591.191}{NewPXMI}{10.9091}{37} 
\glyphat{320.927}{591.191}{pxsys}{10.9091}{185} 
\glyphat{325.138}{591.191}{NewPXMI}{10.9091}{48} 
\glyphat{333.025}{591.191}{pxsys}{10.9091}{184} 
\glyphat{343.160}{591.191}{NewPXMI}{10.9091}{63} 
\glyphat{348.941}{591.191}{NewPXMI}{10.9091}{41} 
\glyphat{356.305}{591.191}{pxsys}{10.9091}{186} 
\wordat{362.944}{591.191}{zpl-Regular-lf-t1}{10.9090}{38.6450}{satisfies}
\wordat{404.456}{591.191}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{413.140}{591.191}{pxsys}{10.9091}{20} 
\glyphat{424.638}{591.191}{NewPXMI}{10.9091}{66} 
\glyphat{432.765}{591.191}{pxsys}{10.9091}{20} 
\glyphat{444.154}{591.191}{NewPXMI}{10.9091}{60} 
\wordat{453.192}{591.191}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{460.336}{591.191}{zpl-Regular-lf-t1}{10.9090}{7.4553}{If}
\glyphat{471.418}{591.191}{NewPXMI}{10.9091}{57} 
\glyphat{478.225}{591.191}{pxsys}{10.9091}{20} 
\glyphat{489.723}{591.191}{NewPXMI}{10.9091}{66} 
\wordat{494.624}{591.191}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{500.310}{591.191}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{78.912}{577.100}{zpl-Regular-lf-t1}{10.9090}{30.3997}{whole}
\wordat{112.038}{577.100}{zpl-Regular-lf-t1}{10.9090}{23.1781}{class}
\glyphat{138.385}{577.100}{NewPXMI}{10.9091}{48} 
\glyphat{146.196}{577.100}{pxsys}{10.9091}{184} 
\glyphat{156.254}{577.100}{NewPXMI}{10.9091}{63} 
\glyphat{162.249}{577.100}{txmiaSTbb}{11.4873}{90} 
\glyphat{169.504}{575.464}{NewPXMI}{7.9701}{63} 
\wordat{177.116}{577.100}{zpl-Regular-lf-t1}{10.9090}{34.5614}{occurs.}
\wordat{215.628}{577.100}{zpl-Regular-lf-t1}{10.9090}{51.5193}{Otherwise}
\wordat{269.873}{577.100}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{288.200}{577.100}{zpl-Regular-lf-t1}{10.9090}{47.5914}{reduction}
\wordat{338.517}{577.100}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{351.360}{577.100}{NewPXMI}{10.9091}{63} 
\glyphat{357.360}{581.060}{pxsys}{7.9701}{0} 
\glyphat{362.931}{581.060}{NewPXMI}{7.9701}{66} 
\glyphat{367.117}{577.100}{NewPXMI}{10.9091}{37} 
\glyphat{374.328}{577.100}{pxsys}{10.9091}{185} 
\glyphat{378.539}{577.100}{NewPXMI}{10.9091}{48} 
\glyphat{386.350}{577.100}{pxsys}{10.9091}{184} 
\glyphat{396.408}{577.100}{NewPXMI}{10.9091}{63} 
\glyphat{402.190}{577.100}{NewPXMI}{10.9091}{41} 
\glyphat{409.553}{577.100}{pxsys}{10.9091}{186} 
\wordat{416.054}{577.100}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{426.736}{577.100}{zpl-Regular-lf-t1}{10.9090}{40.3920}{nonzero}
\wordat{469.865}{577.100}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{482.373}{577.100}{zpl-Regular-lf-t1}{10.9090}{33.5376}{degree}
\wordat{79.370}{563.009}{zpl-Regular-lf-t1}{10.9090}{9.1461}{at}
\wordat{91.229}{563.009}{zpl-Regular-lf-t1}{10.9090}{23.9725}{most}
\glyphat{118.243}{563.009}{NewPXMI}{10.9091}{66} 
\wordat{123.141}{563.009}{zpl-Regular-lf-t1}{10.9090}{2.7682}{,}
\wordat{128.633}{563.009}{zpl-Regular-lf-t1}{10.9090}{24.5815}{since}
\wordat{155.927}{563.009}{zpl-Regular-lf-t1}{10.9090}{11.9807}{all}
\wordat{170.621}{563.009}{zpl-Regular-lf-t1}{10.9090}{27.8701}{terms}
\wordat{201.215}{563.009}{zpl-Regular-lf-t1}{10.9090}{9.7329}{of}
\wordat{213.661}{563.009}{zpl-Regular-lf-t1}{10.9090}{33.3732}{degree}
\wordat{249.747}{563.009}{zpl-Regular-lf-t1}{10.9090}{34.8237}{greater}
\wordat{287.294}{563.009}{zpl-Regular-lf-t1}{10.9090}{22.1898}{than}
\glyphat{312.533}{563.009}{NewPXMI}{10.9091}{66} 
\wordat{320.149}{563.009}{zpl-Regular-lf-t1}{10.9090}{32.2660}{vanish}
\wordat{355.139}{563.009}{zpl-Regular-lf-t1}{10.9090}{38.5331}{modulo}
\glyphat{396.716}{563.009}{NewPXMI}{10.9091}{63} 
\wordat{402.716}{563.009}{zpl-Regular-lf-t1}{10.9090}{2.7682}{.}
\wordat{409.415}{563.009}{zpl-Regular-lf-t1}{10.9090}{31.0369}{Apply}
\wordat{443.165}{563.009}{zpl-Regular-lf-t1}{10.9090}{47.3470}{induction}
\wordat{493.236}{563.009}{zpl-Regular-lf-t1}{10.9090}{22.6659}{with}
\wordat{79.370}{548.918}{zpl-Regular-lf-t1}{10.9090}{45.7443}{exponent}
\glyphat{129.178}{548.918}{NewPXMI}{10.9091}{57} 
\glyphat{135.494}{548.918}{pxsys}{10.9091}{0} 
\glyphat{145.869}{548.918}{NewPXMI}{10.9091}{66} 
\wordat{154.065}{548.918}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{176.208}{548.918}{zpl-Regular-lf-t1}{10.9090}{22.0765}{map}
\wordat{201.579}{548.918}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{220.473}{548.918}{zpl-Regular-lf-t1}{10.9090}{43.9194}{resulting}
\wordat{267.697}{548.918}{zpl-Regular-lf-t1}{10.9090}{33.2260}{classes}
\wordat{304.228}{548.918}{zpl-Regular-lf-t1}{10.9090}{12.0063}{by}
\glyphat{319.645}{548.918}{NewPXMI}{10.9091}{67} 
\glyphat{327.761}{548.918}{pxsys}{10.9091}{55} 
\glyphat{327.761}{548.918}{pxsys}{10.9091}{33} 
\glyphat{343.765}{548.918}{NewPXMI}{10.9091}{48} 
\glyphat{351.903}{548.918}{pxsys}{10.9091}{184} 
\glyphat{362.267}{548.918}{NewPXMI}{10.9091}{63} 
\glyphat{368.376}{548.918}{NewPXMI}{10.9091}{67} 
\wordat{372.665}{548.918}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{381.099}{548.918}{zpl-Regular-lf-t1}{10.9090}{21.2531}{This}
\wordat{405.657}{548.918}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\wordat{434.277}{548.918}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{446.773}{548.918}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{474.481}{548.918}{NewPXMI}{10.9091}{66} 
\wordat{482.680}{548.918}{zpl-Regular-lf-t1}{10.9090}{33.2260}{classes}
\wordat{79.370}{534.827}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{92.478}{534.827}{zpl-Regular-lf-t1}{10.9090}{35.8855}{moduli}
\wordat{131.679}{534.827}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{144.198}{534.827}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{171.931}{534.827}{NewPXMI}{10.9091}{63} 
\wordat{177.931}{538.787}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{181.916}{538.787}{pxsys}{7.9701}{184} 
\glyphat{187.806}{538.787}{NewPXMI}{7.9701}{57} 
}
\layer{
\glyphat{190.420}{538.787}{pxsys}{7.9701}{0} 
\glyphat{195.991}{538.787}{NewPXMI}{7.9701}{66} 
\glyphat{203.927}{534.827}{pxsys}{10.9091}{20} 
\glyphat{216.069}{534.827}{NewPXMI}{10.9091}{63} 
\glyphat{222.623}{538.787}{NewPXMI}{7.9701}{57} 
\wordat{225.735}{534.827}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{234.247}{534.827}{zpl-Regular-lf-t1}{10.9090}{48.1032}{Summing}
\wordat{285.667}{534.827}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{304.594}{534.827}{zpl-Regular-lf-t1}{10.9090}{32.2135}{bound}
\glyphat{340.346}{534.827}{NewPXMI}{10.9091}{60} 
\wordat{352.703}{534.827}{zpl-Regular-lf-t1}{10.9090}{21.3755}{over}
\wordat{377.406}{534.827}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{396.322}{534.827}{zpl-Regular-lf-t1}{10.9090}{36.5086}{distinct}
\wordat{436.146}{534.827}{zpl-Regular-lf-t1}{10.9090}{24.7359}{roots}
\wordat{464.198}{534.827}{zpl-Regular-lf-t1}{10.9090}{32.7921}{proves}
\wordat{500.306}{534.827}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{79.370}{520.736}{zpl-Regular-lf-t1}{10.9090}{35.8473}{lemma.}
\put(508.596,520.736){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{495.686}{zpl-Bold-lf-t1}{10.9090}{16.3636}{6.2.}
\wordat{101.188}{495.686}{zpl-Bold-lf-t1}{10.9090}{54.7637}{Truncation}
\wordat{158.679}{495.686}{zpl-Bold-lf-t1}{10.9090}{18.7855}{and}
\wordat{180.192}{495.686}{zpl-Bold-lf-t1}{10.9090}{44.2364}{counting}
\wordat{79.370}{477.610}{zpl-Italic-lf-t1}{10.9090}{23.4109}{Proof}
\wordat{105.508}{477.610}{zpl-Italic-lf-t1}{10.9090}{7.8764}{of}
\wordat{116.112}{477.610}{zpl-Italic-lf-t1}{10.9090}{37.9091}{Theorem}
\wordat{156.748}{477.610}{zpl-Italic-lf-t1}{10.9090}{6.6655}{B}
\wordat{163.414}{477.610}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{171.595}{477.610}{zpl-Regular-lf-t1}{10.9090}{15.7562}{Let}
\glyphat{191.583}{477.610}{NewPXMI}{10.9091}{40} 
\glyphat{202.939}{477.610}{pxmiaX}{10.9091}{61} 
\glyphat{215.211}{485.655}{txexs}{11.4873}{208} 
\glyphat{225.246}{475.078}{NewPXMI}{7.9701}{56} 
\glyphat{230.068}{477.610}{pxmiaX}{10.9091}{6} 
\glyphat{237.541}{477.610}{pxsys}{10.9091}{185} 
\glyphat{241.533}{477.610}{NewPXMI}{10.9091}{27} 
\glyphat{247.838}{475.973}{NewPXMI}{7.9701}{56} 
\glyphat{250.950}{477.610}{pxsys}{10.9091}{186} 
\wordat{254.724}{477.610}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{261.979}{477.610}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{288.777}{477.610}{pxmiaX}{10.9091}{6} 
\wordat{300.372}{477.610}{zpl-Regular-lf-t1}{10.9090}{10.2816}{as}
\wordat{314.782}{477.610}{zpl-Regular-lf-t1}{10.9090}{9.7030}{in}
\wordat{328.613}{477.610}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{332.246}{477.610}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.1}
\wordat{345.882}{477.610}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{349.515}{477.610}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{360.420}{477.610}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{383.175}{477.610}{zpl-Regular-lf-t1}{10.9090}{43.6857}{resultant}
\wordat{430.978}{477.610}{zpl-Regular-lf-t1}{10.9090}{65.5174}{determinants}
\wordat{500.612}{477.610}{zpl-Regular-lf-t1}{10.9090}{15.2888}{are}
\wordat{79.370}{463.518}{zpl-Regular-lf-t1}{10.9090}{39.6000}{nonzero}
\wordat{121.697}{463.518}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{142.894}{463.518}{zpl-Regular-lf-t1}{10.9090}{22.3745}{have}
\wordat{167.996}{463.518}{zpl-Regular-lf-t1}{10.9090}{43.4728}{bounded}
\wordat{214.196}{463.518}{zpl-Regular-lf-t1}{10.9090}{18.4800}{size}
\wordat{235.403}{463.518}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{247.654}{463.518}{zpl-Regular-lf-t1}{10.9090}{27.4582}{terms}
\wordat{277.839}{463.518}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{290.374}{463.518}{NewPXMI}{10.9091}{25} 
\wordat{302.134}{463.518}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{323.330}{463.518}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{341.352}{463.518}{zpl-Regular-lf-t1}{10.9090}{48.9600}{coefficient}
\wordat{393.039}{463.518}{zpl-Regular-lf-t1}{10.9090}{34.3091}{bound.}
\wordat{431.287}{463.518}{zpl-Regular-lf-t1}{10.9090}{24.2400}{Thus}
\glyphat{176.616}{438.469}{pxsys}{10.9091}{185} 
\glyphat{180.391}{438.469}{pxsys}{10.9091}{106} 
\glyphat{183.663}{438.469}{NewPXMI}{10.9091}{40} 
\glyphat{190.056}{438.469}{pxsys}{10.9091}{106} 
\glyphat{195.641}{438.469}{pxsys}{10.9091}{184} 
\wordat{205.361}{438.469}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{210.816}{438.469}{pxsys}{10.9091}{186} 
\wordat{214.591}{438.469}{zpl-Regular-lf-t1}{10.9090}{3.0327}{!}
\glyphat{220.656}{438.469}{pxsys}{10.9091}{20} 
\glyphat{231.641}{450.228}{txexs}{11.4873}{214} 
\glyphat{232.570}{425.117}{NewPXMI}{7.9701}{63} 
\glyphat{236.954}{425.117}{pxsys}{7.9701}{50} 
\glyphat{241.847}{425.117}{NewPXMI}{7.9701}{40} 
\glyphat{249.353}{438.468}{NewPXMI}{10.9091}{63} 
\glyphat{258.386}{438.468}{pxsys}{10.9091}{20} 
\glyphat{269.589}{438.468}{NewPXMI}{10.9091}{29} 
\glyphat{278.908}{442.974}{NewPXMI}{7.9701}{36} 
\glyphat{285.469}{441.666}{NewPXMI}{6.0772}{25} 
\glyphat{290.683}{441.666}{NewPXMI}{6.0772}{150} 
\glyphat{292.446}{441.666}{NewPXMI}{6.0772}{22} 
\glyphat{297.393}{442.974}{pxsys}{7.9701}{185} 
\wordat{300.151}{442.974}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{304.136}{442.974}{pxsys}{7.9701}{186} 
\glyphat{307.718}{438.468}{NewPXMI}{10.9091}{150} 
\glyphat{334.303}{438.468}{pxsys}{10.9091}{106} 
\glyphat{337.576}{438.468}{NewPXMI}{10.9091}{40} 
\glyphat{343.969}{438.468}{pxsys}{10.9091}{106} 
\glyphat{350.154}{438.468}{pxmiaX}{10.9091}{61} 
\glyphat{360.813}{438.468}{NewPXMI}{10.9091}{62} 
\glyphat{366.145}{436.832}{NewPXMI}{7.9701}{25} 
\glyphat{372.983}{436.832}{NewPXMI}{7.9701}{150} 
\glyphat{375.295}{436.832}{NewPXMI}{7.9701}{22} 
\glyphat{381.627}{438.468}{pxsys}{10.9091}{185} 
\wordat{385.402}{438.468}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{402.638}{438.468}{NewPXMI}{10.9091}{29} 
\glyphat{411.802}{438.468}{pxsys}{10.9091}{186} 
}
\layer{
\glyphat{415.751}{438.468}{NewPXMI}{10.9091}{149} 
\wordat{496.096}{438.468}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(6.1)}
\wordat{79.370}{400.341}{zpl-Regular-lf-t1}{10.9090}{16.1064}{For}
\glyphat{98.537}{400.341}{NewPXMI}{10.9091}{63} 
\glyphat{107.570}{400.341}{pxmiaX}{10.9091}{56} 
\glyphat{116.875}{400.341}{NewPXMI}{10.9091}{40} 
\wordat{123.265}{400.341}{zpl-Regular-lf-t1}{10.9090}{2.7355}{,}
\wordat{128.736}{400.341}{zpl-Regular-lf-t1}{10.9090}{21.9384}{each}
\wordat{153.410}{400.341}{zpl-Regular-lf-t1}{10.9090}{19.6734}{root}
\wordat{175.808}{400.341}{zpl-Regular-lf-t1}{10.9090}{9.6179}{of}
\glyphat{188.379}{400.341}{NewPXMI}{10.9091}{27} 
\glyphat{194.683}{398.705}{NewPXMI}{7.9701}{56} 
\wordat{200.528}{400.341}{zpl-Regular-lf-t1}{10.9090}{38.0776}{modulo}
\glyphat{241.665}{400.341}{NewPXMI}{10.9091}{63} 
\wordat{250.397}{400.341}{zpl-Regular-lf-t1}{10.9090}{18.3275}{lifts}
\wordat{271.460}{400.341}{zpl-Regular-lf-t1}{10.9090}{43.1108}{uniquely}
\wordat{317.295}{400.341}{zpl-Regular-lf-t1}{10.9090}{9.4319}{to}
\wordat{329.463}{400.341}{zpl-Regular-lf-t1}{10.9090}{26.6871}{every}
\wordat{358.885}{400.341}{zpl-Regular-lf-t1}{10.9090}{31.5672}{higher}
\wordat{393.188}{400.341}{zpl-Regular-lf-t1}{10.9090}{32.6066}{power.}
\wordat{429.744}{400.341}{zpl-Regular-lf-t1}{10.9090}{30.8122}{Hence}
\glyphat{463.183}{400.341}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{470.284}{398.705}{NewPXMI}{7.9701}{63} 
\glyphat{478.203}{400.341}{pxsys}{10.9091}{20} 
\glyphat{489.407}{400.341}{NewPXMI}{10.9091}{25} 
\glyphat{498.439}{400.341}{pxsys}{10.9091}{157} 
\glyphat{504.047}{400.341}{NewPXMI}{10.9091}{63} 
\wordat{510.051}{404.301}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{514.534}{400.341}{zpl-Regular-lf-t1}{10.9090}{2.7355}{,}
\wordat{78.912}{386.250}{zpl-Regular-lf-t1}{10.9090}{30.4109}{which}
\wordat{112.683}{386.250}{zpl-Regular-lf-t1}{10.9090}{32.7810}{proves}
\wordat{148.836}{386.250}{zpl-Regular-lf-t1}{10.9090}{63.4032}{convergence.}
\wordat{218.081}{386.250}{zpl-Regular-lf-t1}{10.9090}{7.4553}{If}
\wordat{228.897}{386.250}{zpl-Regular-lf-t1}{10.9090}{25.9488}{some}
\glyphat{258.096}{386.250}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{265.197}{384.614}{NewPXMI}{7.9701}{63} 
\glyphat{273.990}{386.250}{pxmiaX}{10.9091}{61} 
\wordat{285.205}{386.250}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{290.655}{386.250}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{296.953}{386.250}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{315.914}{386.250}{zpl-Regular-lf-t1}{10.9090}{25.4036}{finite}
\wordat{344.678}{386.250}{zpl-Regular-lf-t1}{10.9090}{28.9754}{union}
\wordat{377.025}{386.250}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{390.166}{386.250}{zpl-Regular-lf-t1}{10.9090}{36.5197}{residue}
\wordat{430.046}{386.250}{zpl-Regular-lf-t1}{10.9090}{33.2260}{classes}
\glyphat{466.632}{386.250}{pxmiaX}{10.9091}{10} 
\glyphat{475.871}{384.614}{NewPXMI}{7.9701}{63} 
\wordat{484.115}{386.250}{zpl-Regular-lf-t1}{10.9090}{31.7906}{equals}
\glyphat{79.370}{372.159}{txmiaSTbb}{11.4873}{90} 
\glyphat{86.624}{370.523}{NewPXMI}{7.9701}{63} 
\wordat{94.233}{372.159}{zpl-Regular-lf-t1}{10.9090}{18.7646}{and}
\wordat{115.724}{372.159}{zpl-Regular-lf-t1}{10.9090}{22.2449}{both}
\wordat{140.696}{372.159}{zpl-Regular-lf-t1}{10.9090}{24.7054}{sides}
\wordat{168.128}{372.159}{zpl-Regular-lf-t1}{10.9090}{9.7425}{of}
\wordat{180.597}{372.159}{zpl-Regular-lf-t1}{10.9090}{15.5393}{the}
\wordat{198.863}{372.159}{zpl-Regular-lf-t1}{10.9090}{30.4911}{count,}
\wordat{232.080}{372.159}{zpl-Regular-lf-t1}{10.9090}{25.7362}{apart}
\wordat{260.543}{372.159}{zpl-Regular-lf-t1}{10.9090}{23.9074}{from}
\wordat{287.188}{372.159}{zpl-Regular-lf-t1}{10.9090}{15.5282}{the}
\wordat{305.443}{372.159}{zpl-Regular-lf-t1}{10.9090}{26.5121}{error,}
\wordat{334.682}{372.159}{zpl-Regular-lf-t1}{10.9090}{35.0686}{vanish.}
\wordat{373.696}{372.159}{zpl-Regular-lf-t1}{10.9090}{39.8014}{Assume}
\wordat{416.224}{372.159}{zpl-Regular-lf-t1}{10.9090}{52.6252}{henceforth}
\wordat{471.576}{372.159}{zpl-Regular-lf-t1}{10.9090}{19.3853}{that}
\wordat{493.688}{372.159}{zpl-Regular-lf-t1}{10.9090}{22.2227}{each}
\glyphat{79.261}{358.068}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{86.362}{356.432}{NewPXMI}{7.9701}{63} 
\glyphat{94.503}{358.068}{NewPXMI_gnu}{10.9091}{53} 
\wordat{105.074}{358.068}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{110.528}{358.068}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{343.977}{zpl-Regular-lf-t1}{10.9090}{15.7691}{For}
\wordat{110.877}{343.977}{zpl-Regular-lf-t1}{10.9090}{26.1284}{every}
\wordat{139.727}{343.977}{zpl-Regular-lf-t1}{10.9090}{24.4572}{finite}
\wordat{166.916}{343.977}{zpl-Regular-lf-t1}{10.9090}{48.2180}{threshold,}
\wordat{217.865}{343.977}{zpl-Regular-lf-t1}{10.9090}{30.5099}{divide}
\glyphat{251.319}{343.977}{NewPXMI}{10.9091}{27} 
\glyphat{257.624}{342.341}{NewPXMI}{7.9701}{56} 
\wordat{263.464}{343.977}{zpl-Regular-lf-t1}{10.9090}{11.5483}{by}
\wordat{277.744}{343.977}{zpl-Regular-lf-t1}{10.9090}{15.0193}{the}
\wordat{295.495}{343.977}{zpl-Regular-lf-t1}{10.9090}{31.3347}{largest}
\wordat{329.562}{343.977}{zpl-Regular-lf-t1}{10.9090}{41.6083}{common}
\glyphat{374.224}{343.977}{NewPXMI}{10.9091}{63} 
\wordat{380.224}{343.977}{zpl-Regular-lf-t1}{10.9090}{33.4452}{-power}
\wordat{416.390}{343.977}{zpl-Regular-lf-t1}{10.9090}{9.4165}{of}
\wordat{428.538}{343.977}{zpl-Regular-lf-t1}{10.9090}{11.1519}{its}
\wordat{442.422}{343.977}{zpl-Regular-lf-t1}{10.9090}{52.6210}{coefficients}
\wordat{497.764}{343.977}{zpl-Regular-lf-t1}{10.9090}{18.1366}{and}
\wordat{79.370}{329.886}{zpl-Regular-lf-t1}{10.9090}{41.1172}{decrease}
\glyphat{123.765}{329.886}{NewPXMI}{10.9091}{58} 
\glyphat{129.175}{328.250}{NewPXMI}{7.9701}{56} 
\glyphat{132.028}{328.250}{NewPXMI}{7.9701}{150} 
\glyphat{134.419}{328.250}{NewPXMI}{7.9701}{63} 
\wordat{142.033}{329.886}{zpl-Regular-lf-t1}{10.9090}{11.6414}{by}
\wordat{156.404}{329.886}{zpl-Regular-lf-t1}{10.9090}{15.1263}{the}
\wordat{174.260}{329.886}{zpl-Regular-lf-t1}{10.9090}{69.6113}{corresponding}
\wordat{246.601}{329.886}{zpl-Regular-lf-t1}{10.9090}{47.0513}{exponent.}
\wordat{297.612}{329.886}{zpl-Regular-lf-t1}{10.9090}{18.0609}{The}
\wordat{318.402}{329.886}{zpl-Regular-lf-t1}{10.9090}{20.3375}{new}
\wordat{341.470}{329.886}{zpl-Regular-lf-t1}{10.9090}{44.3540}{exponent}
\wordat{388.553}{329.886}{zpl-Regular-lf-t1}{10.9090}{7.7142}{is}
}
\layer{
\wordat{399.008}{329.886}{zpl-Regular-lf-t1}{10.9090}{40.2649}{positive,}
\wordat{442.002}{329.886}{zpl-Regular-lf-t1}{10.9090}{23.9518}{since}
\wordat{468.695}{329.886}{zpl-Regular-lf-t1}{10.9090}{47.2131}{otherwise}
\glyphat{79.370}{315.795}{pxmiaX}{10.9091}{10} 
\glyphat{88.609}{314.159}{NewPXMI}{7.9701}{63} 
\glyphat{96.521}{315.795}{pxmiaX}{10.9091}{61} 
\glyphat{106.852}{315.795}{txmiaSTbb}{11.4873}{90} 
\glyphat{114.103}{314.159}{NewPXMI}{7.9701}{63} 
\wordat{118.985}{315.795}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{125.432}{315.795}{zpl-Regular-lf-t1}{10.9090}{12.4763}{By}
\wordat{140.164}{315.795}{zpl-Regular-lf-t1}{10.9090}{35.8787}{Lemma}
\wordat{178.288}{315.795}{zpl-Regular-lf-t1}{10.9090}{13.3636}{6.1}
\wordat{191.651}{315.795}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{196.665}{315.795}{zpl-Regular-lf-t1}{10.9090}{14.9994}{the}
\wordat{213.910}{315.795}{zpl-Regular-lf-t1}{10.9090}{27.8391}{union}
\glyphat{243.995}{315.795}{pxmiaX}{10.9091}{10} 
\glyphat{253.234}{314.159}{NewPXMI}{7.9701}{63} 
\wordat{260.364}{315.795}{zpl-Regular-lf-t1}{10.9090}{36.8409}{consists}
\wordat{299.450}{315.795}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{311.092}{315.795}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{322.179}{315.795}{zpl-Regular-lf-t1}{10.9090}{23.1245}{most}
\glyphat{347.772}{315.795}{NewPXMI}{10.9091}{25} 
\wordat{359.053}{315.795}{zpl-Regular-lf-t1}{10.9090}{31.9231}{classes}
\wordat{393.221}{315.795}{zpl-Regular-lf-t1}{10.9090}{21.8522}{after}
\wordat{417.319}{315.795}{zpl-Regular-lf-t1}{10.9090}{45.6609}{removing}
\wordat{465.235}{315.795}{zpl-Regular-lf-t1}{10.9090}{50.6749}{repetitions}
\wordat{79.370}{301.704}{zpl-Regular-lf-t1}{10.9090}{18.2105}{and}
\wordat{100.313}{301.704}{zpl-Regular-lf-t1}{10.9090}{17.2317}{any}
\wordat{120.276}{301.704}{zpl-Regular-lf-t1}{10.9090}{22.4055}{class}
\wordat{145.414}{301.704}{zpl-Regular-lf-t1}{10.9090}{46.9086}{contained}
\wordat{195.055}{301.704}{zpl-Regular-lf-t1}{10.9090}{9.3903}{in}
\wordat{207.177}{301.704}{zpl-Regular-lf-t1}{10.9090}{38.7122}{another.}
\wordat{249.837}{301.704}{zpl-Regular-lf-t1}{10.9090}{18.0062}{The}
\wordat{270.575}{301.704}{zpl-Regular-lf-t1}{10.9090}{49.0383}{remaining}
\wordat{322.346}{301.704}{zpl-Regular-lf-t1}{10.9090}{32.1185}{classes}
\wordat{357.196}{301.704}{zpl-Regular-lf-t1}{10.9090}{14.7793}{are}
\wordat{374.708}{301.704}{zpl-Regular-lf-t1}{10.9090}{35.5498}{disjoint}
\wordat{412.990}{301.704}{zpl-Regular-lf-t1}{10.9090}{23.8792}{since}
\wordat{439.601}{301.704}{zpl-Regular-lf-t1}{10.9090}{17.9094}{two}
\wordat{460.242}{301.704}{zpl-Regular-lf-t1}{10.9090}{55.6643}{intersecting}
\glyphat{79.697}{287.613}{NewPXMI}{10.9091}{63} 
\wordat{85.697}{287.613}{zpl-Regular-lf-t1}{10.9090}{24.0562}{-adic}
\wordat{112.480}{287.613}{zpl-Regular-lf-t1}{10.9090}{22.7314}{balls}
\wordat{137.938}{287.613}{zpl-Regular-lf-t1}{10.9090}{15.1690}{are}
\wordat{155.834}{287.613}{zpl-Regular-lf-t1}{10.9090}{34.6325}{nested.}
\wordat{194.408}{287.613}{zpl-Regular-lf-t1}{10.9090}{26.8935}{Write}
\glyphat{224.033}{287.613}{pxsys}{10.9091}{67} 
\glyphat{231.276}{285.977}{NewPXMI}{7.9701}{63} 
\wordat{238.886}{287.613}{zpl-Regular-lf-t1}{10.9090}{13.8994}{for}
\wordat{255.512}{287.613}{zpl-Regular-lf-t1}{10.9090}{18.0835}{this}
\wordat{276.323}{287.613}{zpl-Regular-lf-t1}{10.9090}{32.9102}{family.}
\wordat{313.174}{287.613}{zpl-Regular-lf-t1}{10.9090}{38.8609}{Outside}
\glyphat{354.870}{287.613}{NewPXMI}{10.9091}{40} 
\wordat{363.991}{287.613}{zpl-Regular-lf-t1}{10.9090}{16.6263}{use}
\wordat{383.344}{287.613}{zpl-Regular-lf-t1}{10.9090}{15.4781}{the}
\wordat{401.549}{287.613}{zpl-Regular-lf-t1}{10.9090}{32.9655}{classes}
\wordat{437.241}{287.613}{zpl-Regular-lf-t1}{10.9090}{26.8714}{given}
\wordat{466.840}{287.613}{zpl-Regular-lf-t1}{10.9090}{11.9122}{by}
\wordat{481.479}{287.613}{zpl-Regular-lf-t1}{10.9090}{34.4228}{unique}
\wordat{79.370}{273.522}{zpl-Regular-lf-t1}{10.9090}{29.2364}{lifting}
\wordat{111.334}{273.522}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{132.530}{273.522}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{150.552}{273.522}{zpl-Regular-lf-t1}{10.9090}{24.9382}{same}
\wordat{178.217}{273.522}{zpl-Regular-lf-t1}{10.9090}{39.3273}{deletion}
\wordat{220.272}{273.522}{zpl-Regular-lf-t1}{10.9090}{22.1237}{rule,}
\wordat{245.123}{273.522}{zpl-Regular-lf-t1}{10.9090}{10.5818}{so}
\wordat{258.432}{273.522}{zpl-Regular-lf-t1}{10.9090}{21.8727}{each}
\wordat{283.032}{273.522}{zpl-Regular-lf-t1}{10.9090}{43.2109}{modulus}
\wordat{328.970}{273.522}{zpl-Regular-lf-t1}{10.9090}{24.8291}{there}
\wordat{356.527}{273.522}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{367.054}{273.522}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{378.792}{273.522}{zpl-Regular-lf-t1}{10.9090}{21.8728}{least}
\glyphat{403.719}{273.522}{NewPXMI}{10.9091}{63} 
\wordat{409.718}{277.482}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{414.202}{273.522}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{78.705}{256.442}{zpl-Italic-lf-t1}{10.9090}{16.3636}{The}
\wordat{97.796}{256.442}{zpl-Italic-lf-t1}{10.9090}{16.2437}{two}
\wordat{116.767}{256.442}{zpl-Italic-lf-t1}{10.9090}{22.5164}{finite}
\wordat{142.010}{256.442}{zpl-Italic-lf-t1}{10.9090}{51.1091}{expansions.}
\wordat{198.574}{256.442}{zpl-Regular-lf-t1}{10.9090}{36.1964}{Restrict}
\wordat{237.498}{256.442}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{255.520}{256.442}{zpl-Regular-lf-t1}{10.9090}{23.8691}{sieve}
\wordat{282.116}{256.442}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\wordat{294.247}{256.442}{zpl-Regular-lf-t1}{10.9090}{5.4546}{a}
\wordat{302.429}{256.442}{zpl-Regular-lf-t1}{10.9090}{24.9055}{finite}
\wordat{330.062}{256.442}{zpl-Regular-lf-t1}{10.9090}{13.4073}{set}
\glyphat{346.196}{256.442}{pxsys}{10.9091}{80} 
\wordat{358.022}{256.442}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{370.338}{256.442}{zpl-Regular-lf-t1}{10.9090}{36.2509}{primes.}
\wordat{410.527}{256.442}{zpl-Regular-lf-t1}{10.9090}{10.0255}{In}
\wordat{423.280}{256.442}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{441.302}{256.442}{zpl-Regular-lf-t1}{10.9090}{49.3200}{expansion}
\wordat{493.349}{256.442}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{250.969}{230.174}{txexs}{11.4873}{214} 
\glyphat{250.950}{204.975}{NewPXMI}{7.9701}{63} 
\glyphat{255.334}{204.975}{pxsys}{7.9701}{50} 
\glyphat{260.147}{204.975}{pxsys}{7.9701}{80} 
\glyphat{268.612}{224.818}{txexs}{11.4873}{169} 
\glyphat{268.612}{217.923}{txexs}{11.4873}{173} 
\glyphat{268.612}{201.331}{txexs}{11.4873}{171} 
}
\layer{
\wordat{273.783}{218.414}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{281.659}{218.414}{pxsys}{10.9091}{0} 
\glyphat{293.740}{230.174}{txexs}{11.4873}{213} 
\glyphat{291.544}{204.975}{NewPXMI}{7.9701}{24} 
\glyphat{297.338}{204.975}{pxsys}{7.9701}{50} 
\glyphat{302.152}{204.975}{pxsys}{7.9701}{67} 
\glyphat{307.451}{203.780}{NewPXMI}{6.0772}{63} 
\wordat{313.110}{218.414}{zpl-Bold-lf-t1}{10.9090}{5.4546}{1}
\glyphat{318.724}{216.778}{NewPXMI}{7.9701}{24} 
\glyphat{325.016}{218.414}{pxsys}{10.9091}{185} 
\glyphat{329.009}{218.414}{NewPXMI}{10.9091}{61} 
\glyphat{335.620}{218.414}{pxsys}{10.9091}{186} 
\glyphat{339.394}{224.818}{txexs}{11.4873}{170} 
\glyphat{339.394}{217.923}{txexs}{11.4873}{174} 
\glyphat{339.394}{201.331}{txexs}{11.4873}{172} 
\wordat{79.370}{181.000}{zpl-Regular-lf-t1}{10.9090}{21.9821}{each}
\wordat{104.082}{181.000}{zpl-Regular-lf-t1}{10.9090}{42.3416}{selection}
\wordat{149.165}{181.000}{zpl-Regular-lf-t1}{10.9090}{9.6370}{of}
\wordat{161.532}{181.000}{zpl-Regular-lf-t1}{10.9090}{35.4784}{classes,}
\wordat{199.751}{181.000}{zpl-Regular-lf-t1}{10.9090}{9.0560}{at}
\wordat{211.537}{181.000}{zpl-Regular-lf-t1}{10.9090}{23.7253}{most}
\wordat{238.003}{181.000}{zpl-Regular-lf-t1}{10.9090}{17.6186}{one}
\wordat{258.351}{181.000}{zpl-Regular-lf-t1}{10.9090}{16.1714}{per}
\wordat{277.253}{181.000}{zpl-Regular-lf-t1}{10.9090}{31.7836}{prime,}
\wordat{311.777}{181.000}{zpl-Regular-lf-t1}{10.9090}{24.9423}{gives}
\wordat{339.461}{181.000}{zpl-Regular-lf-t1}{10.9090}{11.8298}{by}
\wordat{354.020}{181.000}{zpl-Regular-lf-t1}{10.9090}{15.3710}{the}
\wordat{372.132}{181.000}{zpl-Regular-lf-t1}{10.9090}{38.8771}{Chinese}
\wordat{413.739}{181.000}{zpl-Regular-lf-t1}{10.9090}{50.5972}{remainder}
\wordat{467.066}{181.000}{zpl-Regular-lf-t1}{10.9090}{40.6203}{theorem}
\wordat{510.428}{181.000}{zpl-Regular-lf-t1}{10.9090}{5.4818}{a}
\wordat{79.370}{166.909}{zpl-Regular-lf-t1}{10.9090}{28.0423}{single}
\wordat{109.828}{166.909}{zpl-Regular-lf-t1}{10.9090}{22.2692}{class}
\wordat{134.514}{166.909}{zpl-Regular-lf-t1}{10.9090}{37.2044}{modulo}
\wordat{174.134}{166.909}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{191.539}{166.909}{zpl-Regular-lf-t1}{10.9090}{37.6962}{product}
\glyphat{232.304}{166.909}{NewPXMI}{10.9091}{17} 
\wordat{240.719}{166.909}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{252.532}{166.909}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{269.937}{166.909}{zpl-Regular-lf-t1}{10.9090}{37.7710}{selected}
\wordat{310.124}{166.909}{zpl-Regular-lf-t1}{10.9090}{37.1510}{moduli.}
\wordat{351.113}{166.909}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{371.426}{166.909}{zpl-Regular-lf-t1}{10.9090}{29.9773}{empty}
\wordat{403.820}{166.909}{zpl-Regular-lf-t1}{10.9090}{41.2883}{selection}
\wordat{447.524}{166.909}{zpl-Regular-lf-t1}{10.9090}{16.1005}{has}
\glyphat{466.689}{166.909}{NewPXMI}{10.9091}{17} 
\glyphat{475.722}{166.909}{pxmiaX}{10.9091}{61} 
\wordat{486.053}{166.909}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{491.502}{166.909}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{498.013}{166.909}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{79.370}{152.818}{zpl-Regular-lf-t1}{10.9090}{24.8384}{same}
\wordat{106.936}{152.818}{zpl-Regular-lf-t1}{10.9090}{41.9624}{selection}
\wordat{151.636}{152.818}{zpl-Regular-lf-t1}{10.9090}{53.9905}{contributes}
\glyphat{208.355}{152.818}{pxsys}{10.9091}{185} 
\glyphat{212.130}{152.818}{pxsys}{10.9091}{0} 
\wordat{219.428}{152.818}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{224.882}{152.818}{pxsys}{10.9091}{186} 
\glyphat{228.895}{156.778}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{234.841}{156.778}{pxsys}{7.9701}{185} 
\glyphat{238.077}{156.778}{NewPXMI}{7.9701}{17} 
\glyphat{242.460}{156.778}{pxsys}{7.9701}{186} 
\glyphat{245.716}{152.818}{pxsys}{10.9091}{157} 
\glyphat{251.651}{152.818}{NewPXMI}{10.9091}{17} 
\wordat{260.382}{152.818}{zpl-Regular-lf-t1}{10.9090}{9.3661}{to}
\wordat{272.475}{152.818}{zpl-Regular-lf-t1}{10.9090}{15.2334}{the}
\wordat{290.447}{152.818}{zpl-Regular-lf-t1}{10.9090}{49.1228}{expansion}
\wordat{342.297}{152.818}{zpl-Regular-lf-t1}{10.9090}{9.5508}{of}
\wordat{354.575}{152.818}{zpl-Regular-lf-t1}{10.9090}{15.2334}{the}
\wordat{372.546}{152.818}{zpl-Regular-lf-t1}{10.9090}{35.5192}{density}
\wordat{410.793}{152.818}{zpl-Regular-lf-t1}{10.9090}{41.0280}{product.}
\wordat{455.776}{152.818}{zpl-Regular-lf-t1}{10.9090}{18.1888}{The}
\wordat{476.692}{152.818}{zpl-Regular-lf-t1}{10.9090}{39.2135}{possible}
\wordat{79.370}{138.727}{zpl-Regular-lf-t1}{10.9090}{35.1818}{moduli}
\wordat{117.279}{138.727}{zpl-Regular-lf-t1}{10.9090}{11.5746}{lie}
\wordat{131.581}{138.727}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\glyphat{201.283}{124.636}{pxsys}{10.9091}{77} 
\glyphat{217.374}{124.636}{pxmiaX}{10.9091}{61} 
\glyphat{227.705}{124.636}{pxsys}{10.9091}{102} 
\glyphat{233.618}{124.636}{NewPXMI}{10.9091}{17} 
\glyphat{242.639}{124.636}{pxsys}{10.9091}{21} 
\wordat{253.625}{124.636}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{262.112}{124.636}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{267.981}{124.636}{NewPXMI}{10.9091}{69} 
\glyphat{273.998}{122.999}{NewPXMI}{7.9701}{63} 
\glyphat{278.879}{124.636}{pxsys}{10.9091}{185} 
\glyphat{283.308}{124.636}{NewPXMI}{10.9091}{17} 
\glyphat{289.308}{124.636}{pxsys}{10.9091}{186} 
\glyphat{296.115}{124.636}{pxmiaX}{10.9091}{60} 
\wordat{306.446}{124.636}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{314.628}{124.636}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{331.090}{124.636}{zpl-Regular-lf-t1}{10.9090}{26.6073}{every}
\glyphat{360.752}{124.636}{NewPXMI}{10.9091}{63} 
\glyphat{369.773}{124.636}{pxmiaX}{10.9091}{56} 
\glyphat{379.068}{124.636}{NewPXMI}{10.9091}{40} 
\glyphat{385.461}{124.636}{pxsys}{10.9091}{103} 
\glyphat{391.046}{124.636}{NewPXMI}{10.9091}{150} 
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(311.041,673.742){\rule{7.320bp}{0.644bp}}
\put(305.988,657.997){\rule{7.320bp}{0.644bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(196.233,747.488){\hyperlink{sheet2}{\linkarea{\rule{8.585bp}{13.044bp}}}}
\put(155.752,473.630){\hyperlink{sheet2}{\linkarea{\rule{8.658bp}{12.896bp}}}}
\put(331.249,474.246){\hyperlink{sheet7}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(177.291,310.927){\hyperlink{sheet15}{\linkarea{\rule{15.356bp}{13.839bp}}}}
}}
\finishsheet
\startsheet{16}
\layer{
\wordat{78.922}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{16}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.648}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.370}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{101.547}{751.561}{zpl-Regular-lf-t1}{10.9090}{25.3146}{there}
\wordat{130.199}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.2889}{are}
\wordat{148.815}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{161.345}{751.561}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{188.977}{751.561}{NewPXMI}{10.9091}{25} 
\glyphat{198.249}{755.521}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{204.195}{755.521}{pxsys}{7.9701}{185} 
\glyphat{207.431}{755.521}{NewPXMI}{7.9701}{17} 
\glyphat{211.814}{755.521}{pxsys}{7.9701}{186} 
\wordat{218.403}{751.561}{zpl-Regular-lf-t1}{10.9090}{47.6915}{selections}
\wordat{269.433}{751.561}{zpl-Regular-lf-t1}{10.9090}{22.7776}{with}
\wordat{295.548}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{304.439}{751.561}{zpl-Regular-lf-t1}{10.9090}{27.0838}{given}
\glyphat{335.512}{751.561}{NewPXMI}{10.9091}{17} 
\wordat{341.512}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{350.047}{751.561}{zpl-Regular-lf-t1}{10.9090}{14.9550}{Fix}
\wordat{368.331}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{377.887}{751.561}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{389.189}{751.561}{NewPXMI_gnu}{10.9091}{19} 
\glyphat{399.313}{751.561}{NewPXMI_gnu}{10.9091}{53} 
\wordat{410.724}{751.561}{zpl-Regular-lf-t1}{10.9090}{19.1564}{min}
\glyphat{429.880}{751.561}{pxsys}{10.9091}{185} 
\glyphat{433.982}{751.561}{NewPXMI_gnu}{10.9091}{17} 
\glyphat{439.807}{751.561}{NewPXMI}{10.9091}{150} 
\wordat{444.564}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{450.018}{751.561}{pxsys}{10.9091}{157} 
\wordat{455.298}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{460.753}{751.561}{pxsys}{10.9091}{186} 
\wordat{467.863}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{490.040}{751.561}{zpl-Regular-lf-t1}{10.9090}{25.8709}{write}
\glyphat{79.697}{737.470}{NewPXMI_gnu}{10.9091}{30} 
\glyphat{89.090}{737.470}{pxmiaX}{10.9091}{61} 
\wordat{99.421}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{104.875}{737.470}{pxsys}{10.9091}{157} 
\wordat{110.155}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{118.032}{737.470}{pxsys}{10.9091}{184} 
\glyphat{127.642}{737.470}{NewPXMI_gnu}{10.9091}{19} 
\wordat{133.664}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{140.330}{737.470}{zpl-Regular-lf-t1}{10.9090}{24.6109}{Then}
\glyphat{153.944}{705.355}{NewPXMI}{10.9091}{42} 
\glyphat{162.779}{703.719}{NewPXMI_gnu}{7.9701}{30} 
\glyphat{170.954}{705.355}{pxmiaX}{10.9091}{61} 
\glyphat{183.293}{717.115}{txexs}{11.4873}{213} 
\glyphat{181.761}{691.549}{NewPXMI}{7.9701}{17} 
\glyphat{186.145}{691.549}{pxsys}{7.9701}{50} 
\glyphat{190.959}{691.549}{pxsys}{7.9701}{77} 
\glyphat{203.731}{712.740}{NewPXMI}{10.9091}{25} 
\glyphat{213.002}{716.700}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{218.948}{716.700}{pxsys}{7.9701}{185} 
\glyphat{222.184}{716.700}{NewPXMI}{7.9701}{17} 
\glyphat{226.567}{716.700}{pxsys}{7.9701}{186} 
\glyphat{211.303}{697.871}{NewPXMI}{10.9091}{17} 
\glyphat{217.542}{701.024}{NewPXMI_gnu}{7.9701}{30} 
\glyphat{170.954}{667.439}{pxmiaX}{10.9091}{61} 
\glyphat{181.283}{679.199}{txexs}{11.4873}{214} 
\glyphat{182.372}{654.088}{NewPXMI}{7.9701}{63} 
\glyphat{186.756}{654.088}{pxmiaX}{7.9701}{56} 
\glyphat{191.330}{654.088}{NewPXMI}{7.9701}{40} 
\glyphat{199.587}{683.653}{txexs}{11.4873}{18} 
\wordat{204.057}{667.439}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{211.933}{667.439}{pxsys}{10.9091}{184} 
\glyphat{225.255}{675.708}{NewPXMI}{10.9091}{25} 
\glyphat{234.615}{675.708}{NewPXMI}{10.9091}{63} 
\glyphat{240.615}{679.668}{pxsys}{7.9701}{0} 
\wordat{245.947}{679.668}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{250.171}{679.668}{NewPXMI_gnu}{7.9701}{30} 
\wordat{222.854}{659.955}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{230.730}{659.955}{pxsys}{10.9091}{0} 
\glyphat{240.778}{659.955}{NewPXMI}{10.9091}{63} 
\glyphat{246.782}{663.108}{pxsys}{7.9701}{0} 
\glyphat{252.353}{663.108}{NewPXMI_gnu}{7.9701}{30} 
\glyphat{258.923}{683.653}{txexs}{11.4873}{19} 
\glyphat{265.901}{679.199}{txexs}{11.4873}{214} 
\glyphat{266.830}{654.088}{NewPXMI}{7.9701}{63} 
\glyphat{271.214}{654.088}{pxsys}{7.9701}{50} 
\glyphat{276.107}{654.088}{NewPXMI}{7.9701}{40} 
\glyphat{284.205}{683.653}{txexs}{11.4873}{18} 
\wordat{288.675}{667.439}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{296.551}{667.439}{pxsys}{10.9091}{184} 
\glyphat{311.865}{675.708}{NewPXMI}{10.9091}{25} 
\glyphat{321.225}{675.708}{NewPXMI}{10.9091}{63} 
\glyphat{327.225}{679.668}{pxsys}{7.9701}{0} 
\glyphat{332.796}{679.668}{NewPXMI_gnu}{7.9701}{30} 
\wordat{307.472}{659.955}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{315.348}{659.955}{pxsys}{10.9091}{0} 
\glyphat{325.396}{659.955}{NewPXMI}{10.9091}{63} 
\glyphat{331.400}{663.108}{pxsys}{7.9701}{0} 
\glyphat{336.971}{663.108}{NewPXMI_gnu}{7.9701}{30} 
\glyphat{343.541}{683.653}{txexs}{11.4873}{19} 
\glyphat{351.731}{667.439}{pxsys}{10.9091}{28} 
\glyphat{362.592}{665.803}{NewPXMI}{7.9701}{25} 
\glyphat{369.430}{665.803}{NewPXMI}{7.9701}{150} 
}
\layer{
\glyphat{371.503}{665.803}{NewPXMI_gnu}{7.9701}{19} 
\glyphat{379.649}{667.439}{NewPXMI}{10.9091}{24} 
\glyphat{387.580}{673.166}{pxsys}{7.9701}{106} 
\glyphat{389.971}{673.166}{NewPXMI}{7.9701}{40} 
\glyphat{394.642}{673.166}{pxsys}{7.9701}{106} 
\glyphat{387.303}{663.319}{NewPXMI}{7.9701}{25} 
\glyphat{394.141}{663.319}{NewPXMI}{7.9701}{150} 
\glyphat{396.214}{663.319}{NewPXMI_gnu}{7.9701}{19} 
\glyphat{404.141}{667.439}{pxmiaX}{10.9091}{61} 
\glyphat{414.690}{667.439}{NewPXMI}{10.9091}{29} 
\glyphat{424.090}{671.944}{NewPXMI}{7.9701}{62} 
\glyphat{428.027}{671.944}{pxsys}{7.9701}{185} 
\wordat{430.785}{671.944}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{434.770}{671.944}{pxsys}{7.9701}{186} 
\glyphat{438.201}{667.439}{NewPXMI}{10.9091}{149} 
\wordat{496.096}{667.439}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(6.2)}
\wordat{79.370}{630.767}{zpl-Regular-lf-t1}{10.9090}{34.4835}{Indeed}
\wordat{116.907}{630.767}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{122.689}{630.767}{NewPXMI_gnu}{10.9091}{30} 
\glyphat{132.758}{630.767}{NewPXMI_gnu}{10.9091}{55} 
\wordat{143.787}{630.767}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{152.293}{630.767}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{174.185}{630.767}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{177.818}{630.767}{zpl-Regular-lf-t1}{10.9090}{13.6364}{6.1}
\wordat{191.454}{630.767}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{198.141}{630.767}{zpl-Regular-lf-t1}{10.9090}{35.4627}{applies}
\wordat{236.653}{630.767}{zpl-Regular-lf-t1}{10.9090}{9.6028}{to}
\wordat{249.304}{630.767}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{267.954}{630.767}{zpl-Regular-lf-t1}{10.9090}{34.3388}{second}
\wordat{305.352}{630.767}{zpl-Regular-lf-t1}{10.9090}{42.0166}{product.}
\wordat{352.287}{630.767}{zpl-Regular-lf-t1}{10.9090}{24.3131}{Here}
\wordat{379.649}{630.767}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\glyphat{398.628}{630.767}{NewPXMI}{10.9091}{62} 
\glyphat{404.017}{630.767}{pxsys}{10.9091}{185} 
\wordat{407.792}{630.767}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{413.246}{630.767}{pxsys}{10.9091}{186} 
\wordat{420.075}{630.767}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{431.080}{630.767}{zpl-Regular-lf-t1}{10.9090}{40.3809}{uniform}
\wordat{474.510}{630.767}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{491.579}{630.767}{zpl-Regular-lf-t1}{10.9090}{24.3242}{fixed}
\glyphat{79.588}{616.676}{NewPXMI}{10.9091}{25} 
\glyphat{88.948}{616.676}{NewPXMI}{10.9091}{150} 
\glyphat{93.933}{616.676}{NewPXMI}{10.9091}{22} 
\glyphat{102.246}{616.676}{NewPXMI}{10.9091}{150} 
\glyphat{106.893}{616.676}{NewPXMI_gnu}{10.9091}{19} 
\wordat{112.915}{616.676}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{602.584}{zpl-Regular-lf-t1}{10.9090}{31.4457}{Retain}
\wordat{127.505}{602.584}{zpl-Regular-lf-t1}{10.9090}{21.6982}{only}
\glyphat{153.523}{602.584}{NewPXMI}{10.9091}{17} 
\glyphat{163.854}{602.584}{pxsys}{10.9091}{20} 
\glyphat{176.356}{602.584}{NewPXMI}{10.9091}{29} 
\wordat{189.184}{602.584}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{202.559}{602.584}{zpl-Regular-lf-t1}{10.9090}{22.3324}{both}
\wordat{228.563}{602.584}{zpl-Regular-lf-t1}{10.9090}{57.8062}{expansions.}
\wordat{293.113}{602.584}{zpl-Regular-lf-t1}{10.9090}{23.7790}{Each}
\wordat{320.553}{602.584}{zpl-Regular-lf-t1}{10.9090}{40.7592}{retained}
\wordat{364.984}{602.584}{zpl-Regular-lf-t1}{10.9090}{23.1781}{class}
\wordat{391.823}{602.584}{zpl-Regular-lf-t1}{10.9090}{41.1153}{contains}
\glyphat{436.818}{602.584}{NewPXMI}{10.9091}{29} 
\glyphat{445.982}{602.584}{pxsys}{10.9091}{157} 
\glyphat{451.916}{602.584}{NewPXMI}{10.9091}{17} 
\glyphat{460.862}{602.584}{pxsys}{10.9091}{184} 
\glyphat{471.323}{602.584}{NewPXMI}{10.9091}{36} 
\glyphat{480.465}{602.584}{pxsys}{10.9091}{185} 
\wordat{484.240}{602.584}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{492.640}{602.584}{pxsys}{10.9091}{184} 
\glyphat{503.102}{602.584}{NewPXMI}{10.9091}{25} 
\glyphat{512.134}{602.584}{pxsys}{10.9091}{186} 
\wordat{79.370}{588.493}{zpl-Regular-lf-t1}{10.9090}{51.4230}{admissible}
\wordat{133.534}{588.493}{zpl-Regular-lf-t1}{10.9090}{33.8090}{indices}
\wordat{170.083}{588.493}{zpl-Regular-lf-t1}{10.9090}{30.0067}{before}
\wordat{202.820}{588.493}{zpl-Regular-lf-t1}{10.9090}{37.1346}{sieving,}
\wordat{242.695}{588.493}{zpl-Regular-lf-t1}{10.9090}{41.8794}{allowing}
\wordat{287.304}{588.493}{zpl-Regular-lf-t1}{10.9090}{13.6384}{for}
\wordat{303.684}{588.493}{zpl-Regular-lf-t1}{10.9090}{15.1875}{the}
\wordat{321.601}{588.493}{zpl-Regular-lf-t1}{10.9090}{39.0412}{removal}
\wordat{363.372}{588.493}{zpl-Regular-lf-t1}{10.9090}{9.5220}{of}
\wordat{375.635}{588.493}{zpl-Regular-lf-t1}{10.9090}{8.9478}{at}
\wordat{387.312}{588.493}{zpl-Regular-lf-t1}{10.9090}{23.4420}{most}
\glyphat{413.710}{588.493}{NewPXMI}{10.9091}{25} 
\wordat{425.478}{588.493}{zpl-Regular-lf-t1}{10.9090}{33.8198}{indices}
\wordat{462.038}{588.493}{zpl-Regular-lf-t1}{10.9090}{22.1855}{with}
\wordat{486.954}{588.493}{zpl-Regular-lf-t1}{10.9090}{5.4164}{a}
\wordat{495.111}{588.493}{zpl-Regular-lf-t1}{10.9090}{20.7989}{zero}
\wordat{79.065}{574.402}{zpl-Regular-lf-t1}{10.9090}{28.9964}{value.}
\wordat{112.000}{574.402}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{132.989}{574.402}{zpl-Regular-lf-t1}{10.9090}{18.8182}{cost}
\wordat{154.534}{574.402}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{166.851}{574.402}{zpl-Regular-lf-t1}{10.9090}{25.1455}{these}
\wordat{194.723}{574.402}{zpl-Regular-lf-t1}{10.9090}{28.7346}{errors}
\wordat{226.185}{574.402}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{247.382}{574.402}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{259.698}{574.402}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{277.720}{574.402}{zpl-Regular-lf-t1}{10.9090}{47.4655}{discarded}
\wordat{327.913}{574.402}{zpl-Regular-lf-t1}{10.9090}{35.6619}{density}
\wordat{366.302}{574.402}{zpl-Regular-lf-t1}{10.9090}{27.4582}{terms}
\wordat{396.487}{574.402}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{407.014}{574.402}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{418.753}{574.402}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\glyphat{182.936}{542.271}{pxsys}{10.9091}{185} 
}
\layer{
\wordat{186.711}{542.271}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{194.587}{542.271}{pxsys}{10.9091}{184} 
\glyphat{204.525}{542.271}{NewPXMI}{10.9091}{25} 
\glyphat{213.558}{542.271}{pxsys}{10.9091}{186} 
\glyphat{217.529}{554.031}{txexs}{11.4873}{213} 
\glyphat{215.997}{528.465}{NewPXMI}{7.9701}{17} 
\glyphat{220.381}{528.465}{pxsys}{7.9701}{50} 
\glyphat{225.195}{528.465}{pxsys}{7.9701}{77} 
\glyphat{216.842}{521.013}{NewPXMI}{7.9701}{17} 
\glyphat{221.226}{521.013}{pxsys}{7.9701}{20} 
\glyphat{227.195}{521.013}{NewPXMI}{7.9701}{29} 
\glyphat{236.771}{542.271}{NewPXMI}{10.9091}{25} 
\glyphat{246.043}{546.777}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{251.989}{546.777}{pxsys}{7.9701}{185} 
\glyphat{255.225}{546.777}{NewPXMI}{7.9701}{17} 
\glyphat{259.608}{546.777}{pxsys}{7.9701}{186} 
\glyphat{265.288}{542.271}{pxsys}{10.9091}{184} 
\glyphat{275.226}{542.271}{NewPXMI}{10.9091}{29} 
\glyphat{284.584}{554.031}{txexs}{11.4873}{213} 
\glyphat{283.052}{528.465}{NewPXMI}{7.9701}{17} 
\glyphat{287.436}{528.465}{pxsys}{7.9701}{50} 
\glyphat{292.249}{528.465}{pxsys}{7.9701}{77} 
\glyphat{283.965}{521.013}{NewPXMI}{7.9701}{17} 
\glyphat{288.516}{521.013}{NewPXMI_gnu}{7.9701}{55} 
\glyphat{294.183}{521.013}{NewPXMI}{7.9701}{29} 
\glyphat{305.022}{549.657}{NewPXMI}{10.9091}{25} 
\glyphat{314.294}{553.617}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{320.240}{553.617}{pxsys}{7.9701}{185} 
\glyphat{323.476}{553.617}{NewPXMI}{7.9701}{17} 
\glyphat{327.859}{553.617}{pxsys}{7.9701}{186} 
\glyphat{315.287}{534.788}{NewPXMI}{10.9091}{17} 
\glyphat{335.341}{542.271}{pxsys}{10.9091}{20} 
\glyphat{346.326}{542.271}{pxsys}{10.9091}{185} 
\wordat{350.101}{542.271}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{357.977}{542.271}{pxsys}{10.9091}{184} 
\glyphat{367.916}{542.271}{NewPXMI}{10.9091}{25} 
\glyphat{376.948}{542.271}{pxsys}{10.9091}{186} 
\glyphat{380.941}{542.271}{NewPXMI}{10.9091}{29} 
\glyphat{390.346}{546.777}{NewPXMI_gnu}{7.9701}{30} 
\glyphat{395.272}{542.271}{NewPXMI}{10.9091}{42} 
\glyphat{404.107}{540.635}{NewPXMI_gnu}{7.9701}{30} 
\glyphat{409.427}{542.271}{NewPXMI}{10.9091}{149} 
\wordat{78.705}{496.804}{zpl-Italic-lf-t1}{10.9090}{16.5109}{The}
\wordat{97.935}{496.804}{zpl-Italic-lf-t1}{10.9090}{41.4534}{discarded}
\wordat{142.107}{496.804}{zpl-Italic-lf-t1}{10.9090}{30.4131}{sample}
\wordat{175.228}{496.804}{zpl-Italic-lf-t1}{10.9090}{27.6062}{terms.}
\wordat{208.294}{496.804}{zpl-Regular-lf-t1}{10.9090}{11.7117}{At}
\wordat{222.724}{496.804}{zpl-Regular-lf-t1}{10.9090}{5.5036}{a}
\wordat{230.947}{496.804}{zpl-Regular-lf-t1}{10.9090}{24.0619}{fixed}
\wordat{257.727}{496.804}{zpl-Regular-lf-t1}{10.9090}{27.2871}{index}
\wordat{287.722}{496.804}{zpl-Regular-lf-t1}{10.9090}{22.5429}{with}
\wordat{312.984}{496.804}{zpl-Regular-lf-t1}{10.9090}{39.9565}{nonzero}
\wordat{355.648}{496.804}{zpl-Regular-lf-t1}{10.9090}{33.9355}{values,}
\wordat{392.303}{496.804}{zpl-Regular-lf-t1}{10.9090}{15.4212}{the}
\wordat{410.443}{496.804}{zpl-Regular-lf-t1}{10.9090}{32.8677}{classes}
\wordat{446.029}{496.804}{zpl-Regular-lf-t1}{10.9090}{51.7343}{containing}
\wordat{500.471}{496.804}{zpl-Regular-lf-t1}{10.9090}{15.4322}{the}
\wordat{79.370}{482.713}{zpl-Regular-lf-t1}{10.9090}{27.5845}{index}
\wordat{110.493}{482.713}{zpl-Regular-lf-t1}{10.9090}{26.1714}{come}
\wordat{140.203}{482.713}{zpl-Regular-lf-t1}{10.9090}{24.0016}{from}
\wordat{167.732}{482.713}{zpl-Regular-lf-t1}{10.9090}{36.5086}{distinct}
\wordat{207.779}{482.713}{zpl-Regular-lf-t1}{10.9090}{36.9760}{primes.}
\wordat{251.120}{482.713}{zpl-Regular-lf-t1}{10.9090}{7.4553}{If}
\wordat{262.102}{482.713}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{281.241}{482.713}{zpl-Regular-lf-t1}{10.9090}{39.2348}{product}
\wordat{324.014}{482.713}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{337.334}{482.713}{zpl-Regular-lf-t1}{10.9090}{23.2226}{their}
\wordat{364.095}{482.713}{zpl-Regular-lf-t1}{10.9090}{35.8855}{moduli}
\wordat{403.519}{482.713}{zpl-Regular-lf-t1}{10.9090}{37.9106}{exceeds}
\glyphat{445.188}{482.713}{NewPXMI}{10.9091}{29} 
\wordat{454.352}{482.713}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{460.873}{482.713}{zpl-Regular-lf-t1}{10.9090}{33.6155}{choose}
\wordat{498.027}{482.713}{zpl-Regular-lf-t1}{10.9090}{17.8816}{one}
\wordat{79.370}{468.622}{zpl-Regular-lf-t1}{10.9090}{22.5979}{such}
\wordat{104.709}{468.622}{zpl-Regular-lf-t1}{10.9090}{22.9282}{class}
\wordat{130.378}{468.622}{zpl-Regular-lf-t1}{10.9090}{9.6754}{of}
\wordat{142.783}{468.622}{zpl-Regular-lf-t1}{10.9090}{43.5999}{modulus}
\glyphat{189.454}{468.622}{NewPXMI}{10.9091}{63} 
\glyphat{195.215}{472.582}{NewPXMI}{7.9701}{18} 
\wordat{202.270}{468.622}{zpl-Regular-lf-t1}{10.9090}{18.6353}{and}
\wordat{223.646}{468.622}{zpl-Regular-lf-t1}{10.9090}{19.6700}{pair}
\wordat{246.057}{468.622}{zpl-Regular-lf-t1}{10.9090}{22.0696}{each}
\wordat{270.856}{468.622}{zpl-Regular-lf-t1}{10.9090}{42.5102}{selection}
\wordat{316.107}{468.622}{zpl-Regular-lf-t1}{10.9090}{41.8387}{omitting}
\wordat{360.687}{468.622}{zpl-Regular-lf-t1}{10.9090}{6.7915}{it}
\wordat{370.219}{468.622}{zpl-Regular-lf-t1}{10.9090}{22.5429}{with}
\wordat{395.503}{468.622}{zpl-Regular-lf-t1}{10.9090}{15.4212}{the}
\wordat{413.665}{468.622}{zpl-Regular-lf-t1}{10.9090}{42.5102}{selection}
\wordat{458.916}{468.622}{zpl-Regular-lf-t1}{10.9090}{42.7964}{obtained}
\wordat{504.453}{468.622}{zpl-Regular-lf-t1}{10.9090}{11.8769}{by}
\wordat{79.370}{454.530}{zpl-Regular-lf-t1}{10.9090}{45.7419}{adjoining}
\wordat{127.839}{454.530}{zpl-Regular-lf-t1}{10.9090}{9.4582}{it.}
\wordat{141.236}{454.530}{zpl-Regular-lf-t1}{10.9090}{8.4873}{A}
\wordat{152.450}{454.530}{zpl-Regular-lf-t1}{10.9090}{19.4946}{pair}
\wordat{174.672}{454.530}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\wordat{202.217}{454.530}{zpl-Regular-lf-t1}{10.9090}{12.3055}{no}
\wordat{217.250}{454.530}{zpl-Regular-lf-t1}{10.9090}{50.2364}{truncation}
\wordat{270.214}{454.530}{zpl-Regular-lf-t1}{10.9090}{24.1091}{error}
\wordat{297.050}{454.530}{zpl-Regular-lf-t1}{10.9090}{30.5782}{unless}
\wordat{330.356}{454.530}{zpl-Regular-lf-t1}{10.9090}{11.3564}{its}
}
\layer{
\wordat{344.439}{454.530}{zpl-Regular-lf-t1}{10.9090}{35.5964}{smaller}
\wordat{382.763}{454.530}{zpl-Regular-lf-t1}{10.9090}{43.2109}{modulus}
\glyphat{429.356}{454.530}{NewPXMI}{10.9091}{17} 
\wordat{438.083}{454.530}{zpl-Regular-lf-t1}{10.9090}{37.8873}{satisfies}
\glyphat{240.916}{429.776}{NewPXMI}{10.9091}{17} 
\glyphat{249.949}{429.776}{pxsys}{10.9091}{20} 
\glyphat{261.152}{429.776}{NewPXMI}{10.9091}{29} 
\glyphat{273.567}{429.776}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{284.792}{429.776}{NewPXMI}{10.9091}{17} 
\glyphat{291.120}{429.776}{NewPXMI}{10.9091}{63} 
\glyphat{296.881}{434.281}{NewPXMI}{7.9701}{18} 
\glyphat{301.525}{429.776}{NewPXMI}{10.9091}{150} 
\glyphat{328.438}{429.776}{NewPXMI}{10.9091}{63} 
\put(337.465,429.776){\scalebox{0.9998}{$\nmid$}}
\glyphat{345.931}{429.776}{NewPXMI}{10.9091}{17} 
\glyphat{352.105}{429.776}{NewPXMI}{10.9091}{149} 
\wordat{496.095}{429.776}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(6.3)}
\wordat{79.370}{405.021}{zpl-Regular-lf-t1}{10.9090}{7.2287}{If}
\wordat{89.318}{405.021}{zpl-Regular-lf-t1}{10.9090}{15.1263}{the}
\wordat{107.174}{405.021}{zpl-Regular-lf-t1}{10.9090}{38.0316}{product}
\wordat{147.935}{405.021}{zpl-Regular-lf-t1}{10.9090}{7.7142}{is}
\wordat{158.368}{405.021}{zpl-Regular-lf-t1}{10.9090}{8.9118}{at}
\wordat{169.998}{405.021}{zpl-Regular-lf-t1}{10.9090}{23.3476}{most}
\glyphat{196.283}{405.021}{NewPXMI}{10.9091}{29} 
\wordat{205.446}{405.021}{zpl-Regular-lf-t1}{10.9090}{2.6973}{,}
\wordat{210.862}{405.021}{zpl-Regular-lf-t1}{10.9090}{24.5560}{there}
\wordat{238.148}{405.021}{zpl-Regular-lf-t1}{10.9090}{7.7142}{is}
\wordat{248.581}{405.021}{zpl-Regular-lf-t1}{10.9090}{12.1701}{no}
\wordat{263.470}{405.021}{zpl-Regular-lf-t1}{10.9090}{25.8830}{error.}
\wordat{293.291}{405.021}{zpl-Regular-lf-t1}{10.9090}{65.9430}{Consequently}
\wordat{361.953}{405.021}{zpl-Regular-lf-t1}{10.9090}{15.1263}{the}
\wordat{379.798}{405.021}{zpl-Regular-lf-t1}{10.9090}{40.1570}{absolute}
\wordat{422.674}{405.021}{zpl-Regular-lf-t1}{10.9090}{23.8439}{error}
\wordat{449.247}{405.021}{zpl-Regular-lf-t1}{10.9090}{8.9118}{at}
\wordat{460.878}{405.021}{zpl-Regular-lf-t1}{10.9090}{15.1263}{the}
\wordat{478.723}{405.021}{zpl-Regular-lf-t1}{10.9090}{26.7462}{index}
\wordat{508.188}{405.021}{zpl-Regular-lf-t1}{10.9090}{7.7142}{is}
\wordat{79.370}{390.930}{zpl-Regular-lf-t1}{10.9090}{43.4728}{bounded}
\wordat{125.570}{390.930}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\wordat{140.068}{390.930}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{158.090}{390.930}{zpl-Regular-lf-t1}{10.9090}{38.1273}{number}
\wordat{198.945}{390.930}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{211.261}{390.930}{zpl-Regular-lf-t1}{10.9090}{24.1200}{pairs}
\wordat{238.108}{390.930}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{250.359}{390.930}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{253.992}{390.930}{zpl-Regular-lf-t1}{10.9090}{13.6364}{6.3}
\wordat{267.628}{390.930}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{273.988}{390.930}{zpl-Regular-lf-t1}{10.9090}{42.3600}{summed}
\wordat{319.076}{390.930}{zpl-Regular-lf-t1}{10.9090}{20.9454}{over}
\wordat{342.748}{390.930}{zpl-Regular-lf-t1}{10.9090}{11.8037}{all}
\wordat{357.279}{390.930}{zpl-Regular-lf-t1}{10.9090}{35.0182}{choices}
\wordat{395.025}{390.930}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{407.341}{390.930}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{425.363}{390.930}{zpl-Regular-lf-t1}{10.9090}{30.6764}{added}
\wordat{458.767}{390.930}{zpl-Regular-lf-t1}{10.9090}{25.4509}{class.}
\wordat{92.387}{376.839}{zpl-Regular-lf-t1}{10.9090}{14.3579}{Fix}
\wordat{109.460}{376.839}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{117.532}{376.839}{zpl-Regular-lf-t1}{10.9090}{39.1608}{retained}
\wordat{159.408}{376.839}{zpl-Regular-lf-t1}{10.9090}{41.2883}{selection}
\wordat{203.423}{376.839}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{215.546}{376.839}{zpl-Regular-lf-t1}{10.9090}{42.3467}{modulus}
\glyphat{261.264}{376.839}{NewPXMI}{10.9091}{17} 
\wordat{267.264}{376.839}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{273.871}{376.839}{zpl-Regular-lf-t1}{10.9090}{9.8250}{In}
\wordat{286.422}{376.839}{zpl-Regular-lf-t1}{10.9090}{11.1292}{its}
\wordat{300.267}{376.839}{zpl-Regular-lf-t1}{10.9090}{22.2692}{class}
\wordat{325.262}{376.839}{zpl-Regular-lf-t1}{10.9090}{24.8564}{write}
\glyphat{353.059}{376.839}{NewPXMI}{10.9091}{61} 
\glyphat{362.703}{376.839}{pxmiaX}{10.9091}{61} 
\glyphat{373.470}{376.839}{NewPXMI}{10.9091}{48} 
\glyphat{381.270}{376.839}{pxsys}{10.9091}{184} 
\glyphat{391.634}{376.839}{NewPXMI}{10.9091}{17} 
\glyphat{397.743}{376.839}{NewPXMI}{10.9091}{67} 
\wordat{404.749}{376.839}{zpl-Regular-lf-t1}{10.9090}{21.8950}{with}
\wordat{429.369}{376.839}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{437.234}{376.839}{pxsys}{10.9091}{0} 
\glyphat{447.598}{376.839}{NewPXMI}{10.9091}{17} 
\glyphat{456.631}{376.839}{pxsys}{10.9091}{20} 
\glyphat{468.053}{376.839}{NewPXMI}{10.9091}{48} 
\glyphat{476.474}{376.839}{pxsys}{10.9091}{20} 
\wordat{487.449}{376.839}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{492.907}{376.839}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{499.514}{376.839}{zpl-Regular-lf-t1}{10.9090}{16.3891}{Put}
\glyphat{79.152}{362.748}{NewPXMI}{10.9091}{43} 
\glyphat{91.654}{362.748}{pxmiaX}{10.9091}{61} 
\glyphat{102.912}{362.748}{NewPXMI}{10.9091}{29} 
\glyphat{112.076}{362.748}{pxsys}{10.9091}{157} 
\glyphat{118.010}{362.748}{NewPXMI}{10.9091}{17} 
\wordat{127.241}{362.748}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{149.641}{362.748}{NewPXMI}{10.9091}{31} 
\glyphat{157.714}{362.748}{pxmiaX}{10.9091}{61} 
\wordat{168.754}{362.748}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{189.470}{362.748}{pxsys}{10.9091}{185} 
\wordat{193.245}{362.748}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{199.026}{362.748}{NewPXMI}{10.9091}{150} 
\glyphat{203.783}{362.748}{pxsys}{10.9091}{100} 
\glyphat{208.474}{362.748}{NewPXMI}{10.9091}{43} 
\glyphat{217.245}{362.748}{pxsys}{10.9091}{101} 
\glyphat{222.154}{362.748}{pxsys}{10.9091}{186} 
\wordat{225.931}{362.748}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
}
\layer{
\wordat{234.176}{362.748}{zpl-Regular-lf-t1}{10.9090}{25.1032}{Then}
\wordat{262.510}{362.748}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{271.695}{362.748}{pxsys}{10.9091}{20} 
\glyphat{283.499}{362.748}{NewPXMI}{10.9091}{67} 
\glyphat{291.517}{362.748}{pxsys}{10.9091}{20} 
\glyphat{303.201}{362.748}{pxsys}{10.9091}{100} 
\glyphat{307.892}{362.748}{NewPXMI}{10.9091}{43} 
\glyphat{316.663}{362.748}{pxsys}{10.9091}{101} 
\wordat{324.810}{362.748}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{347.210}{362.748}{NewPXMI}{10.9091}{31} 
\glyphat{355.283}{362.748}{pxsys}{10.9091}{20} 
\wordat{366.977}{362.748}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{372.214}{362.748}{NewPXMI}{10.9091}{43} 
\wordat{380.981}{362.748}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{389.226}{362.748}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{409.168}{362.748}{NewPXMI}{10.9091}{63} 
\glyphat{418.899}{362.748}{pxsys}{10.9091}{50} 
\glyphat{429.339}{362.748}{NewPXMI}{10.9091}{40} 
\wordat{438.962}{362.748}{zpl-Regular-lf-t1}{10.9090}{10.4708}{or}
\glyphat{452.995}{362.748}{NewPXMI}{10.9091}{63} 
\wordat{458.995}{366.708}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{467.213}{362.748}{pxsys}{10.9091}{20} 
\glyphat{478.678}{362.748}{NewPXMI}{10.9091}{43} 
\wordat{487.452}{362.748}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{493.594}{362.748}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{79.370}{348.657}{zpl-Regular-lf-t1}{10.9090}{50.6180}{additional}
\wordat{133.170}{348.657}{zpl-Regular-lf-t1}{10.9090}{23.1781}{class}
\wordat{159.542}{348.657}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{172.444}{348.657}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{176.077}{348.657}{zpl-Regular-lf-t1}{10.9090}{13.6364}{6.3}
\wordat{189.713}{348.657}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{196.533}{348.657}{zpl-Regular-lf-t1}{10.9090}{41.1153}{contains}
\wordat{240.842}{348.657}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{253.215}{348.657}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\wordat{280.488}{348.657}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{301.552}{348.657}{zpl-Regular-lf-t1}{10.9090}{22.8443}{such}
\wordat{327.590}{348.657}{zpl-Regular-lf-t1}{10.9090}{30.3663}{index,}
\wordat{361.261}{348.657}{zpl-Regular-lf-t1}{10.9090}{24.7025}{since}
\glyphat{389.474}{348.657}{NewPXMI}{10.9091}{63} 
\glyphat{395.235}{352.617}{NewPXMI}{7.9701}{18} 
\glyphat{403.450}{348.657}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{414.435}{348.657}{NewPXMI}{10.9091}{43} 
\wordat{426.398}{348.657}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{449.079}{348.657}{NewPXMI}{10.9091}{17} 
\wordat{458.267}{348.657}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{469.405}{348.657}{zpl-Regular-lf-t1}{10.9090}{46.5009}{invertible}
\wordat{79.370}{334.565}{zpl-Regular-lf-t1}{10.9090}{37.9637}{modulo}
\glyphat{120.388}{334.565}{NewPXMI}{10.9091}{63} 
\glyphat{126.149}{338.525}{NewPXMI}{7.9701}{18} 
\wordat{130.465}{334.565}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{137.130}{334.565}{zpl-Regular-lf-t1}{10.9090}{28.1127}{These}
\wordat{167.970}{334.565}{zpl-Regular-lf-t1}{10.9090}{33.5237}{primes}
\wordat{204.221}{334.565}{zpl-Regular-lf-t1}{10.9090}{43.7892}{therefore}
\wordat{250.738}{334.565}{zpl-Regular-lf-t1}{10.9090}{49.5819}{contribute}
\wordat{303.047}{334.565}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{314.785}{334.565}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\glyphat{341.338}{334.565}{NewPXMI}{10.9091}{25} 
\glyphat{350.371}{334.565}{pxsys}{10.9091}{185} 
\glyphat{354.145}{334.565}{pxsys}{10.9091}{106} 
\glyphat{357.418}{334.565}{NewPXMI}{10.9091}{40} 
\glyphat{363.811}{334.565}{pxsys}{10.9091}{106} 
\glyphat{369.396}{334.565}{pxsys}{10.9091}{184} 
\glyphat{379.120}{344.167}{pxsys}{10.9091}{112} 
\glyphat{386.975}{334.565}{NewPXMI}{10.9091}{43} 
\glyphat{395.746}{334.565}{pxsys}{10.9091}{186} 
\wordat{402.248}{334.565}{zpl-Regular-lf-t1}{10.9090}{26.8473}{pairs.}
\wordat{92.387}{320.474}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{113.017}{320.474}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{129.307}{320.474}{zpl-Regular-lf-t1}{10.9090}{25.9043}{other}
\wordat{159.462}{320.474}{zpl-Regular-lf-t1}{10.9090}{34.1942}{primes}
\wordat{197.907}{320.474}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{211.870}{320.474}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{215.503}{320.474}{zpl-Regular-lf-t1}{10.9090}{13.6364}{6.3}
\wordat{229.139}{320.474}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{232.772}{320.474}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{240.511}{320.474}{NewPXMI}{10.9091}{63} 
\wordat{246.511}{324.434}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{256.139}{320.474}{pxsys}{10.9091}{21} 
\glyphat{269.568}{320.474}{NewPXMI}{10.9091}{31} 
\wordat{278.154}{320.474}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{301.243}{320.474}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{327.804}{320.474}{zpl-Regular-lf-t1}{10.9090}{19.8844}{pair}
\wordat{351.939}{320.474}{zpl-Regular-lf-t1}{10.9090}{40.3474}{requires}
\glyphat{396.859}{320.474}{NewPXMI}{10.9091}{63} 
\wordat{402.859}{324.434}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{412.487}{320.474}{pxsys}{10.9091}{106} 
\glyphat{421.018}{320.474}{NewPXMI}{10.9091}{28} 
\glyphat{429.347}{318.838}{NewPXMI}{7.9701}{56} 
\glyphat{432.459}{320.474}{pxsys}{10.9091}{185} 
\glyphat{436.343}{320.474}{NewPXMI}{10.9091}{67} 
\glyphat{440.630}{320.474}{pxsys}{10.9091}{186} 
\glyphat{449.554}{320.474}{pxmiaX}{10.9091}{60} 
\wordat{461.990}{320.474}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{471.695}{320.474}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{489.955}{320.474}{zpl-Regular-lf-t1}{10.9090}{25.9488}{some}
\glyphat{79.588}{306.383}{NewPXMI}{10.9091}{28} 
\glyphat{87.922}{304.747}{NewPXMI}{7.9701}{56} 
\glyphat{91.034}{306.383}{pxsys}{10.9091}{185} 
\glyphat{94.590}{306.383}{NewPXMI}{10.9091}{41} 
\glyphat{101.954}{306.383}{pxsys}{10.9091}{186} 
}
\layer{
\glyphat{108.761}{306.383}{pxmiaX}{10.9091}{61} 
\glyphat{119.310}{306.383}{NewPXMI}{10.9091}{27} 
\glyphat{125.610}{304.747}{NewPXMI}{7.9701}{56} 
\glyphat{128.722}{306.383}{pxsys}{10.9091}{185} 
\glyphat{132.933}{306.383}{NewPXMI}{10.9091}{48} 
\glyphat{140.122}{306.383}{pxsys}{10.9091}{184} 
\glyphat{149.875}{306.383}{NewPXMI}{10.9091}{17} 
\glyphat{155.657}{306.383}{NewPXMI}{10.9091}{41} 
\glyphat{163.020}{306.383}{pxsys}{10.9091}{186} 
\wordat{166.792}{306.383}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{173.313}{306.383}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{193.648}{306.383}{zpl-Regular-lf-t1}{10.9090}{28.3203}{prime}
\wordat{224.416}{306.383}{zpl-Regular-lf-t1}{10.9090}{37.9955}{remains}
\wordat{264.860}{306.383}{zpl-Regular-lf-t1}{10.9090}{24.1508}{good}
\wordat{291.459}{306.383}{zpl-Regular-lf-t1}{10.9090}{13.4492}{for}
\glyphat{307.574}{306.383}{NewPXMI}{10.9091}{28} 
\glyphat{315.908}{304.747}{NewPXMI}{7.9701}{56} 
\wordat{321.465}{306.383}{zpl-Regular-lf-t1}{10.9090}{23.7338}{since}
\glyphat{347.972}{306.383}{NewPXMI}{10.9091}{63} 
\put(356.999,306.383){\scalebox{0.9998}{$\nmid$}}
\glyphat{365.465}{306.383}{NewPXMI}{10.9091}{17} 
\wordat{373.911}{306.383}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{394.459}{306.383}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{411.896}{306.383}{zpl-Regular-lf-t1}{10.9090}{56.4373}{substitution}
\wordat{470.781}{306.383}{zpl-Regular-lf-t1}{10.9090}{45.1263}{preserves}
\wordat{79.370}{292.292}{zpl-Regular-lf-t1}{10.9090}{15.4016}{the}
\wordat{97.496}{292.292}{zpl-Regular-lf-t1}{10.9090}{33.1102}{degree}
\wordat{133.331}{292.292}{zpl-Regular-lf-t1}{10.9090}{18.5984}{and}
\wordat{154.653}{292.292}{zpl-Regular-lf-t1}{10.9090}{15.4016}{the}
\wordat{172.768}{292.292}{zpl-Regular-lf-t1}{10.9090}{48.1054}{simplicity}
\wordat{223.598}{292.292}{zpl-Regular-lf-t1}{10.9090}{9.6562}{of}
\wordat{235.968}{292.292}{zpl-Regular-lf-t1}{10.9090}{15.4016}{the}
\wordat{254.094}{292.292}{zpl-Regular-lf-t1}{10.9090}{24.4097}{roots}
\wordat{281.228}{292.292}{zpl-Regular-lf-t1}{10.9090}{38.2295}{modulo}
\glyphat{322.512}{292.292}{NewPXMI}{10.9091}{63} 
\wordat{328.512}{292.292}{zpl-Regular-lf-t1}{10.9090}{2.7464}{.}
\wordat{335.191}{292.292}{zpl-Regular-lf-t1}{10.9090}{15.5444}{We}
\wordat{353.460}{292.292}{zpl-Regular-lf-t1}{10.9090}{22.5312}{have}
\wordat{378.718}{292.292}{zpl-Regular-lf-t1}{10.9090}{9.9055}{ht}
\glyphat{388.623}{292.292}{pxsys}{10.9091}{185} 
\glyphat{392.616}{292.292}{NewPXMI}{10.9091}{28} 
\glyphat{400.950}{290.656}{NewPXMI}{7.9701}{56} 
\glyphat{404.063}{292.292}{pxsys}{10.9091}{186} 
\glyphat{410.870}{292.292}{pxsys}{10.9091}{20} 
\glyphat{421.856}{292.292}{pxsys}{10.9091}{185} 
\glyphat{425.848}{292.292}{NewPXMI}{10.9091}{25} 
\glyphat{437.292}{292.292}{pxsys}{10.9091}{184} 
\wordat{447.012}{292.292}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{452.467}{292.292}{pxsys}{10.9091}{186} 
\glyphat{456.459}{292.292}{NewPXMI}{10.9091}{29} 
\glyphat{465.777}{296.252}{NewPXMI}{7.9701}{22} 
\glyphat{472.109}{292.292}{pxsys}{10.9091}{185} 
\wordat{475.884}{292.292}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{481.556}{292.292}{NewPXMI}{10.9091}{29} 
\glyphat{490.720}{292.292}{pxsys}{10.9091}{186} 
\glyphat{494.654}{296.252}{NewPXMI}{7.9701}{25} 
\wordat{504.475}{292.292}{zpl-Regular-lf-t1}{10.9090}{11.8533}{by}
\wordat{79.370}{278.201}{zpl-Regular-lf-t1}{10.9090}{53.0883}{expansion.}
\wordat{136.998}{278.201}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{156.315}{278.201}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{164.805}{278.201}{zpl-Regular-lf-t1}{10.9090}{24.3242}{fixed}
\glyphat{192.172}{278.201}{NewPXMI}{10.9091}{67} 
\glyphat{196.787}{278.201}{NewPXMI}{10.9091}{150} 
\glyphat{201.881}{278.201}{NewPXMI}{10.9091}{63} 
\wordat{210.805}{278.201}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{222.923}{278.201}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\wordat{249.940}{278.201}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{270.748}{278.201}{zpl-Regular-lf-t1}{10.9090}{31.2899}{added}
\wordat{304.964}{278.201}{zpl-Regular-lf-t1}{10.9090}{23.1781}{class}
\wordat{331.069}{278.201}{zpl-Regular-lf-t1}{10.9090}{16.9802}{can}
\wordat{350.975}{278.201}{zpl-Regular-lf-t1}{10.9090}{29.1869}{occur.}
\wordat{384.713}{278.201}{zpl-Regular-lf-t1}{10.9090}{31.1786}{Apply}
\wordat{418.821}{278.201}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{422.454}{278.201}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.2}
\wordat{436.090}{278.201}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{442.651}{278.201}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{455.358}{278.201}{zpl-Regular-lf-t1}{10.9090}{44.2531}{Theorem}
\wordat{502.538}{278.201}{zpl-Regular-lf-t1}{10.9090}{13.9091}{3.1}
\wordat{79.370}{264.110}{zpl-Regular-lf-t1}{10.9090}{9.5353}{to}
\wordat{91.638}{264.110}{zpl-Regular-lf-t1}{10.9090}{22.1790}{each}
\glyphat{116.770}{264.110}{NewPXMI}{10.9091}{28} 
\glyphat{125.103}{262.474}{NewPXMI}{7.9701}{56} 
\wordat{130.948}{264.110}{zpl-Regular-lf-t1}{10.9090}{12.4778}{on}
\glyphat{146.159}{264.110}{pxsys}{10.9091}{187} 
\wordat{149.977}{264.110}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{155.759}{264.110}{NewPXMI}{10.9091}{150} 
\glyphat{160.854}{264.110}{NewPXMI}{10.9091}{31} 
\glyphat{165.195}{264.110}{pxsys}{10.9091}{188} 
\wordat{169.010}{264.110}{zpl-Regular-lf-t1}{10.9090}{2.7655}{,}
\wordat{174.508}{264.110}{zpl-Regular-lf-t1}{10.9090}{27.1679}{using}
\wordat{204.408}{264.110}{zpl-Regular-lf-t1}{10.9090}{15.5087}{the}
\wordat{222.649}{264.110}{zpl-Regular-lf-t1}{10.9090}{27.4444}{lower}
\wordat{252.825}{264.110}{zpl-Regular-lf-t1}{10.9090}{32.0240}{bound}
\wordat{287.582}{264.110}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{304.600}{264.110}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{312.784}{264.110}{zpl-Regular-lf-t1}{10.9090}{13.9268}{for}
\wordat{329.443}{264.110}{zpl-Regular-lf-t1}{10.9090}{22.1790}{each}
\wordat{354.354}{264.110}{zpl-Regular-lf-t1}{10.9090}{40.1544}{nonzero}
\wordat{397.241}{264.110}{zpl-Regular-lf-t1}{10.9090}{36.2718}{weight.}
\wordat{437.462}{264.110}{zpl-Regular-lf-t1}{10.9090}{47.8203}{Summing}
}
\layer{
\wordat{488.014}{264.110}{zpl-Regular-lf-t1}{10.9090}{21.2498}{over}
\glyphat{512.327}{264.110}{NewPXMI}{10.9091}{56} 
\wordat{79.370}{250.019}{zpl-Regular-lf-t1}{10.9090}{36.2073}{bounds}
\wordat{118.305}{250.019}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{136.326}{250.019}{zpl-Regular-lf-t1}{10.9090}{59.8364}{contribution}
\wordat{198.890}{250.019}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\glyphat{213.606}{250.019}{NewPXMI}{10.9091}{36} 
\glyphat{222.580}{248.383}{NewPXMI}{7.9701}{25} 
\glyphat{229.418}{248.383}{NewPXMI}{7.9701}{150} 
\glyphat{231.730}{248.383}{NewPXMI}{7.9701}{22} 
\glyphat{238.062}{250.019}{pxsys}{10.9091}{185} 
\glyphat{241.837}{259.620}{pxsys}{10.9091}{112} 
\glyphat{249.691}{250.019}{NewPXMI}{10.9091}{43} 
\wordat{260.284}{250.019}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{275.480}{250.019}{pxsys}{10.9091}{185} 
\wordat{279.255}{250.019}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{284.927}{250.019}{NewPXMI}{10.9091}{29} 
\glyphat{294.091}{250.019}{pxsys}{10.9091}{186} 
\glyphat{297.866}{250.019}{pxsys}{10.9091}{186} 
\wordat{301.640}{250.019}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{307.095}{250.019}{zpl-Regular-lf-t1}{10.9090}{29.8145}{which}
\wordat{339.636}{250.019}{zpl-Regular-lf-t1}{10.9090}{19.2109}{also}
\wordat{361.575}{250.019}{zpl-Regular-lf-t1}{10.9090}{37.0364}{absorbs}
\wordat{401.338}{250.019}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{419.360}{250.019}{zpl-Regular-lf-t1}{10.9090}{48.4146}{preceding}
\wordat{470.502}{250.019}{zpl-Regular-lf-t1}{10.9090}{43.0146}{estimate.}
\wordat{92.049}{235.928}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{113.038}{235.928}{zpl-Regular-lf-t1}{10.9090}{21.4255}{total}
\wordat{137.191}{235.928}{zpl-Regular-lf-t1}{10.9090}{50.2364}{truncation}
\wordat{190.155}{235.928}{zpl-Regular-lf-t1}{10.9090}{24.1091}{error}
\wordat{216.991}{235.928}{zpl-Regular-lf-t1}{10.9090}{12.3055}{on}
\wordat{232.024}{235.928}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{250.046}{235.928}{zpl-Regular-lf-t1}{10.9090}{34.4510}{sample}
\wordat{287.224}{235.928}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{297.751}{235.928}{zpl-Regular-lf-t1}{10.9090}{43.7891}{therefore}
\glyphat{186.233}{203.797}{pxsys}{10.9091}{28} 
\glyphat{197.094}{202.160}{NewPXMI}{7.9701}{25} 
\glyphat{203.932}{202.160}{NewPXMI}{7.9701}{150} 
\glyphat{206.244}{202.160}{NewPXMI}{7.9701}{22} 
\glyphat{215.606}{213.950}{pxsys}{10.9091}{112} 
\glyphat{223.897}{203.797}{NewPXMI}{10.9091}{29} 
\wordat{234.882}{203.797}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{250.079}{203.797}{pxsys}{10.9091}{185} 
\wordat{253.853}{203.797}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{259.526}{203.797}{NewPXMI}{10.9091}{29} 
\glyphat{268.690}{203.797}{pxsys}{10.9091}{186} 
\glyphat{276.289}{215.557}{txexs}{11.4873}{213} 
\glyphat{274.757}{189.991}{NewPXMI}{7.9701}{17} 
\glyphat{279.141}{189.991}{pxsys}{7.9701}{50} 
\glyphat{283.954}{189.991}{pxsys}{7.9701}{77} 
\glyphat{275.602}{182.539}{NewPXMI}{7.9701}{17} 
\glyphat{279.986}{182.539}{pxsys}{7.9701}{20} 
\glyphat{285.955}{182.539}{NewPXMI}{7.9701}{29} 
\glyphat{296.727}{211.182}{NewPXMI}{10.9091}{25} 
\glyphat{305.998}{215.142}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{311.944}{215.142}{pxsys}{7.9701}{185} 
\glyphat{315.180}{215.142}{NewPXMI}{7.9701}{17} 
\glyphat{319.563}{215.142}{pxsys}{7.9701}{186} 
\glyphat{302.300}{203.224}{pxsys}{10.9091}{112} 
\glyphat{311.027}{193.506}{NewPXMI}{10.9091}{17} 
\glyphat{327.045}{203.797}{pxsys}{10.9091}{20} 
\glyphat{338.249}{203.797}{NewPXMI}{10.9091}{29} 
\glyphat{347.649}{208.302}{NewPXMI_gnu}{7.9701}{30} 
\wordat{354.612}{203.797}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{369.808}{203.797}{pxsys}{10.9091}{185} 
\wordat{373.583}{203.797}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{379.256}{203.797}{NewPXMI}{10.9091}{29} 
\glyphat{388.419}{203.797}{pxsys}{10.9091}{186} 
\glyphat{391.976}{203.797}{NewPXMI}{10.9091}{42} 
\glyphat{400.811}{202.160}{NewPXMI_gnu}{7.9701}{30} 
\glyphat{406.130}{203.797}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{161.269}{zpl-Regular-lf-t1}{10.9090}{12.9855}{By}
\wordat{95.168}{161.269}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{98.801}{161.269}{zpl-Regular-lf-t1}{10.9090}{13.6364}{6.2}
\wordat{112.437}{161.269}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{118.883}{161.269}{zpl-Regular-lf-t1}{10.9090}{18.2265}{this}
\wordat{139.914}{161.269}{zpl-Regular-lf-t1}{10.9090}{32.7921}{proves}
\wordat{175.510}{161.269}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{193.925}{161.269}{zpl-Regular-lf-t1}{10.9090}{41.4157}{absolute}
\wordat{238.156}{161.269}{zpl-Regular-lf-t1}{10.9090}{24.5913}{error}
\wordat{265.552}{161.269}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{278.083}{161.269}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{281.716}{161.269}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.3}
\wordat{295.352}{161.269}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{298.985}{161.269}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{304.604}{161.269}{zpl-Regular-lf-t1}{10.9090}{49.5164}{uniformly}
\wordat{356.936}{161.269}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\glyphat{369.463}{161.269}{pxsys}{10.9091}{80} 
\wordat{378.561}{161.269}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{385.538}{161.269}{zpl-Regular-lf-t1}{10.9090}{15.7562}{Let}
\glyphat{404.106}{161.269}{pxsys}{10.9091}{80} 
\wordat{416.017}{161.269}{zpl-Regular-lf-t1}{10.9090}{39.9914}{increase}
\wordat{458.824}{161.269}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{471.231}{161.269}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{489.635}{161.269}{zpl-Regular-lf-t1}{10.9090}{13.6754}{set}
\wordat{506.126}{161.269}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{79.370}{147.178}{zpl-Regular-lf-t1}{10.9090}{11.8981}{all}
\wordat{94.006}{147.178}{zpl-Regular-lf-t1}{10.9090}{36.5409}{primes.}
\wordat{134.506}{147.178}{zpl-Regular-lf-t1}{10.9090}{23.4992}{Each}
\wordat{160.743}{147.178}{zpl-Regular-lf-t1}{10.9090}{39.9168}{nonzero}
}
\layer{
\wordat{203.387}{147.178}{zpl-Regular-lf-t1}{10.9090}{34.7265}{sample}
\wordat{240.852}{147.178}{zpl-Regular-lf-t1}{10.9090}{26.4793}{value}
\wordat{270.069}{147.178}{zpl-Regular-lf-t1}{10.9090}{16.5606}{has}
\wordat{289.368}{147.178}{zpl-Regular-lf-t1}{10.9090}{21.4430}{only}
\wordat{313.549}{147.178}{zpl-Regular-lf-t1}{10.9090}{34.1438}{finitely}
\wordat{350.420}{147.178}{zpl-Regular-lf-t1}{10.9090}{27.3480}{many}
\wordat{380.495}{147.178}{zpl-Regular-lf-t1}{10.9090}{29.1294}{prime}
\wordat{412.362}{147.178}{zpl-Regular-lf-t1}{10.9090}{41.7533}{divisors,}
\wordat{456.854}{147.178}{zpl-Regular-lf-t1}{10.9090}{10.6665}{so}
\wordat{470.258}{147.178}{zpl-Regular-lf-t1}{10.9090}{15.4059}{the}
\wordat{488.402}{147.178}{zpl-Regular-lf-t1}{10.9090}{27.5020}{count}
\wordat{79.370}{133.087}{zpl-Regular-lf-t1}{10.9090}{44.3346}{stabilizes}
\wordat{126.432}{133.087}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{147.628}{133.087}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{165.650}{133.087}{zpl-Regular-lf-t1}{10.9090}{24.9055}{finite}
\wordat{193.283}{133.087}{zpl-Regular-lf-t1}{10.9090}{43.0910}{products}
\wordat{239.101}{133.087}{zpl-Regular-lf-t1}{10.9090}{42.9928}{converge}
\wordat{284.821}{133.087}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\glyphat{296.952}{133.087}{pxmiaX}{10.9091}{83} 
\glyphat{305.701}{133.087}{pxsys}{10.9091}{185} 
\wordat{309.476}{133.087}{zpl-Bold-lf-t1}{10.9090}{6.0655}{F}
\glyphat{315.868}{133.087}{NewPXMI}{10.9091}{150} 
\wordat{320.636}{133.087}{zpl-Bold-lf-t1}{10.9090}{6.6655}{k}
\glyphat{327.301}{133.087}{pxsys}{10.9091}{186} 
\wordat{331.076}{133.087}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{78.705}{116.056}{zpl-Italic-lf-t1}{10.9090}{16.6909}{The}
\wordat{98.634}{116.056}{zpl-Italic-lf-t1}{10.9090}{32.9479}{relative}
\wordat{134.820}{116.056}{zpl-Italic-lf-t1}{10.9090}{23.7790}{error.}
\wordat{164.051}{116.056}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{184.000}{116.056}{NewPXMI}{10.9091}{63} 
\glyphat{193.742}{116.056}{pxsys}{10.9091}{20} 
\wordat{205.425}{116.056}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{211.098}{116.056}{NewPXMI}{10.9091}{25} 
\wordat{223.372}{116.056}{zpl-Regular-lf-t1}{10.9090}{14.1762}{we}
\wordat{240.786}{116.056}{zpl-Regular-lf-t1}{10.9090}{22.8332}{have}
\wordat{266.858}{116.056}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{275.018}{116.056}{pxsys}{10.9091}{0} 
\glyphat{284.913}{116.056}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{292.018}{114.420}{NewPXMI}{7.9701}{63} 
\glyphat{300.638}{116.056}{pxsys}{10.9091}{21} 
\glyphat{312.660}{116.056}{NewPXMI}{10.9091}{63} 
\glyphat{318.656}{120.016}{pxsys}{7.9701}{0} 
\glyphat{324.147}{120.016}{NewPXMI}{7.9701}{25} 
\wordat{331.245}{116.056}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{339.490}{116.056}{zpl-Regular-lf-t1}{10.9090}{37.2653}{Indeed,}
\wordat{380.127}{116.056}{zpl-Regular-lf-t1}{10.9090}{6.9434}{if}
\wordat{390.309}{116.056}{zpl-Regular-lf-t1}{10.9090}{27.1394}{every}
\wordat{420.686}{116.056}{zpl-Regular-lf-t1}{10.9090}{48.8042}{forbidden}
\wordat{472.728}{116.056}{zpl-Regular-lf-t1}{10.9090}{23.1781}{class}
\wordat{499.144}{116.056}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{79.370}{101.965}{zpl-Regular-lf-t1}{10.9090}{42.8221}{modulus}
\wordat{124.906}{101.965}{zpl-Regular-lf-t1}{10.9090}{8.9298}{at}
\wordat{136.549}{101.965}{zpl-Regular-lf-t1}{10.9090}{23.3948}{most}
\glyphat{162.986}{101.965}{NewPXMI}{10.9091}{63} 
\glyphat{169.145}{105.925}{NewPXMI}{7.9701}{25} 
\wordat{176.242}{101.965}{zpl-Regular-lf-t1}{10.9090}{2.7027}{,}
\wordat{181.658}{101.965}{zpl-Regular-lf-t1}{10.9090}{15.1569}{the}
\wordat{199.540}{101.965}{zpl-Regular-lf-t1}{10.9090}{59.3844}{complement}
\wordat{261.637}{101.965}{zpl-Regular-lf-t1}{10.9090}{39.9464}{contains}
\wordat{304.308}{101.965}{zpl-Regular-lf-t1}{10.9090}{5.4055}{a}
\wordat{312.427}{101.965}{zpl-Regular-lf-t1}{10.9090}{29.5354}{whole}
\wordat{344.676}{101.965}{zpl-Regular-lf-t1}{10.9090}{22.5191}{class}
\wordat{369.909}{101.965}{zpl-Regular-lf-t1}{10.9090}{37.6220}{modulo}
\glyphat{410.569}{101.965}{NewPXMI}{10.9091}{63} 
\glyphat{416.729}{105.925}{NewPXMI}{7.9701}{25} 
\wordat{423.826}{101.965}{zpl-Regular-lf-t1}{10.9090}{2.7027}{.}
\wordat{430.464}{101.965}{zpl-Regular-lf-t1}{10.9090}{50.0654}{Otherwise}
\wordat{483.243}{101.965}{zpl-Regular-lf-t1}{10.9090}{32.6598}{choose}
\wordat{79.370}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.3509}{a}
\wordat{87.450}{87.874}{zpl-Regular-lf-t1}{10.9090}{46.9382}{forbidden}
\wordat{137.117}{87.874}{zpl-Regular-lf-t1}{10.9090}{22.2919}{class}
\glyphat{162.350}{87.874}{NewPXMI}{10.9091}{24} 
\wordat{173.009}{87.874}{zpl-Regular-lf-t1}{10.9090}{9.4069}{of}
\wordat{185.145}{87.874}{zpl-Regular-lf-t1}{10.9090}{42.3899}{modulus}
\glyphat{230.589}{87.874}{NewPXMI}{10.9091}{63} 
\glyphat{236.350}{91.834}{NewPXMI}{7.9701}{18} 
\wordat{243.394}{87.874}{zpl-Regular-lf-t1}{10.9090}{21.9173}{with}
\glyphat{267.715}{87.874}{NewPXMI}{10.9091}{18} 
\glyphat{276.202}{87.874}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{286.991}{87.874}{NewPXMI}{10.9091}{25} 
\wordat{296.022}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.6754}{.}
\wordat{302.636}{87.874}{zpl-Regular-lf-t1}{10.9090}{15.7531}{For}
\wordat{321.118}{87.874}{zpl-Regular-lf-t1}{10.9090}{21.4572}{each}
\wordat{345.299}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{353.786}{87.874}{pxsys}{10.9091}{20} 
\glyphat{365.535}{87.874}{NewPXMI}{10.9091}{57} 
\glyphat{372.146}{87.874}{pxsys}{10.9091}{20} 
\glyphat{383.339}{87.874}{NewPXMI}{10.9091}{25} 
\wordat{392.377}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.6754}{,}
\wordat{397.781}{87.874}{zpl-Regular-lf-t1}{10.9090}{32.3302}{choose}
\wordat{432.841}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.3509}{a}
\wordat{440.921}{87.874}{zpl-Regular-lf-t1}{10.9090}{22.2919}{class}
\wordat{465.941}{87.874}{zpl-Regular-lf-t1}{10.9090}{37.2424}{modulo}
\glyphat{506.235}{87.874}{NewPXMI}{10.9091}{63} 
\glyphat{512.793}{91.834}{NewPXMI}{7.9701}{57} 
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(203.512,707.989){\rule{26.311bp}{0.644bp}}
\put(222.854,670.073){\rule{34.644bp}{0.644bp}}
\put(307.472,670.073){\rule{34.644bp}{0.644bp}}
\put(304.804,544.906){\rule{26.311bp}{0.644bp}}
}
\layer{
\put(387.193,344.167){\rule{8.553bp}{0.638bp}}
\put(249.909,259.621){\rule{8.553bp}{0.638bp}}
\put(223.679,213.951){\rule{9.382bp}{0.638bp}}
\put(296.508,206.431){\rule{26.311bp}{0.644bp}}
\put(310.373,203.224){\rule{6.655bp}{0.638bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(176.822,627.403){\hyperlink{sheet15}{\linkarea{\rule{15.628bp}{12.334bp}}}}
\put(252.995,387.566){\hyperlink{sheet16}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(175.080,345.293){\hyperlink{sheet16}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(214.507,317.111){\hyperlink{sheet16}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(421.458,274.838){\hyperlink{sheet8}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(501.546,274.129){\hyperlink{sheet8}{\linkarea{\rule{15.901bp}{13.043bp}}}}
\put(97.805,157.905){\hyperlink{sheet16}{\linkarea{\rule{15.628bp}{12.335bp}}}}
\put(280.720,157.905){\hyperlink{sheet2}{\linkarea{\rule{15.629bp}{12.335bp}}}}
}}
\finishsheet
\startsheet{17}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{17}
\wordat{79.370}{751.561}{zpl-Regular-lf-t1}{10.9090}{41.6965}{agreeing}
\wordat{123.794}{751.561}{zpl-Regular-lf-t1}{10.9090}{22.1631}{with}
\glyphat{148.893}{751.561}{NewPXMI}{10.9091}{24} 
\wordat{159.545}{751.561}{zpl-Regular-lf-t1}{10.9090}{37.6600}{modulo}
\glyphat{200.254}{751.561}{NewPXMI}{10.9091}{63} 
\glyphat{206.812}{755.521}{NewPXMI}{7.9701}{57} 
\glyphat{209.426}{755.521}{pxsys}{7.9701}{0} 
\wordat{214.758}{755.521}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{221.963}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.3214}{and}
\wordat{243.001}{751.561}{zpl-Regular-lf-t1}{10.9090}{41.2636}{differing}
\wordat{286.991}{751.561}{zpl-Regular-lf-t1}{10.9090}{37.6599}{modulo}
\glyphat{327.697}{751.561}{NewPXMI}{10.9091}{63} 
\glyphat{334.255}{755.521}{NewPXMI}{7.9701}{57} 
\wordat{337.368}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7054}{.}
\wordat{344.013}{751.561}{zpl-Regular-lf-t1}{10.9090}{23.1263}{Each}
\wordat{369.855}{751.561}{zpl-Regular-lf-t1}{10.9090}{25.1932}{other}
\wordat{397.775}{751.561}{zpl-Regular-lf-t1}{10.9090}{47.4645}{forbidden}
\wordat{447.956}{751.561}{zpl-Regular-lf-t1}{10.9090}{22.5418}{class}
\wordat{473.214}{751.561}{zpl-Regular-lf-t1}{10.9090}{16.5141}{can}
\wordat{492.456}{751.561}{zpl-Regular-lf-t1}{10.9090}{23.4509}{meet}
\wordat{79.370}{737.470}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{90.916}{737.470}{zpl-Regular-lf-t1}{10.9090}{23.1351}{most}
\wordat{116.767}{737.470}{zpl-Regular-lf-t1}{10.9090}{17.1803}{one}
\wordat{136.663}{737.470}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{148.775}{737.470}{zpl-Regular-lf-t1}{10.9090}{24.6426}{these}
\glyphat{176.351}{737.470}{NewPXMI}{10.9091}{25} 
\wordat{188.100}{737.470}{zpl-Regular-lf-t1}{10.9090}{34.5958}{classes,}
\wordat{225.411}{737.470}{zpl-Regular-lf-t1}{10.9090}{23.7338}{since}
\wordat{251.861}{737.470}{zpl-Regular-lf-t1}{10.9090}{11.5676}{all}
\wordat{266.144}{737.470}{zpl-Regular-lf-t1}{10.9090}{11.1292}{its}
\wordat{279.988}{737.470}{zpl-Regular-lf-t1}{10.9090}{42.1543}{elements}
\wordat{324.858}{737.470}{zpl-Regular-lf-t1}{10.9090}{18.5487}{first}
\wordat{346.122}{737.470}{zpl-Regular-lf-t1}{10.9090}{25.4871}{differ}
\wordat{374.325}{737.470}{zpl-Regular-lf-t1}{10.9090}{23.0603}{from}
\glyphat{400.314}{737.470}{NewPXMI}{10.9091}{24} 
\wordat{410.960}{737.470}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{422.506}{737.470}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{440.210}{737.470}{zpl-Regular-lf-t1}{10.9090}{24.4395}{same}
\wordat{467.365}{737.470}{zpl-Regular-lf-t1}{10.9090}{24.8564}{digit.}
\wordat{496.156}{737.470}{zpl-Regular-lf-t1}{10.9090}{19.7462}{One}
\wordat{79.370}{723.379}{zpl-Regular-lf-t1}{10.9090}{33.3491}{chosen}
\wordat{115.446}{723.379}{zpl-Regular-lf-t1}{10.9090}{22.7236}{class}
\wordat{140.897}{723.379}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{151.425}{723.379}{zpl-Regular-lf-t1}{10.9090}{43.7892}{therefore}
\wordat{197.941}{723.379}{zpl-Regular-lf-t1}{10.9090}{36.0546}{disjoint}
\wordat{236.723}{723.379}{zpl-Regular-lf-t1}{10.9090}{23.5309}{from}
\glyphat{262.981}{723.379}{pxmiaX}{10.9091}{10} 
\glyphat{272.220}{721.742}{NewPXMI}{7.9701}{63} 
\wordat{277.101}{723.379}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{91.961}{709.288}{zpl-Regular-lf-t1}{10.9090}{11.8506}{At}
\glyphat{107.104}{709.288}{NewPXMI}{10.9091}{63} 
\glyphat{116.693}{709.288}{NewPXMI_gnu}{10.9091}{55} 
\wordat{127.602}{709.288}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{133.275}{709.288}{NewPXMI}{10.9091}{25} 
\wordat{145.270}{709.288}{zpl-Regular-lf-t1}{10.9090}{14.1762}{we}
\wordat{162.406}{709.288}{zpl-Regular-lf-t1}{10.9090}{22.8443}{have}
\wordat{188.216}{709.288}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{196.223}{709.288}{pxsys}{10.9091}{0} 
\glyphat{205.976}{709.288}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{213.075}{707.651}{NewPXMI}{7.9701}{63} 
\glyphat{221.320}{709.288}{pxsys}{10.9091}{21} 
\wordat{232.633}{709.288}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{240.651}{709.288}{pxsys}{10.9091}{0} 
\glyphat{250.720}{709.288}{NewPXMI}{10.9091}{25} 
\glyphat{259.753}{709.288}{pxsys}{10.9091}{157} 
\glyphat{265.360}{709.288}{NewPXMI}{10.9091}{63} 
\glyphat{274.949}{709.288}{NewPXMI_gnu}{10.9091}{55} 
\wordat{285.858}{709.288}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{291.313}{709.288}{pxsys}{10.9091}{157} 
\wordat{296.593}{709.288}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{305.011}{709.288}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{322.317}{709.288}{NewPXMI}{10.9091}{63} 
\glyphat{331.677}{709.288}{pxsys}{10.9091}{50} 
\glyphat{341.746}{709.288}{NewPXMI}{10.9091}{40} 
\wordat{348.135}{709.288}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{353.943}{709.288}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{375.749}{709.288}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{383.756}{709.288}{pxsys}{10.9091}{0} 
\glyphat{393.509}{709.288}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{400.608}{707.651}{NewPXMI}{7.9701}{63} 
\glyphat{408.853}{709.288}{pxsys}{10.9091}{21} 
\wordat{420.166}{709.288}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{428.184}{709.288}{pxsys}{10.9091}{0} 
\glyphat{438.253}{709.288}{NewPXMI}{10.9091}{25} 
\glyphat{447.286}{709.288}{pxsys}{10.9091}{157} 
\glyphat{452.893}{709.288}{NewPXMI}{10.9091}{63} 
\wordat{458.894}{713.248}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{466.344}{709.288}{zpl-Regular-lf-t1}{10.9090}{51.4747}{otherwise.}
\wordat{79.032}{695.197}{zpl-Regular-lf-t1}{10.9090}{23.7552}{Thus}
\glyphat{105.458}{695.197}{pxmiaX}{10.9091}{83} 
\glyphat{114.207}{695.197}{pxsys}{10.9091}{185} 
\wordat{117.982}{695.197}{zpl-Bold-lf-t1}{10.9090}{6.0655}{F}
\glyphat{124.374}{695.197}{NewPXMI}{10.9091}{150} 
}
\layer{
\wordat{129.142}{695.197}{zpl-Bold-lf-t1}{10.9090}{6.6655}{k}
\glyphat{135.807}{695.197}{pxsys}{10.9091}{186} 
\glyphat{142.604}{695.197}{pxsys}{10.9091}{29} 
\glyphat{153.469}{693.560}{NewPXMI}{7.9701}{25} 
\wordat{163.597}{695.197}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{169.052}{699.157}{pxsys}{7.9701}{0} 
\glyphat{174.384}{699.157}{pxsys}{7.9701}{106} 
\glyphat{176.775}{699.157}{NewPXMI}{7.9701}{40} 
\glyphat{181.446}{699.157}{pxsys}{7.9701}{106} 
\wordat{184.255}{695.197}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{189.611}{695.197}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{210.380}{695.197}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{214.013}{695.197}{zpl-Regular-lf-t1}{10.9090}{13.6364}{6.1}
\wordat{227.649}{695.197}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{233.953}{695.197}{zpl-Regular-lf-t1}{10.9090}{35.4832}{bounds}
\wordat{272.109}{695.197}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{289.770}{695.197}{zpl-Regular-lf-t1}{10.9090}{46.8903}{reciprocal}
\wordat{339.333}{695.197}{zpl-Regular-lf-t1}{10.9090}{11.5248}{by}
\glyphat{353.750}{695.197}{NewPXMI}{10.9091}{29} 
\glyphat{363.153}{699.157}{NewPXMI}{7.9701}{62} 
\glyphat{367.090}{699.157}{pxsys}{7.9701}{185} 
\wordat{369.848}{699.157}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{373.833}{699.157}{pxsys}{7.9701}{186} 
\wordat{377.088}{695.197}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{383.684}{695.197}{zpl-Regular-lf-t1}{10.9090}{29.9453}{Apply}
\wordat{416.302}{695.197}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{433.964}{695.197}{zpl-Regular-lf-t1}{10.9090}{39.7916}{absolute}
\wordat{476.428}{695.197}{zpl-Regular-lf-t1}{10.9090}{39.4816}{estimate}
\wordat{78.912}{681.105}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\glyphat{104.308}{681.105}{NewPXMI_gnu}{10.9091}{17} 
\glyphat{109.807}{681.105}{pxsys}{10.9091}{157} 
\wordat{115.087}{681.105}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{123.268}{681.105}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{144.465}{681.105}{zpl-Regular-lf-t1}{10.9090}{31.0691}{divide}
\wordat{178.261}{681.105}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\glyphat{192.978}{681.105}{NewPXMI}{10.9091}{29} 
\glyphat{202.141}{681.105}{pxmiaX}{10.9091}{83} 
\glyphat{210.890}{681.105}{pxsys}{10.9091}{185} 
\wordat{214.665}{681.105}{zpl-Bold-lf-t1}{10.9090}{6.0655}{F}
\glyphat{221.058}{681.105}{NewPXMI}{10.9091}{150} 
\wordat{225.825}{681.105}{zpl-Bold-lf-t1}{10.9090}{6.6655}{k}
\glyphat{232.490}{681.105}{pxsys}{10.9091}{186} 
\wordat{236.265}{681.105}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(508.599,681.105){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{658.048}{zpl-Bold-lf-t1}{10.9090}{40.0693}{Remark}
\wordat{122.310}{658.048}{zpl-Bold-lf-t1}{10.9090}{13.9091}{6.2}
\wordat{139.079}{658.048}{zpl-Regular-lf-t1}{10.9090}{48.9155}{(Recovery}
\wordat{190.865}{658.048}{zpl-Regular-lf-t1}{10.9090}{23.9904}{from}
\wordat{217.727}{658.048}{zpl-Regular-lf-t1}{10.9090}{23.0557}{local}
\wordat{243.642}{658.048}{zpl-Regular-lf-t1}{10.9090}{40.1917}{records)}
\wordat{283.834}{658.048}{zpl-Bold-lf-t1}{10.9090}{2.7818}{.}
\wordat{291.667}{658.048}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{313.154}{658.048}{zpl-Regular-lf-t1}{10.9090}{41.4157}{absolute}
\wordat{357.430}{658.048}{zpl-Regular-lf-t1}{10.9090}{41.1041}{estimate}
\wordat{401.393}{658.048}{zpl-Regular-lf-t1}{10.9090}{19.5951}{also}
\wordat{423.848}{658.048}{zpl-Regular-lf-t1}{10.9090}{35.7297}{follows}
\wordat{462.449}{658.048}{zpl-Regular-lf-t1}{10.9090}{24.0015}{from}
\wordat{489.310}{658.048}{zpl-Regular-lf-t1}{10.9090}{28.4079}{Theo-}
\wordat{79.370}{643.957}{zpl-Regular-lf-t1}{10.9090}{19.5506}{rem}
\wordat{102.359}{643.957}{zpl-Regular-lf-t1}{10.9090}{13.9091}{9.1}
\wordat{116.268}{643.957}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{125.103}{643.957}{zpl-Regular-lf-t1}{10.9090}{30.2440}{Factor}
\glyphat{159.003}{643.957}{NewPXMI}{10.9091}{27} 
\glyphat{165.308}{642.321}{NewPXMI}{7.9701}{56} 
\glyphat{172.433}{643.957}{pxmiaX}{10.9091}{61} 
\glyphat{184.073}{643.957}{NewPXMI}{10.9091}{50} 
\glyphat{189.077}{642.321}{NewPXMI}{7.9701}{56} 
\glyphat{194.008}{652.002}{txexs}{11.4873}{206} 
\glyphat{205.420}{641.426}{NewPXMI}{7.9701}{57} 
\glyphat{208.034}{641.426}{pxsys}{7.9701}{50} 
\glyphat{213.008}{641.426}{NewPXMI}{7.9701}{30} 
\glyphat{215.924}{640.118}{NewPXMI}{6.0772}{56} 
\glyphat{220.841}{643.957}{NewPXMI}{10.9091}{37} 
\glyphat{227.955}{642.321}{NewPXMI}{7.9701}{57} 
\wordat{234.502}{643.957}{zpl-Regular-lf-t1}{10.9090}{21.3755}{over}
\glyphat{259.315}{643.957}{txmiaSTbb}{11.4873}{90} 
\wordat{266.330}{643.957}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{272.728}{643.957}{zpl-Regular-lf-t1}{10.9090}{30.8114}{where}
\wordat{306.967}{643.957}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\glyphat{326.110}{643.957}{NewPXMI}{10.9091}{37} 
\glyphat{333.224}{642.321}{NewPXMI}{7.9701}{57} 
\wordat{339.771}{643.957}{zpl-Regular-lf-t1}{10.9090}{14.6546}{list}
\wordat{357.864}{643.957}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{373.342}{643.957}{zpl-Regular-lf-t1}{10.9090}{36.4975}{distinct}
\wordat{413.278}{643.957}{zpl-Regular-lf-t1}{10.9090}{45.4215}{primitive}
\wordat{462.138}{643.957}{zpl-Regular-lf-t1}{10.9090}{53.7670}{irreducible}
\wordat{79.370}{628.185}{zpl-Regular-lf-t1}{10.9090}{31.5168}{factors}
\wordat{113.292}{628.185}{zpl-Regular-lf-t1}{10.9090}{12.8719}{up}
\wordat{128.570}{628.185}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\wordat{140.191}{628.185}{zpl-Regular-lf-t1}{10.9090}{22.4830}{sign,}
\wordat{165.143}{628.185}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{185.648}{628.185}{zpl-Regular-lf-t1}{10.9090}{16.3571}{put}
\glyphat{204.520}{628.185}{NewPXMI}{10.9091}{37} 
\glyphat{214.764}{628.185}{pxmiaX}{10.9091}{61} 
\glyphat{225.090}{636.230}{txexs}{11.4873}{206} 
\glyphat{236.502}{625.653}{NewPXMI}{7.9701}{57} 
\glyphat{241.542}{628.185}{NewPXMI}{10.9091}{37} 
\glyphat{248.656}{626.548}{NewPXMI}{7.9701}{57} 
\wordat{251.768}{628.185}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{258.268}{628.185}{zpl-Regular-lf-t1}{10.9090}{22.8465}{Each}
}
\layer{
\glyphat{283.635}{628.185}{NewPXMI}{10.9091}{37} 
\glyphat{290.749}{626.548}{NewPXMI}{7.9701}{57} 
\wordat{296.268}{628.185}{zpl-Regular-lf-t1}{10.9090}{16.1005}{has}
\wordat{314.774}{628.185}{zpl-Regular-lf-t1}{10.9090}{30.1056}{height}
\glyphat{347.505}{628.185}{NewPXMI}{10.9091}{29} 
\glyphat{356.828}{632.145}{NewPXMI}{7.9701}{36} 
\glyphat{363.390}{630.837}{NewPXMI}{6.0772}{25} 
\glyphat{368.604}{630.837}{NewPXMI}{6.0772}{150} 
\glyphat{370.367}{630.837}{NewPXMI}{6.0772}{22} 
\glyphat{375.313}{632.145}{pxsys}{7.9701}{185} 
\wordat{378.071}{632.145}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{382.056}{632.145}{pxsys}{7.9701}{186} 
\wordat{385.312}{628.185}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{390.454}{628.185}{zpl-Regular-lf-t1}{10.9090}{23.7338}{since}
\wordat{416.594}{628.185}{zpl-Regular-lf-t1}{10.9090}{11.1292}{its}
\wordat{430.128}{628.185}{zpl-Regular-lf-t1}{10.9090}{35.3869}{leading}
\wordat{467.921}{628.185}{zpl-Regular-lf-t1}{10.9090}{47.9808}{coefficient}
\wordat{79.370}{612.866}{zpl-Regular-lf-t1}{10.9090}{35.4804}{divides}
\wordat{117.583}{612.866}{zpl-Regular-lf-t1}{10.9090}{18.9655}{that}
\wordat{139.281}{612.866}{zpl-Regular-lf-t1}{10.9090}{9.5316}{of}
\wordat{151.545}{612.866}{zpl-Regular-lf-t1}{10.9090}{25.2874}{some}
\glyphat{179.782}{612.866}{NewPXMI}{10.9091}{27} 
\glyphat{186.086}{611.230}{NewPXMI}{7.9701}{56} 
\wordat{191.930}{612.866}{zpl-Regular-lf-t1}{10.9090}{18.3583}{and}
\wordat{213.021}{612.866}{zpl-Regular-lf-t1}{10.9090}{11.2882}{its}
\wordat{227.042}{612.866}{zpl-Regular-lf-t1}{10.9090}{24.0946}{roots}
\wordat{253.869}{612.866}{zpl-Regular-lf-t1}{10.9090}{22.2294}{have}
\wordat{278.831}{612.866}{zpl-Regular-lf-t1}{10.9090}{42.9517}{modulus}
\wordat{324.515}{612.866}{zpl-Regular-lf-t1}{10.9090}{8.9568}{at}
\wordat{336.205}{612.866}{zpl-Regular-lf-t1}{10.9090}{23.4657}{most}
\wordat{362.402}{612.866}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{370.278}{612.866}{pxsys}{10.9091}{184} 
\glyphat{380.227}{612.866}{NewPXMI}{10.9091}{29} 
\glyphat{389.550}{616.826}{NewPXMI}{7.9701}{22} 
\wordat{395.882}{612.866}{zpl-Regular-lf-t1}{10.9090}{2.7109}{.}
\wordat{402.540}{612.866}{zpl-Regular-lf-t1}{10.9090}{22.3162}{Take}
\wordat{427.589}{612.866}{zpl-Regular-lf-t1}{10.9090}{15.2028}{the}
\wordat{445.524}{612.866}{zpl-Regular-lf-t1}{10.9090}{54.3266}{exceptional}
\wordat{502.583}{612.866}{zpl-Regular-lf-t1}{10.9090}{13.3268}{set}
\wordat{79.370}{598.775}{zpl-Regular-lf-t1}{10.9090}{9.5353}{to}
\wordat{91.638}{598.775}{zpl-Regular-lf-t1}{10.9090}{33.4288}{consist}
\wordat{127.799}{598.775}{zpl-Regular-lf-t1}{10.9090}{9.7234}{of}
\glyphat{140.151}{598.775}{pxmiaX}{10.9091}{6} 
\glyphat{147.624}{598.775}{pxsys}{10.9091}{185} 
\glyphat{151.507}{598.775}{NewPXMI}{10.9091}{37} 
\glyphat{158.718}{598.775}{pxsys}{10.9091}{186} 
\wordat{165.226}{598.775}{zpl-Regular-lf-t1}{10.9090}{18.7277}{and}
\wordat{186.686}{598.775}{zpl-Regular-lf-t1}{10.9090}{15.5087}{the}
\wordat{204.927}{598.775}{zpl-Regular-lf-t1}{10.9090}{33.9930}{primes}
\wordat{241.652}{598.775}{zpl-Regular-lf-t1}{10.9090}{42.0128}{dividing}
\glyphat{286.398}{606.821}{txexs}{11.4873}{206} 
\glyphat{297.491}{596.244}{NewPXMI}{7.9701}{56} 
\glyphat{302.749}{598.775}{NewPXMI}{10.9091}{50} 
\glyphat{307.756}{597.139}{NewPXMI}{7.9701}{56} 
\wordat{310.868}{598.775}{zpl-Regular-lf-t1}{10.9090}{2.7654}{.}
\wordat{317.594}{598.775}{zpl-Regular-lf-t1}{10.9090}{26.1059}{Their}
\wordat{346.432}{598.775}{zpl-Regular-lf-t1}{10.9090}{39.0040}{product}
\wordat{388.168}{598.775}{zpl-Regular-lf-t1}{10.9090}{7.9092}{is}
\glyphat{399.025}{598.775}{NewPXMI}{10.9091}{29} 
\glyphat{408.348}{602.735}{NewPXMI}{7.9701}{36} 
\glyphat{414.909}{601.428}{NewPXMI}{6.0772}{25} 
\glyphat{420.123}{601.428}{NewPXMI}{6.0772}{150} 
\glyphat{421.886}{601.428}{NewPXMI}{6.0772}{22} 
\glyphat{426.833}{602.735}{pxsys}{7.9701}{185} 
\wordat{429.591}{602.735}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{433.576}{602.735}{pxsys}{7.9701}{186} 
\wordat{439.564}{598.775}{zpl-Regular-lf-t1}{10.9090}{11.9357}{by}
\wordat{454.243}{598.775}{zpl-Regular-lf-t1}{10.9090}{15.4977}{the}
\wordat{472.473}{598.775}{zpl-Regular-lf-t1}{10.9090}{43.4287}{resultant}
\wordat{79.370}{584.684}{zpl-Regular-lf-t1}{10.9090}{34.9953}{bound.}
\wordat{122.611}{584.684}{zpl-Regular-lf-t1}{10.9090}{11.8505}{At}
\wordat{138.623}{584.684}{zpl-Regular-lf-t1}{10.9090}{25.6484}{these}
\wordat{168.433}{584.684}{zpl-Regular-lf-t1}{10.9090}{34.1942}{primes}
\wordat{206.800}{584.684}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{226.562}{584.684}{zpl-Regular-lf-t1}{10.9090}{31.7684}{record}
\wordat{262.492}{584.684}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{276.434}{584.684}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\glyphat{292.751}{584.684}{NewPXMI}{10.9091}{69} 
\glyphat{298.772}{583.048}{NewPXMI}{7.9701}{63} 
\glyphat{303.654}{584.684}{pxsys}{10.9091}{185} 
\glyphat{307.538}{584.684}{NewPXMI}{10.9091}{37} 
\glyphat{314.652}{583.048}{NewPXMI}{7.9701}{57} 
\glyphat{317.764}{584.684}{pxsys}{10.9091}{186} 
\wordat{325.703}{584.684}{zpl-Regular-lf-t1}{10.9090}{55.1801}{determines}
\wordat{385.045}{584.684}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{404.807}{584.684}{zpl-Regular-lf-t1}{10.9090}{51.1743}{valuations}
\wordat{460.143}{584.684}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{474.085}{584.684}{zpl-Regular-lf-t1}{10.9090}{27.1505}{every}
\glyphat{505.616}{584.684}{NewPXMI}{10.9091}{27} 
\glyphat{511.920}{583.048}{NewPXMI}{7.9701}{56} 
\wordat{515.033}{584.684}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{79.370}{570.593}{zpl-Regular-lf-t1}{10.9090}{50.4364}{Elsewhere}
\wordat{132.536}{570.593}{zpl-Regular-lf-t1}{10.9090}{9.1281}{at}
\wordat{144.383}{570.593}{zpl-Regular-lf-t1}{10.9090}{23.9142}{most}
\wordat{171.026}{570.593}{zpl-Regular-lf-t1}{10.9090}{17.7588}{one}
\glyphat{191.614}{570.593}{NewPXMI}{10.9091}{37} 
\glyphat{198.728}{568.957}{NewPXMI}{7.9701}{57} 
\wordat{204.564}{570.593}{zpl-Regular-lf-t1}{10.9090}{42.1814}{vanishes}
\wordat{249.475}{570.593}{zpl-Regular-lf-t1}{10.9090}{38.4572}{modulo}
\glyphat{290.981}{570.593}{NewPXMI}{10.9091}{63} 
}
\layer{
\wordat{296.981}{570.593}{zpl-Regular-lf-t1}{10.9090}{2.7627}{.}
\wordat{303.678}{570.593}{zpl-Regular-lf-t1}{10.9090}{8.5976}{A}
\wordat{315.005}{570.593}{zpl-Regular-lf-t1}{10.9090}{27.4284}{blank}
\wordat{345.152}{570.593}{zpl-Regular-lf-t1}{10.9090}{31.5504}{record}
\wordat{379.432}{570.593}{zpl-Regular-lf-t1}{10.9090}{21.9250}{then}
\wordat{404.076}{570.593}{zpl-Regular-lf-t1}{10.9090}{31.5172}{passes}
\wordat{438.311}{570.593}{zpl-Regular-lf-t1}{10.9090}{11.9571}{all}
\wordat{452.998}{570.593}{zpl-Regular-lf-t1}{10.9090}{21.7040}{tests}
\wordat{477.431}{570.593}{zpl-Regular-lf-t1}{10.9090}{38.4792}{because}
\wordat{79.370}{556.502}{zpl-Regular-lf-t1}{10.9090}{15.3251}{the}
\wordat{97.417}{556.502}{zpl-Regular-lf-t1}{10.9090}{51.1020}{thresholds}
\wordat{151.230}{556.502}{zpl-Regular-lf-t1}{10.9090}{15.0191}{are}
\wordat{168.971}{556.502}{zpl-Regular-lf-t1}{10.9090}{9.0289}{at}
\wordat{180.711}{556.502}{zpl-Regular-lf-t1}{10.9090}{21.9274}{least}
\wordat{205.349}{556.502}{zpl-Regular-lf-t1}{10.9090}{20.9436}{two,}
\wordat{229.014}{556.502}{zpl-Regular-lf-t1}{10.9090}{27.0759}{while}
\wordat{258.812}{556.502}{zpl-Regular-lf-t1}{10.9090}{5.4655}{a}
\wordat{266.988}{556.502}{zpl-Regular-lf-t1}{10.9090}{45.8224}{nonblank}
\wordat{315.532}{556.502}{zpl-Regular-lf-t1}{10.9090}{31.2078}{record}
\wordat{349.462}{556.502}{zpl-Regular-lf-t1}{10.9090}{40.9582}{specifies}
\wordat{393.131}{556.502}{zpl-Regular-lf-t1}{10.9090}{15.3251}{the}
\wordat{411.178}{556.502}{zpl-Regular-lf-t1}{10.9090}{39.0999}{relevant}
\wordat{453.000}{556.502}{zpl-Regular-lf-t1}{10.9090}{27.5896}{factor}
\wordat{483.300}{556.502}{zpl-Regular-lf-t1}{10.9090}{18.5060}{and}
\wordat{504.528}{556.502}{zpl-Regular-lf-t1}{10.9090}{11.3791}{its}
\wordat{79.065}{542.411}{zpl-Regular-lf-t1}{10.9090}{47.8758}{valuation.}
\wordat{130.880}{542.411}{zpl-Regular-lf-t1}{10.9090}{24.0461}{Thus}
\wordat{157.664}{542.411}{zpl-Regular-lf-t1}{10.9090}{36.5562}{passing}
\wordat{196.947}{542.411}{zpl-Regular-lf-t1}{10.9090}{15.1722}{the}
\wordat{214.846}{542.411}{zpl-Regular-lf-t1}{10.9090}{23.6782}{sieve}
\wordat{241.252}{542.411}{zpl-Regular-lf-t1}{10.9090}{7.7376}{is}
\wordat{251.716}{542.411}{zpl-Regular-lf-t1}{10.9090}{5.4109}{a}
\wordat{259.854}{542.411}{zpl-Regular-lf-t1}{10.9090}{43.1250}{bounded}
\wordat{305.717}{542.411}{zpl-Regular-lf-t1}{10.9090}{40.1165}{function}
\wordat{348.561}{542.411}{zpl-Regular-lf-t1}{10.9090}{9.5124}{of}
\wordat{360.801}{542.411}{zpl-Regular-lf-t1}{10.9090}{15.1722}{the}
\wordat{378.700}{542.411}{zpl-Regular-lf-t1}{10.9090}{33.6018}{record.}
\wordat{416.252}{542.411}{zpl-Regular-lf-t1}{10.9090}{11.7633}{Its}
\wordat{430.742}{542.411}{zpl-Regular-lf-t1}{10.9090}{55.0831}{expectation}
\wordat{488.552}{542.411}{zpl-Regular-lf-t1}{10.9090}{9.4474}{in}
\wordat{500.738}{542.411}{zpl-Regular-lf-t1}{10.9090}{15.1722}{the}
\wordat{79.370}{528.320}{zpl-Regular-lf-t1}{10.9090}{62.5687}{independent}
\wordat{145.177}{528.320}{zpl-Regular-lf-t1}{10.9090}{23.0557}{local}
\wordat{171.482}{528.320}{zpl-Regular-lf-t1}{10.9090}{31.2677}{model}
\wordat{205.987}{528.320}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\glyphat{217.182}{528.320}{pxmiaX}{10.9091}{83} 
\glyphat{225.931}{528.320}{pxsys}{10.9091}{185} 
\wordat{229.706}{528.320}{zpl-Bold-lf-t1}{10.9090}{6.0655}{F}
\glyphat{236.098}{528.320}{NewPXMI}{10.9091}{150} 
\wordat{240.866}{528.320}{zpl-Bold-lf-t1}{10.9090}{6.6655}{k}
\glyphat{247.531}{528.320}{pxsys}{10.9091}{186} 
\wordat{254.543}{528.320}{zpl-Regular-lf-t1}{10.9090}{24.7025}{since}
\wordat{282.484}{528.320}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{297.772}{528.320}{zpl-Regular-lf-t1}{10.9090}{32.8032}{factors}
\wordat{333.814}{528.320}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{346.254}{528.320}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{355.056}{528.320}{zpl-Regular-lf-t1}{10.9090}{27.0838}{given}
\wordat{385.378}{528.320}{zpl-Regular-lf-t1}{10.9090}{29.4761}{prime}
\wordat{418.092}{528.320}{zpl-Regular-lf-t1}{10.9090}{15.2888}{are}
\wordat{436.619}{528.320}{zpl-Regular-lf-t1}{10.9090}{48.0142}{evaluated}
\wordat{487.871}{528.320}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{500.311}{528.320}{zpl-Regular-lf-t1}{10.9090}{15.5894}{the}
\wordat{79.370}{514.229}{zpl-Regular-lf-t1}{10.9090}{24.9382}{same}
\wordat{107.035}{514.229}{zpl-Regular-lf-t1}{10.9090}{22.6037}{local}
\wordat{132.366}{514.229}{zpl-Regular-lf-t1}{10.9090}{28.3200}{point.}
\wordat{79.370}{483.783}{zpl-Bold-lf-t1}{11.9550}{8.9664}{7.}
\wordat{94.553}{483.783}{zpl-Bold-lf-t1}{11.9550}{9.3011}{A}
\wordat{106.843}{483.783}{zpl-Bold-lf-t1}{11.9550}{28.5490}{finite}
\wordat{138.381}{483.783}{zpl-Bold-lf-t1}{11.9550}{27.5926}{sieve}
\wordat{168.962}{483.783}{zpl-Bold-lf-t1}{11.9550}{20.5869}{and}
\wordat{192.538}{483.783}{zpl-Bold-lf-t1}{11.9550}{17.5024}{the}
\wordat{213.029}{483.783}{zpl-Bold-lf-t1}{11.9550}{45.3461}{uniform}
\wordat{261.364}{483.783}{zpl-Bold-lf-t1}{11.9550}{45.4059}{theorem}
\wordat{79.032}{462.718}{zpl-Regular-lf-t1}{10.9090}{18.2801}{The}
\wordat{100.042}{462.718}{zpl-Regular-lf-t1}{10.9090}{95.0586}{inclusion\char21{}exclusion}
\wordat{197.820}{462.718}{zpl-Regular-lf-t1}{10.9090}{21.1302}{here}
\wordat{221.680}{462.718}{zpl-Regular-lf-t1}{10.9090}{18.6404}{will}
\wordat{243.040}{462.718}{zpl-Regular-lf-t1}{10.9090}{11.2695}{be}
\wordat{257.039}{462.718}{zpl-Regular-lf-t1}{10.9090}{46.6940}{truncated}
\wordat{306.452}{462.718}{zpl-Regular-lf-t1}{10.9090}{21.2940}{only}
\wordat{330.476}{462.718}{zpl-Regular-lf-t1}{10.9090}{9.0199}{at}
\wordat{342.215}{462.718}{zpl-Regular-lf-t1}{10.9090}{24.6683}{good}
\wordat{369.613}{462.718}{zpl-Regular-lf-t1}{10.9090}{36.2872}{primes.}
\wordat{409.832}{462.718}{zpl-Regular-lf-t1}{10.9090}{46.0497}{Consider,}
\wordat{458.612}{462.718}{zpl-Regular-lf-t1}{10.9090}{13.7483}{for}
\wordat{475.090}{462.718}{zpl-Regular-lf-t1}{10.9090}{42.1840}{instance,}
\wordat{79.370}{448.627}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{96.647}{448.627}{zpl-Regular-lf-t1}{10.9090}{43.6296}{primitive}
\wordat{142.553}{448.627}{zpl-Regular-lf-t1}{10.9090}{44.9767}{separable}
\wordat{189.807}{448.627}{zpl-Regular-lf-t1}{10.9090}{58.6397}{polynomials}
\glyphat{250.949}{448.627}{NewPXMI}{10.9091}{27} 
\glyphat{257.253}{446.991}{NewPXMI}{7.9701}{63} 
\glyphat{262.135}{448.627}{pxsys}{10.9091}{185} 
\glyphat{265.691}{448.627}{NewPXMI}{10.9091}{41} 
\glyphat{273.055}{448.627}{pxsys}{10.9091}{186} 
\glyphat{279.862}{448.627}{pxmiaX}{10.9091}{61} 
\glyphat{289.975}{448.627}{NewPXMI}{10.9091}{41} 
\wordat{297.333}{452.587}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{303.246}{448.627}{pxsys}{10.9091}{184} 
\glyphat{312.301}{448.627}{NewPXMI}{10.9091}{63} 
}
\layer{
\wordat{318.301}{452.587}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\wordat{325.064}{448.627}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{345.662}{448.627}{NewPXMI}{10.9091}{29} 
\glyphat{357.858}{448.627}{pxmiaX}{10.9091}{61} 
\glyphat{368.517}{448.627}{NewPXMI}{10.9091}{63} 
\wordat{374.512}{452.587}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{380.424}{448.627}{pxsys}{10.9091}{0} 
\wordat{389.151}{448.627}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{396.887}{448.627}{zpl-Regular-lf-t1}{10.9090}{9.8784}{as}
\glyphat{409.372}{448.627}{NewPXMI}{10.9091}{63} 
\wordat{417.652}{448.627}{zpl-Regular-lf-t1}{10.9090}{21.5315}{runs}
\wordat{441.461}{448.627}{zpl-Regular-lf-t1}{10.9090}{38.5514}{through}
\wordat{482.289}{448.627}{zpl-Regular-lf-t1}{10.9090}{35.5259}{primes.}
\wordat{79.370}{432.881}{zpl-Regular-lf-t1}{10.9090}{15.8013}{For}
\wordat{97.887}{432.881}{zpl-Regular-lf-t1}{10.9090}{26.1709}{every}
\wordat{126.785}{432.881}{zpl-Regular-lf-t1}{10.9090}{40.4156}{multiple}
\wordat{169.916}{432.881}{zpl-Regular-lf-t1}{10.9090}{9.4357}{of}
\glyphat{182.402}{432.881}{NewPXMI}{10.9091}{63} 
\wordat{191.123}{432.881}{zpl-Regular-lf-t1}{10.9090}{9.3713}{in}
\glyphat{203.214}{432.881}{pxsys}{10.9091}{187} 
\wordat{207.032}{432.881}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{212.814}{432.881}{NewPXMI}{10.9091}{150} 
\glyphat{217.799}{432.881}{NewPXMI}{10.9091}{29} 
\glyphat{226.963}{432.881}{pxsys}{10.9091}{188} 
\wordat{230.778}{432.881}{zpl-Regular-lf-t1}{10.9090}{2.6836}{,}
\wordat{236.188}{432.881}{zpl-Regular-lf-t1}{10.9090}{15.0498}{the}
\wordat{253.954}{432.881}{zpl-Regular-lf-t1}{10.9090}{33.1483}{integer}
\glyphat{289.930}{432.881}{NewPXMI}{10.9091}{49} 
\glyphat{298.559}{432.881}{pxmiaX}{10.9091}{61} 
\glyphat{309.217}{432.881}{NewPXMI}{10.9091}{63} 
\wordat{315.212}{436.841}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{322.955}{432.881}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{333.523}{442.483}{pxsys}{10.9091}{112} 
\glyphat{341.814}{432.881}{NewPXMI}{10.9091}{29} 
\wordat{353.698}{432.881}{zpl-Regular-lf-t1}{10.9090}{37.2811}{satisfies}
\glyphat{393.809}{432.881}{NewPXMI}{10.9091}{49} 
\wordat{399.405}{436.841}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{406.919}{432.881}{pxsys}{10.9091}{106} 
\glyphat{413.334}{432.881}{NewPXMI}{10.9091}{27} 
\glyphat{419.635}{431.245}{NewPXMI}{7.9701}{63} 
\glyphat{424.517}{432.881}{pxsys}{10.9091}{185} 
\glyphat{428.510}{432.881}{NewPXMI}{10.9091}{61} 
\glyphat{435.121}{432.881}{pxsys}{10.9091}{186} 
\wordat{438.895}{432.881}{zpl-Regular-lf-t1}{10.9090}{2.6836}{.}
\wordat{445.518}{432.881}{zpl-Regular-lf-t1}{10.9090}{17.9696}{The}
\wordat{466.204}{432.881}{zpl-Regular-lf-t1}{10.9090}{15.4470}{left}
\wordat{484.377}{432.881}{zpl-Regular-lf-t1}{10.9090}{19.3759}{side}
\wordat{506.469}{432.881}{zpl-Regular-lf-t1}{10.9090}{9.4357}{of}
\wordat{79.010}{418.790}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{82.643}{418.790}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.6}
\wordat{96.279}{418.790}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{102.575}{418.790}{zpl-Regular-lf-t1}{10.9090}{21.8950}{with}
\glyphat{127.245}{418.790}{NewPXMI}{10.9091}{68} 
\glyphat{136.889}{418.790}{pxmiaX}{10.9091}{61} 
\wordat{147.220}{418.790}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{155.333}{418.790}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{165.639}{418.790}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{177.132}{418.790}{zpl-Regular-lf-t1}{10.9090}{21.4353}{least}
\glyphat{201.556}{418.790}{NewPXMI}{10.9091}{63} 
\wordat{207.556}{422.750}{zpl-Regular-lf-t1}{7.9700}{3.9850}{3}
\glyphat{214.321}{418.790}{pxsys}{10.9091}{0} 
\wordat{223.899}{418.790}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{232.386}{418.790}{pxsys}{10.9091}{16} 
\glyphat{243.045}{418.790}{NewPXMI}{10.9091}{29} 
\wordat{252.205}{422.750}{zpl-Regular-lf-t1}{7.9700}{3.9851}{3}
\glyphat{256.190}{422.750}{pxsys}{7.9701}{157} 
\wordat{260.048}{422.750}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\wordat{264.531}{418.790}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{269.876}{418.790}{zpl-Regular-lf-t1}{10.9090}{42.7850}{although}
\wordat{315.320}{418.790}{zpl-Regular-lf-t1}{10.9090}{9.9055}{ht}
\glyphat{325.225}{418.790}{pxsys}{10.9091}{185} 
\glyphat{329.218}{418.790}{NewPXMI}{10.9091}{27} 
\glyphat{335.523}{417.154}{NewPXMI}{7.9701}{63} 
\glyphat{340.405}{418.790}{pxsys}{10.9091}{186} 
\glyphat{347.212}{418.790}{pxsys}{10.9091}{20} 
\glyphat{358.416}{418.790}{NewPXMI}{10.9091}{29} 
\wordat{367.574}{422.750}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{372.057}{418.790}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{378.643}{418.790}{zpl-Regular-lf-t1}{10.9090}{20.4196}{This}
\wordat{401.735}{418.790}{zpl-Regular-lf-t1}{10.9090}{39.3853}{explains}
\wordat{443.782}{418.790}{zpl-Regular-lf-t1}{10.9090}{21.4567}{both}
\wordat{467.901}{418.790}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{485.552}{418.790}{zpl-Regular-lf-t1}{10.9090}{18.2921}{role}
\wordat{506.506}{418.790}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{79.370}{404.699}{zpl-Regular-lf-t1}{10.9090}{18.1527}{bad}
\wordat{100.250}{404.699}{zpl-Regular-lf-t1}{10.9090}{33.5237}{primes}
\wordat{136.501}{404.699}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{148.752}{404.699}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{166.774}{404.699}{zpl-Regular-lf-t1}{10.9090}{39.5782}{uniform}
\wordat{209.079}{404.699}{zpl-Regular-lf-t1}{10.9090}{40.8873}{problem}
\wordat{252.694}{404.699}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{273.890}{404.699}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{291.912}{404.699}{zpl-Regular-lf-t1}{10.9090}{58.3310}{dependence}
\wordat{352.970}{404.699}{zpl-Regular-lf-t1}{10.9090}{12.3055}{on}
\glyphat{368.221}{404.699}{NewPXMI}{10.9091}{27} 
\wordat{377.450}{404.699}{zpl-Regular-lf-t1}{10.9090}{9.5237}{in}
\wordat{389.701}{404.699}{zpl-Regular-lf-t1}{10.9090}{43.3855}{Theorem}
\wordat{435.814}{404.699}{zpl-Regular-lf-t1}{10.9090}{7.7346}{C}
\wordat{443.548}{404.699}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{379.649}{zpl-Bold-lf-t1}{10.9090}{16.3636}{7.1.}
}
\layer{
\wordat{101.188}{379.649}{zpl-Bold-lf-t1}{10.9090}{26.6618}{Local}
\wordat{130.577}{379.649}{zpl-Bold-lf-t1}{10.9090}{33.9164}{classes}
\wordat{79.370}{361.573}{zpl-Regular-lf-t1}{10.9090}{15.6172}{Let}
\glyphat{97.711}{361.573}{pxsys}{10.9091}{80} 
\wordat{109.532}{361.573}{zpl-Regular-lf-t1}{10.9090}{11.3820}{be}
\wordat{123.638}{361.573}{zpl-Regular-lf-t1}{10.9090}{27.9367}{finite,}
\glyphat{154.407}{361.573}{NewPXMI}{10.9091}{38} 
\glyphat{166.582}{361.573}{pxmiaX}{10.9091}{61} 
\glyphat{176.912}{361.573}{pxsys}{10.9091}{80} 
\glyphat{188.422}{361.573}{pxsys}{10.9091}{92} 
\glyphat{198.229}{361.573}{pxmiaX}{10.9091}{6} 
\glyphat{205.702}{361.573}{pxsys}{10.9091}{185} 
\glyphat{209.694}{361.573}{NewPXMI}{10.9091}{27} 
\glyphat{216.196}{361.573}{pxsys}{10.9091}{186} 
\wordat{222.698}{361.573}{zpl-Regular-lf-t1}{10.9090}{18.6723}{and}
\glyphat{244.203}{361.573}{NewPXMI}{10.9091}{37} 
\glyphat{254.447}{361.573}{pxmiaX}{10.9091}{61} 
\glyphat{264.778}{361.573}{pxsys}{10.9091}{80} 
\glyphat{276.287}{361.573}{pxsys}{10.9091}{110} 
\glyphat{284.087}{361.573}{NewPXMI}{10.9091}{38} 
\wordat{293.233}{361.573}{zpl-Regular-lf-t1}{10.9090}{2.7573}{.}
\wordat{299.928}{361.573}{zpl-Regular-lf-t1}{10.9090}{7.3895}{If}
\glyphat{310.367}{361.573}{NewPXMI}{10.9091}{63} 
\wordat{316.367}{365.533}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{323.573}{361.573}{zpl-Regular-lf-t1}{10.9090}{36.0872}{divides}
\wordat{362.384}{361.573}{zpl-Regular-lf-t1}{10.9090}{15.4628}{the}
\wordat{380.571}{361.573}{zpl-Regular-lf-t1}{10.9090}{36.2306}{content}
\wordat{419.526}{361.573}{zpl-Regular-lf-t1}{10.9090}{9.6946}{of}
\glyphat{432.158}{361.573}{NewPXMI}{10.9091}{27} 
\wordat{441.383}{361.573}{zpl-Regular-lf-t1}{10.9090}{13.8857}{for}
\wordat{457.993}{361.573}{zpl-Regular-lf-t1}{10.9090}{25.7198}{some}
\glyphat{486.764}{361.573}{NewPXMI}{10.9091}{63} 
\glyphat{495.797}{361.573}{pxsys}{10.9091}{50} 
\glyphat{505.419}{361.573}{pxsys}{10.9091}{80} 
\wordat{514.512}{361.573}{zpl-Regular-lf-t1}{10.9090}{2.7573}{,}
\wordat{79.370}{347.482}{zpl-Regular-lf-t1}{10.9090}{21.9821}{both}
\wordat{104.068}{347.482}{zpl-Regular-lf-t1}{10.9090}{47.9949}{quantities}
\wordat{154.780}{347.482}{zpl-Regular-lf-t1}{10.9090}{9.4413}{to}
\wordat{166.948}{347.482}{zpl-Regular-lf-t1}{10.9090}{11.3032}{be}
\wordat{180.968}{347.482}{zpl-Regular-lf-t1}{10.9090}{48.6192}{compared}
\wordat{232.303}{347.482}{zpl-Regular-lf-t1}{10.9090}{34.6544}{vanish.}
\wordat{270.889}{347.482}{zpl-Regular-lf-t1}{10.9090}{49.0682}{Excluding}
\wordat{322.685}{347.482}{zpl-Regular-lf-t1}{10.9090}{19.1454}{that}
\wordat{344.558}{347.482}{zpl-Regular-lf-t1}{10.9090}{22.9679}{case,}
\wordat{370.242}{347.482}{zpl-Regular-lf-t1}{10.9090}{15.3557}{the}
\wordat{388.314}{347.482}{zpl-Regular-lf-t1}{10.9090}{26.0785}{event}
\glyphat{417.440}{347.482}{NewPXMI}{10.9091}{63} 
\wordat{423.440}{351.442}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{430.953}{347.482}{pxsys}{10.9091}{106} 
\glyphat{437.368}{347.482}{NewPXMI}{10.9091}{27} 
\glyphat{443.869}{347.482}{pxsys}{10.9091}{185} 
\glyphat{447.862}{347.482}{NewPXMI}{10.9091}{61} 
\glyphat{454.473}{347.482}{pxsys}{10.9091}{186} 
\wordat{460.963}{347.482}{zpl-Regular-lf-t1}{10.9090}{7.8312}{is}
\wordat{471.510}{347.482}{zpl-Regular-lf-t1}{10.9090}{5.4764}{a}
\wordat{479.703}{347.482}{zpl-Regular-lf-t1}{10.9090}{36.1988}{disjoint}
\wordat{79.370}{333.391}{zpl-Regular-lf-t1}{10.9090}{27.8391}{union}
\wordat{109.935}{333.391}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{122.070}{333.391}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{133.626}{333.391}{zpl-Regular-lf-t1}{10.9090}{23.1351}{most}
\glyphat{159.818}{333.391}{NewPXMI}{10.9091}{51} 
\wordat{168.330}{333.391}{zpl-Regular-lf-t1}{10.9090}{35.0876}{residue}
\wordat{206.144}{333.391}{zpl-Regular-lf-t1}{10.9090}{34.5958}{classes,}
\wordat{243.476}{333.391}{zpl-Regular-lf-t1}{10.9090}{21.4353}{each}
\wordat{267.638}{333.391}{zpl-Regular-lf-t1}{10.9090}{37.2044}{modulo}
\glyphat{307.902}{333.391}{NewPXMI}{10.9091}{63} 
\wordat{316.633}{333.391}{zpl-Regular-lf-t1}{10.9090}{10.0602}{or}
\glyphat{329.751}{333.391}{NewPXMI}{10.9091}{63} 
\wordat{335.751}{337.351}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{340.234}{333.391}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{346.852}{333.391}{zpl-Regular-lf-t1}{10.9090}{35.8039}{Indeed,}
\wordat{385.392}{333.391}{zpl-Regular-lf-t1}{10.9090}{6.6711}{if}
\glyphat{395.118}{333.391}{NewPXMI}{10.9091}{63} 
\wordat{403.848}{333.391}{zpl-Regular-lf-t1}{10.9090}{34.9807}{divides}
\wordat{441.555}{333.391}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{459.280}{333.391}{zpl-Regular-lf-t1}{10.9090}{37.7924}{content,}
\wordat{499.810}{333.391}{zpl-Regular-lf-t1}{10.9090}{16.1006}{use}
\wordat{79.370}{319.300}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{96.935}{319.300}{zpl-Regular-lf-t1}{10.9090}{23.7445}{roots}
\wordat{123.246}{319.300}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{135.219}{319.300}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{152.774}{319.300}{zpl-Regular-lf-t1}{10.9090}{38.8080}{nonzero}
\wordat{194.148}{319.300}{zpl-Regular-lf-t1}{10.9090}{54.1174}{polynomial}
\glyphat{251.050}{319.300}{NewPXMI}{10.9091}{27} 
\glyphat{257.552}{319.300}{pxsys}{10.9091}{157} 
\glyphat{263.159}{319.300}{NewPXMI}{10.9091}{63} 
\wordat{272.192}{319.300}{zpl-Regular-lf-t1}{10.9090}{22.2545}{mod}
\glyphat{297.806}{319.300}{NewPXMI}{10.9091}{63} 
\wordat{303.801}{319.300}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{310.355}{319.300}{zpl-Regular-lf-t1}{10.9090}{49.5203}{Otherwise}
\wordat{362.441}{319.300}{zpl-Regular-lf-t1}{10.9090}{24.3432}{there}
\wordat{389.350}{319.300}{zpl-Regular-lf-t1}{10.9090}{14.6893}{are}
\wordat{406.605}{319.300}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{418.001}{319.300}{zpl-Regular-lf-t1}{10.9090}{23.1352}{most}
\glyphat{444.031}{319.300}{NewPXMI}{10.9091}{51} 
\wordat{452.381}{319.300}{zpl-Regular-lf-t1}{10.9090}{23.7552}{roots}
\wordat{478.702}{319.300}{zpl-Regular-lf-t1}{10.9090}{37.2044}{modulo}
\glyphat{79.697}{305.209}{NewPXMI}{10.9091}{63} 
\wordat{85.697}{305.209}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.362}{305.209}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
}
\layer{
\wordat{111.148}{305.209}{zpl-Regular-lf-t1}{10.9090}{21.8727}{each}
\wordat{135.748}{305.209}{zpl-Regular-lf-t1}{10.9090}{19.6146}{root}
\glyphat{158.308}{305.209}{NewPXMI}{10.9091}{65} 
\wordat{165.933}{305.209}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{183.955}{305.209}{zpl-Regular-lf-t1}{10.9090}{56.0182}{congruence}
\glyphat{208.432}{280.159}{NewPXMI}{10.9091}{27} 
\glyphat{214.934}{280.159}{pxsys}{10.9091}{185} 
\glyphat{218.927}{280.159}{NewPXMI}{10.9091}{65} 
\glyphat{226.247}{280.159}{pxsys}{10.9091}{184} 
\glyphat{236.294}{280.159}{NewPXMI}{10.9091}{63} 
\glyphat{242.403}{280.159}{NewPXMI}{10.9091}{69} 
\glyphat{248.403}{280.159}{pxsys}{10.9091}{186} 
\glyphat{255.210}{280.159}{pxsys}{10.9091}{17} 
\glyphat{265.759}{280.159}{NewPXMI}{10.9091}{27} 
\glyphat{272.261}{280.159}{pxsys}{10.9091}{185} 
\glyphat{276.254}{280.159}{NewPXMI}{10.9091}{65} 
\glyphat{281.152}{280.159}{pxsys}{10.9091}{186} 
\glyphat{287.348}{280.159}{pxsys}{10.9091}{184} 
\glyphat{297.396}{280.159}{NewPXMI}{10.9091}{63} 
\glyphat{303.505}{280.159}{NewPXMI}{10.9091}{69} 
\glyphat{309.723}{280.159}{NewPXMI}{10.9091}{27} 
\glyphat{316.229}{284.664}{pxsys}{7.9701}{48} 
\glyphat{319.237}{280.159}{pxsys}{10.9091}{185} 
\glyphat{323.230}{280.159}{NewPXMI}{10.9091}{65} 
\glyphat{328.128}{280.159}{pxsys}{10.9091}{186} 
\glyphat{342.812}{280.159}{pxsys}{10.9091}{185} 
\wordat{346.586}{280.159}{zpl-Regular-lf-t1}{10.9090}{22.2545}{mod}
\glyphat{372.801}{280.159}{NewPXMI}{10.9091}{63} 
\wordat{378.804}{284.664}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{383.288}{280.159}{pxsys}{10.9091}{186} 
\wordat{496.099}{280.159}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(7.1)}
\wordat{79.370}{255.109}{zpl-Regular-lf-t1}{10.9090}{16.6920}{has}
\wordat{98.789}{255.109}{zpl-Regular-lf-t1}{10.9090}{28.4406}{either}
\wordat{129.956}{255.109}{zpl-Regular-lf-t1}{10.9090}{24.0515}{zero,}
\wordat{156.734}{255.109}{zpl-Regular-lf-t1}{10.9090}{17.8114}{one}
\wordat{177.272}{255.109}{zpl-Regular-lf-t1}{10.9090}{10.4297}{or}
\wordat{190.417}{255.109}{zpl-Regular-lf-t1}{10.9090}{11.9925}{all}
\glyphat{205.465}{255.109}{NewPXMI}{10.9091}{63} 
\wordat{214.188}{255.109}{zpl-Regular-lf-t1}{10.9090}{40.0009}{possible}
\wordat{256.915}{255.109}{zpl-Regular-lf-t1}{10.9090}{21.3360}{lifts.}
\wordat{282.186}{255.109}{zpl-Regular-lf-t1}{10.9090}{10.1859}{In}
\wordat{295.088}{255.109}{zpl-Regular-lf-t1}{10.9090}{15.5393}{the}
\wordat{313.353}{255.109}{zpl-Regular-lf-t1}{10.9090}{16.9136}{last}
\wordat{332.994}{255.109}{zpl-Regular-lf-t1}{10.9090}{20.4715}{case}
\wordat{356.192}{255.109}{zpl-Regular-lf-t1}{10.9090}{17.8114}{one}
\wordat{376.719}{255.109}{zpl-Regular-lf-t1}{10.9090}{23.0872}{class}
\wordat{402.532}{255.109}{zpl-Regular-lf-t1}{10.9090}{38.5711}{modulo}
\glyphat{444.155}{255.109}{NewPXMI}{10.9091}{63} 
\wordat{452.878}{255.109}{zpl-Regular-lf-t1}{10.9090}{39.0255}{suffices.}
\wordat{495.838}{255.109}{zpl-Regular-lf-t1}{10.9090}{11.8041}{At}
\wordat{510.369}{255.109}{zpl-Regular-lf-t1}{10.9090}{5.5418}{a}
\wordat{79.370}{241.018}{zpl-Regular-lf-t1}{10.9090}{24.6437}{good}
\wordat{106.741}{241.018}{zpl-Regular-lf-t1}{10.9090}{28.8982}{prime}
\wordat{138.366}{241.018}{zpl-Regular-lf-t1}{10.9090}{26.6073}{every}
\wordat{167.701}{241.018}{zpl-Regular-lf-t1}{10.9090}{19.6146}{root}
\wordat{190.043}{241.018}{zpl-Regular-lf-t1}{10.9090}{18.2727}{lifts}
\wordat{211.043}{241.018}{zpl-Regular-lf-t1}{10.9090}{42.9819}{uniquely}
\wordat{252.879}{241.018}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{258.334}{241.018}{zpl-Regular-lf-t1}{10.9090}{10.5818}{so}
\glyphat{271.752}{241.018}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{278.205}{239.382}{NewPXMI}{7.9701}{27} 
\glyphat{283.454}{241.018}{pxsys}{10.9091}{185} 
\glyphat{287.556}{241.018}{NewPXMI}{10.9091}{63} 
\wordat{293.555}{244.978}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{298.039}{241.018}{pxsys}{10.9091}{186} 
\glyphat{304.846}{241.018}{pxmiaX}{10.9091}{61} 
\glyphat{315.286}{241.018}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{321.735}{239.382}{NewPXMI}{7.9701}{27} 
\glyphat{326.983}{241.018}{pxsys}{10.9091}{185} 
\glyphat{331.085}{241.018}{NewPXMI}{10.9091}{63} 
\glyphat{337.085}{241.018}{pxsys}{10.9091}{186} 
\glyphat{343.892}{241.018}{pxsys}{10.9091}{20} 
\glyphat{355.205}{241.018}{NewPXMI}{10.9091}{51} 
\wordat{360.987}{241.018}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{226.927}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\glyphat{110.954}{226.927}{NewPXMI}{10.9091}{46} 
\glyphat{121.787}{226.927}{pxmiaX}{10.9091}{61} 
\glyphat{132.113}{236.528}{pxsys}{10.9091}{112} 
\glyphat{140.403}{226.927}{NewPXMI}{10.9091}{29} 
\wordat{152.294}{226.927}{zpl-Regular-lf-t1}{10.9090}{46.6582}{introduce}
\wordat{201.679}{226.927}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{219.701}{226.927}{zpl-Regular-lf-t1}{10.9090}{24.9055}{finite}
\wordat{247.334}{226.927}{zpl-Regular-lf-t1}{10.9090}{20.8364}{sum}
\glyphat{187.687}{196.872}{pxsys}{10.9091}{68} 
\glyphat{197.938}{195.236}{NewPXMI}{7.9701}{27} 
\glyphat{203.186}{196.872}{pxsys}{10.9091}{185} 
\glyphat{207.070}{196.872}{NewPXMI}{10.9091}{37} 
\glyphat{214.608}{196.872}{NewPXMI}{10.9091}{150} 
\glyphat{219.593}{196.872}{NewPXMI}{10.9091}{29} 
\glyphat{228.757}{196.872}{pxsys}{10.9091}{186} 
\glyphat{235.553}{196.872}{pxmiaX}{10.9091}{61} 
\glyphat{247.207}{208.632}{txexs}{11.4873}{213} 
\glyphat{245.727}{183.521}{NewPXMI}{7.9701}{42} 
\glyphat{252.565}{183.521}{pxsys}{7.9701}{18} 
\glyphat{258.455}{183.521}{NewPXMI}{7.9701}{37} 
\glyphat{265.651}{196.872}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{272.105}{195.236}{NewPXMI}{7.9701}{27} 
\glyphat{277.353}{196.872}{pxsys}{10.9091}{185} 
\glyphat{281.237}{196.872}{NewPXMI}{10.9091}{49} 
\glyphat{286.833}{196.872}{pxsys}{10.9091}{185} 
}
\layer{
\glyphat{290.389}{196.872}{NewPXMI}{10.9091}{42} 
\glyphat{299.749}{196.872}{pxsys}{10.9091}{186} 
\wordat{303.524}{201.378}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{308.007}{196.872}{pxsys}{10.9091}{186} 
\wordat{313.603}{196.872}{zpl-Regular-lf-t1}{10.9090}{19.1564}{min}
\glyphat{333.675}{213.086}{txexs}{11.4873}{18} 
\glyphat{346.530}{204.258}{NewPXMI}{10.9091}{46} 
\glyphat{339.450}{189.296}{NewPXMI}{10.9091}{49} 
\glyphat{345.046}{189.296}{pxsys}{10.9091}{185} 
\glyphat{348.603}{189.296}{NewPXMI}{10.9091}{42} 
\glyphat{357.963}{189.296}{pxsys}{10.9091}{186} 
\glyphat{363.260}{196.872}{NewPXMI}{10.9091}{150} 
\glyphat{378.186}{204.258}{NewPXMI}{10.9091}{29} 
\glyphat{369.328}{188.944}{NewPXMI}{10.9091}{49} 
\glyphat{374.924}{188.944}{pxsys}{10.9091}{185} 
\glyphat{378.481}{188.944}{NewPXMI}{10.9091}{42} 
\glyphat{387.841}{188.944}{pxsys}{10.9091}{186} 
\wordat{391.615}{192.096}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{397.523}{213.086}{txexs}{11.4873}{19} 
\glyphat{404.675}{196.872}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{153.985}{zpl-Bold-lf-t1}{10.9090}{58.1782}{Proposition}
\wordat{140.275}{153.985}{zpl-Bold-lf-t1}{10.9090}{13.6364}{7.1}
\wordat{156.639}{153.985}{zpl-Regular-lf-t1}{10.9090}{30.9600}{(Finite}
\wordat{190.326}{153.985}{zpl-Regular-lf-t1}{10.9090}{43.9200}{estimate)}
\wordat{234.246}{153.985}{zpl-Bold-lf-t1}{10.9090}{2.7273}{.}
\wordat{241.883}{153.985}{zpl-Italic-lf-t1}{10.9090}{14.8255}{For}
\wordat{259.436}{153.985}{zpl-Italic-lf-t1}{10.9090}{23.6401}{every}
\glyphat{286.021}{153.985}{NewPXMI}{10.9091}{27} 
\glyphat{292.850}{153.985}{NewPXMI}{10.9091}{150} 
\glyphat{297.836}{153.985}{NewPXMI}{10.9091}{23} 
\glyphat{305.047}{153.985}{NewPXMI}{10.9091}{150} 
\glyphat{310.021}{153.985}{NewPXMI}{10.9091}{29} 
\wordat{321.912}{153.985}{zpl-Italic-lf-t1}{10.9090}{9.0873}{as}
\wordat{333.727}{153.985}{zpl-Italic-lf-t1}{10.9090}{9.0982}{in}
\wordat{345.552}{153.985}{zpl-Italic-lf-t1}{10.9090}{32.3236}{Section}
\wordat{380.603}{153.985}{zpl-Italic-lf-t1}{10.9090}{5.4546}{3}
\wordat{386.057}{153.985}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{123.524}{132.040}{txexs}{11.4873}{12} 
\glyphat{123.524}{125.146}{txexs}{11.4873}{12} 
\glyphat{126.513}{122.189}{NewPXMI}{10.9091}{35} 
\glyphat{135.000}{120.553}{pxsys}{7.9701}{80} 
\glyphat{142.146}{122.189}{pxsys}{10.9091}{185} 
\glyphat{146.139}{122.189}{NewPXMI}{10.9091}{27} 
\glyphat{152.968}{122.189}{NewPXMI}{10.9091}{150} 
\glyphat{157.953}{122.189}{NewPXMI}{10.9091}{29} 
\glyphat{167.117}{122.189}{pxsys}{10.9091}{186} 
\glyphat{173.313}{122.189}{pxsys}{10.9091}{0} 
\glyphat{183.251}{122.189}{NewPXMI}{10.9091}{29} 
\glyphat{192.415}{122.189}{pxmiaX}{10.9091}{83} 
\glyphat{201.165}{120.553}{pxsys}{7.9701}{80} 
\glyphat{208.310}{122.189}{pxsys}{10.9091}{185} 
\glyphat{212.303}{122.189}{NewPXMI}{10.9091}{27} 
\glyphat{218.805}{122.189}{pxsys}{10.9091}{186} 
\glyphat{222.579}{132.040}{txexs}{11.4873}{12} 
\glyphat{222.579}{125.146}{txexs}{11.4873}{12} 
\glyphat{228.271}{122.189}{pxsys}{10.9091}{20} 
\glyphat{240.173}{138.403}{txexs}{11.4873}{18} 
\glyphat{244.643}{122.189}{pxsys}{10.9091}{185} 
\wordat{248.418}{122.189}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{256.294}{122.189}{pxsys}{10.9091}{184} 
\glyphat{266.341}{122.189}{NewPXMI}{10.9091}{51} 
\glyphat{272.123}{122.189}{pxsys}{10.9091}{186} 
\glyphat{275.902}{126.695}{pxsys}{7.9701}{106} 
\glyphat{278.293}{126.695}{NewPXMI}{7.9701}{38} 
\glyphat{284.972}{126.695}{pxsys}{7.9701}{106} 
\glyphat{287.283}{126.695}{pxsys}{7.9701}{184} 
\wordat{292.615}{126.695}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{299.523}{122.189}{pxsys}{10.9091}{184} 
\wordat{309.243}{122.189}{zpl-Regular-lf-t1}{10.9090}{16.3637}{512}
\glyphat{325.825}{122.189}{NewPXMI}{10.9091}{24} 
\glyphat{333.561}{120.472}{NewPXMI}{7.9701}{51} 
\glyphat{338.283}{122.189}{pxsys}{10.9091}{185} 
\glyphat{342.385}{122.189}{NewPXMI}{10.9091}{51} 
\glyphat{350.588}{122.189}{pxsys}{10.9091}{184} 
\wordat{360.308}{122.189}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{365.763}{122.189}{pxsys}{10.9091}{186} 
\wordat{370.738}{130.475}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{385.934}{130.475}{pxsys}{10.9091}{185} 
\wordat{389.709}{130.475}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{395.382}{130.475}{NewPXMI}{10.9091}{23} 
\glyphat{402.484}{130.475}{NewPXMI}{10.9091}{29} 
\glyphat{411.647}{130.475}{pxsys}{10.9091}{186} 
\wordat{379.881}{114.706}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{397.117}{114.706}{NewPXMI}{10.9091}{29} 
\glyphat{416.847}{138.403}{txexs}{11.4873}{19} 
\glyphat{423.824}{122.189}{pxsys}{10.9091}{68} 
\glyphat{434.074}{120.553}{NewPXMI}{7.9701}{27} 
\glyphat{439.323}{122.189}{pxsys}{10.9091}{185} 
\glyphat{443.207}{122.189}{NewPXMI}{10.9091}{37} 
\glyphat{450.745}{122.189}{NewPXMI}{10.9091}{150} 
\glyphat{455.730}{122.189}{NewPXMI}{10.9091}{29} 
\glyphat{464.894}{122.189}{pxsys}{10.9091}{186} 
\glyphat{468.843}{122.189}{NewPXMI}{10.9091}{149} 
\wordat{496.094}{122.189}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(7.2)}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(341.596,442.483){\rule{9.382bp}{0.638bp}}
\put(140.185,236.528){\rule{9.382bp}{0.638bp}}
\put(339.341,199.507){\rule{22.396bp}{0.644bp}}
\put(369.219,199.507){\rule{26.879bp}{0.644bp}}
\put(370.738,124.824){\rule{44.684bp}{0.644bp}}
}

\pdfbookmark[1]{7 A finite sieve and the uniform theorem}{heading7}
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(213.017,691.833){\hyperlink{sheet15}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(101.359,638.194){\hyperlink{sheet23}{\linkarea{\rule{15.902bp}{14.805bp}}}}
\put(81.647,415.427){\hyperlink{sheet3}{\linkarea{\rule{15.628bp}{12.334bp}}}}
\put(434.817,400.627){\hyperlink{sheet3}{\linkarea{\rule{9.727bp}{13.043bp}}}}
\put(379.609,150.005){\hyperlink{sheet7}{\linkarea{\rule{7.447bp}{12.951bp}}}}
}}
\finishsheet
\startsheet{18}
\layer{
\wordat{78.922}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{18}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.648}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.370}{751.561}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.963}{751.561}{zpl-Regular-lf-t1}{10.9090}{25.2033}{Keep}
\wordat{139.705}{751.561}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{155.272}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{174.400}{751.561}{zpl-Regular-lf-t1}{10.9090}{51.6640}{conditions}
\wordat{229.591}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\glyphat{242.423}{751.561}{NewPXMI}{10.9091}{38} 
\wordat{251.565}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{260.689}{751.561}{zpl-Regular-lf-t1}{10.9090}{38.0664}{Expand}
\wordat{302.294}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{315.013}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{334.141}{751.561}{zpl-Regular-lf-t1}{10.9090}{25.1365}{good}
\wordat{362.804}{751.561}{zpl-Regular-lf-t1}{10.9090}{34.1941}{primes}
\wordat{400.537}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\glyphat{413.885}{751.561}{NewPXMI}{10.9091}{37} 
\wordat{421.096}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{427.605}{751.561}{zpl-Regular-lf-t1}{10.9090}{44.5313}{retaining}
\glyphat{475.453}{751.561}{NewPXMI}{10.9091}{42} 
\wordat{488.343}{751.561}{zpl-Regular-lf-t1}{10.9090}{27.5623}{when}
\glyphat{79.479}{737.470}{NewPXMI}{10.9091}{49} 
\glyphat{88.108}{737.470}{pxmiaX}{10.9091}{61} 
\glyphat{98.548}{737.470}{NewPXMI}{10.9091}{49} 
\glyphat{104.144}{737.470}{pxsys}{10.9091}{185} 
\glyphat{107.701}{737.470}{NewPXMI}{10.9091}{42} 
\glyphat{117.061}{737.470}{pxsys}{10.9091}{186} 
\glyphat{123.857}{737.470}{pxsys}{10.9091}{20} 
\glyphat{134.624}{737.470}{NewPXMI}{10.9091}{46} 
\wordat{142.424}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{149.090}{737.470}{zpl-Regular-lf-t1}{10.9090}{21.3491}{First}
\wordat{173.166}{737.470}{zpl-Regular-lf-t1}{10.9090}{41.7600}{compare}
\wordat{217.654}{737.470}{zpl-Regular-lf-t1}{10.9090}{17.8691}{this}
\wordat{238.250}{737.470}{zpl-Regular-lf-t1}{10.9090}{46.6473}{truncated}
\wordat{287.625}{737.470}{zpl-Regular-lf-t1}{10.9090}{20.8364}{sum}
\wordat{311.188}{737.470}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\wordat{336.257}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{354.279}{737.470}{zpl-Regular-lf-t1}{10.9090}{16.5600}{full}
\wordat{373.566}{737.470}{zpl-Regular-lf-t1}{10.9090}{41.1927}{product.}
\wordat{92.387}{723.379}{zpl-Regular-lf-t1}{10.9090}{16.0903}{For}
\wordat{111.199}{723.379}{zpl-Regular-lf-t1}{10.9090}{5.4655}{a}
\wordat{119.386}{723.379}{zpl-Regular-lf-t1}{10.9090}{40.0399}{retained}
\glyphat{161.926}{723.379}{NewPXMI}{10.9091}{42} 
\wordat{171.286}{723.379}{zpl-Regular-lf-t1}{10.9090}{2.7327}{,}
\wordat{176.741}{723.379}{zpl-Regular-lf-t1}{10.9090}{15.3252}{the}
\wordat{194.787}{723.379}{zpl-Regular-lf-t1}{10.9090}{38.2036}{number}
\wordat{235.713}{723.379}{zpl-Regular-lf-t1}{10.9090}{9.6083}{of}
\wordat{248.043}{723.379}{zpl-Regular-lf-t1}{10.9090}{34.1263}{indices}
\wordat{284.880}{723.379}{zpl-Regular-lf-t1}{10.9090}{22.3865}{with}
\glyphat{310.210}{723.379}{NewPXMI}{10.9091}{27} 
\glyphat{316.712}{723.379}{pxsys}{10.9091}{185} 
\glyphat{320.705}{723.379}{NewPXMI}{10.9091}{61} 
\glyphat{327.315}{723.379}{pxsys}{10.9091}{186} 
\glyphat{334.123}{723.379}{pxmiaX}{10.9091}{60} 
\wordat{344.454}{723.379}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{352.623}{723.379}{zpl-Regular-lf-t1}{10.9090}{46.8171}{satisfying}
\wordat{402.162}{723.379}{zpl-Regular-lf-t1}{10.9090}{15.3251}{the}
\wordat{420.209}{723.379}{zpl-Regular-lf-t1}{10.9090}{50.7523}{conditions}
\wordat{473.683}{723.379}{zpl-Regular-lf-t1}{10.9090}{9.0289}{at}
\glyphat{485.537}{723.379}{NewPXMI}{10.9091}{38} 
\wordat{497.400}{723.379}{zpl-Regular-lf-t1}{10.9090}{18.5060}{and}
\glyphat{79.479}{709.288}{NewPXMI}{10.9091}{49} 
\wordat{85.076}{713.248}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{92.589}{709.288}{pxsys}{10.9091}{106} 
\glyphat{99.004}{709.288}{NewPXMI}{10.9091}{27} 
\glyphat{105.505}{709.288}{pxsys}{10.9091}{185} 
\glyphat{109.498}{709.288}{NewPXMI}{10.9091}{61} 
\glyphat{116.109}{709.288}{pxsys}{10.9091}{186} 
\wordat{122.611}{709.288}{zpl-Regular-lf-t1}{10.9090}{30.6328}{differs}
\wordat{155.971}{709.288}{zpl-Regular-lf-t1}{10.9090}{23.5309}{from}
\glyphat{182.447}{709.288}{NewPXMI}{10.9091}{29} 
\glyphat{191.611}{709.288}{pxmiaX}{10.9091}{83} 
\glyphat{200.437}{707.651}{NewPXMI}{7.9701}{38} 
\glyphat{207.614}{709.288}{pxsys}{10.9091}{185} 
\glyphat{211.607}{709.288}{NewPXMI}{10.9091}{27} 
\glyphat{218.109}{709.288}{pxsys}{10.9091}{186} 
\glyphat{221.992}{709.288}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{228.446}{707.651}{NewPXMI}{7.9701}{27} 
\glyphat{233.694}{709.288}{pxsys}{10.9091}{185} 
\glyphat{237.578}{709.288}{NewPXMI}{10.9091}{49} 
\wordat{243.174}{713.248}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{247.657}{709.288}{pxsys}{10.9091}{186} 
\glyphat{251.432}{709.288}{pxsys}{10.9091}{157} 
\glyphat{256.821}{709.288}{NewPXMI}{10.9091}{49} 
\wordat{262.417}{713.248}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{269.628}{709.288}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\wordat{284.126}{709.288}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{295.864}{709.288}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\glyphat{250.623}{687.483}{pxsys}{10.9091}{185} 
\wordat{254.398}{687.483}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{262.274}{687.483}{pxsys}{10.9091}{184} 
\glyphat{272.321}{687.483}{NewPXMI}{10.9091}{51} 
\glyphat{278.103}{687.483}{pxsys}{10.9091}{186} 
\glyphat{281.882}{691.989}{pxsys}{7.9701}{106} 
\glyphat{284.273}{691.989}{NewPXMI}{7.9701}{38} 
}
\layer{
\glyphat{290.952}{691.989}{pxsys}{7.9701}{106} 
\glyphat{293.870}{687.483}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{300.324}{685.847}{NewPXMI}{7.9701}{27} 
\glyphat{305.572}{687.483}{pxsys}{10.9091}{185} 
\glyphat{309.456}{687.483}{NewPXMI}{10.9091}{49} 
\wordat{315.052}{691.989}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{319.536}{687.483}{pxsys}{10.9091}{186} 
\glyphat{325.732}{687.483}{pxsys}{10.9091}{184} 
\glyphat{335.780}{687.483}{NewPXMI}{10.9091}{51} 
\glyphat{341.736}{687.483}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{665.679}{zpl-Regular-lf-t1}{10.9090}{11.7255}{To}
\wordat{93.490}{665.679}{zpl-Regular-lf-t1}{10.9090}{15.2874}{see}
\wordat{111.510}{665.679}{zpl-Regular-lf-t1}{10.9090}{20.8847}{this,}
\wordat{135.127}{665.679}{zpl-Regular-lf-t1}{10.9090}{25.7188}{write}
\wordat{163.566}{665.679}{zpl-Regular-lf-t1}{10.9090}{22.1790}{each}
\wordat{188.478}{665.679}{zpl-Regular-lf-t1}{10.9090}{40.0881}{survival}
\wordat{231.298}{665.679}{zpl-Regular-lf-t1}{10.9090}{43.9818}{indicator}
\wordat{278.012}{665.679}{zpl-Regular-lf-t1}{10.9090}{9.1371}{at}
\glyphat{289.987}{665.679}{NewPXMI}{10.9091}{38} 
\wordat{301.859}{665.679}{zpl-Regular-lf-t1}{10.9090}{10.2211}{as}
\wordat{314.812}{665.679}{zpl-Regular-lf-t1}{10.9090}{17.7764}{one}
\wordat{335.321}{665.679}{zpl-Regular-lf-t1}{10.9090}{30.7851}{minus}
\wordat{368.827}{665.679}{zpl-Regular-lf-t1}{10.9090}{15.5087}{the}
\wordat{387.068}{665.679}{zpl-Regular-lf-t1}{10.9090}{21.1281}{sum}
\wordat{410.929}{665.679}{zpl-Regular-lf-t1}{10.9090}{9.7234}{of}
\wordat{423.373}{665.679}{zpl-Regular-lf-t1}{10.9090}{15.5087}{the}
\wordat{441.614}{665.679}{zpl-Regular-lf-t1}{10.9090}{48.5172}{forbidden}
\wordat{492.864}{665.679}{zpl-Regular-lf-t1}{10.9090}{23.0418}{class}
\wordat{79.370}{651.588}{zpl-Regular-lf-t1}{10.9090}{51.7418}{indicators.}
\wordat{135.463}{651.588}{zpl-Regular-lf-t1}{10.9090}{11.8506}{At}
\glyphat{150.287}{651.588}{NewPXMI}{10.9091}{49} 
\wordat{155.883}{655.548}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{163.231}{651.588}{zpl-Regular-lf-t1}{10.9090}{25.3257}{there}
\wordat{191.416}{651.588}{zpl-Regular-lf-t1}{10.9090}{15.2889}{are}
\glyphat{209.681}{651.588}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{216.135}{649.951}{NewPXMI}{7.9701}{27} 
\glyphat{221.384}{651.588}{pxsys}{10.9091}{185} 
\glyphat{225.268}{651.588}{NewPXMI}{10.9091}{49} 
\wordat{230.864}{655.548}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{235.347}{651.588}{pxsys}{10.9091}{186} 
\wordat{241.986}{651.588}{zpl-Regular-lf-t1}{10.9090}{20.0069}{root}
\wordat{264.864}{651.588}{zpl-Regular-lf-t1}{10.9090}{36.0078}{classes.}
\wordat{305.222}{651.588}{zpl-Regular-lf-t1}{10.9090}{23.7790}{Each}
\wordat{331.861}{651.588}{zpl-Regular-lf-t1}{10.9090}{48.7263}{expanded}
\wordat{383.458}{651.588}{zpl-Regular-lf-t1}{10.9090}{23.2894}{term}
\wordat{409.607}{651.588}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\wordat{437.793}{651.588}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{446.227}{651.588}{zpl-Regular-lf-t1}{10.9090}{29.1868}{single}
\wordat{478.274}{651.588}{zpl-Regular-lf-t1}{10.9090}{23.1781}{class}
\wordat{504.323}{651.588}{zpl-Regular-lf-t1}{10.9090}{12.0063}{by}
\wordat{79.370}{637.497}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{98.520}{637.497}{zpl-Regular-lf-t1}{10.9090}{39.4574}{Chinese}
\wordat{141.516}{637.497}{zpl-Regular-lf-t1}{10.9090}{51.3524}{remainder}
\wordat{196.418}{637.497}{zpl-Regular-lf-t1}{10.9090}{44.0084}{theorem,}
\wordat{244.176}{637.497}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{270.514}{637.497}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{279.617}{637.497}{zpl-Regular-lf-t1}{10.9090}{46.3562}{rounding}
\wordat{329.522}{637.497}{zpl-Regular-lf-t1}{10.9090}{24.5912}{error}
\wordat{357.663}{637.497}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{370.404}{637.497}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\wordat{398.033}{637.497}{zpl-Regular-lf-t1}{10.9090}{20.6634}{one.}
\wordat{425.095}{637.497}{zpl-Regular-lf-t1}{10.9090}{42.0388}{Deleting}
\wordat{470.683}{637.497}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{489.822}{637.497}{zpl-Regular-lf-t1}{10.9090}{26.0823}{zeros}
\wordat{79.370}{623.406}{zpl-Regular-lf-t1}{10.9090}{22.7330}{after}
\wordat{104.818}{623.406}{zpl-Regular-lf-t1}{10.9090}{43.7302}{counting}
\wordat{151.263}{623.406}{zpl-Regular-lf-t1}{10.9090}{23.9125}{costs}
\wordat{177.902}{623.406}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{189.808}{623.406}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{216.934}{623.406}{NewPXMI}{10.9091}{51} 
\wordat{225.433}{623.406}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{237.862}{623.406}{zpl-Regular-lf-t1}{10.9090}{21.8651}{total}
\wordat{262.442}{623.406}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{279.167}{623.406}{zpl-Regular-lf-t1}{10.9090}{18.2265}{this}
\glyphat{299.893}{623.406}{NewPXMI}{10.9091}{42} 
\wordat{309.253}{623.406}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{315.974}{623.406}{zpl-Regular-lf-t1}{10.9090}{7.4553}{If}
\glyphat{326.251}{623.406}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{332.705}{621.769}{NewPXMI}{7.9701}{27} 
\glyphat{337.954}{623.406}{pxsys}{10.9091}{185} 
\glyphat{341.838}{623.406}{NewPXMI}{10.9091}{49} 
\wordat{347.434}{627.366}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{351.917}{623.406}{pxsys}{10.9091}{186} 
\glyphat{358.724}{623.406}{pxmiaX}{10.9091}{61} 
\wordat{369.055}{623.406}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{374.505}{623.406}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{380.002}{623.406}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{398.317}{623.406}{zpl-Regular-lf-t1}{10.9090}{24.5912}{error}
\wordat{425.624}{623.406}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{436.306}{623.406}{zpl-Regular-lf-t1}{10.9090}{24.1462}{zero.}
\wordat{464.380}{623.406}{zpl-Regular-lf-t1}{10.9090}{51.5304}{Otherwise}
\wordat{79.370}{609.315}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{97.919}{609.315}{zpl-Regular-lf-t1}{10.9090}{47.7361}{displayed}
\wordat{148.604}{609.315}{zpl-Regular-lf-t1}{10.9090}{32.2135}{bound}
\wordat{183.766}{609.315}{zpl-Regular-lf-t1}{10.9090}{7.9671}{is}
\wordat{194.682}{609.315}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{206.822}{609.315}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{233.851}{609.315}{pxsys}{10.9091}{185} 
\wordat{237.626}{609.315}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{245.633}{609.315}{pxsys}{10.9091}{184} 
}
\layer{
\glyphat{255.800}{609.315}{NewPXMI}{10.9091}{51} 
\glyphat{261.582}{609.315}{pxsys}{10.9091}{186} 
\glyphat{265.358}{613.275}{pxsys}{7.9701}{106} 
\glyphat{267.749}{613.275}{NewPXMI}{7.9701}{38} 
\glyphat{274.428}{613.275}{pxsys}{7.9701}{106} 
\glyphat{276.739}{613.275}{pxsys}{7.9701}{184} 
\wordat{282.071}{613.275}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{286.663}{609.315}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{293.117}{607.678}{NewPXMI}{7.9701}{27} 
\glyphat{298.366}{609.315}{pxsys}{10.9091}{185} 
\glyphat{302.250}{609.315}{NewPXMI}{10.9091}{49} 
\wordat{307.845}{613.275}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{312.329}{609.315}{pxsys}{10.9091}{186} 
\glyphat{315.885}{609.315}{NewPXMI}{10.9091}{46} 
\glyphat{323.685}{609.315}{pxsys}{10.9091}{157} 
\glyphat{329.074}{609.315}{NewPXMI}{10.9091}{49} 
\wordat{334.670}{609.315}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{342.059}{609.315}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{361.502}{609.315}{NewPXMI}{10.9091}{49} 
\glyphat{370.666}{609.315}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{381.324}{609.315}{NewPXMI}{10.9091}{46} 
\wordat{389.127}{609.315}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{394.913}{609.315}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{413.462}{609.315}{zpl-Regular-lf-t1}{10.9090}{41.4157}{absolute}
\wordat{457.827}{609.315}{zpl-Regular-lf-t1}{10.9090}{26.8056}{value}
\wordat{487.581}{609.315}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{500.311}{609.315}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{79.370}{595.223}{zpl-Regular-lf-t1}{10.9090}{37.9939}{omitted}
\wordat{120.086}{595.223}{zpl-Regular-lf-t1}{10.9090}{38.6963}{product}
\wordat{161.504}{595.223}{zpl-Regular-lf-t1}{10.9090}{22.9697}{term}
\wordat{187.195}{595.223}{zpl-Regular-lf-t1}{10.9090}{7.8468}{is}
\wordat{197.774}{595.223}{zpl-Regular-lf-t1}{10.9090}{9.0650}{at}
\wordat{209.561}{595.223}{zpl-Regular-lf-t1}{10.9090}{23.7489}{most}
\glyphat{236.249}{595.223}{NewPXMI}{10.9091}{29} 
\glyphat{245.522}{595.223}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{251.975}{593.587}{NewPXMI}{7.9701}{27} 
\glyphat{257.224}{595.223}{pxsys}{10.9091}{185} 
\glyphat{261.108}{595.223}{NewPXMI}{10.9091}{49} 
\wordat{266.704}{599.183}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{271.187}{595.223}{pxsys}{10.9091}{186} 
\glyphat{274.962}{595.223}{pxsys}{10.9091}{157} 
\glyphat{280.351}{595.223}{NewPXMI}{10.9091}{49} 
\wordat{285.947}{599.183}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{290.430}{595.223}{zpl-Regular-lf-t1}{10.9090}{2.7437}{.}
\wordat{297.114}{595.223}{zpl-Regular-lf-t1}{10.9090}{28.2814}{These}
\wordat{328.117}{595.223}{zpl-Regular-lf-t1}{10.9090}{18.2836}{two}
\wordat{349.122}{595.223}{zpl-Regular-lf-t1}{10.9090}{31.8372}{ranges}
\wordat{383.692}{595.223}{zpl-Regular-lf-t1}{10.9090}{37.8073}{account}
\wordat{424.221}{595.223}{zpl-Regular-lf-t1}{10.9090}{13.8170}{for}
\wordat{440.759}{595.223}{zpl-Regular-lf-t1}{10.9090}{15.3863}{the}
\wordat{458.867}{595.223}{zpl-Regular-lf-t1}{10.9090}{19.0409}{first}
\wordat{480.630}{595.223}{zpl-Regular-lf-t1}{10.9090}{22.9697}{term}
\wordat{506.321}{595.223}{zpl-Regular-lf-t1}{10.9090}{9.5808}{in}
\wordat{79.043}{581.132}{zpl-Regular-lf-t1}{10.9090}{57.6655}{parentheses}
\wordat{139.436}{581.132}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{151.687}{581.132}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{155.319}{581.132}{zpl-Regular-lf-t1}{10.9090}{13.6364}{7.2}
\wordat{168.956}{581.132}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\wordat{91.841}{567.041}{zpl-Regular-lf-t1}{10.9090}{15.1063}{We}
\wordat{108.914}{567.041}{zpl-Regular-lf-t1}{10.9090}{20.3448}{next}
\wordat{131.237}{567.041}{zpl-Regular-lf-t1}{10.9090}{39.4709}{estimate}
\wordat{172.686}{567.041}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{189.652}{567.041}{zpl-Regular-lf-t1}{10.9090}{49.2317}{truncation}
\wordat{240.851}{567.041}{zpl-Regular-lf-t1}{10.9090}{23.6269}{error}
\wordat{266.456}{567.041}{zpl-Regular-lf-t1}{10.9090}{12.0594}{on}
\wordat{280.482}{567.041}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{297.449}{567.041}{zpl-Regular-lf-t1}{10.9090}{36.4240}{sample.}
\wordat{337.561}{567.041}{zpl-Regular-lf-t1}{10.9090}{15.7370}{For}
\wordat{355.265}{567.041}{zpl-Regular-lf-t1}{10.9090}{21.4353}{each}
\wordat{378.678}{567.041}{zpl-Regular-lf-t1}{10.9090}{38.8080}{nonzero}
\wordat{419.453}{567.041}{zpl-Regular-lf-t1}{10.9090}{25.7437}{value}
\wordat{447.164}{567.041}{zpl-Regular-lf-t1}{10.9090}{16.1005}{use}
\wordat{465.232}{567.041}{zpl-Regular-lf-t1}{10.9090}{35.8788}{Lemma}
\wordat{503.089}{567.041}{zpl-Regular-lf-t1}{10.9090}{13.3636}{5.1}
\wordat{78.912}{552.950}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{104.609}{552.950}{NewPXMI}{10.9091}{40} 
\glyphat{114.133}{552.950}{pxmiaX}{10.9091}{61} 
\glyphat{124.573}{552.950}{pxsys}{10.9091}{102} 
\glyphat{130.158}{552.950}{NewPXMI}{10.9091}{63} 
\glyphat{139.289}{552.950}{pxsys}{10.9091}{50} 
\glyphat{149.118}{552.950}{NewPXMI}{10.9091}{37} 
\wordat{159.471}{552.950}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{165.656}{552.950}{NewPXMI}{10.9091}{63} 
\wordat{171.655}{556.910}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{179.273}{552.950}{pxsys}{10.9091}{106} 
\glyphat{185.786}{552.950}{NewPXMI}{10.9091}{27} 
\glyphat{192.288}{552.950}{pxsys}{10.9091}{185} 
\glyphat{196.280}{552.950}{NewPXMI}{10.9091}{61} 
\glyphat{202.891}{552.950}{pxsys}{10.9091}{186} 
\glyphat{206.666}{552.950}{pxsys}{10.9091}{103} 
\wordat{211.927}{552.950}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{218.870}{552.950}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{240.302}{552.950}{zpl-Regular-lf-t1}{10.9090}{40.3253}{survival}
\wordat{283.431}{552.950}{zpl-Regular-lf-t1}{10.9090}{44.2421}{indicator}
\wordat{330.477}{552.950}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\glyphat{342.580}{552.950}{NewPXMI}{10.9091}{38} 
\wordat{354.524}{552.950}{zpl-Regular-lf-t1}{10.9090}{16.9802}{can}
\wordat{374.308}{552.950}{zpl-Regular-lf-t1}{10.9090}{21.5536}{now}
\wordat{398.666}{552.950}{zpl-Regular-lf-t1}{10.9090}{11.4833}{be}
\wordat{412.953}{552.950}{zpl-Regular-lf-t1}{10.9090}{44.3422}{bounded}
}
\layer{
\wordat{460.100}{552.950}{zpl-Regular-lf-t1}{10.9090}{12.0063}{by}
\wordat{474.910}{552.950}{zpl-Regular-lf-t1}{10.9090}{20.6634}{one.}
\wordat{499.735}{552.950}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{79.370}{538.859}{zpl-Regular-lf-t1}{10.9090}{23.8473}{fixed}
\glyphat{105.726}{538.859}{NewPXMI}{10.9091}{42} 
\glyphat{118.119}{538.859}{pxsys}{10.9091}{18} 
\glyphat{129.214}{538.859}{NewPXMI}{10.9091}{37} 
\wordat{136.425}{538.859}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{141.988}{538.859}{NewPXMI}{10.9091}{49} 
\glyphat{150.606}{538.859}{pxsys}{10.9091}{20} 
\glyphat{161.374}{538.859}{NewPXMI}{10.9091}{46} 
\wordat{169.174}{538.859}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{174.628}{538.859}{zpl-Regular-lf-t1}{10.9090}{13.8873}{we}
\wordat{191.243}{538.859}{zpl-Regular-lf-t1}{10.9090}{24.2291}{must}
\wordat{218.199}{538.859}{zpl-Regular-lf-t1}{10.9090}{20.8364}{sum}
\wordat{241.763}{538.859}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{259.108}{538.859}{NewPXMI}{10.9091}{63} 
\wordat{267.836}{538.859}{zpl-Regular-lf-t1}{10.9090}{20.9454}{over}
\glyphat{168.597}{517.055}{NewPXMI}{10.9091}{49} 
\wordat{174.194}{521.560}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{181.707}{517.055}{pxsys}{10.9091}{106} 
\glyphat{188.122}{517.055}{NewPXMI}{10.9091}{27} 
\glyphat{194.623}{517.055}{pxsys}{10.9091}{185} 
\glyphat{198.616}{517.055}{NewPXMI}{10.9091}{61} 
\glyphat{205.227}{517.055}{pxsys}{10.9091}{186} 
\glyphat{209.329}{517.055}{NewPXMI}{10.9091}{150} 
\glyphat{236.231}{517.055}{NewPXMI}{10.9091}{63} 
\glyphat{245.263}{517.055}{pxsys}{10.9091}{50} 
\glyphat{254.994}{517.055}{NewPXMI}{10.9091}{37} 
\glyphat{264.627}{517.055}{pxsys}{10.9091}{110} 
\glyphat{272.111}{517.055}{NewPXMI}{10.9091}{42} 
\glyphat{281.798}{517.055}{NewPXMI}{10.9091}{150} 
\glyphat{308.711}{517.055}{NewPXMI}{10.9091}{63} 
\wordat{314.711}{521.560}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{322.225}{517.055}{pxsys}{10.9091}{106} 
\glyphat{328.640}{517.055}{NewPXMI}{10.9091}{27} 
\glyphat{335.141}{517.055}{pxsys}{10.9091}{185} 
\glyphat{339.134}{517.055}{NewPXMI}{10.9091}{61} 
\glyphat{345.745}{517.055}{pxsys}{10.9091}{186} 
\glyphat{349.847}{517.055}{NewPXMI}{10.9091}{150} 
\glyphat{376.640}{517.055}{NewPXMI}{10.9091}{29} 
\glyphat{389.065}{517.055}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{399.636}{517.055}{pxsys}{10.9091}{185} 
\glyphat{403.520}{517.055}{NewPXMI}{10.9091}{49} 
\glyphat{409.443}{517.055}{NewPXMI}{10.9091}{63} 
\glyphat{415.443}{517.055}{pxsys}{10.9091}{186} 
\wordat{419.217}{521.560}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{423.875}{517.055}{NewPXMI}{10.9091}{149} 
\wordat{496.093}{517.055}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(7.3)}
\wordat{79.032}{495.250}{zpl-Regular-lf-t1}{10.9090}{21.9805}{Take}
\wordat{103.525}{495.250}{zpl-Regular-lf-t1}{10.9090}{17.1803}{one}
\wordat{123.207}{495.250}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{135.117}{495.250}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\glyphat{152.724}{495.250}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{159.178}{493.614}{NewPXMI}{7.9701}{27} 
\glyphat{164.426}{495.250}{pxsys}{10.9091}{185} 
\glyphat{168.310}{495.250}{NewPXMI}{10.9091}{49} 
\wordat{173.906}{499.210}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{178.389}{495.250}{pxsys}{10.9091}{186} 
\wordat{184.672}{495.250}{zpl-Regular-lf-t1}{10.9090}{34.5958}{classes,}
\wordat{221.823}{495.250}{zpl-Regular-lf-t1}{10.9090}{35.0128}{writing}
\glyphat{259.558}{495.250}{NewPXMI}{10.9091}{61} 
\glyphat{269.202}{495.250}{pxmiaX}{10.9091}{61} 
\glyphat{279.751}{495.250}{NewPXMI}{10.9091}{65} 
\glyphat{286.580}{495.250}{pxsys}{10.9091}{184} 
\wordat{295.820}{495.250}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{303.205}{495.250}{pxsys}{10.9091}{184} 
\glyphat{312.554}{495.250}{NewPXMI}{10.9091}{49} 
\wordat{318.146}{499.210}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{322.630}{495.250}{pxsys}{10.9091}{185} 
\glyphat{326.514}{495.250}{NewPXMI}{10.9091}{67} 
\glyphat{332.732}{495.250}{pxsys}{10.9091}{0} 
\wordat{341.972}{495.250}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{347.426}{495.250}{pxsys}{10.9091}{186} 
\wordat{353.709}{495.250}{zpl-Regular-lf-t1}{10.9090}{21.8950}{with}
\wordat{378.115}{495.250}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{386.602}{495.250}{pxsys}{10.9091}{20} 
\glyphat{397.806}{495.250}{NewPXMI}{10.9091}{65} 
\glyphat{405.955}{495.250}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{416.635}{495.250}{NewPXMI}{10.9091}{49} 
\wordat{422.232}{499.210}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{426.715}{495.250}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{433.258}{495.250}{zpl-Regular-lf-t1}{10.9090}{36.1674}{Enlarge}
\wordat{471.927}{495.250}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{489.428}{495.250}{zpl-Regular-lf-t1}{10.9090}{26.4814}{range}
\wordat{79.370}{481.159}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{91.795}{481.159}{NewPXMI}{10.9091}{67} 
\wordat{98.810}{481.159}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\wordat{110.941}{481.159}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{119.428}{481.159}{pxsys}{10.9091}{20} 
\glyphat{130.523}{481.159}{NewPXMI}{10.9091}{67} 
\glyphat{137.832}{481.159}{pxsys}{10.9091}{20} 
\glyphat{149.036}{481.159}{NewPXMI}{10.9091}{33} 
\glyphat{158.243}{481.159}{pxmiaX}{10.9091}{61} 
\glyphat{168.574}{481.159}{pxsys}{10.9091}{98} 
\glyphat{174.028}{481.159}{NewPXMI}{10.9091}{29} 
\glyphat{183.192}{481.159}{pxsys}{10.9091}{157} 
\glyphat{188.581}{481.159}{NewPXMI}{10.9091}{49} 
\wordat{194.173}{485.119}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{198.656}{481.159}{pxsys}{10.9091}{99} 
}
\layer{
\glyphat{205.987}{481.159}{pxsys}{10.9091}{184} 
\wordat{215.707}{481.159}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{221.161}{481.159}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{226.616}{481.159}{zpl-Regular-lf-t1}{10.9090}{10.5818}{so}
\wordat{239.925}{481.159}{zpl-Regular-lf-t1}{10.9090}{19.0800}{that}
\wordat{231.942}{459.355}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{240.429}{459.355}{pxsys}{10.9091}{20} 
\glyphat{251.633}{459.355}{NewPXMI}{10.9091}{33} 
\glyphat{260.829}{459.355}{pxsys}{10.9091}{20} 
\wordat{271.815}{459.355}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{277.487}{459.355}{NewPXMI}{10.9091}{29} 
\glyphat{286.651}{459.355}{pxsys}{10.9091}{157} 
\glyphat{292.040}{459.355}{NewPXMI}{10.9091}{49} 
\wordat{297.638}{463.860}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{302.448}{459.355}{NewPXMI}{10.9091}{150} 
\glyphat{329.361}{459.355}{NewPXMI}{10.9091}{63} 
\wordat{335.357}{463.860}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{342.870}{459.355}{pxsys}{10.9091}{21} 
\glyphat{354.074}{459.355}{NewPXMI}{10.9091}{33} 
\glyphat{360.423}{459.355}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{437.551}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{99.409}{437.551}{zpl-Regular-lf-t1}{10.9090}{54.1174}{polynomial}
\glyphat{156.225}{437.551}{NewPXMI}{10.9091}{28} 
\glyphat{164.429}{437.551}{pxsys}{10.9091}{185} 
\glyphat{167.985}{437.551}{NewPXMI}{10.9091}{41} 
\glyphat{175.349}{437.551}{pxsys}{10.9091}{186} 
\glyphat{182.156}{437.551}{pxmiaX}{10.9091}{61} 
\glyphat{192.705}{437.551}{NewPXMI}{10.9091}{27} 
\glyphat{199.207}{437.551}{pxsys}{10.9091}{185} 
\glyphat{203.200}{437.551}{NewPXMI}{10.9091}{65} 
\glyphat{209.974}{437.551}{pxsys}{10.9091}{184} 
\wordat{219.160}{437.551}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{226.491}{437.551}{pxsys}{10.9091}{0} 
\glyphat{235.785}{437.551}{NewPXMI}{10.9091}{49} 
\wordat{241.377}{441.511}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{247.742}{437.551}{pxsys}{10.9091}{184} 
\glyphat{257.026}{437.551}{NewPXMI}{10.9091}{49} 
\wordat{262.627}{441.511}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{266.892}{437.551}{NewPXMI}{10.9091}{41} 
\glyphat{274.256}{437.551}{pxsys}{10.9091}{186} 
\wordat{280.514}{437.551}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{290.638}{437.551}{zpl-Regular-lf-t1}{10.9090}{47.6494}{separable.}
\wordat{342.147}{437.551}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{362.524}{437.551}{zpl-Regular-lf-t1}{10.9090}{56.4480}{substitution}
\wordat{421.452}{437.551}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{431.577}{437.551}{zpl-Regular-lf-t1}{10.9090}{44.6452}{invertible}
\wordat{478.702}{437.551}{zpl-Regular-lf-t1}{10.9090}{37.2044}{modulo}
\glyphat{79.697}{423.459}{NewPXMI}{10.9091}{63} 
\wordat{88.426}{423.459}{zpl-Regular-lf-t1}{10.9090}{37.3777}{because}
\glyphat{128.860}{423.459}{NewPXMI}{10.9091}{63} 
\put(137.899,423.459){\scalebox{0.9998}{$\nmid$}}
\glyphat{145.808}{423.459}{NewPXMI}{10.9091}{49} 
\wordat{151.410}{423.459}{zpl-Regular-lf-t1}{10.9090}{2.6836}{,}
\wordat{156.820}{423.459}{zpl-Regular-lf-t1}{10.9090}{10.4125}{so}
\glyphat{170.292}{423.459}{NewPXMI}{10.9091}{63} 
\wordat{179.021}{423.459}{zpl-Regular-lf-t1}{10.9090}{38.1506}{remains}
\wordat{219.898}{423.459}{zpl-Regular-lf-t1}{10.9090}{26.9330}{good.}
\wordat{250.781}{423.459}{zpl-Regular-lf-t1}{10.9090}{17.9696}{The}
\wordat{271.478}{423.459}{zpl-Regular-lf-t1}{10.9090}{20.5030}{sum}
\wordat{294.707}{423.459}{zpl-Regular-lf-t1}{10.9090}{9.4357}{of}
\wordat{306.869}{423.459}{zpl-Regular-lf-t1}{10.9090}{15.0498}{the}
\wordat{324.657}{423.459}{zpl-Regular-lf-t1}{10.9090}{39.9540}{absolute}
\wordat{367.337}{423.459}{zpl-Regular-lf-t1}{10.9090}{30.3895}{values}
\wordat{400.464}{423.459}{zpl-Regular-lf-t1}{10.9090}{9.4357}{of}
\wordat{412.626}{423.459}{zpl-Regular-lf-t1}{10.9090}{15.0498}{the}
\wordat{430.403}{423.459}{zpl-Regular-lf-t1}{10.9090}{17.8837}{two}
\wordat{451.013}{423.459}{zpl-Regular-lf-t1}{10.9090}{52.7281}{coefficients}
\wordat{506.467}{423.459}{zpl-Regular-lf-t1}{10.9090}{9.4357}{of}
\wordat{79.370}{409.368}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{97.392}{409.368}{zpl-Regular-lf-t1}{10.9090}{26.8146}{affine}
\wordat{126.934}{409.368}{zpl-Regular-lf-t1}{10.9090}{21.6436}{map}
\wordat{151.305}{409.368}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{161.832}{409.368}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{173.570}{409.368}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\wordat{199.905}{409.368}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{205.577}{409.368}{NewPXMI}{10.9091}{29} 
\wordat{214.741}{409.368}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{221.406}{409.368}{zpl-Regular-lf-t1}{10.9090}{30.7200}{Hence}
\wordat{149.349}{387.564}{zpl-Regular-lf-t1}{10.9090}{9.9055}{ht}
\glyphat{159.254}{387.564}{pxsys}{10.9091}{185} 
\glyphat{163.247}{387.564}{NewPXMI}{10.9091}{28} 
\glyphat{171.451}{387.564}{pxsys}{10.9091}{186} 
\glyphat{178.258}{387.564}{pxsys}{10.9091}{20} 
\glyphat{189.244}{387.564}{pxsys}{10.9091}{185} 
\glyphat{193.345}{387.564}{NewPXMI}{10.9091}{51} 
\glyphat{201.549}{387.564}{pxsys}{10.9091}{184} 
\wordat{211.269}{387.564}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{216.724}{387.564}{pxsys}{10.9091}{186} 
\glyphat{220.716}{387.564}{NewPXMI}{10.9091}{23} 
\glyphat{227.600}{387.564}{pxsys}{10.9091}{185} 
\wordat{231.375}{387.564}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{237.047}{387.564}{NewPXMI}{10.9091}{29} 
\glyphat{246.211}{387.564}{pxsys}{10.9091}{186} 
\glyphat{250.224}{392.069}{NewPXMI}{7.9701}{51} 
\glyphat{257.976}{387.564}{pxsys}{10.9091}{20} 
\glyphat{269.180}{387.564}{NewPXMI}{10.9091}{23} 
\glyphat{276.061}{392.069}{pxsys}{7.9701}{48} 
\glyphat{282.100}{387.564}{pxmiaX}{10.9091}{61} 
\glyphat{292.431}{387.564}{pxsys}{10.9091}{185} 
\wordat{296.205}{387.564}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
}
\layer{
\glyphat{301.878}{387.564}{NewPXMI}{10.9091}{23} 
\glyphat{308.980}{387.564}{NewPXMI}{10.9091}{29} 
\glyphat{318.144}{387.564}{pxsys}{10.9091}{186} 
\glyphat{322.155}{392.069}{NewPXMI}{7.9701}{51} 
\glyphat{326.379}{392.069}{pxsys}{7.9701}{184} 
\wordat{331.711}{392.069}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{336.521}{387.564}{NewPXMI}{10.9091}{150} 
\wordat{363.106}{387.564}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{368.779}{387.564}{NewPXMI}{10.9091}{23} 
\glyphat{375.659}{392.069}{pxsys}{7.9701}{48} 
\glyphat{378.886}{387.564}{NewPXMI}{10.9091}{33} 
\glyphat{388.093}{387.564}{pxsys}{10.9091}{20} 
\glyphat{399.079}{387.564}{pxsys}{10.9091}{185} 
\wordat{402.853}{387.564}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{408.526}{387.564}{NewPXMI}{10.9091}{23} 
\glyphat{415.628}{387.564}{NewPXMI}{10.9091}{29} 
\glyphat{424.791}{387.564}{pxsys}{10.9091}{186} 
\glyphat{428.800}{392.069}{NewPXMI}{7.9701}{51} 
\glyphat{433.024}{392.069}{pxsys}{7.9701}{184} 
\wordat{438.356}{392.069}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{443.014}{387.564}{NewPXMI}{10.9091}{149} 
\wordat{496.098}{387.564}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(7.4)}
\wordat{79.032}{365.760}{zpl-Regular-lf-t1}{10.9090}{18.5175}{The}
\wordat{100.282}{365.760}{zpl-Regular-lf-t1}{10.9090}{16.8804}{last}
\wordat{119.905}{365.760}{zpl-Regular-lf-t1}{10.9090}{49.5459}{inequality}
\wordat{172.184}{365.760}{zpl-Regular-lf-t1}{10.9090}{21.3493}{uses}
\glyphat{196.482}{365.760}{NewPXMI}{10.9091}{33} 
\glyphat{205.700}{365.760}{pxsys}{10.9091}{20} 
\wordat{216.686}{365.760}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{222.358}{365.760}{NewPXMI}{10.9091}{29} 
\wordat{234.260}{365.760}{zpl-Regular-lf-t1}{10.9090}{18.7277}{and}
\glyphat{255.941}{365.760}{NewPXMI}{10.9091}{23} 
\glyphat{265.868}{365.760}{pxsys}{10.9091}{21} 
\wordat{276.854}{365.760}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{282.312}{365.760}{zpl-Regular-lf-t1}{10.9090}{2.7654}{.}
\wordat{289.038}{365.760}{zpl-Regular-lf-t1}{10.9090}{46.8026}{Applying}
\wordat{338.577}{365.760}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{342.210}{365.760}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.2}
\wordat{355.846}{365.760}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{359.479}{365.760}{zpl-Regular-lf-t1}{10.9090}{2.7654}{,}
\wordat{364.977}{365.760}{zpl-Regular-lf-t1}{10.9090}{30.2320}{which}
\wordat{397.941}{365.760}{zpl-Regular-lf-t1}{10.9090}{31.4930}{allows}
\wordat{432.166}{365.760}{zpl-Regular-lf-t1}{10.9090}{43.2628}{arbitrary}
\wordat{478.161}{365.760}{zpl-Regular-lf-t1}{10.9090}{39.1035}{content,}
\wordat{79.370}{351.669}{zpl-Regular-lf-t1}{10.9090}{36.2073}{bounds}
\wordat{118.305}{351.669}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{136.326}{351.669}{zpl-Regular-lf-t1}{10.9090}{20.8364}{sum}
\wordat{159.890}{351.669}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{176.352}{351.669}{zpl-Regular-lf-t1}{10.9090}{17.8691}{this}
\wordat{196.948}{351.669}{zpl-Regular-lf-t1}{10.9090}{22.7236}{class}
\wordat{222.399}{351.669}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\wordat{185.690}{324.839}{zpl-Regular-lf-t1}{10.9090}{16.3636}{128}
\glyphat{202.272}{324.839}{NewPXMI}{10.9091}{24} 
\glyphat{210.005}{323.122}{NewPXMI}{7.9701}{51} 
\glyphat{214.727}{334.993}{pxsys}{10.9091}{112} 
\glyphat{223.018}{324.839}{NewPXMI}{10.9091}{33} 
\wordat{231.014}{324.839}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{246.211}{324.839}{pxsys}{10.9091}{185} 
\wordat{249.985}{324.839}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{255.658}{324.839}{NewPXMI}{10.9091}{23} 
\glyphat{262.538}{329.344}{pxsys}{7.9701}{48} 
\glyphat{265.765}{324.839}{NewPXMI}{10.9091}{33} 
\glyphat{271.940}{324.839}{pxsys}{10.9091}{186} 
\glyphat{278.747}{324.839}{pxsys}{10.9091}{20} 
\wordat{289.732}{324.839}{zpl-Regular-lf-t1}{10.9090}{16.3637}{256}
\glyphat{306.314}{324.839}{NewPXMI}{10.9091}{24} 
\glyphat{314.043}{323.122}{NewPXMI}{7.9701}{51} 
\glyphat{318.765}{324.839}{pxsys}{10.9091}{185} 
\glyphat{322.867}{324.839}{NewPXMI}{10.9091}{51} 
\glyphat{331.070}{324.839}{pxsys}{10.9091}{184} 
\wordat{340.790}{324.839}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{346.245}{324.839}{pxsys}{10.9091}{186} 
\glyphat{351.002}{332.224}{NewPXMI}{10.9091}{46} 
\glyphat{352.267}{317.355}{NewPXMI}{10.9091}{49} 
\wordat{361.815}{324.839}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{377.011}{324.839}{pxsys}{10.9091}{185} 
\wordat{380.786}{324.839}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{386.459}{324.839}{NewPXMI}{10.9091}{23} 
\glyphat{393.560}{324.839}{NewPXMI}{10.9091}{29} 
\glyphat{402.724}{324.839}{pxsys}{10.9091}{186} 
\glyphat{406.673}{324.839}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{300.568}{zpl-Regular-lf-t1}{10.9090}{21.1281}{This}
\wordat{102.881}{300.568}{zpl-Regular-lf-t1}{10.9090}{20.0772}{step}
\wordat{125.680}{300.568}{zpl-Regular-lf-t1}{10.9090}{21.0064}{may}
\wordat{149.407}{300.568}{zpl-Regular-lf-t1}{10.9090}{36.5151}{include}
\wordat{188.644}{300.568}{zpl-Regular-lf-t1}{10.9090}{24.3471}{extra}
\wordat{215.701}{300.568}{zpl-Regular-lf-t1}{10.9090}{37.3005}{indices,}
\wordat{255.723}{300.568}{zpl-Regular-lf-t1}{10.9090}{31.6921}{whose}
\wordat{290.136}{300.568}{zpl-Regular-lf-t1}{10.9090}{65.3644}{contributions}
\wordat{358.222}{300.568}{zpl-Regular-lf-t1}{10.9090}{15.1989}{are}
\wordat{376.131}{300.568}{zpl-Regular-lf-t1}{10.9090}{62.8755}{nonnegative.}
\wordat{442.944}{300.568}{zpl-Regular-lf-t1}{10.9090}{58.7273}{Multiplying}
\wordat{504.393}{300.568}{zpl-Regular-lf-t1}{10.9090}{11.9357}{by}
\wordat{79.370}{286.477}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{97.392}{286.477}{zpl-Regular-lf-t1}{10.9090}{38.1273}{number}
\wordat{138.246}{286.477}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{150.563}{286.477}{zpl-Regular-lf-t1}{10.9090}{35.3018}{classes,}
\wordat{188.592}{286.477}{zpl-Regular-lf-t1}{10.9090}{46.0582}{summing}
\wordat{237.377}{286.477}{zpl-Regular-lf-t1}{10.9090}{20.9455}{over}
\glyphat{260.832}{286.477}{NewPXMI}{10.9091}{42} 
}
\layer{
\wordat{270.192}{286.477}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{275.647}{286.477}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{296.843}{286.477}{zpl-Regular-lf-t1}{10.9090}{41.4328}{dividing}
\wordat{341.003}{286.477}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\wordat{355.501}{286.477}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{372.301}{286.477}{NewPXMI}{10.9091}{46} 
\glyphat{383.123}{286.477}{pxmiaX}{10.9091}{61} 
\wordat{394.651}{290.775}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{394.651}{282.713}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{401.650}{286.477}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{418.886}{286.477}{NewPXMI}{10.9091}{29} 
\wordat{430.777}{286.477}{zpl-Regular-lf-t1}{10.9090}{32.1273}{proves}
\wordat{465.632}{286.477}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{469.265}{286.477}{zpl-Regular-lf-t1}{10.9090}{13.6364}{7.2}
\wordat{482.901}{286.477}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\put(508.594,286.477){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{261.968}{zpl-Bold-lf-t1}{10.9090}{16.3636}{7.2.}
\wordat{101.188}{261.968}{zpl-Bold-lf-t1}{10.9090}{58.1782}{Summation}
\wordat{162.094}{261.968}{zpl-Bold-lf-t1}{10.9090}{18.7855}{and}
\wordat{183.606}{261.968}{zpl-Bold-lf-t1}{10.9090}{37.2982}{relative}
\wordat{223.632}{261.968}{zpl-Bold-lf-t1}{10.9090}{24.5236}{error}
\wordat{79.370}{242.750}{zpl-Italic-lf-t1}{10.9090}{23.4109}{Proof}
\wordat{105.508}{242.750}{zpl-Italic-lf-t1}{10.9090}{7.8764}{of}
\wordat{116.112}{242.750}{zpl-Italic-lf-t1}{10.9090}{37.9091}{Theorem}
\wordat{156.748}{242.750}{zpl-Italic-lf-t1}{10.9090}{13.6364}{1.1}
\wordat{170.385}{242.750}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{178.566}{242.750}{zpl-Regular-lf-t1}{10.9090}{12.9855}{By}
\wordat{194.834}{242.750}{zpl-Regular-lf-t1}{10.9090}{34.6949}{unique}
\wordat{232.823}{242.750}{zpl-Regular-lf-t1}{10.9090}{29.8100}{lifting}
\wordat{265.926}{242.750}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{288.047}{242.750}{zpl-Regular-lf-t1}{10.9090}{76.5112}{multiplicativity}
\wordat{363.412}{242.750}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{369.731}{242.750}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{376.185}{241.113}{NewPXMI}{7.9701}{27} 
\glyphat{381.434}{242.750}{pxsys}{10.9091}{185} 
\glyphat{385.318}{242.750}{NewPXMI}{10.9091}{49} 
\glyphat{390.914}{242.750}{pxsys}{10.9091}{185} 
\glyphat{394.470}{242.750}{NewPXMI}{10.9091}{42} 
\glyphat{403.830}{242.750}{pxsys}{10.9091}{186} 
\wordat{407.604}{246.710}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{412.088}{242.750}{pxsys}{10.9091}{186} 
\glyphat{419.670}{242.750}{pxsys}{10.9091}{20} 
\glyphat{431.757}{242.750}{NewPXMI}{10.9091}{51} 
\glyphat{437.537}{246.710}{pxsys}{7.9701}{106} 
\glyphat{439.689}{246.710}{NewPXMI}{7.9701}{42} 
\glyphat{446.527}{246.710}{pxsys}{7.9701}{106} 
\wordat{449.337}{242.750}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{457.738}{242.750}{zpl-Regular-lf-t1}{10.9090}{14.7993}{Set}
\glyphat{475.710}{242.750}{NewPXMI_gnu}{10.9091}{19} 
\glyphat{485.539}{242.750}{pxmiaX}{10.9091}{61} 
\glyphat{496.645}{242.750}{pxsys}{10.9091}{185} 
\wordat{500.419}{242.750}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{508.612}{242.750}{pxsys}{10.9091}{184} 
\wordat{79.370}{228.658}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{96.606}{228.658}{NewPXMI}{10.9091}{29} 
\glyphat{105.770}{228.658}{pxsys}{10.9091}{186} 
\glyphat{109.541}{232.618}{pxsys}{7.9701}{0} 
\wordat{114.873}{232.618}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{119.356}{228.658}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{126.021}{228.658}{zpl-Regular-lf-t1}{10.9090}{25.3200}{Since}
\wordat{154.069}{228.658}{zpl-Regular-lf-t1}{10.9090}{19.1564}{min}
\glyphat{173.225}{228.658}{pxsys}{10.9091}{185} 
\glyphat{177.327}{228.658}{NewPXMI}{10.9091}{71} 
\glyphat{183.654}{228.658}{NewPXMI}{10.9091}{150} 
\glyphat{188.749}{228.658}{NewPXMI}{10.9091}{71} 
\wordat{194.745}{232.618}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{199.228}{228.658}{pxsys}{10.9091}{186} 
\glyphat{206.035}{228.658}{pxsys}{10.9091}{20} 
\glyphat{217.348}{228.658}{NewPXMI}{10.9091}{71} 
\wordat{223.343}{232.618}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{227.328}{232.618}{pxsys}{7.9701}{184} 
\glyphat{232.580}{232.618}{NewPXMI_gnu}{7.9701}{19} 
\wordat{240.205}{228.658}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\glyphat{256.994}{228.658}{NewPXMI}{10.9091}{71} 
\glyphat{266.256}{228.658}{NewPXMI_gnu}{10.9091}{55} 
\wordat{276.827}{228.658}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{282.281}{228.658}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{173.380}{205.112}{pxsys}{10.9091}{68} 
\glyphat{183.630}{203.476}{NewPXMI}{7.9701}{27} 
\glyphat{188.879}{205.112}{pxsys}{10.9091}{185} 
\glyphat{192.763}{205.112}{NewPXMI}{10.9091}{37} 
\glyphat{200.301}{205.112}{NewPXMI}{10.9091}{150} 
\glyphat{205.286}{205.112}{NewPXMI}{10.9091}{29} 
\glyphat{214.450}{205.112}{pxsys}{10.9091}{186} 
\glyphat{221.246}{205.112}{pxsys}{10.9091}{20} 
\glyphat{232.014}{205.112}{NewPXMI}{10.9091}{46} 
\wordat{239.815}{209.618}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{243.800}{209.618}{pxsys}{7.9701}{184} 
\glyphat{249.052}{209.618}{NewPXMI_gnu}{7.9701}{19} 
\glyphat{255.768}{216.872}{txexs}{11.4873}{214} 
\glyphat{256.399}{191.761}{NewPXMI}{7.9701}{63} 
\glyphat{260.783}{191.761}{pxsys}{7.9701}{50} 
\glyphat{265.676}{191.761}{NewPXMI}{7.9701}{37} 
\glyphat{271.336}{205.112}{pxsys}{10.9091}{185} 
\wordat{275.111}{205.112}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{282.987}{205.112}{pxsys}{10.9091}{184} 
\glyphat{293.034}{205.112}{NewPXMI}{10.9091}{51} 
\glyphat{299.143}{205.112}{NewPXMI}{10.9091}{63} 
\glyphat{305.148}{209.618}{pxsys}{7.9701}{0} 
\wordat{310.480}{209.618}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
}
\layer{
\glyphat{314.465}{209.618}{pxsys}{7.9701}{0} 
\glyphat{319.717}{209.618}{NewPXMI_gnu}{7.9701}{19} 
\glyphat{324.615}{205.112}{pxsys}{10.9091}{186} 
\glyphat{221.251}{171.969}{pxsys}{10.9091}{20} 
\glyphat{232.564}{171.969}{NewPXMI}{10.9091}{52} 
\wordat{237.568}{176.474}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{241.553}{176.474}{pxsys}{7.9701}{157} 
\wordat{245.411}{176.474}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{249.894}{182.122}{pxsys}{10.9091}{112} 
\glyphat{258.185}{171.969}{NewPXMI}{10.9091}{29} 
\glyphat{269.498}{171.969}{NewPXMI_gnu}{10.9091}{18} 
\glyphat{275.334}{171.969}{pxsys}{10.9091}{185} 
\wordat{279.109}{171.969}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{286.985}{171.969}{pxsys}{10.9091}{184} 
\glyphat{296.596}{171.969}{NewPXMI_gnu}{10.9091}{19} 
\glyphat{302.618}{171.969}{pxsys}{10.9091}{186} 
\glyphat{306.632}{176.474}{NewPXMI}{7.9701}{51} 
\glyphat{314.385}{171.969}{pxsys}{10.9091}{20} 
\glyphat{325.698}{171.969}{NewPXMI}{10.9091}{52} 
\wordat{330.702}{176.474}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{334.687}{176.474}{pxsys}{7.9701}{157} 
\wordat{338.545}{176.474}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{343.028}{182.122}{pxsys}{10.9091}{112} 
\glyphat{351.319}{171.969}{NewPXMI}{10.9091}{29} 
\glyphat{362.304}{171.969}{pxsys}{10.9091}{185} 
\wordat{366.079}{171.969}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{373.955}{171.969}{pxsys}{10.9091}{184} 
\wordat{383.675}{171.969}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{400.912}{171.969}{NewPXMI}{10.9091}{29} 
\glyphat{410.075}{171.969}{pxsys}{10.9091}{186} 
\glyphat{414.086}{176.474}{NewPXMI}{7.9701}{51} 
\glyphat{418.983}{171.969}{NewPXMI}{10.9091}{149} 
\wordat{496.099}{171.969}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(7.5)}
\wordat{79.370}{150.164}{zpl-Regular-lf-t1}{10.9090}{24.3131}{Here}
\wordat{106.700}{150.164}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{114.740}{150.164}{pxsys}{10.9091}{184} 
\glyphat{124.951}{150.164}{NewPXMI}{10.9091}{51} 
\glyphat{130.733}{150.164}{NewPXMI}{10.9091}{71} 
\glyphat{140.169}{150.164}{pxsys}{10.9091}{20} 
\glyphat{151.547}{150.164}{pxsys}{10.9091}{185} 
\wordat{155.322}{150.164}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{163.362}{150.164}{pxsys}{10.9091}{184} 
\glyphat{173.573}{150.164}{NewPXMI}{10.9091}{71} 
\glyphat{179.573}{150.164}{pxsys}{10.9091}{186} 
\glyphat{183.589}{154.124}{NewPXMI}{7.9701}{51} 
\wordat{191.329}{150.164}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{208.686}{150.164}{NewPXMI}{10.9091}{71} 
\glyphat{218.122}{150.164}{pxsys}{10.9091}{21} 
\wordat{229.501}{150.164}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{234.958}{150.164}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{240.833}{150.164}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{262.685}{158.210}{txexs}{11.4873}{206} 
\glyphat{273.779}{147.633}{NewPXMI}{7.9701}{63} 
\glyphat{278.163}{147.633}{pxsys}{7.9701}{50} 
\glyphat{283.056}{147.633}{NewPXMI}{7.9701}{37} 
\glyphat{288.823}{150.164}{pxsys}{10.9091}{185} 
\wordat{292.598}{150.164}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{300.638}{150.164}{pxsys}{10.9091}{184} 
\glyphat{310.848}{150.164}{NewPXMI}{10.9091}{63} 
\glyphat{316.848}{154.124}{pxsys}{7.9701}{0} 
\wordat{322.180}{154.124}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{326.165}{154.124}{pxsys}{7.9701}{0} 
\glyphat{331.417}{154.124}{NewPXMI_gnu}{7.9701}{19} 
\glyphat{336.315}{150.164}{pxsys}{10.9091}{186} 
\wordat{343.106}{150.164}{zpl-Regular-lf-t1}{10.9090}{25.9710}{sums}
\glyphat{372.203}{150.164}{NewPXMI}{10.9091}{49} 
\glyphat{377.800}{154.124}{pxsys}{7.9701}{0} 
\wordat{383.132}{154.124}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{387.117}{154.124}{pxsys}{7.9701}{0} 
\glyphat{392.369}{154.124}{NewPXMI_gnu}{7.9701}{19} 
\wordat{400.284}{150.164}{zpl-Regular-lf-t1}{10.9090}{21.3755}{over}
\wordat{424.675}{150.164}{zpl-Regular-lf-t1}{10.9090}{36.5086}{distinct}
\wordat{464.199}{150.164}{zpl-Regular-lf-t1}{10.9090}{51.7084}{squarefree}
\wordat{79.370}{136.073}{zpl-Regular-lf-t1}{10.9090}{41.8608}{integers.}
\wordat{130.478}{136.073}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{153.600}{136.073}{zpl-Regular-lf-t1}{10.9090}{16.9914}{last}
\wordat{175.087}{136.073}{zpl-Regular-lf-t1}{10.9090}{32.2135}{bound}
\wordat{211.796}{136.073}{zpl-Regular-lf-t1}{10.9090}{35.7297}{follows}
\wordat{252.021}{136.073}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{268.534}{136.073}{zpl-Regular-lf-t1}{10.9090}{57.0162}{integration.}
\wordat{334.797}{136.073}{zpl-Regular-lf-t1}{10.9090}{68.0099}{Consequently}
\wordat{407.304}{136.073}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{410.937}{136.073}{zpl-Regular-lf-t1}{10.9090}{13.6364}{7.2}
\wordat{424.573}{136.073}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{432.702}{136.073}{zpl-Regular-lf-t1}{10.9090}{28.1075}{gives,}
\wordat{465.750}{136.073}{zpl-Regular-lf-t1}{10.9090}{22.8777}{even}
\wordat{493.123}{136.073}{zpl-Regular-lf-t1}{10.9090}{22.7776}{with}
\wordat{79.370}{121.982}{zpl-Regular-lf-t1}{10.9090}{58.2546}{unrestricted}
\wordat{140.352}{121.982}{zpl-Regular-lf-t1}{10.9090}{33.4473}{height,}
\glyphat{136.781}{103.190}{txexs}{11.4873}{12} 
\glyphat{136.781}{96.295}{txexs}{11.4873}{12} 
\glyphat{139.770}{93.339}{NewPXMI}{10.9091}{35} 
\glyphat{148.258}{91.703}{pxsys}{7.9701}{80} 
\glyphat{155.403}{93.339}{pxsys}{10.9091}{185} 
\glyphat{159.396}{93.339}{NewPXMI}{10.9091}{27} 
\glyphat{166.225}{93.339}{NewPXMI}{10.9091}{150} 
\glyphat{171.210}{93.339}{NewPXMI}{10.9091}{29} 
\glyphat{180.374}{93.339}{pxsys}{10.9091}{186} 
\glyphat{186.570}{93.339}{pxsys}{10.9091}{0} 
\glyphat{196.508}{93.339}{NewPXMI}{10.9091}{29} 
}
\layer{
\glyphat{205.672}{93.339}{pxmiaX}{10.9091}{83} 
\glyphat{214.422}{91.703}{pxsys}{7.9701}{80} 
\glyphat{221.567}{93.339}{pxsys}{10.9091}{185} 
\glyphat{225.560}{93.339}{NewPXMI}{10.9091}{27} 
\glyphat{232.062}{93.339}{pxsys}{10.9091}{186} 
\glyphat{235.836}{103.190}{txexs}{11.4873}{12} 
\glyphat{235.836}{96.295}{txexs}{11.4873}{12} 
\glyphat{241.528}{93.339}{pxsys}{10.9091}{28} 
\glyphat{252.469}{91.622}{NewPXMI}{7.9701}{51} 
\glyphat{260.222}{103.493}{pxsys}{10.9091}{112} 
\glyphat{268.513}{93.339}{NewPXMI}{10.9091}{29} 
\glyphat{279.498}{93.339}{pxsys}{10.9091}{185} 
\wordat{283.273}{93.339}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{298.469}{93.339}{pxsys}{10.9091}{185} 
\wordat{302.244}{93.339}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{307.917}{93.339}{NewPXMI}{10.9091}{29} 
\glyphat{317.080}{93.339}{pxsys}{10.9091}{186} 
\glyphat{320.855}{93.339}{pxsys}{10.9091}{186} 
\glyphat{324.864}{97.845}{NewPXMI}{7.9701}{51} 
\glyphat{332.324}{109.553}{txexs}{11.4873}{18} 
\glyphat{336.794}{93.339}{pxsys}{10.9091}{185} 
\wordat{340.569}{93.339}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{348.445}{93.339}{pxsys}{10.9091}{184} 
\glyphat{358.492}{93.339}{NewPXMI}{10.9091}{51} 
\glyphat{364.274}{93.339}{pxsys}{10.9091}{186} 
\glyphat{368.053}{97.845}{pxsys}{7.9701}{106} 
\glyphat{370.285}{97.845}{pxmiaX}{7.9701}{6} 
\glyphat{375.744}{97.845}{pxsys}{7.9701}{185} 
\glyphat{378.661}{97.845}{NewPXMI}{7.9701}{27} 
\glyphat{383.411}{97.845}{pxsys}{7.9701}{186} 
\glyphat{386.169}{97.845}{pxsys}{7.9701}{106} 
\glyphat{391.403}{93.339}{pxsys}{10.9091}{184} 
\wordat{402.321}{101.625}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{417.517}{101.625}{pxsys}{10.9091}{185} 
\wordat{421.292}{101.625}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{426.965}{101.625}{NewPXMI}{10.9091}{23} 
\glyphat{434.066}{101.625}{NewPXMI}{10.9091}{29} 
\glyphat{443.230}{101.625}{pxsys}{10.9091}{186} 
\wordat{411.464}{85.856}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{428.700}{85.856}{NewPXMI}{10.9091}{29} 
\glyphat{448.429}{109.553}{txexs}{11.4873}{19} 
\glyphat{455.581}{93.339}{NewPXMI}{10.9091}{149} 
\wordat{496.097}{93.339}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(7.6)}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(222.800,334.993){\rule{6.393bp}{0.638bp}}
\put(351.220,327.473){\rule{7.582bp}{0.644bp}}
\put(394.651,289.111){\rule{3.985bp}{0.644bp}}
\put(257.967,182.123){\rule{9.382bp}{0.638bp}}
\put(351.101,182.123){\rule{9.382bp}{0.638bp}}
\put(268.295,103.493){\rule{9.382bp}{0.638bp}}
\put(402.321,95.973){\rule{44.684bp}{0.644bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(154.323,577.769){\hyperlink{sheet17}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(502.091,562.969){\hyperlink{sheet13}{\linkarea{\rule{15.356bp}{13.043bp}}}}
\put(341.213,362.396){\hyperlink{sheet8}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(468.264,283.113){\hyperlink{sheet17}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(155.752,238.770){\hyperlink{sheet3}{\linkarea{\rule{15.629bp}{12.896bp}}}}
\put(409.941,132.710){\hyperlink{sheet17}{\linkarea{\rule{15.629bp}{12.334bp}}}}
}}
\finishsheet
\startsheet{19}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{19}
\wordat{92.387}{751.561}{zpl-Regular-lf-t1}{10.9090}{21.9805}{Take}
\glyphat{116.612}{751.561}{NewPXMI}{10.9091}{23} 
\glyphat{126.528}{751.561}{pxmiaX}{10.9091}{61} 
\wordat{136.859}{751.561}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{157.576}{751.561}{pxsys}{10.9091}{185} 
\wordat{161.350}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{167.132}{751.561}{NewPXMI}{10.9091}{150} 
\wordat{171.888}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.9055}{ht}
\glyphat{181.794}{751.561}{pxsys}{10.9091}{185} 
\glyphat{185.787}{751.561}{NewPXMI}{10.9091}{27} 
\glyphat{192.288}{751.561}{pxsys}{10.9091}{186} 
\glyphat{196.063}{751.561}{pxsys}{10.9091}{186} 
\glyphat{202.870}{751.561}{pxsys}{10.9091}{20} 
\glyphat{214.074}{751.561}{NewPXMI}{10.9091}{29} 
\glyphat{223.394}{755.521}{NewPXMI}{7.9701}{22} 
\glyphat{229.228}{755.521}{pxsys}{7.9701}{184} 
\wordat{234.560}{755.521}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{239.044}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{245.416}{751.561}{zpl-Regular-lf-t1}{10.9090}{12.4763}{By}
\wordat{259.922}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{263.555}{751.561}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.5}
\wordat{277.191}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{282.849}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{302.974}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{306.607}{751.561}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.8}
\wordat{320.243}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{323.876}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\glyphat{328.714}{759.606}{txexs}{11.4873}{206} 
\glyphat{339.808}{749.030}{NewPXMI}{7.9701}{63} 
\glyphat{344.192}{749.030}{pxsys}{7.9701}{50} 
\glyphat{348.926}{749.030}{pxmiaX}{7.9701}{6} 
\glyphat{354.385}{749.030}{pxsys}{7.9701}{185} 
\glyphat{357.302}{749.030}{NewPXMI}{7.9701}{27} 
\glyphat{362.053}{749.030}{pxsys}{7.9701}{186} 
\glyphat{367.454}{751.561}{NewPXMI}{10.9091}{63} 
\glyphat{376.487}{751.561}{pxsys}{10.9091}{20} 
\glyphat{387.909}{751.561}{NewPXMI}{10.9091}{48} 
\glyphat{393.298}{751.561}{pxmiaX}{10.9091}{1} 
\glyphat{403.836}{751.561}{pxsys}{10.9091}{20} 
\glyphat{415.039}{751.561}{NewPXMI}{10.9091}{29} 
\glyphat{424.363}{755.521}{NewPXMI}{7.9701}{24} 
\glyphat{430.157}{755.521}{pxsys}{7.9701}{185} 
\glyphat{433.074}{755.521}{NewPXMI}{7.9701}{25} 
\glyphat{439.913}{755.521}{NewPXMI}{7.9701}{150} 
\glyphat{442.224}{755.521}{NewPXMI}{7.9701}{22} 
\glyphat{448.058}{755.521}{pxsys}{7.9701}{186} 
\wordat{453.339}{751.561}{zpl-Regular-lf-t1}{10.9090}{13.4599}{for}
\wordat{468.819}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{476.196}{751.561}{zpl-Regular-lf-t1}{10.9090}{39.7061}{constant}
\glyphat{79.588}{737.470}{NewPXMI}{10.9091}{24} 
\glyphat{87.519}{737.470}{pxsys}{10.9091}{185} 
\glyphat{91.512}{737.470}{NewPXMI}{10.9091}{25} 
\glyphat{100.872}{737.470}{NewPXMI}{10.9091}{150} 
\glyphat{105.857}{737.470}{NewPXMI}{10.9091}{22} 
\glyphat{113.843}{737.470}{pxsys}{10.9091}{186} 
\wordat{117.617}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{124.283}{737.470}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{143.068}{737.470}{zpl-Regular-lf-t1}{10.9090}{21.8727}{each}
\glyphat{167.995}{737.470}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{178.064}{737.470}{NewPXMI_gnu}{10.9091}{55} 
\wordat{188.635}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{194.090}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{231.007}{710.459}{pxsys}{10.9091}{185} 
\wordat{234.782}{710.459}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{242.658}{710.459}{pxsys}{10.9091}{184} 
\glyphat{252.705}{710.459}{NewPXMI}{10.9091}{51} 
\glyphat{258.487}{710.459}{pxsys}{10.9091}{186} 
\glyphat{262.266}{714.965}{pxsys}{7.9701}{106} 
\glyphat{264.498}{714.965}{pxmiaX}{7.9701}{6} 
\glyphat{269.957}{714.965}{pxsys}{7.9701}{185} 
\glyphat{272.874}{714.965}{NewPXMI}{7.9701}{27} 
\glyphat{277.624}{714.965}{pxsys}{7.9701}{186} 
\glyphat{280.382}{714.965}{pxsys}{7.9701}{106} 
\glyphat{286.222}{710.459}{pxsys}{10.9091}{28} 
\glyphat{297.083}{708.823}{NewPXMI}{7.9701}{25} 
\glyphat{303.921}{708.823}{NewPXMI}{7.9701}{150} 
\glyphat{306.312}{708.823}{NewPXMI_gnu}{7.9701}{13} 
\glyphat{314.822}{716.863}{txexs}{11.4873}{169} 
\glyphat{314.822}{709.969}{txexs}{11.4873}{173} 
\glyphat{314.822}{693.376}{txexs}{11.4873}{171} 
\glyphat{324.830}{722.219}{txexs}{11.4873}{214} 
\glyphat{320.232}{696.654}{NewPXMI}{7.9701}{63} 
\glyphat{324.616}{696.654}{pxsys}{7.9701}{50} 
\glyphat{329.350}{696.654}{pxmiaX}{7.9701}{6} 
\glyphat{334.809}{696.654}{pxsys}{7.9701}{185} 
\glyphat{337.726}{696.654}{NewPXMI}{7.9701}{27} 
\glyphat{342.477}{696.654}{pxsys}{7.9701}{186} 
\glyphat{347.380}{710.459}{NewPXMI}{10.9091}{63} 
\glyphat{353.380}{716.863}{txexs}{11.4873}{170} 
\glyphat{353.380}{709.969}{txexs}{11.4873}{174} 
\glyphat{353.380}{693.376}{txexs}{11.4873}{172} 
\glyphat{358.790}{730.379}{NewPXMI_gnu}{7.9701}{13} 
\wordat{79.370}{679.447}{zpl-Regular-lf-t1}{10.9090}{11.9122}{by}
}
\layer{
\wordat{94.020}{679.447}{zpl-Regular-lf-t1}{10.9090}{51.2146}{separating}
\wordat{147.973}{679.447}{zpl-Regular-lf-t1}{10.9090}{15.4781}{the}
\wordat{166.178}{679.447}{zpl-Regular-lf-t1}{10.9090}{34.2792}{finitely}
\wordat{203.195}{679.447}{zpl-Regular-lf-t1}{10.9090}{27.4454}{many}
\wordat{233.378}{679.447}{zpl-Regular-lf-t1}{10.9090}{33.9260}{primes}
\wordat{270.042}{679.447}{zpl-Regular-lf-t1}{10.9090}{22.5989}{with}
\glyphat{295.707}{679.447}{NewPXMI}{10.9091}{63} 
\glyphat{301.946}{683.407}{NewPXMI_gnu}{7.9701}{13} 
\glyphat{310.693}{679.447}{NewPXMI_gnu}{10.9091}{53} 
\wordat{321.275}{679.447}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{329.151}{679.447}{pxsys}{10.9091}{184} 
\glyphat{339.100}{679.447}{NewPXMI}{10.9091}{25} 
\wordat{348.129}{679.447}{zpl-Regular-lf-t1}{10.9090}{2.7600}{.}
\wordat{354.841}{679.447}{zpl-Regular-lf-t1}{10.9090}{46.7655}{Choosing}
\glyphat{404.673}{679.447}{NewPXMI_gnu}{10.9091}{13} 
\wordat{414.224}{679.447}{zpl-Regular-lf-t1}{10.9090}{26.3746}{small}
\wordat{443.336}{679.447}{zpl-Regular-lf-t1}{10.9090}{32.5128}{proves}
\wordat{478.587}{679.447}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{482.220}{679.447}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.5}
\wordat{495.856}{679.447}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{502.222}{679.447}{zpl-Regular-lf-t1}{10.9090}{13.8994}{for}
\wordat{79.370}{665.356}{zpl-Regular-lf-t1}{10.9090}{25.4036}{finite}
\glyphat{108.077}{665.356}{pxsys}{10.9091}{80} 
\wordat{117.176}{665.356}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{125.622}{665.356}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{145.317}{665.356}{zpl-Regular-lf-t1}{10.9090}{12.0397}{an}
\wordat{160.661}{665.356}{zpl-Regular-lf-t1}{10.9090}{35.1177}{infinite}
\wordat{199.084}{665.356}{zpl-Regular-lf-t1}{10.9090}{16.4572}{set,}
\wordat{218.980}{665.356}{zpl-Regular-lf-t1}{10.9090}{38.0108}{exhaust}
\wordat{260.295}{665.356}{zpl-Regular-lf-t1}{10.9090}{6.8655}{it}
\wordat{270.465}{665.356}{zpl-Regular-lf-t1}{10.9090}{12.0063}{by}
\wordat{285.777}{665.356}{zpl-Regular-lf-t1}{10.9090}{25.4036}{finite}
\wordat{314.485}{665.356}{zpl-Regular-lf-t1}{10.9090}{38.7563}{subsets.}
\wordat{358.905}{665.356}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{378.600}{665.356}{zpl-Regular-lf-t1}{10.9090}{24.3242}{fixed}
\glyphat{406.449}{665.356}{NewPXMI}{10.9091}{27} 
\glyphat{413.278}{665.356}{NewPXMI}{10.9091}{150} 
\glyphat{418.264}{665.356}{NewPXMI}{10.9091}{29} 
\wordat{430.727}{665.356}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{449.632}{665.356}{zpl-Regular-lf-t1}{10.9090}{35.1399}{sample}
\wordat{488.077}{665.356}{zpl-Regular-lf-t1}{10.9090}{27.8293}{count}
\wordat{79.370}{651.265}{zpl-Regular-lf-t1}{10.9090}{48.0031}{stabilizes,}
\wordat{130.522}{651.265}{zpl-Regular-lf-t1}{10.9090}{24.7026}{since}
\wordat{158.285}{651.265}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{183.655}{651.265}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{196.496}{651.265}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{215.145}{651.265}{zpl-Regular-lf-t1}{10.9090}{34.5613}{finitely}
\wordat{252.766}{651.265}{zpl-Regular-lf-t1}{10.9090}{27.6735}{many}
\wordat{283.500}{651.265}{zpl-Regular-lf-t1}{10.9090}{40.3920}{nonzero}
\wordat{326.952}{651.265}{zpl-Regular-lf-t1}{10.9090}{31.5124}{values}
\wordat{361.524}{651.265}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{381.342}{651.265}{zpl-Regular-lf-t1}{10.9090}{34.5613}{finitely}
\wordat{418.963}{651.265}{zpl-Regular-lf-t1}{10.9090}{27.6624}{many}
\wordat{449.686}{651.265}{zpl-Regular-lf-t1}{10.9090}{29.4761}{prime}
\wordat{482.222}{651.265}{zpl-Regular-lf-t1}{10.9090}{35.5961}{factors.}
\wordat{79.032}{637.174}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{100.021}{637.174}{zpl-Regular-lf-t1}{10.9090}{24.9055}{finite}
\wordat{127.654}{637.174}{zpl-Regular-lf-t1}{10.9090}{43.0910}{products}
\wordat{173.472}{637.174}{zpl-Regular-lf-t1}{10.9090}{41.5746}{decrease}
\wordat{217.774}{637.174}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\wordat{229.905}{637.174}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{233.538}{637.174}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.4}
\wordat{247.174}{637.174}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\wordat{257.472}{637.174}{zpl-Regular-lf-t1}{10.9090}{20.8364}{This}
\wordat{281.036}{637.174}{zpl-Regular-lf-t1}{10.9090}{32.1273}{proves}
\wordat{315.890}{637.174}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{333.912}{637.174}{zpl-Regular-lf-t1}{10.9090}{24.9382}{same}
\wordat{361.578}{637.174}{zpl-Regular-lf-t1}{10.9090}{40.2873}{estimate}
\wordat{404.592}{637.174}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{421.054}{637.174}{zpl-Regular-lf-t1}{10.9090}{11.8037}{all}
\glyphat{435.585}{637.174}{pxsys}{10.9091}{80} 
\wordat{444.683}{637.174}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{623.082}{zpl-Regular-lf-t1}{10.9090}{40.4010}{Suppose}
\wordat{135.375}{623.082}{zpl-Regular-lf-t1}{10.9090}{18.6984}{that}
\wordat{156.661}{623.082}{zpl-Regular-lf-t1}{10.9090}{12.0593}{no}
\wordat{171.307}{623.082}{zpl-Regular-lf-t1}{10.9090}{22.1516}{local}
\wordat{196.046}{623.082}{zpl-Regular-lf-t1}{10.9090}{26.9839}{factor}
\wordat{225.617}{623.082}{zpl-Regular-lf-t1}{10.9090}{43.4693}{vanishes.}
\wordat{272.978}{623.082}{zpl-Regular-lf-t1}{10.9090}{15.7370}{For}
\glyphat{291.627}{623.082}{NewPXMI}{10.9091}{63} 
\glyphat{300.660}{623.082}{pxsys}{10.9091}{20} 
\wordat{311.645}{623.082}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{317.427}{623.082}{NewPXMI}{10.9091}{51} 
\wordat{325.791}{623.082}{zpl-Regular-lf-t1}{10.9090}{21.4353}{each}
\wordat{349.813}{623.082}{zpl-Regular-lf-t1}{10.9090}{48.7399}{remaining}
\wordat{401.141}{623.082}{zpl-Regular-lf-t1}{10.9090}{26.9839}{factor}
\wordat{430.712}{623.082}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{440.943}{623.082}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{452.361}{623.082}{zpl-Regular-lf-t1}{10.9090}{21.4246}{least}
\glyphat{476.703}{623.082}{NewPXMI}{10.9091}{63} 
\glyphat{482.703}{627.042}{pxsys}{7.9701}{0} 
\wordat{488.035}{627.042}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{492.518}{623.082}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{497.810}{623.082}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{79.370}{608.991}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{96.865}{608.991}{NewPXMI}{10.9091}{63} 
\glyphat{106.716}{608.991}{NewPXMI_gnu}{10.9091}{55} 
\wordat{117.876}{608.991}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{123.658}{608.991}{NewPXMI}{10.9091}{51} 
\wordat{132.600}{608.991}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
}
\layer{
\wordat{151.349}{608.991}{zpl-Regular-lf-t1}{10.9090}{55.3137}{description}
\wordat{209.812}{608.991}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{224.979}{608.991}{zpl-Regular-lf-t1}{10.9090}{33.2261}{classes}
\wordat{261.365}{608.991}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\wordat{289.840}{608.991}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{298.563}{608.991}{zpl-Regular-lf-t1}{10.9090}{27.6068}{lower}
\wordat{329.330}{608.991}{zpl-Regular-lf-t1}{10.9090}{32.2135}{bound}
\wordat{364.693}{608.991}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{377.630}{608.991}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{385.746}{608.991}{pxsys}{10.9091}{0} 
\glyphat{396.034}{608.991}{NewPXMI}{10.9091}{51} 
\glyphat{401.816}{608.991}{pxsys}{10.9091}{157} 
\glyphat{407.423}{608.991}{NewPXMI}{10.9091}{63} 
\wordat{413.423}{608.991}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{421.424}{608.991}{zpl-Regular-lf-t1}{10.9090}{22.9778}{Both}
\wordat{447.562}{608.991}{zpl-Regular-lf-t1}{10.9090}{36.9314}{bounds}
\wordat{487.642}{608.991}{zpl-Regular-lf-t1}{10.9090}{28.6862}{imply}
\wordat{79.097}{594.900}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{85.992}{594.900}{pxsys}{10.9091}{0} 
\glyphat{94.839}{594.900}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{101.290}{593.264}{NewPXMI}{7.9701}{27} 
\glyphat{106.538}{594.900}{pxsys}{10.9091}{185} 
\glyphat{110.640}{594.900}{NewPXMI}{10.9091}{63} 
\wordat{116.640}{598.860}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{121.123}{594.900}{pxsys}{10.9091}{186} 
\glyphat{124.898}{594.900}{pxsys}{10.9091}{157} 
\glyphat{130.505}{594.900}{NewPXMI}{10.9091}{63} 
\wordat{136.505}{598.860}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{144.019}{594.900}{pxsys}{10.9091}{21} 
\glyphat{155.004}{594.900}{pxsys}{10.9091}{185} 
\wordat{158.779}{594.900}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{165.674}{594.900}{pxsys}{10.9091}{184} 
\glyphat{174.728}{594.900}{NewPXMI}{10.9091}{51} 
\glyphat{180.510}{594.900}{pxsys}{10.9091}{186} 
\glyphat{184.289}{598.860}{pxsys}{7.9701}{0} 
\wordat{189.621}{598.860}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\wordat{194.105}{594.900}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{200.562}{594.900}{zpl-Regular-lf-t1}{10.9090}{11.3751}{At}
\wordat{214.215}{594.900}{zpl-Regular-lf-t1}{10.9090}{24.1508}{good}
\wordat{240.653}{594.900}{zpl-Regular-lf-t1}{10.9090}{32.8532}{primes}
\glyphat{276.116}{594.900}{NewPXMI}{10.9091}{63} 
\glyphat{285.378}{594.900}{NewPXMI_gnu}{10.9091}{55} 
\wordat{295.949}{594.900}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{301.621}{594.900}{NewPXMI}{10.9091}{25} 
\wordat{312.933}{594.900}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{330.210}{594.900}{zpl-Regular-lf-t1}{10.9090}{37.6962}{product}
\wordat{370.183}{594.900}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{380.115}{594.900}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{391.233}{594.900}{zpl-Regular-lf-t1}{10.9090}{21.4246}{least}
\glyphat{414.946}{602.946}{txexs}{11.4873}{206} 
\glyphat{426.039}{592.369}{NewPXMI}{7.9701}{63} 
\glyphat{430.590}{592.369}{NewPXMI_gnu}{7.9701}{55} 
\wordat{436.097}{592.369}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{440.242}{592.369}{NewPXMI}{7.9701}{25} 
\glyphat{447.339}{594.900}{pxsys}{10.9091}{185} 
\wordat{451.114}{594.900}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{458.008}{594.900}{pxsys}{10.9091}{0} 
\glyphat{466.964}{594.900}{NewPXMI}{10.9091}{25} 
\glyphat{475.997}{594.900}{pxsys}{10.9091}{157} 
\glyphat{481.604}{594.900}{NewPXMI}{10.9091}{63} 
\wordat{487.602}{598.860}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{492.085}{594.900}{pxsys}{10.9091}{186} 
\glyphat{499.121}{594.900}{NewPXMI_gnu}{10.9091}{55} 
\wordat{509.692}{594.900}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{515.142}{594.900}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{79.370}{579.128}{zpl-Regular-lf-t1}{10.9090}{68.0099}{Consequently}
\glyphat{150.606}{579.128}{pxmiaX}{10.9091}{83} 
\glyphat{159.355}{577.492}{pxsys}{7.9701}{80} 
\glyphat{166.500}{579.128}{pxsys}{10.9091}{185} 
\glyphat{170.493}{579.128}{NewPXMI}{10.9091}{27} 
\glyphat{176.995}{579.128}{pxsys}{10.9091}{186} 
\glyphat{180.769}{583.088}{pxsys}{7.9701}{0} 
\wordat{186.101}{583.088}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{194.300}{579.128}{pxsys}{10.9091}{28} 
\glyphat{205.161}{577.492}{NewPXMI}{7.9701}{25} 
\glyphat{215.974}{579.128}{pxsys}{10.9091}{185} 
\wordat{219.749}{579.128}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{227.898}{579.128}{pxsys}{10.9091}{184} 
\glyphat{238.229}{579.128}{NewPXMI}{10.9091}{51} 
\glyphat{244.010}{579.128}{pxsys}{10.9091}{186} 
\wordat{247.782}{583.088}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{251.767}{583.088}{pxsys}{7.9701}{106} 
\glyphat{253.999}{583.088}{pxmiaX}{7.9701}{6} 
\glyphat{259.458}{583.088}{pxsys}{7.9701}{185} 
\glyphat{262.375}{583.088}{NewPXMI}{7.9701}{27} 
\glyphat{267.125}{583.088}{pxsys}{7.9701}{186} 
\glyphat{269.883}{583.088}{pxsys}{7.9701}{106} 
\glyphat{276.408}{579.128}{pxsys}{10.9091}{28} 
\glyphat{287.269}{577.492}{NewPXMI}{7.9701}{25} 
\glyphat{294.107}{577.492}{NewPXMI}{7.9701}{150} 
\glyphat{296.419}{577.492}{NewPXMI}{7.9701}{22} 
\glyphat{302.492}{577.492}{NewPXMI}{7.9701}{150} 
\glyphat{304.883}{577.492}{NewPXMI_gnu}{7.9701}{16} 
\glyphat{313.523}{579.128}{NewPXMI}{10.9091}{29} 
\glyphat{322.926}{583.088}{NewPXMI_gnu}{7.9701}{16} 
\wordat{330.853}{579.128}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{348.089}{579.128}{zpl-Regular-lf-t1}{10.9090}{27.1394}{every}
\glyphat{378.781}{579.128}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{388.490}{579.128}{NewPXMI_gnu}{10.9091}{55} 
\wordat{399.737}{579.128}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
}
\layer{
\wordat{405.194}{579.128}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{413.395}{579.128}{zpl-Regular-lf-t1}{10.9090}{31.1786}{Apply}
\wordat{447.799}{579.128}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{451.432}{579.128}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.5}
\wordat{465.068}{579.128}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{471.921}{579.128}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{498.255}{579.128}{NewPXMI_gnu}{10.9091}{17} 
\glyphat{503.753}{579.128}{pxsys}{10.9091}{157} 
\wordat{509.033}{579.128}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{514.487}{579.128}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{79.370}{565.037}{zpl-Regular-lf-t1}{10.9090}{20.5966}{take}
\glyphat{103.034}{565.037}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{111.838}{565.037}{pxmiaX}{10.9091}{61} 
\glyphat{122.507}{565.037}{NewPXMI_gnu}{10.9091}{17} 
\glyphat{128.005}{565.037}{pxsys}{10.9091}{157} 
\wordat{133.285}{565.037}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{141.480}{565.037}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{163.056}{565.037}{zpl-Regular-lf-t1}{10.9090}{31.6905}{divide}
\wordat{197.484}{565.037}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\glyphat{212.454}{565.037}{NewPXMI}{10.9091}{29} 
\glyphat{221.618}{565.037}{pxmiaX}{10.9091}{83} 
\glyphat{230.367}{563.401}{pxsys}{7.9701}{80} 
\glyphat{237.512}{565.037}{pxsys}{10.9091}{185} 
\glyphat{241.505}{565.037}{NewPXMI}{10.9091}{27} 
\glyphat{248.007}{565.037}{pxsys}{10.9091}{186} 
\wordat{251.781}{565.037}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{258.535}{565.037}{zpl-Regular-lf-t1}{10.9090}{21.2531}{This}
\wordat{282.526}{565.037}{zpl-Regular-lf-t1}{10.9090}{32.7810}{proves}
\wordat{318.044}{565.037}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{336.382}{565.037}{zpl-Regular-lf-t1}{10.9090}{36.5753}{relative}
\wordat{375.694}{565.037}{zpl-Regular-lf-t1}{10.9090}{34.9953}{bound.}
\wordat{414.662}{565.037}{zpl-Regular-lf-t1}{10.9090}{8.6570}{A}
\wordat{426.056}{565.037}{zpl-Regular-lf-t1}{10.9090}{48.3257}{vanishing}
\wordat{477.119}{565.037}{zpl-Regular-lf-t1}{10.9090}{28.0964}{factor}
\wordat{507.953}{565.037}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{79.370}{550.946}{zpl-Regular-lf-t1}{10.9090}{50.6837}{equivalent}
\wordat{132.781}{550.946}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\wordat{144.912}{550.946}{zpl-Regular-lf-t1}{10.9090}{5.4545}{a}
\wordat{153.094}{550.946}{zpl-Regular-lf-t1}{10.9090}{23.8473}{fixed}
\wordat{179.668}{550.946}{zpl-Regular-lf-t1}{10.9090}{64.8328}{prime-square}
\wordat{247.228}{550.946}{zpl-Regular-lf-t1}{10.9090}{34.0691}{divisor}
\wordat{284.025}{550.946}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{295.763}{550.946}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{313.785}{550.946}{zpl-Regular-lf-t1}{10.9090}{70.3855}{corresponding}
\wordat{386.897}{550.946}{zpl-Regular-lf-t1}{10.9090}{31.6255}{prime.}
\put(508.595,550.946){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{528.429}{zpl-Bold-lf-t1}{10.9090}{39.2051}{Remark}
\wordat{121.308}{528.429}{zpl-Bold-lf-t1}{10.9090}{13.6091}{7.2}
\wordat{137.650}{528.429}{zpl-Regular-lf-t1}{10.9090}{12.0958}{(A}
\wordat{152.478}{528.429}{zpl-Regular-lf-t1}{10.9090}{57.8006}{quantitative}
\wordat{213.011}{528.429}{zpl-Regular-lf-t1}{10.9090}{27.0005}{lower}
\wordat{242.745}{528.429}{zpl-Regular-lf-t1}{10.9090}{35.1441}{bound)}
\wordat{277.889}{528.429}{zpl-Bold-lf-t1}{10.9090}{2.7218}{.}
\wordat{285.597}{528.429}{zpl-Regular-lf-t1}{10.9090}{30.5933}{Under}
\wordat{318.923}{528.429}{zpl-Regular-lf-t1}{10.9090}{15.2639}{the}
\wordat{336.920}{528.429}{zpl-Regular-lf-t1}{10.9090}{24.8883}{same}
\wordat{364.541}{528.429}{zpl-Regular-lf-t1}{10.9090}{56.7663}{hypotheses,}
\wordat{424.039}{528.429}{zpl-Regular-lf-t1}{10.9090}{15.2639}{the}
\wordat{442.036}{528.429}{zpl-Regular-lf-t1}{10.9090}{18.3451}{loss}
\wordat{463.114}{528.429}{zpl-Regular-lf-t1}{10.9090}{9.5046}{in}
\wordat{475.351}{528.429}{zpl-Regular-lf-t1}{10.9090}{15.2639}{the}
\wordat{493.348}{528.429}{zpl-Regular-lf-t1}{10.9090}{22.5585}{local}
\wordat{79.370}{514.338}{zpl-Regular-lf-t1}{10.9090}{35.6618}{density}
\wordat{117.759}{514.338}{zpl-Regular-lf-t1}{10.9090}{16.6473}{can}
\wordat{137.134}{514.338}{zpl-Regular-lf-t1}{10.9090}{11.2582}{be}
\wordat{151.119}{514.338}{zpl-Regular-lf-t1}{10.9090}{43.4728}{bounded}
\wordat{197.319}{514.338}{zpl-Regular-lf-t1}{10.9090}{25.1237}{more}
\wordat{225.170}{514.338}{zpl-Regular-lf-t1}{10.9090}{44.6728}{precisely.}
\wordat{273.781}{514.338}{zpl-Regular-lf-t1}{10.9090}{26.5746}{Write}
\glyphat{303.301}{514.338}{NewPXMI}{10.9091}{33} 
\glyphat{312.508}{514.338}{pxmiaX}{10.9091}{61} 
\wordat{322.839}{514.338}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{343.556}{514.338}{pxsys}{10.9091}{185} 
\wordat{347.330}{514.338}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{353.112}{514.338}{NewPXMI}{10.9091}{150} 
\wordat{357.868}{514.338}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{375.105}{514.338}{NewPXMI}{10.9091}{29} 
\glyphat{384.268}{514.338}{pxsys}{10.9091}{186} 
\wordat{388.043}{514.338}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{394.708}{514.338}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{413.494}{514.338}{zpl-Regular-lf-t1}{10.9090}{18.1528}{bad}
\wordat{434.374}{514.338}{zpl-Regular-lf-t1}{10.9090}{33.5237}{primes}
\wordat{470.625}{514.338}{zpl-Regular-lf-t1}{10.9090}{28.1237}{above}
\glyphat{501.694}{514.338}{NewPXMI}{10.9091}{33} 
\wordat{507.868}{514.338}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{238.053}{497.742}{txexs}{11.4873}{213} 
\glyphat{233.270}{472.176}{NewPXMI}{7.9701}{63} 
\glyphat{237.654}{472.176}{pxsys}{7.9701}{50} 
\glyphat{242.388}{472.176}{pxmiaX}{7.9701}{6} 
\glyphat{247.847}{472.176}{pxsys}{7.9701}{185} 
\glyphat{250.764}{472.176}{NewPXMI}{7.9701}{27} 
\glyphat{255.515}{472.176}{pxsys}{7.9701}{186} 
\glyphat{238.406}{462.935}{NewPXMI}{7.9701}{63} 
\glyphat{242.957}{462.935}{NewPXMI_gnu}{7.9701}{55} 
\glyphat{248.624}{462.935}{NewPXMI}{7.9701}{33} 
\wordat{261.722}{493.367}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{261.613}{478.498}{NewPXMI}{10.9091}{63} 
\glyphat{271.838}{485.982}{pxsys}{10.9091}{20} 
\wordat{284.017}{494.267}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{299.213}{494.267}{pxsys}{10.9091}{185} 
}
\layer{
\glyphat{303.424}{494.267}{NewPXMI}{10.9091}{48} 
\glyphat{308.813}{494.267}{pxmiaX}{10.9091}{1} 
\glyphat{316.330}{494.267}{pxsys}{10.9091}{186} 
\glyphat{286.470}{478.498}{NewPXMI}{10.9091}{33} 
\wordat{294.466}{478.498}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{311.692}{478.498}{NewPXMI}{10.9091}{33} 
\glyphat{324.330}{485.982}{pxsys}{10.9091}{28} 
\glyphat{335.191}{484.345}{NewPXMI}{7.9701}{25} 
\glyphat{342.029}{484.345}{NewPXMI}{7.9701}{150} 
\glyphat{344.341}{484.345}{NewPXMI}{7.9701}{22} 
\wordat{353.703}{485.982}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{359.332}{485.982}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{442.559}{zpl-Regular-lf-t1}{10.9090}{16.2830}{For}
\wordat{98.385}{442.559}{zpl-Regular-lf-t1}{10.9090}{15.4976}{the}
\wordat{116.615}{442.559}{zpl-Regular-lf-t1}{10.9090}{36.0947}{smaller}
\wordat{155.431}{442.559}{zpl-Regular-lf-t1}{10.9090}{22.4666}{ones}
\wordat{180.619}{442.559}{zpl-Regular-lf-t1}{10.9090}{16.6591}{use}
\glyphat{200.006}{450.605}{txexs}{11.4873}{205} 
\glyphat{209.528}{440.028}{NewPXMI}{7.9701}{63} 
\glyphat{213.912}{440.028}{pxsys}{7.9701}{20} 
\glyphat{219.881}{440.028}{NewPXMI}{7.9701}{33} 
\wordat{226.709}{442.559}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{232.164}{442.559}{pxsys}{10.9091}{157} 
\glyphat{237.771}{442.559}{NewPXMI}{10.9091}{63} 
\glyphat{246.804}{442.559}{pxmiaX}{10.9091}{61} 
\wordat{257.134}{442.559}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{274.142}{442.559}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{291.378}{442.559}{NewPXMI}{10.9091}{33} 
\glyphat{299.975}{442.559}{pxsys}{10.9091}{184} 
\glyphat{309.902}{442.559}{NewPXMI}{10.9091}{36} 
\glyphat{319.044}{442.559}{pxsys}{10.9091}{185} 
\wordat{322.818}{442.559}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{328.273}{442.559}{pxsys}{10.9091}{186} 
\wordat{332.049}{442.559}{zpl-Regular-lf-t1}{10.9090}{2.7654}{,}
\wordat{337.536}{442.559}{zpl-Regular-lf-t1}{10.9090}{38.6058}{recalled}
\wordat{378.874}{442.559}{zpl-Regular-lf-t1}{10.9090}{9.6570}{in}
\wordat{391.252}{442.559}{zpl-Regular-lf-t1}{10.9090}{37.1235}{Lemma}
\wordat{431.097}{442.559}{zpl-Regular-lf-t1}{10.9090}{13.8273}{8.1}
\wordat{447.645}{442.559}{zpl-Regular-lf-t1}{10.9090}{31.4156}{below.}
\wordat{482.999}{442.559}{zpl-Regular-lf-t1}{10.9090}{11.7809}{At}
\wordat{497.501}{442.559}{zpl-Regular-lf-t1}{10.9090}{18.4069}{bad}
\wordat{79.043}{427.357}{zpl-Regular-lf-t1}{10.9090}{33.5237}{primes}
\glyphat{115.621}{427.357}{NewPXMI}{10.9091}{63} 
\glyphat{124.883}{427.357}{NewPXMI_gnu}{10.9091}{55} 
\wordat{135.454}{427.357}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{141.127}{427.357}{NewPXMI}{10.9091}{25} 
\wordat{152.887}{427.357}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{170.909}{427.357}{zpl-Regular-lf-t1}{10.9090}{31.5818}{bound}
\wordat{205.218}{427.357}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{220.414}{427.357}{pxsys}{10.9091}{185} 
\wordat{224.189}{427.357}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{232.065}{427.357}{pxsys}{10.9091}{0} 
\glyphat{242.003}{427.357}{NewPXMI}{10.9091}{25} 
\glyphat{251.036}{427.357}{pxsys}{10.9091}{157} 
\glyphat{256.643}{427.357}{NewPXMI}{10.9091}{63} 
\glyphat{262.643}{427.357}{pxsys}{10.9091}{186} 
\glyphat{269.450}{427.357}{pxsys}{10.9091}{21} 
\glyphat{280.436}{427.357}{pxsys}{10.9091}{0} 
\glyphat{287.952}{427.357}{NewPXMI}{10.9091}{25} 
\glyphat{296.985}{427.357}{pxsys}{10.9091}{157} 
\glyphat{302.592}{427.357}{NewPXMI}{10.9091}{63} 
\glyphat{311.014}{427.357}{pxsys}{10.9091}{0} 
\glyphat{320.952}{427.357}{NewPXMI}{10.9091}{36} 
\glyphat{329.925}{425.720}{NewPXMI}{7.9701}{25} 
\glyphat{337.022}{427.357}{pxsys}{10.9091}{185} 
\glyphat{341.124}{427.357}{NewPXMI}{10.9091}{63} 
\glyphat{347.124}{431.317}{pxsys}{7.9701}{0} 
\wordat{352.456}{431.317}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{356.939}{427.357}{pxsys}{10.9091}{186} 
\wordat{363.441}{427.357}{zpl-Regular-lf-t1}{10.9090}{21.6436}{then}
\wordat{387.812}{427.357}{zpl-Regular-lf-t1}{10.9090}{28.9310}{yields}
\glyphat{243.038}{405.548}{pxmiaX}{10.9091}{83} 
\glyphat{251.787}{403.912}{pxsys}{7.9701}{80} 
\glyphat{258.932}{405.548}{pxsys}{10.9091}{185} 
\glyphat{262.925}{405.548}{NewPXMI}{10.9091}{27} 
\glyphat{269.426}{405.548}{pxsys}{10.9091}{186} 
\glyphat{276.234}{405.548}{pxsys}{10.9091}{29} 
\glyphat{287.093}{403.912}{NewPXMI}{7.9701}{25} 
\glyphat{293.931}{403.912}{NewPXMI}{7.9701}{150} 
\glyphat{296.243}{403.912}{NewPXMI}{7.9701}{22} 
\glyphat{305.605}{405.548}{pxsys}{10.9091}{185} 
\wordat{309.379}{405.548}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{326.616}{405.548}{NewPXMI}{10.9091}{33} 
\glyphat{332.790}{405.548}{pxsys}{10.9091}{186} 
\glyphat{336.561}{410.053}{pxsys}{7.9701}{0} 
\glyphat{342.052}{410.053}{NewPXMI}{7.9701}{25} 
\glyphat{349.325}{405.548}{NewPXMI}{10.9091}{149} 
\wordat{496.096}{405.548}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(7.7)}
\wordat{79.032}{383.739}{zpl-Regular-lf-t1}{10.9090}{20.8364}{This}
\wordat{102.596}{383.739}{zpl-Regular-lf-t1}{10.9090}{52.4728}{refinement}
\wordat{157.796}{383.739}{zpl-Regular-lf-t1}{10.9090}{22.4728}{does}
\wordat{182.996}{383.739}{zpl-Regular-lf-t1}{10.9090}{15.6982}{not}
\wordat{201.421}{383.739}{zpl-Regular-lf-t1}{10.9090}{24.6655}{enter}
\wordat{228.814}{383.739}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{246.836}{383.739}{zpl-Regular-lf-t1}{10.9090}{26.4109}{proof}
\wordat{275.974}{383.739}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{288.290}{383.739}{zpl-Regular-lf-t1}{10.9090}{43.3855}{Theorem}
\wordat{334.403}{383.739}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.1}
\wordat{348.039}{383.739}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{354.374}{zpl-Bold-lf-t1}{11.9550}{8.9664}{8.}
}
\layer{
\wordat{94.553}{354.374}{zpl-Bold-lf-t1}{11.9550}{21.2563}{The}
\wordat{118.798}{354.374}{zpl-Bold-lf-t1}{11.9550}{51.1324}{unsigned}
\wordat{172.919}{354.374}{zpl-Bold-lf-t1}{11.9550}{18.0404}{tail}
\wordat{193.949}{354.374}{zpl-Bold-lf-t1}{11.9550}{15.8287}{for}
\wordat{212.766}{354.374}{zpl-Bold-lf-t1}{11.9550}{5.9776}{a}
\wordat{221.732}{354.374}{zpl-Bold-lf-t1}{11.9550}{26.3851}{fixed}
\wordat{251.106}{354.374}{zpl-Bold-lf-t1}{11.9550}{62.8605}{polynomial}
\wordat{79.370}{331.174}{zpl-Regular-lf-t1}{10.9090}{14.9439}{Fix}
\glyphat{97.344}{331.174}{NewPXMI}{10.9091}{27} 
\wordat{106.653}{331.174}{zpl-Regular-lf-t1}{10.9090}{10.2816}{as}
\wordat{119.739}{331.174}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{132.268}{331.174}{zpl-Regular-lf-t1}{10.9090}{44.2532}{Theorem}
\wordat{179.325}{331.174}{zpl-Regular-lf-t1}{10.9090}{7.8892}{C}
\wordat{187.215}{331.174}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{192.800}{331.174}{zpl-Regular-lf-t1}{10.9090}{12.1955}{let}
\glyphat{208.132}{331.174}{NewPXMI}{10.9091}{66} 
\wordat{215.837}{331.174}{zpl-Regular-lf-t1}{10.9090}{27.8293}{count}
\wordat{246.470}{331.174}{zpl-Regular-lf-t1}{10.9090}{11.5835}{its}
\wordat{260.869}{331.174}{zpl-Regular-lf-t1}{10.9090}{53.7670}{irreducible}
\wordat{317.440}{331.174}{zpl-Regular-lf-t1}{10.9090}{32.8032}{factors}
\wordat{353.059}{331.174}{zpl-Regular-lf-t1}{10.9090}{21.3755}{over}
\glyphat{377.239}{331.174}{txmiaSTbb}{11.4873}{81} 
\wordat{388.338}{331.174}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{409.981}{331.174}{zpl-Regular-lf-t1}{10.9090}{25.8709}{write}
\glyphat{438.770}{331.174}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{448.206}{331.174}{pxmiaX}{10.9091}{61} 
\glyphat{458.755}{331.174}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{465.209}{329.538}{NewPXMI}{7.9701}{27} 
\wordat{470.457}{331.174}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{476.285}{331.174}{NewPXMI}{10.9091}{47} 
\glyphat{487.140}{331.174}{pxmiaX}{10.9091}{61} 
\glyphat{497.578}{340.775}{pxsys}{10.9091}{112} 
\glyphat{505.869}{331.174}{NewPXMI}{10.9091}{29} 
\wordat{515.033}{331.174}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{78.825}{317.083}{zpl-Regular-lf-t1}{10.9090}{15.1063}{We}
\wordat{96.657}{317.083}{zpl-Regular-lf-t1}{10.9090}{20.2914}{may}
\wordat{119.686}{317.083}{zpl-Regular-lf-t1}{10.9090}{35.4190}{assume}
\glyphat{158.055}{317.083}{NewPXMI}{10.9091}{29} 
\glyphat{170.251}{317.083}{pxsys}{10.9091}{21} 
\wordat{181.248}{317.083}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\wordat{186.701}{317.083}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{192.111}{317.083}{zpl-Regular-lf-t1}{10.9090}{47.0400}{absorbing}
\wordat{241.877}{317.083}{zpl-Regular-lf-t1}{10.9090}{34.8844}{smaller}
\wordat{279.498}{317.083}{zpl-Regular-lf-t1}{10.9090}{34.7989}{lengths}
\wordat{317.034}{317.083}{zpl-Regular-lf-t1}{10.9090}{18.5487}{into}
\wordat{338.309}{317.083}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{356.034}{317.083}{zpl-Regular-lf-t1}{10.9090}{36.6378}{implied}
\wordat{395.398}{317.083}{zpl-Regular-lf-t1}{10.9090}{46.9224}{constants.}
\wordat{446.276}{317.083}{zpl-Regular-lf-t1}{10.9090}{15.0956}{We}
\wordat{464.109}{317.083}{zpl-Regular-lf-t1}{10.9090}{18.5487}{first}
\wordat{485.384}{317.083}{zpl-Regular-lf-t1}{10.9090}{30.5226}{record}
\wordat{79.370}{302.992}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{97.392}{302.992}{zpl-Regular-lf-t1}{10.9090}{18.1746}{two}
\wordat{118.294}{302.992}{zpl-Regular-lf-t1}{10.9090}{22.0037}{facts}
\wordat{143.025}{302.992}{zpl-Regular-lf-t1}{10.9090}{27.5782}{about}
\wordat{173.330}{302.992}{zpl-Regular-lf-t1}{10.9090}{19.6146}{root}
\wordat{195.672}{302.992}{zpl-Regular-lf-t1}{10.9090}{31.9091}{counts}
\wordat{230.308}{302.992}{zpl-Regular-lf-t1}{10.9090}{55.2546}{responsible}
\wordat{288.290}{302.992}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{304.752}{302.992}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{322.774}{302.992}{zpl-Regular-lf-t1}{10.9090}{44.8473}{exponent}
\glyphat{370.676}{302.992}{NewPXMI}{10.9091}{66} 
\wordat{375.574}{302.992}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{278.482}{zpl-Bold-lf-t1}{10.9090}{16.3636}{8.1.}
\wordat{101.188}{278.482}{zpl-Bold-lf-t1}{10.9090}{23.5309}{Root}
\wordat{127.446}{278.482}{zpl-Bold-lf-t1}{10.9090}{32.7164}{counts}
\wordat{162.890}{278.482}{zpl-Bold-lf-t1}{10.9090}{18.7855}{and}
\wordat{184.403}{278.482}{zpl-Bold-lf-t1}{10.9090}{5.4545}{a}
\wordat{192.585}{278.482}{zpl-Bold-lf-t1}{10.9090}{46.3310}{weighted}
\wordat{241.643}{278.482}{zpl-Bold-lf-t1}{10.9090}{21.2073}{sum}
\wordat{79.370}{260.406}{zpl-Bold-lf-t1}{10.9090}{36.9709}{Lemma}
\wordat{119.068}{260.406}{zpl-Bold-lf-t1}{10.9090}{16.3637}{8.1.}
\wordat{140.341}{260.406}{zpl-Italic-lf-t1}{10.9090}{45.9709}{Uniformly}
\wordat{189.039}{260.406}{zpl-Italic-lf-t1}{10.9090}{9.0982}{in}
\glyphat{201.628}{260.406}{NewPXMI}{10.9091}{57} 
\glyphat{208.239}{260.406}{pxsys}{10.9091}{21} 
\wordat{219.225}{260.406}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{227.406}{260.406}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\glyphat{246.825}{260.406}{NewPXMI}{10.9091}{63} 
\wordat{252.825}{260.406}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{258.279}{260.406}{zpl-Italic-lf-t1}{10.9090}{15.1527}{one}
\wordat{276.159}{260.406}{zpl-Italic-lf-t1}{10.9090}{14.5418}{has}
\glyphat{293.537}{260.406}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{299.832}{260.406}{pxsys}{10.9091}{185} 
\glyphat{303.934}{260.406}{NewPXMI}{10.9091}{63} 
\glyphat{310.486}{264.366}{NewPXMI}{7.9701}{57} 
\glyphat{313.598}{260.406}{pxsys}{10.9091}{186} 
\glyphat{320.405}{260.406}{pxsys}{10.9091}{28} 
\glyphat{331.264}{258.770}{NewPXMI}{7.9701}{27} 
\wordat{339.543}{260.406}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{344.998}{260.406}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{351.663}{260.406}{zpl-Italic-lf-t1}{10.9090}{14.8255}{For}
\glyphat{368.998}{260.406}{NewPXMI}{10.9091}{44} 
\glyphat{383.376}{260.406}{pxsys}{10.9091}{21} 
\wordat{394.361}{260.406}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{399.816}{260.406}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{211.097}{243.826}{txexs}{11.4873}{213} 
\glyphat{209.653}{218.715}{NewPXMI}{7.9701}{63} 
\glyphat{214.037}{218.715}{pxsys}{7.9701}{20} 
\glyphat{219.687}{218.715}{NewPXMI}{7.9701}{44} 
}
\layer{
\glyphat{231.099}{240.352}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{237.394}{240.352}{pxsys}{10.9091}{185} 
\glyphat{241.495}{240.352}{NewPXMI}{10.9091}{63} 
\glyphat{247.495}{240.352}{pxsys}{10.9091}{186} 
\wordat{253.092}{240.352}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{270.426}{240.352}{NewPXMI}{10.9091}{63} 
\glyphat{250.874}{224.583}{NewPXMI}{10.9091}{63} 
\glyphat{280.656}{232.066}{pxmiaX}{10.9091}{61} 
\glyphat{291.314}{232.066}{NewPXMI}{10.9091}{66} 
\wordat{298.023}{232.066}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{314.823}{232.066}{NewPXMI}{10.9091}{44} 
\glyphat{328.591}{232.066}{pxsys}{10.9091}{184} 
\glyphat{338.529}{232.066}{NewPXMI}{10.9091}{36} 
\glyphat{347.508}{230.430}{NewPXMI}{7.9701}{27} 
\glyphat{352.756}{232.066}{pxsys}{10.9091}{185} 
\wordat{356.531}{232.066}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{361.985}{232.066}{pxsys}{10.9091}{186} 
\glyphat{366.087}{232.066}{NewPXMI}{10.9091}{150} 
\wordat{496.091}{232.066}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(8.1)}
\glyphat{236.257}{205.564}{txexs}{11.4873}{213} 
\glyphat{234.813}{180.452}{NewPXMI}{7.9701}{63} 
\glyphat{239.197}{180.452}{pxsys}{7.9701}{20} 
\glyphat{244.847}{180.452}{NewPXMI}{7.9701}{44} 
\glyphat{256.259}{202.073}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{262.554}{202.073}{pxsys}{10.9091}{185} 
\glyphat{266.655}{202.073}{NewPXMI}{10.9091}{63} 
\glyphat{272.655}{202.073}{pxsys}{10.9091}{186} 
\glyphat{263.453}{186.320}{NewPXMI}{10.9091}{63} 
\glyphat{280.656}{193.804}{pxmiaX}{10.9091}{61} 
\glyphat{291.314}{193.804}{NewPXMI}{10.9091}{66} 
\wordat{298.023}{193.804}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{315.042}{193.804}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{331.842}{193.804}{NewPXMI}{10.9091}{44} 
\glyphat{345.609}{193.804}{pxsys}{10.9091}{184} 
\glyphat{355.547}{193.804}{NewPXMI}{10.9091}{36} 
\glyphat{364.522}{192.167}{NewPXMI}{7.9701}{27} 
\glyphat{369.771}{193.804}{pxsys}{10.9091}{185} 
\wordat{373.546}{193.804}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{379.000}{193.804}{pxsys}{10.9091}{186} 
\glyphat{382.949}{193.804}{NewPXMI}{10.9091}{149} 
\wordat{496.098}{193.804}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(8.2)}
\wordat{79.370}{151.956}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.537}{151.956}{zpl-Regular-lf-t1}{10.9090}{11.6769}{At}
\wordat{124.947}{151.956}{zpl-Regular-lf-t1}{10.9090}{5.4873}{a}
\wordat{133.167}{151.956}{zpl-Regular-lf-t1}{10.9090}{24.7915}{good}
\wordat{160.691}{151.956}{zpl-Regular-lf-t1}{10.9090}{29.0716}{prime}
\wordat{192.495}{151.956}{zpl-Regular-lf-t1}{10.9090}{15.3863}{the}
\wordat{210.614}{151.956}{zpl-Regular-lf-t1}{10.9090}{52.1730}{single-root}
\wordat{265.531}{151.956}{zpl-Regular-lf-t1}{10.9090}{29.4009}{lifting}
\wordat{297.664}{151.956}{zpl-Regular-lf-t1}{10.9090}{47.3552}{argument}
\wordat{347.752}{151.956}{zpl-Regular-lf-t1}{10.9090}{9.5808}{in}
\wordat{360.061}{151.956}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{363.694}{151.956}{zpl-Regular-lf-t1}{10.9090}{13.6364}{7.1}
\wordat{377.330}{151.956}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{383.696}{151.956}{zpl-Regular-lf-t1}{10.9090}{35.1734}{iterates}
\wordat{421.602}{151.956}{zpl-Regular-lf-t1}{10.9090}{9.4601}{to}
\wordat{433.795}{151.956}{zpl-Regular-lf-t1}{10.9090}{26.7670}{every}
\wordat{463.294}{151.956}{zpl-Regular-lf-t1}{10.9090}{32.7151}{power.}
\wordat{499.971}{151.956}{zpl-Regular-lf-t1}{10.9090}{16.1546}{For}
\wordat{79.370}{137.865}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{98.887}{137.865}{zpl-Regular-lf-t1}{10.9090}{34.5613}{finitely}
\wordat{137.377}{137.865}{zpl-Regular-lf-t1}{10.9090}{27.6624}{many}
\wordat{168.967}{137.865}{zpl-Regular-lf-t1}{10.9090}{25.9043}{other}
\wordat{198.799}{137.865}{zpl-Regular-lf-t1}{10.9090}{34.1942}{primes}
\wordat{236.921}{137.865}{zpl-Regular-lf-t1}{10.9090}{33.6155}{choose}
\glyphat{274.240}{137.865}{NewPXMI}{10.9091}{42} 
\glyphat{283.927}{137.865}{NewPXMI}{10.9091}{150} 
\glyphat{288.476}{137.865}{NewPXMI}{10.9091}{43} 
\glyphat{301.938}{137.865}{pxsys}{10.9091}{50} 
\glyphat{313.226}{137.865}{txmiaSTbb}{11.4873}{90} 
\glyphat{320.233}{137.865}{pxsys}{10.9091}{187} 
\glyphat{323.833}{137.865}{NewPXMI}{10.9091}{41} 
\glyphat{331.197}{137.865}{pxsys}{10.9091}{188} 
\wordat{338.943}{137.865}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{365.436}{137.865}{NewPXMI}{10.9091}{42} 
\glyphat{375.014}{137.865}{NewPXMI}{10.9091}{27} 
\glyphat{384.603}{137.865}{pxsys}{10.9091}{184} 
\glyphat{394.771}{137.865}{NewPXMI}{10.9091}{43} 
\glyphat{403.760}{137.865}{NewPXMI}{10.9091}{27} 
\glyphat{410.266}{141.825}{pxsys}{7.9701}{48} 
\glyphat{417.969}{137.865}{pxmiaX}{10.9091}{61} 
\glyphat{430.176}{137.865}{NewPXMI}{10.9091}{24} 
\glyphat{442.809}{137.865}{pxsys}{10.9091}{50} 
\glyphat{454.085}{137.865}{txmiaSTbb}{11.4873}{90} 
\glyphat{464.191}{137.865}{pxsys}{10.9091}{110} 
\glyphat{472.558}{137.865}{pxsys}{10.9091}{102} 
\wordat{477.816}{137.865}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{483.271}{137.865}{pxsys}{10.9091}{103} 
\wordat{488.533}{137.865}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{498.848}{137.865}{zpl-Regular-lf-t1}{10.9090}{17.0581}{Put}
\glyphat{79.697}{123.774}{NewPXMI}{10.9091}{52} 
\glyphat{87.737}{123.774}{pxmiaX}{10.9091}{61} 
\glyphat{98.177}{123.774}{NewPXMI}{10.9091}{69} 
\glyphat{104.193}{122.138}{NewPXMI}{7.9701}{63} 
\glyphat{109.075}{123.774}{pxsys}{10.9091}{185} 
\glyphat{113.068}{123.774}{NewPXMI}{10.9091}{24} 
\glyphat{120.999}{123.774}{pxsys}{10.9091}{186} 
\wordat{124.773}{123.774}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{131.327}{123.774}{zpl-Regular-lf-t1}{10.9090}{15.7370}{For}
\glyphat{150.392}{123.774}{NewPXMI}{10.9091}{57} 
}
\layer{
\glyphat{157.232}{123.774}{NewPXMI_gnu}{10.9091}{55} 
\wordat{167.803}{123.774}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{173.585}{123.774}{NewPXMI}{10.9091}{52} 
\glyphat{180.654}{123.774}{pxsys}{10.9091}{184} 
\wordat{190.025}{123.774}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{195.475}{123.774}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{200.746}{123.774}{zpl-Regular-lf-t1}{10.9090}{26.0645}{every}
\wordat{229.376}{123.774}{zpl-Regular-lf-t1}{10.9090}{67.1496}{representative}
\glyphat{299.524}{123.774}{NewPXMI}{10.9091}{48} 
\wordat{307.480}{123.774}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{319.443}{123.774}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{327.354}{123.774}{zpl-Regular-lf-t1}{10.9090}{19.2223}{root}
\wordat{349.143}{123.774}{zpl-Regular-lf-t1}{10.9090}{37.2044}{modulo}
\glyphat{389.240}{123.774}{NewPXMI}{10.9091}{63} 
\glyphat{395.798}{127.734}{NewPXMI}{7.9701}{57} 
\wordat{401.477}{123.774}{zpl-Regular-lf-t1}{10.9090}{37.1296}{satisfies}
\glyphat{441.283}{123.774}{NewPXMI}{10.9091}{69} 
\glyphat{447.304}{122.138}{NewPXMI}{7.9701}{63} 
\glyphat{452.185}{123.774}{pxsys}{10.9091}{185} 
\glyphat{456.178}{123.774}{NewPXMI}{10.9091}{27} 
\glyphat{462.680}{127.734}{pxsys}{7.9701}{48} 
\glyphat{465.689}{123.774}{pxsys}{10.9091}{185} 
\glyphat{469.900}{123.774}{NewPXMI}{10.9091}{48} 
\glyphat{475.289}{123.774}{pxsys}{10.9091}{186} 
\glyphat{479.064}{123.774}{pxsys}{10.9091}{186} 
\glyphat{485.871}{123.774}{pxsys}{10.9091}{20} 
\glyphat{497.173}{123.774}{NewPXMI}{10.9091}{52} 
\wordat{502.185}{123.774}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{508.739}{123.774}{zpl-Regular-lf-t1}{10.9090}{7.1629}{If}
\glyphat{79.806}{109.683}{NewPXMI}{10.9091}{48} 
\glyphat{85.522}{109.683}{NewPXMI}{10.9091}{150} 
\glyphat{90.399}{109.683}{NewPXMI}{10.9091}{49} 
\wordat{98.722}{109.683}{zpl-Regular-lf-t1}{10.9090}{14.9891}{are}
\wordat{116.439}{109.683}{zpl-Regular-lf-t1}{10.9090}{35.7818}{distinct}
\wordat{154.948}{109.683}{zpl-Regular-lf-t1}{10.9090}{73.1455}{representatives}
\wordat{230.821}{109.683}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{243.072}{109.683}{zpl-Regular-lf-t1}{10.9090}{15.2945}{the}
\wordat{261.093}{109.683}{zpl-Regular-lf-t1}{10.9090}{24.9382}{same}
\wordat{288.759}{109.683}{zpl-Regular-lf-t1}{10.9090}{22.7237}{class}
\wordat{314.210}{109.683}{zpl-Regular-lf-t1}{10.9090}{37.9637}{modulo}
\glyphat{355.228}{109.683}{NewPXMI}{10.9091}{63} 
\glyphat{361.463}{113.643}{NewPXMI}{7.9701}{52} 
\glyphat{365.121}{113.643}{pxsys}{7.9701}{184} 
\wordat{370.453}{113.643}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{374.937}{109.683}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{380.392}{109.683}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{398.413}{109.683}{zpl-Regular-lf-t1}{10.9090}{49.3200}{expansion}
\glyphat{178.956}{87.874}{NewPXMI}{10.9091}{27} 
\glyphat{185.458}{87.874}{pxsys}{10.9091}{185} 
\glyphat{189.341}{87.874}{NewPXMI}{10.9091}{49} 
\glyphat{194.938}{87.874}{pxsys}{10.9091}{186} 
\glyphat{201.134}{87.874}{pxsys}{10.9091}{0} 
\glyphat{211.072}{87.874}{NewPXMI}{10.9091}{27} 
\glyphat{217.574}{87.874}{pxsys}{10.9091}{185} 
\glyphat{221.785}{87.874}{NewPXMI}{10.9091}{48} 
\glyphat{227.174}{87.874}{pxsys}{10.9091}{186} 
\glyphat{233.982}{87.874}{pxmiaX}{10.9091}{61} 
\glyphat{244.312}{87.874}{pxsys}{10.9091}{185} 
\glyphat{248.196}{87.874}{NewPXMI}{10.9091}{49} 
\glyphat{256.214}{87.874}{pxsys}{10.9091}{0} 
\glyphat{266.371}{87.874}{NewPXMI}{10.9091}{48} 
\glyphat{271.760}{87.874}{pxsys}{10.9091}{186} 
\glyphat{276.458}{96.634}{txexs}{11.4873}{0} 
\glyphat{280.273}{87.874}{NewPXMI}{10.9091}{27} 
\glyphat{286.775}{92.379}{pxsys}{7.9701}{48} 
\glyphat{289.784}{87.874}{pxsys}{10.9091}{185} 
\glyphat{293.995}{87.874}{NewPXMI}{10.9091}{48} 
\glyphat{299.384}{87.874}{pxsys}{10.9091}{186} 
\glyphat{305.580}{87.874}{pxsys}{10.9091}{184} 
\glyphat{315.300}{87.874}{pxsys}{10.9091}{185} 
\glyphat{319.184}{87.874}{NewPXMI}{10.9091}{49} 
\glyphat{327.213}{87.874}{pxsys}{10.9091}{0} 
\glyphat{337.369}{87.874}{NewPXMI}{10.9091}{48} 
\glyphat{342.759}{87.874}{pxsys}{10.9091}{186} 
\glyphat{346.751}{87.874}{NewPXMI}{10.9091}{39} 
\glyphat{354.583}{96.634}{txexs}{11.4873}{1} 
\glyphat{359.197}{87.874}{NewPXMI}{10.9091}{150} 
\glyphat{386.001}{87.874}{NewPXMI}{10.9091}{39} 
\glyphat{396.626}{87.874}{pxsys}{10.9091}{50} 
\glyphat{406.248}{87.874}{txmiaSTbb}{11.4873}{90} 
\glyphat{413.594}{87.874}{NewPXMI}{10.9091}{150} 
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(261.285,488.616){\rule{6.327bp}{0.644bp}}
\put(284.017,488.616){\rule{36.087bp}{0.644bp}}
\put(505.651,340.775){\rule{9.382bp}{0.638bp}}
\put(230.990,234.701){\rule{45.440bp}{0.644bp}}
\put(256.150,196.438){\rule{20.280bp}{0.644bp}}
}

\pdfbookmark[1]{8 The unsigned tail for a fixed polynomial}{heading8}
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(262.559,748.197){\hyperlink{sheet8}{\linkarea{\rule{15.628bp}{12.335bp}}}}
\put(305.611,748.197){\hyperlink{sheet9}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(481.224,676.083){\hyperlink{sheet3}{\linkarea{\rule{15.628bp}{12.335bp}}}}
\put(232.541,633.810){\hyperlink{sheet2}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(450.435,575.764){\hyperlink{sheet3}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(430.102,436.796){\hyperlink{sheet19}{\linkarea{\rule{15.820bp}{15.040bp}}}}
\put(333.406,379.666){\hyperlink{sheet3}{\linkarea{\rule{15.629bp}{13.044bp}}}}
\put(178.327,327.118){\hyperlink{sheet3}{\linkarea{\rule{9.882bp}{15.930bp}}}}
\put(362.698,148.593){\hyperlink{sheet17}{\linkarea{\rule{15.628bp}{12.334bp}}}}
}}
\finishsheet
\startsheet{20}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{20}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.370}{751.561}{zpl-Regular-lf-t1}{10.9090}{28.6565}{forces}
\glyphat{111.081}{751.561}{NewPXMI}{10.9091}{63} 
\glyphat{117.638}{755.521}{NewPXMI}{7.9701}{57} 
\glyphat{120.252}{755.521}{pxsys}{7.9701}{0} 
\glyphat{125.823}{755.521}{NewPXMI}{7.9701}{52} 
\glyphat{133.010}{751.561}{pxsys}{10.9091}{106} 
\glyphat{139.315}{751.561}{NewPXMI}{10.9091}{49} 
\glyphat{147.334}{751.561}{pxsys}{10.9091}{0} 
\glyphat{157.479}{751.561}{NewPXMI}{10.9091}{48} 
\wordat{162.873}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7491}{.}
\wordat{169.559}{751.561}{zpl-Regular-lf-t1}{10.9090}{24.4339}{Thus}
\wordat{196.720}{751.561}{zpl-Regular-lf-t1}{10.9090}{22.0477}{each}
\wordat{221.495}{751.561}{zpl-Regular-lf-t1}{10.9090}{22.9054}{class}
\wordat{247.127}{751.561}{zpl-Regular-lf-t1}{10.9090}{38.2674}{modulo}
\glyphat{288.443}{751.561}{NewPXMI}{10.9091}{63} 
\glyphat{294.682}{755.521}{NewPXMI}{7.9701}{52} 
\glyphat{298.340}{755.521}{pxsys}{7.9701}{184} 
\wordat{303.672}{755.521}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{310.881}{751.561}{zpl-Regular-lf-t1}{10.9090}{40.6317}{contains}
\wordat{354.240}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.0830}{at}
\wordat{366.050}{751.561}{zpl-Regular-lf-t1}{10.9090}{23.7962}{most}
\glyphat{392.896}{751.561}{NewPXMI}{10.9091}{63} 
\glyphat{399.135}{755.521}{NewPXMI}{7.9701}{52} 
\wordat{406.017}{751.561}{zpl-Regular-lf-t1}{10.9090}{19.7715}{root}
\wordat{428.516}{751.561}{zpl-Regular-lf-t1}{10.9090}{32.8352}{classes}
\wordat{464.078}{751.561}{zpl-Regular-lf-t1}{10.9090}{38.2674}{modulo}
\glyphat{505.395}{751.561}{NewPXMI}{10.9091}{63} 
\glyphat{511.953}{755.521}{NewPXMI}{7.9701}{57} 
\wordat{515.066}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7491}{.}
\wordat{79.370}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.9458}{For}
\wordat{98.035}{737.470}{zpl-Regular-lf-t1}{10.9090}{35.3472}{smaller}
\glyphat{136.873}{737.470}{NewPXMI}{10.9091}{57} 
\wordat{143.175}{737.470}{zpl-Regular-lf-t1}{10.9090}{16.3141}{use}
\wordat{162.208}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.1983}{the}
\wordat{180.125}{737.470}{zpl-Regular-lf-t1}{10.9090}{28.8043}{trivial}
\wordat{211.660}{737.470}{zpl-Regular-lf-t1}{10.9090}{31.3608}{bound}
\glyphat{246.067}{737.470}{NewPXMI}{10.9091}{63} 
\glyphat{252.625}{741.430}{NewPXMI}{7.9701}{57} 
\glyphat{258.767}{737.470}{pxsys}{10.9091}{20} 
\glyphat{270.080}{737.470}{NewPXMI}{10.9091}{63} 
\wordat{276.077}{741.430}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{280.301}{741.430}{NewPXMI}{7.9701}{52} 
\glyphat{283.959}{741.430}{pxsys}{7.9701}{184} 
\wordat{289.291}{741.430}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{293.775}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.7082}{.}
\wordat{300.415}{737.470}{zpl-Regular-lf-t1}{10.9090}{20.6905}{This}
\wordat{323.836}{737.470}{zpl-Regular-lf-t1}{10.9090}{31.8915}{proves}
\wordat{358.457}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.1875}{the}
\wordat{376.364}{737.470}{zpl-Regular-lf-t1}{10.9090}{39.3011}{uniform}
\wordat{418.395}{737.470}{zpl-Regular-lf-t1}{10.9090}{42.9734}{assertion}
\wordat{464.087}{737.470}{zpl-Regular-lf-t1}{10.9090}{22.2612}{even}
\wordat{489.078}{737.470}{zpl-Regular-lf-t1}{10.9090}{26.8327}{when}
\wordat{79.370}{723.379}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{97.392}{723.379}{zpl-Regular-lf-t1}{10.9090}{35.8364}{content}
\wordat{135.956}{723.379}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{146.483}{723.379}{zpl-Regular-lf-t1}{10.9090}{50.3891}{nontrivial.}
\wordat{91.841}{709.288}{zpl-Regular-lf-t1}{10.9090}{27.1172}{Write}
\glyphat{122.625}{709.288}{NewPXMI}{10.9091}{27} 
\wordat{132.575}{709.288}{zpl-Regular-lf-t1}{10.9090}{10.2816}{as}
\wordat{146.306}{709.288}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{155.319}{709.288}{zpl-Regular-lf-t1}{10.9090}{41.3378}{constant}
\wordat{200.106}{709.288}{zpl-Regular-lf-t1}{10.9090}{26.7389}{times}
\wordat{230.295}{709.288}{zpl-Regular-lf-t1}{10.9090}{11.5835}{its}
\wordat{245.328}{709.288}{zpl-Regular-lf-t1}{10.9090}{36.4975}{distinct}
\wordat{285.275}{709.288}{zpl-Regular-lf-t1}{10.9090}{45.4327}{primitive}
\wordat{334.146}{709.288}{zpl-Regular-lf-t1}{10.9090}{53.7670}{irreducible}
\wordat{391.362}{709.288}{zpl-Regular-lf-t1}{10.9090}{35.5962}{factors.}
\wordat{433.056}{709.288}{zpl-Regular-lf-t1}{10.9090}{32.6363}{Except}
\wordat{469.142}{709.288}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{481.771}{709.288}{zpl-Regular-lf-t1}{10.9090}{34.5613}{finitely}
\wordat{79.370}{695.197}{zpl-Regular-lf-t1}{10.9090}{27.6735}{many}
\wordat{109.870}{695.197}{zpl-Regular-lf-t1}{10.9090}{34.1941}{primes}
\wordat{146.901}{695.197}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{165.339}{695.197}{zpl-Regular-lf-t1}{10.9090}{71.7932}{corresponding}
\wordat{239.959}{695.197}{zpl-Regular-lf-t1}{10.9090}{20.0180}{root}
\wordat{262.803}{695.197}{zpl-Regular-lf-t1}{10.9090}{18.3934}{sets}
\wordat{284.034}{695.197}{zpl-Regular-lf-t1}{10.9090}{15.2888}{are}
\wordat{302.160}{695.197}{zpl-Regular-lf-t1}{10.9090}{39.5575}{disjoint,}
\wordat{344.578}{695.197}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{359.421}{695.197}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{377.859}{695.197}{zpl-Regular-lf-t1}{10.9090}{42.6620}{pairwise}
\wordat{423.359}{695.197}{zpl-Regular-lf-t1}{10.9090}{51.1855}{resultants.}
\wordat{478.806}{695.197}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{498.023}{695.197}{zpl-Regular-lf-t1}{10.9090}{17.8816}{one}
\wordat{79.370}{681.105}{zpl-Regular-lf-t1}{10.9090}{22.8443}{such}
\wordat{105.497}{681.105}{zpl-Regular-lf-t1}{10.9090}{28.0964}{factor}
\glyphat{137.095}{681.105}{NewPXMI}{10.9091}{28} 
\wordat{148.586}{681.105}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{161.649}{681.105}{zpl-Regular-lf-t1}{10.9090}{33.5376}{degree}
\glyphat{199.238}{681.105}{NewPXMI}{10.9091}{54} 
\wordat{205.238}{681.105}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{211.447}{681.105}{zpl-Regular-lf-t1}{10.9090}{36.8313}{leading}
\wordat{251.561}{681.105}{zpl-Regular-lf-t1}{10.9090}{49.9392}{coefficient}
}
\layer{
\glyphat{305.226}{681.105}{NewPXMI}{10.9091}{48} 
\glyphat{310.556}{679.469}{NewPXMI}{7.9701}{28} 
\wordat{320.335}{681.105}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{342.456}{681.105}{zpl-Regular-lf-t1}{10.9090}{20.0180}{root}
\glyphat{366.084}{681.105}{NewPXMI_gnu}{10.9091}{13} 
\wordat{372.902}{681.105}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{379.111}{681.105}{zpl-Regular-lf-t1}{10.9090}{13.6754}{set}
\glyphat{396.399}{681.105}{NewPXMI_gnu}{10.9091}{15} 
\glyphat{406.883}{681.105}{pxmiaX}{10.9091}{61} 
\glyphat{418.424}{681.105}{NewPXMI}{10.9091}{48} 
\glyphat{423.755}{679.469}{NewPXMI}{7.9701}{28} 
\glyphat{430.574}{681.105}{NewPXMI_gnu}{10.9091}{13} 
\wordat{440.679}{681.105}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{463.022}{681.105}{NewPXMI}{10.9091}{32} 
\glyphat{470.785}{679.469}{NewPXMI}{7.9701}{28} 
\glyphat{481.084}{681.105}{pxmiaX}{10.9091}{61} 
\glyphat{492.185}{681.105}{txmiaSTbb}{11.4873}{81} 
\glyphat{500.478}{681.105}{pxsys}{10.9091}{185} 
\glyphat{504.580}{681.105}{NewPXMI_gnu}{10.9091}{15} 
\glyphat{511.257}{681.105}{pxsys}{10.9091}{186} 
\wordat{515.033}{681.105}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{79.032}{665.193}{zpl-Regular-lf-t1}{10.9090}{18.5540}{The}
\wordat{100.313}{665.193}{zpl-Regular-lf-t1}{10.9090}{41.2423}{minimal}
\wordat{144.281}{665.193}{zpl-Regular-lf-t1}{10.9090}{56.1165}{polynomial}
\glyphat{203.559}{665.193}{NewPXMI}{10.9091}{48} 
\glyphat{209.506}{671.478}{NewPXMI}{7.9701}{54} 
\glyphat{213.890}{671.478}{pxsys}{7.9701}{0} 
\wordat{219.222}{671.478}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{208.889}{661.073}{NewPXMI}{7.9701}{28} 
\glyphat{223.923}{665.193}{NewPXMI}{10.9091}{28} 
\glyphat{232.127}{665.193}{pxsys}{10.9091}{185} 
\glyphat{235.683}{665.193}{NewPXMI}{10.9091}{41} 
\glyphat{243.047}{665.193}{pxsys}{10.9091}{157} 
\glyphat{248.763}{665.193}{NewPXMI}{10.9091}{48} 
\glyphat{254.093}{663.556}{NewPXMI}{7.9701}{28} 
\glyphat{260.584}{665.193}{pxsys}{10.9091}{186} 
\wordat{267.087}{665.193}{zpl-Regular-lf-t1}{10.9090}{7.9248}{is}
\wordat{277.738}{665.193}{zpl-Regular-lf-t1}{10.9090}{30.4357}{monic}
\wordat{310.901}{665.193}{zpl-Regular-lf-t1}{10.9090}{18.7646}{and}
\wordat{332.392}{665.193}{zpl-Regular-lf-t1}{10.9090}{40.6770}{integral.}
\wordat{377.015}{665.193}{zpl-Regular-lf-t1}{10.9090}{39.0144}{Outside}
\wordat{418.756}{665.193}{zpl-Regular-lf-t1}{10.9090}{15.5393}{the}
\wordat{437.021}{665.193}{zpl-Regular-lf-t1}{10.9090}{34.0601}{primes}
\wordat{473.808}{665.193}{zpl-Regular-lf-t1}{10.9090}{42.0957}{dividing}
\glyphat{79.806}{651.102}{NewPXMI}{10.9091}{48} 
\glyphat{85.137}{649.465}{NewPXMI}{7.9701}{28} 
\glyphat{91.628}{651.102}{pxsys}{10.9091}{187} 
\glyphat{95.446}{651.102}{pxsys}{10.9091}{79} 
\glyphat{103.842}{649.465}{NewPXMI}{7.9701}{32} 
\glyphat{109.519}{648.158}{NewPXMI}{6.0772}{28} 
\wordat{118.893}{651.102}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{125.434}{651.102}{txmiaSTbb}{11.4873}{90} 
\glyphat{132.442}{651.102}{pxsys}{10.9091}{187} 
\glyphat{136.587}{651.102}{NewPXMI_gnu}{10.9091}{15} 
\glyphat{143.264}{651.102}{pxsys}{10.9091}{188} 
\glyphat{147.082}{651.102}{pxsys}{10.9091}{188} 
\wordat{150.901}{651.102}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{157.110}{651.102}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{175.993}{651.102}{zpl-Regular-lf-t1}{10.9090}{24.7248}{roots}
\wordat{204.012}{651.102}{zpl-Regular-lf-t1}{10.9090}{38.7229}{modulo}
\glyphat{246.347}{651.102}{NewPXMI}{10.9091}{63} 
\wordat{255.634}{651.102}{zpl-Regular-lf-t1}{10.9090}{55.8923}{correspond}
\wordat{314.809}{651.102}{zpl-Regular-lf-t1}{10.9090}{9.6028}{to}
\wordat{327.694}{651.102}{zpl-Regular-lf-t1}{10.9090}{29.4761}{prime}
\wordat{360.453}{651.102}{zpl-Regular-lf-t1}{10.9090}{28.8864}{ideals}
\wordat{392.633}{651.102}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{405.917}{651.102}{NewPXMI}{10.9091}{32} 
\glyphat{413.680}{649.465}{NewPXMI}{7.9701}{28} 
\wordat{423.459}{651.102}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{436.522}{651.102}{zpl-Regular-lf-t1}{10.9090}{26.8835}{norm}
\glyphat{467.023}{651.102}{NewPXMI}{10.9091}{63} 
\wordat{473.023}{651.102}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{481.424}{651.102}{zpl-Regular-lf-t1}{10.9090}{34.4834}{Indeed}
\wordat{79.370}{631.971}{zpl-Regular-lf-t1}{10.9090}{46.8915}{reduction}
\wordat{128.991}{631.971}{zpl-Regular-lf-t1}{10.9090}{38.1535}{modulo}
\glyphat{170.211}{631.971}{NewPXMI}{10.9091}{63} 
\wordat{178.945}{631.971}{zpl-Regular-lf-t1}{10.9090}{21.7519}{then}
\wordat{203.427}{631.971}{zpl-Regular-lf-t1}{10.9090}{24.9532}{gives}
\glyphat{231.109}{631.971}{pxsys}{10.9091}{79} 
\glyphat{239.505}{630.334}{NewPXMI}{7.9701}{32} 
\glyphat{245.181}{629.027}{NewPXMI}{6.0772}{28} 
\glyphat{250.748}{631.971}{pxsys}{10.9091}{157} 
\glyphat{256.355}{631.971}{NewPXMI}{10.9091}{63} 
\glyphat{262.355}{631.971}{pxsys}{10.9091}{79} 
\glyphat{270.751}{630.334}{NewPXMI}{7.9701}{32} 
\glyphat{276.427}{629.027}{NewPXMI}{6.0772}{28} 
\glyphat{285.034}{631.971}{pxsys}{10.9091}{39} 
\glyphat{295.376}{631.971}{txmiaSTbb}{11.4873}{70} 
\glyphat{301.993}{630.334}{NewPXMI}{7.9701}{63} 
\glyphat{306.874}{631.971}{pxsys}{10.9091}{187} 
\glyphat{310.474}{631.971}{NewPXMI}{10.9091}{41} 
\glyphat{317.838}{631.971}{pxsys}{10.9091}{188} 
\glyphat{321.656}{631.971}{pxsys}{10.9091}{157} 
\glyphat{326.936}{631.971}{pxsys}{10.9091}{185} 
\glyphat{331.147}{631.971}{NewPXMI}{10.9091}{48} 
\glyphat{337.094}{638.256}{NewPXMI}{7.9701}{54} 
\glyphat{341.478}{638.256}{pxsys}{7.9701}{0} 
\wordat{346.810}{638.256}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{336.477}{627.851}{NewPXMI}{7.9701}{28} 
\glyphat{351.511}{631.971}{NewPXMI}{10.9091}{28} 
}
\layer{
\glyphat{359.715}{631.971}{pxsys}{10.9091}{185} 
\glyphat{363.271}{631.971}{NewPXMI}{10.9091}{41} 
\glyphat{370.635}{631.971}{pxsys}{10.9091}{157} 
\glyphat{376.351}{631.971}{NewPXMI}{10.9091}{48} 
\glyphat{381.681}{630.334}{NewPXMI}{7.9701}{28} 
\glyphat{388.173}{631.971}{pxsys}{10.9091}{186} 
\glyphat{391.948}{631.971}{pxsys}{10.9091}{186} 
\wordat{395.722}{631.971}{zpl-Regular-lf-t1}{10.9090}{2.7409}{,}
\wordat{401.204}{631.971}{zpl-Regular-lf-t1}{10.9090}{24.3393}{since}
\wordat{428.273}{631.971}{zpl-Regular-lf-t1}{10.9090}{15.3710}{the}
\wordat{446.374}{631.971}{zpl-Regular-lf-t1}{10.9090}{27.1789}{index}
\wordat{476.294}{631.971}{zpl-Regular-lf-t1}{10.9090}{7.8390}{is}
\wordat{486.863}{631.971}{zpl-Regular-lf-t1}{10.9090}{29.0427}{prime}
\wordat{79.370}{617.880}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\glyphat{91.621}{617.880}{NewPXMI}{10.9091}{63} 
\wordat{97.621}{617.880}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{104.228}{617.880}{zpl-Regular-lf-t1}{10.9090}{46.4734}{Quotients}
\wordat{153.417}{617.880}{zpl-Regular-lf-t1}{10.9090}{53.6470}{isomorphic}
\wordat{209.779}{617.880}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\glyphat{221.701}{617.880}{txmiaSTbb}{11.4873}{70} 
\glyphat{228.321}{616.243}{NewPXMI}{7.9701}{63} 
\wordat{235.913}{617.880}{zpl-Regular-lf-t1}{10.9090}{53.7005}{correspond}
\wordat{292.329}{617.880}{zpl-Regular-lf-t1}{10.9090}{9.2049}{to}
\wordat{304.249}{617.880}{zpl-Regular-lf-t1}{10.9090}{27.1335}{linear}
\wordat{334.088}{617.880}{zpl-Regular-lf-t1}{10.9090}{34.1896}{factors,}
\wordat{370.993}{617.880}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{391.797}{617.880}{zpl-Regular-lf-t1}{10.9090}{42.3574}{rescaling}
\wordat{436.870}{617.880}{zpl-Regular-lf-t1}{10.9090}{11.5248}{by}
\glyphat{451.542}{617.880}{NewPXMI}{10.9091}{48} 
\glyphat{456.872}{616.243}{NewPXMI}{7.9701}{28} 
\wordat{466.074}{617.880}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{476.434}{617.880}{zpl-Regular-lf-t1}{10.9090}{41.3846}{bijective.}
\wordat{79.032}{603.788}{zpl-Regular-lf-t1}{10.9090}{21.0864}{This}
\wordat{102.845}{603.788}{zpl-Regular-lf-t1}{10.9090}{7.8936}{is}
\wordat{113.477}{603.788}{zpl-Regular-lf-t1}{10.9090}{15.4781}{the}
\wordat{131.682}{603.788}{zpl-Regular-lf-t1}{10.9090}{54.6922}{degree-one}
\wordat{189.101}{603.788}{zpl-Regular-lf-t1}{10.9090}{20.3909}{case}
\wordat{212.230}{603.788}{zpl-Regular-lf-t1}{10.9090}{9.7042}{of}
\wordat{224.661}{603.788}{zpl-Regular-lf-t1}{10.9090}{15.4781}{the}
\wordat{242.866}{603.788}{zpl-Regular-lf-t1}{10.9090}{97.3508}{Dedekind\char21{}Kummer}
\wordat{342.943}{603.788}{zpl-Regular-lf-t1}{10.9090}{47.6266}{argument}
\wordat{393.308}{603.788}{zpl-Regular-lf-t1}{10.9090}{3.6763}{[}
\wordat{396.979}{603.788}{zpl-Regular-lf-t1}{10.9090}{10.9091}{34}
\wordat{407.888}{603.788}{zpl-Regular-lf-t1}{10.9090}{6.4363}{].}
\wordat{418.277}{603.788}{zpl-Regular-lf-t1}{10.9090}{10.1458}{In}
\wordat{431.149}{603.788}{zpl-Regular-lf-t1}{10.9090}{22.1353}{each}
\wordat{456.022}{603.788}{zpl-Regular-lf-t1}{10.9090}{9.7042}{of}
\wordat{468.454}{603.788}{zpl-Regular-lf-t1}{10.9090}{15.4781}{the}
\wordat{486.658}{603.788}{zpl-Regular-lf-t1}{10.9090}{29.2450}{prime}
\wordat{79.370}{589.697}{zpl-Regular-lf-t1}{10.9090}{23.6946}{ideal}
\wordat{105.792}{589.697}{zpl-Regular-lf-t1}{10.9090}{25.4618}{sums}
\glyphat{234.038}{583.994}{txexs}{11.4873}{213} 
\glyphat{229.227}{558.883}{NewPXMI}{7.9701}{35} 
\glyphat{236.113}{558.883}{pxmiaX}{7.9701}{112} 
\glyphat{240.345}{558.883}{pxsys}{7.9701}{20} 
\glyphat{245.996}{558.883}{NewPXMI}{7.9701}{44} 
\wordat{257.299}{580.519}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{274.644}{580.519}{NewPXMI}{10.9091}{35} 
\glyphat{284.070}{580.519}{pxmiaX}{10.9091}{112} 
\glyphat{266.133}{564.750}{NewPXMI}{10.9091}{35} 
\glyphat{275.558}{564.750}{pxmiaX}{10.9091}{112} 
\glyphat{291.381}{572.234}{NewPXMI}{10.9091}{150} 
\glyphat{323.014}{583.994}{txexs}{11.4873}{213} 
\glyphat{318.202}{558.883}{NewPXMI}{7.9701}{35} 
\glyphat{325.088}{558.883}{pxmiaX}{7.9701}{112} 
\glyphat{329.320}{558.883}{pxsys}{7.9701}{20} 
\glyphat{334.971}{558.883}{NewPXMI}{7.9701}{44} 
\wordat{351.319}{579.619}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{346.601}{564.750}{NewPXMI}{10.9091}{35} 
\glyphat{356.026}{564.750}{pxmiaX}{10.9091}{112} 
\glyphat{363.342}{572.234}{NewPXMI}{10.9091}{150} 
\wordat{79.370}{539.503}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{97.763}{539.503}{zpl-Regular-lf-t1}{10.9090}{28.0074}{terms}
\wordat{128.564}{539.503}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{141.138}{539.503}{zpl-Regular-lf-t1}{10.9090}{36.5197}{residue}
\wordat{180.450}{539.503}{zpl-Regular-lf-t1}{10.9090}{33.5265}{degree}
\wordat{216.770}{539.503}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{228.754}{539.503}{zpl-Regular-lf-t1}{10.9090}{22.3213}{least}
\wordat{253.868}{539.503}{zpl-Regular-lf-t1}{10.9090}{18.5492}{two}
\wordat{275.210}{539.503}{zpl-Regular-lf-t1}{10.9090}{50.5735}{contribute}
\glyphat{328.790}{539.503}{NewPXMI}{10.9091}{36} 
\glyphat{337.764}{537.866}{NewPXMI}{7.9701}{28} 
\glyphat{344.256}{539.503}{pxsys}{10.9091}{185} 
\wordat{348.031}{539.503}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{353.485}{539.503}{pxsys}{10.9091}{186} 
\wordat{357.260}{539.503}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{362.846}{539.503}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{377.656}{539.503}{zpl-Regular-lf-t1}{10.9090}{60.6214}{convergence}
\wordat{441.071}{539.503}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{453.647}{547.548}{txexs}{11.4873}{205} 
\glyphat{463.170}{536.971}{NewPXMI}{7.9701}{63} 
\glyphat{468.052}{539.503}{pxsys}{10.9091}{185} 
\wordat{471.827}{539.503}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{489.172}{539.503}{NewPXMI}{10.9091}{63} 
\glyphat{495.172}{539.503}{pxsys}{10.9091}{186} 
\glyphat{498.947}{539.503}{pxsys}{10.9091}{157} 
\glyphat{504.554}{539.503}{NewPXMI}{10.9091}{63} 
\wordat{510.550}{543.463}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{515.033}{539.503}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{79.032}{525.412}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
}
\layer{
\wordat{99.120}{525.412}{zpl-Regular-lf-t1}{10.9090}{61.8256}{number-field}
\wordat{163.137}{525.412}{zpl-Regular-lf-t1}{10.9090}{38.8187}{Mertens}
\wordat{204.137}{525.412}{zpl-Regular-lf-t1}{10.9090}{44.0145}{estimates}
\wordat{250.343}{525.412}{zpl-Regular-lf-t1}{10.9090}{3.5601}{[}
\wordat{253.900}{525.412}{zpl-Regular-lf-t1}{10.9090}{10.9091}{10}
\wordat{264.809}{525.412}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{269.780}{525.412}{zpl-Regular-lf-t1}{10.9090}{42.5178}{Theorem}
\wordat{314.479}{525.412}{zpl-Regular-lf-t1}{10.9090}{8.9055}{1]}
\wordat{325.576}{525.412}{zpl-Regular-lf-t1}{10.9090}{19.7782}{give}
\wordat{347.546}{525.412}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{364.726}{525.412}{zpl-Regular-lf-t1}{10.9090}{24.1187}{main}
\wordat{391.037}{525.412}{zpl-Regular-lf-t1}{10.9090}{26.9090}{terms}
\wordat{420.132}{525.412}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{436.932}{525.412}{NewPXMI}{10.9091}{44} 
\wordat{450.462}{525.412}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{470.749}{525.412}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{487.767}{525.412}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{504.556}{525.412}{NewPXMI}{10.9091}{44} 
\wordat{78.912}{511.321}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\wordat{103.981}{511.321}{zpl-Regular-lf-t1}{10.9090}{43.4728}{bounded}
\wordat{150.181}{511.321}{zpl-Regular-lf-t1}{10.9090}{28.7346}{errors}
\wordat{181.643}{511.321}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{193.894}{511.321}{zpl-Regular-lf-t1}{10.9090}{37.5055}{degrees}
\wordat{234.127}{511.321}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{245.865}{511.321}{zpl-Regular-lf-t1}{10.9090}{21.8728}{least}
\wordat{270.465}{511.321}{zpl-Regular-lf-t1}{10.9090}{20.9018}{two.}
\wordat{92.387}{497.229}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{111.949}{497.229}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{120.695}{497.229}{zpl-Regular-lf-t1}{10.9090}{28.2410}{linear}
\wordat{152.118}{497.229}{zpl-Regular-lf-t1}{10.9090}{28.0853}{factor}
\wordat{183.386}{497.229}{zpl-Regular-lf-t1}{10.9090}{25.6484}{these}
\wordat{212.217}{497.229}{zpl-Regular-lf-t1}{10.9090}{15.2889}{are}
\wordat{230.677}{497.229}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{249.460}{497.229}{zpl-Regular-lf-t1}{10.9090}{40.1583}{classical}
\wordat{292.800}{497.229}{zpl-Regular-lf-t1}{10.9090}{40.4031}{Mertens}
\wordat{336.386}{497.229}{zpl-Regular-lf-t1}{10.9090}{48.5928}{estimates.}
\wordat{390.275}{497.229}{zpl-Regular-lf-t1}{10.9090}{11.8060}{To}
\wordat{405.264}{497.229}{zpl-Regular-lf-t1}{10.9090}{26.7054}{recall}
\wordat{435.152}{497.229}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{453.923}{497.229}{zpl-Regular-lf-t1}{10.9090}{22.0876}{first,}
\wordat{479.305}{497.229}{zpl-Regular-lf-t1}{10.9090}{36.5976}{expand}
\wordat{79.370}{483.138}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{94.566}{483.138}{pxsys}{10.9091}{185} 
\glyphat{98.341}{483.138}{pxsys}{10.9091}{98} 
\glyphat{103.359}{483.138}{NewPXMI}{10.9091}{44} 
\glyphat{114.705}{483.138}{pxsys}{10.9091}{99} 
\wordat{119.614}{483.138}{zpl-Regular-lf-t1}{10.9090}{3.0327}{!}
\glyphat{122.646}{483.138}{pxsys}{10.9091}{186} 
\wordat{129.147}{483.138}{zpl-Regular-lf-t1}{10.9090}{9.9389}{as}
\glyphat{141.812}{491.184}{txexs}{11.4873}{205} 
\glyphat{151.335}{480.292}{NewPXMI}{7.9701}{63} 
\glyphat{156.144}{482.922}{NewPXMI}{6.0772}{57} 
\glyphat{158.636}{480.292}{pxsys}{7.9701}{20} 
\glyphat{164.287}{480.292}{NewPXMI}{7.9701}{44} 
\glyphat{173.073}{483.138}{pxsys}{10.9091}{98} 
\glyphat{178.091}{483.138}{NewPXMI}{10.9091}{44} 
\glyphat{189.437}{483.138}{pxsys}{10.9091}{157} 
\glyphat{195.044}{483.138}{NewPXMI}{10.9091}{63} 
\glyphat{201.602}{487.098}{NewPXMI}{7.9701}{57} 
\glyphat{204.714}{483.138}{pxsys}{10.9091}{99} 
\wordat{211.445}{483.138}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{228.779}{483.138}{NewPXMI}{10.9091}{63} 
\wordat{234.783}{483.138}{zpl-Regular-lf-t1}{10.9090}{2.6891}{.}
\wordat{241.409}{483.138}{zpl-Regular-lf-t1}{10.9090}{18.0062}{The}
\wordat{262.147}{483.138}{zpl-Regular-lf-t1}{10.9090}{27.0738}{terms}
\wordat{291.942}{483.138}{zpl-Regular-lf-t1}{10.9090}{22.0291}{with}
\glyphat{317.466}{483.138}{NewPXMI}{10.9091}{57} 
\glyphat{324.077}{483.138}{pxsys}{10.9091}{21} 
\wordat{335.062}{483.138}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{343.238}{483.138}{zpl-Regular-lf-t1}{10.9090}{14.7793}{are}
\glyphat{360.962}{483.138}{NewPXMI}{10.9091}{36} 
\glyphat{370.104}{483.138}{pxsys}{10.9091}{185} 
\glyphat{373.660}{483.138}{NewPXMI}{10.9091}{44} 
\glyphat{385.006}{483.138}{pxsys}{10.9091}{186} 
\wordat{391.506}{483.138}{zpl-Regular-lf-t1}{10.9090}{11.6061}{by}
\wordat{405.833}{483.138}{zpl-Regular-lf-t1}{10.9090}{5.3782}{a}
\wordat{413.944}{483.138}{zpl-Regular-lf-t1}{10.9090}{52.1362}{convergent}
\wordat{468.801}{483.138}{zpl-Regular-lf-t1}{10.9090}{47.1022}{geometric}
\wordat{79.370}{469.047}{zpl-Regular-lf-t1}{10.9090}{23.1631}{sum.}
\wordat{106.490}{469.047}{zpl-Regular-lf-t1}{10.9090}{17.9514}{The}
\wordat{127.176}{469.047}{zpl-Regular-lf-t1}{10.9090}{18.4983}{cost}
\wordat{148.409}{469.047}{zpl-Regular-lf-t1}{10.9090}{9.4261}{of}
\wordat{160.569}{469.047}{zpl-Regular-lf-t1}{10.9090}{44.8570}{dropping}
\wordat{208.161}{469.047}{zpl-Regular-lf-t1}{10.9090}{15.0346}{the}
\wordat{225.930}{469.047}{zpl-Regular-lf-t1}{10.9090}{22.4660}{floor}
\wordat{251.131}{469.047}{zpl-Regular-lf-t1}{10.9090}{13.5011}{for}
\glyphat{268.126}{469.047}{NewPXMI}{10.9091}{57} 
\glyphat{274.748}{469.047}{pxmiaX}{10.9091}{61} 
\wordat{285.079}{469.047}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{293.270}{469.047}{zpl-Regular-lf-t1}{10.9090}{7.6674}{is}
\glyphat{303.890}{469.047}{NewPXMI}{10.9091}{36} 
\glyphat{313.032}{469.047}{pxsys}{10.9091}{185} 
\glyphat{316.588}{469.047}{NewPXMI}{10.9091}{44} 
\glyphat{327.934}{469.047}{pxsys}{10.9091}{186} 
\wordat{334.442}{469.047}{zpl-Regular-lf-t1}{10.9090}{11.5708}{by}
\wordat{348.737}{469.047}{zpl-Regular-lf-t1}{10.9090}{59.6770}{Chebyshev\char39{}s}
\wordat{411.148}{469.047}{zpl-Regular-lf-t1}{10.9090}{42.2833}{estimate.}
\wordat{457.389}{469.047}{zpl-Regular-lf-t1}{10.9090}{58.5189}{Comparison}
\wordat{78.912}{454.956}{zpl-Regular-lf-t1}{10.9090}{21.8950}{with}
\glyphat{103.127}{454.956}{NewPXMI}{10.9091}{44} 
}
\layer{
\wordat{116.294}{454.956}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{133.083}{454.956}{NewPXMI}{10.9091}{44} 
\glyphat{146.425}{454.956}{pxsys}{10.9091}{184} 
\glyphat{155.938}{454.956}{NewPXMI}{10.9091}{36} 
\glyphat{165.080}{454.956}{pxsys}{10.9091}{185} 
\glyphat{168.636}{454.956}{NewPXMI}{10.9091}{44} 
\glyphat{179.982}{454.956}{pxsys}{10.9091}{186} 
\wordat{186.294}{454.956}{zpl-Regular-lf-t1}{10.9090}{24.3112}{gives}
\wordat{213.139}{454.956}{zpl-Regular-lf-t1}{10.9090}{14.9994}{the}
\wordat{230.672}{454.956}{zpl-Regular-lf-t1}{10.9090}{18.5381}{first}
\wordat{251.744}{454.956}{zpl-Regular-lf-t1}{10.9090}{40.5827}{formula.}
\wordat{296.207}{454.956}{zpl-Regular-lf-t1}{10.9090}{30.6401}{Partial}
\wordat{329.381}{454.956}{zpl-Regular-lf-t1}{10.9090}{53.8609}{summation}
\wordat{385.776}{454.956}{zpl-Regular-lf-t1}{10.9090}{24.3112}{gives}
\wordat{412.621}{454.956}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{430.154}{454.956}{zpl-Regular-lf-t1}{10.9090}{35.6649}{second.}
\wordat{469.689}{454.956}{zpl-Regular-lf-t1}{10.9090}{46.2169}{Summing}
\wordat{79.370}{440.865}{zpl-Regular-lf-t1}{10.9090}{20.9455}{over}
\wordat{103.043}{440.865}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\glyphat{121.392}{440.865}{NewPXMI}{10.9091}{66} 
\wordat{129.017}{440.865}{zpl-Regular-lf-t1}{10.9090}{32.1600}{factors}
\wordat{163.905}{440.865}{zpl-Regular-lf-t1}{10.9090}{32.1273}{proves}
\wordat{198.759}{440.865}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{216.781}{440.865}{zpl-Regular-lf-t1}{10.9090}{35.8473}{lemma.}
\put(508.600,440.865){\scalebox{0.9998}{$\square$}}
\wordat{92.387}{417.808}{zpl-Regular-lf-t1}{10.9090}{27.1172}{Write}
\glyphat{123.817}{417.808}{NewPXMI}{10.9091}{37} 
\glyphat{131.028}{421.768}{pxsys}{7.9701}{184} 
\glyphat{136.858}{417.808}{pxsys}{10.9091}{185} 
\glyphat{140.742}{417.808}{NewPXMI}{10.9091}{49} 
\glyphat{146.338}{417.808}{pxsys}{10.9091}{186} 
\wordat{154.315}{417.808}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{172.530}{417.808}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{192.326}{417.808}{zpl-Regular-lf-t1}{10.9090}{32.5695}{largest}
\wordat{229.101}{417.808}{zpl-Regular-lf-t1}{10.9090}{29.4762}{prime}
\wordat{262.784}{417.808}{zpl-Regular-lf-t1}{10.9090}{28.0853}{factor}
\wordat{295.075}{417.808}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{309.167}{417.808}{NewPXMI}{10.9091}{49} 
\wordat{318.966}{417.808}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{342.011}{417.808}{zpl-Regular-lf-t1}{10.9090}{13.6754}{set}
\glyphat{359.995}{417.808}{NewPXMI}{10.9091}{37} 
\glyphat{367.206}{421.768}{pxsys}{7.9701}{184} 
\glyphat{373.036}{417.808}{pxsys}{10.9091}{185} 
\wordat{376.811}{417.808}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{382.265}{417.808}{pxsys}{10.9091}{186} 
\glyphat{391.123}{417.808}{pxmiaX}{10.9091}{61} 
\wordat{403.494}{417.808}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{408.952}{417.808}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{420.102}{417.808}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{440.687}{417.808}{zpl-Regular-lf-t1}{10.9090}{24.3353}{fixed}
\glyphat{469.329}{417.808}{NewPXMI}{10.9091}{68} 
\glyphat{481.024}{417.808}{pxsys}{10.9091}{21} 
\wordat{494.049}{417.808}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{503.710}{417.808}{zpl-Regular-lf-t1}{10.9090}{12.1955}{let}
\glyphat{81.006}{403.717}{NewPXMI}{10.9091}{53} 
\glyphat{84.119}{402.080}{NewPXMI}{7.9701}{68} 
\glyphat{89.447}{403.717}{pxsys}{10.9091}{185} 
\glyphat{93.331}{403.717}{NewPXMI}{10.9091}{49} 
\glyphat{98.927}{403.717}{pxsys}{10.9091}{186} 
\glyphat{105.734}{403.717}{pxmiaX}{10.9091}{61} 
\glyphat{116.174}{403.717}{NewPXMI}{10.9091}{68} 
\glyphat{123.019}{407.677}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{128.965}{407.677}{pxsys}{7.9701}{185} 
\glyphat{131.802}{407.677}{NewPXMI}{7.9701}{49} 
\glyphat{135.891}{407.677}{pxsys}{7.9701}{186} 
\glyphat{139.256}{403.717}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{145.551}{403.717}{pxsys}{10.9091}{185} 
\glyphat{149.434}{403.717}{NewPXMI}{10.9091}{49} 
\wordat{155.030}{407.677}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{159.513}{403.717}{pxsys}{10.9091}{186} 
\wordat{163.288}{403.717}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{168.742}{403.717}{zpl-Regular-lf-t1}{10.9090}{5.4545}{a}
\wordat{176.924}{403.717}{zpl-Regular-lf-t1}{10.9090}{67.0037}{multiplicative}
\wordat{246.655}{403.717}{zpl-Regular-lf-t1}{10.9090}{43.1673}{function.}
\wordat{79.370}{381.656}{zpl-Bold-lf-t1}{10.9090}{36.9709}{Lemma}
\wordat{119.068}{381.656}{zpl-Bold-lf-t1}{10.9090}{16.3637}{8.2.}
\wordat{140.341}{381.656}{zpl-Italic-lf-t1}{10.9090}{14.8255}{For}
\glyphat{158.112}{381.656}{NewPXMI}{10.9091}{33} 
\glyphat{167.319}{381.656}{pxsys}{10.9091}{21} 
\wordat{178.305}{381.656}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{186.486}{381.656}{zpl-Italic-lf-t1}{10.9090}{23.6400}{fixed,}
\glyphat{212.636}{381.656}{NewPXMI}{10.9091}{44} 
\glyphat{227.003}{381.656}{pxsys}{10.9091}{21} 
\wordat{237.988}{381.656}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{246.170}{381.656}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\wordat{265.261}{381.656}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{282.061}{381.656}{NewPXMI}{10.9091}{44} 
\glyphat{296.439}{381.656}{pxsys}{10.9091}{21} 
\wordat{307.414}{381.656}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{313.087}{381.656}{NewPXMI}{10.9091}{33} 
\wordat{319.261}{381.656}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{217.770}{361.835}{txexs}{11.4873}{213} 
\glyphat{208.680}{336.269}{NewPXMI}{7.9701}{37} 
\glyphat{213.949}{338.573}{pxsys}{6.0772}{184} 
\glyphat{218.512}{336.269}{pxsys}{7.9701}{185} 
\glyphat{221.349}{336.269}{NewPXMI}{7.9701}{49} 
\glyphat{225.438}{336.269}{pxsys}{7.9701}{186} 
\glyphat{228.196}{336.269}{pxsys}{7.9701}{20} 
\glyphat{233.846}{336.269}{NewPXMI}{7.9701}{44} 
\glyphat{257.425}{358.344}{NewPXMI}{10.9091}{53} 
}
\layer{
\glyphat{260.537}{356.708}{NewPXMI}{7.9701}{68} 
\glyphat{265.865}{358.344}{pxsys}{10.9091}{185} 
\glyphat{269.749}{358.344}{NewPXMI}{10.9091}{49} 
\glyphat{275.345}{358.344}{pxsys}{10.9091}{186} 
\glyphat{245.259}{341.216}{NewPXMI}{10.9091}{49} 
\wordat{250.855}{344.729}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{254.840}{344.729}{pxsys}{7.9701}{0} 
\glyphat{260.331}{344.729}{NewPXMI}{7.9701}{33} 
\glyphat{264.842}{344.729}{pxsys}{7.9701}{157} 
\wordat{268.700}{344.729}{zpl-Regular-lf-t1}{7.9700}{11.1024}{log}
\glyphat{280.974}{344.729}{NewPXMI}{7.9701}{44} 
\glyphat{293.984}{350.075}{pxsys}{10.9091}{28} 
\glyphat{304.845}{348.439}{NewPXMI}{7.9701}{27} 
\glyphat{309.834}{348.439}{NewPXMI}{7.9701}{150} 
\glyphat{312.066}{348.439}{NewPXMI}{7.9701}{68} 
\glyphat{317.135}{348.439}{NewPXMI}{7.9701}{150} 
\glyphat{319.446}{348.439}{NewPXMI}{7.9701}{33} 
\glyphat{327.486}{350.075}{pxsys}{10.9091}{185} 
\wordat{331.261}{350.075}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{346.457}{350.075}{pxsys}{10.9091}{185} 
\wordat{350.231}{350.075}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{355.468}{350.075}{NewPXMI}{10.9091}{44} 
\glyphat{366.813}{350.075}{pxsys}{10.9091}{186} 
\glyphat{370.588}{350.075}{pxsys}{10.9091}{186} 
\glyphat{374.601}{354.580}{NewPXMI}{7.9701}{66} 
\glyphat{378.259}{354.580}{NewPXMI}{7.9701}{68} 
\glyphat{383.762}{350.075}{NewPXMI}{10.9091}{149} 
\wordat{496.093}{350.075}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(8.3)}
\wordat{79.370}{313.211}{zpl-Italic-lf-t1}{10.9090}{9.6982}{In}
\wordat{91.795}{313.211}{zpl-Italic-lf-t1}{10.9090}{43.8328}{particular}
\glyphat{138.355}{321.256}{txexs}{11.4873}{205} 
\glyphat{147.719}{310.680}{NewPXMI}{7.9701}{49} 
\glyphat{151.808}{310.680}{pxsys}{7.9701}{20} 
\glyphat{157.458}{310.680}{NewPXMI}{7.9701}{44} 
\glyphat{169.700}{313.211}{NewPXMI}{10.9091}{53} 
\glyphat{172.812}{311.575}{NewPXMI}{7.9701}{68} 
\glyphat{178.140}{313.211}{pxsys}{10.9091}{185} 
\glyphat{182.024}{313.211}{NewPXMI}{10.9091}{49} 
\glyphat{187.620}{313.211}{pxsys}{10.9091}{186} 
\glyphat{191.395}{313.211}{pxsys}{10.9091}{157} 
\glyphat{196.784}{313.211}{NewPXMI}{10.9091}{49} 
\glyphat{205.413}{313.211}{pxsys}{10.9091}{28} 
\glyphat{216.272}{311.575}{NewPXMI}{7.9701}{27} 
\glyphat{221.261}{311.575}{NewPXMI}{7.9701}{150} 
\glyphat{223.493}{311.575}{NewPXMI}{7.9701}{68} 
\glyphat{231.851}{313.211}{pxsys}{10.9091}{185} 
\wordat{235.626}{313.211}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{250.822}{313.211}{pxsys}{10.9091}{185} 
\wordat{254.596}{313.211}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{259.833}{313.211}{NewPXMI}{10.9091}{44} 
\glyphat{271.178}{313.211}{pxsys}{10.9091}{186} 
\glyphat{274.953}{313.211}{pxsys}{10.9091}{186} 
\glyphat{278.966}{317.171}{NewPXMI}{7.9701}{66} 
\glyphat{282.624}{317.171}{NewPXMI}{7.9701}{68} 
\wordat{287.952}{313.211}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{284.176}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.963}{284.176}{zpl-Regular-lf-t1}{10.9090}{17.0581}{Put}
\glyphat{131.825}{284.176}{NewPXMI_gnu}{10.9091}{20} 
\glyphat{143.225}{284.176}{pxmiaX}{10.9091}{61} 
\wordat{154.898}{284.176}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{163.320}{284.176}{pxsys}{10.9091}{0} 
\glyphat{173.792}{284.176}{NewPXMI}{10.9091}{33} 
\glyphat{179.967}{284.176}{pxsys}{10.9091}{157} 
\wordat{185.247}{284.176}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{202.047}{284.176}{NewPXMI}{10.9091}{44} 
\glyphat{217.767}{284.176}{pxsys}{10.9091}{21} 
\wordat{230.094}{284.176}{zpl-Regular-lf-t1}{10.9090}{5.4545}{3}
\glyphat{235.549}{284.176}{pxsys}{10.9091}{157} 
\wordat{240.829}{284.176}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\wordat{246.280}{284.176}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{255.905}{284.176}{zpl-Regular-lf-t1}{10.9090}{11.8506}{At}
\wordat{271.450}{284.176}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{297.454}{284.176}{zpl-Regular-lf-t1}{10.9090}{29.4761}{prime}
\wordat{330.625}{284.176}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{349.919}{284.176}{zpl-Regular-lf-t1}{10.9090}{27.9962}{terms}
\wordat{381.621}{284.176}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{395.096}{284.176}{zpl-Regular-lf-t1}{10.9090}{26.8279}{order}
\wordat{425.618}{284.176}{zpl-Regular-lf-t1}{10.9090}{18.5492}{two}
\wordat{447.862}{284.176}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{470.394}{284.176}{zpl-Regular-lf-t1}{10.9090}{32.1022}{higher}
\wordat{506.191}{284.176}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{79.370}{270.085}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{98.164}{270.085}{zpl-Regular-lf-t1}{10.9090}{26.4718}{Euler}
\wordat{127.829}{270.085}{zpl-Regular-lf-t1}{10.9090}{28.0964}{factor}
\wordat{159.119}{270.085}{zpl-Regular-lf-t1}{10.9090}{22.8332}{have}
\wordat{185.157}{270.085}{zpl-Regular-lf-t1}{10.9090}{21.2531}{sum}
\glyphat{209.820}{270.085}{NewPXMI}{10.9091}{36} 
\glyphat{218.794}{268.449}{NewPXMI}{7.9701}{27} 
\glyphat{223.783}{268.449}{NewPXMI}{7.9701}{150} 
\glyphat{226.015}{268.449}{NewPXMI}{7.9701}{68} 
\glyphat{231.343}{270.085}{pxsys}{10.9091}{185} 
\glyphat{235.445}{270.085}{NewPXMI}{10.9091}{63} 
\glyphat{241.444}{274.045}{pxsys}{7.9701}{0} 
\wordat{246.776}{274.045}{zpl-Regular-lf-t1}{7.9700}{3.9850}{3}
\glyphat{250.761}{274.045}{pxsys}{7.9701}{157} 
\wordat{254.619}{274.045}{zpl-Regular-lf-t1}{7.9700}{3.9851}{2}
\glyphat{259.102}{270.085}{pxsys}{10.9091}{186} 
\wordat{262.877}{270.085}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{268.975}{270.085}{zpl-Regular-lf-t1}{10.9090}{12.0063}{by}
\wordat{284.186}{270.085}{zpl-Regular-lf-t1}{10.9090}{37.3431}{Lemma}
}
\layer{
\wordat{324.722}{270.085}{zpl-Regular-lf-t1}{10.9090}{13.9091}{8.1}
\wordat{338.631}{270.085}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{346.754}{270.085}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{366.338}{270.085}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{385.132}{270.085}{zpl-Regular-lf-t1}{10.9090}{23.2894}{term}
\wordat{411.615}{270.085}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{424.590}{270.085}{zpl-Regular-lf-t1}{10.9090}{26.8279}{order}
\wordat{454.622}{270.085}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{475.697}{270.085}{zpl-Regular-lf-t1}{10.9090}{14.1761}{we}
\wordat{493.067}{270.085}{zpl-Regular-lf-t1}{10.9090}{22.8332}{have}
\glyphat{79.479}{255.994}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{85.774}{255.994}{pxsys}{10.9091}{185} 
\glyphat{89.875}{255.994}{NewPXMI}{10.9091}{63} 
\wordat{95.875}{259.954}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{100.359}{255.994}{pxsys}{10.9091}{186} 
\glyphat{108.170}{255.994}{pxmiaX}{10.9091}{61} 
\glyphat{119.603}{255.994}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{125.897}{255.994}{pxsys}{10.9091}{185} 
\glyphat{129.999}{255.994}{NewPXMI}{10.9091}{63} 
\glyphat{135.999}{255.994}{pxsys}{10.9091}{186} 
\wordat{143.225}{255.994}{zpl-Regular-lf-t1}{10.9090}{36.4975}{outside}
\wordat{183.172}{255.994}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{192.185}{255.994}{zpl-Regular-lf-t1}{10.9090}{24.3242}{fixed}
\wordat{219.959}{255.994}{zpl-Regular-lf-t1}{10.9090}{25.4036}{finite}
\wordat{248.812}{255.994}{zpl-Regular-lf-t1}{10.9090}{16.4573}{set.}
\wordat{271.378}{255.994}{zpl-Regular-lf-t1}{10.9090}{22.6885}{Also}
\glyphat{297.840}{255.994}{NewPXMI}{10.9091}{63} 
\glyphat{304.000}{259.954}{NewPXMI}{7.9701}{33} 
\glyphat{308.511}{259.954}{pxsys}{7.9701}{157} 
\wordat{312.369}{259.954}{zpl-Regular-lf-t1}{7.9700}{11.1024}{log}
\glyphat{324.643}{259.954}{NewPXMI}{7.9701}{44} 
\glyphat{336.252}{255.994}{pxsys}{10.9091}{0} 
\wordat{346.376}{255.994}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{355.867}{255.994}{pxsys}{10.9091}{28} 
\glyphat{366.723}{254.358}{NewPXMI}{7.9701}{33} 
\glyphat{375.765}{255.994}{pxsys}{10.9091}{185} 
\wordat{379.540}{255.994}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{396.885}{255.994}{NewPXMI}{10.9091}{63} 
\glyphat{402.885}{255.994}{pxsys}{10.9091}{186} 
\glyphat{406.660}{255.994}{pxsys}{10.9091}{157} 
\wordat{411.940}{255.994}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{428.729}{255.994}{NewPXMI}{10.9091}{44} 
\wordat{443.527}{255.994}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{461.315}{255.994}{NewPXMI}{10.9091}{63} 
\glyphat{471.351}{255.994}{pxsys}{10.9091}{20} 
\glyphat{483.111}{255.994}{NewPXMI}{10.9091}{44} 
\wordat{494.460}{255.994}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{503.351}{255.994}{zpl-Regular-lf-t1}{10.9090}{12.9855}{By}
\wordat{79.010}{241.903}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{82.643}{241.903}{zpl-Regular-lf-t1}{10.9090}{13.6364}{8.1}
\wordat{96.279}{241.903}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{99.912}{241.903}{zpl-Regular-lf-t1}{10.9090}{2.7436}{,}
\wordat{105.377}{241.903}{zpl-Regular-lf-t1}{10.9090}{44.9188}{changing}
\wordat{153.018}{241.903}{zpl-Regular-lf-t1}{10.9090}{15.3753}{the}
\wordat{171.115}{241.903}{zpl-Regular-lf-t1}{10.9090}{45.1164}{exponent}
\wordat{218.953}{241.903}{zpl-Regular-lf-t1}{10.9090}{23.6721}{from}
\wordat{245.341}{241.903}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{253.513}{241.903}{zpl-Regular-lf-t1}{10.9090}{9.4601}{to}
\glyphat{265.801}{241.903}{NewPXMI_gnu}{10.9091}{20} 
\wordat{275.545}{241.903}{zpl-Regular-lf-t1}{10.9090}{44.0518}{therefore}
\wordat{322.319}{241.903}{zpl-Regular-lf-t1}{10.9090}{23.5514}{adds}
\glyphat{348.802}{241.903}{NewPXMI}{10.9091}{36} 
\glyphat{357.776}{240.266}{NewPXMI}{7.9701}{27} 
\glyphat{362.765}{240.266}{NewPXMI}{7.9701}{150} 
\glyphat{364.997}{240.266}{NewPXMI}{7.9701}{68} 
\glyphat{370.066}{240.266}{NewPXMI}{7.9701}{150} 
\glyphat{372.377}{240.266}{NewPXMI}{7.9701}{33} 
\glyphat{377.387}{241.903}{pxsys}{10.9091}{185} 
\wordat{381.162}{241.903}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{386.616}{241.903}{pxsys}{10.9091}{186} 
\wordat{393.109}{241.903}{zpl-Regular-lf-t1}{10.9090}{9.4601}{to}
\wordat{405.291}{241.903}{zpl-Regular-lf-t1}{10.9090}{15.3863}{the}
\wordat{423.388}{241.903}{zpl-Regular-lf-t1}{10.9090}{20.9614}{sum}
\wordat{447.071}{241.903}{zpl-Regular-lf-t1}{10.9090}{9.6466}{of}
\wordat{459.439}{241.903}{zpl-Regular-lf-t1}{10.9090}{25.2963}{these}
\wordat{487.446}{241.903}{zpl-Regular-lf-t1}{10.9090}{30.3666}{terms.}
\wordat{79.032}{227.812}{zpl-Regular-lf-t1}{10.9090}{33.6044}{Taking}
\wordat{115.374}{227.812}{zpl-Regular-lf-t1}{10.9090}{56.1260}{logarithms,}
\wordat{174.237}{227.812}{zpl-Regular-lf-t1}{10.9090}{27.3286}{using}
\wordat{204.308}{227.812}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{219.504}{227.812}{pxsys}{10.9091}{185} 
\wordat{223.279}{227.812}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{231.166}{227.812}{pxsys}{10.9091}{184} 
\glyphat{241.224}{227.812}{NewPXMI}{10.9091}{71} 
\glyphat{247.224}{227.812}{pxsys}{10.9091}{186} 
\glyphat{254.043}{227.812}{pxsys}{10.9091}{20} 
\glyphat{265.366}{227.812}{NewPXMI}{10.9091}{71} 
\wordat{274.109}{227.812}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{295.687}{227.812}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{299.320}{227.812}{zpl-Regular-lf-t1}{10.9090}{13.6364}{8.2}
\wordat{312.956}{227.812}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{316.589}{227.812}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{322.108}{227.812}{zpl-Regular-lf-t1}{10.9090}{36.9314}{bounds}
\wordat{361.788}{227.812}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{380.126}{227.812}{zpl-Regular-lf-t1}{10.9090}{48.6262}{logarithm}
\wordat{431.489}{227.812}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{444.007}{227.812}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{462.345}{227.812}{zpl-Regular-lf-t1}{10.9090}{39.2348}{product}
\wordat{504.317}{227.812}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\glyphat{79.697}{213.721}{NewPXMI}{10.9091}{66} 
}
\layer{
\glyphat{84.704}{213.721}{NewPXMI}{10.9091}{68} 
\wordat{93.137}{213.721}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{110.144}{213.721}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{126.944}{213.721}{NewPXMI}{10.9091}{44} 
\glyphat{140.712}{213.721}{pxsys}{10.9091}{184} 
\glyphat{150.650}{213.721}{NewPXMI}{10.9091}{36} 
\glyphat{159.629}{212.084}{NewPXMI}{7.9701}{27} 
\glyphat{164.618}{212.084}{NewPXMI}{7.9701}{150} 
\glyphat{166.850}{212.084}{NewPXMI}{7.9701}{68} 
\glyphat{171.919}{212.084}{NewPXMI}{7.9701}{150} 
\glyphat{174.230}{212.084}{NewPXMI}{7.9701}{33} 
\glyphat{179.239}{213.721}{pxsys}{10.9091}{185} 
\wordat{183.014}{213.721}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{188.468}{213.721}{pxsys}{10.9091}{186} 
\wordat{192.243}{213.721}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{198.908}{213.721}{zpl-Regular-lf-t1}{10.9090}{14.5091}{Set}
\glyphat{216.363}{213.721}{NewPXMI}{10.9091}{33} 
\glyphat{225.570}{213.721}{pxmiaX}{10.9091}{61} 
\wordat{235.901}{213.721}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{244.083}{213.721}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{260.545}{213.721}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{278.566}{213.721}{zpl-Regular-lf-t1}{10.9090}{16.6473}{last}
\wordat{297.941}{213.721}{zpl-Regular-lf-t1}{10.9090}{46.0037}{assertion.}
\put(508.592,213.721){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{188.671}{zpl-Bold-lf-t1}{10.9090}{16.3636}{8.2.}
\wordat{101.188}{188.671}{zpl-Bold-lf-t1}{10.9090}{44.2364}{Crossing}
\wordat{148.152}{188.671}{zpl-Bold-lf-t1}{10.9090}{15.9709}{the}
\wordat{166.850}{188.671}{zpl-Bold-lf-t1}{10.9090}{48.0873}{threshold}
\wordat{217.665}{188.671}{zpl-Bold-lf-t1}{10.9090}{23.2364}{with}
\wordat{243.628}{188.671}{zpl-Bold-lf-t1}{10.9090}{5.4545}{a}
\wordat{251.810}{188.671}{zpl-Bold-lf-t1}{10.9090}{43.0255}{repeated}
\wordat{297.563}{188.671}{zpl-Bold-lf-t1}{10.9090}{29.9128}{prime}
\wordat{79.370}{170.595}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{98.632}{170.595}{NewPXMI}{10.9091}{49} 
\glyphat{107.545}{170.595}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{118.388}{170.595}{NewPXMI}{10.9091}{47} 
\wordat{128.869}{170.595}{zpl-Regular-lf-t1}{10.9090}{14.6546}{list}
\wordat{146.294}{170.595}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{164.665}{170.595}{zpl-Regular-lf-t1}{10.9090}{29.4762}{prime}
\wordat{196.901}{170.595}{zpl-Regular-lf-t1}{10.9090}{32.8144}{factors}
\wordat{232.475}{170.595}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{245.138}{170.595}{NewPXMI}{10.9091}{49} 
\wordat{253.503}{170.595}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{265.988}{170.595}{zpl-Regular-lf-t1}{10.9090}{72.0046}{nondecreasing}
\wordat{340.763}{170.595}{zpl-Regular-lf-t1}{10.9090}{28.8419}{order,}
\wordat{372.387}{170.595}{zpl-Regular-lf-t1}{10.9090}{47.3021}{including}
\wordat{422.460}{170.595}{zpl-Regular-lf-t1}{10.9090}{55.5251}{repetitions.}
\wordat{482.046}{170.595}{zpl-Regular-lf-t1}{10.9090}{21.8985}{Stop}
\wordat{506.715}{170.595}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{79.370}{156.504}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{97.392}{156.504}{zpl-Regular-lf-t1}{10.9090}{18.9273}{first}
\wordat{119.046}{156.504}{zpl-Regular-lf-t1}{10.9090}{31.6800}{partial}
\wordat{153.454}{156.504}{zpl-Regular-lf-t1}{10.9090}{38.4655}{product}
\wordat{194.646}{156.504}{zpl-Regular-lf-t1}{10.9090}{48.1310}{exceeding}
\glyphat{245.723}{156.504}{NewPXMI}{10.9091}{47} 
\wordat{253.436}{156.504}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{260.101}{156.504}{zpl-Regular-lf-t1}{10.9090}{20.8364}{This}
\wordat{283.665}{156.504}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\wordat{311.210}{156.504}{zpl-Regular-lf-t1}{10.9090}{5.4546}{a}
\wordat{319.392}{156.504}{zpl-Regular-lf-t1}{10.9090}{34.0146}{unique}
\wordat{356.134}{156.504}{zpl-Regular-lf-t1}{10.9090}{71.4546}{decomposition}
\glyphat{126.580}{131.454}{NewPXMI}{10.9091}{49} 
\glyphat{135.209}{131.454}{pxmiaX}{10.9091}{61} 
\glyphat{145.976}{131.454}{NewPXMI}{10.9091}{48} 
\glyphat{151.693}{131.454}{NewPXMI}{10.9091}{63} 
\glyphat{158.020}{131.454}{NewPXMI}{10.9091}{50} 
\glyphat{163.333}{131.454}{NewPXMI}{10.9091}{150} 
\glyphat{190.344}{131.454}{NewPXMI}{10.9091}{48} 
\glyphat{198.766}{131.454}{pxsys}{10.9091}{20} 
\glyphat{209.969}{131.454}{NewPXMI}{10.9091}{47} 
\glyphat{220.944}{131.454}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{231.940}{131.454}{NewPXMI}{10.9091}{48} 
\glyphat{237.656}{131.454}{NewPXMI}{10.9091}{63} 
\glyphat{243.984}{131.454}{NewPXMI}{10.9091}{150} 
\glyphat{270.678}{131.454}{NewPXMI}{10.9091}{37} 
\glyphat{277.888}{135.959}{pxsys}{7.9701}{184} 
\glyphat{283.718}{131.454}{pxsys}{10.9091}{185} 
\glyphat{287.929}{131.454}{NewPXMI}{10.9091}{48} 
\glyphat{293.318}{131.454}{pxsys}{10.9091}{186} 
\glyphat{300.125}{131.454}{pxsys}{10.9091}{20} 
\glyphat{311.438}{131.454}{NewPXMI}{10.9091}{63} 
\glyphat{317.765}{131.454}{NewPXMI}{10.9091}{150} 
\glyphat{344.776}{131.454}{NewPXMI}{10.9091}{64} 
\glyphat{353.405}{131.454}{pxsys}{10.9091}{106} 
\glyphat{359.929}{131.454}{NewPXMI}{10.9091}{50} 
\glyphat{365.242}{131.454}{NewPXMI}{10.9091}{150} 
\glyphat{373.162}{131.454}{NewPXMI}{10.9091}{64} 
\wordat{381.485}{131.454}{zpl-Regular-lf-t1}{10.9090}{28.8982}{prime}
\glyphat{416.143}{131.454}{pxmiaX}{10.9091}{61} 
\glyphat{421.838}{131.454}{pxsys}{10.9091}{41} 
\glyphat{439.784}{131.454}{NewPXMI}{10.9091}{64} 
\glyphat{448.413}{131.454}{pxsys}{10.9091}{21} 
\glyphat{459.714}{131.454}{NewPXMI}{10.9091}{63} 
\glyphat{465.889}{131.454}{NewPXMI}{10.9091}{149} 
\wordat{496.096}{131.454}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(8.4)}
\wordat{79.032}{106.404}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{100.021}{106.404}{zpl-Regular-lf-t1}{10.9090}{50.1164}{possibility}
\glyphat{153.192}{106.404}{NewPXMI}{10.9091}{63} 
\glyphat{162.225}{106.404}{pxsys}{10.9091}{106} 
\glyphat{168.857}{106.404}{NewPXMI}{10.9091}{48} 
}
\layer{
\wordat{176.974}{106.404}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{187.501}{106.404}{zpl-Regular-lf-t1}{10.9090}{44.1382}{essential.}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(330.711,645.742){\rule{61.237bp}{0.644bp}}
\put(257.299,574.868){\rule{32.560bp}{0.644bp}}
\put(346.274,574.868){\rule{15.545bp}{0.644bp}}
\put(245.149,352.709){\rule{44.609bp}{0.644bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(395.983,602.558){\hyperlink{sheet50}{\linkarea{\rule{12.901bp}{9.869bp}}}}
\put(252.904,524.181){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.869bp}}}}
\put(323.724,266.012){\hyperlink{sheet19}{\linkarea{\rule{15.902bp}{15.079bp}}}}
\put(81.647,238.539){\hyperlink{sheet19}{\linkarea{\rule{15.628bp}{12.335bp}}}}
\put(298.324,224.448){\hyperlink{sheet19}{\linkarea{\rule{15.629bp}{12.335bp}}}}
}}
\finishsheet
\startsheet{21}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{21}
\wordat{79.370}{751.561}{zpl-Bold-lf-t1}{10.9090}{36.9709}{Lemma}
\wordat{119.068}{751.561}{zpl-Bold-lf-t1}{10.9090}{16.3637}{8.3.}
\wordat{140.341}{751.561}{zpl-Italic-lf-t1}{10.9090}{14.8255}{For}
\wordat{157.894}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{166.381}{751.561}{pxsys}{10.9091}{20} 
\glyphat{177.803}{751.561}{NewPXMI}{10.9091}{48} 
\glyphat{186.214}{751.561}{pxsys}{10.9091}{20} 
\glyphat{197.417}{751.561}{NewPXMI}{10.9091}{47} 
\wordat{207.857}{751.561}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\wordat{226.948}{751.561}{zpl-Italic-lf-t1}{10.9090}{4.8436}{a}
\wordat{234.519}{751.561}{zpl-Italic-lf-t1}{10.9090}{17.1818}{root}
\wordat{254.428}{751.561}{zpl-Italic-lf-t1}{10.9090}{20.8036}{class}
\glyphat{278.177}{751.561}{NewPXMI}{10.9091}{65} 
\wordat{286.108}{751.561}{zpl-Regular-lf-t1}{10.9090}{22.2545}{mod}
\glyphat{311.832}{751.561}{NewPXMI}{10.9091}{48} 
\wordat{317.217}{755.521}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{324.427}{751.561}{zpl-Italic-lf-t1}{10.9090}{7.8763}{of}
\glyphat{335.249}{751.561}{NewPXMI}{10.9091}{27} 
\wordat{341.751}{751.561}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{211.142}{735.885}{txexs}{11.4873}{213} 
\glyphat{226.339}{732.808}{pxsys}{7.9701}{48} 
\wordat{205.016}{710.773}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{209.001}{710.773}{pxsys}{7.9701}{20} 
\glyphat{214.971}{710.773}{NewPXMI}{7.9701}{61} 
\glyphat{219.801}{710.773}{pxsys}{7.9701}{20} 
\glyphat{225.770}{710.773}{NewPXMI}{7.9701}{29} 
\glyphat{203.853}{701.801}{NewPXMI}{7.9701}{61} 
\glyphat{208.683}{701.801}{pxsys}{7.9701}{17} 
\glyphat{214.174}{701.801}{NewPXMI}{7.9701}{65} 
\glyphat{220.479}{701.801}{pxsys}{7.9701}{185} 
\glyphat{223.555}{701.801}{NewPXMI}{7.9701}{48} 
\wordat{227.493}{704.694}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{231.030}{701.801}{pxsys}{7.9701}{186} 
\glyphat{248.563}{735.885}{txexs}{11.4873}{213} 
\glyphat{240.231}{709.297}{NewPXMI}{7.9701}{63} 
\wordat{244.615}{712.190}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{248.319}{709.297}{NewPXMI_gnu}{7.9701}{55} 
\glyphat{253.986}{709.297}{NewPXMI}{7.9701}{29} 
\glyphat{260.681}{709.297}{pxsys}{7.9701}{157} 
\glyphat{264.857}{709.297}{NewPXMI}{7.9701}{48} 
\wordat{268.794}{712.190}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{238.333}{698.580}{pxsys}{7.9701}{185} 
\glyphat{241.409}{698.580}{NewPXMI}{7.9701}{48} 
\glyphat{245.586}{698.580}{NewPXMI}{7.9701}{63} 
\glyphat{249.969}{698.580}{pxsys}{7.9701}{186} 
\wordat{252.727}{701.473}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{256.264}{698.580}{pxsys}{7.9701}{106} 
\glyphat{258.735}{698.580}{NewPXMI}{7.9701}{27} 
\glyphat{263.485}{698.580}{pxsys}{7.9701}{185} 
\glyphat{266.402}{698.580}{NewPXMI}{7.9701}{61} 
\glyphat{271.232}{698.580}{pxsys}{7.9701}{186} 
\wordat{275.808}{724.125}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{293.153}{724.125}{NewPXMI}{10.9091}{63} 
\glyphat{302.175}{724.125}{pxsys}{10.9091}{28} 
\glyphat{313.041}{722.488}{NewPXMI}{7.9701}{27} 
\glyphat{321.319}{724.125}{pxsys}{10.9091}{185} 
\glyphat{325.312}{724.125}{NewPXMI}{10.9091}{47} 
\glyphat{333.024}{724.125}{pxsys}{10.9091}{157} 
\glyphat{338.741}{724.125}{NewPXMI}{10.9091}{48} 
\glyphat{344.130}{724.125}{pxsys}{10.9091}{186} 
\wordat{349.726}{724.125}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{364.923}{724.125}{pxsys}{10.9091}{185} 
\wordat{368.697}{724.125}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{374.370}{724.125}{NewPXMI}{10.9091}{29} 
\glyphat{383.534}{724.125}{pxsys}{10.9091}{186} 
\glyphat{387.483}{724.125}{NewPXMI}{10.9091}{149} 
\wordat{496.094}{724.125}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(8.5)}
\wordat{79.370}{664.838}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.625}{664.838}{zpl-Regular-lf-t1}{10.9090}{22.9222}{Take}
\wordat{136.357}{664.838}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{144.288}{664.838}{pxsys}{10.9091}{0} 
\glyphat{154.488}{664.838}{NewPXMI}{10.9091}{48} 
\wordat{159.879}{668.798}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{167.512}{664.838}{pxsys}{10.9091}{20} 
\glyphat{178.836}{664.838}{NewPXMI}{10.9091}{65} 
\glyphat{186.876}{664.838}{pxsys}{10.9091}{20} 
\wordat{197.981}{664.838}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{206.250}{664.838}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{227.904}{664.838}{zpl-Regular-lf-t1}{10.9090}{25.8709}{write}
\glyphat{256.804}{664.838}{NewPXMI}{10.9091}{61} 
\glyphat{266.568}{664.838}{pxmiaX}{10.9091}{61} 
\glyphat{277.226}{664.838}{NewPXMI}{10.9091}{65} 
\glyphat{284.600}{664.838}{pxsys}{10.9091}{184} 
\glyphat{294.811}{664.838}{NewPXMI}{10.9091}{48} 
\wordat{300.196}{668.798}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{304.788}{664.838}{NewPXMI}{10.9091}{67} 
\wordat{309.075}{664.838}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{316.052}{664.838}{zpl-Regular-lf-t1}{10.9090}{24.3576}{With}
\glyphat{343.008}{664.838}{NewPXMI}{10.9091}{43} 
\glyphat{354.932}{664.838}{pxmiaX}{10.9091}{61} 
\glyphat{365.590}{664.838}{NewPXMI}{10.9091}{29} 
\glyphat{374.753}{664.838}{pxsys}{10.9091}{157} 
\glyphat{380.470}{664.838}{NewPXMI}{10.9091}{48} 
}
\layer{
\wordat{385.863}{668.798}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{393.496}{664.838}{pxsys}{10.9091}{21} 
\wordat{404.601}{664.838}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{410.053}{664.838}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{415.672}{664.838}{zpl-Regular-lf-t1}{10.9090}{14.1650}{we}
\wordat{432.653}{664.838}{zpl-Regular-lf-t1}{10.9090}{22.8443}{have}
\wordat{458.307}{664.838}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{466.914}{664.838}{pxsys}{10.9091}{20} 
\glyphat{478.118}{664.838}{NewPXMI}{10.9091}{67} 
\glyphat{485.558}{664.838}{pxsys}{10.9091}{20} 
\glyphat{496.663}{664.838}{pxsys}{10.9091}{100} 
\glyphat{501.354}{664.838}{NewPXMI}{10.9091}{43} 
\glyphat{510.125}{664.838}{pxsys}{10.9091}{101} 
\wordat{515.033}{664.838}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{79.032}{650.747}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{100.021}{650.747}{zpl-Regular-lf-t1}{10.9090}{55.2218}{polynomial}
\glyphat{247.331}{636.656}{NewPXMI}{10.9091}{28} 
\glyphat{255.535}{636.656}{pxsys}{10.9091}{185} 
\glyphat{259.091}{636.656}{NewPXMI}{10.9091}{41} 
\glyphat{266.455}{636.656}{pxsys}{10.9091}{186} 
\glyphat{273.262}{636.656}{pxmiaX}{10.9091}{61} 
\glyphat{283.811}{636.656}{NewPXMI}{10.9091}{27} 
\glyphat{290.313}{636.656}{pxsys}{10.9091}{185} 
\glyphat{294.306}{636.656}{NewPXMI}{10.9091}{65} 
\glyphat{301.626}{636.656}{pxsys}{10.9091}{184} 
\glyphat{311.782}{636.656}{NewPXMI}{10.9091}{48} 
\wordat{317.171}{641.161}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{321.436}{636.656}{NewPXMI}{10.9091}{41} 
\glyphat{328.800}{636.656}{pxsys}{10.9091}{186} 
\glyphat{332.574}{636.656}{pxsys}{10.9091}{157} 
\glyphat{338.291}{636.656}{NewPXMI}{10.9091}{48} 
\wordat{343.679}{641.161}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{79.370}{616.089}{zpl-Regular-lf-t1}{10.9090}{16.2977}{has}
\wordat{98.395}{616.089}{zpl-Regular-lf-t1}{10.9090}{33.4178}{integer}
\wordat{134.540}{616.089}{zpl-Regular-lf-t1}{10.9090}{53.1568}{coefficients}
\wordat{190.434}{616.089}{zpl-Regular-lf-t1}{10.9090}{24.0245}{since}
\glyphat{217.620}{616.089}{NewPXMI}{10.9091}{48} 
\wordat{223.009}{620.049}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{230.526}{616.089}{pxsys}{10.9091}{106} 
\glyphat{236.941}{616.089}{NewPXMI}{10.9091}{27} 
\glyphat{243.442}{616.089}{pxsys}{10.9091}{185} 
\glyphat{247.435}{616.089}{NewPXMI}{10.9091}{65} 
\glyphat{252.333}{616.089}{pxsys}{10.9091}{186} 
\wordat{256.109}{616.089}{zpl-Regular-lf-t1}{10.9090}{2.7054}{.}
\wordat{262.764}{616.089}{zpl-Regular-lf-t1}{10.9090}{7.1749}{It}
\wordat{272.666}{616.089}{zpl-Regular-lf-t1}{10.9090}{7.7376}{is}
\wordat{283.131}{616.089}{zpl-Regular-lf-t1}{10.9090}{45.5274}{separable}
\wordat{331.386}{616.089}{zpl-Regular-lf-t1}{10.9090}{9.5124}{of}
\wordat{343.625}{616.089}{zpl-Regular-lf-t1}{10.9090}{32.6278}{degree}
\glyphat{379.306}{616.089}{NewPXMI}{10.9091}{51} 
\wordat{387.817}{616.089}{zpl-Regular-lf-t1}{10.9090}{18.3214}{and}
\wordat{408.865}{616.089}{zpl-Regular-lf-t1}{10.9090}{30.4743}{height}
\glyphat{442.290}{616.089}{NewPXMI}{10.9091}{36} 
\glyphat{451.264}{614.452}{NewPXMI}{7.9701}{27} 
\glyphat{456.513}{616.089}{pxsys}{10.9091}{185} 
\glyphat{460.506}{616.089}{NewPXMI}{10.9091}{29} 
\glyphat{469.908}{620.049}{NewPXMI}{7.9701}{51} 
\glyphat{474.630}{616.089}{pxsys}{10.9091}{186} 
\wordat{478.405}{616.089}{zpl-Regular-lf-t1}{10.9090}{2.7054}{.}
\wordat{485.060}{616.089}{zpl-Regular-lf-t1}{10.9090}{15.3237}{Let}
\glyphat{503.328}{616.089}{NewPXMI}{10.9091}{28} 
\wordat{511.422}{614.452}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\wordat{79.370}{601.998}{zpl-Regular-lf-t1}{10.9090}{11.2582}{be}
\wordat{93.355}{601.998}{zpl-Regular-lf-t1}{10.9090}{11.3564}{its}
\wordat{107.439}{601.998}{zpl-Regular-lf-t1}{10.9090}{44.5309}{primitive}
\wordat{154.697}{601.998}{zpl-Regular-lf-t1}{10.9090}{22.6037}{part.}
\wordat{92.387}{587.907}{zpl-Regular-lf-t1}{10.9090}{7.4553}{If}
\glyphat{103.667}{587.907}{NewPXMI}{10.9091}{63} 
\glyphat{113.769}{587.907}{pxmiaX}{10.9091}{56} 
\glyphat{123.914}{587.907}{pxmiaX}{10.9091}{6} 
\glyphat{131.387}{587.907}{pxsys}{10.9091}{185} 
\glyphat{135.380}{587.907}{NewPXMI}{10.9091}{27} 
\glyphat{141.882}{587.907}{pxsys}{10.9091}{186} 
\wordat{149.150}{587.907}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{171.813}{587.907}{NewPXMI}{10.9091}{63} 
\put(181.908,587.907){\scalebox{0.9998}{$\nmid$}}
\glyphat{191.225}{587.907}{NewPXMI}{10.9091}{48} 
\wordat{196.617}{587.907}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{203.093}{587.907}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{222.187}{587.907}{zpl-Regular-lf-t1}{10.9090}{27.3509}{affine}
\wordat{253.032}{587.907}{zpl-Regular-lf-t1}{10.9090}{22.0765}{map}
\wordat{278.603}{587.907}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{290.064}{587.907}{zpl-Regular-lf-t1}{10.9090}{46.4897}{invertible}
\wordat{340.048}{587.907}{zpl-Regular-lf-t1}{10.9090}{38.7229}{modulo}
\glyphat{382.600}{587.907}{NewPXMI}{10.9091}{63} 
\wordat{388.600}{587.907}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{395.076}{587.907}{zpl-Regular-lf-t1}{10.9090}{10.7935}{so}
\glyphat{409.690}{587.907}{NewPXMI}{10.9091}{63} 
\wordat{419.188}{587.907}{zpl-Regular-lf-t1}{10.9090}{22.9222}{does}
\wordat{445.604}{587.907}{zpl-Regular-lf-t1}{10.9090}{16.0233}{not}
\wordat{465.121}{587.907}{zpl-Regular-lf-t1}{10.9090}{31.6905}{divide}
\wordat{500.306}{587.907}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{79.370}{573.816}{zpl-Regular-lf-t1}{10.9090}{35.1197}{content}
\wordat{117.194}{573.816}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\glyphat{129.524}{573.816}{NewPXMI}{10.9091}{28} 
\wordat{137.727}{573.816}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{144.334}{573.816}{zpl-Regular-lf-t1}{10.9090}{7.1629}{If}
\glyphat{154.532}{573.816}{NewPXMI}{10.9091}{63} 
\glyphat{163.565}{573.816}{pxmiaX}{10.9091}{56} 
\glyphat{172.641}{573.816}{pxmiaX}{10.9091}{6} 
}
\layer{
\glyphat{180.114}{573.816}{pxsys}{10.9091}{185} 
\glyphat{184.107}{573.816}{NewPXMI}{10.9091}{27} 
\glyphat{190.608}{573.816}{pxsys}{10.9091}{186} 
\wordat{197.087}{573.816}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{218.223}{573.816}{NewPXMI}{10.9091}{63} 
\glyphat{227.256}{573.816}{pxsys}{10.9091}{106} 
\glyphat{233.888}{573.816}{NewPXMI}{10.9091}{48} 
\wordat{239.273}{573.816}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{244.661}{573.816}{zpl-Regular-lf-t1}{10.9090}{21.2108}{then}
\glyphat{268.800}{573.816}{NewPXMI}{10.9091}{65} 
\wordat{276.407}{573.816}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{286.756}{573.816}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{294.817}{573.816}{zpl-Regular-lf-t1}{10.9090}{31.5168}{simple}
\wordat{329.049}{573.816}{zpl-Regular-lf-t1}{10.9090}{19.2223}{root}
\wordat{350.976}{573.816}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\glyphat{363.301}{573.816}{NewPXMI}{10.9091}{27} 
\wordat{372.512}{573.816}{zpl-Regular-lf-t1}{10.9090}{37.2044}{modulo}
\glyphat{412.753}{573.816}{NewPXMI}{10.9091}{63} 
\wordat{418.753}{573.816}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{425.360}{573.816}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{445.961}{573.816}{zpl-Regular-lf-t1}{10.9090}{47.9808}{coefficient}
\wordat{496.658}{573.816}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\glyphat{508.542}{573.816}{NewPXMI}{10.9091}{41} 
\wordat{79.370}{559.724}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\glyphat{91.370}{559.724}{NewPXMI}{10.9091}{28} 
\wordat{102.022}{559.724}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{112.114}{559.724}{zpl-Regular-lf-t1}{10.9090}{33.0029}{exactly}
\glyphat{147.779}{559.724}{NewPXMI}{10.9091}{27} 
\glyphat{154.281}{563.684}{pxsys}{7.9701}{48} 
\glyphat{157.290}{559.724}{pxsys}{10.9091}{185} 
\glyphat{161.283}{559.724}{NewPXMI}{10.9091}{65} 
\glyphat{166.181}{559.724}{pxsys}{10.9091}{186} 
\wordat{169.955}{559.724}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{175.129}{559.724}{zpl-Regular-lf-t1}{10.9090}{25.8079}{again}
\wordat{203.386}{559.724}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{211.179}{559.724}{zpl-Regular-lf-t1}{10.9090}{19.2650}{unit}
\wordat{232.892}{559.724}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\glyphat{244.500}{559.724}{NewPXMI}{10.9091}{63} 
\wordat{250.500}{559.724}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{257.021}{559.724}{zpl-Regular-lf-t1}{10.9090}{23.7552}{Thus}
\wordat{283.225}{559.724}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{295.006}{559.724}{zpl-Regular-lf-t1}{10.9090}{27.4435}{either}
\wordat{324.898}{559.724}{zpl-Regular-lf-t1}{10.9090}{19.7461}{case}
\glyphat{347.094}{559.724}{pxsys}{10.9091}{185} 
\glyphat{351.305}{559.724}{NewPXMI}{10.9091}{48} 
\glyphat{357.021}{559.724}{NewPXMI}{10.9091}{63} 
\glyphat{363.021}{559.724}{pxsys}{10.9091}{186} 
\wordat{366.796}{563.684}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{374.309}{559.724}{pxsys}{10.9091}{106} 
\glyphat{380.724}{559.724}{NewPXMI}{10.9091}{27} 
\glyphat{387.225}{559.724}{pxsys}{10.9091}{185} 
\glyphat{391.218}{559.724}{NewPXMI}{10.9091}{61} 
\glyphat{397.829}{559.724}{pxsys}{10.9091}{186} 
\wordat{404.050}{559.724}{zpl-Regular-lf-t1}{10.9090}{34.6386}{implies}
\glyphat{441.460}{559.724}{NewPXMI}{10.9091}{63} 
\wordat{447.460}{563.684}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{454.973}{559.724}{pxsys}{10.9091}{106} 
\glyphat{461.388}{559.724}{NewPXMI}{10.9091}{28} 
\wordat{469.480}{558.088}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{473.963}{559.724}{pxsys}{10.9091}{185} 
\glyphat{477.847}{559.724}{NewPXMI}{10.9091}{67} 
\glyphat{482.134}{559.724}{pxsys}{10.9091}{186} 
\wordat{485.908}{559.724}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{492.429}{559.724}{zpl-Regular-lf-t1}{10.9090}{23.4773}{Even}
\wordat{79.370}{545.633}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{91.844}{545.633}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{110.193}{545.633}{zpl-Regular-lf-t1}{10.9090}{34.3388}{second}
\wordat{147.291}{545.633}{zpl-Regular-lf-t1}{10.9090}{23.3339}{case,}
\wordat{173.384}{545.633}{zpl-Regular-lf-t1}{10.9090}{27.5623}{when}
\glyphat{204.029}{545.633}{NewPXMI}{10.9091}{63} 
\wordat{212.785}{545.633}{zpl-Regular-lf-t1}{10.9090}{16.9802}{can}
\wordat{232.525}{545.633}{zpl-Regular-lf-t1}{10.9090}{31.6905}{divide}
\wordat{266.964}{545.633}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{285.324}{545.633}{zpl-Regular-lf-t1}{10.9090}{36.8313}{leading}
\wordat{324.903}{545.633}{zpl-Regular-lf-t1}{10.9090}{49.9392}{coefficient}
\wordat{377.602}{545.633}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{390.357}{545.633}{NewPXMI}{10.9091}{28} 
\wordat{398.452}{543.997}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\wordat{402.935}{545.633}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{408.476}{545.633}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{426.836}{545.633}{zpl-Regular-lf-t1}{10.9090}{45.2212}{all-prime}
\wordat{474.806}{545.633}{zpl-Regular-lf-t1}{10.9090}{41.1041}{estimate}
\wordat{79.010}{531.542}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{82.643}{531.542}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.3}
\wordat{96.279}{531.542}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{102.639}{531.542}{zpl-Regular-lf-t1}{10.9090}{37.4946}{applies.}
\wordat{92.048}{517.451}{zpl-Regular-lf-t1}{10.9090}{22.9222}{Take}
\glyphat{118.352}{517.451}{NewPXMI}{10.9091}{31} 
\glyphat{126.185}{517.451}{pxmiaX}{10.9091}{61} 
\wordat{136.963}{517.451}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{157.679}{517.451}{pxsys}{10.9091}{185} 
\wordat{161.454}{517.451}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{167.236}{517.451}{NewPXMI}{10.9091}{150} 
\glyphat{172.003}{517.451}{pxsys}{10.9091}{100} 
\glyphat{176.694}{517.451}{NewPXMI}{10.9091}{43} 
\glyphat{185.465}{517.451}{pxsys}{10.9091}{101} 
\glyphat{190.374}{517.451}{pxsys}{10.9091}{186} 
\glyphat{197.639}{517.451}{pxsys}{10.9091}{20} 
\wordat{209.072}{517.451}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{214.308}{517.451}{NewPXMI}{10.9091}{43} 
}
\layer{
\wordat{223.082}{517.451}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{230.793}{517.451}{zpl-Regular-lf-t1}{10.9090}{25.8264}{Since}
\glyphat{259.999}{517.451}{NewPXMI}{10.9091}{63} 
\wordat{265.999}{521.411}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{274.199}{517.451}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{285.010}{517.451}{NewPXMI}{10.9091}{43} 
\wordat{296.833}{517.451}{zpl-Regular-lf-t1}{10.9090}{36.0524}{implies}
\glyphat{336.273}{517.451}{NewPXMI}{10.9091}{63} 
\wordat{342.273}{521.411}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{350.244}{517.451}{pxsys}{10.9091}{21} 
\glyphat{362.015}{517.451}{NewPXMI}{10.9091}{31} 
\wordat{366.353}{517.451}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{372.273}{517.451}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{375.906}{517.451}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.3}
\wordat{389.542}{517.451}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{396.231}{517.451}{zpl-Regular-lf-t1}{10.9090}{36.9314}{bounds}
\wordat{436.222}{517.451}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{454.872}{517.451}{zpl-Regular-lf-t1}{10.9090}{61.0332}{contribution}
\wordat{79.370}{503.360}{zpl-Regular-lf-t1}{10.9090}{17.4921}{just}
\wordat{99.633}{503.360}{zpl-Regular-lf-t1}{10.9090}{54.1008}{considered}
\wordat{156.504}{503.360}{zpl-Regular-lf-t1}{10.9090}{12.0063}{by}
\glyphat{171.499}{503.360}{NewPXMI}{10.9091}{36} 
\glyphat{180.473}{501.724}{NewPXMI}{7.9701}{27} 
\glyphat{185.721}{503.360}{pxsys}{10.9091}{185} 
\glyphat{189.496}{512.962}{pxsys}{10.9091}{112} 
\glyphat{197.350}{503.360}{NewPXMI}{10.9091}{43} 
\wordat{207.943}{503.360}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{223.139}{503.360}{pxsys}{10.9091}{185} 
\wordat{226.914}{503.360}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{232.586}{503.360}{NewPXMI}{10.9091}{29} 
\glyphat{241.750}{503.360}{pxsys}{10.9091}{186} 
\glyphat{245.525}{503.360}{pxsys}{10.9091}{186} 
\wordat{249.296}{503.360}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{256.139}{503.360}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{275.289}{503.360}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\glyphat{300.693}{503.360}{NewPXMI}{10.9091}{63} 
\glyphat{309.780}{503.360}{pxsys}{10.9091}{50} 
\glyphat{319.348}{503.360}{pxmiaX}{10.9091}{6} 
\glyphat{326.820}{503.360}{pxsys}{10.9091}{185} 
\glyphat{330.813}{503.360}{NewPXMI}{10.9091}{27} 
\glyphat{337.315}{503.360}{pxsys}{10.9091}{186} 
\wordat{343.853}{503.360}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{356.338}{503.360}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{374.698}{503.360}{zpl-Regular-lf-t1}{10.9090}{25.9154}{inner}
\wordat{403.384}{503.360}{zpl-Regular-lf-t1}{10.9090}{21.2531}{sum}
\wordat{427.408}{503.360}{zpl-Regular-lf-t1}{10.9090}{14.1650}{we}
\wordat{444.343}{503.360}{zpl-Regular-lf-t1}{10.9090}{22.8332}{have}
\glyphat{470.276}{503.360}{NewPXMI}{10.9091}{31} 
\glyphat{477.705}{503.360}{pxsys}{10.9091}{20} 
\glyphat{489.072}{503.360}{NewPXMI}{10.9091}{63} 
\wordat{495.070}{507.320}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{499.553}{503.360}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{505.117}{503.360}{zpl-Regular-lf-t1}{10.9090}{10.7934}{so}
\wordat{79.370}{489.269}{zpl-Regular-lf-t1}{10.9090}{11.3564}{its}
\wordat{93.454}{489.269}{zpl-Regular-lf-t1}{10.9090}{59.8364}{contribution}
\wordat{156.017}{489.269}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{166.545}{489.269}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{178.283}{489.269}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\glyphat{204.945}{489.269}{NewPXMI}{10.9091}{63} 
\wordat{210.944}{493.229}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{217.246}{489.269}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{234.591}{489.269}{NewPXMI}{10.9091}{63} 
\wordat{240.591}{489.269}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{247.257}{489.269}{zpl-Regular-lf-t1}{10.9090}{20.8364}{This}
\wordat{270.821}{489.269}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{281.348}{489.269}{zpl-Regular-lf-t1}{10.9090}{50.3564}{summable}
\wordat{334.432}{489.269}{zpl-Regular-lf-t1}{10.9090}{20.9454}{over}
\wordat{358.104}{489.269}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{376.126}{489.269}{zpl-Regular-lf-t1}{10.9090}{23.8473}{fixed}
\wordat{402.701}{489.269}{zpl-Regular-lf-t1}{10.9090}{54.6546}{exceptional}
\wordat{460.082}{489.269}{zpl-Regular-lf-t1}{10.9090}{16.1346}{set.}
\put(508.600,489.269){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{464.219}{zpl-Bold-lf-t1}{10.9090}{16.3636}{8.3.}
\wordat{101.188}{464.219}{zpl-Bold-lf-t1}{10.9090}{49.0910}{Summing}
\wordat{153.006}{464.219}{zpl-Bold-lf-t1}{10.9090}{21.3927}{over}
\wordat{177.126}{464.219}{zpl-Bold-lf-t1}{10.9090}{15.9709}{the}
\wordat{195.825}{464.219}{zpl-Bold-lf-t1}{10.9090}{41.2037}{crossing}
\wordat{239.756}{464.219}{zpl-Bold-lf-t1}{10.9090}{29.9128}{prime}
\wordat{79.370}{446.143}{zpl-Italic-lf-t1}{10.9090}{23.4109}{Proof}
\wordat{105.508}{446.143}{zpl-Italic-lf-t1}{10.9090}{7.8764}{of}
\wordat{117.585}{446.143}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{121.217}{446.143}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.6}
\wordat{134.854}{446.143}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{138.486}{446.143}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{146.668}{446.143}{zpl-Regular-lf-t1}{10.9090}{36.0624}{Choose}
\glyphat{185.674}{446.143}{NewPXMI}{10.9091}{25} 
\wordat{194.161}{444.507}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{201.675}{446.143}{pxmiaX}{10.9091}{61} 
\glyphat{212.224}{446.143}{NewPXMI}{10.9091}{25} 
\wordat{220.708}{444.507}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{225.192}{446.143}{pxsys}{10.9091}{185} 
\glyphat{229.185}{446.143}{NewPXMI}{10.9091}{27} 
\glyphat{235.687}{446.143}{pxsys}{10.9091}{186} 
\wordat{242.186}{446.143}{zpl-Regular-lf-t1}{10.9090}{10.6453}{so}
\wordat{255.553}{446.143}{zpl-Regular-lf-t1}{10.9090}{19.1945}{that}
\glyphat{277.475}{446.143}{pxsys}{10.9091}{106} 
\glyphat{280.857}{446.143}{NewPXMI}{10.9091}{27} 
\glyphat{287.359}{446.143}{pxsys}{10.9091}{185} 
\glyphat{291.351}{446.143}{NewPXMI}{10.9091}{61} 
\glyphat{297.962}{446.143}{pxsys}{10.9091}{186} 
}
\layer{
\glyphat{301.737}{446.143}{pxsys}{10.9091}{106} 
\glyphat{307.933}{446.143}{pxsys}{10.9091}{20} 
\glyphat{319.137}{446.143}{NewPXMI}{10.9091}{29} 
\glyphat{328.455}{450.103}{NewPXMI}{7.9701}{25} 
\wordat{334.656}{448.883}{zpl-Regular-lf-t1}{6.0800}{3.0386}{0}
\wordat{341.416}{446.143}{zpl-Regular-lf-t1}{10.9090}{12.3793}{on}
\wordat{356.517}{446.143}{zpl-Regular-lf-t1}{10.9090}{15.3863}{the}
\wordat{374.636}{446.143}{zpl-Regular-lf-t1}{10.9090}{37.4013}{sample.}
\wordat{415.966}{446.143}{zpl-Regular-lf-t1}{10.9090}{16.1655}{For}
\wordat{434.853}{446.143}{zpl-Regular-lf-t1}{10.9090}{23.9904}{fixed}
\glyphat{461.788}{446.143}{NewPXMI}{10.9091}{61} 
\glyphat{468.726}{446.143}{NewPXMI}{10.9091}{150} 
\glyphat{473.930}{446.143}{NewPXMI}{10.9091}{48} 
\glyphat{479.646}{446.143}{NewPXMI}{10.9091}{150} 
\glyphat{484.730}{446.143}{NewPXMI}{10.9091}{63} 
\wordat{493.459}{446.143}{zpl-Regular-lf-t1}{10.9090}{10.1405}{as}
\wordat{506.321}{446.143}{zpl-Regular-lf-t1}{10.9090}{9.5808}{in}
\wordat{79.010}{432.052}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{82.643}{432.052}{zpl-Regular-lf-t1}{10.9090}{13.6364}{8.4}
\wordat{96.279}{432.052}{zpl-Regular-lf-t1}{10.9090}{6.3600}{),}
\wordat{105.366}{432.052}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{123.388}{432.052}{zpl-Regular-lf-t1}{10.9090}{21.4255}{total}
\wordat{147.541}{432.052}{zpl-Regular-lf-t1}{10.9090}{33.0327}{weight}
\wordat{183.301}{432.052}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{195.617}{432.052}{zpl-Regular-lf-t1}{10.9090}{11.8036}{all}
\wordat{210.148}{432.052}{zpl-Regular-lf-t1}{10.9090}{39.3709}{possible}
\wordat{252.247}{432.052}{zpl-Regular-lf-t1}{10.9090}{49.7346}{remaining}
\wordat{304.708}{432.052}{zpl-Regular-lf-t1}{10.9090}{32.1600}{factors}
\glyphat{339.923}{432.052}{NewPXMI}{10.9091}{50} 
\wordat{347.636}{432.052}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{358.163}{432.052}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{369.901}{432.052}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\glyphat{150.726}{417.020}{txexs}{11.4873}{213} 
\glyphat{156.622}{392.519}{NewPXMI}{7.9701}{50} 
\glyphat{167.849}{405.260}{NewPXMI}{10.9091}{68} 
\glyphat{174.699}{409.766}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{180.645}{409.766}{pxsys}{7.9701}{185} 
\glyphat{183.721}{409.766}{NewPXMI}{7.9701}{48} 
\glyphat{187.898}{409.766}{NewPXMI}{7.9701}{63} 
\glyphat{192.520}{409.766}{NewPXMI}{7.9701}{50} 
\glyphat{196.162}{409.766}{pxsys}{7.9701}{186} 
\glyphat{202.449}{405.260}{pxsys}{10.9091}{20} 
\glyphat{213.544}{405.260}{NewPXMI}{10.9091}{68} 
\glyphat{220.391}{409.766}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{226.337}{409.766}{pxsys}{7.9701}{185} 
\glyphat{229.413}{409.766}{NewPXMI}{7.9701}{48} 
\glyphat{233.350}{409.766}{pxsys}{7.9701}{186} 
\glyphat{236.108}{409.766}{pxsys}{7.9701}{184} 
\wordat{241.440}{409.766}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{264.061}{417.020}{txexs}{11.4873}{214} 
\glyphat{261.097}{391.455}{NewPXMI}{7.9701}{64} 
\glyphat{265.186}{391.455}{pxsys}{7.9701}{106} 
\glyphat{267.656}{391.455}{NewPXMI}{7.9701}{27} 
\glyphat{272.407}{391.455}{pxsys}{7.9701}{185} 
\glyphat{275.324}{391.455}{NewPXMI}{7.9701}{61} 
\glyphat{280.154}{391.455}{pxsys}{7.9701}{186} 
\glyphat{248.060}{382.329}{NewPXMI}{7.9701}{64} 
\glyphat{252.149}{382.329}{pxsys}{7.9701}{21} 
\glyphat{258.198}{382.329}{NewPXMI}{7.9701}{63} 
\glyphat{262.821}{382.329}{NewPXMI}{7.9701}{150} 
\glyphat{268.017}{382.329}{NewPXMI}{7.9701}{64} 
\wordat{274.832}{382.329}{zpl-Regular-lf-t1}{7.9700}{21.1128}{prime}
\glyphat{295.947}{405.260}{pxsys}{10.9091}{185} 
\wordat{299.722}{405.260}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{307.598}{405.260}{pxsys}{10.9091}{184} 
\glyphat{317.427}{405.260}{NewPXMI}{10.9091}{68} 
\glyphat{324.038}{405.260}{pxsys}{10.9091}{98} 
\glyphat{329.383}{405.260}{NewPXMI}{10.9091}{69} 
\glyphat{335.489}{403.624}{NewPXMI}{7.9701}{64} 
\glyphat{340.076}{405.260}{pxsys}{10.9091}{185} 
\glyphat{344.069}{405.260}{NewPXMI}{10.9091}{27} 
\glyphat{350.571}{405.260}{pxsys}{10.9091}{185} 
\glyphat{354.563}{405.260}{NewPXMI}{10.9091}{61} 
\glyphat{361.174}{405.260}{pxsys}{10.9091}{186} 
\glyphat{364.949}{405.260}{pxsys}{10.9091}{186} 
\glyphat{368.723}{405.260}{pxsys}{10.9091}{157} 
\wordat{374.003}{405.260}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{379.458}{405.260}{pxsys}{10.9091}{99} 
\glyphat{384.367}{405.260}{pxsys}{10.9091}{186} 
\glyphat{202.449}{357.097}{pxsys}{10.9091}{20} 
\glyphat{213.544}{357.097}{NewPXMI}{10.9091}{68} 
\glyphat{220.391}{361.603}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{226.337}{361.603}{pxsys}{7.9701}{185} 
\glyphat{229.413}{361.603}{NewPXMI}{7.9701}{48} 
\glyphat{233.350}{361.603}{pxsys}{7.9701}{186} 
\glyphat{236.108}{361.603}{pxsys}{7.9701}{184} 
\wordat{241.440}{361.603}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{247.741}{357.097}{zpl-Regular-lf-t1}{10.9090}{17.4109}{exp}
\glyphat{266.071}{373.311}{txexs}{11.4873}{18} 
\glyphat{271.955}{365.383}{NewPXMI}{10.9091}{24} 
\wordat{279.449}{363.747}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\wordat{285.751}{365.383}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{302.987}{365.383}{NewPXMI}{10.9091}{29} 
\wordat{280.271}{349.614}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{297.616}{349.614}{NewPXMI}{10.9091}{63} 
\glyphat{313.572}{373.311}{txexs}{11.4873}{19} 
\glyphat{320.877}{357.097}{NewPXMI}{10.9091}{150} 
\glyphat{347.681}{357.097}{NewPXMI}{10.9091}{24} 
\wordat{355.171}{355.461}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{362.685}{357.097}{pxmiaX}{10.9091}{61} 
}
\layer{
\wordat{374.209}{361.396}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{374.209}{353.334}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{379.608}{357.098}{NewPXMI}{10.9091}{25} 
\wordat{388.095}{355.461}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\wordat{394.396}{357.098}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{409.592}{357.098}{pxsys}{10.9091}{185} 
\wordat{413.367}{357.098}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{421.243}{357.098}{pxsys}{10.9091}{184} 
\glyphat{431.072}{357.098}{NewPXMI}{10.9091}{68} 
\glyphat{437.683}{357.098}{pxsys}{10.9091}{186} 
\glyphat{441.632}{357.098}{NewPXMI}{10.9091}{149} 
\wordat{496.091}{357.098}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(8.6)}
\wordat{79.370}{324.643}{zpl-Regular-lf-t1}{10.9090}{34.4835}{Indeed}
\wordat{116.756}{324.643}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{124.731}{324.643}{pxsys}{10.9091}{184} 
\glyphat{134.658}{324.643}{NewPXMI}{10.9091}{68} 
\glyphat{142.032}{324.643}{NewPXMI}{10.9091}{57} 
\glyphat{148.883}{324.643}{pxsys}{10.9091}{20} 
\glyphat{160.109}{324.643}{pxsys}{10.9091}{185} 
\wordat{163.883}{324.643}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{171.858}{324.643}{pxsys}{10.9091}{184} 
\glyphat{181.785}{324.643}{NewPXMI}{10.9091}{68} 
\glyphat{188.396}{324.643}{pxsys}{10.9091}{186} 
\glyphat{192.734}{328.603}{NewPXMI}{7.9701}{57} 
\wordat{198.748}{324.643}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{220.491}{324.643}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{238.984}{324.643}{zpl-Regular-lf-t1}{10.9090}{21.2531}{sum}
\wordat{263.142}{324.643}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{275.827}{324.643}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{294.320}{324.643}{zpl-Regular-lf-t1}{10.9090}{51.1743}{valuations}
\wordat{348.399}{324.643}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{365.748}{324.643}{NewPXMI}{10.9091}{64} 
\glyphat{374.617}{324.643}{pxsys}{10.9091}{21} 
\glyphat{386.170}{324.643}{NewPXMI}{10.9091}{63} 
\wordat{395.072}{324.643}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{405.932}{324.643}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{418.028}{324.643}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{445.226}{324.643}{NewPXMI}{10.9091}{25} 
\wordat{453.713}{323.006}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\wordat{460.015}{324.643}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{477.251}{324.643}{NewPXMI}{10.9091}{29} 
\glyphat{486.415}{324.643}{pxsys}{10.9091}{157} 
\wordat{491.695}{324.643}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{509.030}{324.643}{NewPXMI}{10.9091}{63} 
\wordat{515.033}{324.643}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{79.032}{310.552}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{100.021}{310.552}{zpl-Regular-lf-t1}{10.9090}{38.4655}{product}
\wordat{141.214}{310.552}{zpl-Regular-lf-t1}{10.9090}{52.8546}{overcounts}
\wordat{196.796}{310.552}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{214.818}{310.552}{zpl-Regular-lf-t1}{10.9090}{35.0182}{choices}
\wordat{252.563}{310.552}{zpl-Regular-lf-t1}{10.9090}{27.0218}{when}
\glyphat{282.639}{310.552}{NewPXMI}{10.9091}{63} 
\wordat{291.367}{310.552}{zpl-Regular-lf-t1}{10.9090}{19.2109}{also}
\wordat{313.305}{310.552}{zpl-Regular-lf-t1}{10.9090}{31.1563}{occurs}
\wordat{347.189}{310.552}{zpl-Regular-lf-t1}{10.9090}{9.5237}{in}
\glyphat{359.876}{310.552}{NewPXMI}{10.9091}{48} 
\wordat{367.992}{310.552}{zpl-Regular-lf-t1}{10.9090}{10.2654}{or}
\glyphat{381.312}{310.552}{NewPXMI}{10.9091}{50} 
\wordat{386.298}{310.552}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{391.752}{310.552}{zpl-Regular-lf-t1}{10.9090}{29.8145}{which}
\wordat{424.294}{310.552}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{434.821}{310.552}{zpl-Regular-lf-t1}{10.9090}{43.5055}{harmless}
\wordat{481.054}{310.552}{zpl-Regular-lf-t1}{10.9090}{23.8364}{here.}
\wordat{92.387}{296.461}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{111.848}{296.461}{NewPXMI}{10.9091}{63} 
\glyphat{121.132}{296.461}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{131.735}{306.062}{pxsys}{10.9091}{112} 
\glyphat{140.026}{296.461}{NewPXMI}{10.9091}{47} 
\wordat{150.488}{296.461}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{168.837}{296.461}{zpl-Regular-lf-t1}{10.9090}{57.7840}{exponential}
\wordat{229.369}{296.461}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{241.829}{296.461}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{245.462}{296.461}{zpl-Regular-lf-t1}{10.9090}{13.6364}{8.6}
\wordat{259.098}{296.461}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{265.480}{296.461}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{276.184}{296.461}{zpl-Regular-lf-t1}{10.9090}{47.1240}{bounded.}
\wordat{327.314}{296.461}{zpl-Regular-lf-t1}{10.9090}{18.7049}{Use}
\wordat{348.765}{296.461}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{352.398}{296.461}{zpl-Regular-lf-t1}{10.9090}{13.6364}{8.5}
\wordat{366.034}{296.461}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{372.416}{296.461}{zpl-Regular-lf-t1}{10.9090}{38.4893}{divided}
\wordat{413.654}{296.461}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{429.611}{300.759}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{429.611}{292.697}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{436.610}{296.461}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{453.846}{296.461}{NewPXMI}{10.9091}{47} 
\wordat{464.304}{296.461}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{481.062}{296.461}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{506.120}{296.461}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{79.370}{282.370}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\glyphat{97.501}{282.370}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{103.795}{282.370}{pxsys}{10.9091}{185} 
\glyphat{108.006}{282.370}{NewPXMI}{10.9091}{48} 
\wordat{113.395}{286.330}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{117.879}{282.370}{pxsys}{10.9091}{186} 
\wordat{124.381}{282.370}{zpl-Regular-lf-t1}{10.9090}{35.3018}{classes.}
\wordat{163.621}{282.370}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{184.610}{282.370}{zpl-Regular-lf-t1}{10.9090}{21.4255}{total}
\wordat{208.763}{282.370}{zpl-Regular-lf-t1}{10.9090}{59.8364}{contribution}
\wordat{271.326}{282.370}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
}
\layer{
\glyphat{210.360}{250.805}{pxsys}{10.9091}{28} 
\glyphat{221.221}{249.169}{NewPXMI}{7.9701}{27} 
\glyphat{226.210}{249.169}{NewPXMI}{7.9701}{150} 
\glyphat{228.442}{249.169}{NewPXMI}{7.9701}{68} 
\glyphat{237.019}{250.805}{NewPXMI}{10.9091}{47} 
\glyphat{246.882}{262.565}{txexs}{11.4873}{213} 
\glyphat{246.868}{237.454}{NewPXMI}{7.9701}{48} 
\glyphat{250.805}{237.454}{pxsys}{7.9701}{20} 
\glyphat{256.775}{237.454}{NewPXMI}{7.9701}{47} 
\glyphat{267.060}{259.074}{NewPXMI}{10.9091}{53} 
\glyphat{270.172}{257.438}{NewPXMI}{7.9701}{68} 
\glyphat{275.500}{259.074}{pxsys}{10.9091}{185} 
\glyphat{279.711}{259.074}{NewPXMI}{10.9091}{48} 
\glyphat{285.100}{259.074}{pxsys}{10.9091}{186} 
\glyphat{274.673}{243.322}{NewPXMI}{10.9091}{48} 
\glyphat{293.101}{250.805}{pxsys}{10.9091}{28} 
\glyphat{303.962}{249.169}{NewPXMI}{7.9701}{27} 
\glyphat{308.951}{249.169}{NewPXMI}{7.9701}{150} 
\glyphat{311.183}{249.169}{NewPXMI}{7.9701}{68} 
\glyphat{319.759}{250.805}{NewPXMI}{10.9091}{47} 
\glyphat{327.472}{250.805}{pxsys}{10.9091}{185} 
\wordat{331.246}{250.805}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{346.443}{250.805}{pxsys}{10.9091}{185} 
\wordat{350.217}{250.805}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{355.890}{250.805}{NewPXMI}{10.9091}{29} 
\glyphat{365.054}{250.805}{pxsys}{10.9091}{186} 
\glyphat{368.828}{250.805}{pxsys}{10.9091}{186} 
\glyphat{372.842}{255.311}{NewPXMI}{7.9701}{66} 
\glyphat{376.500}{255.311}{NewPXMI}{7.9701}{68} 
\glyphat{382.003}{250.805}{NewPXMI}{10.9091}{149} 
\wordat{92.387}{212.744}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{112.494}{212.744}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{131.811}{212.744}{zpl-Regular-lf-t1}{10.9090}{50.7293}{remaining}
\wordat{186.257}{212.744}{zpl-Regular-lf-t1}{10.9090}{34.1942}{primes}
\wordat{224.167}{212.744}{zpl-Regular-lf-t1}{10.9090}{16.7577}{use}
\wordat{244.642}{212.744}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{263.959}{212.744}{zpl-Regular-lf-t1}{10.9090}{36.7757}{disjoint}
\wordat{304.462}{212.744}{zpl-Regular-lf-t1}{10.9090}{32.2802}{ranges}
\glyphat{340.465}{222.345}{pxsys}{10.9091}{112} 
\glyphat{348.320}{212.744}{NewPXMI}{10.9091}{44} 
\glyphat{364.302}{212.744}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{376.575}{212.744}{NewPXMI}{10.9091}{63} 
\glyphat{386.982}{212.744}{pxsys}{10.9091}{20} 
\glyphat{399.124}{212.744}{NewPXMI}{10.9091}{44} 
\wordat{410.473}{212.744}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{417.227}{212.744}{zpl-Regular-lf-t1}{10.9090}{30.8114}{where}
\glyphat{451.535}{212.744}{NewPXMI}{10.9091}{44} 
\glyphat{467.288}{212.744}{pxmiaX}{10.9091}{61} 
\glyphat{479.211}{212.744}{NewPXMI}{10.9091}{47} 
\wordat{486.926}{216.704}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{490.911}{219.597}{pxsys}{6.0772}{0} 
\glyphat{495.402}{219.597}{NewPXMI}{6.0772}{57} 
\wordat{502.111}{212.744}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{80.134}{198.653}{NewPXMI}{10.9091}{57} 
\glyphat{87.367}{198.653}{pxmiaX}{10.9091}{61} 
\wordat{98.330}{198.653}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{104.112}{198.653}{NewPXMI}{10.9091}{150} 
\wordat{108.869}{198.653}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{114.650}{198.653}{NewPXMI}{10.9091}{150} 
\glyphat{119.592}{198.653}{NewPXMI}{10.9091}{149} 
\glyphat{124.501}{198.653}{NewPXMI}{10.9091}{149} 
\glyphat{129.399}{198.653}{NewPXMI}{10.9091}{149} 
\wordat{132.317}{198.653}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{140.395}{198.653}{zpl-Regular-lf-t1}{10.9090}{36.5643}{Choose}
\glyphat{180.357}{198.653}{NewPXMI}{10.9091}{33} 
\glyphat{190.415}{198.653}{NewPXMI_gnu}{10.9091}{55} 
\wordat{201.619}{198.653}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\glyphat{207.073}{198.653}{pxsys}{10.9091}{185} 
\wordat{210.848}{198.653}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{216.521}{198.653}{NewPXMI}{10.9091}{24} 
\wordat{224.012}{197.017}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{231.171}{198.653}{pxsys}{10.9091}{184} 
\wordat{241.142}{198.653}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{246.596}{198.653}{pxsys}{10.9091}{186} 
\wordat{253.554}{198.653}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{275.575}{198.653}{zpl-Regular-lf-t1}{10.9090}{19.3058}{first}
\wordat{298.063}{198.653}{zpl-Regular-lf-t1}{10.9090}{41.9721}{consider}
\wordat{343.213}{198.653}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{360.013}{198.653}{NewPXMI}{10.9091}{44} 
\glyphat{375.013}{198.653}{pxsys}{10.9091}{21} 
\wordat{386.620}{198.653}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{392.293}{198.653}{NewPXMI}{10.9091}{33} 
\wordat{398.472}{198.653}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{406.550}{198.653}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{428.360}{198.653}{zpl-Regular-lf-t1}{10.9090}{51.6640}{conditions}
\wordat{483.206}{198.653}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{496.095}{198.653}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{499.728}{198.653}{zpl-Regular-lf-t1}{10.9090}{13.6364}{8.4}
\wordat{513.364}{198.653}{zpl-Regular-lf-t1}{10.9090}{3.6328}{)}
\wordat{79.370}{184.562}{zpl-Regular-lf-t1}{10.9090}{20.1927}{give}
\glyphat{102.726}{184.562}{NewPXMI}{10.9091}{48} 
\glyphat{111.377}{184.562}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{122.166}{184.562}{NewPXMI}{10.9091}{47} 
\glyphat{129.879}{184.562}{pxsys}{10.9091}{157} 
\glyphat{134.941}{184.562}{NewPXMI}{10.9091}{44} 
\glyphat{149.308}{184.562}{pxsys}{10.9091}{21} 
\glyphat{160.295}{194.163}{pxsys}{10.9091}{112} 
\glyphat{168.585}{184.562}{NewPXMI}{10.9091}{47} 
\wordat{179.025}{184.562}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{200.330}{184.562}{NewPXMI}{10.9091}{37} 
}
\layer{
\glyphat{207.542}{188.522}{pxsys}{7.9701}{184} 
\glyphat{213.372}{184.562}{pxsys}{10.9091}{185} 
\glyphat{217.583}{184.562}{NewPXMI}{10.9091}{48} 
\glyphat{222.972}{184.562}{pxsys}{10.9091}{186} 
\glyphat{229.779}{184.562}{pxsys}{10.9091}{20} 
\glyphat{240.547}{184.562}{NewPXMI}{10.9091}{44} 
\wordat{251.892}{184.562}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{258.557}{184.562}{zpl-Regular-lf-t1}{10.9090}{12.7309}{By}
\wordat{274.016}{184.562}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{277.648}{184.562}{zpl-Regular-lf-t1}{10.9090}{13.6364}{8.3}
\wordat{291.285}{184.562}{zpl-Regular-lf-t1}{10.9090}{6.3600}{),}
\glyphat{190.793}{164.741}{txexs}{11.4873}{213} 
\glyphat{187.899}{137.278}{NewPXMI}{7.9701}{48} 
\glyphat{192.004}{137.278}{NewPXMI_gnu}{7.9701}{55} 
\glyphat{197.511}{144.292}{pxsys}{7.9701}{112} 
\glyphat{203.568}{137.278}{NewPXMI}{7.9701}{47} 
\glyphat{181.660}{128.870}{NewPXMI}{7.9701}{37} 
\glyphat{186.928}{131.763}{pxsys}{6.0772}{184} 
\glyphat{191.492}{128.870}{pxsys}{7.9701}{185} 
\glyphat{194.568}{128.870}{NewPXMI}{7.9701}{48} 
\glyphat{198.506}{128.870}{pxsys}{7.9701}{186} 
\glyphat{201.263}{128.870}{pxsys}{7.9701}{20} 
\glyphat{206.914}{128.870}{NewPXMI}{7.9701}{44} 
\glyphat{219.853}{161.250}{NewPXMI}{10.9091}{53} 
\glyphat{222.965}{159.614}{NewPXMI}{7.9701}{68} 
\glyphat{228.293}{161.250}{pxsys}{10.9091}{185} 
\glyphat{232.504}{161.250}{NewPXMI}{10.9091}{48} 
\glyphat{237.893}{161.250}{pxsys}{10.9091}{186} 
\glyphat{227.466}{145.498}{NewPXMI}{10.9091}{48} 
\glyphat{245.894}{152.981}{pxsys}{10.9091}{20} 
\glyphat{257.098}{152.981}{NewPXMI}{10.9091}{47} 
\glyphat{264.808}{157.487}{pxsys}{7.9701}{0} 
\glyphat{270.299}{157.487}{NewPXMI}{7.9701}{33} 
\glyphat{274.810}{157.487}{pxsys}{7.9701}{157} 
\glyphat{278.668}{157.487}{pxsys}{7.9701}{185} 
\wordat{281.426}{157.487}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{286.742}{157.487}{zpl-Regular-lf-t1}{7.9700}{11.1024}{log}
\glyphat{299.008}{157.487}{NewPXMI}{7.9701}{44} 
\glyphat{307.297}{157.487}{pxsys}{7.9701}{186} 
\glyphat{321.586}{164.741}{txexs}{11.4873}{213} 
\glyphat{312.453}{139.176}{NewPXMI}{7.9701}{37} 
\glyphat{317.721}{141.479}{pxsys}{6.0772}{184} 
\glyphat{322.285}{139.176}{pxsys}{7.9701}{185} 
\glyphat{325.361}{139.176}{NewPXMI}{7.9701}{48} 
\glyphat{329.299}{139.176}{pxsys}{7.9701}{186} 
\glyphat{332.056}{139.176}{pxsys}{7.9701}{20} 
\glyphat{337.707}{139.176}{NewPXMI}{7.9701}{44} 
\glyphat{361.284}{161.250}{NewPXMI}{10.9091}{53} 
\glyphat{364.397}{159.614}{NewPXMI}{7.9701}{68} 
\glyphat{369.725}{161.250}{pxsys}{10.9091}{185} 
\glyphat{373.936}{161.250}{NewPXMI}{10.9091}{48} 
\glyphat{379.325}{161.250}{pxsys}{10.9091}{186} 
\glyphat{349.446}{144.123}{NewPXMI}{10.9091}{48} 
\wordat{354.835}{147.636}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{358.820}{147.636}{pxsys}{7.9701}{0} 
\glyphat{364.311}{147.636}{NewPXMI}{7.9701}{33} 
\glyphat{368.823}{147.636}{pxsys}{7.9701}{157} 
\wordat{372.680}{147.636}{zpl-Regular-lf-t1}{7.9700}{11.1024}{log}
\glyphat{384.954}{147.636}{NewPXMI}{7.9701}{44} 
\glyphat{245.894}{104.208}{pxsys}{10.9091}{28} 
\glyphat{256.755}{102.572}{NewPXMI}{7.9701}{27} 
\glyphat{261.744}{102.572}{NewPXMI}{7.9701}{150} 
\glyphat{263.976}{102.572}{NewPXMI}{7.9701}{68} 
\glyphat{269.045}{102.572}{NewPXMI}{7.9701}{150} 
\glyphat{271.356}{102.572}{NewPXMI}{7.9701}{33} 
\wordat{279.396}{104.208}{zpl-Regular-lf-t1}{10.9090}{17.4109}{exp}
\glyphat{297.726}{120.422}{txexs}{11.4873}{18} 
\glyphat{302.196}{104.208}{pxsys}{10.9091}{0} 
\glyphat{311.311}{112.493}{NewPXMI}{10.9091}{33} 
\wordat{319.307}{112.493}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{336.533}{112.493}{NewPXMI}{10.9091}{29} 
\wordat{310.689}{96.724}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\wordat{317.965}{96.724}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{334.754}{96.724}{NewPXMI}{10.9091}{44} 
\glyphat{347.529}{120.422}{txexs}{11.4873}{19} 
\glyphat{354.506}{104.208}{pxsys}{10.9091}{185} 
\wordat{358.281}{104.208}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{373.477}{104.208}{pxsys}{10.9091}{185} 
\wordat{377.251}{104.208}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{382.488}{104.208}{NewPXMI}{10.9091}{44} 
\glyphat{393.833}{104.208}{pxsys}{10.9091}{186} 
\glyphat{397.608}{104.208}{pxsys}{10.9091}{186} 
\glyphat{401.622}{108.713}{NewPXMI}{7.9701}{66} 
\glyphat{405.280}{108.713}{NewPXMI}{7.9701}{68} 
\glyphat{410.783}{104.208}{NewPXMI}{10.9091}{149} 
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(197.569,512.962){\rule{8.553bp}{0.638bp}}
\put(271.737,359.732){\rule{40.410bp}{0.644bp}}
\put(374.209,359.732){\rule{3.985bp}{0.644bp}}
\put(139.808,306.062){\rule{7.931bp}{0.638bp}}
\put(429.611,299.095){\rule{3.985bp}{0.644bp}}
\put(265.424,253.440){\rule{23.451bp}{0.644bp}}
\put(348.538,222.345){\rule{11.127bp}{0.638bp}}
\put(168.367,194.163){\rule{7.931bp}{0.638bp}}
\put(203.409,144.293){\rule{5.794bp}{0.466bp}}
\put(218.217,155.616){\rule{23.451bp}{0.644bp}}
\put(349.009,155.616){\rule{44.729bp}{0.644bp}}
\put(310.689,106.842){\rule{35.414bp}{0.644bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(81.647,528.179){\hyperlink{sheet8}{\linkarea{\rule{15.628bp}{12.334bp}}}}
\put(374.910,514.088){\hyperlink{sheet8}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(120.221,442.780){\hyperlink{sheet3}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(81.647,428.688){\hyperlink{sheet20}{\linkarea{\rule{15.628bp}{12.335bp}}}}
\put(244.466,293.097){\hyperlink{sheet21}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(351.402,293.097){\hyperlink{sheet21}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(498.731,195.289){\hyperlink{sheet20}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(276.647,181.198){\hyperlink{sheet20}{\linkarea{\rule{15.629bp}{12.335bp}}}}
}}
\finishsheet
\startsheet{22}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{22}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.370}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.1181}{Use}
\wordat{100.225}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{103.858}{751.561}{zpl-Regular-lf-t1}{10.9090}{13.6364}{8.5}
\wordat{117.494}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{123.864}{751.561}{zpl-Regular-lf-t1}{10.9090}{37.2818}{divided}
\wordat{163.883}{751.561}{zpl-Regular-lf-t1}{10.9090}{11.6297}{by}
\wordat{179.441}{755.859}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{179.441}{747.797}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{186.440}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{203.240}{751.561}{NewPXMI}{10.9091}{44} 
\wordat{217.318}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.2475}{and}
\wordat{238.303}{751.561}{zpl-Regular-lf-t1}{10.9090}{21.3839}{then}
\wordat{262.426}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{266.059}{751.561}{zpl-Regular-lf-t1}{10.9090}{13.6364}{8.6}
\wordat{279.695}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{283.327}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.6945}{.}
\wordat{289.988}{751.561}{zpl-Regular-lf-t1}{10.9090}{46.5941}{Summing}
\wordat{339.320}{751.561}{zpl-Regular-lf-t1}{10.9090}{20.6834}{over}
\wordat{362.741}{751.561}{zpl-Regular-lf-t1}{10.9090}{19.3792}{root}
\wordat{384.858}{751.561}{zpl-Regular-lf-t1}{10.9090}{32.1837}{classes}
\wordat{419.779}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.2475}{and}
\glyphat{441.198}{751.561}{NewPXMI}{10.9091}{48} 
\wordat{449.325}{751.561}{zpl-Regular-lf-t1}{10.9090}{24.5096}{gives}
\wordat{476.572}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.3891}{a}
\wordat{484.699}{751.561}{zpl-Regular-lf-t1}{10.9090}{31.2029}{bound}
\wordat{79.370}{737.470}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{95.832}{737.470}{zpl-Regular-lf-t1}{10.9090}{17.8691}{this}
\wordat{116.428}{737.470}{zpl-Regular-lf-t1}{10.9090}{27.0219}{range}
\wordat{146.177}{737.470}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{165.177}{705.667}{pxsys}{10.9091}{28} 
\glyphat{176.038}{704.030}{NewPXMI}{7.9701}{27} 
\glyphat{181.027}{704.030}{NewPXMI}{7.9701}{150} 
\glyphat{183.259}{704.030}{NewPXMI}{7.9701}{68} 
\glyphat{188.328}{704.030}{NewPXMI}{7.9701}{150} 
\glyphat{190.639}{704.030}{NewPXMI}{7.9701}{33} 
\glyphat{198.897}{705.667}{NewPXMI}{10.9091}{47} 
\wordat{209.623}{713.952}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{224.819}{713.952}{pxsys}{10.9091}{185} 
\wordat{228.594}{713.952}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{234.267}{713.952}{NewPXMI}{10.9091}{29} 
\glyphat{243.430}{713.952}{pxsys}{10.9091}{186} 
\wordat{214.343}{698.183}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{231.143}{698.183}{NewPXMI}{10.9091}{44} 
\wordat{250.219}{705.667}{zpl-Regular-lf-t1}{10.9090}{17.4109}{exp}
\glyphat{268.663}{721.880}{txexs}{11.4873}{20} 
\glyphat{272.942}{705.667}{pxsys}{10.9091}{0} 
\glyphat{282.977}{721.880}{txexs}{11.4873}{18} 
\glyphat{288.861}{713.052}{NewPXMI}{10.9091}{33} 
\wordat{289.112}{698.183}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{298.655}{705.667}{pxsys}{10.9091}{0} 
\wordat{308.375}{705.667}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{314.048}{705.667}{NewPXMI}{10.9091}{24} 
\wordat{321.545}{704.030}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{326.258}{721.880}{txexs}{11.4873}{19} 
\wordat{335.304}{713.952}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{352.540}{713.952}{NewPXMI}{10.9091}{29} 
\wordat{334.431}{698.183}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{351.231}{698.183}{NewPXMI}{10.9091}{44} 
\glyphat{363.998}{721.880}{txexs}{11.4873}{21} 
\glyphat{370.910}{705.667}{pxsys}{10.9091}{185} 
\wordat{374.685}{705.667}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{389.881}{705.667}{pxsys}{10.9091}{185} 
\wordat{393.655}{705.667}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{398.892}{705.667}{NewPXMI}{10.9091}{44} 
\glyphat{410.237}{705.667}{pxsys}{10.9091}{186} 
\glyphat{414.012}{705.667}{pxsys}{10.9091}{186} 
\glyphat{418.025}{710.172}{NewPXMI}{7.9701}{66} 
\glyphat{421.683}{710.172}{NewPXMI}{7.9701}{68} 
\glyphat{427.186}{705.667}{NewPXMI}{10.9091}{149} 
\wordat{78.945}{673.297}{zpl-Regular-lf-t1}{10.9090}{13.1127}{As}
\wordat{94.785}{673.297}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{112.021}{673.297}{NewPXMI}{10.9091}{29} 
\glyphat{121.185}{673.297}{pxsys}{10.9091}{157} 
\wordat{126.465}{673.297}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{143.254}{673.297}{NewPXMI}{10.9091}{44} 
\glyphat{157.632}{673.297}{pxmiaX}{10.9091}{61} 
\wordat{167.963}{673.297}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{173.974}{677.257}{NewPXMI}{7.9701}{57} 
\glyphat{176.588}{677.257}{pxsys}{7.9701}{184} 
\wordat{181.920}{677.257}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{186.403}{673.297}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{191.858}{673.297}{zpl-Regular-lf-t1}{10.9090}{25.1455}{these}
\wordat{219.730}{673.297}{zpl-Regular-lf-t1}{10.9090}{36.2073}{bounds}
\wordat{258.665}{673.297}{zpl-Regular-lf-t1}{10.9090}{20.8364}{sum}
\wordat{282.228}{673.297}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\glyphat{294.578}{673.297}{NewPXMI}{10.9091}{36} 
\glyphat{303.551}{671.661}{NewPXMI}{7.9701}{27} 
\glyphat{308.540}{671.661}{NewPXMI}{7.9701}{150} 
\glyphat{310.772}{671.661}{NewPXMI}{7.9701}{68} 
\glyphat{316.100}{673.297}{pxsys}{10.9091}{185} 
\glyphat{320.093}{673.297}{NewPXMI}{10.9091}{47} 
\glyphat{327.805}{673.297}{pxsys}{10.9091}{185} 
\wordat{331.580}{673.297}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
}
\layer{
\glyphat{346.776}{673.297}{pxsys}{10.9091}{185} 
\wordat{350.551}{673.297}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{356.224}{673.297}{NewPXMI}{10.9091}{29} 
\glyphat{365.387}{673.297}{pxsys}{10.9091}{186} 
\glyphat{369.162}{673.297}{pxsys}{10.9091}{186} 
\glyphat{373.176}{677.257}{NewPXMI}{7.9701}{66} 
\glyphat{376.834}{677.257}{NewPXMI}{7.9701}{68} 
\glyphat{382.162}{673.297}{pxsys}{10.9091}{186} 
\wordat{385.936}{673.297}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{91.961}{659.206}{zpl-Regular-lf-t1}{10.9090}{15.1331}{All}
\wordat{110.243}{659.206}{zpl-Regular-lf-t1}{10.9090}{25.9043}{other}
\wordat{139.285}{659.206}{zpl-Regular-lf-t1}{10.9090}{34.1942}{primes}
\wordat{176.628}{659.206}{zpl-Regular-lf-t1}{10.9090}{31.7573}{satisfy}
\glyphat{211.855}{659.206}{NewPXMI}{10.9091}{63} 
\glyphat{221.466}{659.206}{pxsys}{10.9091}{20} 
\glyphat{233.139}{659.206}{NewPXMI}{10.9091}{37} 
\wordat{239.693}{657.570}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{247.786}{659.206}{pxmiaX}{10.9091}{61} 
\wordat{258.695}{659.206}{zpl-Regular-lf-t1}{10.9090}{17.4109}{exp}
\glyphat{276.106}{659.206}{pxsys}{10.9091}{185} 
\wordat{279.881}{659.206}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{285.553}{659.206}{NewPXMI}{10.9091}{33} 
\glyphat{291.728}{659.206}{pxsys}{10.9091}{186} 
\wordat{295.501}{659.206}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{303.468}{659.206}{zpl-Regular-lf-t1}{10.9090}{25.1031}{Then}
\glyphat{331.938}{659.206}{NewPXMI}{10.9091}{47} 
\glyphat{339.651}{659.206}{pxsys}{10.9091}{157} 
\glyphat{345.040}{659.206}{NewPXMI}{10.9091}{37} 
\wordat{351.596}{657.570}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{359.918}{659.206}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{371.503}{659.206}{NewPXMI}{10.9091}{48} 
\glyphat{380.503}{659.206}{pxsys}{10.9091}{20} 
\glyphat{392.285}{659.206}{NewPXMI}{10.9091}{47} 
\wordat{403.139}{659.206}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{425.126}{659.206}{zpl-Regular-lf-t1}{10.9090}{27.1394}{every}
\wordat{455.415}{659.206}{zpl-Regular-lf-t1}{10.9090}{29.4761}{prime}
\wordat{488.029}{659.206}{zpl-Regular-lf-t1}{10.9090}{28.0964}{factor}
\wordat{79.370}{645.115}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{92.514}{645.115}{NewPXMI}{10.9091}{48} 
\wordat{100.829}{645.115}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{111.711}{645.115}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{123.829}{645.115}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{150.948}{645.115}{NewPXMI}{10.9091}{37} 
\wordat{157.504}{643.479}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\wordat{161.987}{645.115}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{169.309}{645.115}{zpl-Regular-lf-t1}{10.9090}{28.3523}{There}
\wordat{200.588}{645.115}{zpl-Regular-lf-t1}{10.9090}{15.2889}{are}
\glyphat{219.017}{645.115}{NewPXMI}{10.9091}{36} 
\glyphat{227.991}{643.479}{NewPXMI}{7.9701}{27} 
\glyphat{232.980}{643.479}{NewPXMI}{7.9701}{150} 
\glyphat{235.212}{643.479}{NewPXMI}{7.9701}{68} 
\glyphat{240.540}{645.115}{pxsys}{10.9091}{185} 
\glyphat{244.315}{645.115}{pxsys}{10.9091}{185} 
\wordat{248.089}{645.115}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{263.285}{645.115}{pxsys}{10.9091}{185} 
\wordat{267.060}{645.115}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{272.733}{645.115}{NewPXMI}{10.9091}{29} 
\glyphat{281.896}{645.115}{pxsys}{10.9091}{186} 
\glyphat{285.671}{645.115}{pxsys}{10.9091}{186} 
\glyphat{289.445}{649.075}{NewPXMI_gnu}{7.9701}{27} 
\glyphat{294.737}{649.075}{pxsys}{7.9701}{185} 
\glyphat{297.575}{649.075}{NewPXMI}{7.9701}{37} 
\wordat{302.365}{647.856}{zpl-Regular-lf-t1}{6.0800}{3.0386}{0}
\glyphat{305.902}{649.075}{pxsys}{7.9701}{186} 
\glyphat{309.157}{645.115}{pxsys}{10.9091}{186} 
\wordat{315.858}{645.115}{zpl-Regular-lf-t1}{10.9090}{40.1583}{possible}
\glyphat{359.380}{645.115}{NewPXMI}{10.9091}{48} 
\wordat{364.769}{645.115}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{370.522}{645.115}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{395.758}{645.115}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{421.474}{645.115}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{429.964}{645.115}{zpl-Regular-lf-t1}{10.9090}{44.3422}{bounded}
\wordat{477.232}{645.115}{zpl-Regular-lf-t1}{10.9090}{38.8898}{number}
\wordat{79.370}{631.024}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{92.155}{631.024}{zpl-Regular-lf-t1}{10.9090}{20.0069}{root}
\wordat{115.155}{631.024}{zpl-Regular-lf-t1}{10.9090}{33.2261}{classes}
\wordat{151.386}{631.024}{zpl-Regular-lf-t1}{10.9090}{12.0063}{by}
\wordat{166.396}{631.024}{zpl-Regular-lf-t1}{10.9090}{37.3432}{Lemma}
\wordat{206.733}{631.024}{zpl-Regular-lf-t1}{10.9090}{13.9091}{8.1}
\wordat{223.646}{631.024}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{245.478}{631.024}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{264.083}{631.024}{zpl-Regular-lf-t1}{10.9090}{39.4573}{Chinese}
\wordat{306.533}{631.024}{zpl-Regular-lf-t1}{10.9090}{51.3523}{remainder}
\wordat{360.890}{631.024}{zpl-Regular-lf-t1}{10.9090}{43.9973}{theorem.}
\wordat{409.650}{631.024}{zpl-Regular-lf-t1}{10.9090}{23.7790}{Each}
\wordat{436.422}{631.024}{zpl-Regular-lf-t1}{10.9090}{23.1781}{class}
\wordat{462.605}{631.024}{zpl-Regular-lf-t1}{10.9090}{41.1153}{contains}
\wordat{506.713}{631.024}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{79.370}{616.933}{zpl-Regular-lf-t1}{10.9090}{23.2532}{most}
\glyphat{105.460}{616.933}{NewPXMI}{10.9091}{37} 
\wordat{112.671}{621.014}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{112.016}{612.929}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{119.580}{616.933}{pxsys}{10.9091}{184} 
\wordat{129.300}{616.933}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{137.488}{616.933}{zpl-Regular-lf-t1}{10.9090}{36.2337}{indices.}
\wordat{177.665}{616.933}{zpl-Regular-lf-t1}{10.9090}{14.6998}{On}
\wordat{195.094}{616.933}{zpl-Regular-lf-t1}{10.9090}{5.3727}{a}
\wordat{203.197}{616.933}{zpl-Regular-lf-t1}{10.9090}{39.0060}{nonzero}
\wordat{244.943}{616.933}{zpl-Regular-lf-t1}{10.9090}{28.5507}{value,}
\wordat{276.223}{616.933}{zpl-Regular-lf-t1}{10.9090}{15.0651}{the}
}
\layer{
\wordat{294.017}{616.933}{zpl-Regular-lf-t1}{10.9090}{21.1041}{total}
\wordat{317.851}{616.933}{zpl-Regular-lf-t1}{10.9090}{32.5373}{weight}
\wordat{353.117}{616.933}{zpl-Regular-lf-t1}{10.9090}{9.4453}{of}
\wordat{365.292}{616.933}{zpl-Regular-lf-t1}{10.9090}{11.6266}{all}
\wordat{379.648}{616.933}{zpl-Regular-lf-t1}{10.9090}{31.8173}{square}
\wordat{414.194}{616.933}{zpl-Regular-lf-t1}{10.9090}{38.1142}{divisors}
\wordat{455.038}{616.933}{zpl-Regular-lf-t1}{10.9090}{7.6830}{is}
\glyphat{465.668}{616.933}{NewPXMI}{10.9091}{36} 
\glyphat{474.642}{615.297}{NewPXMI}{7.9701}{27} 
\glyphat{479.631}{615.297}{NewPXMI}{7.9701}{150} 
\glyphat{481.863}{615.297}{NewPXMI}{7.9701}{68} 
\glyphat{486.932}{615.297}{NewPXMI}{7.9701}{150} 
\glyphat{489.323}{615.297}{NewPXMI_gnu}{7.9701}{16} 
\glyphat{494.029}{616.933}{pxsys}{10.9091}{185} 
\glyphat{498.022}{616.933}{NewPXMI}{10.9091}{29} 
\glyphat{507.425}{620.893}{NewPXMI_gnu}{7.9701}{16} 
\glyphat{512.131}{616.933}{pxsys}{10.9091}{186} 
\wordat{79.370}{601.764}{zpl-Regular-lf-t1}{10.9090}{13.9955}{for}
\wordat{96.100}{601.764}{zpl-Regular-lf-t1}{10.9090}{27.1128}{every}
\glyphat{126.269}{601.764}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{135.291}{601.764}{NewPXMI_gnu}{10.9091}{55} 
\wordat{145.862}{601.764}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{151.311}{601.764}{zpl-Regular-lf-t1}{10.9090}{2.7791}{.}
\wordat{158.025}{601.764}{zpl-Regular-lf-t1}{10.9090}{34.4496}{Indeed}
\wordat{195.198}{601.764}{zpl-Regular-lf-t1}{10.9090}{14.0066}{for}
\wordat{211.929}{601.764}{zpl-Regular-lf-t1}{10.9090}{54.1145}{sufficiently}
\wordat{268.778}{601.764}{zpl-Regular-lf-t1}{10.9090}{24.3560}{large}
\glyphat{296.299}{601.764}{NewPXMI}{10.9091}{64} 
\wordat{304.622}{601.764}{zpl-Regular-lf-t1}{10.9090}{17.8640}{one}
\wordat{325.210}{601.764}{zpl-Regular-lf-t1}{10.9090}{16.7413}{has}
\wordat{344.680}{601.764}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{352.556}{601.764}{pxsys}{10.9091}{184} 
\glyphat{362.385}{601.764}{NewPXMI}{10.9091}{68} 
\glyphat{369.760}{601.764}{NewPXMI}{10.9091}{57} 
\glyphat{376.371}{601.764}{pxsys}{10.9091}{20} 
\glyphat{387.793}{601.764}{NewPXMI}{10.9091}{64} 
\glyphat{393.624}{605.724}{NewPXMI_gnu}{7.9701}{16} 
\glyphat{398.390}{605.724}{NewPXMI}{7.9701}{57} 
\glyphat{401.004}{605.724}{pxsys}{7.9701}{157} 
\glyphat{405.021}{605.724}{NewPXMI}{7.9701}{25} 
\wordat{411.222}{604.504}{zpl-Regular-lf-t1}{6.0800}{3.0386}{0}
\wordat{417.983}{601.764}{zpl-Regular-lf-t1}{10.9090}{13.9955}{for}
\wordat{434.713}{601.764}{zpl-Regular-lf-t1}{10.9090}{12.0279}{all}
\glyphat{450.226}{601.764}{NewPXMI}{10.9091}{57} 
\glyphat{456.837}{601.764}{pxsys}{10.9091}{21} 
\wordat{467.822}{601.764}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{473.272}{601.764}{zpl-Regular-lf-t1}{10.9090}{2.7791}{,}
\wordat{478.775}{601.764}{zpl-Regular-lf-t1}{10.9090}{18.8200}{and}
\wordat{500.318}{601.764}{zpl-Regular-lf-t1}{10.9090}{15.5852}{the}
\wordat{79.370}{587.673}{zpl-Regular-lf-t1}{10.9090}{48.7399}{remaining}
\wordat{130.836}{587.673}{zpl-Regular-lf-t1}{10.9090}{32.8532}{primes}
\wordat{166.415}{587.673}{zpl-Regular-lf-t1}{10.9090}{21.4353}{each}
\wordat{190.577}{587.673}{zpl-Regular-lf-t1}{10.9090}{18.4418}{cost}
\wordat{211.745}{587.673}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{219.817}{587.673}{zpl-Regular-lf-t1}{10.9090}{24.4074}{finite}
\wordat{246.950}{587.673}{zpl-Regular-lf-t1}{10.9090}{39.7060}{constant}
\wordat{289.382}{587.673}{zpl-Regular-lf-t1}{10.9090}{25.6903}{times}
\wordat{317.799}{587.673}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{335.524}{587.673}{zpl-Regular-lf-t1}{10.9090}{24.4395}{same}
\wordat{362.690}{587.673}{zpl-Regular-lf-t1}{10.9090}{33.6230}{bound.}
\wordat{400.247}{587.673}{zpl-Regular-lf-t1}{10.9090}{21.9805}{Take}
\glyphat{425.283}{587.673}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{434.076}{587.673}{pxmiaX}{10.9091}{61} 
\wordat{444.407}{587.673}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{449.861}{587.673}{pxsys}{10.9091}{157} 
\wordat{455.141}{587.673}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\wordat{463.317}{587.673}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{484.143}{587.673}{zpl-Regular-lf-t1}{10.9090}{31.7627}{absorb}
\wordat{79.370}{573.582}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{98.309}{573.582}{zpl-Regular-lf-t1}{10.9090}{24.3242}{fixed}
\wordat{125.971}{573.582}{zpl-Regular-lf-t1}{10.9090}{31.0562}{power}
\wordat{160.365}{573.582}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{173.485}{573.582}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{192.423}{573.582}{zpl-Regular-lf-t1}{10.9090}{51.4080}{logarithm.}
\wordat{249.595}{573.582}{zpl-Regular-lf-t1}{10.9090}{21.2531}{This}
\wordat{274.186}{573.582}{zpl-Regular-lf-t1}{10.9090}{16.9913}{last}
\wordat{294.516}{573.582}{zpl-Regular-lf-t1}{10.9090}{61.0331}{contribution}
\wordat{358.887}{573.582}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\glyphat{370.393}{573.582}{NewPXMI}{10.9091}{36} 
\glyphat{379.367}{571.945}{NewPXMI}{7.9701}{27} 
\glyphat{384.356}{571.945}{NewPXMI}{7.9701}{150} 
\glyphat{386.588}{571.945}{NewPXMI}{7.9701}{68} 
\glyphat{391.916}{573.582}{pxsys}{10.9091}{185} 
\glyphat{395.909}{573.582}{NewPXMI}{10.9091}{47} 
\glyphat{403.621}{573.582}{pxsys}{10.9091}{186} 
\wordat{407.396}{573.582}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{413.672}{573.582}{zpl-Regular-lf-t1}{10.9090}{30.4109}{which}
\wordat{447.421}{573.582}{zpl-Regular-lf-t1}{10.9090}{49.5498}{completes}
\wordat{500.309}{573.582}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{79.043}{559.490}{zpl-Regular-lf-t1}{10.9090}{26.4109}{proof}
\wordat{108.181}{559.490}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{120.585}{559.490}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{124.218}{559.490}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.6}
\wordat{137.854}{559.490}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\put(508.603,559.490){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{534.455}{zpl-Bold-lf-t1}{10.9090}{16.3636}{8.4.}
\wordat{101.188}{534.455}{zpl-Bold-lf-t1}{10.9090}{19.3964}{The}
\wordat{123.312}{534.455}{zpl-Bold-lf-t1}{10.9090}{33.2727}{largest}
\wordat{159.312}{534.455}{zpl-Bold-lf-t1}{10.9090}{33.1637}{square}
\wordat{195.203}{534.455}{zpl-Bold-lf-t1}{10.9090}{43.0255}{dividing}
}
\layer{
\wordat{240.956}{534.455}{zpl-Bold-lf-t1}{10.9090}{5.4545}{a}
\wordat{249.137}{534.455}{zpl-Bold-lf-t1}{10.9090}{27.0546}{value}
\wordat{79.370}{515.031}{zpl-Regular-lf-t1}{10.9090}{16.3633}{For}
\glyphat{98.676}{515.031}{NewPXMI}{10.9091}{27} 
\glyphat{105.178}{515.031}{pxsys}{10.9091}{185} 
\glyphat{109.171}{515.031}{NewPXMI}{10.9091}{61} 
\glyphat{115.781}{515.031}{pxsys}{10.9091}{186} 
\glyphat{122.589}{515.031}{pxmiaX}{10.9091}{60} 
\wordat{132.920}{515.031}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{141.088}{515.031}{zpl-Regular-lf-t1}{10.9090}{17.0080}{put}
\glyphat{160.923}{515.031}{NewPXMI}{10.9091}{38} 
\glyphat{169.897}{513.395}{NewPXMI}{7.9701}{27} 
\glyphat{175.146}{515.031}{pxsys}{10.9091}{185} 
\glyphat{179.139}{515.031}{NewPXMI}{10.9091}{61} 
\glyphat{185.750}{515.031}{pxsys}{10.9091}{186} 
\glyphat{192.557}{515.031}{pxmiaX}{10.9091}{61} 
\glyphat{202.883}{523.077}{txexs}{11.4873}{206} 
\glyphat{213.976}{512.500}{NewPXMI}{7.9701}{63} 
\glyphat{221.003}{515.031}{NewPXMI}{10.9091}{63} 
\glyphat{227.003}{519.197}{pxsys}{7.9701}{98} 
\glyphat{230.908}{519.197}{NewPXMI}{7.9701}{69} 
\glyphat{235.315}{518.001}{NewPXMI}{6.0772}{63} 
\glyphat{239.156}{519.197}{pxsys}{7.9701}{185} 
\glyphat{242.073}{519.197}{NewPXMI}{7.9701}{27} 
\glyphat{246.823}{519.197}{pxsys}{7.9701}{185} 
\glyphat{249.740}{519.197}{NewPXMI}{7.9701}{61} 
\glyphat{254.570}{519.197}{pxsys}{7.9701}{186} 
\glyphat{257.328}{519.197}{pxsys}{7.9701}{186} 
\glyphat{260.086}{519.197}{pxsys}{7.9701}{157} 
\wordat{263.943}{519.197}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{267.928}{519.197}{pxsys}{7.9701}{99} 
\wordat{272.012}{515.031}{zpl-Regular-lf-t1}{10.9090}{2.7791}{.}
\wordat{278.726}{515.031}{zpl-Regular-lf-t1}{10.9090}{15.7408}{Let}
\glyphat{297.296}{515.031}{NewPXMI}{10.9091}{67} 
\glyphat{301.386}{513.395}{NewPXMI}{7.9701}{63} 
\wordat{308.986}{515.031}{zpl-Regular-lf-t1}{10.9090}{11.4721}{be}
\wordat{323.182}{515.031}{zpl-Regular-lf-t1}{10.9090}{62.5074}{independent}
\wordat{388.401}{515.031}{zpl-Regular-lf-t1}{10.9090}{68.4658}{Haar-uniform}
\wordat{459.580}{515.031}{zpl-Regular-lf-t1}{10.9090}{43.8318}{elements}
\wordat{506.135}{515.031}{zpl-Regular-lf-t1}{10.9090}{9.7713}{of}
\glyphat{79.370}{500.940}{txmiaSTbb}{11.4873}{90} 
\glyphat{86.624}{499.304}{NewPXMI}{7.9701}{63} 
\wordat{91.505}{500.940}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{96.960}{500.940}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{118.156}{500.940}{zpl-Regular-lf-t1}{10.9090}{30.0655}{define}
\glyphat{185.499}{484.312}{NewPXMI}{10.9091}{38} 
\glyphat{194.641}{488.817}{pxsys}{7.9701}{3} 
\glyphat{194.473}{480.648}{NewPXMI}{7.9701}{27} 
\glyphat{202.752}{484.312}{pxmiaX}{10.9091}{61} 
\glyphat{213.080}{496.072}{txexs}{11.4873}{214} 
\glyphat{218.792}{471.570}{NewPXMI}{7.9701}{63} 
\glyphat{230.793}{484.312}{NewPXMI}{10.9091}{63} 
\glyphat{236.793}{488.817}{pxsys}{7.9701}{98} 
\glyphat{240.698}{488.817}{NewPXMI}{7.9701}{69} 
\glyphat{245.105}{487.622}{NewPXMI}{6.0772}{63} 
\glyphat{248.945}{488.817}{pxsys}{7.9701}{185} 
\glyphat{251.862}{488.817}{NewPXMI}{7.9701}{27} 
\glyphat{256.612}{488.817}{pxsys}{7.9701}{185} 
\glyphat{259.450}{488.817}{NewPXMI}{7.9701}{67} 
\glyphat{262.446}{487.622}{NewPXMI}{6.0772}{63} 
\glyphat{266.286}{488.817}{pxsys}{7.9701}{186} 
\glyphat{269.044}{488.817}{pxsys}{7.9701}{186} 
\glyphat{271.801}{488.817}{pxsys}{7.9701}{157} 
\wordat{275.659}{488.817}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{279.644}{488.817}{pxsys}{7.9701}{99} 
\glyphat{284.056}{484.312}{NewPXMI}{10.9091}{150} 
\glyphat{310.642}{484.312}{txmiaSTbb}{11.4873}{80} 
\glyphat{317.018}{484.312}{pxsys}{10.9091}{185} 
\glyphat{320.902}{484.312}{NewPXMI}{10.9091}{49} 
\glyphat{329.531}{484.312}{pxsys}{10.9091}{106} 
\glyphat{335.837}{484.312}{NewPXMI}{10.9091}{38} 
\glyphat{344.975}{488.817}{pxsys}{7.9701}{3} 
\glyphat{344.807}{480.648}{NewPXMI}{7.9701}{27} 
\glyphat{350.055}{484.312}{pxsys}{10.9091}{186} 
\glyphat{356.862}{484.312}{pxmiaX}{10.9091}{61} 
\glyphat{367.302}{484.312}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{373.597}{484.312}{pxsys}{10.9091}{185} 
\glyphat{377.480}{484.312}{NewPXMI}{10.9091}{49} 
\wordat{383.072}{488.817}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{387.555}{484.312}{pxsys}{10.9091}{186} 
\glyphat{391.330}{484.312}{pxsys}{10.9091}{157} 
\glyphat{396.719}{484.312}{NewPXMI}{10.9091}{49} 
\wordat{402.315}{488.817}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{406.973}{484.312}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{451.320}{zpl-Regular-lf-t1}{10.9090}{23.4293}{Each}
\wordat{105.529}{451.320}{zpl-Regular-lf-t1}{10.9090}{19.7126}{root}
\wordat{127.972}{451.320}{zpl-Regular-lf-t1}{10.9090}{16.5113}{has}
\wordat{147.224}{451.320}{zpl-Regular-lf-t1}{10.9090}{24.4160}{Haar}
\wordat{174.370}{451.320}{zpl-Regular-lf-t1}{10.9090}{41.2562}{measure}
\wordat{218.356}{451.320}{zpl-Regular-lf-t1}{10.9090}{23.7911}{zero.}
\wordat{246.105}{451.320}{zpl-Regular-lf-t1}{10.9090}{25.4466}{Since}
\glyphat{274.279}{459.366}{txexs}{11.4873}{205} 
\glyphat{283.802}{448.789}{NewPXMI}{7.9701}{63} 
\glyphat{290.611}{451.320}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{296.906}{451.320}{pxsys}{10.9091}{185} 
\glyphat{301.007}{451.320}{NewPXMI}{10.9091}{63} 
\wordat{307.007}{455.280}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{311.491}{451.320}{pxsys}{10.9091}{186} 
\glyphat{315.266}{451.320}{pxsys}{10.9091}{157} 
\glyphat{320.873}{451.320}{NewPXMI}{10.9091}{63} 
}
\layer{
\wordat{326.872}{455.280}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{334.622}{451.320}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{345.193}{451.320}{pxsys}{10.9091}{49} 
\wordat{354.993}{451.320}{zpl-Regular-lf-t1}{10.9090}{2.7409}{,}
\wordat{360.464}{451.320}{zpl-Regular-lf-t1}{10.9090}{32.3976}{almost}
\wordat{395.602}{451.320}{zpl-Regular-lf-t1}{10.9090}{29.8540}{surely}
\wordat{428.186}{451.320}{zpl-Regular-lf-t1}{10.9090}{21.3791}{only}
\wordat{452.295}{451.320}{zpl-Regular-lf-t1}{10.9090}{34.0421}{finitely}
\wordat{489.078}{451.320}{zpl-Regular-lf-t1}{10.9090}{27.2556}{many}
\wordat{79.370}{437.229}{zpl-Regular-lf-t1}{10.9090}{31.5490}{factors}
\wordat{113.648}{437.229}{zpl-Regular-lf-t1}{10.9090}{25.5132}{differ}
\wordat{141.890}{437.229}{zpl-Regular-lf-t1}{10.9090}{23.0838}{from}
\wordat{167.714}{437.229}{zpl-Regular-lf-t1}{10.9090}{19.8733}{one.}
\wordat{191.536}{437.229}{zpl-Regular-lf-t1}{10.9090}{17.9149}{The}
\wordat{212.190}{437.229}{zpl-Regular-lf-t1}{10.9090}{52.4710}{probability}
\wordat{267.390}{437.229}{zpl-Regular-lf-t1}{10.9090}{37.0497}{identity}
\wordat{307.180}{437.229}{zpl-Regular-lf-t1}{10.9090}{34.3315}{follows}
\wordat{344.251}{437.229}{zpl-Regular-lf-t1}{10.9090}{23.0839}{from}
\wordat{370.064}{437.229}{zpl-Regular-lf-t1}{10.9090}{66.5654}{independence}
\wordat{439.369}{437.229}{zpl-Regular-lf-t1}{10.9090}{18.1182}{and}
\wordat{460.216}{437.229}{zpl-Regular-lf-t1}{10.9090}{15.0040}{the}
\wordat{477.960}{437.229}{zpl-Regular-lf-t1}{10.9090}{37.9487}{Chinese}
\wordat{79.370}{423.138}{zpl-Regular-lf-t1}{10.9090}{50.3455}{remainder}
\wordat{132.443}{423.138}{zpl-Regular-lf-t1}{10.9090}{43.1455}{theorem.}
\wordat{79.370}{401.106}{zpl-Bold-lf-t1}{10.9090}{47.6619}{Corollary}
\wordat{129.759}{401.106}{zpl-Bold-lf-t1}{10.9090}{16.3636}{8.4.}
\wordat{151.032}{401.106}{zpl-Italic-lf-t1}{10.9090}{45.9709}{Uniformly}
\wordat{199.730}{401.106}{zpl-Italic-lf-t1}{10.9090}{18.6218}{over}
\wordat{221.079}{401.106}{zpl-Italic-lf-t1}{10.9090}{35.6837}{complex}
\wordat{259.490}{401.106}{zpl-Italic-lf-t1}{10.9090}{41.4218}{functions}
\glyphat{304.403}{401.106}{NewPXMI}{10.9091}{54} 
\wordat{313.130}{401.106}{zpl-Italic-lf-t1}{10.9090}{10.9091}{on}
\wordat{326.767}{401.106}{zpl-Italic-lf-t1}{10.9090}{13.0582}{the}
\wordat{342.552}{401.106}{zpl-Italic-lf-t1}{10.9090}{33.7746}{positive}
\wordat{379.054}{401.106}{zpl-Italic-lf-t1}{10.9090}{34.5601}{integers}
\wordat{416.341}{401.106}{zpl-Italic-lf-t1}{10.9090}{19.7236}{with}
\glyphat{438.792}{401.106}{pxsys}{10.9091}{106} 
\glyphat{442.719}{401.106}{NewPXMI}{10.9091}{54} 
\glyphat{448.719}{401.106}{pxsys}{10.9091}{106} 
\glyphat{454.916}{401.106}{pxsys}{10.9091}{20} 
\wordat{465.901}{401.106}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{471.356}{401.106}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{180.943}{386.176}{txexs}{11.4873}{12} 
\glyphat{180.943}{379.281}{txexs}{11.4873}{12} 
\glyphat{180.943}{372.387}{txexs}{11.4873}{12} 
\glyphat{180.943}{365.492}{txexs}{11.4873}{12} 
\glyphat{180.943}{358.598}{txexs}{11.4873}{12} 
\glyphat{188.541}{377.743}{txexs}{11.4873}{213} 
\glyphat{203.737}{374.667}{pxsys}{7.9701}{48} 
\wordat{182.415}{352.632}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{186.400}{352.632}{pxsys}{7.9701}{20} 
\glyphat{192.370}{352.632}{NewPXMI}{7.9701}{61} 
\glyphat{197.200}{352.632}{pxsys}{7.9701}{20} 
\glyphat{203.169}{352.632}{NewPXMI}{7.9701}{29} 
\glyphat{212.445}{365.983}{NewPXMI}{10.9091}{54} 
\glyphat{218.445}{365.983}{pxsys}{10.9091}{185} 
\glyphat{222.329}{365.983}{NewPXMI}{10.9091}{38} 
\glyphat{231.303}{364.347}{NewPXMI}{7.9701}{27} 
\glyphat{236.551}{365.983}{pxsys}{10.9091}{185} 
\glyphat{240.544}{365.983}{NewPXMI}{10.9091}{61} 
\glyphat{247.155}{365.983}{pxsys}{10.9091}{186} 
\glyphat{250.929}{365.983}{pxsys}{10.9091}{186} 
\glyphat{257.126}{365.983}{pxsys}{10.9091}{0} 
\glyphat{267.064}{365.983}{NewPXMI}{10.9091}{29} 
\glyphat{278.055}{365.983}{txmiaSTbb}{11.4873}{69} 
\glyphat{285.827}{365.983}{NewPXMI}{10.9091}{54} 
\glyphat{291.827}{365.983}{pxsys}{10.9091}{185} 
\glyphat{295.710}{365.983}{NewPXMI}{10.9091}{38} 
\glyphat{304.854}{370.489}{pxsys}{7.9701}{3} 
\glyphat{304.686}{362.319}{NewPXMI}{7.9701}{27} 
\glyphat{309.934}{365.983}{pxsys}{10.9091}{186} 
\glyphat{313.709}{386.176}{txexs}{11.4873}{12} 
\glyphat{313.709}{379.281}{txexs}{11.4873}{12} 
\glyphat{313.709}{372.387}{txexs}{11.4873}{12} 
\glyphat{313.709}{365.492}{txexs}{11.4873}{12} 
\glyphat{313.709}{358.598}{txexs}{11.4873}{12} 
\glyphat{319.401}{365.983}{pxsys}{10.9091}{28} 
\glyphat{330.262}{364.347}{NewPXMI}{7.9701}{27} 
\glyphat{338.541}{376.137}{pxsys}{10.9091}{112} 
\glyphat{346.832}{365.983}{NewPXMI}{10.9091}{29} 
\glyphat{357.817}{365.983}{pxsys}{10.9091}{185} 
\wordat{361.592}{365.983}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{376.788}{365.983}{pxsys}{10.9091}{185} 
\wordat{380.563}{365.983}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{386.236}{365.983}{NewPXMI}{10.9091}{29} 
\glyphat{395.399}{365.983}{pxsys}{10.9091}{186} 
\glyphat{399.174}{365.983}{pxsys}{10.9091}{186} 
\wordat{402.944}{370.489}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{407.168}{370.489}{NewPXMI}{7.9701}{66} 
\glyphat{411.420}{365.983}{NewPXMI}{10.9091}{149} 
\wordat{496.096}{365.983}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(8.7)}
\wordat{79.065}{331.207}{zpl-Italic-lf-t1}{10.9090}{14.8255}{For}
\glyphat{97.381}{331.207}{NewPXMI}{10.9091}{54} 
\glyphat{106.414}{331.207}{pxmiaX}{10.9091}{61} 
\wordat{116.745}{331.207}{zpl-Bold-lf-t1}{10.9090}{5.4546}{1}
\glyphat{122.194}{329.207}{pxsys}{7.9701}{102} 
\wordat{126.036}{329.207}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{130.021}{329.207}{pxsys}{7.9701}{103} 
\wordat{137.088}{331.207}{zpl-Italic-lf-t1}{10.9090}{15.1527}{one}
\wordat{154.968}{331.207}{zpl-Italic-lf-t1}{10.9090}{15.3491}{can}
}
\layer{
\wordat{173.044}{331.207}{zpl-Italic-lf-t1}{10.9090}{30.2291}{replace}
\wordat{206.001}{331.207}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{211.783}{331.207}{NewPXMI}{10.9091}{66} 
\wordat{219.408}{331.207}{zpl-Italic-lf-t1}{10.9090}{10.5055}{by}
\glyphat{232.968}{331.207}{NewPXMI}{10.9091}{66} 
\wordat{237.866}{331.207}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{302.200}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.963}{302.200}{zpl-Regular-lf-t1}{10.9090}{15.5400}{Let}
\glyphat{129.889}{302.200}{NewPXMI}{10.9091}{17} 
\glyphat{138.922}{302.200}{pxmiaX}{10.9091}{61} 
\glyphat{149.264}{302.200}{NewPXMI_gnu}{10.9091}{24} 
\glyphat{158.351}{302.200}{pxsys}{10.9091}{3} 
\glyphat{165.780}{302.200}{NewPXMI}{10.9091}{54} 
\wordat{174.515}{302.200}{zpl-Regular-lf-t1}{10.9090}{33.0115}{denote}
\wordat{210.259}{302.200}{zpl-Regular-lf-t1}{10.9090}{42.5044}{Dirichlet}
\wordat{255.496}{302.200}{zpl-Regular-lf-t1}{10.9090}{60.3271}{convolution.}
\wordat{319.774}{302.200}{zpl-Regular-lf-t1}{10.9090}{24.7586}{Then}
\glyphat{348.030}{302.200}{NewPXMI}{10.9091}{54} 
\glyphat{354.030}{302.200}{pxsys}{10.9091}{185} 
\glyphat{358.023}{302.200}{NewPXMI}{10.9091}{60} 
\glyphat{367.055}{302.200}{pxsys}{10.9091}{186} 
\glyphat{373.863}{302.200}{pxmiaX}{10.9091}{61} 
\glyphat{384.200}{310.246}{txexs}{11.4873}{205} 
\glyphat{393.563}{299.669}{NewPXMI}{7.9701}{49} 
\glyphat{397.652}{299.669}{pxsys}{7.9701}{106} 
\glyphat{400.122}{299.669}{NewPXMI}{7.9701}{60} 
\glyphat{409.692}{302.200}{NewPXMI}{10.9091}{17} 
\glyphat{415.692}{302.200}{pxsys}{10.9091}{185} 
\glyphat{419.576}{302.200}{NewPXMI}{10.9091}{49} 
\glyphat{425.172}{302.200}{pxsys}{10.9091}{186} 
\wordat{431.678}{302.200}{zpl-Regular-lf-t1}{10.9090}{18.5799}{and}
\glyphat{452.989}{302.200}{pxsys}{10.9091}{106} 
\glyphat{456.807}{302.200}{NewPXMI}{10.9091}{17} 
\glyphat{462.807}{302.200}{pxsys}{10.9091}{185} 
\glyphat{466.691}{302.200}{NewPXMI}{10.9091}{49} 
\glyphat{472.287}{302.200}{pxsys}{10.9091}{186} 
\glyphat{476.062}{302.200}{pxsys}{10.9091}{106} 
\glyphat{482.258}{302.200}{pxsys}{10.9091}{20} 
\wordat{493.254}{302.200}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{498.943}{306.160}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{504.889}{306.160}{pxsys}{7.9701}{185} 
\glyphat{507.726}{306.160}{NewPXMI}{7.9701}{49} 
\glyphat{511.815}{306.160}{pxsys}{7.9701}{186} 
\wordat{515.071}{302.200}{zpl-Regular-lf-t1}{10.9090}{2.7437}{.}
\wordat{79.370}{288.109}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{99.806}{288.109}{NewPXMI}{10.9091}{54} 
\glyphat{109.613}{288.109}{pxmiaX}{10.9091}{61} 
\wordat{120.719}{288.109}{zpl-Bold-lf-t1}{10.9090}{5.4546}{1}
\glyphat{126.177}{286.109}{pxsys}{7.9701}{102} 
\wordat{130.019}{286.109}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{134.004}{286.109}{pxsys}{7.9701}{103} 
\wordat{141.631}{288.109}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{162.806}{288.109}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\glyphat{183.501}{288.109}{NewPXMI}{10.9091}{17} 
\glyphat{193.308}{288.109}{pxmiaX}{10.9091}{61} 
\glyphat{204.414}{288.109}{NewPXMI_gnu}{10.9091}{24} 
\wordat{211.082}{288.109}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{219.483}{288.109}{zpl-Regular-lf-t1}{10.9090}{18.7050}{Use}
\glyphat{241.586}{288.109}{NewPXMI}{10.9091}{68} 
\glyphat{252.004}{288.109}{pxmiaX}{10.9091}{61} 
\wordat{263.110}{288.109}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{271.856}{288.109}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{284.853}{288.109}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{303.747}{288.109}{zpl-Regular-lf-t1}{10.9090}{19.3058}{first}
\wordat{326.335}{288.109}{zpl-Regular-lf-t1}{10.9090}{20.5521}{case}
\wordat{350.181}{288.109}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{372.415}{288.109}{NewPXMI}{10.9091}{68} 
\glyphat{382.833}{288.109}{pxmiaX}{10.9091}{61} 
\wordat{393.939}{288.109}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{402.684}{288.109}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{415.692}{288.109}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{434.575}{288.109}{zpl-Regular-lf-t1}{10.9090}{37.1206}{second.}
\wordat{477.315}{288.109}{zpl-Regular-lf-t1}{10.9090}{12.9855}{By}
\wordat{493.586}{288.109}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{497.219}{288.109}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.6}
\wordat{510.855}{288.109}{zpl-Regular-lf-t1}{10.9090}{3.6328}{)}
\wordat{514.487}{288.109}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{79.370}{274.018}{zpl-Regular-lf-t1}{10.9090}{51.3524}{truncating}
\wordat{134.038}{274.018}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\glyphat{146.667}{274.018}{NewPXMI}{10.9091}{49} 
\glyphat{156.125}{274.018}{pxsys}{10.9091}{20} 
\glyphat{168.147}{274.018}{NewPXMI}{10.9091}{47} 
\wordat{179.186}{274.018}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{192.227}{274.018}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{211.144}{274.018}{zpl-Regular-lf-t1}{10.9090}{35.1400}{sample}
\wordat{249.611}{274.018}{zpl-Regular-lf-t1}{10.9090}{23.9125}{costs}
\glyphat{277.068}{274.018}{NewPXMI}{10.9091}{36} 
\glyphat{286.042}{272.382}{NewPXMI}{7.9701}{27} 
\glyphat{291.031}{272.382}{NewPXMI}{7.9701}{150} 
\glyphat{293.263}{272.382}{NewPXMI}{7.9701}{68} 
\glyphat{298.591}{274.018}{pxsys}{10.9091}{185} 
\glyphat{302.584}{274.018}{NewPXMI}{10.9091}{47} 
\glyphat{310.296}{274.018}{pxsys}{10.9091}{185} 
\wordat{314.071}{274.018}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{329.267}{274.018}{pxsys}{10.9091}{185} 
\wordat{333.042}{274.018}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{338.715}{274.018}{NewPXMI}{10.9091}{29} 
\glyphat{347.878}{274.018}{pxsys}{10.9091}{186} 
\glyphat{351.653}{274.018}{pxsys}{10.9091}{186} 
\glyphat{355.666}{277.978}{NewPXMI}{7.9701}{66} 
}
\layer{
\glyphat{359.324}{277.978}{NewPXMI}{7.9701}{68} 
\glyphat{364.652}{274.018}{pxsys}{10.9091}{186} 
\wordat{368.427}{274.018}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{376.939}{274.018}{zpl-Regular-lf-t1}{10.9090}{11.8394}{At}
\wordat{392.106}{274.018}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{400.997}{274.018}{zpl-Regular-lf-t1}{10.9090}{27.0727}{given}
\glyphat{431.506}{274.018}{NewPXMI}{10.9091}{49} 
\wordat{440.426}{274.018}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{459.342}{274.018}{zpl-Regular-lf-t1}{10.9090}{20.0180}{root}
\wordat{482.676}{274.018}{zpl-Regular-lf-t1}{10.9090}{33.2260}{classes}
\wordat{79.370}{259.927}{zpl-Regular-lf-t1}{10.9090}{38.7229}{modulo}
\glyphat{121.837}{259.927}{NewPXMI}{10.9091}{49} 
\wordat{127.434}{263.887}{zpl-Regular-lf-t1}{7.9700}{3.9851}{2}
\wordat{135.552}{259.927}{zpl-Regular-lf-t1}{10.9090}{22.8332}{have}
\wordat{162.024}{259.927}{zpl-Regular-lf-t1}{10.9090}{21.8651}{total}
\wordat{187.516}{259.927}{zpl-Regular-lf-t1}{10.9090}{27.8293}{count}
\glyphat{219.203}{259.927}{NewPXMI}{10.9091}{29} 
\glyphat{228.476}{259.927}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{234.770}{259.927}{pxsys}{10.9091}{185} 
\glyphat{238.654}{259.927}{NewPXMI}{10.9091}{49} 
\wordat{244.250}{263.887}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{248.733}{259.927}{pxsys}{10.9091}{186} 
\glyphat{252.508}{259.927}{pxsys}{10.9091}{157} 
\glyphat{257.897}{259.927}{NewPXMI}{10.9091}{49} 
\wordat{263.493}{263.887}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{271.611}{259.927}{zpl-Regular-lf-t1}{10.9090}{13.3972}{up}
\wordat{288.647}{259.927}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{301.877}{259.927}{zpl-Regular-lf-t1}{10.9090}{12.0397}{an}
\wordat{317.544}{259.927}{zpl-Regular-lf-t1}{10.9090}{24.5912}{error}
\wordat{345.774}{259.927}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{358.604}{259.927}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{386.318}{259.927}{pxsys}{10.9091}{185} 
\wordat{390.093}{259.927}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{398.471}{259.927}{pxsys}{10.9091}{184} 
\glyphat{409.031}{259.927}{NewPXMI}{10.9091}{51} 
\glyphat{414.813}{259.927}{pxsys}{10.9091}{186} 
\glyphat{418.696}{259.927}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{424.991}{259.927}{pxsys}{10.9091}{185} 
\glyphat{428.874}{259.927}{NewPXMI}{10.9091}{49} 
\wordat{434.470}{263.887}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{438.953}{259.927}{pxsys}{10.9091}{186} 
\wordat{442.727}{259.927}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{449.370}{259.927}{zpl-Regular-lf-t1}{10.9090}{47.3021}{including}
\wordat{500.311}{259.927}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{79.370}{245.836}{zpl-Regular-lf-t1}{10.9090}{35.7382}{deleted}
\wordat{117.835}{245.836}{zpl-Regular-lf-t1}{10.9090}{28.2982}{zeros.}
\wordat{150.072}{245.836}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{171.061}{245.836}{zpl-Regular-lf-t1}{10.9090}{21.4255}{total}
\wordat{195.214}{245.836}{zpl-Regular-lf-t1}{10.9090}{45.4473}{rounding}
\wordat{243.388}{245.836}{zpl-Regular-lf-t1}{10.9090}{24.1091}{error}
\wordat{270.225}{245.836}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{280.752}{245.836}{zpl-Regular-lf-t1}{10.9090}{21.2727}{thus}
\glyphat{182.349}{219.130}{pxsys}{10.9091}{28} 
\glyphat{193.211}{217.494}{NewPXMI}{7.9701}{27} 
\glyphat{201.777}{230.890}{txexs}{11.4873}{213} 
\glyphat{201.569}{205.607}{NewPXMI}{7.9701}{49} 
\glyphat{205.658}{205.607}{pxsys}{7.9701}{20} 
\glyphat{211.627}{205.607}{NewPXMI}{7.9701}{47} 
\glyphat{220.716}{219.130}{NewPXMI}{10.9091}{53} 
\glyphat{223.829}{217.494}{NewPXMI}{7.9701}{68} 
\glyphat{229.157}{219.130}{pxsys}{10.9091}{185} 
\glyphat{233.041}{219.130}{NewPXMI}{10.9091}{49} 
\glyphat{238.637}{219.130}{pxsys}{10.9091}{186} 
\glyphat{245.444}{219.130}{pxsys}{10.9091}{20} 
\glyphat{256.648}{219.130}{NewPXMI}{10.9091}{47} 
\glyphat{266.462}{230.890}{txexs}{11.4873}{213} 
\glyphat{266.253}{205.607}{NewPXMI}{7.9701}{49} 
\glyphat{270.342}{205.607}{pxsys}{7.9701}{20} 
\glyphat{276.311}{205.607}{NewPXMI}{7.9701}{47} 
\glyphat{285.401}{219.130}{NewPXMI}{10.9091}{53} 
\glyphat{288.513}{217.494}{NewPXMI}{7.9701}{68} 
\glyphat{293.841}{219.130}{pxsys}{10.9091}{185} 
\glyphat{297.725}{219.130}{NewPXMI}{10.9091}{49} 
\glyphat{303.321}{219.130}{pxsys}{10.9091}{186} 
\glyphat{307.096}{219.130}{pxsys}{10.9091}{157} 
\glyphat{312.485}{219.130}{NewPXMI}{10.9091}{49} 
\glyphat{321.114}{219.130}{pxsys}{10.9091}{28} 
\glyphat{331.973}{217.494}{NewPXMI}{7.9701}{27} 
\glyphat{336.962}{217.494}{NewPXMI}{7.9701}{150} 
\glyphat{339.194}{217.494}{NewPXMI}{7.9701}{68} 
\glyphat{347.770}{219.130}{NewPXMI}{10.9091}{47} 
\glyphat{355.483}{219.130}{pxsys}{10.9091}{185} 
\wordat{359.257}{219.130}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{374.454}{219.130}{pxsys}{10.9091}{185} 
\wordat{378.228}{219.130}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{383.901}{219.130}{NewPXMI}{10.9091}{29} 
\glyphat{393.065}{219.130}{pxsys}{10.9091}{186} 
\glyphat{396.839}{219.130}{pxsys}{10.9091}{186} 
\glyphat{400.853}{223.636}{NewPXMI}{7.9701}{66} 
\glyphat{404.511}{223.636}{NewPXMI}{7.9701}{68} 
\glyphat{410.014}{219.130}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{184.128}{zpl-Regular-lf-t1}{10.9090}{12.7309}{By}
\wordat{94.828}{184.128}{zpl-Regular-lf-t1}{10.9090}{36.6109}{Lemma}
\wordat{134.166}{184.128}{zpl-Regular-lf-t1}{10.9090}{13.6364}{8.2}
\wordat{150.530}{184.128}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{168.552}{184.128}{zpl-Regular-lf-t1}{10.9090}{30.6546}{model}
\wordat{201.934}{184.128}{zpl-Regular-lf-t1}{10.9090}{15.3600}{tail}
\wordat{220.021}{184.128}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{230.548}{184.128}{zpl-Regular-lf-t1}{10.9090}{43.4728}{bounded}
\wordat{276.748}{184.128}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
}
\layer{
\glyphat{162.839}{152.633}{NewPXMI}{10.9091}{29} 
\glyphat{174.041}{164.393}{txexs}{11.4873}{213} 
\glyphat{173.900}{139.110}{NewPXMI}{7.9701}{49} 
\glyphat{178.156}{139.110}{NewPXMI_gnu}{7.9701}{55} 
\glyphat{183.823}{139.110}{NewPXMI}{7.9701}{47} 
\glyphat{194.108}{160.902}{NewPXMI}{10.9091}{53} 
\glyphat{197.220}{159.265}{NewPXMI}{7.9701}{68} 
\glyphat{202.548}{160.902}{pxsys}{10.9091}{185} 
\glyphat{206.432}{160.902}{NewPXMI}{10.9091}{49} 
\glyphat{212.028}{160.902}{pxsys}{10.9091}{186} 
\glyphat{199.152}{144.704}{NewPXMI}{10.9091}{49} 
\wordat{204.748}{147.857}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{220.028}{152.633}{pxsys}{10.9091}{20} 
\glyphat{231.232}{152.633}{NewPXMI}{10.9091}{29} 
\glyphat{242.211}{164.393}{txexs}{11.4873}{213} 
\glyphat{243.884}{139.281}{NewPXMI}{7.9701}{57} 
\glyphat{246.498}{139.281}{pxsys}{7.9701}{21} 
\wordat{252.308}{139.281}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\wordat{266.222}{160.018}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{260.421}{144.240}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{266.434}{147.741}{NewPXMI}{7.9701}{57} 
\glyphat{269.764}{144.240}{NewPXMI}{10.9091}{47} 
\glyphat{287.782}{164.393}{txexs}{11.4873}{213} 
\glyphat{280.570}{137.981}{NewPXMI}{7.9701}{49} 
\glyphat{284.659}{137.981}{pxsys}{7.9701}{20} 
\wordat{290.469}{137.981}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{294.880}{140.610}{NewPXMI}{6.0772}{57} 
\glyphat{296.873}{140.610}{pxsys}{6.0772}{184} 
\wordat{300.939}{140.610}{zpl-Regular-lf-t1}{6.0800}{3.0386}{1}
\glyphat{304.635}{137.981}{NewPXMI}{7.9701}{47} 
\glyphat{314.920}{160.902}{NewPXMI}{10.9091}{53} 
\glyphat{318.032}{159.265}{NewPXMI}{7.9701}{68} 
\glyphat{323.360}{160.902}{pxsys}{10.9091}{185} 
\glyphat{327.244}{160.902}{NewPXMI}{10.9091}{49} 
\glyphat{332.840}{160.902}{pxsys}{10.9091}{186} 
\glyphat{322.205}{145.149}{NewPXMI}{10.9091}{49} 
\glyphat{340.840}{152.633}{pxsys}{10.9091}{28} 
\glyphat{351.702}{150.996}{NewPXMI}{7.9701}{27} 
\glyphat{356.691}{150.996}{NewPXMI}{7.9701}{150} 
\glyphat{358.923}{150.996}{NewPXMI}{7.9701}{68} 
\glyphat{367.499}{152.633}{NewPXMI}{10.9091}{47} 
\glyphat{375.212}{152.633}{pxsys}{10.9091}{185} 
\wordat{378.986}{152.633}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{394.183}{152.633}{pxsys}{10.9091}{185} 
\wordat{397.957}{152.633}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{403.630}{152.633}{NewPXMI}{10.9091}{29} 
\glyphat{412.794}{152.633}{pxsys}{10.9091}{186} 
\glyphat{416.568}{152.633}{pxsys}{10.9091}{186} 
\glyphat{420.582}{157.138}{NewPXMI}{7.9701}{66} 
\glyphat{424.240}{157.138}{NewPXMI}{7.9701}{68} 
\glyphat{429.742}{152.633}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{116.056}{zpl-Regular-lf-t1}{10.9090}{28.6750}{These}
\wordat{111.323}{116.056}{zpl-Regular-lf-t1}{10.9090}{45.8110}{estimates}
\wordat{160.740}{116.056}{zpl-Regular-lf-t1}{10.9090}{30.6334}{justify}
\wordat{194.978}{116.056}{zpl-Regular-lf-t1}{10.9090}{41.4157}{absolute}
\wordat{240.010}{116.056}{zpl-Regular-lf-t1}{10.9090}{60.6214}{convergence}
\wordat{304.237}{116.056}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{326.692}{116.056}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{345.898}{116.056}{zpl-Regular-lf-t1}{10.9090}{57.8284}{interchange}
\wordat{407.331}{116.056}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{433.725}{116.056}{zpl-Regular-lf-t1}{10.9090}{59.4197}{expectation.}
\wordat{499.743}{116.056}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{79.370}{101.965}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{99.377}{101.965}{zpl-Regular-lf-t1}{10.9090}{44.2421}{indicator}
\wordat{148.025}{101.965}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{162.212}{101.965}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{172.073}{101.965}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{192.080}{101.965}{zpl-Regular-lf-t1}{10.9090}{31.2677}{model}
\wordat{227.754}{101.965}{zpl-Regular-lf-t1}{10.9090}{54.5571}{probability}
\wordat{286.717}{101.965}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{299.080}{101.965}{zpl-Regular-lf-t1}{10.9090}{34.3499}{exactly}
\glyphat{337.839}{101.965}{pxmiaX}{10.9091}{83} 
\glyphat{346.588}{101.965}{pxsys}{10.9091}{185} 
\glyphat{350.581}{101.965}{NewPXMI}{10.9091}{27} 
\glyphat{357.083}{101.965}{pxsys}{10.9091}{186} 
\wordat{360.857}{101.965}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{368.468}{101.965}{zpl-Regular-lf-t1}{10.9090}{39.0679}{proving}
\wordat{411.945}{101.965}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{415.578}{101.965}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.7}
\wordat{429.214}{101.965}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{437.254}{101.965}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{460.499}{101.965}{zpl-Regular-lf-t1}{10.9090}{55.4027}{completing}
\wordat{79.032}{87.874}{zpl-Regular-lf-t1}{10.9090}{43.3855}{Theorem}
\wordat{125.145}{87.874}{zpl-Regular-lf-t1}{10.9090}{7.7346}{C}
\wordat{132.879}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(508.599,87.874){\scalebox{0.9998}{$\square$}}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(179.441,754.195){\rule{3.985bp}{0.644bp}}
\put(209.623,708.301){\rule{37.582bp}{0.644bp}}
\put(288.643,708.301){\rule{6.393bp}{0.644bp}}
\put(334.431,708.301){\rule{28.142bp}{0.644bp}}
\put(346.613,376.137){\rule{9.382bp}{0.638bp}}
\put(192.471,155.267){\rule{23.331bp}{0.644bp}}
\put(260.421,155.267){\rule{17.056bp}{0.644bp}}
\put(313.283,155.267){\rule{23.331bp}{0.644bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(102.862,748.197){\hyperlink{sheet21}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(265.062,748.197){\hyperlink{sheet21}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(205.742,626.952){\hyperlink{sheet19}{\linkarea{\rule{15.901bp}{13.043bp}}}}
\put(123.221,556.127){\hyperlink{sheet3}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(496.222,284.746){\hyperlink{sheet3}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(133.170,180.055){\hyperlink{sheet20}{\linkarea{\rule{15.629bp}{13.043bp}}}}
\put(414.582,98.602){\hyperlink{sheet3}{\linkarea{\rule{15.628bp}{12.334bp}}}}
\put(124.148,86.643){\hyperlink{sheet3}{\linkarea{\rule{9.727bp}{10.202bp}}}}
}}
\finishsheet
\startsheet{23}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{23}
\wordat{79.370}{751.561}{zpl-Bold-lf-t1}{11.9550}{8.9664}{9.}
\wordat{94.553}{751.561}{zpl-Bold-lf-t1}{11.9550}{21.2563}{The}
\wordat{118.798}{751.561}{zpl-Bold-lf-t1}{11.9550}{25.8950}{joint}
\wordat{147.682}{751.561}{zpl-Bold-lf-t1}{11.9550}{65.9688}{distribution}
\wordat{216.640}{751.561}{zpl-Bold-lf-t1}{11.9550}{11.2977}{of}
\wordat{230.926}{751.561}{zpl-Bold-lf-t1}{11.9550}{25.8950}{local}
\wordat{259.810}{751.561}{zpl-Bold-lf-t1}{11.9550}{61.0791}{divisibility}
\wordat{323.878}{751.561}{zpl-Bold-lf-t1}{11.9550}{23.3604}{data}
\wordat{78.825}{730.496}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{97.864}{730.496}{zpl-Regular-lf-t1}{10.9090}{21.5535}{now}
\wordat{122.711}{730.496}{zpl-Regular-lf-t1}{10.9090}{27.1283}{allow}
\wordat{153.122}{730.496}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{172.016}{730.496}{zpl-Regular-lf-t1}{10.9090}{54.6572}{coefficients}
\wordat{229.967}{730.496}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{242.852}{730.496}{zpl-Regular-lf-t1}{10.9090}{26.8056}{move}
\wordat{272.952}{730.496}{zpl-Regular-lf-t1}{10.9090}{22.7776}{with}
\wordat{299.023}{730.496}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{317.917}{730.496}{zpl-Regular-lf-t1}{10.9090}{40.8260}{interval.}
\wordat{364.373}{730.496}{zpl-Regular-lf-t1}{10.9090}{50.4845}{Recording}
\wordat{418.151}{730.496}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{437.046}{730.496}{zpl-Regular-lf-t1}{10.9090}{50.4622}{exponents}
\wordat{490.790}{730.496}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{503.865}{730.496}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{79.370}{716.405}{zpl-Regular-lf-t1}{10.9090}{23.9496}{large}
\wordat{106.052}{716.405}{zpl-Regular-lf-t1}{10.9090}{32.3665}{square}
\wordat{141.141}{716.405}{zpl-Regular-lf-t1}{10.9090}{38.7719}{divisors}
\wordat{182.645}{716.405}{zpl-Regular-lf-t1}{10.9090}{31.0984}{would}
\wordat{216.466}{716.405}{zpl-Regular-lf-t1}{10.9090}{54.2829}{distinguish}
\wordat{273.481}{716.405}{zpl-Regular-lf-t1}{10.9090}{15.3251}{the}
\wordat{291.528}{716.405}{zpl-Regular-lf-t1}{10.9090}{54.7639}{exceptional}
\wordat{349.025}{716.405}{zpl-Regular-lf-t1}{10.9090}{39.1545}{samples}
\wordat{390.901}{716.405}{zpl-Regular-lf-t1}{10.9090}{9.5427}{in}
\wordat{403.177}{716.405}{zpl-Regular-lf-t1}{10.9090}{15.3251}{the}
\wordat{421.223}{716.405}{zpl-Regular-lf-t1}{10.9090}{40.7614}{example}
\wordat{464.718}{716.405}{zpl-Regular-lf-t1}{10.9090}{9.0289}{at}
\wordat{476.468}{716.405}{zpl-Regular-lf-t1}{10.9090}{15.3251}{the}
\wordat{494.526}{716.405}{zpl-Regular-lf-t1}{10.9090}{21.3808}{start}
\wordat{79.370}{702.314}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{92.022}{702.314}{zpl-Regular-lf-t1}{10.9090}{35.5294}{Section}
\wordat{130.433}{702.314}{zpl-Regular-lf-t1}{10.9090}{5.5636}{7}
\wordat{135.997}{702.314}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{143.152}{702.314}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{164.661}{702.314}{zpl-Regular-lf-t1}{10.9090}{33.7045}{correct}
\wordat{201.236}{702.314}{zpl-Regular-lf-t1}{10.9090}{57.7729}{comparison}
\wordat{261.891}{702.314}{zpl-Regular-lf-t1}{10.9090}{32.5473}{counts}
\wordat{297.309}{702.314}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{315.780}{702.314}{zpl-Regular-lf-t1}{10.9090}{25.4369}{same}
\wordat{344.099}{702.314}{zpl-Regular-lf-t1}{10.9090}{23.0557}{local}
\wordat{370.026}{702.314}{zpl-Regular-lf-t1}{10.9090}{31.2231}{events}
\wordat{404.120}{702.314}{zpl-Regular-lf-t1}{10.9090}{12.5516}{on}
\wordat{419.553}{702.314}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{438.025}{702.314}{zpl-Regular-lf-t1}{10.9090}{35.1399}{sample}
\wordat{476.035}{702.314}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{497.756}{702.314}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{510.341}{702.314}{zpl-Regular-lf-t1}{10.9090}{5.5637}{a}
\wordat{79.043}{688.223}{zpl-Regular-lf-t1}{10.9090}{38.4655}{product}
\wordat{120.236}{688.223}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{132.879}{688.223}{NewPXMI}{10.9091}{63} 
\wordat{138.879}{688.223}{zpl-Regular-lf-t1}{10.9090}{23.7709}{-adic}
\wordat{165.378}{688.223}{zpl-Regular-lf-t1}{10.9090}{53.4873}{probability}
\wordat{221.592}{688.223}{zpl-Regular-lf-t1}{10.9090}{34.0582}{spaces.}
\wordat{79.370}{663.480}{zpl-Bold-lf-t1}{10.9090}{16.3636}{9.1.}
\wordat{101.188}{663.480}{zpl-Bold-lf-t1}{10.9090}{19.3964}{The}
\wordat{123.312}{663.480}{zpl-Bold-lf-t1}{10.9090}{23.6291}{local}
\wordat{149.668}{663.480}{zpl-Bold-lf-t1}{10.9090}{21.3164}{data}
\wordat{79.370}{645.404}{zpl-Regular-lf-t1}{10.9090}{15.5554}{Let}
\glyphat{97.870}{645.404}{NewPXMI}{10.9091}{27} 
\wordat{103.935}{643.768}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{108.746}{645.404}{NewPXMI}{10.9091}{150} 
\glyphat{113.688}{645.404}{NewPXMI}{10.9091}{149} 
\glyphat{118.586}{645.404}{NewPXMI}{10.9091}{149} 
\glyphat{123.495}{645.404}{NewPXMI}{10.9091}{149} 
\glyphat{128.557}{645.404}{NewPXMI}{10.9091}{150} 
\glyphat{133.531}{645.404}{NewPXMI}{10.9091}{27} 
\glyphat{139.759}{643.768}{NewPXMI}{7.9701}{60} 
\wordat{149.583}{645.404}{zpl-Regular-lf-t1}{10.9090}{11.3370}{be}
\wordat{163.644}{645.404}{zpl-Regular-lf-t1}{10.9090}{44.8427}{primitive}
\wordat{211.222}{645.404}{zpl-Regular-lf-t1}{10.9090}{59.5962}{nonconstant}
\wordat{273.543}{645.404}{zpl-Regular-lf-t1}{10.9090}{37.5703}{integral}
\wordat{313.838}{645.404}{zpl-Regular-lf-t1}{10.9090}{60.2663}{polynomials}
\wordat{376.828}{645.404}{zpl-Regular-lf-t1}{10.9090}{9.6562}{of}
\wordat{389.209}{645.404}{zpl-Regular-lf-t1}{10.9090}{35.5929}{heights}
\wordat{427.537}{645.404}{zpl-Regular-lf-t1}{10.9090}{9.0740}{at}
\wordat{439.336}{645.404}{zpl-Regular-lf-t1}{10.9090}{23.7726}{most}
\glyphat{466.051}{645.404}{NewPXMI}{10.9091}{29} 
\glyphat{475.374}{649.364}{NewPXMI}{7.9701}{22} 
\wordat{484.432}{645.404}{zpl-Regular-lf-t1}{10.9090}{31.4734}{whose}
\wordat{79.043}{631.313}{zpl-Regular-lf-t1}{10.9090}{38.3116}{product}
\glyphat{120.300}{631.313}{NewPXMI}{10.9091}{27} 
\wordat{129.529}{631.313}{zpl-Regular-lf-t1}{10.9090}{7.7688}{is}
\wordat{140.025}{631.313}{zpl-Regular-lf-t1}{10.9090}{45.7110}{separable}
\wordat{188.463}{631.313}{zpl-Regular-lf-t1}{10.9090}{9.5507}{of}
\wordat{200.741}{631.313}{zpl-Regular-lf-t1}{10.9090}{32.7485}{degree}
}
\layer{
\glyphat{236.545}{631.313}{NewPXMI}{10.9091}{51} 
\glyphat{245.360}{631.313}{pxsys}{10.9091}{20} 
\glyphat{256.563}{631.313}{NewPXMI}{10.9091}{25} 
\wordat{265.591}{631.313}{zpl-Regular-lf-t1}{10.9090}{2.7164}{.}
\wordat{272.241}{631.313}{zpl-Regular-lf-t1}{10.9090}{15.3855}{Let}
\glyphat{290.359}{631.313}{pxsys}{10.9091}{83} 
\wordat{301.388}{631.313}{zpl-Regular-lf-t1}{10.9090}{11.2132}{be}
\wordat{315.328}{631.313}{zpl-Regular-lf-t1}{10.9090}{5.4327}{a}
\wordat{323.488}{631.313}{zpl-Regular-lf-t1}{10.9090}{24.8059}{finite}
\wordat{351.021}{631.313}{zpl-Regular-lf-t1}{10.9090}{13.3537}{set}
\wordat{367.102}{631.313}{zpl-Regular-lf-t1}{10.9090}{9.5508}{of}
\wordat{379.380}{631.313}{zpl-Regular-lf-t1}{10.9090}{33.3896}{primes}
\wordat{415.497}{631.313}{zpl-Regular-lf-t1}{10.9090}{51.0677}{containing}
\glyphat{469.183}{631.313}{pxmiaX}{10.9091}{6} 
\glyphat{476.656}{631.313}{pxsys}{10.9091}{185} 
\glyphat{480.648}{631.313}{NewPXMI}{10.9091}{27} 
\glyphat{487.150}{631.313}{pxsys}{10.9091}{186} 
\wordat{493.652}{631.313}{zpl-Regular-lf-t1}{10.9090}{22.2525}{with}
\glyphat{79.370}{625.267}{txexs}{11.4873}{206} 
\glyphat{90.464}{614.691}{NewPXMI}{7.9701}{63} 
\glyphat{94.848}{614.691}{pxsys}{7.9701}{50} 
\glyphat{99.661}{614.691}{pxsys}{7.9701}{83} 
\glyphat{108.370}{617.222}{NewPXMI}{10.9091}{63} 
\glyphat{118.461}{617.222}{pxsys}{10.9091}{20} 
\glyphat{130.723}{617.222}{NewPXMI}{10.9091}{29} 
\glyphat{140.045}{621.182}{NewPXMI}{7.9701}{23} 
\wordat{144.994}{619.962}{zpl-Regular-lf-t1}{6.0800}{3.0386}{0}
\wordat{149.029}{617.222}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{158.042}{617.222}{zpl-Regular-lf-t1}{10.9090}{24.3131}{Here}
\glyphat{186.061}{617.222}{NewPXMI}{10.9091}{25} 
\glyphat{195.421}{617.222}{NewPXMI}{10.9091}{150} 
\glyphat{200.406}{617.222}{NewPXMI}{10.9091}{22} 
\glyphat{208.719}{617.222}{NewPXMI}{10.9091}{150} 
\glyphat{213.694}{617.222}{NewPXMI}{10.9091}{23} 
\wordat{220.472}{615.586}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\wordat{228.446}{617.222}{zpl-Regular-lf-t1}{10.9090}{15.2889}{are}
\wordat{247.229}{617.222}{zpl-Regular-lf-t1}{10.9090}{27.1061}{fixed,}
\wordat{278.018}{617.222}{zpl-Regular-lf-t1}{10.9090}{27.5623}{while}
\glyphat{309.071}{617.222}{pxsys}{10.9091}{83} 
\wordat{320.864}{617.222}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{343.196}{617.222}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{358.719}{617.222}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{377.813}{617.222}{zpl-Regular-lf-t1}{10.9090}{61.0443}{polynomials}
\wordat{442.352}{617.222}{zpl-Regular-lf-t1}{10.9090}{21.1418}{may}
\wordat{466.976}{617.222}{zpl-Regular-lf-t1}{10.9090}{24.0794}{vary.}
\wordat{497.276}{617.222}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{79.370}{603.131}{zpl-Regular-lf-t1}{10.9090}{30.1056}{height}
\wordat{112.180}{603.131}{zpl-Regular-lf-t1}{10.9090}{30.9502}{bound}
\wordat{145.835}{603.131}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{166.646}{603.131}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{170.279}{603.131}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.5}
\wordat{183.915}{603.131}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{190.255}{603.131}{zpl-Regular-lf-t1}{10.9090}{31.6665}{ensure}
\wordat{224.626}{603.131}{zpl-Regular-lf-t1}{10.9090}{18.6984}{that}
\glyphat{246.037}{603.131}{pxsys}{10.9091}{83} 
\glyphat{257.372}{603.131}{pxmiaX}{10.9091}{61} 
\glyphat{267.593}{603.131}{pxmiaX}{10.9091}{6} 
\glyphat{275.066}{603.131}{pxsys}{10.9091}{185} 
\glyphat{279.059}{603.131}{NewPXMI}{10.9091}{27} 
\glyphat{285.561}{603.131}{pxsys}{10.9091}{186} 
\wordat{292.037}{603.131}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{302.386}{603.131}{zpl-Regular-lf-t1}{10.9090}{37.2686}{allowed}
\wordat{342.359}{603.131}{zpl-Regular-lf-t1}{10.9090}{13.4599}{for}
\wordat{358.524}{603.131}{zpl-Regular-lf-t1}{10.9090}{24.9312}{some}
\glyphat{386.379}{603.131}{NewPXMI}{10.9091}{23} 
\wordat{393.154}{601.494}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\wordat{400.344}{603.131}{zpl-Regular-lf-t1}{10.9090}{51.2309}{depending}
\wordat{454.280}{603.131}{zpl-Regular-lf-t1}{10.9090}{20.8473}{only}
\wordat{477.832}{603.131}{zpl-Regular-lf-t1}{10.9090}{12.0594}{on}
\glyphat{492.815}{603.131}{NewPXMI}{10.9091}{25} 
\glyphat{502.175}{603.131}{NewPXMI}{10.9091}{150} 
\glyphat{507.160}{603.131}{NewPXMI}{10.9091}{22} 
\wordat{515.142}{603.131}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{92.387}{589.040}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\glyphat{111.391}{589.040}{NewPXMI}{10.9091}{27} 
\glyphat{117.892}{589.040}{pxsys}{10.9091}{185} 
\glyphat{121.885}{589.040}{NewPXMI}{10.9091}{61} 
\glyphat{128.496}{589.040}{pxsys}{10.9091}{186} 
\glyphat{135.303}{589.040}{pxmiaX}{10.9091}{60} 
\wordat{145.634}{589.040}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{153.816}{589.040}{zpl-Regular-lf-t1}{10.9090}{11.9564}{let}
\glyphat{168.500}{589.040}{pxsys}{10.9091}{82} 
\glyphat{177.063}{589.040}{pxsys}{10.9091}{185} 
\glyphat{181.056}{589.040}{NewPXMI}{10.9091}{61} 
\glyphat{187.667}{589.040}{pxsys}{10.9091}{186} 
\wordat{194.169}{589.040}{zpl-Regular-lf-t1}{10.9090}{32.9673}{consist}
\wordat{229.864}{589.040}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{242.180}{589.040}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{260.202}{589.040}{zpl-Regular-lf-t1}{10.9090}{46.1455}{following}
\wordat{309.074}{589.040}{zpl-Regular-lf-t1}{10.9090}{58.6800}{coordinates.}
\wordat{85.839}{570.964}{zpl-Regular-lf-t1}{10.9090}{10.4400}{(i)}
\wordat{101.308}{570.964}{zpl-Regular-lf-t1}{10.9090}{11.6073}{At}
\glyphat{115.970}{570.964}{NewPXMI}{10.9091}{63} 
\glyphat{125.003}{570.964}{pxsys}{10.9091}{50} 
\glyphat{134.625}{570.964}{pxsys}{10.9091}{83} 
\wordat{145.654}{570.964}{zpl-Regular-lf-t1}{10.9090}{31.1455}{record}
\wordat{179.526}{570.964}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{197.548}{570.964}{zpl-Regular-lf-t1}{10.9090}{27.8400}{entire}
\wordat{228.116}{570.964}{zpl-Regular-lf-t1}{10.9090}{29.5091}{vector}
\glyphat{260.352}{570.964}{pxsys}{10.9091}{185} 
}
\layer{
\glyphat{264.236}{570.964}{NewPXMI}{10.9091}{69} 
\glyphat{270.251}{569.327}{NewPXMI}{7.9701}{63} 
\glyphat{275.133}{570.964}{pxsys}{10.9091}{185} 
\glyphat{279.126}{570.964}{NewPXMI}{10.9091}{27} 
\glyphat{285.430}{569.327}{NewPXMI}{7.9701}{56} 
\glyphat{288.542}{570.964}{pxsys}{10.9091}{185} 
\glyphat{292.535}{570.964}{NewPXMI}{10.9091}{61} 
\glyphat{299.146}{570.964}{pxsys}{10.9091}{186} 
\glyphat{302.920}{570.964}{pxsys}{10.9091}{186} 
\glyphat{306.695}{570.964}{pxsys}{10.9091}{186} 
\wordat{310.470}{569.327}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{314.455}{569.327}{pxsys}{7.9701}{20} 
\glyphat{320.504}{569.327}{NewPXMI}{7.9701}{56} 
\glyphat{323.119}{569.327}{pxsys}{7.9701}{20} 
\glyphat{329.088}{569.327}{NewPXMI}{7.9701}{60} 
\wordat{336.185}{570.964}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{341.640}{570.964}{zpl-Regular-lf-t1}{10.9090}{46.3746}{including}
\wordat{390.741}{570.964}{zpl-Regular-lf-t1}{10.9090}{20.9455}{zero}
\wordat{414.414}{570.964}{zpl-Regular-lf-t1}{10.9090}{35.1927}{entries.}
\wordat{82.665}{550.704}{zpl-Regular-lf-t1}{10.9090}{13.6145}{(ii)}
\wordat{101.308}{550.704}{zpl-Regular-lf-t1}{10.9090}{11.7692}{At}
\glyphat{116.130}{550.704}{NewPXMI}{10.9091}{63} 
\glyphat{125.163}{550.704}{pxmiaX}{10.9091}{56} 
\glyphat{134.348}{550.704}{pxsys}{10.9091}{83} 
\wordat{145.385}{550.704}{zpl-Regular-lf-t1}{10.9090}{24.7541}{leave}
\wordat{172.869}{550.704}{zpl-Regular-lf-t1}{10.9090}{15.4934}{the}
\wordat{191.092}{550.704}{zpl-Regular-lf-t1}{10.9090}{51.9946}{coordinate}
\wordat{245.816}{550.704}{zpl-Regular-lf-t1}{10.9090}{31.0089}{empty}
\wordat{279.554}{550.704}{zpl-Regular-lf-t1}{10.9090}{6.8958}{if}
\glyphat{289.943}{550.704}{NewPXMI}{10.9091}{57} 
\glyphat{296.554}{550.704}{pxmiaX}{10.9091}{61} 
\glyphat{306.994}{550.704}{NewPXMI}{10.9091}{69} 
\glyphat{313.019}{549.068}{NewPXMI}{7.9701}{63} 
\glyphat{317.901}{550.704}{pxsys}{10.9091}{185} 
\glyphat{321.894}{550.704}{NewPXMI}{10.9091}{27} 
\glyphat{328.396}{550.704}{pxsys}{10.9091}{185} 
\glyphat{332.388}{550.704}{NewPXMI}{10.9091}{61} 
\glyphat{338.999}{550.704}{pxsys}{10.9091}{186} 
\glyphat{342.774}{550.704}{pxsys}{10.9091}{186} 
\glyphat{349.810}{550.704}{NewPXMI_gnu}{10.9091}{53} 
\wordat{360.381}{550.704}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{365.839}{550.704}{zpl-Regular-lf-t1}{10.9090}{2.7627}{.}
\wordat{372.547}{550.704}{zpl-Regular-lf-t1}{10.9090}{51.1768}{Otherwise}
\wordat{426.453}{550.704}{zpl-Regular-lf-t1}{10.9090}{31.5504}{record}
\glyphat{461.500}{550.704}{NewPXMI}{10.9091}{57} 
\wordat{465.078}{550.704}{zpl-Regular-lf-t1}{10.9090}{2.7627}{,}
\wordat{470.570}{550.704}{zpl-Regular-lf-t1}{10.9090}{15.4934}{the}
\wordat{488.793}{550.704}{zpl-Regular-lf-t1}{10.9090}{27.3952}{index}
\glyphat{102.061}{536.613}{NewPXMI}{10.9091}{56} 
\wordat{108.703}{536.613}{zpl-Regular-lf-t1}{10.9090}{22.8443}{such}
\wordat{134.607}{536.613}{zpl-Regular-lf-t1}{10.9090}{19.4616}{that}
\glyphat{157.461}{536.613}{NewPXMI}{10.9091}{63} 
\glyphat{166.963}{536.613}{pxsys}{10.9091}{106} 
\glyphat{173.836}{536.613}{NewPXMI}{10.9091}{27} 
\glyphat{180.144}{534.977}{NewPXMI}{7.9701}{56} 
\glyphat{183.256}{536.613}{pxsys}{10.9091}{185} 
\glyphat{187.249}{536.613}{NewPXMI}{10.9091}{61} 
\glyphat{193.860}{536.613}{pxsys}{10.9091}{186} 
\wordat{197.634}{536.613}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{203.565}{536.613}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{225.685}{536.613}{NewPXMI}{10.9091}{61} 
\wordat{235.329}{536.613}{zpl-Regular-lf-t1}{10.9090}{22.2546}{mod}
\glyphat{260.943}{536.613}{NewPXMI}{10.9091}{63} 
\glyphat{267.496}{540.573}{NewPXMI}{7.9701}{57} 
\wordat{270.609}{536.613}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{278.342}{536.613}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{300.030}{536.613}{zpl-Regular-lf-t1}{10.9090}{27.5845}{index}
\wordat{330.674}{536.613}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{341.701}{536.613}{zpl-Regular-lf-t1}{10.9090}{37.4767}{unique,}
\wordat{382.327}{536.613}{zpl-Regular-lf-t1}{10.9090}{24.7025}{since}
\wordat{410.089}{536.613}{zpl-Regular-lf-t1}{10.9090}{18.5492}{two}
\wordat{431.699}{536.613}{zpl-Regular-lf-t1}{10.9090}{32.8143}{factors}
\wordat{467.573}{536.613}{zpl-Regular-lf-t1}{10.9090}{48.3369}{vanishing}
\wordat{101.734}{522.522}{zpl-Regular-lf-t1}{10.9090}{37.9637}{modulo}
\glyphat{142.752}{522.522}{NewPXMI}{10.9091}{63} 
\wordat{151.480}{522.522}{zpl-Regular-lf-t1}{10.9090}{31.0364}{would}
\wordat{185.243}{522.522}{zpl-Regular-lf-t1}{10.9090}{20.1927}{give}
\wordat{208.163}{522.522}{zpl-Regular-lf-t1}{10.9090}{5.4545}{a}
\wordat{216.345}{522.522}{zpl-Regular-lf-t1}{10.9090}{41.0727}{multiple}
\wordat{260.145}{522.522}{zpl-Regular-lf-t1}{10.9090}{22.3418}{root.}
\wordat{79.370}{504.446}{zpl-Regular-lf-t1}{10.9090}{32.4805}{Define}
\glyphat{114.850}{504.446}{pxsys}{10.9091}{82} 
\glyphat{123.414}{508.406}{pxsys}{7.9701}{3} 
\wordat{130.012}{504.446}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{145.023}{504.446}{zpl-Regular-lf-t1}{10.9090}{31.2788}{taking}
\wordat{179.306}{504.446}{zpl-Regular-lf-t1}{10.9090}{62.5687}{independent}
\wordat{244.868}{504.446}{zpl-Regular-lf-t1}{10.9090}{68.5329}{Haar-uniform}
\glyphat{316.508}{504.446}{NewPXMI}{10.9091}{67} 
\glyphat{320.598}{502.810}{NewPXMI}{7.9701}{63} 
\glyphat{328.888}{504.446}{pxsys}{10.9091}{50} 
\glyphat{338.889}{504.446}{txmiaSTbb}{11.4873}{90} 
\glyphat{346.140}{502.810}{NewPXMI}{7.9701}{63} 
\wordat{354.021}{504.446}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{375.864}{504.446}{zpl-Regular-lf-t1}{10.9090}{27.3286}{using}
\glyphat{406.296}{504.446}{NewPXMI}{10.9091}{67} 
\glyphat{410.386}{502.810}{NewPXMI}{7.9701}{63} 
\wordat{418.267}{504.446}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{435.281}{504.446}{zpl-Regular-lf-t1}{10.9090}{27.1505}{every}
\wordat{465.424}{504.446}{zpl-Regular-lf-t1}{10.9090}{28.0964}{factor}
\wordat{496.514}{504.446}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
}
\layer{
\glyphat{509.033}{504.446}{NewPXMI}{10.9091}{63} 
\wordat{515.033}{504.446}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{78.945}{490.355}{zpl-Regular-lf-t1}{10.9090}{35.9745}{Almost}
\wordat{117.913}{490.355}{zpl-Regular-lf-t1}{10.9090}{30.2996}{surely}
\wordat{151.206}{490.355}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{169.788}{490.355}{zpl-Regular-lf-t1}{10.9090}{31.7684}{record}
\wordat{204.550}{490.355}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{224.290}{490.355}{zpl-Regular-lf-t1}{10.9090}{25.4036}{finite}
\wordat{252.686}{490.355}{zpl-Regular-lf-t1}{10.9090}{38.9010}{support}
\wordat{294.569}{490.355}{zpl-Regular-lf-t1}{10.9090}{36.4975}{outside}
\glyphat{334.058}{490.355}{pxsys}{10.9091}{83} 
\wordat{342.359}{490.355}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{348.190}{490.355}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\glyphat{363.195}{498.400}{txexs}{11.4873}{205} 
\glyphat{372.717}{487.824}{NewPXMI}{7.9701}{63} 
\glyphat{379.635}{490.355}{NewPXMI}{10.9091}{25} 
\glyphat{388.668}{490.355}{pxsys}{10.9091}{157} 
\glyphat{394.275}{490.355}{NewPXMI}{10.9091}{63} 
\wordat{400.275}{494.315}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{408.380}{490.355}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{419.311}{490.355}{pxsys}{10.9091}{49} 
\wordat{429.106}{490.355}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{434.937}{490.355}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{456.768}{490.355}{zpl-Regular-lf-t1}{10.9090}{25.3257}{there}
\wordat{485.076}{490.355}{zpl-Regular-lf-t1}{10.9090}{15.2888}{are}
\wordat{503.358}{490.355}{zpl-Regular-lf-t1}{10.9090}{12.5515}{no}
\wordat{79.370}{476.264}{zpl-Regular-lf-t1}{10.9090}{20.9455}{zero}
\wordat{103.043}{476.264}{zpl-Regular-lf-t1}{10.9090}{33.6218}{values.}
\wordat{140.603}{476.264}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{161.592}{476.264}{zpl-Regular-lf-t1}{10.9090}{26.7055}{space}
\wordat{191.025}{476.264}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{203.341}{476.264}{zpl-Regular-lf-t1}{10.9090}{22.3964}{such}
\wordat{228.465}{476.264}{zpl-Regular-lf-t1}{10.9090}{35.7710}{records}
\wordat{266.963}{476.264}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{277.490}{476.264}{zpl-Regular-lf-t1}{10.9090}{49.8982}{countable.}
\wordat{79.010}{454.818}{zpl-Bold-lf-t1}{10.9090}{44.8582}{Theorem}
\wordat{126.595}{454.818}{zpl-Bold-lf-t1}{10.9090}{16.3636}{9.1.}
\wordat{147.868}{454.818}{zpl-Italic-lf-t1}{10.9090}{14.8255}{For}
\wordat{165.421}{454.818}{zpl-Italic-lf-t1}{10.9090}{16.2000}{any}
\glyphat{184.676}{454.818}{NewPXMI_gnu}{10.9091}{17} 
\glyphat{193.436}{454.818}{NewPXMI_gnu}{10.9091}{55} 
\wordat{204.006}{454.818}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{209.461}{454.818}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{181.776}{421.531}{zpl-Regular-lf-t1}{10.9090}{17.7600}{sup}
\glyphat{180.976}{410.496}{pxsys}{7.9701}{106} 
\glyphat{183.845}{410.496}{NewPXMI}{7.9701}{54} 
\glyphat{188.229}{410.496}{pxsys}{7.9701}{106} 
\glyphat{190.540}{410.496}{pxsys}{7.9701}{20} 
\wordat{196.350}{410.496}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{202.153}{441.723}{txexs}{11.4873}{12} 
\glyphat{202.153}{434.829}{txexs}{11.4873}{12} 
\glyphat{202.153}{427.934}{txexs}{11.4873}{12} 
\glyphat{202.153}{421.040}{txexs}{11.4873}{12} 
\glyphat{202.153}{414.145}{txexs}{11.4873}{12} 
\glyphat{209.751}{433.291}{txexs}{11.4873}{213} 
\glyphat{224.947}{430.214}{pxsys}{7.9701}{48} 
\wordat{203.625}{408.179}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{207.610}{408.179}{pxsys}{7.9701}{20} 
\glyphat{213.580}{408.179}{NewPXMI}{7.9701}{61} 
\glyphat{218.410}{408.179}{pxsys}{7.9701}{20} 
\glyphat{224.379}{408.179}{NewPXMI}{7.9701}{29} 
\glyphat{233.656}{421.531}{NewPXMI}{10.9091}{54} 
\glyphat{239.656}{421.531}{pxsys}{10.9091}{185} 
\glyphat{243.431}{421.531}{pxsys}{10.9091}{82} 
\glyphat{251.994}{421.531}{pxsys}{10.9091}{185} 
\glyphat{255.987}{421.531}{NewPXMI}{10.9091}{61} 
\glyphat{262.598}{421.531}{pxsys}{10.9091}{186} 
\glyphat{266.372}{421.531}{pxsys}{10.9091}{186} 
\glyphat{272.569}{421.531}{pxsys}{10.9091}{0} 
\glyphat{282.507}{421.531}{NewPXMI}{10.9091}{29} 
\glyphat{293.498}{421.531}{txmiaSTbb}{11.4873}{69} 
\glyphat{301.270}{421.531}{NewPXMI}{10.9091}{54} 
\glyphat{307.270}{421.531}{pxsys}{10.9091}{185} 
\glyphat{311.044}{421.531}{pxsys}{10.9091}{82} 
\glyphat{319.609}{426.036}{pxsys}{7.9701}{3} 
\glyphat{323.208}{421.531}{pxsys}{10.9091}{186} 
\glyphat{326.982}{441.723}{txexs}{11.4873}{12} 
\glyphat{326.982}{434.829}{txexs}{11.4873}{12} 
\glyphat{326.982}{427.934}{txexs}{11.4873}{12} 
\glyphat{326.982}{421.040}{txexs}{11.4873}{12} 
\glyphat{326.982}{414.145}{txexs}{11.4873}{12} 
\glyphat{332.674}{421.531}{pxsys}{10.9091}{28} 
\glyphat{343.535}{419.894}{NewPXMI}{7.9701}{25} 
\glyphat{350.373}{419.894}{NewPXMI}{7.9701}{150} 
\glyphat{352.685}{419.894}{NewPXMI}{7.9701}{22} 
\glyphat{358.758}{419.894}{NewPXMI}{7.9701}{150} 
\glyphat{361.069}{419.894}{NewPXMI}{7.9701}{23} 
\wordat{366.019}{418.675}{zpl-Regular-lf-t1}{6.0800}{3.0386}{0}
\glyphat{369.795}{419.894}{NewPXMI}{7.9701}{150} 
\glyphat{372.186}{419.894}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{379.949}{421.531}{NewPXMI}{10.9091}{29} 
\wordat{389.113}{426.036}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{393.098}{426.036}{pxsys}{7.9701}{157} 
\wordat{396.956}{426.036}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{400.941}{426.036}{pxsys}{7.9701}{184} 
\glyphat{406.512}{426.036}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{411.354}{421.531}{NewPXMI}{10.9091}{150} 
\wordat{496.096}{421.531}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(9.1)}
\wordat{79.370}{388.153}{zpl-Italic-lf-t1}{10.9090}{26.3049}{where}
\glyphat{109.988}{388.153}{NewPXMI}{10.9091}{54} 
}
\layer{
\wordat{119.532}{388.153}{zpl-Italic-lf-t1}{10.9090}{29.1312}{ranges}
\wordat{152.202}{388.153}{zpl-Italic-lf-t1}{10.9090}{19.0054}{over}
\wordat{174.746}{388.153}{zpl-Italic-lf-t1}{10.9090}{40.2696}{arbitrary}
\wordat{218.565}{388.153}{zpl-Italic-lf-t1}{10.9090}{36.3974}{complex}
\wordat{258.512}{388.153}{zpl-Italic-lf-t1}{10.9090}{42.2503}{functions}
\wordat{304.301}{388.153}{zpl-Italic-lf-t1}{10.9090}{8.0339}{of}
\wordat{315.884}{388.153}{zpl-Italic-lf-t1}{10.9090}{13.3194}{the}
\wordat{332.753}{388.153}{zpl-Italic-lf-t1}{10.9090}{15.4669}{full}
\wordat{351.758}{388.153}{zpl-Italic-lf-t1}{10.9090}{30.1995}{record.}
\wordat{388.345}{388.153}{zpl-Italic-lf-t1}{10.9090}{16.6909}{The}
\wordat{408.585}{388.153}{zpl-Italic-lf-t1}{10.9090}{40.6925}{exponent}
\wordat{452.823}{388.153}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{458.278}{388.153}{pxsys}{10.9091}{157} 
\wordat{463.558}{388.153}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{472.556}{388.153}{zpl-Italic-lf-t1}{10.9090}{30.3219}{cannot}
\wordat{506.427}{388.153}{zpl-Italic-lf-t1}{10.9090}{9.4804}{be}
\wordat{79.370}{374.062}{zpl-Italic-lf-t1}{10.9090}{41.1382}{decreased}
\wordat{123.235}{374.062}{zpl-Italic-lf-t1}{10.9090}{43.8218}{uniformly}
\wordat{169.785}{374.062}{zpl-Italic-lf-t1}{10.9090}{18.6218}{over}
\wordat{191.134}{374.062}{zpl-Italic-lf-t1}{10.9090}{13.0582}{the}
\wordat{206.919}{374.062}{zpl-Italic-lf-t1}{10.9090}{33.1637}{allowed}
\wordat{242.810}{374.062}{zpl-Italic-lf-t1}{10.9090}{18.6109}{data}
\wordat{264.148}{374.062}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\wordat{283.239}{374.062}{zpl-Italic-lf-t1}{10.9090}{22.2873}{tests,}
\wordat{308.254}{374.062}{zpl-Italic-lf-t1}{10.9090}{19.8437}{even}
\wordat{330.825}{374.062}{zpl-Italic-lf-t1}{10.9090}{11.9564}{for}
\glyphat{345.727}{374.062}{NewPXMI}{10.9091}{27} 
\glyphat{352.228}{374.062}{pxsys}{10.9091}{185} 
\glyphat{355.785}{374.062}{NewPXMI}{10.9091}{41} 
\glyphat{363.148}{374.062}{pxsys}{10.9091}{186} 
\glyphat{369.956}{374.062}{pxmiaX}{10.9091}{61} 
\glyphat{380.068}{374.062}{NewPXMI}{10.9091}{41} 
\wordat{387.432}{374.062}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{354.301}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{105.784}{354.301}{zpl-Regular-lf-t1}{10.9090}{48.3592}{particular}
\wordat{157.326}{354.301}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{178.379}{354.301}{zpl-Regular-lf-t1}{10.9090}{21.1418}{may}
\wordat{202.703}{354.301}{zpl-Regular-lf-t1}{10.9090}{17.1360}{test}
\wordat{223.021}{354.301}{zpl-Regular-lf-t1}{10.9090}{41.0708}{whether}
\wordat{267.274}{354.301}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\glyphat{292.977}{354.301}{NewPXMI}{10.9091}{27} 
\glyphat{299.281}{352.664}{NewPXMI}{7.9701}{56} 
\glyphat{302.394}{354.301}{pxsys}{10.9091}{185} 
\glyphat{306.387}{354.301}{NewPXMI}{10.9091}{61} 
\glyphat{312.998}{354.301}{pxsys}{10.9091}{186} 
\wordat{319.949}{354.301}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{331.076}{354.301}{zpl-Regular-lf-t1}{10.9090}{54.4902}{squarefree,}
\wordat{388.860}{354.301}{zpl-Regular-lf-t1}{10.9090}{10.4708}{or}
\wordat{402.513}{354.301}{zpl-Regular-lf-t1}{10.9090}{41.0708}{whether}
\wordat{446.767}{354.301}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{465.538}{354.301}{zpl-Regular-lf-t1}{10.9090}{39.2348}{product}
\wordat{507.944}{354.301}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{79.370}{340.210}{zpl-Regular-lf-t1}{10.9090}{54.2766}{squarefree.}
\wordat{137.581}{340.210}{zpl-Regular-lf-t1}{10.9090}{18.5540}{The}
\wordat{158.862}{340.210}{zpl-Regular-lf-t1}{10.9090}{18.4764}{two}
\wordat{180.065}{340.210}{zpl-Regular-lf-t1}{10.9090}{31.0896}{events}
\wordat{213.881}{340.210}{zpl-Regular-lf-t1}{10.9090}{16.9137}{can}
\wordat{233.521}{340.210}{zpl-Regular-lf-t1}{10.9090}{26.4234}{differ}
\wordat{262.671}{340.210}{zpl-Regular-lf-t1}{10.9090}{9.1551}{at}
\wordat{274.553}{340.210}{zpl-Regular-lf-t1}{10.9090}{34.0601}{primes}
\wordat{311.340}{340.210}{zpl-Regular-lf-t1}{10.9090}{9.6760}{in}
\glyphat{323.737}{340.210}{pxsys}{10.9091}{83} 
\wordat{332.039}{340.210}{zpl-Regular-lf-t1}{10.9090}{2.7709}{.}
\wordat{338.745}{340.210}{zpl-Regular-lf-t1}{10.9090}{18.5540}{The}
\wordat{360.025}{340.210}{zpl-Regular-lf-t1}{10.9090}{25.3372}{same}
\wordat{388.089}{340.210}{zpl-Regular-lf-t1}{10.9090}{32.0871}{bound}
\wordat{422.903}{340.210}{zpl-Regular-lf-t1}{10.9090}{37.7842}{permits}
\wordat{463.402}{340.210}{zpl-Regular-lf-t1}{10.9090}{21.7794}{tests}
\wordat{487.897}{340.210}{zpl-Regular-lf-t1}{10.9090}{9.7425}{of}
\wordat{500.366}{340.210}{zpl-Regular-lf-t1}{10.9090}{15.5393}{the}
\wordat{79.370}{326.119}{zpl-Regular-lf-t1}{10.9090}{44.7273}{identities}
\wordat{126.825}{326.119}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{139.141}{326.119}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{157.163}{326.119}{zpl-Regular-lf-t1}{10.9090}{24.2400}{roots}
\wordat{184.130}{326.119}{zpl-Regular-lf-t1}{10.9090}{35.3128}{visited,}
\wordat{222.170}{326.119}{zpl-Regular-lf-t1}{10.9090}{22.4182}{even}
\wordat{247.316}{326.119}{zpl-Regular-lf-t1}{10.9090}{27.0218}{when}
\wordat{277.065}{326.119}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{295.087}{326.119}{zpl-Regular-lf-t1}{10.9090}{16.8000}{test}
\wordat{314.614}{326.119}{zpl-Regular-lf-t1}{10.9090}{28.6255}{varies}
\wordat{345.967}{326.119}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\glyphat{371.254}{326.119}{NewPXMI}{10.9091}{29} 
\wordat{380.418}{326.119}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{312.028}{zpl-Regular-lf-t1}{10.9090}{9.9854}{In}
\wordat{105.089}{312.028}{zpl-Regular-lf-t1}{10.9090}{15.2334}{the}
\wordat{123.049}{312.028}{zpl-Regular-lf-t1}{10.9090}{29.0216}{proof,}
\glyphat{155.007}{312.028}{NewPXMI}{10.9091}{29} 
\glyphat{164.410}{315.988}{NewPXMI}{7.9701}{62} 
\glyphat{168.347}{315.988}{pxsys}{7.9701}{185} 
\wordat{171.105}{315.988}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{175.090}{315.988}{pxsys}{7.9701}{186} 
\wordat{181.066}{312.028}{zpl-Regular-lf-t1}{10.9090}{37.2903}{denotes}
\wordat{221.073}{312.028}{zpl-Regular-lf-t1}{10.9090}{5.4327}{a}
\wordat{229.233}{312.028}{zpl-Regular-lf-t1}{10.9090}{31.4555}{bound}
\glyphat{263.622}{312.028}{NewPXMI}{10.9091}{36} 
\glyphat{272.596}{310.391}{NewPXMI}{7.9701}{25} 
\glyphat{279.434}{310.391}{NewPXMI}{7.9701}{150} 
\glyphat{281.746}{310.391}{NewPXMI}{7.9701}{22} 
\glyphat{287.819}{310.391}{NewPXMI}{7.9701}{150} 
\glyphat{290.130}{310.391}{NewPXMI}{7.9701}{23} 
}
\layer{
\wordat{295.080}{309.172}{zpl-Regular-lf-t1}{6.0800}{3.0386}{0}
\glyphat{298.855}{310.391}{NewPXMI}{7.9701}{150} 
\glyphat{301.246}{310.391}{NewPXMI_gnu}{7.9701}{16} 
\glyphat{305.953}{312.028}{pxsys}{10.9091}{185} 
\glyphat{309.946}{312.028}{NewPXMI}{10.9091}{29} 
\glyphat{319.348}{315.988}{NewPXMI_gnu}{7.9701}{16} 
\glyphat{324.055}{312.028}{pxsys}{10.9091}{186} 
\wordat{330.549}{312.028}{zpl-Regular-lf-t1}{10.9090}{13.6796}{for}
\wordat{346.945}{312.028}{zpl-Regular-lf-t1}{10.9090}{26.5009}{every}
\glyphat{376.495}{312.028}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{385.517}{312.028}{NewPXMI_gnu}{10.9091}{55} 
\wordat{396.088}{312.028}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{401.537}{312.028}{zpl-Regular-lf-t1}{10.9090}{2.7164}{.}
\wordat{408.187}{312.028}{zpl-Regular-lf-t1}{10.9090}{12.6800}{By}
\wordat{423.594}{312.028}{zpl-Regular-lf-t1}{10.9090}{36.6710}{Gauss\char39{}s}
\wordat{462.992}{312.028}{zpl-Regular-lf-t1}{10.9090}{32.9876}{lemma}
\glyphat{498.915}{312.028}{NewPXMI}{10.9091}{27} 
\wordat{508.137}{312.028}{zpl-Regular-lf-t1}{10.9090}{7.7688}{is}
\wordat{79.043}{297.937}{zpl-Regular-lf-t1}{10.9090}{47.2582}{primitive.}
\wordat{130.239}{297.937}{zpl-Regular-lf-t1}{10.9090}{43.1237}{Products}
\wordat{176.090}{297.937}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{188.407}{297.937}{zpl-Regular-lf-t1}{10.9090}{53.5855}{coefficients}
\wordat{244.720}{297.937}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{265.916}{297.937}{zpl-Regular-lf-t1}{10.9090}{30.8946}{values}
\wordat{299.538}{297.937}{zpl-Regular-lf-t1}{10.9090}{20.1927}{give}
\wordat{210.685}{274.731}{zpl-Regular-lf-t1}{10.9090}{9.9055}{ht}
\glyphat{220.590}{274.731}{pxsys}{10.9091}{185} 
\glyphat{224.583}{274.731}{NewPXMI}{10.9091}{27} 
\glyphat{231.085}{274.731}{pxsys}{10.9091}{186} 
\glyphat{237.892}{274.731}{pxsys}{10.9091}{20} 
\glyphat{249.096}{274.731}{NewPXMI}{10.9091}{29} 
\glyphat{258.414}{279.237}{NewPXMI}{7.9701}{24} 
\wordat{263.889}{278.017}{zpl-Regular-lf-t1}{6.0800}{3.0386}{0}
\glyphat{268.252}{274.731}{NewPXMI}{10.9091}{150} 
\wordat{298.197}{274.731}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\wordat{294.833}{267.091}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{298.818}{267.091}{pxsys}{7.9701}{20} 
\glyphat{304.788}{267.091}{NewPXMI}{7.9701}{61} 
\glyphat{309.618}{267.091}{pxsys}{7.9701}{20} 
\glyphat{315.587}{267.091}{NewPXMI}{7.9701}{29} 
\glyphat{324.100}{274.731}{pxsys}{10.9091}{106} 
\glyphat{327.482}{274.731}{NewPXMI}{10.9091}{27} 
\glyphat{333.984}{274.731}{pxsys}{10.9091}{185} 
\glyphat{337.976}{274.731}{NewPXMI}{10.9091}{61} 
\glyphat{344.587}{274.731}{pxsys}{10.9091}{186} 
\glyphat{348.362}{274.731}{pxsys}{10.9091}{106} 
\glyphat{354.558}{274.731}{pxsys}{10.9091}{20} 
\glyphat{365.762}{274.731}{NewPXMI}{10.9091}{29} 
\glyphat{375.080}{279.237}{NewPXMI}{7.9701}{24} 
\wordat{380.556}{278.017}{zpl-Regular-lf-t1}{6.0800}{3.0386}{0}
\wordat{496.095}{274.731}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(9.2)}
\wordat{78.912}{247.064}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\glyphat{104.199}{247.064}{NewPXMI}{10.9091}{24} 
\wordat{111.694}{245.428}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{119.207}{247.064}{pxmiaX}{10.9091}{61} 
\glyphat{129.756}{247.064}{NewPXMI}{10.9091}{24} 
\wordat{137.248}{245.428}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{141.731}{247.064}{pxsys}{10.9091}{185} 
\glyphat{145.724}{247.064}{NewPXMI}{10.9091}{25} 
\glyphat{155.084}{247.064}{NewPXMI}{10.9091}{150} 
\glyphat{160.069}{247.064}{NewPXMI}{10.9091}{22} 
\glyphat{168.055}{247.064}{pxsys}{10.9091}{186} 
\wordat{171.829}{247.064}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{222.322}{zpl-Bold-lf-t1}{10.9090}{16.3636}{9.2.}
\wordat{101.188}{222.322}{zpl-Bold-lf-t1}{10.9090}{27.8837}{Good}
\wordat{131.799}{222.322}{zpl-Bold-lf-t1}{10.9090}{34.7564}{primes}
\wordat{79.032}{204.246}{zpl-Regular-lf-t1}{10.9090}{58.2444}{Temporarily}
\wordat{140.009}{204.246}{zpl-Regular-lf-t1}{10.9090}{12.1068}{fix}
\wordat{154.837}{204.246}{zpl-Regular-lf-t1}{10.9090}{15.1416}{the}
\wordat{172.711}{204.246}{zpl-Regular-lf-t1}{10.9090}{55.3932}{coordinates}
\glyphat{230.934}{204.246}{NewPXMI}{10.9091}{49} 
\wordat{239.256}{204.246}{zpl-Regular-lf-t1}{10.9090}{8.9208}{at}
\glyphat{250.903}{204.246}{pxsys}{10.9091}{83} 
\wordat{259.205}{204.246}{zpl-Regular-lf-t1}{10.9090}{2.7000}{.}
\wordat{265.847}{204.246}{zpl-Regular-lf-t1}{10.9090}{11.4804}{At}
\wordat{280.060}{204.246}{zpl-Regular-lf-t1}{10.9090}{5.4000}{a}
\wordat{288.181}{204.246}{zpl-Regular-lf-t1}{10.9090}{24.3972}{good}
\wordat{315.300}{204.246}{zpl-Regular-lf-t1}{10.9090}{28.6092}{prime}
\wordat{346.642}{204.246}{zpl-Regular-lf-t1}{10.9090}{35.4241}{outside}
\glyphat{384.788}{204.246}{pxsys}{10.9091}{83} 
\wordat{395.815}{204.246}{zpl-Regular-lf-t1}{10.9090}{15.1416}{the}
\wordat{413.689}{204.246}{zpl-Regular-lf-t1}{10.9090}{23.9868}{roots}
\wordat{440.408}{204.246}{zpl-Regular-lf-t1}{10.9090}{37.5841}{modulo}
\glyphat{481.043}{204.246}{NewPXMI}{10.9091}{63} 
\wordat{487.043}{208.206}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{494.252}{204.246}{zpl-Regular-lf-t1}{10.9090}{21.6540}{each}
\wordat{79.370}{190.155}{zpl-Regular-lf-t1}{10.9090}{13.9202}{lift}
\wordat{96.640}{190.155}{zpl-Regular-lf-t1}{10.9090}{43.8526}{uniquely}
\wordat{143.853}{190.155}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{156.794}{190.155}{zpl-Regular-lf-t1}{10.9090}{27.1506}{every}
\wordat{187.305}{190.155}{zpl-Regular-lf-t1}{10.9090}{32.1022}{higher}
\wordat{222.756}{190.155}{zpl-Regular-lf-t1}{10.9090}{46.8570}{modulus.}
\wordat{275.444}{190.155}{zpl-Regular-lf-t1}{10.9090}{8.6570}{A}
\wordat{287.461}{190.155}{zpl-Regular-lf-t1}{10.9090}{22.6996}{state}
\wordat{313.510}{190.155}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{326.652}{190.155}{zpl-Regular-lf-t1}{10.9090}{45.7442}{exponent}
\glyphat{376.517}{190.155}{NewPXMI}{10.9091}{57} 
\glyphat{384.230}{190.155}{NewPXMI_gnu}{10.9091}{55} 
\wordat{395.673}{190.155}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{404.481}{190.155}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
}
\layer{
\wordat{424.599}{190.155}{zpl-Regular-lf-t1}{10.9090}{10.2816}{as}
\wordat{438.230}{190.155}{zpl-Regular-lf-t1}{10.9090}{58.7186}{predecessor}
\wordat{500.309}{190.155}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{79.370}{176.064}{zpl-Regular-lf-t1}{10.9090}{47.4514}{reduction}
\wordat{129.562}{176.064}{zpl-Regular-lf-t1}{10.9090}{9.7521}{of}
\wordat{142.043}{176.064}{zpl-Regular-lf-t1}{10.9090}{19.4044}{that}
\wordat{164.188}{176.064}{zpl-Regular-lf-t1}{10.9090}{22.6329}{state}
\wordat{189.550}{176.064}{zpl-Regular-lf-t1}{10.9090}{9.5746}{to}
\wordat{201.854}{176.064}{zpl-Regular-lf-t1}{10.9090}{45.6097}{exponent}
\glyphat{250.965}{176.064}{NewPXMI}{10.9091}{57} 
\glyphat{256.976}{176.064}{pxsys}{10.9091}{0} 
\wordat{266.696}{176.064}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{272.154}{176.064}{zpl-Regular-lf-t1}{10.9090}{2.7737}{.}
\wordat{278.888}{176.064}{zpl-Regular-lf-t1}{10.9090}{18.5723}{The}
\wordat{300.201}{176.064}{zpl-Regular-lf-t1}{10.9090}{58.5460}{predecessor}
\wordat{361.487}{176.064}{zpl-Regular-lf-t1}{10.9090}{9.7521}{of}
\wordat{373.969}{176.064}{zpl-Regular-lf-t1}{10.9090}{5.5473}{a}
\wordat{382.256}{176.064}{zpl-Regular-lf-t1}{10.9090}{22.6329}{state}
\wordat{407.630}{176.064}{zpl-Regular-lf-t1}{10.9090}{9.7521}{of}
\wordat{420.111}{176.064}{zpl-Regular-lf-t1}{10.9090}{45.6097}{exponent}
\wordat{468.461}{176.064}{zpl-Regular-lf-t1}{10.9090}{18.4835}{two}
\wordat{489.685}{176.064}{zpl-Regular-lf-t1}{10.9090}{7.9326}{is}
\wordat{500.358}{176.064}{zpl-Regular-lf-t1}{10.9090}{15.5435}{the}
\wordat{79.370}{161.973}{zpl-Regular-lf-t1}{10.9090}{30.6000}{empty}
\wordat{112.697}{161.973}{zpl-Regular-lf-t1}{10.9090}{24.9818}{state.}
\wordat{141.617}{161.973}{zpl-Regular-lf-t1}{10.9090}{15.4473}{Let}
\glyphat{159.683}{161.973}{NewPXMI_gnu}{10.9091}{23} 
\wordat{169.272}{161.973}{zpl-Regular-lf-t1}{10.9090}{11.2582}{be}
\wordat{183.257}{161.973}{zpl-Regular-lf-t1}{10.9090}{5.4545}{a}
\wordat{191.439}{161.973}{zpl-Regular-lf-t1}{10.9090}{30.3928}{choice}
\wordat{224.559}{161.973}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{236.876}{161.973}{zpl-Regular-lf-t1}{10.9090}{26.8800}{states}
\wordat{266.483}{161.973}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{278.799}{161.973}{zpl-Regular-lf-t1}{10.9090}{24.9055}{finite}
\wordat{306.432}{161.973}{zpl-Regular-lf-t1}{10.9090}{38.1382}{support}
\wordat{347.297}{161.973}{zpl-Regular-lf-t1}{10.9090}{35.7819}{outside}
\glyphat{385.807}{161.973}{pxsys}{10.9091}{83} 
\wordat{394.108}{161.973}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{399.563}{161.973}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{420.759}{161.973}{zpl-Regular-lf-t1}{10.9090}{13.4073}{set}
\glyphat{235.611}{137.026}{NewPXMI}{10.9091}{17} 
\glyphat{241.611}{137.026}{pxsys}{10.9091}{185} 
\glyphat{245.276}{137.026}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{252.138}{137.026}{pxsys}{10.9091}{186} 
\glyphat{258.946}{137.026}{pxmiaX}{10.9091}{61} 
\glyphat{297.748}{148.786}{txexs}{11.4873}{214} 
\glyphat{269.511}{123.443}{NewPXMI}{7.9701}{63} 
\wordat{275.887}{123.443}{zpl-Regular-lf-t1}{7.9700}{6.9579}{in}
\wordat{284.837}{123.443}{zpl-Regular-lf-t1}{7.9700}{11.1741}{the}
\wordat{298.004}{123.443}{zpl-Regular-lf-t1}{7.9700}{27.8635}{support}
\wordat{327.860}{123.443}{zpl-Regular-lf-t1}{7.9700}{7.0057}{of}
\glyphat{336.779}{123.443}{NewPXMI_gnu}{7.9701}{23} 
\glyphat{343.937}{137.026}{NewPXMI}{10.9091}{63} 
\glyphat{350.495}{141.531}{NewPXMI}{7.9701}{57} 
\glyphat{352.893}{140.336}{NewPXMI}{6.0772}{63} 
\glyphat{357.406}{137.026}{NewPXMI}{10.9091}{149} 
\wordat{78.825}{101.965}{zpl-Regular-lf-t1}{10.9090}{26.2980}{Write}
\glyphat{107.744}{101.965}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{117.639}{101.965}{pxsys}{10.9091}{22} 
\glyphat{128.842}{101.965}{NewPXMI}{10.9091}{39} 
\wordat{139.166}{101.965}{zpl-Regular-lf-t1}{10.9090}{6.7392}{if}
\wordat{148.627}{101.965}{zpl-Regular-lf-t1}{10.9090}{21.6540}{each}
\wordat{173.013}{101.965}{zpl-Regular-lf-t1}{10.9090}{22.0320}{state}
\wordat{197.767}{101.965}{zpl-Regular-lf-t1}{10.9090}{9.4932}{of}
\glyphat{209.876}{101.965}{NewPXMI_gnu}{10.9091}{23} 
\wordat{219.464}{101.965}{zpl-Regular-lf-t1}{10.9090}{7.7220}{is}
\wordat{229.908}{101.965}{zpl-Regular-lf-t1}{10.9090}{15.1416}{the}
\wordat{247.782}{101.965}{zpl-Regular-lf-t1}{10.9090}{69.6816}{corresponding}
\wordat{320.185}{101.965}{zpl-Regular-lf-t1}{10.9090}{22.0320}{state}
\wordat{344.938}{101.965}{zpl-Regular-lf-t1}{10.9090}{9.4932}{of}
\glyphat{357.380}{101.965}{NewPXMI}{10.9091}{39} 
\wordat{367.709}{101.965}{zpl-Regular-lf-t1}{10.9090}{10.1628}{or}
\wordat{380.593}{101.965}{zpl-Regular-lf-t1}{10.9090}{7.7220}{is}
\wordat{391.048}{101.965}{zpl-Regular-lf-t1}{10.9090}{41.9904}{obtained}
\wordat{435.760}{101.965}{zpl-Regular-lf-t1}{10.9090}{23.2956}{from}
\wordat{461.777}{101.965}{zpl-Regular-lf-t1}{10.9090}{6.6636}{it}
\wordat{471.173}{101.965}{zpl-Regular-lf-t1}{10.9090}{11.6532}{by}
\wordat{485.548}{101.965}{zpl-Regular-lf-t1}{10.9090}{30.3588}{taking}
\wordat{79.043}{87.874}{zpl-Regular-lf-t1}{10.9090}{63.6216}{predecessors.}
\wordat{146.545}{87.874}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\wordat{164.827}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{172.717}{87.874}{zpl-Regular-lf-t1}{10.9090}{30.5226}{record}
\glyphat{206.000}{87.874}{NewPXMI}{10.9091}{39} 
\wordat{216.152}{87.874}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{228.094}{87.874}{zpl-Regular-lf-t1}{10.9090}{24.1508}{good}
\wordat{254.800}{87.874}{zpl-Regular-lf-t1}{10.9090}{57.4958}{coordinates,}
\wordat{314.883}{87.874}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{332.426}{87.874}{zpl-Regular-lf-t1}{10.9090}{25.4443}{event}
\glyphat{360.305}{87.874}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{370.200}{87.874}{pxsys}{10.9091}{22} 
\glyphat{381.403}{87.874}{NewPXMI}{10.9091}{39} 
\wordat{391.550}{87.874}{zpl-Regular-lf-t1}{10.9090}{40.0589}{specifies}
\wordat{434.153}{87.874}{zpl-Regular-lf-t1}{10.9090}{17.1803}{one}
\wordat{453.889}{87.874}{zpl-Regular-lf-t1}{10.9090}{22.2692}{class}
\wordat{478.702}{87.874}{zpl-Regular-lf-t1}{10.9090}{37.2044}{modulo}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
}

\pdfbookmark[1]{9 The joint distribution of local divisibility data}{heading9}
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(129.434,698.241){\hyperlink{sheet17}{\linkarea{\rule{7.556bp}{13.044bp}}}}
\put(169.283,599.767){\hyperlink{sheet8}{\linkarea{\rule{15.629bp}{12.335bp}}}}
}}
\finishsheet
\startsheet{24}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{24}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\glyphat{80.025}{751.561}{NewPXMI}{10.9091}{17} 
\glyphat{86.025}{751.561}{pxsys}{10.9091}{185} 
\glyphat{89.690}{751.561}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{96.552}{751.561}{pxsys}{10.9091}{186} 
\wordat{103.056}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.7092}{and}
\wordat{124.495}{751.561}{zpl-Regular-lf-t1}{10.9090}{16.6427}{has}
\wordat{143.867}{751.561}{zpl-Regular-lf-t1}{10.9090}{31.0531}{model}
\wordat{177.650}{751.561}{zpl-Regular-lf-t1}{10.9090}{54.1827}{probability}
\wordat{234.559}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{240.014}{751.561}{pxsys}{10.9091}{157} 
\glyphat{245.948}{751.561}{NewPXMI}{10.9091}{17} 
\glyphat{251.948}{751.561}{pxsys}{10.9091}{185} 
\glyphat{255.614}{751.561}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{262.475}{751.561}{pxsys}{10.9091}{186} 
\wordat{266.250}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7627}{.}
\wordat{272.958}{751.561}{zpl-Regular-lf-t1}{10.9090}{21.1072}{This}
\wordat{296.795}{751.561}{zpl-Regular-lf-t1}{10.9090}{21.3282}{uses}
\wordat{320.853}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.4934}{the}
\wordat{339.076}{751.561}{zpl-Regular-lf-t1}{10.9090}{55.5529}{uniqueness}
\wordat{397.358}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.7138}{of}
\wordat{409.790}{751.561}{zpl-Regular-lf-t1}{10.9090}{22.1571}{each}
\wordat{434.677}{751.561}{zpl-Regular-lf-t1}{10.9090}{16.5874}{lift.}
\wordat{455.210}{751.561}{zpl-Regular-lf-t1}{10.9090}{10.1558}{In}
\wordat{468.095}{751.561}{zpl-Regular-lf-t1}{10.9090}{48.0273}{particular}
\wordat{79.370}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{97.392}{737.470}{zpl-Regular-lf-t1}{10.9090}{46.0255}{condition}
\wordat{146.145}{737.470}{zpl-Regular-lf-t1}{10.9090}{22.4728}{does}
\wordat{171.345}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.6982}{not}
\wordat{189.770}{737.470}{zpl-Regular-lf-t1}{10.9090}{34.9310}{require}
\wordat{227.428}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{245.450}{737.470}{zpl-Regular-lf-t1}{10.9090}{50.1601}{valuations}
\wordat{298.338}{737.470}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\wordat{310.468}{737.470}{zpl-Regular-lf-t1}{10.9090}{20.4218}{stop}
\wordat{333.617}{737.470}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{345.356}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{363.378}{737.470}{zpl-Regular-lf-t1}{10.9090}{45.1092}{indicated}
\wordat{411.214}{737.470}{zpl-Regular-lf-t1}{10.9090}{29.7709}{levels.}
\wordat{92.387}{723.379}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\wordat{110.412}{723.379}{zpl-Regular-lf-t1}{10.9090}{21.4353}{each}
\wordat{134.146}{723.379}{zpl-Regular-lf-t1}{10.9090}{48.2588}{nonempty}
\wordat{184.703}{723.379}{zpl-Regular-lf-t1}{10.9090}{50.3008}{coordinate}
\wordat{237.302}{723.379}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\glyphat{248.882}{723.379}{NewPXMI_gnu}{10.9091}{23} 
\wordat{258.040}{723.379}{zpl-Regular-lf-t1}{10.9090}{19.7889}{take}
\wordat{280.127}{723.379}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{297.415}{723.379}{zpl-Regular-lf-t1}{10.9090}{46.6872}{difference}
\wordat{346.400}{723.379}{zpl-Regular-lf-t1}{10.9090}{39.4601}{between}
\wordat{388.159}{723.379}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{405.446}{723.379}{zpl-Regular-lf-t1}{10.9090}{25.7437}{value}
\wordat{433.478}{723.379}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{444.607}{723.379}{zpl-Regular-lf-t1}{10.9090}{18.7091}{that}
\wordat{465.604}{723.379}{zpl-Regular-lf-t1}{10.9090}{50.3008}{coordinate}
\wordat{79.370}{709.288}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{102.704}{709.288}{zpl-Regular-lf-t1}{10.9090}{11.5835}{its}
\wordat{118.772}{709.288}{zpl-Regular-lf-t1}{10.9090}{60.7439}{predecessor,}
\wordat{184.445}{709.288}{zpl-Regular-lf-t1}{10.9090}{39.3238}{keeping}
\wordat{228.264}{709.288}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{248.349}{709.288}{zpl-Regular-lf-t1}{10.9090}{25.9043}{other}
\wordat{278.749}{709.288}{zpl-Regular-lf-t1}{10.9090}{57.0718}{coordinates}
\wordat{340.316}{709.288}{zpl-Regular-lf-t1}{10.9090}{27.1060}{fixed.}
\wordat{376.658}{709.288}{zpl-Regular-lf-t1}{10.9090}{31.1786}{Apply}
\wordat{412.332}{709.288}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{428.867}{709.288}{zpl-Regular-lf-t1}{10.9090}{25.6372}{these}
\wordat{458.999}{709.288}{zpl-Regular-lf-t1}{10.9090}{56.9049}{commuting}
\wordat{79.370}{695.197}{zpl-Regular-lf-t1}{10.9090}{52.2764}{differences}
\wordat{134.374}{695.197}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\glyphat{147.268}{695.197}{NewPXMI}{10.9091}{54} 
\glyphat{153.268}{695.197}{pxsys}{10.9091}{185} 
\glyphat{157.152}{695.197}{NewPXMI}{10.9091}{49} 
\glyphat{163.076}{695.197}{NewPXMI}{10.9091}{150} 
\glyphat{167.843}{695.197}{pxsys}{10.9091}{1} 
\glyphat{170.788}{695.197}{pxsys}{10.9091}{186} 
\wordat{177.290}{695.197}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\glyphat{188.919}{695.197}{NewPXMI_gnu}{10.9091}{23} 
\wordat{198.508}{695.197}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\wordat{210.639}{695.197}{zpl-Regular-lf-t1}{10.9090}{30.5237}{obtain}
\glyphat{244.217}{695.197}{NewPXMI}{10.9091}{50} 
\glyphat{249.060}{693.480}{NewPXMI}{7.9701}{49} 
\glyphat{253.647}{695.197}{pxsys}{10.9091}{185} 
\glyphat{257.312}{695.197}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{264.174}{695.197}{pxsys}{10.9091}{186} 
\wordat{267.949}{695.197}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{274.614}{695.197}{zpl-Regular-lf-t1}{10.9090}{56.8473}{Telescoping}
\wordat{334.189}{695.197}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{345.927}{695.197}{zpl-Regular-lf-t1}{10.9090}{21.8727}{each}
\wordat{370.527}{695.197}{zpl-Regular-lf-t1}{10.9090}{51.3273}{coordinate}
\wordat{424.582}{695.197}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\glyphat{200.406}{672.726}{NewPXMI}{10.9091}{54} 
\glyphat{206.406}{672.726}{pxsys}{10.9091}{185} 
\glyphat{210.290}{672.726}{NewPXMI}{10.9091}{49} 
\glyphat{216.213}{672.726}{NewPXMI}{10.9091}{150} 
\glyphat{221.199}{672.726}{NewPXMI}{10.9091}{39} 
\glyphat{228.802}{672.726}{pxsys}{10.9091}{186} 
}
\layer{
\glyphat{235.599}{672.726}{pxmiaX}{10.9091}{61} 
\glyphat{246.562}{684.486}{txexs}{11.4873}{213} 
\glyphat{245.852}{659.374}{NewPXMI_gnu}{7.9701}{23} 
\glyphat{250.865}{659.374}{pxsys}{7.9701}{22} 
\glyphat{256.835}{659.374}{NewPXMI}{7.9701}{39} 
\glyphat{264.535}{672.726}{NewPXMI}{10.9091}{50} 
\glyphat{269.382}{671.009}{NewPXMI}{7.9701}{49} 
\glyphat{273.969}{672.726}{pxsys}{10.9091}{185} 
\glyphat{277.634}{672.726}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{284.496}{672.726}{pxsys}{10.9091}{186} 
\glyphat{288.598}{672.726}{NewPXMI}{10.9091}{150} 
\glyphat{315.184}{672.726}{pxsys}{10.9091}{106} 
\glyphat{318.674}{672.726}{NewPXMI}{10.9091}{50} 
\glyphat{323.518}{671.009}{NewPXMI}{7.9701}{49} 
\glyphat{328.104}{672.726}{pxsys}{10.9091}{185} 
\glyphat{331.769}{672.726}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{338.631}{672.726}{pxsys}{10.9091}{186} 
\glyphat{342.406}{672.726}{pxsys}{10.9091}{106} 
\glyphat{348.602}{672.726}{pxsys}{10.9091}{20} 
\wordat{359.588}{672.726}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{365.277}{677.231}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{371.223}{677.231}{pxsys}{7.9701}{185} 
\glyphat{374.459}{677.231}{NewPXMI}{7.9701}{17} 
\glyphat{378.842}{677.231}{pxsys}{7.9701}{185} 
\glyphat{381.520}{677.231}{NewPXMI_gnu}{7.9701}{23} 
\glyphat{386.533}{677.231}{pxsys}{7.9701}{186} 
\glyphat{389.291}{677.231}{pxsys}{7.9701}{186} 
\glyphat{392.721}{672.726}{NewPXMI}{10.9091}{149} 
\wordat{496.096}{672.726}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(9.3)}
\wordat{79.032}{640.665}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{100.597}{640.665}{zpl-Regular-lf-t1}{10.9090}{40.1583}{possible}
\wordat{143.693}{640.665}{zpl-Regular-lf-t1}{10.9090}{35.8855}{moduli}
\wordat{182.516}{640.665}{zpl-Regular-lf-t1}{10.9090}{33.4597}{belong}
\wordat{218.913}{640.665}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\glyphat{231.444}{640.665}{pxsys}{10.9091}{72} 
\glyphat{246.029}{640.665}{pxmiaX}{10.9091}{61} 
\glyphat{256.644}{640.665}{pxsys}{10.9091}{102} 
\glyphat{262.557}{640.665}{NewPXMI}{10.9091}{17} 
\glyphat{271.884}{640.665}{pxsys}{10.9091}{21} 
\wordat{283.153}{640.665}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{291.935}{640.665}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{298.306}{640.665}{NewPXMI}{10.9091}{63} 
\glyphat{307.633}{640.665}{pxsys}{10.9091}{106} 
\glyphat{314.768}{640.665}{NewPXMI}{10.9091}{17} 
\glyphat{324.095}{640.665}{pxsys}{10.9091}{41} 
\glyphat{339.488}{640.665}{NewPXMI}{10.9091}{63} 
\wordat{345.491}{644.625}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{353.297}{640.665}{pxsys}{10.9091}{106} 
\glyphat{360.442}{640.665}{NewPXMI}{10.9091}{17} 
\glyphat{366.442}{640.665}{pxsys}{10.9091}{103} 
\wordat{371.695}{640.665}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{379.050}{640.665}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{398.367}{640.665}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\glyphat{424.271}{640.665}{NewPXMI}{10.9091}{17} 
\wordat{433.208}{640.665}{zpl-Regular-lf-t1}{10.9090}{25.3257}{there}
\wordat{461.471}{640.665}{zpl-Regular-lf-t1}{10.9090}{15.2888}{are}
\wordat{479.698}{640.665}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{491.826}{640.665}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{79.588}{626.574}{NewPXMI}{10.9091}{25} 
\glyphat{88.860}{630.534}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{94.806}{630.534}{pxsys}{7.9701}{185} 
\glyphat{98.042}{630.534}{NewPXMI}{7.9701}{17} 
\glyphat{102.425}{630.534}{pxsys}{7.9701}{186} 
\wordat{108.408}{626.574}{zpl-Regular-lf-t1}{10.9090}{35.0182}{choices}
\wordat{146.154}{626.574}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{158.361}{626.574}{NewPXMI_gnu}{10.9091}{23} 
\wordat{165.223}{626.574}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{171.888}{626.574}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{190.674}{626.574}{zpl-Regular-lf-t1}{10.9090}{26.6073}{every}
\wordat{220.008}{626.574}{zpl-Regular-lf-t1}{10.9090}{23.8473}{fixed}
\glyphat{246.801}{626.574}{NewPXMI}{10.9091}{24} 
\glyphat{257.765}{626.574}{pxsys}{10.9091}{21} 
\wordat{268.750}{626.574}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{276.932}{626.574}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{298.456}{626.574}{NewPXMI_gnu}{10.9091}{30} 
\glyphat{308.066}{626.574}{NewPXMI_gnu}{10.9091}{55} 
\wordat{318.637}{626.574}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{324.092}{626.574}{pxsys}{10.9091}{157} 
\wordat{329.372}{626.574}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{334.826}{626.574}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{213.896}{609.915}{txexs}{11.4873}{213} 
\glyphat{213.022}{584.349}{NewPXMI}{7.9701}{17} 
\glyphat{217.406}{584.349}{pxsys}{7.9701}{50} 
\glyphat{222.219}{584.349}{pxsys}{7.9701}{72} 
\glyphat{233.676}{605.540}{NewPXMI}{10.9091}{24} 
\glyphat{241.846}{609.500}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{247.792}{609.500}{pxsys}{7.9701}{185} 
\glyphat{251.028}{609.500}{NewPXMI}{7.9701}{17} 
\glyphat{255.411}{609.500}{pxsys}{7.9701}{186} 
\glyphat{240.698}{590.671}{NewPXMI}{10.9091}{17} 
\glyphat{246.937}{593.824}{NewPXMI_gnu}{7.9701}{30} 
\glyphat{262.893}{598.155}{pxmiaX}{10.9091}{61} 
\glyphat{273.221}{609.915}{txexs}{11.4873}{214} 
\glyphat{278.933}{585.413}{NewPXMI}{7.9701}{63} 
\glyphat{291.526}{614.368}{txexs}{11.4873}{18} 
\wordat{295.996}{598.155}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{303.872}{598.155}{pxsys}{10.9091}{184} 
\glyphat{317.744}{606.424}{NewPXMI}{10.9091}{24} 
\glyphat{326.002}{606.424}{NewPXMI}{10.9091}{63} 
\glyphat{332.002}{610.384}{pxsys}{7.9701}{0} 
}
\layer{
\wordat{337.334}{610.384}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{341.558}{610.384}{NewPXMI_gnu}{7.9701}{30} 
\wordat{314.792}{590.671}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{322.668}{590.671}{pxsys}{10.9091}{0} 
\glyphat{332.716}{590.671}{NewPXMI}{10.9091}{63} 
\glyphat{338.721}{593.824}{pxsys}{7.9701}{0} 
\glyphat{344.292}{593.824}{NewPXMI_gnu}{7.9701}{30} 
\glyphat{350.862}{614.368}{txexs}{11.4873}{19} 
\glyphat{359.280}{598.155}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{369.851}{598.155}{pxsys}{10.9091}{49} 
\glyphat{379.822}{598.155}{NewPXMI}{10.9091}{149} 
\wordat{496.091}{598.155}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(9.4)}
\wordat{79.032}{566.118}{zpl-Regular-lf-t1}{10.9090}{22.4509}{Take}
\wordat{104.210}{566.118}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{109.665}{566.118}{pxsys}{10.9091}{157} 
\wordat{114.945}{566.118}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{123.661}{566.118}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{134.559}{566.118}{NewPXMI_gnu}{10.9091}{30} 
\glyphat{144.170}{566.118}{NewPXMI_gnu}{10.9091}{53} 
\wordat{154.741}{566.118}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{162.923}{566.118}{zpl-Regular-lf-t1}{10.9090}{48.5782}{arbitrarily}
\wordat{214.229}{566.118}{zpl-Regular-lf-t1}{10.9090}{23.8255}{close}
\wordat{240.781}{566.118}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\wordat{252.912}{566.118}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{258.367}{566.118}{pxsys}{10.9091}{157} 
\wordat{263.647}{566.118}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{269.101}{566.118}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{275.767}{566.118}{zpl-Regular-lf-t1}{10.9090}{28.7018}{Using}
\wordat{307.196}{566.118}{zpl-Regular-lf-t1}{10.9090}{19.1564}{min}
\glyphat{326.352}{566.118}{pxsys}{10.9091}{185} 
\wordat{330.127}{566.118}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{335.909}{566.118}{NewPXMI}{10.9091}{150} 
\glyphat{340.894}{566.118}{NewPXMI}{10.9091}{29} 
\glyphat{350.058}{566.118}{pxsys}{10.9091}{157} 
\glyphat{355.992}{566.118}{NewPXMI}{10.9091}{17} 
\glyphat{361.992}{566.118}{pxsys}{10.9091}{186} 
\glyphat{368.789}{566.118}{pxsys}{10.9091}{20} 
\glyphat{379.774}{566.118}{pxsys}{10.9091}{185} 
\glyphat{383.767}{566.118}{NewPXMI}{10.9091}{29} 
\glyphat{392.930}{566.118}{pxsys}{10.9091}{157} 
\glyphat{398.865}{566.118}{NewPXMI}{10.9091}{17} 
\glyphat{404.865}{566.118}{pxsys}{10.9091}{186} 
\glyphat{408.881}{570.078}{NewPXMI_gnu}{7.9701}{30} 
\wordat{416.753}{566.118}{zpl-Regular-lf-t1}{10.9090}{30.2182}{shows}
\wordat{449.698}{566.118}{zpl-Regular-lf-t1}{10.9090}{19.0800}{that}
\glyphat{202.222}{551.381}{txexs}{11.4873}{213} 
\glyphat{196.311}{525.816}{NewPXMI}{7.9701}{17} 
\glyphat{200.695}{525.816}{pxsys}{7.9701}{185} 
\glyphat{203.373}{525.816}{NewPXMI_gnu}{7.9701}{23} 
\glyphat{208.386}{525.816}{pxsys}{7.9701}{186} 
\glyphat{211.143}{525.816}{pxsys}{7.9701}{20} 
\glyphat{217.113}{525.816}{NewPXMI}{7.9701}{29} 
\glyphat{225.626}{539.621}{pxsys}{10.9091}{106} 
\glyphat{229.117}{539.621}{NewPXMI}{10.9091}{50} 
\glyphat{233.963}{537.904}{NewPXMI}{7.9701}{49} 
\glyphat{238.550}{539.621}{pxsys}{10.9091}{185} 
\glyphat{242.215}{539.621}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{249.077}{539.621}{pxsys}{10.9091}{186} 
\glyphat{252.852}{539.621}{pxsys}{10.9091}{106} 
\glyphat{258.437}{539.621}{pxsys}{10.9091}{184} 
\glyphat{268.376}{539.621}{NewPXMI}{10.9091}{29} 
\glyphat{285.684}{551.381}{txexs}{11.4873}{213} 
\glyphat{279.840}{525.816}{NewPXMI}{7.9701}{17} 
\glyphat{284.224}{525.816}{pxsys}{7.9701}{185} 
\glyphat{286.902}{525.816}{NewPXMI_gnu}{7.9701}{23} 
\glyphat{291.915}{525.816}{pxsys}{7.9701}{186} 
\glyphat{294.840}{525.816}{NewPXMI_gnu}{7.9701}{55} 
\glyphat{300.507}{525.816}{NewPXMI}{7.9701}{29} 
\glyphat{310.215}{547.127}{pxsys}{10.9091}{106} 
\glyphat{313.706}{547.127}{NewPXMI}{10.9091}{50} 
\glyphat{318.553}{545.410}{NewPXMI}{7.9701}{49} 
\glyphat{323.140}{547.127}{pxsys}{10.9091}{185} 
\glyphat{326.805}{547.127}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{333.667}{547.127}{pxsys}{10.9091}{186} 
\glyphat{337.442}{547.127}{pxsys}{10.9091}{106} 
\glyphat{315.587}{532.045}{NewPXMI}{10.9091}{17} 
\glyphat{321.587}{532.045}{pxsys}{10.9091}{185} 
\glyphat{325.252}{532.045}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{332.114}{532.045}{pxsys}{10.9091}{186} 
\glyphat{344.831}{539.621}{pxsys}{10.9091}{28} 
\glyphat{358.947}{539.621}{NewPXMI}{10.9091}{29} 
\wordat{368.109}{544.127}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{372.094}{544.127}{pxsys}{7.9701}{157} 
\wordat{375.952}{544.127}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{379.937}{544.127}{pxsys}{7.9701}{184} 
\glyphat{385.508}{544.127}{NewPXMI}{7.9701}{62} 
\glyphat{389.445}{544.127}{pxsys}{7.9701}{185} 
\wordat{392.203}{544.127}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{396.188}{544.127}{pxsys}{7.9701}{186} 
\wordat{496.095}{539.621}{zpl-Regular-lf-t1}{10.9090}{20.9018}{(9.5)}
\wordat{79.370}{507.384}{zpl-Regular-lf-t1}{10.9090}{48.5455}{uniformly}
\wordat{130.643}{507.384}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\glyphat{143.003}{507.384}{NewPXMI}{10.9091}{49} 
\wordat{148.599}{507.384}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{155.265}{507.384}{zpl-Regular-lf-t1}{10.9090}{20.8364}{This}
\wordat{178.828}{507.384}{zpl-Regular-lf-t1}{10.9090}{19.2109}{also}
\wordat{200.766}{507.384}{zpl-Regular-lf-t1}{10.9090}{36.7746}{justifies}
\wordat{240.268}{507.384}{zpl-Regular-lf-t1}{10.9090}{30.6655}{taking}
\wordat{273.661}{507.384}{zpl-Regular-lf-t1}{10.9090}{60.1528}{expectations}
\wordat{336.541}{507.384}{zpl-Regular-lf-t1}{10.9090}{9.5237}{in}
}
\layer{
\wordat{348.792}{507.384}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{352.425}{507.384}{zpl-Regular-lf-t1}{10.9090}{13.6364}{9.3}
\wordat{366.061}{507.384}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\wordat{79.370}{483.054}{zpl-Bold-lf-t1}{10.9090}{16.3636}{9.3.}
\wordat{101.188}{483.054}{zpl-Bold-lf-t1}{10.9090}{19.3964}{The}
\wordat{123.312}{483.054}{zpl-Bold-lf-t1}{10.9090}{16.4618}{tail}
\wordat{142.501}{483.054}{zpl-Bold-lf-t1}{10.9090}{12.7309}{on}
\wordat{157.959}{483.054}{zpl-Bold-lf-t1}{10.9090}{15.9709}{the}
\wordat{176.657}{483.054}{zpl-Bold-lf-t1}{10.9090}{35.4764}{sample}
\wordat{78.825}{464.978}{zpl-Regular-lf-t1}{10.9090}{26.5746}{Write}
\glyphat{238.945}{450.887}{NewPXMI}{10.9091}{17} 
\wordat{244.727}{449.250}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{249.210}{450.887}{pxsys}{10.9091}{185} 
\glyphat{253.203}{450.887}{NewPXMI}{10.9091}{61} 
\glyphat{259.814}{450.887}{pxsys}{10.9091}{186} 
\glyphat{266.621}{450.887}{pxmiaX}{10.9091}{61} 
\glyphat{288.689}{462.647}{txexs}{11.4873}{214} 
\glyphat{289.120}{437.081}{NewPXMI}{7.9701}{63} 
\glyphat{293.504}{437.081}{pxmiaX}{7.9701}{56} 
\glyphat{297.999}{437.081}{pxsys}{7.9701}{83} 
\glyphat{277.026}{427.385}{NewPXMI}{7.9701}{69} 
\glyphat{281.433}{426.190}{NewPXMI}{6.0772}{63} 
\glyphat{285.274}{427.385}{pxsys}{7.9701}{185} 
\glyphat{288.191}{427.385}{NewPXMI}{7.9701}{27} 
\glyphat{292.941}{427.385}{pxsys}{7.9701}{185} 
\glyphat{295.858}{427.385}{NewPXMI}{7.9701}{61} 
\glyphat{300.688}{427.385}{pxsys}{7.9701}{186} 
\glyphat{303.446}{427.385}{pxsys}{7.9701}{186} 
\glyphat{306.203}{427.385}{pxsys}{7.9701}{21} 
\wordat{312.014}{427.385}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{318.144}{450.887}{NewPXMI}{10.9091}{63} 
\glyphat{324.223}{455.392}{NewPXMI}{7.9701}{69} 
\glyphat{328.630}{454.197}{NewPXMI}{6.0772}{63} 
\glyphat{332.470}{455.392}{pxsys}{7.9701}{185} 
\glyphat{335.387}{455.392}{NewPXMI}{7.9701}{27} 
\glyphat{340.137}{455.392}{pxsys}{7.9701}{185} 
\glyphat{343.054}{455.392}{NewPXMI}{7.9701}{61} 
\glyphat{347.884}{455.392}{pxsys}{7.9701}{186} 
\glyphat{350.642}{455.392}{pxsys}{7.9701}{186} 
\glyphat{354.073}{450.887}{NewPXMI}{10.9091}{149} 
\wordat{78.945}{409.748}{zpl-Regular-lf-t1}{10.9090}{8.6485}{A}
\wordat{90.317}{409.748}{zpl-Regular-lf-t1}{10.9090}{23.2666}{term}
\wordat{116.307}{409.748}{zpl-Regular-lf-t1}{10.9090}{9.7713}{of}
\wordat{128.886}{409.748}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{132.519}{409.748}{zpl-Regular-lf-t1}{10.9090}{13.6364}{9.3}
\wordat{146.155}{409.748}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{152.511}{409.748}{zpl-Regular-lf-t1}{10.9090}{22.7663}{with}
\glyphat{178.651}{409.748}{NewPXMI}{10.9091}{17} 
\glyphat{184.651}{409.748}{pxsys}{10.9091}{185} 
\glyphat{188.316}{409.748}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{195.178}{409.748}{pxsys}{10.9091}{186} 
\glyphat{202.215}{409.748}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{213.004}{409.748}{NewPXMI}{10.9091}{29} 
\wordat{224.886}{409.748}{zpl-Regular-lf-t1}{10.9090}{16.9636}{can}
\wordat{244.573}{409.748}{zpl-Regular-lf-t1}{10.9090}{27.0350}{occur}
\wordat{274.332}{409.748}{zpl-Regular-lf-t1}{10.9090}{21.6769}{only}
\wordat{298.732}{409.748}{zpl-Regular-lf-t1}{10.9090}{6.9366}{if}
\glyphat{309.050}{409.748}{NewPXMI}{10.9091}{17} 
\wordat{314.832}{408.112}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{319.315}{409.748}{pxsys}{10.9091}{185} 
\glyphat{323.308}{409.748}{NewPXMI}{10.9091}{61} 
\glyphat{329.919}{409.748}{pxsys}{10.9091}{186} 
\glyphat{336.955}{409.748}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{347.744}{409.748}{NewPXMI}{10.9091}{29} 
\wordat{356.903}{409.748}{zpl-Regular-lf-t1}{10.9090}{2.7791}{.}
\wordat{363.617}{409.748}{zpl-Regular-lf-t1}{10.9090}{11.8389}{At}
\wordat{378.180}{409.748}{zpl-Regular-lf-t1}{10.9090}{22.2883}{each}
\wordat{403.192}{409.748}{zpl-Regular-lf-t1}{10.9090}{40.3524}{nonzero}
\wordat{446.268}{409.748}{zpl-Regular-lf-t1}{10.9090}{26.7682}{value}
\wordat{475.759}{409.748}{zpl-Regular-lf-t1}{10.9090}{15.5851}{the}
\wordat{494.068}{409.748}{zpl-Regular-lf-t1}{10.9090}{21.8326}{total}
\wordat{79.370}{395.657}{zpl-Regular-lf-t1}{10.9090}{40.4412}{absolute}
\wordat{122.538}{395.657}{zpl-Regular-lf-t1}{10.9090}{32.9006}{weight}
\wordat{158.166}{395.657}{zpl-Regular-lf-t1}{10.9090}{7.7688}{is}
\wordat{168.662}{395.657}{zpl-Regular-lf-t1}{10.9090}{8.9749}{at}
\wordat{180.365}{395.657}{zpl-Regular-lf-t1}{10.9090}{23.5129}{most}
\glyphat{206.606}{403.703}{txexs}{11.4873}{206} 
\glyphat{217.700}{393.126}{NewPXMI}{7.9701}{63} 
\glyphat{222.084}{393.126}{pxsys}{7.9701}{106} 
\glyphat{224.554}{393.126}{NewPXMI}{7.9701}{27} 
\glyphat{229.304}{393.126}{pxsys}{7.9701}{185} 
\glyphat{232.222}{393.126}{NewPXMI}{7.9701}{61} 
\glyphat{237.051}{393.126}{pxsys}{7.9701}{186} 
\glyphat{240.307}{395.657}{pxsys}{10.9091}{185} 
\wordat{244.082}{395.657}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{251.958}{395.657}{pxsys}{10.9091}{184} 
\wordat{261.689}{395.657}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{267.253}{395.657}{NewPXMI}{10.9091}{69} 
\glyphat{273.268}{394.021}{NewPXMI}{7.9701}{63} 
\glyphat{278.150}{395.657}{pxsys}{10.9091}{185} 
\glyphat{282.143}{395.657}{NewPXMI}{10.9091}{27} 
\glyphat{288.645}{395.657}{pxsys}{10.9091}{185} 
\glyphat{292.637}{395.657}{NewPXMI}{10.9091}{61} 
\glyphat{299.248}{395.657}{pxsys}{10.9091}{186} 
\glyphat{303.023}{395.657}{pxsys}{10.9091}{186} 
\glyphat{306.797}{395.657}{pxsys}{10.9091}{186} 
\glyphat{313.604}{395.657}{pxsys}{10.9091}{20} 
\glyphat{324.699}{395.657}{NewPXMI_gnu}{10.9091}{31} 
\glyphat{330.481}{395.657}{pxsys}{10.9091}{185} 
\glyphat{334.255}{395.657}{pxsys}{10.9091}{106} 
}
\layer{
\glyphat{337.637}{395.657}{NewPXMI}{10.9091}{27} 
\glyphat{344.139}{395.657}{pxsys}{10.9091}{185} 
\glyphat{348.132}{395.657}{NewPXMI}{10.9091}{61} 
\glyphat{354.743}{395.657}{pxsys}{10.9091}{186} 
\glyphat{358.517}{395.657}{pxsys}{10.9091}{106} 
\glyphat{361.681}{395.657}{pxsys}{10.9091}{186} 
\wordat{365.453}{399.617}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{372.967}{395.657}{pxmiaX}{10.9091}{61} 
\glyphat{383.516}{395.657}{NewPXMI}{10.9091}{29} 
\glyphat{392.918}{399.617}{NewPXMI}{7.9701}{62} 
\glyphat{396.855}{399.617}{pxsys}{7.9701}{185} 
\wordat{399.613}{399.617}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{403.598}{399.617}{pxsys}{7.9701}{186} 
\wordat{406.854}{395.657}{zpl-Regular-lf-t1}{10.9090}{2.7164}{,}
\wordat{412.298}{395.657}{zpl-Regular-lf-t1}{10.9090}{30.0865}{where}
\glyphat{445.222}{395.657}{NewPXMI_gnu}{10.9091}{31} 
\wordat{453.732}{395.657}{zpl-Regular-lf-t1}{10.9090}{7.7688}{is}
\wordat{464.228}{395.657}{zpl-Regular-lf-t1}{10.9090}{15.2334}{the}
\wordat{482.189}{395.657}{zpl-Regular-lf-t1}{10.9090}{33.9328}{divisor}
\wordat{79.370}{380.339}{zpl-Regular-lf-t1}{10.9090}{42.5198}{function.}
\wordat{125.844}{380.339}{zpl-Regular-lf-t1}{10.9090}{17.9879}{The}
\wordat{146.561}{380.339}{zpl-Regular-lf-t1}{10.9090}{16.3976}{last}
\wordat{165.688}{380.339}{zpl-Regular-lf-t1}{10.9090}{31.1081}{bound}
\wordat{199.526}{380.339}{zpl-Regular-lf-t1}{10.9090}{34.4929}{follows}
\wordat{236.748}{380.339}{zpl-Regular-lf-t1}{10.9090}{23.1780}{from}
\wordat{262.657}{380.339}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{266.290}{380.339}{zpl-Regular-lf-t1}{10.9090}{13.6364}{9.2}
\wordat{279.926}{380.339}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{286.291}{380.339}{zpl-Regular-lf-t1}{10.9090}{18.1921}{and}
\glyphat{307.542}{380.339}{NewPXMI}{10.9091}{52} 
\glyphat{314.982}{380.339}{pxsys}{10.9091}{184} 
\wordat{324.702}{380.339}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{333.189}{380.339}{pxsys}{10.9091}{20} 
\wordat{344.186}{380.339}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{349.877}{384.299}{NewPXMI}{7.9701}{52} 
\glyphat{357.071}{380.339}{pxsys}{10.9091}{20} 
\glyphat{368.384}{380.339}{NewPXMI}{10.9091}{63} 
\glyphat{374.627}{384.299}{NewPXMI_gnu}{7.9701}{16} 
\glyphat{379.074}{384.299}{NewPXMI}{7.9701}{52} 
\wordat{385.963}{380.339}{zpl-Regular-lf-t1}{10.9090}{13.5285}{for}
\wordat{402.221}{380.339}{zpl-Regular-lf-t1}{10.9090}{23.5433}{large}
\glyphat{428.819}{380.339}{NewPXMI}{10.9091}{63} 
\wordat{434.819}{380.339}{zpl-Regular-lf-t1}{10.9090}{2.6864}{,}
\wordat{440.235}{380.339}{zpl-Regular-lf-t1}{10.9090}{22.0175}{with}
\wordat{464.982}{380.339}{zpl-Regular-lf-t1}{10.9090}{5.3727}{a}
\wordat{473.084}{380.339}{zpl-Regular-lf-t1}{10.9090}{42.8206}{bounded}
\wordat{79.370}{366.248}{zpl-Regular-lf-t1}{10.9090}{41.0727}{multiple}
\wordat{123.170}{366.248}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{135.814}{366.248}{NewPXMI}{10.9091}{63} 
\glyphat{142.053}{370.208}{NewPXMI_gnu}{7.9701}{16} 
\glyphat{146.500}{370.208}{NewPXMI}{7.9701}{52} 
\wordat{153.384}{366.248}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{165.122}{366.248}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{183.144}{366.248}{zpl-Regular-lf-t1}{10.9090}{33.8728}{finitely}
\wordat{219.744}{366.248}{zpl-Regular-lf-t1}{10.9090}{27.1200}{many}
\wordat{249.591}{366.248}{zpl-Regular-lf-t1}{10.9090}{25.3964}{other}
\wordat{277.715}{366.248}{zpl-Regular-lf-t1}{10.9090}{36.2509}{primes,}
\wordat{316.693}{366.248}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{333.155}{366.248}{zpl-Regular-lf-t1}{10.9090}{21.8727}{each}
\glyphat{358.082}{366.248}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{367.104}{366.248}{NewPXMI_gnu}{10.9091}{55} 
\wordat{377.675}{366.248}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{383.130}{366.248}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{352.157}{zpl-Regular-lf-t1}{10.9090}{29.0346}{When}
\glyphat{124.790}{352.157}{NewPXMI}{10.9091}{17} 
\wordat{130.572}{350.521}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{135.055}{352.157}{pxsys}{10.9091}{185} 
\glyphat{139.048}{352.157}{NewPXMI}{10.9091}{61} 
\glyphat{145.659}{352.157}{pxsys}{10.9091}{186} 
\glyphat{152.695}{352.157}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{163.484}{352.157}{NewPXMI}{10.9091}{29} 
\wordat{172.643}{352.157}{zpl-Regular-lf-t1}{10.9090}{2.7464}{,}
\wordat{178.103}{352.157}{zpl-Regular-lf-t1}{10.9090}{41.9315}{multiply}
\wordat{222.759}{352.157}{zpl-Regular-lf-t1}{10.9090}{11.4359}{its}
\wordat{236.908}{352.157}{zpl-Regular-lf-t1}{10.9090}{16.6759}{full}
\wordat{256.297}{352.157}{zpl-Regular-lf-t1}{10.9090}{63.4081}{prime-power}
\wordat{322.419}{352.157}{zpl-Regular-lf-t1}{10.9090}{32.3852}{factors}
\wordat{357.528}{352.157}{zpl-Regular-lf-t1}{10.9090}{9.5903}{in}
\wordat{369.832}{352.157}{zpl-Regular-lf-t1}{10.9090}{49.9180}{increasing}
\wordat{422.464}{352.157}{zpl-Regular-lf-t1}{10.9090}{26.4860}{order}
\wordat{451.663}{352.157}{zpl-Regular-lf-t1}{10.9090}{9.6562}{of}
\wordat{464.033}{352.157}{zpl-Regular-lf-t1}{10.9090}{15.4016}{the}
\wordat{482.148}{352.157}{zpl-Regular-lf-t1}{10.9090}{33.7583}{primes}
\wordat{79.370}{338.066}{zpl-Regular-lf-t1}{10.9090}{13.1346}{up}
\wordat{95.232}{338.066}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\wordat{107.363}{338.066}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{125.385}{338.066}{zpl-Regular-lf-t1}{10.9090}{18.9273}{first}
\wordat{147.039}{338.066}{zpl-Regular-lf-t1}{10.9090}{38.4655}{product}
\wordat{188.232}{338.066}{zpl-Regular-lf-t1}{10.9090}{48.1310}{exceeding}
\glyphat{239.308}{338.066}{NewPXMI}{10.9091}{29} 
\wordat{248.472}{338.066}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{255.137}{338.066}{zpl-Regular-lf-t1}{10.9090}{15.4255}{We}
\wordat{273.290}{338.066}{zpl-Regular-lf-t1}{10.9090}{30.5237}{obtain}
\glyphat{166.354}{317.337}{NewPXMI}{10.9091}{17} 
\glyphat{175.387}{317.337}{pxsys}{10.9091}{50} 
\glyphat{185.009}{317.337}{pxsys}{10.9091}{72} 
\glyphat{196.594}{317.337}{NewPXMI}{10.9091}{150} 
\glyphat{212.914}{317.337}{NewPXMI}{10.9091}{17} 
\glyphat{221.947}{317.337}{pxsys}{10.9091}{20} 
\glyphat{233.150}{317.337}{NewPXMI}{10.9091}{29} 
}
\layer{
\glyphat{245.565}{317.337}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{256.790}{317.337}{NewPXMI}{10.9091}{17} 
\glyphat{263.118}{317.337}{NewPXMI}{10.9091}{63} 
\glyphat{269.678}{321.842}{NewPXMI}{7.9701}{57} 
\glyphat{273.118}{317.337}{NewPXMI}{10.9091}{150} 
\glyphat{289.558}{317.337}{NewPXMI}{10.9091}{57} 
\glyphat{296.158}{317.337}{pxsys}{10.9091}{21} 
\wordat{307.143}{317.337}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{312.925}{317.337}{NewPXMI}{10.9091}{150} 
\glyphat{328.929}{317.337}{NewPXMI}{10.9091}{63} 
\put(337.956,317.337){\scalebox{0.9998}{$\nmid$}}
\glyphat{346.422}{317.337}{NewPXMI}{10.9091}{17} 
\glyphat{352.749}{317.337}{NewPXMI}{10.9091}{150} 
\glyphat{379.989}{317.337}{NewPXMI}{10.9091}{17} 
\glyphat{386.317}{317.337}{NewPXMI}{10.9091}{63} 
\glyphat{392.869}{321.842}{NewPXMI}{7.9701}{57} 
\glyphat{399.012}{317.337}{pxsys}{10.9091}{106} 
\glyphat{405.427}{317.337}{NewPXMI}{10.9091}{27} 
\glyphat{411.928}{317.337}{pxsys}{10.9091}{185} 
\glyphat{415.921}{317.337}{NewPXMI}{10.9091}{61} 
\glyphat{422.532}{317.337}{pxsys}{10.9091}{186} 
\glyphat{426.634}{317.337}{NewPXMI}{10.9091}{150} 
\wordat{496.092}{317.337}{zpl-Regular-lf-t1}{10.9090}{20.9019}{(9.6)}
\wordat{78.912}{296.607}{zpl-Regular-lf-t1}{10.9090}{22.6993}{with}
\wordat{104.327}{296.607}{zpl-Regular-lf-t1}{10.9090}{11.9925}{all}
\wordat{119.035}{296.607}{zpl-Regular-lf-t1}{10.9090}{34.0601}{primes}
\wordat{155.810}{296.607}{zpl-Regular-lf-t1}{10.9090}{36.3544}{outside}
\glyphat{194.888}{296.607}{pxsys}{10.9091}{83} 
\wordat{203.190}{296.607}{zpl-Regular-lf-t1}{10.9090}{2.7709}{.}
\wordat{209.896}{296.607}{zpl-Regular-lf-t1}{10.9090}{16.3151}{For}
\wordat{228.937}{296.607}{zpl-Regular-lf-t1}{10.9090}{24.2289}{fixed}
\glyphat{256.539}{296.607}{NewPXMI}{10.9091}{17} 
\wordat{265.257}{296.607}{zpl-Regular-lf-t1}{10.9090}{25.2264}{there}
\wordat{293.199}{296.607}{zpl-Regular-lf-t1}{10.9090}{15.2289}{are}
\wordat{311.143}{296.607}{zpl-Regular-lf-t1}{10.9090}{9.1551}{at}
\wordat{323.014}{296.607}{zpl-Regular-lf-t1}{10.9090}{23.9961}{most}
\glyphat{349.943}{296.607}{NewPXMI}{10.9091}{25} 
\glyphat{359.215}{300.567}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{365.161}{300.567}{pxsys}{7.9701}{185} 
\glyphat{368.397}{300.567}{NewPXMI}{7.9701}{17} 
\glyphat{372.780}{300.567}{pxsys}{7.9701}{186} 
\wordat{378.754}{296.607}{zpl-Regular-lf-t1}{10.9090}{19.9284}{root}
\wordat{401.398}{296.607}{zpl-Regular-lf-t1}{10.9090}{35.8667}{classes.}
\wordat{441.210}{296.607}{zpl-Regular-lf-t1}{10.9090}{15.1624}{On}
\wordat{459.088}{296.607}{zpl-Regular-lf-t1}{10.9090}{22.7547}{such}
\wordat{484.558}{296.607}{zpl-Regular-lf-t1}{10.9090}{5.5418}{a}
\wordat{492.816}{296.607}{zpl-Regular-lf-t1}{10.9090}{23.0872}{class}
\wordat{78.912}{282.516}{zpl-Regular-lf-t1}{10.9090}{25.3637}{write}
\glyphat{107.221}{282.516}{NewPXMI}{10.9091}{61} 
\glyphat{116.865}{282.516}{pxmiaX}{10.9091}{61} 
\glyphat{127.414}{282.516}{NewPXMI}{10.9091}{65} 
\glyphat{134.734}{282.516}{pxsys}{10.9091}{184} 
\glyphat{145.108}{282.516}{NewPXMI}{10.9091}{17} 
\glyphat{151.218}{282.516}{NewPXMI}{10.9091}{67} 
\wordat{155.505}{282.516}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{160.959}{282.516}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{168.836}{282.516}{pxsys}{10.9091}{0} 
\glyphat{179.210}{282.516}{NewPXMI}{10.9091}{17} 
\glyphat{188.243}{282.516}{pxsys}{10.9091}{20} 
\glyphat{199.447}{282.516}{NewPXMI}{10.9091}{65} 
\glyphat{207.378}{282.516}{pxsys}{10.9091}{20} 
\wordat{218.352}{282.516}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{223.807}{282.516}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{229.261}{282.516}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{250.458}{282.516}{zpl-Regular-lf-t1}{10.9090}{13.4073}{set}
\glyphat{266.374}{282.516}{NewPXMI}{10.9091}{43} 
\glyphat{278.178}{282.516}{pxmiaX}{10.9091}{61} 
\glyphat{288.727}{282.516}{NewPXMI}{10.9091}{29} 
\glyphat{297.890}{282.516}{pxsys}{10.9091}{157} 
\glyphat{303.825}{282.516}{NewPXMI}{10.9091}{17} 
\wordat{309.825}{282.516}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{315.607}{282.516}{NewPXMI}{10.9091}{31} 
\glyphat{322.981}{282.516}{pxmiaX}{10.9091}{61} 
\wordat{333.312}{282.516}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{354.029}{282.516}{pxsys}{10.9091}{185} 
\wordat{357.803}{282.516}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{363.585}{282.516}{NewPXMI}{10.9091}{150} 
\glyphat{368.341}{282.516}{pxsys}{10.9091}{100} 
\glyphat{373.032}{282.516}{NewPXMI}{10.9091}{43} 
\glyphat{381.803}{282.516}{pxsys}{10.9091}{101} 
\glyphat{386.712}{282.516}{pxsys}{10.9091}{186} 
\glyphat{393.519}{282.516}{pxsys}{10.9091}{20} 
\wordat{404.505}{282.516}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{409.741}{282.516}{NewPXMI}{10.9091}{43} 
\wordat{418.512}{282.516}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{425.178}{282.516}{zpl-Regular-lf-t1}{10.9090}{24.6109}{Then}
\wordat{452.516}{282.516}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{461.003}{282.516}{pxsys}{10.9091}{20} 
\glyphat{472.087}{282.516}{NewPXMI}{10.9091}{67} 
\glyphat{479.407}{282.516}{pxsys}{10.9091}{20} 
\glyphat{490.719}{282.516}{NewPXMI}{10.9091}{31} 
\wordat{495.061}{282.516}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{85.839}{264.440}{zpl-Regular-lf-t1}{10.9090}{10.4400}{(i)}
\wordat{101.734}{264.440}{zpl-Regular-lf-t1}{10.9090}{7.1629}{If}
\glyphat{111.862}{264.440}{NewPXMI}{10.9091}{63} 
\wordat{117.862}{268.400}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{125.605}{264.440}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{135.958}{264.440}{NewPXMI}{10.9091}{43} 
\wordat{144.726}{264.440}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{150.050}{264.440}{zpl-Regular-lf-t1}{10.9090}{13.6095}{we}
}
\layer{
\wordat{166.290}{264.440}{zpl-Regular-lf-t1}{10.9090}{21.9164}{have}
\glyphat{191.171}{264.440}{NewPXMI}{10.9091}{63} 
\wordat{197.171}{268.400}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{204.684}{264.440}{pxsys}{10.9091}{21} 
\glyphat{215.997}{264.440}{NewPXMI}{10.9091}{31} 
\wordat{220.336}{264.440}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{226.922}{264.440}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{247.448}{264.440}{zpl-Regular-lf-t1}{10.9090}{54.1174}{polynomial}
\glyphat{304.421}{264.440}{NewPXMI}{10.9091}{27} 
\glyphat{310.923}{264.440}{pxsys}{10.9091}{185} 
\glyphat{314.916}{264.440}{NewPXMI}{10.9091}{65} 
\glyphat{322.039}{264.440}{pxsys}{10.9091}{184} 
\glyphat{332.217}{264.440}{NewPXMI}{10.9091}{17} 
\glyphat{337.999}{264.440}{NewPXMI}{10.9091}{41} 
\glyphat{345.363}{264.440}{pxsys}{10.9091}{186} 
\wordat{351.778}{264.440}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{362.063}{264.440}{zpl-Regular-lf-t1}{10.9090}{44.9767}{separable}
\wordat{409.669}{264.440}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{421.707}{264.440}{zpl-Regular-lf-t1}{10.9090}{30.1056}{height}
\glyphat{454.671}{264.440}{NewPXMI}{10.9091}{29} 
\glyphat{463.994}{268.400}{NewPXMI}{7.9701}{36} 
\glyphat{470.555}{267.093}{NewPXMI}{6.0772}{25} 
\glyphat{475.769}{267.093}{NewPXMI}{6.0772}{150} 
\glyphat{477.532}{267.093}{NewPXMI}{6.0772}{22} 
\glyphat{482.478}{268.400}{pxsys}{7.9701}{185} 
\wordat{485.236}{268.400}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{489.221}{268.400}{pxsys}{7.9701}{186} 
\wordat{492.477}{264.440}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{497.801}{264.440}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{102.061}{250.349}{NewPXMI}{10.9091}{63} 
\wordat{111.118}{250.349}{zpl-Regular-lf-t1}{10.9090}{39.5464}{remains}
\wordat{153.724}{250.349}{zpl-Regular-lf-t1}{10.9090}{27.9184}{good.}
\wordat{186.572}{250.349}{zpl-Regular-lf-t1}{10.9090}{12.9855}{By}
\wordat{202.612}{250.349}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{206.245}{250.349}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.2}
\wordat{219.881}{250.349}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{226.572}{250.349}{zpl-Regular-lf-t1}{10.9090}{25.3257}{there}
\wordat{254.947}{250.349}{zpl-Regular-lf-t1}{10.9090}{15.2889}{are}
\glyphat{273.516}{250.349}{NewPXMI}{10.9091}{36} 
\glyphat{282.490}{248.713}{NewPXMI}{7.9701}{25} 
\glyphat{289.328}{248.713}{NewPXMI}{7.9701}{150} 
\glyphat{291.640}{248.713}{NewPXMI}{7.9701}{22} 
\glyphat{297.972}{250.349}{pxsys}{10.9091}{185} 
\glyphat{301.746}{259.951}{pxsys}{10.9091}{112} 
\glyphat{309.601}{250.349}{NewPXMI}{10.9091}{43} 
\wordat{320.194}{250.349}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{335.390}{250.349}{pxsys}{10.9091}{185} 
\wordat{339.165}{250.349}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{344.837}{250.349}{NewPXMI}{10.9091}{29} 
\glyphat{354.001}{250.349}{pxsys}{10.9091}{186} 
\glyphat{357.776}{250.349}{pxsys}{10.9091}{186} 
\wordat{364.604}{250.349}{zpl-Regular-lf-t1}{10.9090}{40.1583}{possible}
\wordat{407.822}{250.349}{zpl-Regular-lf-t1}{10.9090}{37.5212}{indices,}
\wordat{448.481}{250.349}{zpl-Regular-lf-t1}{10.9090}{43.2072}{summed}
\wordat{494.749}{250.349}{zpl-Regular-lf-t1}{10.9090}{21.3755}{over}
\wordat{101.734}{236.258}{zpl-Regular-lf-t1}{10.9090}{25.1455}{these}
\wordat{129.607}{236.258}{zpl-Regular-lf-t1}{10.9090}{36.2509}{primes.}
\wordat{82.665}{216.411}{zpl-Regular-lf-t1}{10.9090}{13.6145}{(ii)}
\wordat{101.734}{216.411}{zpl-Regular-lf-t1}{10.9090}{7.2360}{If}
\glyphat{112.027}{216.411}{NewPXMI}{10.9091}{63} 
\wordat{118.027}{220.371}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{125.543}{216.411}{pxsys}{10.9091}{20} 
\glyphat{136.310}{216.411}{NewPXMI}{10.9091}{43} 
\wordat{145.082}{216.411}{zpl-Regular-lf-t1}{10.9090}{2.7000}{,}
\wordat{150.514}{216.411}{zpl-Regular-lf-t1}{10.9090}{19.9908}{take}
\wordat{173.227}{216.411}{zpl-Regular-lf-t1}{10.9090}{15.1524}{the}
\wordat{191.101}{216.411}{zpl-Regular-lf-t1}{10.9090}{21.6540}{least}
\glyphat{215.160}{216.411}{NewPXMI}{10.9091}{18} 
\wordat{223.115}{216.411}{zpl-Regular-lf-t1}{10.9090}{13.5972}{for}
\wordat{239.445}{216.411}{zpl-Regular-lf-t1}{10.9090}{29.5164}{which}
\glyphat{272.013}{216.411}{NewPXMI}{10.9091}{63} 
\glyphat{277.774}{220.371}{NewPXMI}{7.9701}{18} 
\glyphat{285.353}{216.411}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{295.706}{216.411}{NewPXMI}{10.9091}{43} 
\wordat{304.477}{216.411}{zpl-Regular-lf-t1}{10.9090}{2.7000}{.}
\wordat{311.119}{216.411}{zpl-Regular-lf-t1}{10.9090}{24.3648}{Then}
\glyphat{337.890}{216.411}{NewPXMI}{10.9091}{18} 
\glyphat{346.148}{216.411}{pxsys}{10.9091}{20} 
\glyphat{357.897}{216.411}{NewPXMI}{10.9091}{57} 
\wordat{361.477}{216.411}{zpl-Regular-lf-t1}{10.9090}{2.7000}{.}
\wordat{368.119}{216.411}{zpl-Regular-lf-t1}{10.9090}{18.0792}{The}
\wordat{388.931}{216.411}{zpl-Regular-lf-t1}{10.9090}{36.9252}{interval}
\wordat{428.588}{216.411}{zpl-Regular-lf-t1}{10.9090}{16.2648}{has}
\wordat{447.575}{216.411}{zpl-Regular-lf-t1}{10.9090}{30.5856}{length}
\wordat{480.882}{216.411}{zpl-Regular-lf-t1}{10.9090}{8.9208}{at}
\wordat{492.535}{216.411}{zpl-Regular-lf-t1}{10.9090}{23.3712}{most}
\glyphat{102.061}{202.320}{NewPXMI}{10.9091}{63} 
\glyphat{107.822}{206.280}{NewPXMI}{7.9701}{18} 
\wordat{112.138}{202.320}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{117.902}{202.320}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{139.667}{202.320}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{164.915}{202.320}{zpl-Regular-lf-t1}{10.9090}{29.4762}{prime}
\wordat{197.317}{202.320}{zpl-Regular-lf-t1}{10.9090}{31.6794}{allows}
\wordat{231.934}{202.320}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{244.052}{202.320}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{271.284}{202.320}{NewPXMI}{10.9091}{25} 
\wordat{283.248}{202.320}{zpl-Regular-lf-t1}{10.9090}{34.7393}{indices}
\wordat{320.914}{202.320}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{335.858}{202.320}{zpl-Regular-lf-t1}{10.9090}{34.6948}{unique}
\wordat{373.490}{202.320}{zpl-Regular-lf-t1}{10.9090}{32.6029}{lifting.}
}
\layer{
\wordat{410.644}{202.320}{zpl-Regular-lf-t1}{10.9090}{28.3523}{There}
\wordat{441.923}{202.320}{zpl-Regular-lf-t1}{10.9090}{15.2888}{are}
\wordat{460.138}{202.320}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{472.267}{202.320}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{499.280}{211.922}{pxsys}{10.9091}{112} 
\glyphat{507.135}{202.320}{NewPXMI}{10.9091}{43} 
\wordat{101.734}{188.229}{zpl-Regular-lf-t1}{10.9090}{22.3964}{such}
\wordat{126.858}{188.229}{zpl-Regular-lf-t1}{10.9090}{36.2509}{primes.}
\wordat{79.370}{170.153}{zpl-Regular-lf-t1}{10.9090}{7.2327}{It}
\wordat{89.330}{170.153}{zpl-Regular-lf-t1}{10.9090}{35.0182}{follows}
\wordat{127.075}{170.153}{zpl-Regular-lf-t1}{10.9090}{23.5309}{from}
\wordat{153.334}{170.153}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{156.966}{170.153}{zpl-Regular-lf-t1}{10.9090}{13.6364}{9.4}
\wordat{170.603}{170.153}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{176.963}{170.153}{zpl-Regular-lf-t1}{10.9090}{19.0800}{that}
\wordat{198.770}{170.153}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{216.792}{170.153}{zpl-Regular-lf-t1}{10.9090}{38.1273}{number}
\wordat{257.647}{170.153}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{269.963}{170.153}{zpl-Regular-lf-t1}{10.9090}{54.6546}{exceptional}
\wordat{327.345}{170.153}{zpl-Regular-lf-t1}{10.9090}{34.0582}{indices}
\wordat{364.130}{170.153}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\glyphat{199.040}{142.048}{pxsys}{10.9091}{28} 
\glyphat{209.901}{140.411}{NewPXMI}{7.9701}{25} 
\glyphat{216.739}{140.411}{NewPXMI}{7.9701}{150} 
\glyphat{219.051}{140.411}{NewPXMI}{7.9701}{22} 
\glyphat{228.413}{152.201}{pxsys}{10.9091}{112} 
\glyphat{236.704}{142.048}{NewPXMI}{10.9091}{29} 
\wordat{247.689}{142.048}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{262.886}{142.048}{pxsys}{10.9091}{185} 
\wordat{266.660}{142.048}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{272.333}{142.048}{NewPXMI}{10.9091}{29} 
\glyphat{281.497}{142.048}{pxsys}{10.9091}{186} 
\glyphat{288.438}{153.808}{txexs}{11.4873}{213} 
\glyphat{287.564}{128.242}{NewPXMI}{7.9701}{17} 
\glyphat{291.948}{128.242}{pxsys}{7.9701}{50} 
\glyphat{296.761}{128.242}{pxsys}{7.9701}{72} 
\glyphat{287.751}{120.790}{NewPXMI}{7.9701}{17} 
\glyphat{292.135}{120.790}{pxsys}{7.9701}{20} 
\glyphat{298.104}{120.790}{NewPXMI}{7.9701}{29} 
\glyphat{308.218}{149.433}{NewPXMI}{10.9091}{25} 
\glyphat{317.490}{153.393}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{323.436}{153.393}{pxsys}{7.9701}{185} 
\glyphat{326.672}{153.393}{NewPXMI}{7.9701}{17} 
\glyphat{331.055}{153.393}{pxsys}{7.9701}{186} 
\glyphat{313.792}{141.475}{pxsys}{10.9091}{112} 
\glyphat{322.519}{131.756}{NewPXMI}{10.9091}{17} 
\glyphat{338.537}{142.048}{pxsys}{10.9091}{28} 
\glyphat{352.653}{142.048}{NewPXMI}{10.9091}{29} 
\wordat{361.814}{146.553}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{365.799}{146.553}{pxsys}{7.9701}{157} 
\wordat{369.657}{146.553}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{373.642}{146.553}{pxsys}{7.9701}{184} 
\glyphat{379.213}{146.553}{NewPXMI}{7.9701}{62} 
\glyphat{383.150}{146.553}{pxsys}{7.9701}{185} 
\wordat{385.908}{146.553}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{389.893}{146.553}{pxsys}{7.9701}{186} 
\glyphat{393.323}{142.048}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{101.965}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{98.609}{101.965}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{117.069}{101.965}{zpl-Regular-lf-t1}{10.9090}{16.9802}{last}
\wordat{136.909}{101.965}{zpl-Regular-lf-t1}{10.9090}{20.1960}{step}
\wordat{159.965}{101.965}{zpl-Regular-lf-t1}{10.9090}{27.7848}{insert}
\glyphat{190.606}{101.965}{pxsys}{10.9091}{185} 
\glyphat{194.599}{101.965}{NewPXMI}{10.9091}{29} 
\glyphat{203.762}{101.965}{pxsys}{10.9091}{157} 
\glyphat{209.697}{101.965}{NewPXMI}{10.9091}{17} 
\glyphat{215.697}{101.965}{pxsys}{10.9091}{186} 
\glyphat{219.711}{105.925}{NewPXMI_gnu}{7.9701}{16} 
\wordat{227.275}{101.965}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{252.912}{101.965}{zpl-Regular-lf-t1}{10.9090}{17.8482}{any}
\glyphat{273.947}{101.965}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{283.143}{101.965}{NewPXMI_gnu}{10.9091}{55} 
\wordat{293.900}{101.965}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{299.350}{101.965}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{306.460}{101.965}{zpl-Regular-lf-t1}{10.9090}{23.7790}{Each}
\wordat{333.099}{101.965}{zpl-Regular-lf-t1}{10.9090}{35.1399}{sample}
\wordat{371.099}{101.965}{zpl-Regular-lf-t1}{10.9090}{26.1046}{point}
\wordat{400.063}{101.965}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{419.680}{101.965}{zpl-Regular-lf-t1}{10.9090}{17.4921}{just}
\wordat{440.032}{101.965}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{460.762}{101.965}{zpl-Regular-lf-t1}{10.9090}{30.1104}{vector}
\glyphat{493.844}{101.965}{NewPXMI}{10.9091}{49} 
\wordat{499.440}{101.965}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{505.115}{101.965}{zpl-Regular-lf-t1}{10.9090}{10.7935}{so}
\wordat{79.370}{87.874}{zpl-Regular-lf-t1}{10.9090}{17.8691}{this}
\wordat{99.966}{87.874}{zpl-Regular-lf-t1}{10.9090}{19.2109}{also}
\wordat{121.905}{87.874}{zpl-Regular-lf-t1}{10.9090}{36.2073}{bounds}
\wordat{160.839}{87.874}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{178.861}{87.874}{zpl-Regular-lf-t1}{10.9090}{21.4255}{total}
\wordat{203.014}{87.874}{zpl-Regular-lf-t1}{10.9090}{47.4655}{discarded}
\wordat{253.207}{87.874}{zpl-Regular-lf-t1}{10.9090}{33.0327}{weight}
\wordat{288.967}{87.874}{zpl-Regular-lf-t1}{10.9090}{13.1346}{up}
\wordat{304.828}{87.874}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\wordat{316.959}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.4546}{a}
\wordat{325.141}{87.874}{zpl-Regular-lf-t1}{10.9090}{27.5345}{factor}
\glyphat{355.621}{87.874}{NewPXMI}{10.9091}{29} 
\glyphat{365.023}{91.834}{NewPXMI}{7.9701}{62} 
\glyphat{368.960}{91.834}{pxsys}{7.9701}{185} 
\wordat{371.718}{91.834}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{375.703}{91.834}{pxsys}{7.9701}{186} 
}
\layer{
\wordat{378.959}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(233.458,600.789){\rule{25.209bp}{0.644bp}}
\put(314.792,600.789){\rule{34.644bp}{0.644bp}}
\put(310.215,542.256){\rule{30.390bp}{0.644bp}}
\put(309.819,259.951){\rule{8.553bp}{0.638bp}}
\put(507.353,211.922){\rule{8.553bp}{0.638bp}}
\put(236.486,152.201){\rule{9.382bp}{0.638bp}}
\put(308.000,144.682){\rule{26.311bp}{0.644bp}}
\put(321.865,141.475){\rule{6.655bp}{0.638bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(351.428,504.020){\hyperlink{sheet24}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(131.522,406.385){\hyperlink{sheet24}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(265.293,376.975){\hyperlink{sheet23}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(205.249,246.986){\hyperlink{sheet8}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(155.970,166.790){\hyperlink{sheet24}{\linkarea{\rule{15.629bp}{12.334bp}}}}
}}
\finishsheet
\startsheet{25}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{25}
\wordat{79.370}{751.561}{zpl-Bold-lf-t1}{10.9090}{16.3636}{9.4.}
\wordat{101.188}{751.561}{zpl-Bold-lf-t1}{10.9090}{19.3964}{The}
\wordat{123.312}{751.561}{zpl-Bold-lf-t1}{10.9090}{56.7928}{exceptional}
\wordat{182.832}{751.561}{zpl-Bold-lf-t1}{10.9090}{34.7564}{primes}
\wordat{78.825}{733.485}{zpl-Regular-lf-t1}{10.9090}{15.4255}{We}
\wordat{96.978}{733.485}{zpl-Regular-lf-t1}{10.9090}{23.4655}{need}
\wordat{123.170}{733.485}{zpl-Regular-lf-t1}{10.9090}{5.4546}{a}
\wordat{131.352}{733.485}{zpl-Regular-lf-t1}{10.9090}{54.2182}{description}
\wordat{188.298}{733.485}{zpl-Regular-lf-t1}{10.9090}{19.0800}{that}
\wordat{210.105}{733.485}{zpl-Regular-lf-t1}{10.9090}{38.7709}{remains}
\wordat{251.603}{733.485}{zpl-Regular-lf-t1}{10.9090}{39.5782}{uniform}
\wordat{293.909}{733.485}{zpl-Regular-lf-t1}{10.9090}{10.0800}{as}
\wordat{306.716}{733.485}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{324.738}{733.485}{zpl-Regular-lf-t1}{10.9090}{18.1528}{bad}
\wordat{345.618}{733.485}{zpl-Regular-lf-t1}{10.9090}{33.5237}{primes}
\wordat{381.869}{733.485}{zpl-Regular-lf-t1}{10.9090}{36.7964}{change.}
\wordat{79.370}{711.498}{zpl-Bold-lf-t1}{10.9090}{37.7104}{Lemma}
\wordat{119.929}{711.498}{zpl-Bold-lf-t1}{10.9090}{16.6909}{9.2.}
\wordat{141.527}{711.498}{zpl-Italic-lf-t1}{10.9090}{6.7988}{If}
\glyphat{151.290}{711.498}{NewPXMI}{10.9091}{37} 
\glyphat{161.697}{711.498}{pxsys}{10.9091}{50} 
\glyphat{171.491}{711.498}{txmiaSTbb}{11.4873}{90} 
\glyphat{178.510}{711.498}{pxsys}{10.9091}{187} 
\glyphat{182.110}{711.498}{NewPXMI}{10.9091}{41} 
\glyphat{189.474}{711.498}{pxsys}{10.9091}{188} 
\wordat{196.140}{711.498}{zpl-Italic-lf-t1}{10.9090}{7.4219}{is}
\wordat{206.410}{711.498}{zpl-Italic-lf-t1}{10.9090}{41.2599}{primitive}
\wordat{250.530}{711.498}{zpl-Italic-lf-t1}{10.9090}{8.0339}{of}
\wordat{261.413}{711.498}{zpl-Italic-lf-t1}{10.9090}{28.1632}{degree}
\glyphat{292.758}{711.498}{NewPXMI}{10.9091}{52} 
\glyphat{300.962}{711.498}{pxsys}{10.9091}{21} 
\wordat{312.122}{711.498}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{320.426}{711.498}{zpl-Italic-lf-t1}{10.9090}{16.6909}{and}
\glyphat{340.732}{711.498}{NewPXMI}{10.9091}{57} 
\glyphat{347.507}{711.498}{pxsys}{10.9091}{21} 
\wordat{358.667}{711.498}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{364.121}{711.498}{zpl-Italic-lf-t1}{10.9090}{2.7818}{,}
\wordat{369.785}{711.498}{zpl-Italic-lf-t1}{10.9090}{19.5061}{then}
\glyphat{392.146}{711.498}{pxsys}{10.9091}{102} 
\glyphat{397.513}{711.498}{NewPXMI}{10.9091}{67} 
\glyphat{405.008}{711.498}{pxsys}{10.9091}{50} 
\glyphat{414.790}{711.498}{txmiaSTbb}{11.4873}{90} 
\glyphat{422.047}{709.862}{NewPXMI}{7.9701}{63} 
\wordat{430.130}{711.498}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{436.174}{711.498}{NewPXMI}{10.9091}{69} 
\glyphat{442.189}{709.862}{NewPXMI}{7.9701}{63} 
\glyphat{447.071}{711.498}{pxsys}{10.9091}{185} 
\glyphat{450.955}{711.498}{NewPXMI}{10.9091}{37} 
\glyphat{458.166}{711.498}{pxsys}{10.9091}{185} 
\glyphat{462.049}{711.498}{NewPXMI}{10.9091}{67} 
\glyphat{466.336}{711.498}{pxsys}{10.9091}{186} 
\glyphat{470.111}{711.498}{pxsys}{10.9091}{186} 
\glyphat{477.082}{711.498}{pxsys}{10.9091}{21} 
\glyphat{489.006}{711.498}{NewPXMI}{10.9091}{57} 
\glyphat{492.584}{711.498}{pxsys}{10.9091}{103} 
\wordat{500.692}{711.498}{zpl-Italic-lf-t1}{10.9090}{7.4219}{is}
\wordat{510.962}{711.498}{zpl-Italic-lf-t1}{10.9090}{4.9405}{a}
\wordat{79.370}{697.407}{zpl-Italic-lf-t1}{10.9090}{26.5942}{union}
\wordat{108.757}{697.407}{zpl-Italic-lf-t1}{10.9090}{8.0339}{of}
\wordat{119.573}{697.407}{zpl-Italic-lf-t1}{10.9090}{8.6459}{at}
\wordat{131.012}{697.407}{zpl-Italic-lf-t1}{10.9090}{21.4089}{most}
\glyphat{155.536}{697.407}{NewPXMI}{10.9091}{52} 
\wordat{163.332}{697.407}{zpl-Italic-lf-t1}{10.9090}{34.0050}{disjoint}
\wordat{200.130}{697.407}{zpl-Italic-lf-t1}{10.9090}{23.3895}{balls,}
\wordat{226.312}{697.407}{zpl-Italic-lf-t1}{10.9090}{19.1501}{each}
\wordat{248.244}{697.407}{zpl-Italic-lf-t1}{10.9090}{4.9405}{a}
\wordat{255.978}{697.407}{zpl-Italic-lf-t1}{10.9090}{31.8797}{residue}
\wordat{290.650}{697.407}{zpl-Italic-lf-t1}{10.9090}{21.2198}{class}
\wordat{314.663}{697.407}{zpl-Italic-lf-t1}{10.9090}{33.3818}{modulo}
\glyphat{351.154}{697.407}{NewPXMI}{10.9091}{63} 
\glyphat{356.915}{701.367}{NewPXMI}{7.9701}{18} 
\wordat{364.019}{697.407}{zpl-Italic-lf-t1}{10.9090}{20.1181}{with}
\glyphat{386.603}{697.407}{NewPXMI}{10.9091}{18} 
\glyphat{394.948}{697.407}{pxsys}{10.9091}{20} 
\glyphat{406.774}{697.407}{NewPXMI}{10.9091}{57} 
\wordat{410.352}{697.407}{zpl-Italic-lf-t1}{10.9090}{2.7818}{.}
\wordat{417.251}{697.407}{zpl-Italic-lf-t1}{10.9090}{11.7393}{Its}
\wordat{431.783}{697.407}{zpl-Italic-lf-t1}{10.9090}{22.8666}{Haar}
\wordat{457.432}{697.407}{zpl-Italic-lf-t1}{10.9090}{36.8313}{measure}
\wordat{497.045}{697.407}{zpl-Italic-lf-t1}{10.9090}{7.4219}{is}
\wordat{507.260}{697.407}{zpl-Italic-lf-t1}{10.9090}{8.6459}{at}
\wordat{79.370}{683.316}{zpl-Italic-lf-t1}{10.9090}{20.9891}{most}
\glyphat{103.414}{683.316}{NewPXMI}{10.9091}{52} 
\glyphat{108.748}{683.316}{NewPXMI}{10.9091}{63} 
\glyphat{114.748}{687.276}{pxsys}{7.9701}{0} 
\glyphat{120.080}{687.276}{pxsys}{7.9701}{100} 
\glyphat{124.224}{687.276}{NewPXMI}{7.9701}{57} 
\glyphat{126.839}{687.276}{pxsys}{7.9701}{157} 
\glyphat{130.935}{687.276}{NewPXMI}{7.9701}{52} 
\glyphat{134.594}{687.276}{pxsys}{7.9701}{101} 
\wordat{138.678}{683.316}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{654.355}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.963}{654.355}{zpl-Regular-lf-t1}{10.9090}{29.1254}{Factor}
}
\layer{
\wordat{142.812}{654.355}{zpl-Regular-lf-t1}{10.9090}{20.5787}{over}
\glyphat{166.105}{654.355}{txmiaSTbb}{11.4873}{67} 
\glyphat{174.002}{652.719}{NewPXMI}{7.9701}{63} 
\wordat{178.884}{654.355}{zpl-Regular-lf-t1}{10.9090}{2.6809}{.}
\wordat{185.500}{654.355}{zpl-Regular-lf-t1}{10.9090}{17.9514}{The}
\wordat{206.176}{654.355}{zpl-Regular-lf-t1}{10.9090}{29.1040}{Gauss}
\wordat{237.993}{654.355}{zpl-Regular-lf-t1}{10.9090}{28.5892}{norm,}
\wordat{269.306}{654.355}{zpl-Regular-lf-t1}{10.9090}{15.0345}{the}
\wordat{287.064}{654.355}{zpl-Regular-lf-t1}{10.9090}{48.8891}{maximum}
\wordat{338.666}{654.355}{zpl-Regular-lf-t1}{10.9090}{25.9190}{norm}
\wordat{367.298}{654.355}{zpl-Regular-lf-t1}{10.9090}{9.4261}{of}
\wordat{379.448}{654.355}{zpl-Regular-lf-t1}{10.9090}{15.0345}{the}
\wordat{397.207}{654.355}{zpl-Regular-lf-t1}{10.9090}{55.3554}{coefficients,}
\wordat{455.275}{654.355}{zpl-Regular-lf-t1}{10.9090}{7.6674}{is}
\wordat{465.666}{654.355}{zpl-Regular-lf-t1}{10.9090}{52.0526}{multiplica-}
\wordat{79.370}{640.264}{zpl-Regular-lf-t1}{10.9090}{20.2885}{tive.}
\wordat{103.595}{640.264}{zpl-Regular-lf-t1}{10.9090}{36.3154}{Indeed,}
\wordat{142.621}{640.264}{zpl-Regular-lf-t1}{10.9090}{22.1536}{after}
\wordat{167.485}{640.264}{zpl-Regular-lf-t1}{10.9090}{41.1842}{dividing}
\wordat{211.391}{640.264}{zpl-Regular-lf-t1}{10.9090}{21.7415}{each}
\wordat{235.844}{640.264}{zpl-Regular-lf-t1}{10.9090}{9.5316}{of}
\wordat{248.086}{640.264}{zpl-Regular-lf-t1}{10.9090}{18.0655}{two}
\wordat{268.863}{640.264}{zpl-Regular-lf-t1}{10.9090}{59.4882}{polynomials}
\wordat{331.062}{640.264}{zpl-Regular-lf-t1}{10.9090}{11.7003}{by}
\wordat{345.484}{640.264}{zpl-Regular-lf-t1}{10.9090}{5.4218}{a}
\wordat{353.617}{640.264}{zpl-Regular-lf-t1}{10.9090}{48.6662}{coefficient}
\wordat{404.994}{640.264}{zpl-Regular-lf-t1}{10.9090}{9.5316}{of}
\wordat{417.236}{640.264}{zpl-Regular-lf-t1}{10.9090}{41.8998}{maximal}
\wordat{461.858}{640.264}{zpl-Regular-lf-t1}{10.9090}{28.9091}{norm,}
\wordat{493.478}{640.264}{zpl-Regular-lf-t1}{10.9090}{22.6415}{their}
\wordat{79.370}{626.173}{zpl-Regular-lf-t1}{10.9090}{50.2580}{reductions}
\wordat{132.172}{626.173}{zpl-Regular-lf-t1}{10.9090}{14.6893}{are}
\wordat{149.396}{626.173}{zpl-Regular-lf-t1}{10.9090}{38.8080}{nonzero}
\wordat{190.748}{626.173}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{211.392}{626.173}{zpl-Regular-lf-t1}{10.9090}{10.3702}{so}
\wordat{224.296}{626.173}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{234.485}{626.173}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{252.018}{626.173}{zpl-Regular-lf-t1}{10.9090}{37.6962}{product}
\wordat{292.258}{626.173}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{304.189}{626.173}{zpl-Regular-lf-t1}{10.9090}{25.3695}{those}
\wordat{332.093}{626.173}{zpl-Regular-lf-t1}{10.9090}{52.9307}{reductions.}
\wordat{388.904}{626.173}{zpl-Regular-lf-t1}{10.9090}{12.8505}{As}
\glyphat{404.402}{626.173}{NewPXMI}{10.9091}{37} 
\wordat{414.153}{626.173}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{424.341}{626.173}{zpl-Regular-lf-t1}{10.9090}{46.3023}{primitive,}
\wordat{473.220}{626.173}{zpl-Regular-lf-t1}{10.9090}{11.1292}{its}
\wordat{486.894}{626.173}{zpl-Regular-lf-t1}{10.9090}{29.0151}{Gauss}
\wordat{79.370}{612.082}{zpl-Regular-lf-t1}{10.9090}{26.3564}{norm}
\wordat{108.454}{612.082}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{118.981}{612.082}{zpl-Regular-lf-t1}{10.9090}{20.2582}{one.}
\wordat{143.177}{612.082}{zpl-Regular-lf-t1}{10.9090}{66.6764}{Consequently}
\wordat{208.708}{612.082}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{214.163}{612.082}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\glyphat{230.734}{612.082}{NewPXMI}{10.9091}{67} 
\glyphat{238.054}{612.082}{pxsys}{10.9091}{50} 
\glyphat{247.676}{612.082}{txmiaSTbb}{11.4873}{90} 
\glyphat{254.924}{610.446}{NewPXMI}{7.9701}{63} 
\wordat{259.805}{612.082}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{243.657}{584.719}{pxsys}{10.9091}{106} 
\glyphat{246.930}{584.719}{NewPXMI}{10.9091}{37} 
\glyphat{254.141}{584.719}{pxsys}{10.9091}{185} 
\glyphat{258.024}{584.719}{NewPXMI}{10.9091}{67} 
\glyphat{262.312}{584.719}{pxsys}{10.9091}{186} 
\glyphat{266.086}{584.719}{pxsys}{10.9091}{106} 
\glyphat{269.489}{583.082}{NewPXMI}{7.9701}{63} 
\glyphat{277.401}{584.719}{pxmiaX}{10.9091}{61} 
\glyphat{291.777}{596.479}{txexs}{11.4873}{214} 
\glyphat{287.730}{570.913}{pxsys}{7.9701}{106} 
\glyphat{290.280}{570.913}{NewPXMI_gnu}{7.9701}{13} 
\glyphat{295.262}{570.913}{pxsys}{7.9701}{106} 
\glyphat{297.755}{569.717}{NewPXMI}{6.0772}{63} 
\glyphat{301.596}{570.913}{pxsys}{7.9701}{20} 
\wordat{307.406}{570.913}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{313.209}{584.719}{pxsys}{10.9091}{106} 
\glyphat{316.482}{584.719}{NewPXMI}{10.9091}{67} 
\glyphat{323.191}{584.719}{pxsys}{10.9091}{0} 
\glyphat{333.238}{584.719}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{340.056}{584.719}{pxsys}{10.9091}{106} 
\glyphat{343.464}{583.082}{NewPXMI}{7.9701}{63} 
\glyphat{348.673}{584.719}{NewPXMI}{10.9091}{150} 
\wordat{78.912}{547.161}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{106.140}{547.161}{zpl-Regular-lf-t1}{10.9090}{24.7248}{roots}
\wordat{135.316}{547.161}{zpl-Regular-lf-t1}{10.9090}{39.9581}{counted}
\wordat{179.714}{547.161}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{206.943}{547.161}{zpl-Regular-lf-t1}{10.9090}{59.5977}{multiplicity.}
\wordat{275.620}{547.161}{zpl-Regular-lf-t1}{10.9090}{15.1331}{An}
\wordat{295.204}{547.161}{zpl-Regular-lf-t1}{10.9090}{31.2120}{empty}
\wordat{330.867}{547.161}{zpl-Regular-lf-t1}{10.9090}{39.2348}{product}
\wordat{374.542}{547.161}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\wordat{404.307}{547.161}{zpl-Regular-lf-t1}{10.9090}{12.0397}{an}
\wordat{420.787}{547.161}{zpl-Regular-lf-t1}{10.9090}{31.2231}{empty}
\wordat{456.461}{547.161}{zpl-Regular-lf-t1}{10.9090}{40.4588}{sublevel}
\wordat{501.359}{547.161}{zpl-Regular-lf-t1}{10.9090}{16.4572}{set.}
\wordat{79.370}{533.070}{zpl-Regular-lf-t1}{10.9090}{49.5203}{Otherwise}
\wordat{131.360}{533.070}{zpl-Regular-lf-t1}{10.9090}{32.2973}{choose}
\wordat{166.127}{533.070}{zpl-Regular-lf-t1}{10.9090}{11.5676}{an}
\wordat{180.164}{533.070}{zpl-Regular-lf-t1}{10.9090}{36.5629}{integral}
\wordat{219.197}{533.070}{zpl-Regular-lf-t1}{10.9090}{19.2116}{root}
\glyphat{241.209}{533.070}{NewPXMI_gnu}{10.9091}{13} 
\wordat{250.496}{533.070}{zpl-Regular-lf-t1}{10.9090}{31.2068}{closest}
}
\layer{
\wordat{284.172}{533.070}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\glyphat{295.961}{533.070}{NewPXMI}{10.9091}{67} 
\wordat{302.718}{533.070}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{323.287}{533.070}{zpl-Regular-lf-t1}{10.9090}{16.3571}{put}
\glyphat{342.332}{533.070}{NewPXMI}{10.9091}{65} 
\glyphat{350.263}{533.070}{pxmiaX}{10.9091}{61} 
\glyphat{360.594}{533.070}{pxsys}{10.9091}{106} 
\glyphat{363.867}{533.070}{NewPXMI}{10.9091}{67} 
\glyphat{369.997}{533.070}{pxsys}{10.9091}{0} 
\glyphat{379.477}{533.070}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{386.296}{533.070}{pxsys}{10.9091}{106} 
\glyphat{389.698}{531.434}{NewPXMI}{7.9701}{63} 
\wordat{394.580}{533.070}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{401.101}{533.070}{zpl-Regular-lf-t1}{10.9090}{15.7370}{For}
\wordat{419.308}{533.070}{zpl-Regular-lf-t1}{10.9090}{26.0645}{every}
\wordat{447.842}{533.070}{zpl-Regular-lf-t1}{10.9090}{36.5629}{integral}
\wordat{486.875}{533.070}{zpl-Regular-lf-t1}{10.9090}{19.2223}{root}
\glyphat{508.673}{533.070}{NewPXMI_gnu}{10.9091}{14} 
\wordat{514.596}{533.070}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\glyphat{234.780}{508.244}{pxsys}{10.9091}{106} 
\glyphat{238.053}{508.244}{NewPXMI}{10.9091}{67} 
\glyphat{244.762}{508.244}{pxsys}{10.9091}{0} 
\glyphat{254.591}{508.244}{NewPXMI_gnu}{10.9091}{14} 
\glyphat{260.515}{508.244}{pxsys}{10.9091}{106} 
\glyphat{263.922}{506.607}{NewPXMI}{7.9701}{63} 
\glyphat{271.834}{508.244}{pxmiaX}{10.9091}{61} 
\wordat{282.165}{508.244}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{302.881}{508.244}{pxsys}{10.9091}{185} 
\glyphat{306.874}{508.244}{NewPXMI}{10.9091}{65} 
\glyphat{312.099}{508.244}{NewPXMI}{10.9091}{150} 
\glyphat{316.856}{508.244}{pxsys}{10.9091}{106} 
\glyphat{320.347}{508.244}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{329.598}{508.244}{pxsys}{10.9091}{0} 
\glyphat{339.427}{508.244}{NewPXMI_gnu}{10.9091}{14} 
\glyphat{345.350}{508.244}{pxsys}{10.9091}{106} 
\glyphat{348.752}{506.607}{NewPXMI}{7.9701}{63} 
\glyphat{353.633}{508.244}{pxsys}{10.9091}{186} 
\glyphat{357.582}{508.244}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{483.417}{zpl-Regular-lf-t1}{10.9090}{18.2070}{The}
\wordat{99.958}{483.417}{zpl-Regular-lf-t1}{10.9090}{53.4900}{ultrametric}
\wordat{156.167}{483.417}{zpl-Regular-lf-t1}{10.9090}{48.7153}{inequality}
\wordat{207.602}{483.417}{zpl-Regular-lf-t1}{10.9090}{24.7437}{gives}
\wordat{235.064}{483.417}{zpl-Regular-lf-t1}{10.9090}{39.2202}{equality}
\wordat{277.004}{483.417}{zpl-Regular-lf-t1}{10.9090}{26.9408}{when}
\wordat{306.664}{483.417}{zpl-Regular-lf-t1}{10.9090}{15.2487}{the}
\wordat{324.642}{483.417}{zpl-Regular-lf-t1}{10.9090}{18.1092}{two}
\wordat{345.470}{483.417}{zpl-Regular-lf-t1}{10.9090}{42.6245}{numbers}
\wordat{390.825}{483.417}{zpl-Regular-lf-t1}{10.9090}{27.8762}{differ,}
\wordat{421.431}{483.417}{zpl-Regular-lf-t1}{10.9090}{18.4137}{and}
\wordat{442.564}{483.417}{zpl-Regular-lf-t1}{10.9090}{53.2290}{minimality}
\wordat{498.512}{483.417}{zpl-Regular-lf-t1}{10.9090}{9.5603}{of}
\glyphat{511.007}{483.417}{NewPXMI}{10.9091}{65} 
\wordat{79.370}{469.326}{zpl-Regular-lf-t1}{10.9090}{25.2512}{gives}
\wordat{107.350}{469.326}{zpl-Regular-lf-t1}{10.9090}{15.5435}{the}
\wordat{125.623}{469.326}{zpl-Regular-lf-t1}{10.9090}{50.5801}{remaining}
\wordat{178.933}{469.326}{zpl-Regular-lf-t1}{10.9090}{23.2653}{case.}
\wordat{206.147}{469.326}{zpl-Regular-lf-t1}{10.9090}{31.2422}{Hence}
\wordat{240.119}{469.326}{zpl-Regular-lf-t1}{10.9090}{15.5435}{the}
\wordat{258.392}{469.326}{zpl-Regular-lf-t1}{10.9090}{42.3036}{required}
\wordat{303.424}{469.326}{zpl-Regular-lf-t1}{10.9090}{13.6352}{set}
\wordat{319.789}{469.326}{zpl-Regular-lf-t1}{10.9090}{7.9326}{is}
\wordat{330.451}{469.326}{zpl-Regular-lf-t1}{10.9090}{15.5546}{the}
\wordat{348.735}{469.326}{zpl-Regular-lf-t1}{10.9090}{31.6638}{union,}
\wordat{383.128}{469.326}{zpl-Regular-lf-t1}{10.9090}{21.3127}{over}
\wordat{407.170}{469.326}{zpl-Regular-lf-t1}{10.9090}{37.9434}{integral}
\wordat{447.842}{469.326}{zpl-Regular-lf-t1}{10.9090}{24.6521}{roots}
\glyphat{475.552}{469.326}{NewPXMI_gnu}{10.9091}{13} 
\wordat{482.370}{469.326}{zpl-Regular-lf-t1}{10.9090}{2.7737}{,}
\wordat{487.873}{469.326}{zpl-Regular-lf-t1}{10.9090}{9.7521}{of}
\wordat{500.354}{469.326}{zpl-Regular-lf-t1}{10.9090}{15.5546}{the}
\wordat{79.370}{455.235}{zpl-Regular-lf-t1}{10.9090}{60.9710}{intersections}
\wordat{143.068}{455.235}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\glyphat{168.133}{455.235}{txmiaSTbb}{11.4873}{90} 
\glyphat{175.391}{453.599}{NewPXMI}{7.9701}{63} 
\wordat{183.000}{455.235}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{195.316}{455.235}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{213.338}{455.235}{zpl-Regular-lf-t1}{10.9090}{22.4618}{balls}
\wordat{238.527}{455.235}{zpl-Regular-lf-t1}{10.9090}{42.9164}{specified}
\wordat{284.171}{455.235}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\glyphat{194.847}{439.632}{txexs}{11.4873}{214} 
\glyphat{191.207}{414.066}{pxsys}{7.9701}{106} 
\glyphat{193.598}{414.066}{NewPXMI_gnu}{7.9701}{14} 
\glyphat{197.926}{414.066}{pxsys}{7.9701}{106} 
\glyphat{200.419}{412.870}{NewPXMI}{6.0772}{63} 
\glyphat{204.260}{414.066}{pxsys}{7.9701}{20} 
\wordat{210.070}{414.066}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{215.873}{427.872}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{236.589}{427.872}{pxsys}{10.9091}{185} 
\glyphat{240.582}{427.872}{NewPXMI}{10.9091}{65} 
\glyphat{245.808}{427.872}{NewPXMI}{10.9091}{150} 
\glyphat{250.575}{427.872}{pxsys}{10.9091}{106} 
\glyphat{254.066}{427.872}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{263.306}{427.872}{pxsys}{10.9091}{0} 
\glyphat{273.135}{427.872}{NewPXMI_gnu}{10.9091}{14} 
\glyphat{279.059}{427.872}{pxsys}{10.9091}{106} 
\glyphat{282.462}{426.235}{NewPXMI}{7.9701}{63} 
\glyphat{287.344}{427.872}{pxsys}{10.9091}{186} 
\glyphat{294.151}{427.872}{pxsys}{10.9091}{20} 
\glyphat{305.464}{427.872}{NewPXMI}{10.9091}{63} 
\glyphat{311.459}{432.377}{pxsys}{7.9701}{0} 
}
\layer{
\glyphat{317.349}{432.377}{NewPXMI}{7.9701}{57} 
\glyphat{320.788}{427.872}{NewPXMI}{10.9091}{150} 
\glyphat{347.592}{427.872}{NewPXMI}{10.9091}{65} 
\glyphat{355.512}{427.872}{pxmiaX}{10.9091}{61} 
\glyphat{365.843}{427.872}{pxsys}{10.9091}{106} 
\glyphat{369.115}{427.872}{NewPXMI}{10.9091}{67} 
\glyphat{375.824}{427.872}{pxsys}{10.9091}{0} 
\glyphat{385.883}{427.872}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{392.701}{427.872}{pxsys}{10.9091}{106} 
\glyphat{396.100}{426.235}{NewPXMI}{7.9701}{63} 
\glyphat{401.156}{427.872}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{390.314}{zpl-Regular-lf-t1}{10.9090}{17.9879}{The}
\wordat{99.749}{390.314}{zpl-Regular-lf-t1}{10.9090}{41.2411}{converse}
\wordat{143.720}{390.314}{zpl-Regular-lf-t1}{10.9090}{43.5621}{inclusion}
\wordat{190.011}{390.314}{zpl-Regular-lf-t1}{10.9090}{20.7387}{uses}
\wordat{213.479}{390.314}{zpl-Regular-lf-t1}{10.9090}{16.8919}{just}
\wordat{233.100}{390.314}{zpl-Regular-lf-t1}{10.9090}{15.0651}{the}
\wordat{250.895}{390.314}{zpl-Regular-lf-t1}{10.9090}{52.8462}{ultrametric}
\wordat{306.470}{390.314}{zpl-Regular-lf-t1}{10.9090}{49.8374}{inequality.}
\wordat{360.251}{390.314}{zpl-Regular-lf-t1}{10.9090}{17.9879}{The}
\wordat{380.969}{390.314}{zpl-Regular-lf-t1}{10.9090}{30.1840}{radius}
\wordat{413.882}{390.314}{zpl-Regular-lf-t1}{10.9090}{9.4453}{of}
\wordat{426.057}{390.314}{zpl-Regular-lf-t1}{10.9090}{21.5446}{each}
\wordat{450.341}{390.314}{zpl-Regular-lf-t1}{10.9090}{17.5688}{ball}
\wordat{470.640}{390.314}{zpl-Regular-lf-t1}{10.9090}{7.6830}{is}
\wordat{481.052}{390.314}{zpl-Regular-lf-t1}{10.9090}{8.8758}{at}
\wordat{492.657}{390.314}{zpl-Regular-lf-t1}{10.9090}{23.2532}{most}
\glyphat{79.697}{376.223}{NewPXMI}{10.9091}{63} 
\glyphat{85.697}{380.183}{pxsys}{7.9701}{0} 
\glyphat{91.587}{380.183}{NewPXMI}{7.9701}{57} 
\glyphat{94.201}{380.183}{pxsys}{7.9701}{157} 
\glyphat{98.298}{380.183}{NewPXMI}{7.9701}{52} 
\wordat{102.454}{376.223}{zpl-Regular-lf-t1}{10.9090}{2.6755}{,}
\wordat{107.848}{376.223}{zpl-Regular-lf-t1}{10.9090}{23.7581}{since}
\wordat{134.324}{376.223}{zpl-Regular-lf-t1}{10.9090}{13.4736}{for}
\glyphat{150.736}{376.223}{NewPXMI}{10.9091}{65} 
\glyphat{158.667}{376.223}{pxsys}{10.9091}{20} 
\wordat{169.652}{376.223}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{177.821}{376.223}{zpl-Regular-lf-t1}{10.9090}{15.0040}{the}
\wordat{195.543}{376.223}{zpl-Regular-lf-t1}{10.9090}{37.7346}{product}
\wordat{235.996}{376.223}{zpl-Regular-lf-t1}{10.9090}{7.6518}{is}
\wordat{246.377}{376.223}{zpl-Regular-lf-t1}{10.9090}{8.8397}{at}
\wordat{257.935}{376.223}{zpl-Regular-lf-t1}{10.9090}{21.4465}{least}
\glyphat{282.322}{376.223}{NewPXMI}{10.9091}{65} 
\glyphat{287.459}{380.183}{NewPXMI}{7.9701}{52} 
\wordat{291.615}{376.223}{zpl-Regular-lf-t1}{10.9090}{2.6754}{.}
\wordat{298.229}{376.223}{zpl-Regular-lf-t1}{10.9090}{40.9988}{Recenter}
\wordat{341.946}{376.223}{zpl-Regular-lf-t1}{10.9090}{5.3509}{a}
\wordat{350.026}{376.223}{zpl-Regular-lf-t1}{10.9090}{48.3080}{nonempty}
\wordat{401.052}{376.223}{zpl-Regular-lf-t1}{10.9090}{55.2750}{intersection}
\wordat{459.045}{376.223}{zpl-Regular-lf-t1}{10.9090}{8.8397}{at}
\wordat{470.603}{376.223}{zpl-Regular-lf-t1}{10.9090}{5.3509}{a}
\wordat{478.672}{376.223}{zpl-Regular-lf-t1}{10.9090}{25.1065}{point}
\wordat{506.497}{376.223}{zpl-Regular-lf-t1}{10.9090}{9.4069}{of}
\glyphat{79.370}{362.132}{txmiaSTbb}{11.4873}{90} 
\glyphat{86.624}{360.496}{NewPXMI}{7.9701}{63} 
\wordat{94.234}{362.132}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{106.674}{362.132}{zpl-Regular-lf-t1}{10.9090}{9.6474}{it.}
\wordat{120.272}{362.132}{zpl-Regular-lf-t1}{10.9090}{7.3774}{It}
\wordat{130.375}{362.132}{zpl-Regular-lf-t1}{10.9090}{16.5240}{lies}
\wordat{149.626}{362.132}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{162.077}{362.132}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{182.685}{362.132}{zpl-Regular-lf-t1}{10.9090}{23.1781}{class}
\wordat{208.589}{362.132}{zpl-Regular-lf-t1}{10.9090}{38.7229}{modulo}
\glyphat{250.368}{362.132}{NewPXMI}{10.9091}{63} 
\glyphat{256.368}{366.092}{pxsys}{7.9701}{100} 
\glyphat{260.512}{366.092}{NewPXMI}{7.9701}{57} 
\glyphat{263.127}{366.092}{pxsys}{7.9701}{157} 
\glyphat{267.223}{366.092}{NewPXMI}{7.9701}{52} 
\glyphat{270.882}{366.092}{pxsys}{7.9701}{101} 
\wordat{274.967}{362.132}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{281.688}{362.132}{zpl-Regular-lf-t1}{10.9090}{7.4553}{If}
\wordat{291.880}{362.132}{zpl-Regular-lf-t1}{10.9090}{6.8655}{it}
\wordat{301.472}{362.132}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{312.154}{362.132}{zpl-Regular-lf-t1}{10.9090}{36.3083}{smaller}
\wordat{351.189}{362.132}{zpl-Regular-lf-t1}{10.9090}{22.3102}{than}
\wordat{376.225}{362.132}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{384.526}{362.132}{zpl-Regular-lf-t1}{10.9090}{23.1781}{class}
\wordat{410.430}{362.132}{zpl-Regular-lf-t1}{10.9090}{38.7229}{modulo}
\glyphat{452.209}{362.132}{NewPXMI}{10.9091}{63} 
\glyphat{458.767}{366.092}{NewPXMI}{7.9701}{57} 
\wordat{461.879}{362.132}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{467.387}{362.132}{zpl-Regular-lf-t1}{10.9090}{36.1970}{enlarge}
\wordat{506.310}{362.132}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{79.370}{348.041}{zpl-Regular-lf-t1}{10.9090}{18.6984}{that}
\wordat{100.442}{348.041}{zpl-Regular-lf-t1}{10.9090}{24.9419}{class,}
\wordat{127.821}{348.041}{zpl-Regular-lf-t1}{10.9090}{29.2183}{which}
\wordat{159.413}{348.041}{zpl-Regular-lf-t1}{10.9090}{45.1264}{preserves}
\wordat{206.902}{348.041}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{224.264}{348.041}{zpl-Regular-lf-t1}{10.9090}{47.7777}{condition.}
\wordat{275.858}{348.041}{zpl-Regular-lf-t1}{10.9090}{55.8172}{Intersecting}
\glyphat{334.376}{348.041}{NewPXMI}{10.9091}{63} 
\wordat{340.376}{348.041}{zpl-Regular-lf-t1}{10.9090}{23.2955}{-adic}
\wordat{366.045}{348.041}{zpl-Regular-lf-t1}{10.9090}{22.0126}{balls}
\wordat{390.420}{348.041}{zpl-Regular-lf-t1}{10.9090}{14.6893}{are}
\wordat{407.483}{348.041}{zpl-Regular-lf-t1}{10.9090}{33.5267}{nested,}
\wordat{443.447}{348.041}{zpl-Regular-lf-t1}{10.9090}{10.3702}{so}
\wordat{456.191}{348.041}{zpl-Regular-lf-t1}{10.9090}{18.6984}{that}
\wordat{477.263}{348.041}{zpl-Regular-lf-t1}{10.9090}{38.6476}{deleting}
\wordat{79.370}{333.950}{zpl-Regular-lf-t1}{10.9090}{47.5746}{contained}
}
\layer{
\wordat{129.672}{333.950}{zpl-Regular-lf-t1}{10.9090}{22.4618}{balls}
\wordat{154.861}{333.950}{zpl-Regular-lf-t1}{10.9090}{32.1273}{proves}
\wordat{189.716}{333.950}{zpl-Regular-lf-t1}{10.9090}{21.8946}{both}
\wordat{214.337}{333.950}{zpl-Regular-lf-t1}{10.9090}{50.6291}{assertions.}
\put(508.601,333.950){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{302.001}{zpl-Italic-lf-t1}{10.9090}{23.4109}{Proof}
\wordat{105.508}{302.001}{zpl-Italic-lf-t1}{10.9090}{7.8764}{of}
\wordat{116.112}{302.001}{zpl-Italic-lf-t1}{10.9090}{37.9091}{Theorem}
\wordat{156.748}{302.001}{zpl-Italic-lf-t1}{10.9090}{13.6364}{9.1}
\wordat{170.385}{302.001}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{178.566}{302.001}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{198.350}{302.001}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{217.345}{302.001}{zpl-Regular-lf-t1}{10.9090}{55.7477}{exceptional}
\wordat{276.497}{302.001}{zpl-Regular-lf-t1}{10.9090}{30.1104}{vector}
\glyphat{310.109}{302.001}{NewPXMI}{10.9091}{49} 
\glyphat{319.665}{302.001}{pxmiaX}{10.9091}{61} 
\glyphat{330.924}{302.001}{pxsys}{10.9091}{185} 
\glyphat{334.807}{302.001}{NewPXMI}{10.9091}{49} 
\glyphat{340.422}{300.364}{NewPXMI}{7.9701}{63} 
\glyphat{345.045}{300.364}{NewPXMI}{7.9701}{150} 
\glyphat{347.436}{300.364}{NewPXMI}{7.9701}{56} 
\glyphat{350.549}{302.001}{pxsys}{10.9091}{186} 
\wordat{357.719}{302.001}{zpl-Regular-lf-t1}{10.9090}{13.6754}{set}
\glyphat{375.227}{302.001}{NewPXMI}{10.9091}{34} 
\glyphat{386.180}{302.001}{pxsys}{10.9091}{185} 
\glyphat{390.063}{302.001}{NewPXMI}{10.9091}{49} 
\glyphat{395.660}{302.001}{pxsys}{10.9091}{186} 
\glyphat{403.394}{302.001}{pxmiaX}{10.9091}{61} 
\glyphat{414.651}{310.046}{txexs}{11.4873}{206} 
\glyphat{425.744}{299.469}{NewPXMI}{7.9701}{63} 
\glyphat{430.128}{299.469}{pxsys}{7.9701}{50} 
\glyphat{434.941}{299.469}{pxsys}{7.9701}{83} 
\glyphat{443.650}{302.001}{NewPXMI}{10.9091}{63} 
\glyphat{449.650}{312.156}{txexs}{8.3925}{205} 
\glyphat{456.615}{304.416}{NewPXMI}{6.0772}{56} 
\glyphat{460.515}{306.278}{NewPXMI}{7.9701}{49} 
\glyphat{464.626}{304.971}{NewPXMI}{6.0772}{63} 
\glyphat{468.151}{304.971}{NewPXMI}{6.0772}{150} 
\glyphat{469.974}{304.971}{NewPXMI}{6.0772}{56} 
\wordat{472.964}{302.001}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{481.688}{302.001}{zpl-Regular-lf-t1}{10.9090}{15.2221}{On}
\wordat{500.304}{302.001}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{79.370}{286.683}{zpl-Regular-lf-t1}{10.9090}{37.1782}{sample,}
\glyphat{119.712}{286.683}{NewPXMI}{10.9091}{34} 
\glyphat{130.665}{286.683}{pxsys}{10.9091}{185} 
\glyphat{134.548}{286.683}{NewPXMI}{10.9091}{49} 
\glyphat{140.145}{286.683}{pxsys}{10.9091}{186} 
\glyphat{146.952}{286.683}{pxsys}{10.9091}{20} 
\glyphat{158.156}{286.683}{NewPXMI}{10.9091}{29} 
\glyphat{167.473}{290.643}{NewPXMI}{7.9701}{24} 
\wordat{172.949}{289.423}{zpl-Regular-lf-t1}{6.0800}{3.0386}{0}
\wordat{176.984}{286.683}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{183.649}{286.683}{zpl-Regular-lf-t1}{10.9090}{10.0255}{In}
\wordat{196.402}{286.683}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{214.424}{286.683}{zpl-Regular-lf-t1}{10.9090}{30.6546}{model}
\wordat{247.806}{286.683}{zpl-Regular-lf-t1}{10.9090}{36.6109}{Lemma}
\wordat{287.144}{286.683}{zpl-Regular-lf-t1}{10.9090}{13.6364}{9.2}
\wordat{303.508}{286.683}{zpl-Regular-lf-t1}{10.9090}{36.8073}{applied}
\wordat{343.042}{286.683}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\glyphat{355.391}{286.683}{NewPXMI}{10.9091}{27} 
\wordat{364.621}{286.683}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\glyphat{198.524}{260.115}{txmiaSTbb}{11.4873}{69} 
\glyphat{207.681}{260.115}{NewPXMI}{10.9091}{63} 
\glyphat{213.764}{264.620}{NewPXMI}{7.9701}{69} 
\glyphat{218.170}{263.425}{NewPXMI}{6.0772}{63} 
\glyphat{222.011}{264.620}{pxsys}{7.9701}{185} 
\glyphat{224.928}{264.620}{NewPXMI}{7.9701}{27} 
\glyphat{229.678}{264.620}{pxsys}{7.9701}{185} 
\glyphat{232.516}{264.620}{NewPXMI}{7.9701}{67} 
\glyphat{235.511}{263.425}{NewPXMI}{6.0772}{63} 
\glyphat{239.352}{264.620}{pxsys}{7.9701}{186} 
\glyphat{242.110}{264.620}{pxsys}{7.9701}{186} 
\glyphat{244.867}{264.620}{pxsys}{7.9701}{157} 
\glyphat{248.725}{264.620}{pxsys}{7.9701}{185} 
\wordat{251.483}{264.620}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{255.627}{264.620}{NewPXMI}{7.9701}{25} 
\glyphat{262.226}{264.620}{pxsys}{7.9701}{186} 
\glyphat{268.512}{260.115}{pxsys}{10.9091}{20} 
\wordat{279.497}{260.115}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{287.374}{260.115}{pxsys}{10.9091}{184} 
\glyphat{297.312}{260.115}{NewPXMI}{10.9091}{25} 
\glyphat{308.165}{271.875}{txexs}{11.4873}{213} 
\glyphat{309.837}{246.763}{NewPXMI}{7.9701}{57} 
\glyphat{312.451}{246.763}{pxsys}{7.9701}{21} 
\wordat{318.261}{246.763}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{325.507}{260.115}{NewPXMI}{10.9091}{63} 
\glyphat{331.507}{264.620}{pxsys}{7.9701}{0} 
\glyphat{337.397}{264.620}{NewPXMI}{7.9701}{57} 
\glyphat{340.011}{264.620}{pxsys}{7.9701}{157} 
\glyphat{343.869}{264.620}{pxsys}{7.9701}{185} 
\wordat{346.626}{264.620}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{350.771}{264.620}{NewPXMI}{7.9701}{25} 
\glyphat{357.370}{264.620}{pxsys}{7.9701}{186} 
\glyphat{363.656}{260.115}{pxsys}{10.9091}{20} 
\glyphat{374.969}{260.115}{NewPXMI}{10.9091}{50} 
\glyphat{379.954}{260.115}{pxsys}{10.9091}{185} 
\glyphat{383.947}{260.115}{NewPXMI}{10.9091}{25} 
\glyphat{392.980}{260.115}{pxsys}{10.9091}{186} 
\wordat{79.370}{222.096}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{96.417}{222.096}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
}
\layer{
\wordat{105.018}{222.096}{zpl-Regular-lf-t1}{10.9090}{41.3490}{constant}
\wordat{149.405}{222.096}{zpl-Regular-lf-t1}{10.9090}{53.3219}{depending}
\wordat{205.765}{222.096}{zpl-Regular-lf-t1}{10.9090}{21.6982}{only}
\wordat{230.501}{222.096}{zpl-Regular-lf-t1}{10.9090}{12.5516}{on}
\glyphat{246.312}{222.096}{NewPXMI}{10.9091}{25} 
\wordat{255.345}{222.096}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{263.001}{222.096}{zpl-Regular-lf-t1}{10.9090}{25.8264}{Since}
\wordat{291.865}{222.096}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{310.503}{222.096}{zpl-Regular-lf-t1}{10.9090}{39.2348}{product}
\wordat{352.775}{222.096}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{365.594}{222.096}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{384.221}{222.096}{zpl-Regular-lf-t1}{10.9090}{34.1941}{primes}
\wordat{421.453}{222.096}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{434.277}{222.096}{pxsys}{10.9091}{83} 
\wordat{445.617}{222.096}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{456.611}{222.096}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{468.840}{222.096}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{496.180}{222.096}{NewPXMI}{10.9091}{29} 
\glyphat{505.503}{226.056}{NewPXMI}{7.9701}{23} 
\wordat{510.452}{224.836}{zpl-Regular-lf-t1}{6.0800}{3.0386}{0}
\wordat{514.487}{222.096}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{79.370}{208.005}{zpl-Regular-lf-t1}{10.9090}{57.7729}{comparison}
\wordat{141.204}{208.005}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{168.051}{208.005}{pxsys}{10.9091}{185} 
\glyphat{171.826}{208.005}{pxsys}{10.9091}{106} 
\glyphat{174.989}{208.005}{pxsys}{10.9091}{83} 
\glyphat{183.291}{208.005}{pxsys}{10.9091}{106} 
\glyphat{189.618}{208.005}{pxsys}{10.9091}{184} 
\wordat{200.080}{208.005}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{205.535}{208.005}{pxsys}{10.9091}{186} 
\wordat{209.309}{208.005}{zpl-Regular-lf-t1}{10.9090}{3.0327}{!}
\wordat{216.401}{208.005}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\glyphat{245.784}{208.005}{pxsys}{10.9091}{106} 
\glyphat{248.948}{208.005}{pxsys}{10.9091}{83} 
\glyphat{257.249}{208.005}{pxsys}{10.9091}{106} 
\glyphat{265.289}{208.005}{pxmiaX}{10.9091}{61} 
\glyphat{277.802}{208.005}{NewPXMI}{10.9091}{62} 
\glyphat{283.191}{208.005}{pxsys}{10.9091}{185} 
\wordat{286.966}{208.005}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{304.191}{208.005}{NewPXMI}{10.9091}{29} 
\glyphat{313.355}{208.005}{pxsys}{10.9091}{186} 
\wordat{321.192}{208.005}{zpl-Regular-lf-t1}{10.9090}{51.3190}{uniformly.}
\wordat{380.445}{208.005}{zpl-Regular-lf-t1}{10.9090}{69.7235}{Independence}
\wordat{454.230}{208.005}{zpl-Regular-lf-t1}{10.9090}{21.5647}{now}
\wordat{479.845}{208.005}{zpl-Regular-lf-t1}{10.9090}{36.0635}{implies}
\glyphat{79.370}{193.913}{txmiaSTbb}{11.4873}{69} 
\glyphat{86.825}{193.913}{NewPXMI}{10.9091}{34} 
\wordat{97.774}{197.873}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{101.759}{197.873}{pxsys}{7.9701}{157} 
\glyphat{105.617}{197.873}{pxsys}{7.9701}{185} 
\wordat{108.374}{197.873}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{112.519}{197.873}{NewPXMI}{7.9701}{25} 
\glyphat{119.118}{197.873}{pxsys}{7.9701}{186} 
\glyphat{126.020}{193.913}{pxsys}{10.9091}{20} 
\glyphat{137.944}{193.913}{NewPXMI}{10.9091}{50} 
\glyphat{142.929}{193.913}{pxsys}{10.9091}{185} 
\glyphat{146.922}{193.913}{NewPXMI}{10.9091}{25} 
\glyphat{155.955}{193.913}{pxsys}{10.9091}{186} 
\glyphat{159.731}{197.873}{pxsys}{7.9701}{106} 
\glyphat{162.042}{197.873}{pxsys}{7.9701}{83} 
\glyphat{168.108}{197.873}{pxsys}{7.9701}{106} 
\glyphat{174.563}{193.913}{pxmiaX}{10.9091}{61} 
\glyphat{185.723}{193.913}{NewPXMI}{10.9091}{29} 
\glyphat{195.128}{197.873}{NewPXMI}{7.9701}{62} 
\glyphat{199.065}{197.873}{pxsys}{7.9701}{185} 
\wordat{201.823}{197.873}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{205.808}{197.873}{pxsys}{7.9701}{186} 
\wordat{209.064}{193.913}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{217.109}{193.913}{zpl-Regular-lf-t1}{10.9090}{36.5643}{Choose}
\wordat{256.845}{193.913}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{265.579}{193.913}{zpl-Regular-lf-t1}{10.9090}{24.3353}{fixed}
\glyphat{293.302}{193.913}{NewPXMI}{10.9091}{24} 
\wordat{300.797}{192.277}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{309.155}{193.913}{NewPXMI_gnu}{10.9091}{55} 
\wordat{320.337}{193.913}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{341.053}{193.913}{pxsys}{10.9091}{185} 
\glyphat{345.046}{193.913}{NewPXMI}{10.9091}{24} 
\wordat{352.543}{192.277}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{357.353}{193.913}{NewPXMI}{10.9091}{150} 
\wordat{362.120}{193.913}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{367.793}{193.913}{NewPXMI}{10.9091}{25} 
\glyphat{376.826}{193.913}{pxsys}{10.9091}{186} 
\wordat{380.597}{193.913}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{388.642}{193.913}{zpl-Regular-lf-t1}{10.9090}{45.7554}{Markov\char39{}s}
\wordat{437.569}{193.913}{zpl-Regular-lf-t1}{10.9090}{49.8391}{inequality}
\wordat{490.579}{193.913}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\glyphat{79.588}{179.822}{NewPXMI}{10.9091}{29} 
\glyphat{88.753}{179.822}{txmiaSTbb}{11.4873}{80} 
\glyphat{95.129}{179.822}{pxsys}{10.9091}{185} 
\glyphat{99.340}{179.822}{NewPXMI}{10.9091}{34} 
\glyphat{113.555}{179.822}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{124.344}{179.822}{NewPXMI}{10.9091}{29} 
\glyphat{133.666}{183.782}{NewPXMI}{7.9701}{24} 
\wordat{139.142}{182.505}{zpl-Regular-lf-t1}{6.0800}{3.0386}{1}
\glyphat{143.177}{179.822}{pxsys}{10.9091}{186} 
\glyphat{149.984}{179.822}{pxmiaX}{10.9091}{61} 
\glyphat{160.642}{179.822}{NewPXMI}{10.9091}{62} 
\glyphat{166.032}{179.822}{pxsys}{10.9091}{185} 
\wordat{169.806}{179.822}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{175.261}{179.822}{pxsys}{10.9091}{186} 
}
\layer{
\wordat{179.035}{179.822}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{165.731}{zpl-Regular-lf-t1}{10.9090}{23.8909}{Only}
\glyphat{119.223}{165.731}{NewPXMI}{10.9091}{29} 
\glyphat{128.626}{169.691}{NewPXMI}{7.9701}{62} 
\glyphat{132.563}{169.691}{pxsys}{7.9701}{185} 
\wordat{135.321}{169.691}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{139.306}{169.691}{pxsys}{7.9701}{186} 
\wordat{145.289}{165.731}{zpl-Regular-lf-t1}{10.9090}{34.1346}{vectors}
\wordat{182.151}{165.731}{zpl-Regular-lf-t1}{10.9090}{36.8728}{remain.}
\wordat{222.962}{165.731}{zpl-Regular-lf-t1}{10.9090}{36.5346}{Indeed,}
\wordat{262.224}{165.731}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{278.685}{165.731}{zpl-Regular-lf-t1}{10.9090}{26.6073}{every}
\glyphat{308.347}{165.731}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{317.369}{165.731}{NewPXMI_gnu}{10.9091}{55} 
\wordat{327.940}{165.731}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{336.122}{165.731}{zpl-Regular-lf-t1}{10.9090}{22.7782}{their}
\wordat{361.627}{165.731}{zpl-Regular-lf-t1}{10.9090}{38.1273}{number}
\wordat{402.482}{165.731}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{413.009}{165.731}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{424.747}{165.731}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\glyphat{220.345}{139.163}{NewPXMI}{10.9091}{29} 
\glyphat{229.668}{143.669}{NewPXMI}{7.9701}{24} 
\wordat{235.144}{142.391}{zpl-Regular-lf-t1}{6.0800}{3.0386}{1}
\glyphat{238.920}{143.669}{NewPXMI_gnu}{7.9701}{16} 
\glyphat{245.444}{150.923}{txexs}{11.4873}{214} 
\glyphat{245.716}{125.358}{NewPXMI}{7.9701}{63} 
\glyphat{250.100}{125.358}{pxsys}{7.9701}{50} 
\glyphat{254.913}{125.358}{pxsys}{7.9701}{83} 
\glyphat{261.011}{139.163}{pxsys}{10.9091}{185} 
\wordat{264.786}{139.163}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{272.662}{139.163}{pxsys}{10.9091}{0} 
\glyphat{282.709}{139.163}{NewPXMI}{10.9091}{63} 
\glyphat{288.714}{143.669}{pxsys}{7.9701}{0} 
\glyphat{294.285}{143.669}{NewPXMI_gnu}{7.9701}{16} 
\glyphat{298.992}{139.163}{pxsys}{10.9091}{186} 
\glyphat{302.766}{143.669}{pxsys}{7.9701}{0} 
\glyphat{308.257}{143.669}{NewPXMI}{7.9701}{60} 
\glyphat{318.385}{139.163}{pxsys}{10.9091}{20} 
\glyphat{329.589}{139.163}{NewPXMI}{10.9091}{29} 
\glyphat{338.909}{143.669}{NewPXMI}{7.9701}{24} 
\wordat{344.385}{142.391}{zpl-Regular-lf-t1}{6.0800}{3.0386}{1}
\glyphat{348.161}{143.669}{NewPXMI_gnu}{7.9701}{16} 
\glyphat{352.369}{143.669}{pxsys}{7.9701}{184} 
\glyphat{357.940}{143.669}{NewPXMI}{7.9701}{62} 
\glyphat{361.878}{143.669}{pxsys}{7.9701}{185} 
\wordat{364.635}{143.669}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{368.620}{143.669}{pxsys}{7.9701}{186} 
\glyphat{372.203}{139.163}{NewPXMI}{10.9091}{150} 
\wordat{79.370}{101.965}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{101.636}{101.965}{NewPXMI_gnu}{10.9091}{16} 
\wordat{110.497}{101.965}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{121.558}{101.965}{zpl-Regular-lf-t1}{10.9090}{45.3103}{arbitrary.}
\wordat{171.931}{101.965}{zpl-Regular-lf-t1}{10.9090}{23.7790}{Each}
\wordat{198.814}{101.965}{zpl-Regular-lf-t1}{10.9090}{46.9460}{condition}
\glyphat{248.966}{101.965}{NewPXMI}{10.9091}{69} 
\glyphat{254.986}{100.329}{NewPXMI}{7.9701}{63} 
\glyphat{259.868}{101.965}{pxsys}{10.9091}{185} 
\glyphat{263.861}{101.965}{NewPXMI}{10.9091}{27} 
\glyphat{270.165}{100.329}{NewPXMI}{7.9701}{56} 
\glyphat{273.278}{101.965}{pxsys}{10.9091}{186} 
\glyphat{280.598}{101.965}{pxmiaX}{10.9091}{61} 
\glyphat{291.562}{101.965}{NewPXMI}{10.9091}{49} 
\glyphat{297.174}{100.329}{NewPXMI}{7.9701}{63} 
\glyphat{301.797}{100.329}{NewPXMI}{7.9701}{150} 
\glyphat{304.188}{100.329}{NewPXMI}{7.9701}{56} 
\wordat{310.401}{101.965}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{321.462}{101.965}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{340.155}{101.965}{zpl-Regular-lf-t1}{10.9090}{48.6039}{difference}
\wordat{391.864}{101.965}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{404.749}{101.965}{zpl-Regular-lf-t1}{10.9090}{18.5381}{two}
\wordat{426.392}{101.965}{zpl-Regular-lf-t1}{10.9090}{57.2387}{consecutive}
\wordat{486.724}{101.965}{zpl-Regular-lf-t1}{10.9090}{30.9895}{lower-}
\wordat{79.370}{87.874}{zpl-Regular-lf-t1}{10.9090}{32.2135}{bound}
\wordat{114.621}{87.874}{zpl-Regular-lf-t1}{10.9090}{54.4458}{conditions.}
\wordat{173.919}{87.874}{zpl-Regular-lf-t1}{10.9090}{12.9855}{By}
\wordat{189.942}{87.874}{zpl-Regular-lf-t1}{10.9090}{37.3432}{Lemma}
\wordat{230.312}{87.874}{zpl-Regular-lf-t1}{10.9090}{13.9091}{9.2}
\wordat{244.221}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{250.118}{87.874}{zpl-Regular-lf-t1}{10.9090}{47.3021}{including}
\wordat{300.447}{87.874}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{319.085}{87.874}{zpl-Regular-lf-t1}{10.9090}{30.3997}{whole}
\wordat{352.511}{87.874}{zpl-Regular-lf-t1}{10.9090}{20.2961}{ring}
\wordat{375.845}{87.874}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{392.892}{87.874}{zpl-Regular-lf-t1}{10.9090}{22.8777}{level}
\wordat{418.797}{87.874}{zpl-Regular-lf-t1}{10.9090}{24.1462}{zero,}
\wordat{446.058}{87.874}{zpl-Regular-lf-t1}{10.9090}{11.5835}{its}
\wordat{460.668}{87.874}{zpl-Regular-lf-t1}{10.9090}{44.2532}{indicator}
\wordat{507.948}{87.874}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(155.752,298.021){\hyperlink{sheet23}{\linkarea{\rule{15.629bp}{12.896bp}}}}
\put(286.147,282.610){\hyperlink{sheet25}{\linkarea{\rule{15.629bp}{14.624bp}}}}
\put(229.318,83.801){\hyperlink{sheet25}{\linkarea{\rule{15.901bp}{13.044bp}}}}
}}
\finishsheet
\startsheet{26}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{26}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.370}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{87.816}{751.561}{zpl-Regular-lf-t1}{10.9090}{32.7476}{signed}
\wordat{123.445}{751.561}{zpl-Regular-lf-t1}{10.9090}{21.2531}{sum}
\wordat{147.569}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{160.232}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{172.305}{751.561}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\wordat{199.266}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{204.939}{751.561}{NewPXMI}{10.9091}{25} 
\wordat{216.851}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.1931}{ball}
\wordat{237.926}{751.561}{zpl-Regular-lf-t1}{10.9090}{51.7419}{indicators.}
\wordat{294.063}{751.561}{zpl-Regular-lf-t1}{10.9090}{8.6570}{A}
\wordat{305.602}{751.561}{zpl-Regular-lf-t1}{10.9090}{30.1104}{vector}
\glyphat{338.697}{751.561}{NewPXMI}{10.9091}{49} 
\wordat{347.173}{751.561}{zpl-Regular-lf-t1}{10.9090}{44.6649}{therefore}
\wordat{394.720}{751.561}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{414.359}{751.561}{zpl-Regular-lf-t1}{10.9090}{44.2421}{indicator}
\wordat{461.483}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{469.918}{751.561}{zpl-Regular-lf-t1}{10.9090}{21.2531}{sum}
\wordat{494.053}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{506.716}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.1912}{at}
\wordat{79.370}{737.470}{zpl-Regular-lf-t1}{10.9090}{23.2296}{most}
\glyphat{105.335}{737.470}{pxsys}{10.9091}{185} 
\wordat{109.110}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{114.782}{737.470}{NewPXMI}{10.9091}{25} 
\glyphat{123.815}{737.470}{pxsys}{10.9091}{186} 
\glyphat{127.748}{741.430}{NewPXMI}{7.9701}{60} 
\glyphat{134.347}{741.430}{pxsys}{7.9701}{106} 
\glyphat{136.659}{741.430}{pxsys}{7.9701}{83} 
\glyphat{142.724}{741.430}{pxsys}{7.9701}{106} 
\glyphat{148.578}{737.470}{pxmiaX}{10.9091}{61} 
\glyphat{159.138}{737.470}{NewPXMI}{10.9091}{29} 
\glyphat{168.542}{741.430}{NewPXMI}{7.9701}{62} 
\glyphat{172.479}{741.430}{pxsys}{7.9701}{185} 
\wordat{175.237}{741.430}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{179.222}{741.430}{pxsys}{7.9701}{186} 
\wordat{185.215}{737.470}{zpl-Regular-lf-t1}{10.9090}{31.5918}{signed}
\wordat{219.544}{737.470}{zpl-Regular-lf-t1}{10.9090}{22.3601}{class}
\wordat{244.641}{737.470}{zpl-Regular-lf-t1}{10.9090}{49.9156}{indicators.}
\wordat{298.529}{737.470}{zpl-Regular-lf-t1}{10.9090}{11.4108}{At}
\wordat{312.677}{737.470}{zpl-Regular-lf-t1}{10.9090}{21.5228}{each}
\wordat{336.937}{737.470}{zpl-Regular-lf-t1}{10.9090}{28.4358}{prime}
\wordat{368.110}{737.470}{zpl-Regular-lf-t1}{10.9090}{59.9953}{intersections}
\wordat{430.843}{737.470}{zpl-Regular-lf-t1}{10.9090}{14.7493}{are}
\wordat{448.329}{737.470}{zpl-Regular-lf-t1}{10.9090}{22.1024}{balls}
\wordat{473.169}{737.470}{zpl-Regular-lf-t1}{10.9090}{10.1012}{or}
\wordat{486.008}{737.470}{zpl-Regular-lf-t1}{10.9090}{31.8065}{empty.}
\wordat{78.945}{723.379}{zpl-Regular-lf-t1}{10.9090}{32.4655}{Across}
\wordat{114.138}{723.379}{zpl-Regular-lf-t1}{10.9090}{33.5237}{primes}
\wordat{150.389}{723.379}{zpl-Regular-lf-t1}{10.9090}{16.4291}{use}
\wordat{169.545}{723.379}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{187.567}{723.379}{zpl-Regular-lf-t1}{10.9090}{38.6837}{Chinese}
\wordat{228.978}{723.379}{zpl-Regular-lf-t1}{10.9090}{50.3455}{remainder}
\wordat{282.051}{723.379}{zpl-Regular-lf-t1}{10.9090}{43.1454}{theorem.}
\wordat{92.387}{709.288}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{112.628}{709.288}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{138.799}{709.288}{zpl-Regular-lf-t1}{10.9090}{40.7592}{retained}
\glyphat{183.520}{709.288}{NewPXMI}{10.9091}{49} 
\wordat{192.973}{709.288}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{216.322}{709.288}{NewPXMI}{10.9091}{17} 
\glyphat{222.322}{709.288}{pxsys}{10.9091}{185} 
\glyphat{225.987}{709.288}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{232.849}{709.288}{pxsys}{10.9091}{186} 
\glyphat{241.227}{709.288}{pxsys}{10.9091}{20} 
\glyphat{253.991}{709.288}{NewPXMI}{10.9091}{29} 
\wordat{267.013}{709.288}{zpl-Regular-lf-t1}{10.9090}{27.1505}{every}
\wordat{298.014}{709.288}{zpl-Regular-lf-t1}{10.9090}{22.8443}{such}
\wordat{324.719}{709.288}{zpl-Regular-lf-t1}{10.9090}{23.1781}{class}
\wordat{351.747}{709.288}{zpl-Regular-lf-t1}{10.9090}{16.9802}{can}
\wordat{372.589}{709.288}{zpl-Regular-lf-t1}{10.9090}{11.4833}{be}
\wordat{387.933}{709.288}{zpl-Regular-lf-t1}{10.9090}{48.8376}{combined}
\wordat{440.621}{709.288}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{467.271}{709.288}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{486.721}{709.288}{zpl-Regular-lf-t1}{10.9090}{29.1869}{single}
\wordat{79.370}{695.197}{zpl-Regular-lf-t1}{10.9090}{58.3181}{good-prime}
\wordat{140.637}{695.197}{zpl-Regular-lf-t1}{10.9090}{25.9600}{class,}
\wordat{169.612}{695.197}{zpl-Regular-lf-t1}{10.9090}{24.7026}{since}
\wordat{197.264}{695.197}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{215.813}{695.197}{zpl-Regular-lf-t1}{10.9090}{35.8855}{moduli}
\wordat{254.658}{695.197}{zpl-Regular-lf-t1}{10.9090}{15.2888}{are}
\wordat{272.896}{695.197}{zpl-Regular-lf-t1}{10.9090}{43.2740}{coprime.}
\wordat{320.787}{695.197}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{342.363}{695.197}{zpl-Regular-lf-t1}{10.9090}{27.8293}{count}
\wordat{373.152}{695.197}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{385.815}{695.197}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{404.364}{695.197}{zpl-Regular-lf-t1}{10.9090}{38.0553}{interval}
\wordat{445.368}{695.197}{zpl-Regular-lf-t1}{10.9090}{31.2454}{differs}
\wordat{479.574}{695.197}{zpl-Regular-lf-t1}{10.9090}{24.0015}{from}
\glyphat{506.742}{695.197}{NewPXMI}{10.9091}{29} 
\wordat{79.370}{681.105}{zpl-Regular-lf-t1}{10.9090}{26.7389}{times}
\wordat{109.692}{681.105}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{128.875}{681.105}{zpl-Regular-lf-t1}{10.9090}{31.2677}{model}
\wordat{163.726}{681.105}{zpl-Regular-lf-t1}{10.9090}{54.5571}{probability}
\wordat{221.866}{681.105}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
}
\layer{
\wordat{235.230}{681.105}{zpl-Regular-lf-t1}{10.9090}{19.4616}{that}
\wordat{258.274}{681.105}{zpl-Regular-lf-t1}{10.9090}{48.8376}{combined}
\wordat{310.695}{681.105}{zpl-Regular-lf-t1}{10.9090}{23.1781}{class}
\wordat{337.467}{681.105}{zpl-Regular-lf-t1}{10.9090}{12.0063}{by}
\wordat{353.057}{681.105}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{365.831}{681.105}{zpl-Regular-lf-t1}{10.9090}{24.0905}{most}
\wordat{393.502}{681.105}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{401.858}{681.105}{pxsys}{10.9091}{184} 
\glyphat{412.386}{681.105}{NewPXMI}{10.9091}{51} 
\wordat{418.165}{681.105}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{424.741}{681.105}{zpl-Regular-lf-t1}{10.9090}{43.0292}{allowing}
\wordat{471.353}{681.105}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{488.946}{681.105}{zpl-Regular-lf-t1}{10.9090}{28.8641}{zeros.}
\wordat{79.370}{667.014}{zpl-Regular-lf-t1}{10.9090}{43.1738}{Multiply}
\wordat{125.504}{667.014}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\glyphat{140.482}{667.014}{pxsys}{10.9091}{106} 
\glyphat{143.973}{667.014}{NewPXMI}{10.9091}{50} 
\glyphat{148.820}{665.297}{NewPXMI}{7.9701}{49} 
\glyphat{153.407}{667.014}{pxsys}{10.9091}{185} 
\glyphat{157.072}{667.014}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{163.934}{667.014}{pxsys}{10.9091}{186} 
\glyphat{167.709}{667.014}{pxsys}{10.9091}{106} 
\wordat{173.832}{667.014}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{195.630}{667.014}{zpl-Regular-lf-t1}{10.9090}{21.2531}{sum}
\wordat{219.843}{667.014}{zpl-Regular-lf-t1}{10.9090}{27.3286}{using}
\wordat{250.132}{667.014}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{253.765}{667.014}{zpl-Regular-lf-t1}{10.9090}{13.6364}{9.5}
\wordat{267.401}{667.014}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{271.033}{667.014}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{278.455}{667.014}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{300.042}{667.014}{zpl-Regular-lf-t1}{10.9090}{21.8540}{total}
\wordat{324.856}{667.014}{zpl-Regular-lf-t1}{10.9090}{59.2750}{discrepancy}
\wordat{387.091}{667.014}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\glyphat{398.226}{667.014}{NewPXMI}{10.9091}{36} 
\glyphat{407.368}{667.014}{pxsys}{10.9091}{185} 
\glyphat{411.361}{667.014}{NewPXMI}{10.9091}{29} 
\wordat{420.524}{670.974}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{424.509}{670.974}{pxsys}{7.9701}{157} 
\wordat{428.367}{670.974}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{432.352}{670.974}{pxsys}{7.9701}{184} 
\glyphat{437.923}{670.974}{NewPXMI}{7.9701}{62} 
\glyphat{441.860}{670.974}{pxsys}{7.9701}{185} 
\wordat{444.618}{670.974}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{448.603}{670.974}{pxsys}{7.9701}{186} 
\glyphat{451.859}{667.014}{pxsys}{10.9091}{186} 
\wordat{455.633}{667.014}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{463.055}{667.014}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{484.642}{667.014}{zpl-Regular-lf-t1}{10.9090}{31.2677}{model}
\wordat{79.370}{652.923}{zpl-Regular-lf-t1}{10.9090}{15.3600}{tail}
\wordat{97.457}{652.923}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{109.708}{652.923}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{113.341}{652.923}{zpl-Regular-lf-t1}{10.9090}{13.6364}{9.5}
\wordat{126.977}{652.923}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{133.337}{652.923}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{143.865}{652.923}{zpl-Regular-lf-t1}{10.9090}{39.5782}{uniform}
\wordat{186.170}{652.923}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\glyphat{198.530}{652.923}{NewPXMI}{10.9091}{49} 
\wordat{206.854}{652.923}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{228.050}{652.923}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{246.072}{652.923}{zpl-Regular-lf-t1}{10.9090}{34.4510}{sample}
\wordat{283.250}{652.923}{zpl-Regular-lf-t1}{10.9090}{15.3600}{tail}
\wordat{301.337}{652.923}{zpl-Regular-lf-t1}{10.9090}{16.4291}{has}
\wordat{320.494}{652.923}{zpl-Regular-lf-t1}{10.9090}{36.3492}{already}
\wordat{359.570}{652.923}{zpl-Regular-lf-t1}{10.9090}{22.8328}{been}
\wordat{385.130}{652.923}{zpl-Regular-lf-t1}{10.9090}{46.2000}{bounded.}
\wordat{435.269}{652.923}{zpl-Regular-lf-t1}{10.9090}{20.8364}{This}
\wordat{458.832}{652.923}{zpl-Regular-lf-t1}{10.9090}{32.1273}{proves}
\wordat{493.687}{652.923}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{497.319}{652.923}{zpl-Regular-lf-t1}{10.9090}{13.6364}{9.1}
\wordat{510.956}{652.923}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\wordat{92.387}{638.832}{zpl-Regular-lf-t1}{10.9090}{15.8334}{For}
\wordat{110.952}{638.832}{zpl-Regular-lf-t1}{10.9090}{47.6077}{sharpness}
\wordat{161.292}{638.832}{zpl-Regular-lf-t1}{10.9090}{19.9100}{take}
\glyphat{184.150}{638.832}{NewPXMI}{10.9091}{27} 
\glyphat{190.652}{638.832}{pxsys}{10.9091}{185} 
\glyphat{194.208}{638.832}{NewPXMI}{10.9091}{41} 
\glyphat{201.572}{638.832}{pxsys}{10.9091}{186} 
\glyphat{208.379}{638.832}{pxmiaX}{10.9091}{61} 
\glyphat{218.503}{638.832}{NewPXMI}{10.9091}{41} 
\wordat{228.598}{638.832}{zpl-Regular-lf-t1}{10.9090}{18.2105}{and}
\glyphat{249.541}{638.832}{pxsys}{10.9091}{83} 
\glyphat{260.876}{638.832}{pxmiaX}{10.9091}{61} 
\glyphat{271.217}{638.832}{pxsys}{10.9091}{156} 
\wordat{279.212}{638.832}{zpl-Regular-lf-t1}{10.9090}{2.6891}{.}
\wordat{285.859}{638.832}{zpl-Regular-lf-t1}{10.9090}{18.0062}{The}
\wordat{306.598}{638.832}{zpl-Regular-lf-t1}{10.9090}{30.6987}{record}
\wordat{340.029}{638.832}{zpl-Regular-lf-t1}{10.9090}{53.3517}{determines}
\glyphat{396.218}{638.832}{NewPXMI}{10.9091}{38} 
\glyphat{405.192}{637.196}{NewPXMI}{7.9701}{27} 
\wordat{413.172}{638.832}{zpl-Regular-lf-t1}{10.9090}{23.2015}{from}
\wordat{439.106}{638.832}{zpl-Regular-lf-t1}{10.9090}{34.3451}{Section}
\wordat{476.183}{638.832}{zpl-Regular-lf-t1}{10.9090}{5.3782}{8}
\wordat{481.561}{638.832}{zpl-Regular-lf-t1}{10.9090}{2.6891}{.}
\wordat{488.208}{638.832}{zpl-Regular-lf-t1}{10.9090}{9.8851}{In}
\wordat{500.826}{638.832}{zpl-Regular-lf-t1}{10.9090}{15.0805}{the}
\wordat{79.370}{624.741}{zpl-Regular-lf-t1}{10.9090}{33.3818}{model,}
\wordat{115.479}{624.741}{zpl-Regular-lf-t1}{10.9090}{67.8546}{independence}
\wordat{186.061}{624.741}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\glyphat{222.608}{594.721}{txmiaSTbb}{11.4873}{80} 
\glyphat{228.995}{594.721}{pxsys}{10.9091}{185} 
}
\layer{
\glyphat{232.879}{594.721}{NewPXMI}{10.9091}{38} 
\glyphat{242.015}{599.226}{pxsys}{7.9701}{3} 
\glyphat{241.847}{591.057}{NewPXMI}{7.9701}{27} 
\glyphat{250.126}{594.721}{pxmiaX}{10.9091}{61} 
\glyphat{260.566}{594.721}{NewPXMI}{10.9091}{49} 
\glyphat{266.162}{594.721}{pxsys}{10.9091}{186} 
\glyphat{272.970}{594.721}{pxmiaX}{10.9091}{61} 
\wordat{296.439}{602.106}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{284.816}{586.792}{NewPXMI_gnu}{10.9091}{18} 
\glyphat{290.652}{586.792}{pxsys}{10.9091}{185} 
\wordat{294.427}{586.792}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{299.881}{586.792}{pxsys}{10.9091}{186} 
\glyphat{303.765}{586.792}{NewPXMI}{10.9091}{49} 
\wordat{309.361}{589.945}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{336.858}{594.721}{pxsys}{10.9091}{185} 
\glyphat{340.742}{594.721}{NewPXMI}{10.9091}{49} 
\glyphat{349.371}{594.721}{pxsys}{10.9091}{21} 
\wordat{360.356}{594.721}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{365.811}{594.721}{pxsys}{10.9091}{186} 
\glyphat{369.760}{594.721}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{561.663}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{100.819}{561.663}{zpl-Regular-lf-t1}{10.9090}{26.5052}{event}
\glyphat{130.487}{571.264}{pxsys}{10.9091}{112} 
\glyphat{138.778}{561.663}{NewPXMI}{10.9091}{29} 
\glyphat{151.803}{561.663}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{163.083}{561.663}{NewPXMI}{10.9091}{38} 
\glyphat{172.059}{560.027}{NewPXMI}{7.9701}{27} 
\glyphat{180.940}{561.663}{pxsys}{10.9091}{20} 
\wordat{192.525}{561.663}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{197.981}{571.264}{pxsys}{10.9091}{112} 
\glyphat{206.272}{561.663}{NewPXMI}{10.9091}{29} 
\wordat{218.597}{561.663}{zpl-Regular-lf-t1}{10.9090}{27.2730}{never}
\wordat{249.030}{561.663}{zpl-Regular-lf-t1}{10.9090}{31.7795}{occurs}
\wordat{283.970}{561.663}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{296.844}{561.663}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{315.605}{561.663}{zpl-Regular-lf-t1}{10.9090}{37.9329}{sample,}
\wordat{356.798}{561.663}{zpl-Regular-lf-t1}{10.9090}{41.0930}{whereas}
\wordat{401.062}{561.663}{zpl-Regular-lf-t1}{10.9090}{11.5835}{its}
\wordat{415.806}{561.663}{zpl-Regular-lf-t1}{10.9090}{31.2676}{model}
\wordat{450.233}{561.663}{zpl-Regular-lf-t1}{10.9090}{54.5570}{probability}
\wordat{507.951}{561.663}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\glyphat{79.370}{547.572}{pxsys}{10.9091}{29} 
\glyphat{93.486}{547.572}{NewPXMI}{10.9091}{29} 
\glyphat{102.648}{551.532}{pxsys}{7.9701}{0} 
\wordat{107.980}{551.532}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{111.965}{551.532}{pxsys}{7.9701}{157} 
\wordat{115.823}{551.532}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{120.305}{547.572}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{127.015}{547.572}{zpl-Regular-lf-t1}{10.9090}{21.2531}{This}
\wordat{150.983}{547.572}{zpl-Regular-lf-t1}{10.9090}{32.7810}{proves}
\wordat{186.479}{547.572}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{204.783}{547.572}{zpl-Regular-lf-t1}{10.9090}{26.8056}{claim}
\wordat{234.304}{547.572}{zpl-Regular-lf-t1}{10.9090}{28.1298}{about}
\wordat{265.149}{547.572}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{283.453}{547.572}{zpl-Regular-lf-t1}{10.9090}{31.0562}{power}
\wordat{317.225}{547.572}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{333.949}{547.572}{zpl-Regular-lf-t1}{10.9090}{44.3422}{bounded}
\wordat{381.006}{547.572}{zpl-Regular-lf-t1}{10.9090}{24.6358}{tests.}
\wordat{409.570}{547.572}{zpl-Regular-lf-t1}{10.9090}{7.3774}{It}
\wordat{419.662}{547.572}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\wordat{447.692}{547.572}{zpl-Regular-lf-t1}{10.9090}{12.5516}{no}
\wordat{462.958}{547.572}{zpl-Regular-lf-t1}{10.9090}{22.8443}{such}
\wordat{488.518}{547.572}{zpl-Regular-lf-t1}{10.9090}{27.6068}{lower}
\wordat{79.370}{533.481}{zpl-Regular-lf-t1}{10.9090}{31.5818}{bound}
\wordat{113.679}{533.481}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{130.141}{533.481}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{148.163}{533.481}{zpl-Regular-lf-t1}{10.9090}{28.6146}{single}
\wordat{179.505}{533.481}{zpl-Regular-lf-t1}{10.9090}{16.8000}{test}
\wordat{199.032}{533.481}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{211.348}{533.481}{zpl-Regular-lf-t1}{10.9090}{74.2473}{squarefreeness.}
\put(508.599,533.481){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{503.035}{zpl-Bold-lf-t1}{11.9550}{14.9440}{10.}
\wordat{100.531}{503.035}{zpl-Bold-lf-t1}{11.9550}{59.5967}{Squarefree}
\wordat{163.116}{503.035}{zpl-Bold-lf-t1}{11.9550}{34.9570}{values}
\wordat{201.062}{503.035}{zpl-Bold-lf-t1}{11.9550}{11.2857}{in}
\wordat{215.336}{503.035}{zpl-Bold-lf-t1}{11.9550}{54.4440}{translated}
\wordat{272.769}{503.035}{zpl-Bold-lf-t1}{11.9550}{47.9882}{intervals}
\wordat{79.370}{481.970}{zpl-Regular-lf-t1}{10.9090}{15.8334}{For}
\wordat{97.925}{481.970}{zpl-Regular-lf-t1}{10.9090}{5.3782}{a}
\wordat{106.035}{481.970}{zpl-Regular-lf-t1}{10.9090}{23.5027}{fixed}
\wordat{132.270}{481.970}{zpl-Regular-lf-t1}{10.9090}{54.4380}{polynomial}
\glyphat{189.656}{481.970}{NewPXMI}{10.9091}{27} 
\wordat{196.158}{481.970}{zpl-Regular-lf-t1}{10.9090}{2.6891}{,}
\wordat{201.568}{481.970}{zpl-Regular-lf-t1}{10.9090}{51.0713}{translation}
\wordat{255.372}{481.970}{zpl-Regular-lf-t1}{10.9090}{45.3920}{preserves}
\wordat{303.496}{481.970}{zpl-Regular-lf-t1}{10.9090}{15.0805}{the}
\wordat{321.309}{481.970}{zpl-Regular-lf-t1}{10.9090}{22.2872}{local}
\wordat{346.317}{481.970}{zpl-Regular-lf-t1}{10.9090}{42.0252}{densities}
\wordat{391.064}{481.970}{zpl-Regular-lf-t1}{10.9090}{22.1044}{even}
\wordat{415.889}{481.970}{zpl-Regular-lf-t1}{10.9090}{26.6436}{when}
\wordat{445.265}{481.970}{zpl-Regular-lf-t1}{10.9090}{15.0805}{the}
\wordat{463.067}{481.970}{zpl-Regular-lf-t1}{10.9090}{52.8353}{coefficients}
\wordat{79.370}{467.879}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{92.578}{467.879}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{111.595}{467.879}{zpl-Regular-lf-t1}{10.9090}{42.3727}{translate}
\wordat{157.395}{467.879}{zpl-Regular-lf-t1}{10.9090}{25.8264}{grow}
\wordat{186.637}{467.879}{zpl-Regular-lf-t1}{10.9090}{27.0727}{faster}
\wordat{217.126}{467.879}{zpl-Regular-lf-t1}{10.9090}{22.3102}{than}
\wordat{242.863}{467.879}{zpl-Regular-lf-t1}{10.9090}{17.8371}{any}
\wordat{264.127}{467.879}{zpl-Regular-lf-t1}{10.9090}{24.3242}{fixed}
}
\layer{
\wordat{291.879}{467.879}{zpl-Regular-lf-t1}{10.9090}{31.0562}{power}
\wordat{326.362}{467.879}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{339.559}{467.879}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{358.576}{467.879}{zpl-Regular-lf-t1}{10.9090}{31.5013}{length}
\wordat{393.504}{467.879}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{406.701}{467.879}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{425.718}{467.879}{zpl-Regular-lf-t1}{10.9090}{40.8371}{interval.}
\wordat{472.575}{467.879}{zpl-Regular-lf-t1}{10.9090}{24.3131}{Here}
\wordat{500.304}{467.879}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{79.370}{453.788}{zpl-Regular-lf-t1}{10.9090}{55.6910}{logarithmic}
\wordat{137.788}{453.788}{zpl-Regular-lf-t1}{10.9090}{58.3310}{dependence}
\wordat{198.846}{453.788}{zpl-Regular-lf-t1}{10.9090}{12.3055}{on}
\wordat{213.879}{453.788}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{231.901}{453.788}{zpl-Regular-lf-t1}{10.9090}{30.7200}{height}
\wordat{265.348}{453.788}{zpl-Regular-lf-t1}{10.9090}{9.5237}{in}
\wordat{277.599}{453.788}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{281.232}{453.788}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.2}
\wordat{294.868}{453.788}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{301.228}{453.788}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{311.756}{453.788}{zpl-Regular-lf-t1}{10.9090}{32.5418}{useful.}
\wordat{79.370}{430.731}{zpl-Italic-lf-t1}{10.9090}{23.4109}{Proof}
\wordat{105.508}{430.731}{zpl-Italic-lf-t1}{10.9090}{7.8764}{of}
\wordat{116.112}{430.731}{zpl-Italic-lf-t1}{10.9090}{37.9091}{Theorem}
\wordat{156.748}{430.731}{zpl-Italic-lf-t1}{10.9090}{8.4873}{D}
\wordat{165.236}{430.731}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{172.872}{430.731}{zpl-Regular-lf-t1}{10.9090}{15.2296}{We}
\wordat{190.828}{430.731}{zpl-Regular-lf-t1}{10.9090}{20.4678}{may}
\wordat{214.023}{430.731}{zpl-Regular-lf-t1}{10.9090}{19.9504}{take}
\glyphat{236.923}{430.731}{NewPXMI}{10.9091}{29} 
\wordat{248.817}{430.731}{zpl-Regular-lf-t1}{10.9090}{52.4682}{sufficiently}
\wordat{304.012}{430.731}{zpl-Regular-lf-t1}{10.9090}{23.6150}{large}
\wordat{330.354}{430.731}{zpl-Regular-lf-t1}{10.9090}{9.4094}{in}
\wordat{342.490}{430.731}{zpl-Regular-lf-t1}{10.9090}{27.1287}{terms}
\wordat{372.357}{430.731}{zpl-Regular-lf-t1}{10.9090}{9.4740}{of}
\glyphat{384.774}{430.731}{NewPXMI}{10.9091}{27} 
\wordat{391.276}{430.731}{zpl-Regular-lf-t1}{10.9090}{2.6945}{,}
\wordat{396.697}{430.731}{zpl-Regular-lf-t1}{10.9090}{23.9276}{since}
\wordat{423.363}{430.731}{zpl-Regular-lf-t1}{10.9090}{15.1111}{the}
\wordat{441.201}{430.731}{zpl-Regular-lf-t1}{10.9090}{28.6592}{trivial}
\wordat{472.587}{430.731}{zpl-Regular-lf-t1}{10.9090}{31.2029}{bound}
\glyphat{506.742}{430.731}{NewPXMI}{10.9091}{29} 
\wordat{79.370}{416.639}{zpl-Regular-lf-t1}{10.9090}{36.1119}{suffices}
\wordat{118.198}{416.639}{zpl-Regular-lf-t1}{10.9090}{13.8994}{for}
\wordat{134.813}{416.639}{zpl-Regular-lf-t1}{10.9090}{43.9944}{bounded}
\glyphat{181.745}{416.639}{NewPXMI}{10.9091}{29} 
\wordat{190.909}{416.639}{zpl-Regular-lf-t1}{10.9090}{2.7600}{.}
\wordat{197.599}{416.639}{zpl-Regular-lf-t1}{10.9090}{16.9243}{Put}
\glyphat{217.026}{416.639}{NewPXMI}{10.9091}{46} 
\glyphat{227.859}{416.639}{pxmiaX}{10.9091}{61} 
\glyphat{238.408}{416.639}{NewPXMI}{10.9091}{29} 
\wordat{247.566}{420.599}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{251.551}{420.599}{pxsys}{7.9701}{157} 
\wordat{255.409}{420.599}{zpl-Regular-lf-t1}{7.9700}{3.9851}{3}
\wordat{262.608}{416.639}{zpl-Regular-lf-t1}{10.9090}{18.6907}{and}
\wordat{284.015}{416.639}{zpl-Regular-lf-t1}{10.9090}{40.6052}{suppose}
\wordat{327.336}{416.639}{zpl-Regular-lf-t1}{10.9090}{19.3090}{that}
\glyphat{349.142}{416.639}{NewPXMI}{10.9091}{46} 
\glyphat{359.975}{416.639}{pxsys}{10.9091}{21} 
\wordat{370.960}{416.639}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{379.126}{416.639}{zpl-Regular-lf-t1}{10.9090}{37.6134}{exceeds}
\wordat{419.455}{416.639}{zpl-Regular-lf-t1}{10.9090}{26.9376}{every}
\wordat{449.109}{416.639}{zpl-Regular-lf-t1}{10.9090}{29.2450}{prime}
\wordat{481.070}{416.639}{zpl-Regular-lf-t1}{10.9090}{9.6379}{in}
\glyphat{493.313}{416.639}{pxmiaX}{10.9091}{6} 
\glyphat{500.786}{416.639}{pxsys}{10.9091}{185} 
\glyphat{504.778}{416.639}{NewPXMI}{10.9091}{27} 
\glyphat{511.280}{416.639}{pxsys}{10.9091}{186} 
\wordat{515.055}{416.639}{zpl-Regular-lf-t1}{10.9090}{2.7600}{.}
\wordat{78.945}{402.548}{zpl-Regular-lf-t1}{10.9090}{14.8364}{An}
\wordat{96.498}{402.548}{zpl-Regular-lf-t1}{10.9090}{36.8728}{asterisk}
\wordat{136.076}{402.548}{zpl-Regular-lf-t1}{10.9090}{38.0619}{restricts}
\wordat{176.854}{402.548}{zpl-Regular-lf-t1}{10.9090}{5.4545}{a}
\wordat{185.025}{402.548}{zpl-Regular-lf-t1}{10.9090}{20.8364}{sum}
\wordat{208.567}{402.548}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\wordat{220.687}{402.548}{zpl-Regular-lf-t1}{10.9090}{50.6946}{squarefree}
\wordat{274.098}{402.548}{zpl-Regular-lf-t1}{10.9090}{37.9964}{positive}
\wordat{314.800}{402.548}{zpl-Regular-lf-t1}{10.9090}{41.0400}{integers.}
\wordat{359.778}{402.548}{zpl-Regular-lf-t1}{10.9090}{11.6073}{At}
\wordat{374.102}{402.548}{zpl-Regular-lf-t1}{10.9090}{24.6436}{good}
\wordat{401.451}{402.548}{zpl-Regular-lf-t1}{10.9090}{36.2509}{primes,}
\wordat{440.418}{402.548}{zpl-Regular-lf-t1}{10.9090}{32.1710}{simple}
\wordat{475.305}{402.548}{zpl-Regular-lf-t1}{10.9090}{24.2400}{roots}
\wordat{502.262}{402.548}{zpl-Regular-lf-t1}{10.9090}{13.6473}{lift}
\wordat{79.370}{388.457}{zpl-Regular-lf-t1}{10.9090}{43.8415}{uniquely}
\wordat{126.105}{388.457}{zpl-Regular-lf-t1}{10.9090}{24.0016}{from}
\glyphat{153.313}{388.457}{NewPXMI}{10.9091}{63} 
\wordat{162.197}{388.457}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\glyphat{175.002}{388.457}{NewPXMI}{10.9091}{63} 
\wordat{181.002}{392.417}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{185.485}{388.457}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{192.673}{388.457}{zpl-Regular-lf-t1}{10.9090}{34.1162}{Hence,}
\wordat{229.716}{388.457}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{246.607}{388.457}{zpl-Regular-lf-t1}{10.9090}{51.7084}{squarefree}
\glyphat{301.529}{388.457}{NewPXMI}{10.9091}{50} 
\wordat{306.515}{388.457}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{312.328}{388.457}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{318.782}{386.821}{NewPXMI}{7.9701}{27} 
\glyphat{324.031}{388.457}{pxsys}{10.9091}{185} 
\glyphat{328.133}{388.457}{NewPXMI}{10.9091}{50} 
\wordat{333.118}{392.417}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
}
\layer{
\glyphat{337.601}{388.457}{pxsys}{10.9091}{186} 
\glyphat{344.626}{388.457}{pxsys}{10.9091}{28} 
\glyphat{355.484}{386.821}{NewPXMI}{7.9701}{27} 
\glyphat{364.308}{388.457}{NewPXMI}{10.9091}{51} 
\glyphat{370.329}{392.417}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{376.275}{392.417}{pxsys}{7.9701}{185} 
\glyphat{379.271}{392.417}{NewPXMI}{7.9701}{50} 
\glyphat{382.914}{392.417}{pxsys}{7.9701}{186} 
\wordat{389.053}{388.457}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{403.952}{388.457}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{422.435}{388.457}{zpl-Regular-lf-t1}{10.9090}{39.4573}{Chinese}
\wordat{464.774}{388.457}{zpl-Regular-lf-t1}{10.9090}{51.3524}{remainder}
\wordat{79.370}{374.366}{zpl-Regular-lf-t1}{10.9090}{42.6709}{theorem.}
\wordat{125.979}{374.366}{zpl-Regular-lf-t1}{10.9090}{36.5211}{Writing}
\glyphat{165.339}{374.366}{NewPXMI_gnu}{10.9091}{31} 
\glyphat{170.978}{372.649}{NewPXMI}{7.9701}{51} 
\glyphat{175.700}{374.366}{pxsys}{10.9091}{185} 
\glyphat{179.802}{374.366}{NewPXMI}{10.9091}{50} 
\glyphat{184.787}{374.366}{pxsys}{10.9091}{186} 
\wordat{191.286}{374.366}{zpl-Regular-lf-t1}{10.9090}{13.5835}{for}
\wordat{207.588}{374.366}{zpl-Regular-lf-t1}{10.9090}{15.1371}{the}
\wordat{225.444}{374.366}{zpl-Regular-lf-t1}{10.9090}{37.7079}{number}
\wordat{265.882}{374.366}{zpl-Regular-lf-t1}{10.9090}{9.4836}{of}
\wordat{278.084}{374.366}{zpl-Regular-lf-t1}{10.9090}{37.7726}{ordered}
\wordat{318.576}{374.366}{zpl-Regular-lf-t1}{10.9090}{64.5620}{factorizations}
\wordat{385.867}{374.366}{zpl-Regular-lf-t1}{10.9090}{9.4836}{of}
\glyphat{398.399}{374.366}{NewPXMI}{10.9091}{50} 
\wordat{406.109}{374.366}{zpl-Regular-lf-t1}{10.9090}{18.7191}{into}
\glyphat{427.879}{374.366}{NewPXMI}{10.9091}{51} 
\wordat{436.385}{374.366}{zpl-Regular-lf-t1}{10.9090}{37.5784}{positive}
\wordat{476.682}{374.366}{zpl-Regular-lf-t1}{10.9090}{40.5885}{integers,}
\wordat{78.912}{360.275}{zpl-Regular-lf-t1}{10.9090}{14.1762}{we}
\wordat{96.282}{360.275}{zpl-Regular-lf-t1}{10.9090}{22.8443}{have}
\glyphat{122.645}{360.275}{NewPXMI}{10.9091}{51} 
\glyphat{128.666}{364.235}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{134.612}{364.235}{pxsys}{7.9701}{185} 
\glyphat{137.608}{364.235}{NewPXMI}{7.9701}{50} 
\glyphat{141.251}{364.235}{pxsys}{7.9701}{186} 
\glyphat{148.190}{360.275}{pxsys}{10.9091}{20} 
\glyphat{159.939}{360.275}{NewPXMI_gnu}{10.9091}{31} 
\glyphat{165.573}{358.558}{NewPXMI}{7.9701}{51} 
\glyphat{170.296}{360.275}{pxsys}{10.9091}{185} 
\glyphat{174.398}{360.275}{NewPXMI}{10.9091}{50} 
\glyphat{179.383}{360.275}{pxsys}{10.9091}{186} 
\wordat{183.157}{360.275}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{191.291}{360.275}{zpl-Regular-lf-t1}{10.9090}{48.1032}{Summing}
\wordat{242.588}{360.275}{zpl-Regular-lf-t1}{10.9090}{21.3755}{over}
\wordat{267.168}{360.275}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{285.962}{360.275}{zpl-Regular-lf-t1}{10.9090}{19.3058}{first}
\glyphat{308.790}{360.275}{NewPXMI}{10.9091}{51} 
\glyphat{317.255}{360.275}{pxsys}{10.9091}{0} 
\wordat{327.237}{360.275}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{335.892}{360.275}{zpl-Regular-lf-t1}{10.9090}{32.8032}{factors}
\wordat{371.900}{360.275}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{393.932}{360.275}{zpl-Regular-lf-t1}{10.9090}{48.1143}{bounding}
\wordat{445.240}{360.275}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{464.034}{360.275}{zpl-Regular-lf-t1}{10.9090}{38.8898}{number}
\wordat{506.128}{360.275}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{79.370}{346.184}{zpl-Regular-lf-t1}{10.9090}{35.0182}{choices}
\wordat{117.115}{346.184}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{129.432}{346.184}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{147.454}{346.184}{zpl-Regular-lf-t1}{10.9090}{16.6473}{last}
\wordat{166.828}{346.184}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\wordat{181.326}{346.184}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{199.348}{346.184}{zpl-Regular-lf-t1}{10.9090}{70.3855}{corresponding}
\wordat{272.461}{346.184}{zpl-Regular-lf-t1}{10.9090}{40.3419}{quotient}
\wordat{315.530}{346.184}{zpl-Regular-lf-t1}{10.9090}{27.5455}{gives,}
\wordat{345.803}{346.184}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\glyphat{362.374}{346.184}{NewPXMI}{10.9091}{67} 
\glyphat{369.694}{346.184}{pxsys}{10.9091}{21} 
\wordat{380.679}{346.184}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{386.134}{346.184}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{155.424}{326.608}{pxsys}{7.9701}{3} 
\glyphat{149.376}{324.306}{txexs}{11.4873}{213} 
\glyphat{150.761}{299.593}{NewPXMI}{7.9701}{50} 
\glyphat{154.403}{299.593}{pxsys}{7.9701}{20} 
\glyphat{160.293}{299.593}{NewPXMI}{7.9701}{67} 
\glyphat{166.499}{312.546}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{172.953}{310.910}{NewPXMI}{7.9701}{27} 
\glyphat{178.201}{312.546}{pxsys}{10.9091}{185} 
\glyphat{182.303}{312.546}{NewPXMI}{10.9091}{50} 
\wordat{187.289}{317.052}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{191.772}{312.546}{pxsys}{10.9091}{186} 
\glyphat{198.579}{312.546}{pxsys}{10.9091}{28} 
\glyphat{209.438}{310.910}{NewPXMI}{7.9701}{27} 
\glyphat{217.826}{312.546}{NewPXMI}{10.9091}{67} 
\glyphat{222.113}{312.546}{pxsys}{10.9091}{185} 
\wordat{225.888}{312.546}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{241.084}{312.546}{pxsys}{10.9091}{185} 
\wordat{244.859}{312.546}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{250.422}{312.546}{NewPXMI}{10.9091}{67} 
\glyphat{254.710}{312.546}{pxsys}{10.9091}{186} 
\glyphat{258.484}{312.546}{pxsys}{10.9091}{186} 
\glyphat{262.497}{317.052}{NewPXMI}{7.9701}{51} 
\glyphat{266.721}{317.052}{pxsys}{7.9701}{0} 
\wordat{272.053}{317.052}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{276.864}{312.546}{NewPXMI}{10.9091}{150} 
\glyphat{309.494}{326.608}{pxsys}{7.9701}{3} 
\glyphat{303.446}{324.306}{txexs}{11.4873}{213} 
\glyphat{304.899}{299.593}{NewPXMI}{7.9701}{50} 
}
\layer{
\glyphat{308.709}{299.593}{NewPXMI_gnu}{7.9701}{55} 
\glyphat{314.296}{299.593}{NewPXMI}{7.9701}{67} 
\glyphat{321.765}{320.815}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{328.219}{319.179}{NewPXMI}{7.9701}{27} 
\glyphat{333.467}{320.815}{pxsys}{10.9091}{185} 
\glyphat{337.569}{320.815}{NewPXMI}{10.9091}{50} 
\wordat{342.554}{324.775}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{347.037}{320.815}{pxsys}{10.9091}{186} 
\glyphat{331.663}{304.618}{NewPXMI}{10.9091}{50} 
\wordat{336.649}{307.770}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{355.038}{312.546}{pxsys}{10.9091}{28} 
\glyphat{365.899}{310.910}{NewPXMI}{7.9701}{27} 
\glyphat{374.287}{312.546}{NewPXMI}{10.9091}{67} 
\glyphat{378.574}{317.052}{pxsys}{7.9701}{0} 
\wordat{383.906}{317.052}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{388.389}{312.546}{pxsys}{10.9091}{185} 
\wordat{392.164}{312.546}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{407.360}{312.546}{pxsys}{10.9091}{185} 
\wordat{411.134}{312.546}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{416.698}{312.546}{NewPXMI}{10.9091}{67} 
\glyphat{420.985}{312.546}{pxsys}{10.9091}{186} 
\glyphat{424.760}{312.546}{pxsys}{10.9091}{186} 
\glyphat{428.773}{317.052}{NewPXMI}{7.9701}{51} 
\glyphat{432.997}{317.052}{pxsys}{7.9701}{0} 
\wordat{438.329}{317.052}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{442.987}{312.546}{NewPXMI}{10.9091}{149} 
\wordat{490.638}{312.546}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(10.1)}
\wordat{79.032}{278.028}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{100.021}{278.028}{zpl-Regular-lf-t1}{10.9090}{33.6655}{second}
\wordat{136.414}{278.028}{zpl-Regular-lf-t1}{10.9090}{31.5818}{bound}
\wordat{170.723}{278.028}{zpl-Regular-lf-t1}{10.9090}{35.0182}{follows}
\wordat{208.468}{278.028}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\wordat{222.967}{278.028}{zpl-Regular-lf-t1}{10.9090}{46.0582}{summing}
\wordat{271.752}{278.028}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{289.774}{278.028}{zpl-Regular-lf-t1}{10.9090}{18.9273}{first}
\wordat{311.429}{278.028}{zpl-Regular-lf-t1}{10.9090}{20.9454}{over}
\wordat{335.101}{278.028}{zpl-Regular-lf-t1}{10.9090}{32.5964}{dyadic}
\wordat{370.425}{278.028}{zpl-Regular-lf-t1}{10.9090}{34.3746}{ranges.}
\wordat{79.032}{260.948}{zpl-Italic-lf-t1}{10.9090}{30.9164}{Primes}
\wordat{112.676}{260.948}{zpl-Italic-lf-t1}{10.9090}{11.5200}{up}
\wordat{126.923}{260.948}{zpl-Italic-lf-t1}{10.9090}{8.2582}{to}
\glyphat{137.690}{260.948}{NewPXMI}{10.9091}{46} 
\wordat{145.490}{260.948}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{153.672}{260.948}{zpl-Regular-lf-t1}{10.9090}{11.6073}{At}
\wordat{168.007}{260.948}{zpl-Regular-lf-t1}{10.9090}{21.8727}{each}
\wordat{192.607}{260.948}{zpl-Regular-lf-t1}{10.9090}{33.6873}{integer}
\glyphat{229.239}{260.948}{NewPXMI}{10.9091}{61} 
\wordat{238.578}{260.948}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{250.894}{260.948}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{268.916}{260.948}{zpl-Regular-lf-t1}{10.9090}{40.0255}{interval,}
\wordat{311.669}{260.948}{zpl-Regular-lf-t1}{10.9090}{13.4073}{set}
\glyphat{180.425}{234.157}{NewPXMI}{10.9091}{40} 
\glyphat{186.818}{234.157}{pxsys}{10.9091}{185} 
\glyphat{190.810}{234.157}{NewPXMI}{10.9091}{61} 
\glyphat{197.421}{234.157}{pxsys}{10.9091}{186} 
\glyphat{204.229}{234.157}{pxmiaX}{10.9091}{61} 
\glyphat{214.560}{234.157}{pxsys}{10.9091}{102} 
\glyphat{220.134}{234.157}{NewPXMI}{10.9091}{63} 
\glyphat{229.167}{234.157}{pxsys}{10.9091}{20} 
\glyphat{239.934}{234.157}{NewPXMI}{10.9091}{46} 
\wordat{250.767}{234.157}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{256.854}{234.157}{NewPXMI}{10.9091}{63} 
\wordat{262.849}{238.662}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{270.363}{234.157}{pxsys}{10.9091}{106} 
\glyphat{276.778}{234.157}{NewPXMI}{10.9091}{27} 
\glyphat{283.279}{234.157}{pxsys}{10.9091}{185} 
\glyphat{287.272}{234.157}{NewPXMI}{10.9091}{61} 
\glyphat{293.883}{234.157}{pxsys}{10.9091}{186} 
\glyphat{297.658}{234.157}{pxsys}{10.9091}{103} 
\glyphat{303.243}{234.157}{NewPXMI}{10.9091}{150} 
\glyphat{329.599}{234.157}{NewPXMI}{10.9091}{41} 
\glyphat{336.963}{234.157}{pxsys}{10.9091}{185} 
\glyphat{340.956}{234.157}{NewPXMI}{10.9091}{61} 
\glyphat{347.567}{234.157}{pxsys}{10.9091}{186} 
\glyphat{354.374}{234.157}{pxmiaX}{10.9091}{61} 
\glyphat{369.821}{245.917}{txexs}{11.4873}{213} 
\glyphat{369.740}{220.634}{NewPXMI}{7.9701}{49} 
\glyphat{373.829}{220.634}{pxsys}{7.9701}{20} 
\glyphat{379.479}{220.634}{NewPXMI}{7.9701}{46} 
\glyphat{364.784}{211.662}{NewPXMI}{7.9701}{49} 
\wordat{368.873}{214.555}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{372.409}{211.662}{pxsys}{7.9701}{106} 
\glyphat{374.880}{211.662}{NewPXMI}{7.9701}{27} 
\glyphat{379.630}{211.662}{pxsys}{7.9701}{185} 
\glyphat{382.547}{211.662}{NewPXMI}{7.9701}{61} 
\glyphat{387.377}{211.662}{pxsys}{7.9701}{186} 
\glyphat{391.953}{234.157}{NewPXMI_gnu}{10.9091}{24} 
\glyphat{398.618}{234.157}{pxsys}{10.9091}{185} 
\glyphat{402.502}{234.157}{NewPXMI}{10.9091}{49} 
\glyphat{408.098}{234.157}{pxsys}{10.9091}{186} 
\glyphat{412.048}{234.157}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{188.604}{zpl-Regular-lf-t1}{10.9090}{7.1629}{If}
\glyphat{88.985}{188.604}{NewPXMI}{10.9091}{40} 
\glyphat{95.378}{188.604}{pxsys}{10.9091}{185} 
\glyphat{99.370}{188.604}{NewPXMI}{10.9091}{61} 
\glyphat{105.981}{188.604}{pxsys}{10.9091}{186} 
\wordat{112.098}{188.604}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{122.083}{188.604}{zpl-Regular-lf-t1}{10.9090}{29.9773}{empty}
\wordat{154.402}{188.604}{zpl-Regular-lf-t1}{10.9090}{21.2215}{then}
\glyphat{177.745}{188.604}{NewPXMI}{10.9091}{41} 
}
\layer{
\glyphat{185.109}{188.604}{pxsys}{10.9091}{185} 
\glyphat{189.101}{188.604}{NewPXMI}{10.9091}{61} 
\glyphat{195.712}{188.604}{pxsys}{10.9091}{186} 
\glyphat{202.520}{188.604}{pxmiaX}{10.9091}{61} 
\wordat{212.850}{188.604}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{218.300}{188.604}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{224.779}{188.604}{zpl-Regular-lf-t1}{10.9090}{49.5203}{Otherwise}
\wordat{276.640}{188.604}{zpl-Regular-lf-t1}{10.9090}{11.9845}{fix}
\wordat{290.966}{188.604}{zpl-Regular-lf-t1}{10.9090}{17.1803}{one}
\glyphat{310.165}{188.604}{NewPXMI}{10.9091}{18} 
\glyphat{318.423}{188.604}{pxsys}{10.9091}{50} 
\glyphat{328.154}{188.604}{NewPXMI}{10.9091}{40} 
\glyphat{334.547}{188.604}{pxsys}{10.9091}{185} 
\glyphat{338.540}{188.604}{NewPXMI}{10.9091}{61} 
\glyphat{345.150}{188.604}{pxsys}{10.9091}{186} 
\wordat{351.263}{188.604}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{371.704}{188.604}{zpl-Regular-lf-t1}{10.9090}{19.1046}{pair}
\wordat{393.150}{188.604}{zpl-Regular-lf-t1}{10.9090}{21.4353}{each}
\wordat{416.927}{188.604}{zpl-Regular-lf-t1}{10.9090}{49.6807}{squarefree}
\glyphat{469.062}{188.604}{NewPXMI}{10.9091}{49} 
\wordat{477.001}{188.604}{zpl-Regular-lf-t1}{10.9090}{38.9043}{coprime}
\wordat{79.370}{174.512}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\glyphat{92.015}{174.512}{NewPXMI}{10.9091}{18} 
\wordat{100.618}{174.512}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{126.891}{174.512}{NewPXMI}{10.9091}{49} 
\glyphat{132.160}{174.512}{NewPXMI}{10.9091}{18} 
\wordat{137.386}{174.512}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{146.054}{174.512}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{168.064}{174.512}{zpl-Regular-lf-t1}{10.9090}{55.7477}{unmatched}
\wordat{227.194}{174.512}{zpl-Regular-lf-t1}{10.9090}{27.9962}{terms}
\wordat{258.573}{174.512}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\glyphat{271.447}{174.512}{NewPXMI}{10.9091}{41} 
\glyphat{278.811}{174.512}{pxsys}{10.9091}{185} 
\glyphat{282.803}{174.512}{NewPXMI}{10.9091}{61} 
\glyphat{289.414}{174.512}{pxsys}{10.9091}{186} 
\wordat{296.567}{174.512}{zpl-Regular-lf-t1}{10.9090}{31.7572}{satisfy}
\glyphat{331.811}{174.512}{NewPXMI}{10.9091}{49} 
\glyphat{341.346}{174.512}{pxsys}{10.9091}{20} 
\glyphat{353.007}{174.512}{NewPXMI}{10.9091}{46} 
\glyphat{364.975}{174.512}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{376.560}{174.512}{NewPXMI}{10.9091}{49} 
\glyphat{381.829}{174.512}{NewPXMI}{10.9091}{18} 
\glyphat{390.982}{174.512}{pxsys}{10.9091}{20} 
\glyphat{402.655}{174.512}{NewPXMI}{10.9091}{46} 
\wordat{410.453}{178.472}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{414.937}{174.512}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{423.605}{174.512}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{443.367}{174.512}{zpl-Regular-lf-t1}{10.9090}{18.2265}{this}
\glyphat{465.192}{174.512}{NewPXMI}{10.9091}{61} 
\wordat{475.181}{174.512}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{494.153}{174.512}{zpl-Regular-lf-t1}{10.9090}{22.0765}{map}
\glyphat{79.479}{160.421}{NewPXMI}{10.9091}{49} 
\glyphat{88.108}{160.421}{pxsys}{10.9091}{55} 
\glyphat{88.108}{160.421}{pxsys}{10.9091}{33} 
\glyphat{103.217}{160.421}{NewPXMI}{10.9091}{50} 
\glyphat{111.224}{160.421}{pxmiaX}{10.9091}{61} 
\glyphat{121.664}{160.421}{NewPXMI}{10.9091}{49} 
\glyphat{126.934}{160.421}{NewPXMI}{10.9091}{18} 
\wordat{134.886}{160.421}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{145.414}{160.421}{zpl-Regular-lf-t1}{10.9090}{39.8291}{injective}
\wordat{187.970}{160.421}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{209.494}{160.421}{NewPXMI}{10.9091}{50} 
\wordat{214.480}{164.381}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{221.993}{160.421}{pxsys}{10.9091}{106} 
\glyphat{228.408}{160.421}{NewPXMI}{10.9091}{27} 
\glyphat{234.909}{160.421}{pxsys}{10.9091}{185} 
\glyphat{238.902}{160.421}{NewPXMI}{10.9091}{61} 
\glyphat{245.513}{160.421}{pxsys}{10.9091}{186} 
\wordat{249.288}{160.421}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{255.953}{160.421}{zpl-Regular-lf-t1}{10.9090}{24.2400}{Thus}
\glyphat{186.551}{138.543}{txexs}{11.4873}{213} 
\glyphat{175.436}{113.432}{NewPXMI}{7.9701}{71} 
\glyphat{179.987}{113.432}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{185.654}{113.432}{NewPXMI}{7.9701}{61} 
\glyphat{190.484}{113.432}{pxsys}{7.9701}{20} 
\glyphat{196.533}{113.432}{NewPXMI}{7.9701}{71} 
\glyphat{200.916}{113.432}{pxsys}{7.9701}{184} 
\glyphat{206.408}{113.432}{NewPXMI}{7.9701}{29} 
\glyphat{214.920}{136.634}{txexs}{11.4873}{12} 
\glyphat{214.920}{129.740}{txexs}{11.4873}{12} 
\wordat{217.582}{126.783}{zpl-Bold-lf-t1}{10.9090}{5.4545}{1}
\glyphat{223.116}{124.784}{NewPXMI}{7.9701}{40} 
\glyphat{227.786}{124.784}{pxsys}{7.9701}{185} 
\glyphat{230.704}{124.784}{NewPXMI}{7.9701}{61} 
\glyphat{235.533}{124.784}{pxsys}{7.9701}{186} 
\glyphat{238.291}{124.784}{pxmiaX}{7.9701}{61} 
\glyphat{243.623}{124.784}{pxsys}{7.9701}{156} 
\glyphat{252.388}{126.783}{pxsys}{10.9091}{0} 
\glyphat{261.890}{126.783}{NewPXMI}{10.9091}{41} 
\glyphat{269.254}{126.783}{pxsys}{10.9091}{185} 
\glyphat{273.246}{126.783}{NewPXMI}{10.9091}{61} 
\glyphat{279.857}{126.783}{pxsys}{10.9091}{186} 
\glyphat{283.634}{136.634}{txexs}{11.4873}{12} 
\glyphat{283.634}{129.740}{txexs}{11.4873}{12} 
\glyphat{289.326}{126.783}{pxsys}{10.9091}{20} 
\glyphat{313.749}{140.845}{pxsys}{7.9701}{3} 
\glyphat{307.701}{138.543}{txexs}{11.4873}{213} 
\glyphat{300.149}{112.546}{NewPXMI}{7.9701}{46} 
\glyphat{306.015}{112.546}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{311.761}{112.546}{NewPXMI}{7.9701}{50} 
}
\layer{
\glyphat{315.404}{112.546}{pxsys}{7.9701}{20} 
\glyphat{321.055}{112.546}{NewPXMI}{7.9701}{46} 
\wordat{326.754}{114.849}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{332.218}{126.783}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{338.672}{125.147}{NewPXMI}{7.9701}{27} 
\glyphat{343.920}{126.783}{pxsys}{10.9091}{185} 
\glyphat{348.022}{126.783}{NewPXMI}{10.9091}{50} 
\wordat{353.007}{131.289}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{357.490}{126.783}{pxsys}{10.9091}{186} 
\glyphat{361.265}{126.783}{pxsys}{10.9091}{185} 
\glyphat{365.257}{126.783}{NewPXMI}{10.9091}{29} 
\glyphat{374.421}{126.783}{pxsys}{10.9091}{157} 
\glyphat{380.028}{126.783}{NewPXMI}{10.9091}{50} 
\wordat{385.014}{131.289}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{391.921}{126.783}{pxsys}{10.9091}{184} 
\wordat{401.641}{126.783}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{407.096}{126.783}{pxsys}{10.9091}{186} 
\glyphat{289.326}{95.657}{pxsys}{10.9091}{28} 
\glyphat{300.187}{94.020}{NewPXMI}{7.9701}{27} 
\glyphat{308.466}{95.657}{pxsys}{10.9091}{185} 
\glyphat{312.459}{95.657}{NewPXMI}{10.9091}{29} 
\glyphat{321.622}{95.657}{pxsys}{10.9091}{157} 
\glyphat{326.684}{95.657}{NewPXMI}{10.9091}{46} 
\glyphat{336.906}{95.657}{pxsys}{10.9091}{184} 
\glyphat{346.408}{95.657}{NewPXMI}{10.9091}{46} 
\wordat{354.212}{100.162}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{358.695}{95.657}{pxsys}{10.9091}{186} 
\glyphat{362.470}{95.657}{pxsys}{10.9091}{185} 
\wordat{366.244}{95.657}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{381.440}{95.657}{pxsys}{10.9091}{185} 
\wordat{385.215}{95.657}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{390.451}{95.657}{NewPXMI}{10.9091}{46} 
\glyphat{398.251}{95.657}{pxsys}{10.9091}{186} 
\glyphat{402.026}{95.657}{pxsys}{10.9091}{186} 
\glyphat{406.040}{100.162}{NewPXMI}{7.9701}{51} 
\glyphat{410.264}{100.162}{pxsys}{7.9701}{0} 
\wordat{415.596}{100.162}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(284.489,597.355){\rule{29.356bp}{0.644bp}}
\put(138.560,571.264){\rule{9.382bp}{0.638bp}}
\put(206.054,571.264){\rule{9.382bp}{0.638bp}}
\put(321.656,315.181){\rule{29.156bp}{0.644bp}}
}

\pdfbookmark[1]{10 Squarefree values in translated intervals}{heading10}
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(252.768,663.651){\hyperlink{sheet24}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(112.345,649.560){\hyperlink{sheet24}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(496.322,649.560){\hyperlink{sheet23}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(475.188,634.760){\hyperlink{sheet19}{\linkarea{\rule{7.370bp}{13.349bp}}}}
\put(280.235,450.424){\hyperlink{sheet8}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(155.752,426.751){\hyperlink{sheet3}{\linkarea{\rule{10.480bp}{12.896bp}}}}
}}
\finishsheet
\startsheet{27}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{27}
\wordat{79.370}{751.561}{zpl-Regular-lf-t1}{10.9090}{11.6414}{by}
\wordat{93.725}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{97.358}{751.561}{zpl-Regular-lf-t1}{10.9090}{19.0909}{10.1}
\wordat{116.449}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{120.082}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.6973}{.}
\wordat{126.717}{751.561}{zpl-Regular-lf-t1}{10.9090}{27.8035}{These}
\wordat{157.240}{751.561}{zpl-Regular-lf-t1}{10.9090}{24.6315}{finite}
\wordat{184.579}{751.561}{zpl-Regular-lf-t1}{10.9090}{25.1818}{sums}
\wordat{212.480}{751.561}{zpl-Regular-lf-t1}{10.9090}{35.6148}{include}
\wordat{250.814}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.1263}{the}
\wordat{268.659}{751.561}{zpl-Regular-lf-t1}{10.9090}{25.2896}{zeros}
\wordat{296.667}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.4836}{of}
\glyphat{309.088}{751.561}{NewPXMI}{10.9091}{27} 
\wordat{315.590}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.6973}{,}
\wordat{321.006}{751.561}{zpl-Regular-lf-t1}{10.9090}{29.4866}{which}
\wordat{353.212}{751.561}{zpl-Regular-lf-t1}{10.9090}{35.9493}{already}
\wordat{391.880}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.1587}{fail}
\wordat{409.757}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.1263}{the}
\wordat{427.602}{751.561}{zpl-Regular-lf-t1}{10.9090}{16.6044}{test}
\wordat{446.926}{751.561}{zpl-Regular-lf-t1}{10.9090}{8.9118}{at}
\wordat{458.559}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{464.013}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.6973}{.}
\wordat{470.648}{751.561}{zpl-Regular-lf-t1}{10.9090}{45.2603}{Counting}
\wordat{79.370}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.3863}{the}
\wordat{97.478}{737.470}{zpl-Regular-lf-t1}{10.9090}{36.0185}{residue}
\wordat{136.229}{737.470}{zpl-Regular-lf-t1}{10.9090}{32.7700}{classes}
\wordat{171.732}{737.470}{zpl-Regular-lf-t1}{10.9090}{13.8170}{for}
\wordat{188.271}{737.470}{zpl-Regular-lf-t1}{10.9090}{22.0040}{each}
\glyphat{213.113}{737.470}{NewPXMI}{10.9091}{49} 
\glyphat{221.742}{737.470}{pxsys}{10.9091}{20} 
\glyphat{232.509}{737.470}{NewPXMI}{10.9091}{46} 
\wordat{243.034}{737.470}{zpl-Regular-lf-t1}{10.9090}{18.5799}{and}
\wordat{264.347}{737.470}{zpl-Regular-lf-t1}{10.9090}{54.6423}{completing}
\wordat{321.711}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.3863}{the}
\wordat{339.830}{737.470}{zpl-Regular-lf-t1}{10.9090}{49.8684}{absolutely}
\wordat{392.420}{737.470}{zpl-Regular-lf-t1}{10.9090}{53.2266}{convergent}
\wordat{448.368}{737.470}{zpl-Regular-lf-t1}{10.9090}{26.1085}{Euler}
\wordat{477.209}{737.470}{zpl-Regular-lf-t1}{10.9090}{38.6963}{product}
\wordat{79.370}{723.379}{zpl-Regular-lf-t1}{10.9090}{26.7927}{using}
\wordat{108.890}{723.379}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{112.523}{723.379}{zpl-Regular-lf-t1}{10.9090}{19.0909}{10.1}
\wordat{131.614}{723.379}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{137.974}{723.379}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\glyphat{182.571}{708.347}{txexs}{11.4873}{213} 
\glyphat{171.455}{683.236}{NewPXMI}{7.9701}{71} 
\glyphat{176.006}{683.236}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{181.673}{683.236}{NewPXMI}{7.9701}{61} 
\glyphat{186.503}{683.236}{pxsys}{7.9701}{20} 
\glyphat{192.552}{683.236}{NewPXMI}{7.9701}{71} 
\glyphat{196.935}{683.236}{pxsys}{7.9701}{184} 
\glyphat{202.427}{683.236}{NewPXMI}{7.9701}{29} 
\glyphat{210.722}{696.587}{NewPXMI}{10.9091}{41} 
\glyphat{218.086}{696.587}{pxsys}{10.9091}{185} 
\glyphat{222.078}{696.587}{NewPXMI}{10.9091}{61} 
\glyphat{228.689}{696.587}{pxsys}{10.9091}{186} 
\glyphat{235.497}{696.587}{pxmiaX}{10.9091}{61} 
\glyphat{246.046}{696.587}{NewPXMI}{10.9091}{29} 
\glyphat{255.209}{696.587}{pxmiaX}{10.9091}{83} 
\glyphat{263.958}{696.587}{pxsys}{10.9091}{185} 
\glyphat{267.951}{696.587}{NewPXMI}{10.9091}{27} 
\glyphat{274.453}{696.587}{pxsys}{10.9091}{186} 
\glyphat{280.649}{696.587}{pxsys}{10.9091}{184} 
\glyphat{290.587}{696.587}{NewPXMI}{10.9091}{36} 
\glyphat{299.561}{694.951}{NewPXMI}{7.9701}{27} 
\glyphat{305.728}{705.347}{txexs}{11.4873}{0} 
\glyphat{309.326}{696.587}{pxsys}{10.9091}{185} 
\glyphat{312.882}{696.587}{NewPXMI}{10.9091}{46} 
\glyphat{323.104}{696.587}{pxsys}{10.9091}{184} 
\glyphat{333.042}{696.587}{NewPXMI}{10.9091}{29} 
\glyphat{342.206}{696.587}{pxsys}{10.9091}{157} 
\glyphat{347.268}{696.587}{NewPXMI}{10.9091}{46} 
\glyphat{355.068}{696.587}{pxsys}{10.9091}{186} 
\glyphat{358.842}{696.587}{pxsys}{10.9091}{185} 
\wordat{362.617}{696.587}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{377.813}{696.587}{pxsys}{10.9091}{185} 
\wordat{381.588}{696.587}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{386.824}{696.587}{NewPXMI}{10.9091}{46} 
\glyphat{394.624}{696.587}{pxsys}{10.9091}{186} 
\glyphat{398.399}{696.587}{pxsys}{10.9091}{186} 
\glyphat{402.416}{701.093}{NewPXMI}{7.9701}{51} 
\glyphat{406.640}{701.093}{pxsys}{7.9701}{0} 
\wordat{411.972}{701.093}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{416.686}{705.347}{txexs}{11.4873}{1} 
\glyphat{421.147}{696.587}{NewPXMI}{10.9091}{149} 
\wordat{79.065}{655.779}{zpl-Italic-lf-t1}{10.9090}{29.1312}{Larger}
\wordat{114.739}{655.779}{zpl-Italic-lf-t1}{10.9090}{33.0814}{primes.}
\wordat{153.273}{655.779}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{175.975}{655.779}{NewPXMI}{10.9091}{46} 
\glyphat{192.328}{655.779}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{208.517}{655.779}{NewPXMI}{10.9091}{63} 
\glyphat{222.840}{655.779}{pxsys}{10.9091}{20} 
\glyphat{239.116}{665.380}{pxsys}{10.9091}{112} 
\glyphat{247.407}{655.779}{NewPXMI}{10.9091}{29} 
}
\layer{
\wordat{263.109}{655.779}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{285.241}{655.779}{zpl-Regular-lf-t1}{10.9090}{38.8898}{number}
\wordat{330.674}{655.779}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{346.986}{655.779}{zpl-Regular-lf-t1}{10.9090}{50.6180}{additional}
\wordat{404.147}{655.779}{zpl-Regular-lf-t1}{10.9090}{50.9184}{exclusions}
\wordat{461.597}{655.779}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{476.096}{655.779}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{491.819}{655.779}{zpl-Regular-lf-t1}{10.9090}{24.0906}{most}
\glyphat{79.697}{641.687}{NewPXMI}{10.9091}{51} 
\glyphat{87.297}{649.733}{txexs}{11.4873}{205} 
\glyphat{96.422}{637.790}{NewPXMI}{7.9701}{46} 
\glyphat{102.288}{637.790}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{108.034}{637.790}{NewPXMI}{7.9701}{63} 
\glyphat{112.418}{637.790}{pxsys}{7.9701}{20} 
\glyphat{118.228}{644.804}{pxsys}{7.9701}{112} 
\glyphat{124.285}{637.790}{NewPXMI}{7.9701}{29} 
\glyphat{131.478}{641.687}{pxsys}{10.9091}{185} 
\glyphat{135.471}{641.687}{NewPXMI}{10.9091}{29} 
\glyphat{144.634}{641.687}{pxsys}{10.9091}{157} 
\glyphat{150.242}{641.687}{NewPXMI}{10.9091}{63} 
\wordat{156.242}{645.647}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{164.551}{641.687}{pxsys}{10.9091}{184} 
\wordat{175.678}{641.687}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{181.133}{641.687}{pxsys}{10.9091}{186} 
\glyphat{191.442}{641.687}{pxsys}{10.9091}{28} 
\glyphat{202.299}{640.051}{NewPXMI}{7.9701}{27} 
\glyphat{214.300}{641.687}{NewPXMI}{10.9091}{29} 
\glyphat{223.464}{641.687}{pxsys}{10.9091}{157} 
\glyphat{228.525}{641.687}{NewPXMI}{10.9091}{46} 
\glyphat{240.155}{641.687}{pxsys}{10.9091}{184} 
\glyphat{251.275}{651.289}{pxsys}{10.9091}{112} 
\glyphat{259.566}{641.687}{NewPXMI}{10.9091}{29} 
\wordat{268.730}{641.687}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{283.017}{641.687}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\glyphat{304.981}{641.687}{NewPXMI}{10.9091}{63} 
\glyphat{317.745}{641.687}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{331.817}{651.289}{pxsys}{10.9091}{112} 
\glyphat{340.108}{641.687}{NewPXMI}{10.9091}{29} 
\wordat{354.521}{641.687}{zpl-Regular-lf-t1}{10.9090}{28.0964}{apply}
\wordat{387.862}{641.687}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{391.495}{641.687}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.2}
\wordat{405.131}{641.687}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{414.014}{641.687}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\glyphat{429.076}{641.687}{NewPXMI}{10.9091}{28} 
\glyphat{437.280}{641.687}{pxsys}{10.9091}{185} 
\glyphat{440.836}{641.687}{NewPXMI}{10.9091}{41} 
\glyphat{448.200}{641.687}{pxsys}{10.9091}{186} 
\glyphat{458.509}{641.687}{pxmiaX}{10.9091}{61} 
\glyphat{472.560}{641.687}{NewPXMI}{10.9091}{27} 
\glyphat{479.061}{641.687}{pxsys}{10.9091}{185} 
\glyphat{483.163}{641.687}{NewPXMI}{10.9091}{71} 
\glyphat{492.992}{641.687}{pxsys}{10.9091}{184} 
\glyphat{503.891}{641.687}{NewPXMI}{10.9091}{41} 
\glyphat{511.254}{641.687}{pxsys}{10.9091}{186} 
\wordat{515.033}{641.687}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{79.032}{626.583}{zpl-Regular-lf-t1}{10.9090}{53.1125}{Translation}
\wordat{134.582}{626.583}{zpl-Regular-lf-t1}{10.9090}{45.1264}{preserves}
\wordat{182.135}{626.583}{zpl-Regular-lf-t1}{10.9090}{14.9994}{the}
\wordat{199.561}{626.583}{zpl-Regular-lf-t1}{10.9090}{35.3869}{leading}
\wordat{237.386}{626.583}{zpl-Regular-lf-t1}{10.9090}{47.9808}{coefficient}
\wordat{287.804}{626.583}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{308.331}{626.583}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{325.757}{626.583}{zpl-Regular-lf-t1}{10.9090}{41.9725}{resultant}
\wordat{370.167}{626.583}{zpl-Regular-lf-t1}{10.9090}{21.8950}{with}
\wordat{394.500}{626.583}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{411.926}{626.583}{zpl-Regular-lf-t1}{10.9090}{50.0335}{derivative,}
\wordat{464.450}{626.583}{zpl-Regular-lf-t1}{10.9090}{10.3702}{so}
\wordat{477.258}{626.583}{zpl-Regular-lf-t1}{10.9090}{11.5676}{all}
\wordat{491.263}{626.583}{zpl-Regular-lf-t1}{10.9090}{24.6426}{these}
\wordat{79.043}{612.492}{zpl-Regular-lf-t1}{10.9090}{34.1941}{primes}
\wordat{116.286}{612.492}{zpl-Regular-lf-t1}{10.9090}{15.2889}{are}
\wordat{134.635}{612.492}{zpl-Regular-lf-t1}{10.9090}{25.1365}{good}
\wordat{162.820}{612.492}{zpl-Regular-lf-t1}{10.9090}{14.0204}{for}
\glyphat{180.107}{612.492}{NewPXMI}{10.9091}{28} 
\wordat{188.311}{612.492}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{196.011}{612.492}{zpl-Regular-lf-t1}{10.9090}{22.6885}{Also}
\wordat{221.752}{612.492}{zpl-Regular-lf-t1}{10.9090}{9.9055}{ht}
\glyphat{231.657}{612.492}{pxsys}{10.9091}{185} 
\glyphat{235.650}{612.492}{NewPXMI}{10.9091}{28} 
\glyphat{243.854}{612.492}{pxsys}{10.9091}{186} 
\glyphat{251.108}{612.492}{pxsys}{10.9091}{28} 
\glyphat{261.973}{610.856}{NewPXMI}{7.9701}{27} 
\glyphat{270.705}{612.492}{pxsys}{10.9091}{185} 
\wordat{274.480}{612.492}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{280.152}{612.492}{NewPXMI}{10.9091}{45} 
\glyphat{288.814}{612.492}{pxsys}{10.9091}{186} 
\glyphat{292.828}{616.452}{NewPXMI}{7.9701}{51} 
\wordat{297.550}{612.492}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{305.250}{612.492}{zpl-Regular-lf-t1}{10.9090}{23.7790}{Each}
\wordat{332.078}{612.492}{zpl-Regular-lf-t1}{10.9090}{19.8844}{pair}
\wordat{355.022}{612.492}{zpl-Regular-lf-t1}{10.9090}{22.7776}{with}
\wordat{380.859}{612.492}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{389.794}{612.492}{pxsys}{10.9091}{20} 
\glyphat{401.346}{612.492}{NewPXMI}{10.9091}{67} 
\glyphat{409.114}{612.492}{pxsys}{10.9091}{20} 
\glyphat{420.764}{612.492}{NewPXMI}{10.9091}{29} 
\wordat{432.985}{612.492}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{455.204}{612.492}{NewPXMI}{10.9091}{63} 
\wordat{461.204}{616.452}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{469.171}{612.492}{pxsys}{10.9091}{106} 
}
\layer{
\glyphat{476.033}{612.492}{NewPXMI}{10.9091}{28} 
\glyphat{484.236}{612.492}{pxsys}{10.9091}{185} 
\glyphat{488.120}{612.492}{NewPXMI}{10.9091}{67} 
\glyphat{492.407}{612.492}{pxsys}{10.9091}{186} 
\glyphat{499.673}{612.492}{pxmiaX}{10.9091}{60} 
\wordat{510.451}{612.492}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{79.370}{598.401}{zpl-Regular-lf-t1}{10.9090}{53.6110}{contributes}
\wordat{135.711}{598.401}{zpl-Regular-lf-t1}{10.9090}{8.9118}{at}
\wordat{147.352}{598.401}{zpl-Regular-lf-t1}{10.9090}{21.6322}{least}
\wordat{172.909}{602.699}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{172.909}{594.638}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{179.908}{598.401}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{197.144}{598.401}{NewPXMI}{10.9091}{29} 
\wordat{209.035}{598.401}{zpl-Regular-lf-t1}{10.9090}{9.3002}{to}
\wordat{221.065}{598.401}{zpl-Regular-lf-t1}{10.9090}{15.1263}{the}
\wordat{238.921}{598.401}{zpl-Regular-lf-t1}{10.9090}{44.4295}{weighted}
\wordat{286.080}{598.401}{zpl-Regular-lf-t1}{10.9090}{23.3044}{sum.}
\wordat{313.333}{598.401}{zpl-Regular-lf-t1}{10.9090}{18.0609}{The}
\wordat{334.124}{598.401}{zpl-Regular-lf-t1}{10.9090}{21.1790}{total}
\wordat{358.032}{598.401}{zpl-Regular-lf-t1}{10.9090}{37.7079}{number}
\wordat{398.470}{598.401}{zpl-Regular-lf-t1}{10.9090}{9.4836}{of}
\wordat{410.683}{598.401}{zpl-Regular-lf-t1}{10.9090}{22.1501}{such}
\wordat{435.574}{598.401}{zpl-Regular-lf-t1}{10.9090}{23.8547}{pairs}
\wordat{462.158}{598.401}{zpl-Regular-lf-t1}{10.9090}{7.7142}{is}
\wordat{472.602}{598.401}{zpl-Regular-lf-t1}{10.9090}{43.3074}{therefore}
\glyphat{79.588}{582.732}{NewPXMI}{10.9091}{36} 
\glyphat{88.562}{581.095}{NewPXMI}{7.9701}{27} 
\glyphat{93.810}{582.732}{pxsys}{10.9091}{185} 
\glyphat{97.585}{592.333}{pxsys}{10.9091}{112} 
\glyphat{105.876}{582.732}{NewPXMI}{10.9091}{29} 
\wordat{116.861}{582.732}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{132.058}{582.732}{pxsys}{10.9091}{185} 
\wordat{135.832}{582.732}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{141.505}{582.732}{NewPXMI}{10.9091}{45} 
\glyphat{150.167}{582.732}{pxsys}{10.9091}{186} 
\glyphat{153.941}{582.732}{pxsys}{10.9091}{157} 
\wordat{159.221}{582.732}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{176.447}{582.732}{NewPXMI}{10.9091}{29} 
\glyphat{185.611}{582.732}{pxsys}{10.9091}{186} 
\wordat{189.385}{582.732}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{196.051}{582.732}{zpl-Regular-lf-t1}{10.9090}{54.4691}{Combining}
\wordat{253.247}{582.732}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{271.269}{582.732}{zpl-Regular-lf-t1}{10.9090}{36.2073}{bounds}
\wordat{310.203}{582.732}{zpl-Regular-lf-t1}{10.9090}{32.1273}{proves}
\wordat{345.058}{582.732}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{348.691}{582.732}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.8}
\wordat{362.327}{582.732}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\wordat{92.387}{568.641}{zpl-Regular-lf-t1}{10.9090}{33.6378}{Finally}
\wordat{124.879}{568.641}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{130.932}{568.641}{zpl-Regular-lf-t1}{10.9090}{14.0204}{for}
\glyphat{148.335}{568.641}{NewPXMI}{10.9091}{29} 
\glyphat{161.142}{568.641}{pxsys}{10.9091}{21} 
\glyphat{172.957}{568.641}{NewPXMI}{10.9091}{32} 
\glyphat{180.735}{568.641}{pxsys}{10.9091}{185} 
\glyphat{184.728}{568.641}{NewPXMI}{10.9091}{45} 
\glyphat{193.390}{568.641}{pxsys}{10.9091}{186} 
\wordat{197.160}{572.601}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{204.811}{568.641}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{227.035}{568.641}{NewPXMI}{10.9091}{45} 
\wordat{238.864}{568.641}{zpl-Regular-lf-t1}{10.9090}{54.1676}{sufficiently}
\wordat{296.203}{568.641}{zpl-Regular-lf-t1}{10.9090}{27.1728}{large,}
\wordat{326.650}{568.641}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{343.886}{568.641}{NewPXMI}{10.9091}{29} 
\glyphat{356.683}{568.641}{pxsys}{10.9091}{21} 
\wordat{368.279}{568.641}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{375.555}{568.641}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{392.792}{568.641}{NewPXMI}{10.9091}{32} 
\glyphat{400.570}{568.641}{pxsys}{10.9091}{185} 
\glyphat{404.563}{568.641}{NewPXMI}{10.9091}{45} 
\glyphat{413.225}{568.641}{pxsys}{10.9091}{186} 
\glyphat{420.632}{568.641}{pxsys}{10.9091}{29} 
\wordat{435.141}{568.641}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{452.159}{568.641}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{467.356}{568.641}{pxsys}{10.9091}{185} 
\wordat{471.130}{568.641}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{476.803}{568.641}{NewPXMI}{10.9091}{45} 
\glyphat{485.465}{568.641}{pxsys}{10.9091}{186} 
\wordat{489.238}{568.641}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{497.283}{568.641}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{79.370}{554.550}{zpl-Regular-lf-t1}{10.9090}{33.6655}{second}
\wordat{115.763}{554.550}{zpl-Regular-lf-t1}{10.9090}{22.8327}{term}
\wordat{141.323}{554.550}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{153.574}{554.550}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{157.206}{554.550}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.8}
\wordat{170.843}{554.550}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{177.203}{554.550}{zpl-Regular-lf-t1}{10.9090}{37.7346}{divided}
\wordat{217.665}{554.550}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\glyphat{232.381}{554.550}{NewPXMI}{10.9091}{29} 
\wordat{244.272}{554.550}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{254.799}{554.550}{zpl-Regular-lf-t1}{10.9090}{21.6437}{then}
\glyphat{279.388}{554.550}{NewPXMI}{10.9091}{36} 
\glyphat{288.530}{554.550}{pxsys}{10.9091}{185} 
\glyphat{292.523}{554.550}{NewPXMI}{10.9091}{32} 
\glyphat{300.301}{554.550}{pxsys}{10.9091}{185} 
\glyphat{304.294}{554.550}{NewPXMI}{10.9091}{45} 
\glyphat{312.956}{554.550}{pxsys}{10.9091}{186} 
\glyphat{316.730}{554.550}{pxsys}{10.9091}{157} 
\glyphat{322.010}{564.151}{pxsys}{10.9091}{112} 
\glyphat{330.300}{554.550}{NewPXMI}{10.9091}{29} 
\glyphat{339.464}{554.550}{pxsys}{10.9091}{186} 
}
\layer{
\wordat{343.238}{554.550}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{348.693}{554.550}{zpl-Regular-lf-t1}{10.9090}{29.8145}{which}
\wordat{381.234}{554.550}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\wordat{408.780}{554.550}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{426.802}{554.550}{zpl-Regular-lf-t1}{10.9090}{39.6873}{asserted}
\wordat{469.216}{554.550}{zpl-Regular-lf-t1}{10.9090}{25.4400}{limit.}
\put(508.602,554.550){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{522.526}{zpl-Bold-lf-t1}{10.9090}{43.6078}{Example}
\wordat{126.628}{522.526}{zpl-Bold-lf-t1}{10.9090}{22.2546}{10.1.}
\wordat{154.279}{522.526}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{174.519}{522.526}{NewPXMI}{10.9091}{27} 
\glyphat{181.021}{522.526}{pxsys}{10.9091}{185} 
\glyphat{184.577}{522.526}{NewPXMI}{10.9091}{41} 
\glyphat{191.941}{522.526}{pxsys}{10.9091}{186} 
\glyphat{200.014}{522.526}{pxmiaX}{10.9091}{61} 
\glyphat{211.392}{522.526}{NewPXMI}{10.9091}{41} 
\wordat{218.754}{526.486}{zpl-Regular-lf-t1}{7.9700}{3.9850}{5}
\glyphat{226.169}{522.526}{pxsys}{10.9091}{184} 
\wordat{236.402}{522.526}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{241.853}{522.526}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{248.507}{522.526}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{267.735}{522.526}{zpl-Regular-lf-t1}{10.9090}{26.8056}{value}
\glyphat{298.399}{522.526}{NewPXMI}{10.9091}{27} 
\glyphat{304.901}{522.526}{pxsys}{10.9091}{185} 
\wordat{308.675}{522.526}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{314.130}{522.526}{pxsys}{10.9091}{186} 
\glyphat{322.203}{522.526}{pxmiaX}{10.9091}{61} 
\wordat{333.799}{522.526}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{342.893}{522.526}{zpl-Regular-lf-t1}{10.9090}{24.5022}{rules}
\wordat{371.034}{522.526}{zpl-Regular-lf-t1}{10.9090}{16.4128}{out}
\wordat{391.085}{522.526}{zpl-Regular-lf-t1}{10.9090}{27.1505}{every}
\wordat{421.874}{522.526}{zpl-Regular-lf-t1}{10.9090}{24.3242}{fixed}
\wordat{449.837}{522.526}{zpl-Regular-lf-t1}{10.9090}{29.4761}{prime}
\wordat{482.963}{522.526}{zpl-Regular-lf-t1}{10.9090}{32.9478}{square}
\wordat{79.370}{508.435}{zpl-Regular-lf-t1}{10.9090}{36.1418}{divisor.}
\wordat{119.450}{508.435}{zpl-Regular-lf-t1}{10.9090}{24.2400}{Thus}
\glyphat{146.417}{508.435}{pxmiaX}{10.9091}{83} 
\glyphat{155.166}{508.435}{pxsys}{10.9091}{185} 
\glyphat{159.159}{508.435}{NewPXMI}{10.9091}{27} 
\glyphat{165.661}{508.435}{pxsys}{10.9091}{186} 
\glyphat{172.697}{508.435}{NewPXMI_gnu}{10.9091}{55} 
\wordat{183.268}{508.435}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{188.723}{508.435}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{195.388}{508.435}{zpl-Regular-lf-t1}{10.9090}{32.9236}{Taking}
\glyphat{231.257}{508.435}{NewPXMI}{10.9091}{29} 
\glyphat{243.443}{508.435}{pxmiaX}{10.9091}{61} 
\glyphat{253.774}{508.435}{pxsys}{10.9091}{100} 
\glyphat{258.683}{508.435}{pxsys}{10.9091}{185} 
\wordat{262.457}{508.435}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{279.694}{508.435}{NewPXMI}{10.9091}{45} 
\glyphat{288.356}{508.435}{pxsys}{10.9091}{186} 
\wordat{292.127}{512.395}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{296.610}{508.435}{pxsys}{10.9091}{101} 
\wordat{304.246}{508.435}{zpl-Regular-lf-t1}{10.9090}{9.5237}{in}
\wordat{316.497}{508.435}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{320.130}{508.435}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.8}
\wordat{333.766}{508.435}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{340.126}{508.435}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\glyphat{216.400}{485.123}{NewPXMI}{10.9091}{35} 
\glyphat{225.046}{483.487}{NewPXMI}{7.9701}{27} 
\glyphat{230.295}{485.123}{pxsys}{10.9091}{185} 
\glyphat{234.397}{485.123}{NewPXMI}{10.9091}{71} 
\glyphat{240.724}{485.123}{NewPXMI}{10.9091}{150} 
\glyphat{245.710}{485.123}{NewPXMI}{10.9091}{29} 
\glyphat{254.873}{485.123}{pxsys}{10.9091}{186} 
\glyphat{232.885}{470.134}{NewPXMI}{10.9091}{29} 
\glyphat{262.869}{477.618}{pxmiaX}{10.9091}{61} 
\glyphat{273.200}{477.618}{pxmiaX}{10.9091}{83} 
\glyphat{281.949}{477.618}{pxsys}{10.9091}{185} 
\glyphat{285.942}{477.618}{NewPXMI}{10.9091}{27} 
\glyphat{292.444}{477.618}{pxsys}{10.9091}{186} 
\glyphat{298.640}{477.618}{pxsys}{10.9091}{184} 
\glyphat{308.578}{477.618}{NewPXMI}{10.9091}{36} 
\glyphat{318.641}{486.378}{txexs}{11.4873}{0} 
\wordat{322.239}{477.618}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{327.694}{477.618}{pxsys}{10.9091}{157} 
\wordat{332.974}{477.618}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{349.992}{477.618}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{367.217}{477.618}{NewPXMI}{10.9091}{45} 
\glyphat{376.112}{486.378}{txexs}{11.4873}{1} 
\wordat{79.370}{450.101}{zpl-Regular-lf-t1}{10.9090}{48.5455}{uniformly}
\wordat{130.643}{450.101}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{147.105}{450.101}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\glyphat{155.592}{450.101}{pxsys}{10.9091}{20} 
\glyphat{166.905}{450.101}{NewPXMI}{10.9091}{71} 
\glyphat{175.926}{450.101}{pxsys}{10.9091}{20} 
\glyphat{187.130}{450.101}{NewPXMI}{10.9091}{45} 
\wordat{198.519}{450.101}{zpl-Regular-lf-t1}{10.9090}{10.0800}{as}
\glyphat{211.545}{450.101}{NewPXMI}{10.9091}{45} 
\glyphat{223.239}{450.101}{pxsys}{10.9091}{33} 
\glyphat{238.021}{450.101}{pxsys}{10.9091}{49} 
\wordat{247.817}{450.101}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{419.655}{zpl-Bold-lf-t1}{11.9550}{14.9440}{11.}
\wordat{100.531}{419.655}{zpl-Bold-lf-t1}{11.9550}{59.5728}{Arithmetic}
\wordat{163.092}{419.655}{zpl-Bold-lf-t1}{11.9550}{69.9140}{progressions}
\wordat{235.995}{419.655}{zpl-Bold-lf-t1}{11.9550}{20.5869}{and}
\wordat{259.571}{419.655}{zpl-Bold-lf-t1}{11.9550}{17.5024}{the}
\wordat{280.062}{419.655}{zpl-Bold-lf-t1}{11.9550}{65.9688}{distribution}
\wordat{349.020}{419.655}{zpl-Bold-lf-t1}{11.9550}{50.4749}{exponent}
\wordat{78.825}{398.590}{zpl-Regular-lf-t1}{10.9090}{26.5746}{Write}
}
\layer{
\glyphat{108.127}{398.590}{NewPXMI_gnu}{10.9091}{24} 
\wordat{114.792}{402.550}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{122.002}{398.590}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{138.464}{398.590}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{156.486}{398.590}{zpl-Regular-lf-t1}{10.9090}{43.3746}{indicator}
\wordat{202.588}{398.590}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{214.904}{398.590}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{232.926}{398.590}{zpl-Regular-lf-t1}{10.9090}{50.6946}{squarefree}
\wordat{286.348}{398.590}{zpl-Regular-lf-t1}{10.9090}{37.9964}{positive}
\wordat{327.071}{398.590}{zpl-Regular-lf-t1}{10.9090}{41.0400}{integers.}
\wordat{372.049}{398.590}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{390.835}{398.590}{zpl-Regular-lf-t1}{10.9090}{5.4546}{a}
\wordat{399.017}{398.590}{zpl-Regular-lf-t1}{10.9090}{37.9964}{positive}
\wordat{439.740}{398.590}{zpl-Regular-lf-t1}{10.9090}{33.6873}{integer}
\glyphat{476.591}{398.590}{NewPXMI}{10.9091}{64} 
\wordat{484.915}{398.590}{zpl-Regular-lf-t1}{10.9090}{30.0655}{define}
\glyphat{115.780}{366.993}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{121.540}{366.993}{pxsys}{10.9091}{185} 
\glyphat{125.751}{366.993}{NewPXMI}{10.9091}{64} 
\glyphat{131.347}{366.993}{pxsys}{10.9091}{186} 
\glyphat{138.155}{366.993}{pxmiaX}{10.9091}{61} 
\glyphat{148.481}{378.753}{txexs}{11.4873}{214} 
\glyphat{150.243}{353.459}{NewPXMI}{7.9701}{63} 
\put(154.622,353.459){\scalebox{0.7304}{$\nmid$}}
\glyphat{158.433}{353.459}{NewPXMI}{7.9701}{64} 
\glyphat{164.048}{366.993}{pxsys}{10.9091}{185} 
\wordat{167.823}{366.993}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{175.699}{366.993}{pxsys}{10.9091}{0} 
\glyphat{185.746}{366.993}{NewPXMI}{10.9091}{63} 
\glyphat{191.751}{371.499}{pxsys}{7.9701}{0} 
\wordat{197.083}{371.499}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{201.566}{366.993}{pxsys}{10.9091}{186} 
\glyphat{208.373}{366.993}{pxmiaX}{10.9091}{61} 
\wordat{226.751}{374.379}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{220.222}{359.417}{NewPXMI_gnu}{10.9091}{18} 
\glyphat{226.058}{359.417}{pxsys}{10.9091}{185} 
\wordat{229.833}{359.417}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{235.287}{359.417}{pxsys}{10.9091}{186} 
\glyphat{242.076}{378.753}{txexs}{11.4873}{214} 
\glyphat{244.428}{353.188}{NewPXMI}{7.9701}{63} 
\glyphat{248.812}{353.188}{pxsys}{7.9701}{106} 
\glyphat{251.442}{353.188}{NewPXMI}{7.9701}{64} 
\glyphat{257.643}{366.993}{pxsys}{10.9091}{185} 
\wordat{261.418}{366.993}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{269.294}{366.993}{pxsys}{10.9091}{0} 
\glyphat{279.341}{366.993}{NewPXMI}{10.9091}{63} 
\glyphat{285.346}{371.499}{pxsys}{7.9701}{0} 
\wordat{290.678}{371.499}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{295.161}{366.993}{pxsys}{10.9091}{186} 
\glyphat{298.936}{371.499}{pxsys}{7.9701}{0} 
\wordat{304.268}{371.499}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{309.078}{366.993}{NewPXMI}{10.9091}{150} 
\glyphat{335.882}{366.993}{NewPXMI}{10.9091}{32} 
\glyphat{343.660}{366.993}{pxsys}{10.9091}{185} 
\glyphat{347.653}{366.993}{NewPXMI}{10.9091}{45} 
\glyphat{356.314}{366.993}{pxsys}{10.9091}{186} 
\glyphat{363.111}{366.993}{pxmiaX}{10.9091}{61} 
\wordat{383.147}{375.279}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{398.343}{375.279}{pxsys}{10.9091}{185} 
\wordat{402.118}{375.279}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{407.791}{375.279}{NewPXMI}{10.9091}{45} 
\glyphat{416.452}{375.279}{pxsys}{10.9091}{186} 
\wordat{374.639}{359.417}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{391.657}{359.417}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{406.854}{359.417}{pxsys}{10.9091}{185} 
\wordat{410.628}{359.417}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{416.301}{359.417}{NewPXMI}{10.9091}{45} 
\glyphat{424.963}{359.417}{pxsys}{10.9091}{186} 
\glyphat{440.838}{366.993}{pxsys}{10.9091}{185} 
\glyphat{444.831}{366.993}{NewPXMI}{10.9091}{45} 
\glyphat{456.525}{366.993}{pxsys}{10.9091}{21} 
\wordat{467.511}{366.993}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{472.965}{366.993}{pxsys}{10.9091}{186} 
\glyphat{476.914}{366.993}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{329.877}{zpl-Regular-lf-t1}{10.9090}{23.8840}{Here}
\wordat{105.976}{329.877}{zpl-Regular-lf-t1}{10.9090}{18.5060}{and}
\wordat{127.204}{329.877}{zpl-Regular-lf-t1}{10.9090}{29.2730}{below}
\glyphat{159.528}{329.877}{NewPXMI}{10.9091}{63} 
\wordat{168.250}{329.877}{zpl-Regular-lf-t1}{10.9090}{37.5149}{denotes}
\wordat{208.487}{329.877}{zpl-Regular-lf-t1}{10.9090}{5.4655}{a}
\wordat{216.674}{329.877}{zpl-Regular-lf-t1}{10.9090}{31.6888}{prime,}
\wordat{251.085}{329.877}{zpl-Regular-lf-t1}{10.9090}{18.5061}{and}
\wordat{272.312}{329.877}{zpl-Regular-lf-t1}{10.9090}{52.4028}{logarithms}
\wordat{327.437}{329.877}{zpl-Regular-lf-t1}{10.9090}{15.0191}{are}
\wordat{345.178}{329.877}{zpl-Regular-lf-t1}{10.9090}{37.5149}{natural.}
\wordat{386.639}{329.877}{zpl-Regular-lf-t1}{10.9090}{15.4563}{We}
\wordat{404.817}{329.877}{zpl-Regular-lf-t1}{10.9090}{27.3382}{count}
\wordat{434.877}{329.877}{zpl-Regular-lf-t1}{10.9090}{50.7959}{squarefree}
\wordat{488.395}{329.877}{zpl-Regular-lf-t1}{10.9090}{27.5131}{terms}
\wordat{79.370}{315.786}{zpl-Regular-lf-t1}{10.9090}{9.3427}{in}
\wordat{91.442}{315.786}{zpl-Regular-lf-t1}{10.9090}{5.3509}{a}
\wordat{99.511}{315.786}{zpl-Regular-lf-t1}{10.9090}{26.0268}{given}
\wordat{128.267}{315.786}{zpl-Regular-lf-t1}{10.9090}{58.9029}{progression,}
\wordat{189.898}{315.786}{zpl-Regular-lf-t1}{10.9090}{50.4377}{measuring}
\wordat{243.065}{315.786}{zpl-Regular-lf-t1}{10.9090}{11.1406}{its}
\wordat{256.924}{315.786}{zpl-Regular-lf-t1}{10.9090}{30.3076}{length}
\wordat{289.950}{315.786}{zpl-Regular-lf-t1}{10.9090}{11.5473}{by}
\wordat{304.215}{315.786}{zpl-Regular-lf-t1}{10.9090}{15.0147}{the}
\wordat{321.948}{315.786}{zpl-Regular-lf-t1}{10.9090}{37.4029}{number}
\wordat{362.080}{315.786}{zpl-Regular-lf-t1}{10.9090}{9.4069}{of}
}
\layer{
\wordat{374.205}{315.786}{zpl-Regular-lf-t1}{10.9090}{29.6227}{terms.}
\wordat{407.766}{315.786}{zpl-Regular-lf-t1}{10.9090}{17.9149}{The}
\wordat{428.400}{315.786}{zpl-Regular-lf-t1}{10.9090}{45.2580}{following}
\wordat{476.387}{315.786}{zpl-Regular-lf-t1}{10.9090}{39.5219}{estimate}
\wordat{79.370}{301.695}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{89.897}{301.695}{zpl-Regular-lf-t1}{10.9090}{39.5782}{uniform}
\wordat{132.203}{301.695}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{144.454}{301.695}{zpl-Regular-lf-t1}{10.9090}{21.8946}{both}
\wordat{169.076}{301.695}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{187.097}{301.695}{zpl-Regular-lf-t1}{10.9090}{28.0582}{initial}
\wordat{217.883}{301.695}{zpl-Regular-lf-t1}{10.9090}{25.5927}{point}
\wordat{246.203}{301.695}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{267.399}{301.695}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{285.421}{301.695}{zpl-Regular-lf-t1}{10.9090}{42.3709}{common}
\wordat{330.519}{301.695}{zpl-Regular-lf-t1}{10.9090}{50.3782}{difference.}
\wordat{79.010}{279.634}{zpl-Bold-lf-t1}{10.9090}{43.9611}{Theorem}
\wordat{125.633}{279.634}{zpl-Bold-lf-t1}{10.9090}{18.7091}{11.1}
\wordat{147.004}{279.634}{zpl-Regular-lf-t1}{10.9090}{67.8553}{(Progressions)}
\wordat{214.859}{279.634}{zpl-Bold-lf-t1}{10.9090}{2.6727}{.}
\wordat{222.439}{279.634}{zpl-Italic-lf-t1}{10.9090}{13.6630}{Let}
\glyphat{239.200}{279.634}{NewPXMI}{10.9091}{48} 
\glyphat{244.916}{279.634}{NewPXMI}{10.9091}{150} 
\glyphat{250.120}{279.634}{NewPXMI}{10.9091}{64} 
\glyphat{256.044}{279.634}{NewPXMI}{10.9091}{150} 
\glyphat{261.018}{279.634}{NewPXMI}{10.9091}{29} 
\glyphat{270.509}{279.634}{NewPXMI}{10.9091}{150} 
\glyphat{275.495}{279.634}{NewPXMI}{10.9091}{45} 
\wordat{286.816}{279.634}{zpl-Italic-lf-t1}{10.9090}{9.1086}{be}
\wordat{298.587}{279.634}{zpl-Italic-lf-t1}{10.9090}{33.0991}{positive}
\wordat{334.337}{279.634}{zpl-Italic-lf-t1}{10.9090}{33.8581}{integers}
\wordat{370.857}{279.634}{zpl-Italic-lf-t1}{10.9090}{19.3185}{with}
\glyphat{393.277}{279.634}{NewPXMI}{10.9091}{48} 
\glyphat{400.946}{279.634}{pxsys}{10.9091}{184} 
\glyphat{410.950}{279.634}{NewPXMI}{10.9091}{64} 
\glyphat{416.546}{279.634}{pxsys}{10.9091}{185} 
\glyphat{420.539}{279.634}{NewPXMI}{10.9091}{29} 
\glyphat{431.982}{279.634}{pxsys}{10.9091}{0} 
\wordat{441.550}{279.634}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{447.004}{279.634}{pxsys}{10.9091}{186} 
\glyphat{453.812}{279.634}{pxsys}{10.9091}{20} 
\glyphat{465.015}{279.634}{NewPXMI}{10.9091}{45} 
\wordat{473.674}{279.634}{zpl-Italic-lf-t1}{10.9090}{2.6727}{.}
\wordat{480.260}{279.634}{zpl-Italic-lf-t1}{10.9090}{35.6435}{Suppose}
\wordat{79.370}{265.543}{zpl-Italic-lf-t1}{10.9090}{17.2909}{that}
\glyphat{99.388}{265.543}{pxsys}{10.9091}{185} 
\glyphat{103.599}{265.543}{NewPXMI}{10.9091}{48} 
\glyphat{109.315}{265.543}{NewPXMI}{10.9091}{150} 
\glyphat{114.519}{265.543}{NewPXMI}{10.9091}{64} 
\glyphat{120.115}{265.543}{pxsys}{10.9091}{186} 
\glyphat{126.912}{265.543}{pxmiaX}{10.9091}{61} 
\wordat{137.243}{265.543}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{142.697}{265.543}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{148.152}{265.543}{zpl-Italic-lf-t1}{10.9090}{9.0873}{or}
\wordat{159.966}{265.543}{zpl-Italic-lf-t1}{10.9090}{21.5455}{more}
\wordat{184.239}{265.543}{zpl-Italic-lf-t1}{10.9090}{39.7964}{generally}
\wordat{226.763}{265.543}{zpl-Italic-lf-t1}{10.9090}{17.2909}{that}
\glyphat{188.428}{240.493}{NewPXMI}{10.9091}{63} 
\glyphat{197.461}{240.493}{pxsys}{10.9091}{106} 
\glyphat{204.093}{240.493}{NewPXMI}{10.9091}{64} 
\glyphat{223.621}{240.493}{pxmiaX}{10.9091}{61} 
\glyphat{229.315}{240.493}{pxsys}{10.9091}{41} 
\glyphat{255.334}{240.493}{NewPXMI}{10.9091}{63} 
\wordat{261.332}{244.998}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\put(268.845,240.493){\scalebox{0.9998}{$\nmid$}}
\glyphat{277.093}{240.493}{NewPXMI}{10.9091}{48} 
\glyphat{284.904}{240.493}{pxsys}{10.9091}{184} 
\glyphat{295.060}{240.493}{NewPXMI}{10.9091}{64} 
\glyphat{300.766}{240.493}{NewPXMI}{10.9091}{67} 
\wordat{315.962}{240.493}{zpl-Italic-lf-t1}{10.9090}{11.9564}{for}
\wordat{330.646}{240.493}{zpl-Italic-lf-t1}{10.9090}{23.6401}{every}
\wordat{357.013}{240.493}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{365.500}{240.493}{pxsys}{10.9091}{20} 
\glyphat{376.595}{240.493}{NewPXMI}{10.9091}{67} 
\glyphat{384.133}{240.493}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{394.922}{240.493}{NewPXMI}{10.9091}{29} 
\glyphat{404.260}{240.493}{NewPXMI}{10.9091}{149} 
\wordat{490.638}{240.493}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(11.1)}
\wordat{78.705}{215.443}{zpl-Italic-lf-t1}{10.9090}{22.4291}{Then}
\glyphat{189.515}{214.315}{txexs}{11.4873}{12} 
\glyphat{189.515}{207.421}{txexs}{11.4873}{12} 
\glyphat{189.515}{200.526}{txexs}{11.4873}{12} 
\glyphat{189.515}{193.632}{txexs}{11.4873}{12} 
\glyphat{189.515}{186.737}{txexs}{11.4873}{12} 
\glyphat{197.347}{205.883}{txexs}{11.4873}{213} 
\wordat{192.177}{180.771}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{196.162}{180.771}{pxsys}{7.9701}{20} 
\glyphat{202.052}{180.771}{NewPXMI}{7.9701}{67} 
\glyphat{205.352}{180.771}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{211.018}{180.771}{NewPXMI}{7.9701}{29} 
\glyphat{219.531}{194.123}{NewPXMI_gnu}{10.9091}{24} 
\wordat{226.197}{198.628}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{230.680}{194.123}{pxsys}{10.9091}{185} 
\glyphat{234.891}{194.123}{NewPXMI}{10.9091}{48} 
\glyphat{242.702}{194.123}{pxsys}{10.9091}{184} 
\glyphat{252.858}{194.123}{NewPXMI}{10.9091}{64} 
\glyphat{258.564}{194.123}{NewPXMI}{10.9091}{67} 
\glyphat{262.851}{194.123}{pxsys}{10.9091}{186} 
\glyphat{269.058}{194.123}{pxsys}{10.9091}{0} 
\glyphat{278.996}{194.123}{NewPXMI}{10.9091}{29} 
\glyphat{288.487}{194.123}{NewPXMI_gnu}{10.9091}{16} 
}
\layer{
\glyphat{294.247}{194.123}{pxsys}{10.9091}{185} 
\glyphat{298.458}{194.123}{NewPXMI}{10.9091}{64} 
\glyphat{304.055}{194.123}{pxsys}{10.9091}{186} 
\glyphat{307.827}{214.315}{txexs}{11.4873}{12} 
\glyphat{307.827}{207.421}{txexs}{11.4873}{12} 
\glyphat{307.827}{200.526}{txexs}{11.4873}{12} 
\glyphat{307.827}{193.632}{txexs}{11.4873}{12} 
\glyphat{307.827}{186.737}{txexs}{11.4873}{12} 
\glyphat{313.520}{194.123}{pxsys}{10.9091}{20} 
\wordat{324.505}{194.123}{zpl-Regular-lf-t1}{10.9090}{21.8182}{1536}
\glyphat{346.321}{204.276}{pxsys}{10.9091}{112} 
\glyphat{354.611}{194.123}{NewPXMI}{10.9091}{29} 
\wordat{365.596}{194.123}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{380.793}{194.123}{pxsys}{10.9091}{185} 
\wordat{384.567}{194.123}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{390.240}{194.123}{NewPXMI}{10.9091}{45} 
\glyphat{398.902}{194.123}{pxsys}{10.9091}{186} 
\glyphat{402.851}{194.123}{NewPXMI}{10.9091}{149} 
\wordat{490.637}{194.123}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(11.2)}
\wordat{92.387}{162.224}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{110.936}{162.224}{zpl-Regular-lf-t1}{10.9090}{16.9802}{call}
\wordat{130.732}{162.224}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{139.099}{162.224}{zpl-Regular-lf-t1}{10.9090}{41.4936}{segment}
\wordat{183.397}{162.224}{zpl-Regular-lf-t1}{10.9090}{47.6581}{satisfying}
\wordat{233.863}{162.224}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{237.496}{162.224}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.1}
\wordat{256.587}{162.224}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{263.026}{162.224}{zpl-Regular-lf-t1}{10.9090}{55.6030}{admissible.}
\wordat{322.802}{162.224}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{341.996}{162.224}{zpl-Regular-lf-t1}{10.9090}{44.2754}{example,}
\wordat{389.098}{162.224}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{397.477}{162.224}{zpl-Regular-lf-t1}{10.9090}{58.4516}{progression}
\wordat{458.744}{162.224}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{471.329}{162.224}{zpl-Regular-lf-t1}{10.9090}{20.1960}{step}
\glyphat{494.660}{162.224}{NewPXMI}{10.9091}{63} 
\wordat{500.660}{166.184}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{507.950}{162.224}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{79.370}{148.133}{zpl-Regular-lf-t1}{10.9090}{52.7176}{admissible}
\wordat{134.820}{148.133}{zpl-Regular-lf-t1}{10.9090}{6.9298}{if}
\glyphat{144.805}{148.133}{NewPXMI}{10.9091}{63} 
\wordat{150.805}{152.093}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\put(158.322,148.133){\scalebox{0.9998}{$\nmid$}}
\glyphat{166.570}{148.133}{NewPXMI}{10.9091}{48} 
\wordat{171.960}{148.133}{zpl-Regular-lf-t1}{10.9090}{2.7764}{,}
\wordat{177.468}{148.133}{zpl-Regular-lf-t1}{10.9090}{22.8328}{even}
\wordat{203.033}{148.133}{zpl-Regular-lf-t1}{10.9090}{6.9298}{if}
\glyphat{213.016}{148.133}{NewPXMI}{10.9091}{63} 
\glyphat{222.049}{148.133}{pxsys}{10.9091}{106} 
\glyphat{228.681}{148.133}{NewPXMI}{10.9091}{48} 
\wordat{234.074}{148.133}{zpl-Regular-lf-t1}{10.9090}{2.7764}{.}
\wordat{240.793}{148.133}{zpl-Regular-lf-t1}{10.9090}{27.0196}{Some}
\wordat{270.544}{148.133}{zpl-Regular-lf-t1}{10.9090}{49.7969}{restriction}
\wordat{323.073}{148.133}{zpl-Regular-lf-t1}{10.9090}{9.1731}{at}
\wordat{334.978}{148.133}{zpl-Regular-lf-t1}{10.9090}{34.1271}{primes}
\wordat{371.837}{148.133}{zpl-Regular-lf-t1}{10.9090}{42.1786}{dividing}
\wordat{416.748}{148.133}{zpl-Regular-lf-t1}{10.9090}{15.5699}{the}
\wordat{435.038}{148.133}{zpl-Regular-lf-t1}{10.9090}{20.1675}{step}
\wordat{457.927}{148.133}{zpl-Regular-lf-t1}{10.9090}{7.9404}{is}
\wordat{468.599}{148.133}{zpl-Regular-lf-t1}{10.9090}{47.7313}{necessary}
\wordat{79.370}{134.042}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{95.832}{134.042}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{113.854}{134.042}{zpl-Regular-lf-t1}{10.9090}{28.9200}{stated}
\wordat{145.501}{134.042}{zpl-Regular-lf-t1}{10.9090}{24.6109}{main}
\wordat{172.839}{134.042}{zpl-Regular-lf-t1}{10.9090}{25.5600}{term.}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(247.189,665.380){\rule{9.382bp}{0.638bp}}
\put(124.126,644.805){\rule{6.854bp}{0.466bp}}
\put(259.348,651.289){\rule{9.382bp}{0.638bp}}
\put(339.889,651.289){\rule{9.382bp}{0.638bp}}
\put(172.909,601.036){\rule{3.985bp}{0.644bp}}
\put(105.658,592.333){\rule{9.382bp}{0.638bp}}
\put(330.082,564.151){\rule{9.382bp}{0.638bp}}
\put(216.072,480.252){\rule{42.571bp}{0.644bp}}
\put(219.895,369.628){\rule{19.167bp}{0.644bp}}
\put(374.639,369.628){\rule{54.094bp}{0.644bp}}
\put(354.393,204.276){\rule{9.382bp}{0.638bp}}
}

\pdfbookmark[1]{11 Arithmetic progressions and the distribution exponent}{heading11}
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(96.362,748.197){\hyperlink{sheet26}{\linkarea{\rule{21.083bp}{12.335bp}}}}
\put(111.526,720.015){\hyperlink{sheet26}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(390.499,638.324){\hyperlink{sheet8}{\linkarea{\rule{15.628bp}{12.334bp}}}}
\put(347.697,579.368){\hyperlink{sheet3}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(156.210,551.186){\hyperlink{sheet3}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(319.134,505.071){\hyperlink{sheet3}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(236.500,158.861){\hyperlink{sheet27}{\linkarea{\rule{21.083bp}{12.334bp}}}}
}}
\finishsheet
\startsheet{28}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{28}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.370}{751.561}{zpl-Bold-lf-t1}{10.9090}{48.6040}{Corollary}
\wordat{131.078}{751.561}{zpl-Bold-lf-t1}{10.9090}{19.4727}{11.2}
\wordat{153.645}{751.561}{zpl-Regular-lf-t1}{10.9090}{50.9184}{(Exponent}
\wordat{207.656}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{220.542}{751.561}{zpl-Regular-lf-t1}{10.9090}{58.1289}{distribution}
\wordat{281.775}{751.561}{zpl-Regular-lf-t1}{10.9090}{21.5869}{one)}
\wordat{303.362}{751.561}{zpl-Bold-lf-t1}{10.9090}{2.7818}{.}
\wordat{311.051}{751.561}{zpl-Italic-lf-t1}{10.9090}{15.1220}{For}
\wordat{329.278}{751.561}{zpl-Italic-lf-t1}{10.9090}{24.1128}{every}
\wordat{356.484}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{365.484}{751.561}{pxsys}{10.9091}{20} 
\glyphat{377.419}{751.561}{NewPXMI}{10.9091}{64} 
\glyphat{386.560}{751.561}{pxsys}{10.9091}{20} 
\glyphat{398.277}{751.561}{NewPXMI}{10.9091}{45} 
\wordat{410.034}{751.561}{zpl-Italic-lf-t1}{10.9090}{16.6909}{and}
\wordat{429.818}{751.561}{zpl-Italic-lf-t1}{10.9090}{24.1128}{every}
\wordat{457.036}{751.561}{zpl-Italic-lf-t1}{10.9090}{34.5502}{reduced}
\wordat{494.690}{751.561}{zpl-Italic-lf-t1}{10.9090}{21.2198}{class}
\glyphat{79.806}{737.470}{NewPXMI}{10.9091}{48} 
\wordat{88.228}{737.470}{zpl-Regular-lf-t1}{10.9090}{22.2546}{mod}
\glyphat{113.951}{737.470}{NewPXMI}{10.9091}{64} 
\wordat{119.548}{737.470}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{202.745}{730.130}{txexs}{11.4873}{213} 
\glyphat{201.859}{705.018}{NewPXMI}{7.9701}{61} 
\glyphat{206.689}{705.018}{pxsys}{7.9701}{20} 
\glyphat{212.658}{705.018}{NewPXMI}{7.9701}{45} 
\glyphat{184.809}{697.068}{NewPXMI}{7.9701}{61} 
\glyphat{189.639}{697.068}{pxsys}{7.9701}{17} 
\glyphat{195.290}{697.068}{NewPXMI}{7.9701}{48} 
\glyphat{207.197}{697.068}{pxsys}{7.9701}{185} 
\wordat{209.955}{697.068}{zpl-Regular-lf-t1}{7.9700}{16.2590}{mod}
\glyphat{229.187}{697.068}{NewPXMI}{7.9701}{64} 
\glyphat{233.275}{697.068}{pxsys}{7.9701}{186} 
\glyphat{237.854}{718.370}{NewPXMI_gnu}{10.9091}{24} 
\wordat{244.519}{722.875}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{249.003}{718.370}{pxsys}{10.9091}{185} 
\glyphat{252.996}{718.370}{NewPXMI}{10.9091}{61} 
\glyphat{259.607}{718.370}{pxsys}{10.9091}{186} 
\glyphat{266.414}{718.370}{pxmiaX}{10.9091}{61} 
\glyphat{278.153}{725.755}{NewPXMI}{10.9091}{45} 
\glyphat{279.795}{710.886}{NewPXMI}{10.9091}{64} 
\glyphat{290.156}{718.370}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{295.916}{718.370}{pxsys}{10.9091}{185} 
\glyphat{300.127}{718.370}{NewPXMI}{10.9091}{64} 
\glyphat{305.723}{718.370}{pxsys}{10.9091}{186} 
\glyphat{311.920}{718.370}{pxsys}{10.9091}{184} 
\glyphat{321.858}{718.370}{NewPXMI}{10.9091}{36} 
\glyphat{331.923}{727.130}{txexs}{11.4873}{0} 
\glyphat{335.520}{728.668}{txexs}{11.4873}{112} 
\glyphat{344.150}{718.370}{NewPXMI}{10.9091}{45} 
\glyphat{352.812}{718.370}{pxsys}{10.9091}{157} 
\glyphat{358.528}{718.370}{NewPXMI}{10.9091}{64} 
\wordat{365.946}{718.370}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{381.143}{718.370}{pxsys}{10.9091}{185} 
\wordat{384.917}{718.370}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{390.590}{718.370}{NewPXMI}{10.9091}{45} 
\glyphat{399.252}{718.370}{pxsys}{10.9091}{186} 
\glyphat{403.252}{727.130}{txexs}{11.4873}{1} 
\glyphat{407.713}{718.370}{NewPXMI}{10.9091}{149} 
\wordat{490.644}{718.370}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(11.3)}
\wordat{78.705}{677.663}{zpl-Italic-lf-t1}{10.9090}{16.6746}{The}
\wordat{98.103}{677.663}{zpl-Italic-lf-t1}{10.9090}{36.4172}{absolute}
\wordat{137.244}{677.663}{zpl-Italic-lf-t1}{10.9090}{38.1069}{constant}
\wordat{178.074}{677.663}{zpl-Italic-lf-t1}{10.9090}{19.1424}{may}
\wordat{199.940}{677.663}{zpl-Italic-lf-t1}{10.9090}{9.4711}{be}
\wordat{212.135}{677.663}{zpl-Italic-lf-t1}{10.9090}{23.9113}{taken}
\wordat{238.781}{677.663}{zpl-Italic-lf-t1}{10.9090}{8.4151}{to}
\wordat{249.919}{677.663}{zpl-Italic-lf-t1}{10.9090}{9.4712}{be}
\wordat{262.114}{677.663}{zpl-Regular-lf-t1}{10.9090}{21.8182}{3074}
\wordat{283.932}{677.663}{zpl-Italic-lf-t1}{10.9090}{2.7791}{.}
\wordat{290.646}{677.663}{zpl-Italic-lf-t1}{10.9090}{15.1183}{For}
\wordat{308.485}{677.663}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{317.201}{677.663}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{328.100}{677.663}{NewPXMI_gnu}{10.9091}{17} 
\glyphat{336.849}{677.663}{NewPXMI_gnu}{10.9091}{53} 
\wordat{347.420}{677.663}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{355.599}{677.663}{zpl-Italic-lf-t1}{10.9090}{16.6746}{and}
\glyphat{375.434}{677.663}{NewPXMI}{10.9091}{64} 
\glyphat{384.063}{677.663}{pxsys}{10.9091}{20} 
\glyphat{395.267}{677.663}{NewPXMI}{10.9091}{45} 
\wordat{403.924}{681.623}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{407.909}{681.623}{pxsys}{7.9701}{0} 
\glyphat{413.480}{681.623}{NewPXMI_gnu}{7.9701}{17} 
\wordat{420.719}{677.663}{zpl-Italic-lf-t1}{10.9090}{13.3063}{the}
\wordat{436.760}{677.663}{zpl-Italic-lf-t1}{10.9090}{32.9045}{relative}
\wordat{472.388}{677.663}{zpl-Italic-lf-t1}{10.9090}{22.0216}{error}
\wordat{497.133}{677.663}{zpl-Italic-lf-t1}{10.9090}{7.4146}{is}
\wordat{507.271}{677.663}{zpl-Italic-lf-t1}{10.9090}{8.6375}{at}
\wordat{79.370}{663.572}{zpl-Italic-lf-t1}{10.9090}{20.9891}{most}
\wordat{103.086}{663.572}{zpl-Regular-lf-t1}{10.9090}{21.8182}{6148}
\glyphat{125.123}{663.572}{NewPXMI}{10.9091}{45} 
\glyphat{133.785}{667.532}{pxsys}{7.9701}{0} 
\glyphat{139.356}{667.532}{NewPXMI_gnu}{7.9701}{17} 
}
\layer{
\glyphat{143.373}{667.532}{pxsys}{7.9701}{157} 
\wordat{147.231}{667.532}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{153.531}{663.572}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{168.727}{663.572}{pxsys}{10.9091}{185} 
\wordat{172.502}{663.572}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{178.175}{663.572}{NewPXMI}{10.9091}{45} 
\glyphat{186.837}{663.572}{pxsys}{10.9091}{186} 
\wordat{190.611}{663.572}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{643.824}{zpl-Regular-lf-t1}{10.9090}{20.6280}{This}
\wordat{115.737}{643.824}{zpl-Regular-lf-t1}{10.9090}{7.7220}{is}
\wordat{126.180}{643.824}{zpl-Regular-lf-t1}{10.9090}{15.1416}{the}
\wordat{144.043}{643.824}{zpl-Regular-lf-t1}{10.9090}{50.0688}{individual}
\wordat{196.834}{643.824}{zpl-Regular-lf-t1}{10.9090}{66.2473}{interpretation}
\wordat{265.803}{643.824}{zpl-Regular-lf-t1}{10.9090}{9.4932}{of}
\wordat{278.007}{643.824}{zpl-Regular-lf-t1}{10.9090}{15.1524}{the}
\wordat{295.870}{643.824}{zpl-Regular-lf-t1}{10.9090}{44.3989}{exponent}
\wordat{342.991}{643.824}{zpl-Regular-lf-t1}{10.9090}{9.4932}{of}
\wordat{355.205}{643.824}{zpl-Regular-lf-t1}{10.9090}{59.1193}{distribution.}
\wordat{418.256}{643.824}{zpl-Regular-lf-t1}{10.9090}{7.1604}{It}
\wordat{428.138}{643.824}{zpl-Regular-lf-t1}{10.9090}{34.9920}{implies}
\wordat{465.851}{643.824}{zpl-Regular-lf-t1}{10.9090}{5.4000}{a}
\wordat{473.973}{643.824}{zpl-Regular-lf-t1}{10.9090}{41.9365}{summed}
\wordat{79.370}{629.733}{zpl-Regular-lf-t1}{10.9090}{41.0931}{estimate}
\wordat{125.070}{629.733}{zpl-Regular-lf-t1}{10.9090}{10.2816}{as}
\wordat{139.969}{629.733}{zpl-Regular-lf-t1}{10.9090}{23.4229}{well.}
\wordat{172.973}{629.733}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{196.206}{629.733}{zpl-Regular-lf-t1}{10.9090}{49.9059}{restriction}
\wordat{250.719}{629.733}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{264.917}{629.733}{zpl-Regular-lf-t1}{10.9090}{50.4622}{exponents}
\wordat{319.986}{629.733}{zpl-Regular-lf-t1}{10.9090}{33.5376}{strictly}
\wordat{358.131}{629.733}{zpl-Regular-lf-t1}{10.9090}{29.8100}{below}
\wordat{392.547}{629.733}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{415.036}{629.733}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{429.356}{629.733}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{449.563}{629.733}{zpl-Regular-lf-t1}{10.9090}{53.7782}{asymptotic}
\wordat{507.948}{629.733}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{79.370}{615.642}{zpl-Regular-lf-t1}{10.9090}{48.1843}{necessary.}
\wordat{131.489}{615.642}{zpl-Regular-lf-t1}{10.9090}{36.2058}{Indeed,}
\wordat{170.420}{615.642}{zpl-Regular-lf-t1}{10.9090}{13.6109}{for}
\glyphat{186.969}{615.642}{NewPXMI}{10.9091}{45} 
\glyphat{198.664}{615.642}{pxmiaX}{10.9091}{61} 
\glyphat{209.431}{615.642}{NewPXMI}{10.9091}{64} 
\wordat{217.743}{615.642}{zpl-Regular-lf-t1}{10.9090}{31.3409}{prime,}
\wordat{251.808}{615.642}{zpl-Regular-lf-t1}{10.9090}{15.1569}{the}
\wordat{269.689}{615.642}{zpl-Regular-lf-t1}{10.9090}{22.5191}{class}
\wordat{294.922}{615.642}{zpl-Regular-lf-t1}{10.9090}{9.5028}{of}
\wordat{307.148}{615.642}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{315.323}{615.642}{zpl-Regular-lf-t1}{10.9090}{39.9464}{contains}
\wordat{357.994}{615.642}{zpl-Regular-lf-t1}{10.9090}{16.9948}{just}
\wordat{377.702}{615.642}{zpl-Regular-lf-t1}{10.9090}{17.3732}{one}
\wordat{397.800}{615.642}{zpl-Regular-lf-t1}{10.9090}{33.3841}{integer}
\wordat{433.897}{615.642}{zpl-Regular-lf-t1}{10.9090}{13.0164}{up}
\wordat{449.638}{615.642}{zpl-Regular-lf-t1}{10.9090}{9.3190}{to}
\glyphat{461.894}{615.642}{NewPXMI}{10.9091}{45} 
\wordat{470.556}{615.642}{zpl-Regular-lf-t1}{10.9090}{2.7027}{,}
\wordat{475.983}{615.642}{zpl-Regular-lf-t1}{10.9090}{39.9247}{whereas}
\glyphat{79.697}{601.551}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{85.457}{601.551}{pxsys}{10.9091}{185} 
\glyphat{89.668}{601.551}{NewPXMI}{10.9091}{64} 
\glyphat{95.264}{601.551}{pxsys}{10.9091}{186} 
\glyphat{102.072}{601.551}{pxsys}{10.9091}{33} 
\wordat{116.853}{601.551}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{122.308}{601.551}{pxsys}{10.9091}{157} 
\glyphat{127.915}{601.551}{NewPXMI_gnu}{10.9091}{18} 
\glyphat{133.752}{601.551}{pxsys}{10.9091}{185} 
\wordat{137.526}{601.551}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{142.981}{601.551}{pxsys}{10.9091}{186} 
\wordat{146.755}{601.551}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.010}{580.132}{zpl-Bold-lf-t1}{10.9090}{45.7554}{Theorem}
\wordat{127.881}{580.132}{zpl-Bold-lf-t1}{10.9090}{19.4727}{11.3}
\wordat{150.469}{580.132}{zpl-Regular-lf-t1}{10.9090}{30.1216}{(Short}
\wordat{183.707}{580.132}{zpl-Regular-lf-t1}{10.9090}{46.2116}{segments}
\wordat{233.045}{580.132}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{254.999}{580.132}{zpl-Regular-lf-t1}{10.9090}{22.3102}{least}
\wordat{280.425}{580.132}{zpl-Regular-lf-t1}{10.9090}{78.3249}{representatives)}
\wordat{358.750}{580.132}{zpl-Bold-lf-t1}{10.9090}{2.7818}{.}
\wordat{366.439}{580.132}{zpl-Italic-lf-t1}{10.9090}{15.1331}{For}
\wordat{384.688}{580.132}{zpl-Italic-lf-t1}{10.9090}{16.5240}{any}
\wordat{404.327}{580.132}{zpl-Italic-lf-t1}{10.9090}{46.5788}{admissible}
\wordat{454.022}{580.132}{zpl-Italic-lf-t1}{10.9090}{37.0984}{segment}
\wordat{494.236}{580.132}{zpl-Italic-lf-t1}{10.9090}{9.2690}{as}
\wordat{506.620}{580.132}{zpl-Italic-lf-t1}{10.9090}{9.2802}{in}
\wordat{78.705}{566.041}{zpl-Italic-lf-t1}{10.9090}{37.9091}{Theorem}
\wordat{119.341}{566.041}{zpl-Italic-lf-t1}{10.9090}{19.0909}{11.1}
\wordat{138.432}{566.041}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{143.887}{566.041}{zpl-Italic-lf-t1}{10.9090}{9.0873}{as}
\glyphat{155.920}{566.041}{NewPXMI}{10.9091}{29} 
\glyphat{168.116}{566.041}{pxsys}{10.9091}{33} 
\glyphat{182.898}{566.041}{pxsys}{10.9091}{49} 
\wordat{192.694}{566.041}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{154.413}{541.631}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{152.667}{526.761}{NewPXMI}{10.9091}{29} 
\glyphat{170.015}{546.005}{txexs}{11.4873}{213} 
\wordat{164.845}{520.894}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{168.830}{520.894}{pxsys}{7.9701}{20} 
\glyphat{174.720}{520.894}{NewPXMI}{7.9701}{67} 
\glyphat{178.020}{520.894}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{183.686}{520.894}{NewPXMI}{7.9701}{29} 
\glyphat{192.199}{534.245}{NewPXMI_gnu}{10.9091}{24} 
\wordat{198.864}{538.751}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
}
\layer{
\glyphat{203.348}{534.245}{pxsys}{10.9091}{185} 
\glyphat{207.559}{534.245}{NewPXMI}{10.9091}{48} 
\glyphat{215.370}{534.245}{pxsys}{10.9091}{184} 
\glyphat{225.526}{534.245}{NewPXMI}{10.9091}{64} 
\glyphat{231.232}{534.245}{NewPXMI}{10.9091}{67} 
\glyphat{235.519}{534.245}{pxsys}{10.9091}{186} 
\glyphat{242.326}{534.245}{pxmiaX}{10.9091}{61} 
\glyphat{252.984}{534.245}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{258.744}{534.245}{pxsys}{10.9091}{185} 
\glyphat{262.955}{534.245}{NewPXMI}{10.9091}{64} 
\glyphat{268.552}{534.245}{pxsys}{10.9091}{186} 
\glyphat{274.748}{534.245}{pxsys}{10.9091}{184} 
\glyphat{284.686}{534.245}{NewPXMI}{10.9091}{36} 
\glyphat{294.751}{553.835}{txexs}{11.4873}{32} 
\wordat{333.644}{541.631}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{300.558}{526.761}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{317.794}{526.761}{NewPXMI}{10.9091}{29} 
\wordat{328.769}{526.761}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{345.787}{526.761}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{363.024}{526.761}{NewPXMI}{10.9091}{29} 
\glyphat{375.803}{534.245}{pxsys}{10.9091}{184} 
\wordat{391.016}{542.531}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{406.212}{542.531}{pxsys}{10.9091}{185} 
\wordat{409.987}{542.531}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{415.660}{542.531}{NewPXMI}{10.9091}{45} 
\glyphat{424.322}{542.531}{pxsys}{10.9091}{186} 
\glyphat{386.721}{533.672}{pxsys}{10.9091}{112} 
\glyphat{395.012}{524.071}{NewPXMI}{10.9091}{29} 
\wordat{405.997}{524.071}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{423.223}{524.071}{NewPXMI}{10.9091}{29} 
\glyphat{433.815}{553.835}{txexs}{11.4873}{33} 
\glyphat{441.109}{534.245}{NewPXMI}{10.9091}{149} 
\wordat{490.636}{534.245}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(11.4)}
\wordat{79.370}{499.789}{zpl-Italic-lf-t1}{10.9090}{9.6012}{In}
\wordat{91.704}{499.789}{zpl-Italic-lf-t1}{10.9090}{43.3944}{particular}
\wordat{137.830}{499.789}{zpl-Italic-lf-t1}{10.9090}{12.9276}{the}
\wordat{153.490}{499.789}{zpl-Italic-lf-t1}{10.9090}{31.9680}{relative}
\wordat{188.191}{499.789}{zpl-Italic-lf-t1}{10.9090}{21.3732}{error}
\wordat{212.307}{499.789}{zpl-Italic-lf-t1}{10.9090}{23.1768}{tends}
\wordat{238.217}{499.789}{zpl-Italic-lf-t1}{10.9090}{8.1756}{to}
\wordat{249.125}{499.789}{zpl-Italic-lf-t1}{10.9090}{17.7768}{zero}
\wordat{269.634}{499.789}{zpl-Italic-lf-t1}{10.9090}{6.0048}{if}
\glyphat{278.591}{499.789}{NewPXMI}{10.9091}{29} 
\glyphat{287.755}{499.789}{pxsys}{10.9091}{157} 
\glyphat{293.253}{499.789}{NewPXMI}{10.9091}{32} 
\glyphat{301.031}{499.789}{pxsys}{10.9091}{185} 
\glyphat{305.024}{499.789}{NewPXMI}{10.9091}{45} 
\glyphat{313.686}{499.789}{pxsys}{10.9091}{186} 
\wordat{317.460}{503.749}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{324.982}{499.789}{pxsys}{10.9091}{33} 
\glyphat{339.775}{499.789}{pxsys}{10.9091}{49} 
\wordat{349.566}{499.789}{zpl-Italic-lf-t1}{10.9090}{2.7000}{.}
\wordat{356.219}{499.789}{zpl-Italic-lf-t1}{10.9090}{6.5988}{If}
\wordat{365.550}{499.789}{zpl-Italic-lf-t1}{10.9090}{8.3916}{at}
\wordat{376.674}{499.789}{zpl-Italic-lf-t1}{10.9090}{20.7792}{most}
\glyphat{400.407}{499.789}{NewPXMI}{10.9091}{29} 
\glyphat{409.571}{499.789}{pxsys}{10.9091}{157} 
\wordat{414.851}{499.789}{zpl-Regular-lf-t1}{10.9090}{10.9091}{16}
\wordat{428.493}{499.789}{zpl-Italic-lf-t1}{10.9090}{24.3864}{terms}
\wordat{455.612}{499.789}{zpl-Italic-lf-t1}{10.9090}{12.9276}{are}
\wordat{471.272}{499.789}{zpl-Italic-lf-t1}{10.9090}{45.9973}{squarefree,}
\wordat{79.370}{485.698}{zpl-Italic-lf-t1}{10.9090}{19.1236}{then}
\glyphat{257.239}{481.761}{pxsys}{10.9091}{112} 
\glyphat{265.529}{471.607}{NewPXMI}{10.9091}{29} 
\glyphat{277.725}{471.607}{pxsys}{10.9091}{20} 
\wordat{288.711}{471.607}{zpl-Regular-lf-t1}{10.9090}{21.8182}{8192}
\glyphat{310.747}{471.607}{NewPXMI}{10.9091}{32} 
\glyphat{318.525}{471.607}{pxsys}{10.9091}{185} 
\glyphat{322.518}{471.607}{NewPXMI}{10.9091}{45} 
\glyphat{331.180}{471.607}{pxsys}{10.9091}{186} 
\glyphat{335.129}{471.607}{NewPXMI}{10.9091}{149} 
\wordat{490.638}{471.607}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(11.5)}
\wordat{79.065}{452.003}{zpl-Italic-lf-t1}{10.9090}{14.8255}{For}
\glyphat{96.618}{452.003}{pxsys}{10.9091}{185} 
\glyphat{100.829}{452.003}{NewPXMI}{10.9091}{48} 
\glyphat{106.545}{452.003}{NewPXMI}{10.9091}{150} 
\glyphat{111.749}{452.003}{NewPXMI}{10.9091}{64} 
\glyphat{117.345}{452.003}{pxsys}{10.9091}{186} 
\glyphat{124.141}{452.003}{pxmiaX}{10.9091}{61} 
\wordat{134.472}{452.003}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{142.654}{452.003}{zpl-Italic-lf-t1}{10.9090}{13.0582}{the}
\wordat{158.440}{452.003}{zpl-Italic-lf-t1}{10.9090}{19.7782}{least}
\wordat{180.945}{452.003}{zpl-Italic-lf-t1}{10.9090}{33.7746}{positive}
\wordat{217.447}{452.003}{zpl-Italic-lf-t1}{10.9090}{43.7455}{squarefree}
\wordat{263.920}{452.003}{zpl-Italic-lf-t1}{10.9090}{30.4255}{integer}
\glyphat{297.291}{452.003}{NewPXMI}{10.9091}{33} 
\glyphat{303.465}{452.003}{pxsys}{10.9091}{185} 
\glyphat{307.676}{452.003}{NewPXMI}{10.9091}{64} 
\glyphat{313.600}{452.003}{NewPXMI}{10.9091}{150} 
\glyphat{318.803}{452.003}{NewPXMI}{10.9091}{48} 
\glyphat{324.193}{452.003}{pxsys}{10.9091}{186} 
\wordat{330.694}{452.003}{zpl-Italic-lf-t1}{10.9090}{45.0546}{congruent}
\wordat{378.476}{452.003}{zpl-Italic-lf-t1}{10.9090}{8.2582}{to}
\glyphat{389.898}{452.003}{NewPXMI}{10.9091}{48} 
\wordat{398.320}{452.003}{zpl-Regular-lf-t1}{10.9090}{22.2545}{mod}
\glyphat{424.033}{452.003}{NewPXMI}{10.9091}{64} 
\wordat{432.356}{452.003}{zpl-Italic-lf-t1}{10.9090}{34.2437}{satisfies}
\glyphat{250.852}{428.879}{NewPXMI}{10.9091}{33} 
\glyphat{257.027}{428.879}{pxsys}{10.9091}{185} 
\glyphat{261.237}{428.879}{NewPXMI}{10.9091}{64} 
}
\layer{
\glyphat{267.161}{428.879}{NewPXMI}{10.9091}{150} 
\glyphat{272.365}{428.879}{NewPXMI}{10.9091}{48} 
\glyphat{277.754}{428.879}{pxsys}{10.9091}{186} 
\glyphat{284.550}{428.879}{pxsys}{10.9091}{20} 
\wordat{295.536}{428.879}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{300.992}{433.385}{zpl-Regular-lf-t1}{7.9700}{7.9701}{43}
\glyphat{309.897}{428.879}{NewPXMI}{10.9091}{64} 
\glyphat{315.712}{428.879}{NewPXMI}{10.9091}{32} 
\glyphat{323.490}{428.879}{pxsys}{10.9091}{185} 
\glyphat{327.701}{428.879}{NewPXMI}{10.9091}{64} 
\glyphat{333.297}{428.879}{pxsys}{10.9091}{186} 
\wordat{337.071}{433.385}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{341.729}{428.879}{NewPXMI}{10.9091}{149} 
\wordat{490.638}{428.879}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(11.6)}
\wordat{92.387}{405.755}{zpl-Regular-lf-t1}{10.9090}{23.7552}{Thus}
\wordat{118.860}{405.755}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{122.493}{405.755}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.3}
\wordat{141.584}{405.755}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{147.935}{405.755}{zpl-Regular-lf-t1}{10.9090}{16.1005}{has}
\wordat{166.751}{405.755}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{174.812}{405.755}{zpl-Regular-lf-t1}{10.9090}{35.1304}{relative}
\wordat{212.658}{405.755}{zpl-Regular-lf-t1}{10.9090}{23.6269}{error}
\glyphat{239.329}{405.755}{NewPXMI}{10.9091}{62} 
\glyphat{244.718}{405.755}{pxsys}{10.9091}{185} 
\wordat{248.493}{405.755}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{253.947}{405.755}{pxsys}{10.9091}{186} 
\wordat{260.440}{405.755}{zpl-Regular-lf-t1}{10.9090}{47.5639}{uniformly}
\wordat{310.730}{405.755}{zpl-Regular-lf-t1}{10.9090}{13.4492}{for}
\glyphat{327.337}{405.755}{NewPXMI}{10.9091}{64} 
\glyphat{335.966}{405.755}{pxsys}{10.9091}{20} 
\glyphat{347.061}{405.755}{NewPXMI}{10.9091}{38} 
\glyphat{356.202}{405.755}{pxsys}{10.9091}{185} 
\glyphat{360.195}{405.755}{NewPXMI}{10.9091}{45} 
\glyphat{368.857}{405.755}{pxsys}{10.9091}{186} 
\wordat{375.345}{405.755}{zpl-Regular-lf-t1}{10.9090}{46.4413}{whenever}
\glyphat{424.613}{405.755}{NewPXMI}{10.9091}{38} 
\glyphat{433.755}{405.755}{pxsys}{10.9091}{185} 
\glyphat{437.748}{405.755}{NewPXMI}{10.9091}{45} 
\glyphat{446.409}{405.755}{pxsys}{10.9091}{186} 
\glyphat{450.402}{405.755}{NewPXMI}{10.9091}{32} 
\glyphat{458.180}{405.755}{pxsys}{10.9091}{185} 
\glyphat{462.173}{405.755}{NewPXMI}{10.9091}{45} 
\glyphat{470.835}{405.755}{pxsys}{10.9091}{186} 
\wordat{474.609}{409.715}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{482.123}{405.755}{pxmiaX}{10.9091}{61} 
\glyphat{492.781}{405.755}{NewPXMI}{10.9091}{62} 
\glyphat{498.170}{405.755}{pxsys}{10.9091}{185} 
\glyphat{502.163}{405.755}{NewPXMI}{10.9091}{45} 
\glyphat{510.825}{405.755}{pxsys}{10.9091}{186} 
\wordat{514.596}{405.755}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{79.370}{391.664}{zpl-Regular-lf-t1}{10.9090}{11.8298}{by}
\wordat{93.930}{391.664}{zpl-Regular-lf-t1}{10.9090}{30.8188}{taking}
\glyphat{127.695}{391.664}{NewPXMI}{10.9091}{29} 
\glyphat{139.891}{391.664}{pxmiaX}{10.9091}{61} 
\glyphat{150.440}{391.664}{NewPXMI}{10.9091}{45} 
\glyphat{159.102}{391.664}{pxsys}{10.9091}{157} 
\glyphat{164.819}{391.664}{NewPXMI}{10.9091}{64} 
\glyphat{172.837}{391.664}{pxsys}{10.9091}{184} 
\glyphat{182.775}{391.664}{NewPXMI}{10.9091}{36} 
\glyphat{191.917}{391.664}{pxsys}{10.9091}{185} 
\wordat{195.691}{391.664}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{201.146}{391.664}{pxsys}{10.9091}{186} 
\wordat{204.925}{391.664}{zpl-Regular-lf-t1}{10.9090}{2.7409}{.}
\wordat{211.602}{391.664}{zpl-Regular-lf-t1}{10.9090}{22.3549}{Also}
\wordat{236.687}{391.664}{zpl-Regular-lf-t1}{10.9090}{15.3710}{the}
\wordat{254.788}{391.664}{zpl-Regular-lf-t1}{10.9090}{34.7438}{longest}
\wordat{292.261}{391.664}{zpl-Regular-lf-t1}{10.9090}{26.2031}{block}
\wordat{321.194}{391.664}{zpl-Regular-lf-t1}{10.9090}{9.6370}{of}
\wordat{333.561}{391.664}{zpl-Regular-lf-t1}{10.9090}{56.3860}{consecutive}
\wordat{392.677}{391.664}{zpl-Regular-lf-t1}{10.9090}{69.6958}{nonsquarefree}
\wordat{465.103}{391.664}{zpl-Regular-lf-t1}{10.9090}{38.5043}{integers}
\wordat{506.337}{391.664}{zpl-Regular-lf-t1}{10.9090}{9.5713}{in}
\glyphat{79.370}{377.573}{pxsys}{10.9091}{187} 
\wordat{83.188}{377.573}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{88.970}{377.573}{NewPXMI}{10.9091}{150} 
\glyphat{93.955}{377.573}{NewPXMI}{10.9091}{45} 
\glyphat{102.617}{377.573}{pxsys}{10.9091}{188} 
\wordat{109.463}{377.573}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{129.247}{377.573}{zpl-Regular-lf-t1}{10.9090}{31.5013}{length}
\glyphat{163.998}{377.573}{NewPXMI}{10.9091}{36} 
\glyphat{173.140}{377.573}{pxsys}{10.9091}{185} 
\glyphat{177.133}{377.573}{NewPXMI}{10.9091}{32} 
\glyphat{184.911}{377.573}{pxsys}{10.9091}{185} 
\glyphat{188.903}{377.573}{NewPXMI}{10.9091}{45} 
\glyphat{197.565}{377.573}{pxsys}{10.9091}{186} 
\wordat{201.339}{381.533}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{205.823}{377.573}{pxsys}{10.9091}{186} 
\wordat{209.597}{377.573}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{217.230}{377.573}{zpl-Regular-lf-t1}{10.9090}{44.2532}{Theorem}
\wordat{264.510}{377.573}{zpl-Regular-lf-t1}{10.9090}{19.4727}{11.3}
\wordat{287.009}{377.573}{zpl-Regular-lf-t1}{10.9090}{45.7776}{separates}
\wordat{335.814}{377.573}{zpl-Regular-lf-t1}{10.9090}{18.5492}{two}
\wordat{357.389}{377.573}{zpl-Regular-lf-t1}{10.9090}{60.3878}{conclusions.}
\wordat{422.629}{377.573}{zpl-Regular-lf-t1}{10.9090}{8.6570}{A}
\wordat{434.312}{377.573}{zpl-Regular-lf-t1}{10.9090}{54.1787}{sufficiently}
\wordat{491.518}{377.573}{zpl-Regular-lf-t1}{10.9090}{24.3910}{large}
\wordat{79.370}{363.482}{zpl-Regular-lf-t1}{10.9090}{23.3597}{fixed}
\wordat{105.456}{363.482}{zpl-Regular-lf-t1}{10.9090}{40.2513}{multiple}
\wordat{148.433}{363.482}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\glyphat{160.770}{363.482}{NewPXMI}{10.9091}{32} 
}
\layer{
\glyphat{168.548}{363.482}{pxsys}{10.9091}{185} 
\glyphat{172.541}{363.482}{NewPXMI}{10.9091}{45} 
\glyphat{181.203}{363.482}{pxsys}{10.9091}{186} 
\wordat{184.977}{367.442}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{192.183}{363.482}{zpl-Regular-lf-t1}{10.9090}{36.1994}{ensures}
\wordat{231.109}{363.482}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{239.170}{363.482}{zpl-Regular-lf-t1}{10.9090}{37.2365}{positive}
\wordat{279.122}{363.482}{zpl-Regular-lf-t1}{10.9090}{51.6264}{proportion}
\wordat{333.474}{363.482}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{345.598}{363.482}{zpl-Regular-lf-t1}{10.9090}{49.6807}{squarefree}
\wordat{397.994}{363.482}{zpl-Regular-lf-t1}{10.9090}{29.5818}{terms.}
\wordat{431.521}{363.482}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\wordat{449.973}{363.482}{zpl-Regular-lf-t1}{10.9090}{11.5676}{an}
\wordat{464.256}{363.482}{zpl-Regular-lf-t1}{10.9090}{51.6478}{asymptotic}
\wordat{79.370}{349.391}{zpl-Regular-lf-t1}{10.9090}{38.6837}{formula}
\wordat{120.781}{349.391}{zpl-Regular-lf-t1}{10.9090}{13.8873}{we}
\wordat{137.396}{349.391}{zpl-Regular-lf-t1}{10.9090}{26.5855}{allow}
\wordat{166.708}{349.391}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{184.730}{349.391}{zpl-Regular-lf-t1}{10.9090}{41.0728}{multiple}
\wordat{228.530}{349.391}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\wordat{240.661}{349.391}{zpl-Regular-lf-t1}{10.9090}{21.7964}{tend}
\wordat{265.185}{349.391}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\wordat{277.316}{349.391}{zpl-Regular-lf-t1}{10.9090}{37.0146}{infinity.}
\wordat{79.370}{324.662}{zpl-Bold-lf-t1}{10.9090}{21.8182}{11.1.}
\wordat{106.643}{324.662}{zpl-Bold-lf-t1}{10.9090}{69.1855}{Simultaneous}
\wordat{178.556}{324.662}{zpl-Bold-lf-t1}{10.9090}{74.3673}{squarefreeness}
\wordat{79.370}{306.586}{zpl-Regular-lf-t1}{10.9090}{42.0500}{Suppose}
\glyphat{124.552}{306.586}{NewPXMI}{10.9091}{33} 
\glyphat{130.966}{304.949}{NewPXMI}{7.9701}{56} 
\glyphat{134.078}{306.586}{pxsys}{10.9091}{185} 
\glyphat{137.962}{306.586}{NewPXMI}{10.9091}{67} 
\glyphat{142.249}{306.586}{pxsys}{10.9091}{186} 
\glyphat{149.318}{306.586}{pxmiaX}{10.9091}{61} 
\glyphat{160.336}{306.586}{NewPXMI}{10.9091}{48} 
\glyphat{165.746}{304.949}{NewPXMI}{7.9701}{56} 
\glyphat{171.387}{306.586}{pxsys}{10.9091}{184} 
\glyphat{181.652}{306.586}{NewPXMI}{10.9091}{64} 
\glyphat{187.266}{304.949}{NewPXMI}{7.9701}{56} 
\glyphat{190.488}{306.586}{NewPXMI}{10.9091}{67} 
\wordat{197.689}{306.586}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{214.615}{306.586}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{223.353}{306.586}{pxsys}{10.9091}{20} 
\glyphat{234.928}{306.586}{NewPXMI}{10.9091}{56} 
\glyphat{241.800}{306.586}{pxsys}{10.9091}{20} 
\glyphat{253.255}{306.586}{NewPXMI}{10.9091}{65} 
\wordat{258.154}{306.586}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{263.896}{306.586}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{290.031}{306.586}{NewPXMI}{10.9091}{48} 
\glyphat{295.441}{304.949}{NewPXMI}{7.9701}{56} 
\glyphat{298.881}{306.586}{NewPXMI}{10.9091}{150} 
\glyphat{304.085}{306.586}{NewPXMI}{10.9091}{64} 
\glyphat{309.698}{304.949}{NewPXMI}{7.9701}{56} 
\wordat{315.724}{306.586}{zpl-Regular-lf-t1}{10.9090}{38.7675}{positive}
\wordat{357.407}{306.586}{zpl-Regular-lf-t1}{10.9090}{41.8608}{integers.}
\wordat{403.763}{306.586}{zpl-Regular-lf-t1}{10.9090}{23.7790}{Each}
\wordat{430.457}{306.586}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{443.154}{306.586}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\glyphat{461.882}{306.586}{NewPXMI}{10.9091}{65} 
\wordat{469.694}{306.586}{zpl-Regular-lf-t1}{10.9090}{46.2116}{segments}
\wordat{79.370}{292.495}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{87.857}{292.495}{pxsys}{10.9091}{20} 
\glyphat{98.952}{292.495}{NewPXMI}{10.9091}{67} 
\glyphat{106.490}{292.495}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{117.279}{292.495}{NewPXMI}{10.9091}{29} 
\wordat{129.170}{292.495}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{139.697}{292.495}{zpl-Regular-lf-t1}{10.9090}{42.8073}{assumed}
\wordat{185.232}{292.495}{zpl-Regular-lf-t1}{10.9090}{51.7855}{admissible}
\wordat{239.745}{292.495}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{260.941}{292.495}{zpl-Regular-lf-t1}{10.9090}{43.4728}{bounded}
\wordat{307.141}{292.495}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\glyphat{321.857}{292.495}{NewPXMI}{10.9091}{45} 
\wordat{330.519}{292.495}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{337.185}{292.495}{zpl-Regular-lf-t1}{10.9090}{31.8437}{Define}
\glyphat{107.388}{269.370}{NewPXMI}{10.9091}{42} 
\glyphat{116.224}{267.734}{NewPXMI}{7.9701}{63} 
\glyphat{124.136}{269.370}{pxmiaX}{10.9091}{61} 
\glyphat{134.467}{269.370}{pxsys}{10.9091}{102} 
\glyphat{139.834}{269.370}{NewPXMI}{10.9091}{68} 
\wordat{149.478}{269.370}{zpl-Regular-lf-t1}{10.9090}{22.2546}{mod}
\glyphat{175.082}{269.370}{NewPXMI}{10.9091}{63} 
\wordat{181.084}{273.876}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{188.598}{269.370}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\wordat{194.358}{269.370}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{210.820}{269.370}{zpl-Regular-lf-t1}{10.9090}{25.4400}{some}
\glyphat{239.314}{269.370}{NewPXMI}{10.9091}{56} 
\glyphat{243.220}{269.370}{NewPXMI}{10.9091}{150} 
\glyphat{251.031}{269.370}{NewPXMI}{10.9091}{63} 
\put(260.069,269.370){\scalebox{0.9998}{$\nmid$}}
\glyphat{268.306}{269.370}{NewPXMI}{10.9091}{64} 
\glyphat{273.928}{267.734}{NewPXMI}{7.9701}{56} 
\glyphat{277.367}{269.370}{NewPXMI}{10.9091}{150} 
\glyphat{285.080}{269.370}{NewPXMI}{10.9091}{33} 
\glyphat{291.490}{267.734}{NewPXMI}{7.9701}{56} 
\glyphat{294.602}{269.370}{pxsys}{10.9091}{185} 
\glyphat{298.486}{269.370}{NewPXMI}{10.9091}{68} 
\glyphat{305.096}{269.370}{pxsys}{10.9091}{186} 
\glyphat{311.904}{269.370}{pxsys}{10.9091}{17} 
\wordat{322.235}{269.370}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{338.598}{269.370}{pxsys}{10.9091}{185} 
\wordat{342.373}{269.370}{zpl-Regular-lf-t1}{10.9090}{22.2545}{mod}
}
\layer{
\glyphat{368.587}{269.370}{NewPXMI}{10.9091}{63} 
\wordat{374.586}{273.876}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{379.069}{269.370}{pxsys}{10.9091}{186} 
\glyphat{382.844}{269.370}{pxsys}{10.9091}{103} 
\glyphat{388.429}{269.370}{NewPXMI}{10.9091}{150} 
\glyphat{415.124}{269.370}{NewPXMI}{10.9091}{68} 
\glyphat{421.424}{267.734}{NewPXMI}{7.9701}{63} 
\glyphat{429.336}{269.370}{pxmiaX}{10.9091}{61} 
\glyphat{439.667}{269.370}{pxsys}{10.9091}{106} 
\glyphat{442.612}{269.370}{NewPXMI}{10.9091}{42} 
\glyphat{451.446}{267.734}{NewPXMI}{7.9701}{63} 
\glyphat{456.327}{269.370}{pxsys}{10.9091}{106} 
\glyphat{459.818}{269.370}{NewPXMI}{10.9091}{150} 
\wordat{490.636}{269.370}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(11.7)}
\glyphat{112.356}{241.157}{pxmiaX}{10.9091}{83} 
\glyphat{124.138}{241.157}{pxmiaX}{10.9091}{61} 
\glyphat{134.464}{252.917}{txexs}{11.4873}{214} 
\glyphat{140.175}{228.415}{NewPXMI}{7.9701}{63} 
\glyphat{150.031}{241.157}{pxsys}{10.9091}{185} 
\wordat{153.806}{241.157}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{161.682}{241.157}{pxsys}{10.9091}{0} 
\glyphat{171.511}{241.157}{NewPXMI}{10.9091}{68} 
\glyphat{177.821}{239.520}{NewPXMI}{7.9701}{63} 
\glyphat{182.702}{241.157}{pxsys}{10.9091}{157} 
\glyphat{188.309}{241.157}{NewPXMI}{10.9091}{63} 
\wordat{194.309}{245.662}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{198.793}{241.157}{pxsys}{10.9091}{186} 
\glyphat{202.895}{241.157}{NewPXMI}{10.9091}{150} 
\glyphat{229.808}{241.157}{NewPXMI}{10.9091}{35} 
\glyphat{242.255}{241.157}{pxmiaX}{10.9091}{61} 
\glyphat{257.758}{252.917}{txexs}{11.4873}{213} 
\wordat{252.588}{227.805}{zpl-Regular-lf-t1}{7.9700}{3.9851}{0}
\glyphat{256.573}{227.805}{pxsys}{7.9701}{20} 
\glyphat{262.463}{227.805}{NewPXMI}{7.9701}{67} 
\glyphat{265.763}{227.805}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{271.429}{227.805}{NewPXMI}{7.9701}{29} 
\glyphat{286.016}{255.218}{NewPXMI}{7.9701}{65} 
\glyphat{279.942}{252.917}{txexs}{11.4873}{214} 
\glyphat{281.880}{227.805}{NewPXMI}{7.9701}{56} 
\glyphat{284.494}{227.805}{pxmiaX}{7.9701}{61} 
\wordat{289.826}{227.805}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{297.327}{241.157}{NewPXMI_gnu}{10.9091}{24} 
\wordat{303.993}{245.662}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{308.476}{241.157}{pxsys}{10.9091}{185} 
\glyphat{312.469}{241.157}{NewPXMI}{10.9091}{33} 
\glyphat{318.882}{239.520}{NewPXMI}{7.9701}{56} 
\glyphat{321.995}{241.157}{pxsys}{10.9091}{185} 
\glyphat{325.879}{241.157}{NewPXMI}{10.9091}{67} 
\glyphat{330.166}{241.157}{pxsys}{10.9091}{186} 
\glyphat{333.940}{241.157}{pxsys}{10.9091}{186} 
\glyphat{337.889}{241.157}{NewPXMI}{10.9091}{149} 
\wordat{490.639}{241.157}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(11.8)}
\wordat{79.370}{207.030}{zpl-Regular-lf-t1}{10.9090}{20.1894}{One}
\wordat{102.292}{207.030}{zpl-Regular-lf-t1}{10.9090}{16.4620}{has}
\glyphat{121.590}{207.030}{NewPXMI}{10.9091}{68} 
\glyphat{127.894}{205.394}{NewPXMI}{7.9701}{63} 
\glyphat{135.809}{207.030}{pxsys}{10.9091}{20} 
\glyphat{147.013}{207.030}{NewPXMI}{10.9091}{65} 
\wordat{151.912}{207.030}{zpl-Regular-lf-t1}{10.9090}{2.7327}{.}
\wordat{158.591}{207.030}{zpl-Regular-lf-t1}{10.9090}{18.2984}{The}
\wordat{179.622}{207.030}{zpl-Regular-lf-t1}{10.9090}{22.6488}{local}
\wordat{204.993}{207.030}{zpl-Regular-lf-t1}{10.9090}{21.1732}{data}
\wordat{228.898}{207.030}{zpl-Regular-lf-t1}{10.9090}{16.4620}{use}
\wordat{248.093}{207.030}{zpl-Regular-lf-t1}{10.9090}{15.3251}{the}
\wordat{266.140}{207.030}{zpl-Regular-lf-t1}{10.9090}{28.4641}{union}
\wordat{297.337}{207.030}{zpl-Regular-lf-t1}{10.9090}{9.6083}{of}
\wordat{309.678}{207.030}{zpl-Regular-lf-t1}{10.9090}{15.3251}{the}
\wordat{327.736}{207.030}{zpl-Regular-lf-t1}{10.9090}{47.9430}{forbidden}
\wordat{378.401}{207.030}{zpl-Regular-lf-t1}{10.9090}{35.3724}{classes,}
\wordat{416.506}{207.030}{zpl-Regular-lf-t1}{10.9090}{10.6030}{so}
\wordat{429.841}{207.030}{zpl-Regular-lf-t1}{10.9090}{50.6976}{coinciding}
\wordat{483.261}{207.030}{zpl-Regular-lf-t1}{10.9090}{32.6397}{classes}
\wordat{79.370}{192.939}{zpl-Regular-lf-t1}{10.9090}{27.2837}{count}
\wordat{109.381}{192.939}{zpl-Regular-lf-t1}{10.9090}{21.2727}{only}
\wordat{133.381}{192.939}{zpl-Regular-lf-t1}{10.9090}{25.1019}{once.}
\wordat{79.010}{171.520}{zpl-Bold-lf-t1}{10.9090}{44.8582}{Theorem}
\wordat{126.595}{171.520}{zpl-Bold-lf-t1}{10.9090}{19.0909}{11.4}
\wordat{148.414}{171.520}{zpl-Regular-lf-t1}{10.9090}{38.2037}{(Several}
\wordat{189.345}{171.520}{zpl-Regular-lf-t1}{10.9090}{27.6873}{linear}
\wordat{219.759}{171.520}{zpl-Regular-lf-t1}{10.9090}{31.7346}{forms)}
\wordat{251.494}{171.520}{zpl-Bold-lf-t1}{10.9090}{2.7273}{.}
\wordat{259.130}{171.520}{zpl-Italic-lf-t1}{10.9090}{14.8255}{For}
\wordat{276.683}{171.520}{zpl-Italic-lf-t1}{10.9090}{23.6401}{every}
\wordat{303.050}{171.520}{zpl-Italic-lf-t1}{10.9090}{20.9128}{fixed}
\glyphat{326.908}{171.520}{NewPXMI}{10.9091}{65} 
\glyphat{334.839}{171.520}{pxsys}{10.9091}{21} 
\wordat{345.825}{171.520}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{354.007}{171.520}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\glyphat{373.316}{171.520}{NewPXMI}{10.9091}{29} 
\glyphat{385.501}{171.520}{pxsys}{10.9091}{21} 
\wordat{396.487}{171.520}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{401.941}{171.520}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{200.149}{147.077}{NewPXMI}{10.9091}{35} 
\glyphat{212.607}{147.077}{pxmiaX}{10.9091}{61} 
\glyphat{223.156}{147.077}{NewPXMI}{10.9091}{29} 
\glyphat{232.320}{147.077}{pxmiaX}{10.9091}{83} 
\glyphat{243.491}{147.077}{pxsys}{10.9091}{184} 
\glyphat{253.429}{147.077}{NewPXMI}{10.9091}{36} 
\glyphat{262.403}{145.440}{NewPXMI}{7.9701}{65} 
\glyphat{267.398}{155.837}{txexs}{11.4873}{0} 
}
\layer{
\glyphat{270.996}{157.230}{pxsys}{10.9091}{112} 
\glyphat{279.287}{147.077}{NewPXMI}{10.9091}{29} 
\glyphat{290.272}{147.077}{pxsys}{10.9091}{185} 
\wordat{294.047}{147.077}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{309.243}{147.077}{pxsys}{10.9091}{185} 
\wordat{313.018}{147.077}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{318.691}{147.077}{NewPXMI}{10.9091}{29} 
\glyphat{327.854}{147.077}{pxsys}{10.9091}{186} 
\glyphat{331.629}{147.077}{pxsys}{10.9091}{186} 
\glyphat{335.559}{151.582}{NewPXMI}{7.9701}{65} 
\glyphat{339.138}{151.582}{pxsys}{7.9701}{0} 
\wordat{344.470}{151.582}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{350.770}{147.077}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{365.966}{147.077}{pxsys}{10.9091}{185} 
\wordat{369.741}{147.077}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{375.414}{147.077}{NewPXMI}{10.9091}{45} 
\glyphat{384.075}{147.077}{pxsys}{10.9091}{186} 
\glyphat{388.080}{155.837}{txexs}{11.4873}{1} 
\glyphat{392.541}{147.077}{NewPXMI}{10.9091}{149} 
\wordat{490.636}{147.077}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(11.9)}
\wordat{78.977}{123.953}{zpl-Italic-lf-t1}{10.9090}{12.1200}{As}
\glyphat{94.042}{123.953}{NewPXMI}{10.9091}{29} 
\glyphat{106.239}{123.953}{pxsys}{10.9091}{33} 
\glyphat{121.021}{123.953}{pxsys}{10.9091}{49} 
\wordat{130.817}{123.953}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{136.272}{123.953}{zpl-Italic-lf-t1}{10.9090}{15.1527}{one}
\wordat{154.152}{123.953}{zpl-Italic-lf-t1}{10.9090}{16.9637}{also}
\wordat{173.843}{123.953}{zpl-Italic-lf-t1}{10.9090}{14.5418}{has}
\glyphat{199.302}{112.390}{txexs}{11.4873}{12} 
\glyphat{199.302}{105.496}{txexs}{11.4873}{12} 
\glyphat{199.302}{98.601}{txexs}{11.4873}{12} 
\glyphat{199.302}{91.707}{txexs}{11.4873}{12} 
\glyphat{203.487}{103.030}{NewPXMI}{10.9091}{35} 
\glyphat{203.563}{88.161}{NewPXMI}{10.9091}{29} 
\glyphat{216.532}{95.645}{pxsys}{10.9091}{0} 
\glyphat{226.252}{95.645}{pxmiaX}{10.9091}{83} 
\glyphat{235.003}{112.390}{txexs}{11.4873}{12} 
\glyphat{235.003}{105.496}{txexs}{11.4873}{12} 
\glyphat{235.003}{98.601}{txexs}{11.4873}{12} 
\glyphat{235.003}{91.707}{txexs}{11.4873}{12} 
\glyphat{240.695}{95.645}{pxsys}{10.9091}{28} 
\glyphat{251.557}{94.009}{NewPXMI}{7.9701}{65} 
\wordat{292.944}{103.030}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{259.859}{88.161}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{277.095}{88.161}{NewPXMI}{10.9091}{29} 
\wordat{288.070}{88.161}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{305.088}{88.161}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{322.325}{88.161}{NewPXMI}{10.9091}{29} 
\glyphat{335.104}{95.645}{pxsys}{10.9091}{184} 
\wordat{350.316}{103.930}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{365.512}{103.930}{pxsys}{10.9091}{185} 
\wordat{369.287}{103.930}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{374.960}{103.930}{NewPXMI}{10.9091}{45} 
\glyphat{383.621}{103.930}{pxsys}{10.9091}{186} 
\glyphat{346.022}{95.072}{pxsys}{10.9091}{112} 
\glyphat{354.313}{85.471}{NewPXMI}{10.9091}{29} 
\wordat{365.298}{85.471}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{382.524}{85.471}{NewPXMI}{10.9091}{29} 
\glyphat{393.061}{95.645}{NewPXMI}{10.9091}{149} 
\wordat{485.188}{95.645}{zpl-Regular-lf-t1}{10.9090}{31.8109}{(11.10)}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(277.935,721.004){\rule{8.880bp}{0.644bp}}
\put(343.931,728.668){\rule{20.193bp}{0.644bp}}
\put(152.449,536.879){\rule{9.382bp}{0.644bp}}
\put(300.558,536.879){\rule{71.625bp}{0.644bp}}
\put(386.721,536.879){\rule{45.669bp}{0.644bp}}
\put(394.794,533.673){\rule{9.382bp}{0.638bp}}
\put(265.311,481.761){\rule{9.382bp}{0.638bp}}
\put(279.068,157.230){\rule{9.382bp}{0.638bp}}
\put(203.159,98.279){\rule{9.753bp}{0.644bp}}
\put(259.859,98.279){\rule{71.625bp}{0.644bp}}
\put(346.022,98.279){\rule{45.669bp}{0.644bp}}
\put(354.094,95.072){\rule{9.382bp}{0.638bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(118.345,563.512){\hyperlink{sheet27}{\linkarea{\rule{21.083bp}{11.445bp}}}}
\put(121.497,402.391){\hyperlink{sheet28}{\linkarea{\rule{21.083bp}{12.335bp}}}}
\put(263.515,373.500){\hyperlink{sheet28}{\linkarea{\rule{21.465bp}{14.509bp}}}}
}}
\finishsheet
\startsheet{29}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{29}
\wordat{79.370}{751.561}{zpl-Italic-lf-t1}{10.9090}{6.7988}{If}
\glyphat{89.890}{751.561}{NewPXMI}{10.9091}{68} 
\glyphat{96.195}{749.924}{NewPXMI}{7.9701}{63} 
\glyphat{105.336}{751.561}{pxmiaX}{10.9091}{61} 
\glyphat{117.216}{751.561}{NewPXMI}{10.9091}{63} 
\wordat{123.221}{755.521}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{131.317}{751.561}{zpl-Italic-lf-t1}{10.9090}{12.1955}{for}
\wordat{147.129}{751.561}{zpl-Italic-lf-t1}{10.9090}{22.2546}{some}
\glyphat{173.322}{751.561}{NewPXMI}{10.9091}{63} 
\wordat{179.322}{751.561}{zpl-Italic-lf-t1}{10.9090}{2.7818}{,}
\wordat{185.943}{751.561}{zpl-Italic-lf-t1}{10.9090}{19.5061}{then}
\glyphat{209.389}{751.561}{NewPXMI}{10.9091}{35} 
\glyphat{223.069}{751.561}{pxmiaX}{10.9091}{61} 
\wordat{234.633}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{240.087}{751.561}{zpl-Italic-lf-t1}{10.9090}{2.7818}{.}
\wordat{249.467}{751.561}{zpl-Italic-lf-t1}{10.9090}{46.0892}{Otherwise}
\glyphat{299.169}{751.561}{pxmiaX}{10.9091}{83} 
\glyphat{312.173}{751.561}{pxsys}{10.9091}{29} 
\glyphat{323.039}{749.924}{NewPXMI}{7.9701}{65} 
\wordat{331.375}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{336.830}{751.561}{zpl-Italic-lf-t1}{10.9090}{2.7818}{.}
\wordat{346.210}{751.561}{zpl-Italic-lf-t1}{10.9090}{25.0698}{There}
\wordat{374.896}{751.561}{zpl-Italic-lf-t1}{10.9090}{7.4219}{is}
\wordat{385.924}{751.561}{zpl-Italic-lf-t1}{10.9090}{11.1273}{no}
\wordat{400.667}{751.561}{zpl-Italic-lf-t1}{10.9090}{42.2392}{condition}
\wordat{446.523}{751.561}{zpl-Italic-lf-t1}{10.9090}{11.1273}{on}
\wordat{461.255}{751.561}{zpl-Italic-lf-t1}{10.9090}{13.3305}{the}
\wordat{478.191}{751.561}{zpl-Italic-lf-t1}{10.9090}{37.7104}{pairwise}
\wordat{79.370}{737.470}{zpl-Italic-lf-t1}{10.9090}{57.9710}{determinants}
\wordat{140.068}{737.470}{zpl-Italic-lf-t1}{10.9090}{7.8764}{of}
\wordat{150.672}{737.470}{zpl-Italic-lf-t1}{10.9090}{13.0582}{the}
\wordat{166.457}{737.470}{zpl-Italic-lf-t1}{10.9090}{27.4146}{forms.}
\wordat{92.387}{718.017}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{111.172}{718.017}{zpl-Regular-lf-t1}{10.9090}{43.4073}{example,}
\wordat{157.307}{718.017}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{173.769}{718.017}{zpl-Regular-lf-t1}{10.9090}{26.6073}{every}
\wordat{203.103}{718.017}{zpl-Regular-lf-t1}{10.9090}{23.8473}{fixed}
\glyphat{229.896}{718.017}{NewPXMI}{10.9091}{22} 
\glyphat{241.144}{718.017}{NewPXMI_gnu}{10.9091}{55} 
\wordat{251.714}{718.017}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{259.896}{718.017}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{281.093}{718.017}{zpl-Regular-lf-t1}{10.9090}{11.8037}{all}
\wordat{295.624}{718.017}{zpl-Regular-lf-t1}{10.9090}{38.3128}{integers}
\wordat{336.664}{718.017}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{345.140}{718.017}{pxsys}{10.9091}{20} 
\glyphat{356.780}{718.017}{NewPXMI}{10.9091}{17} 
\glyphat{365.813}{718.017}{pxsys}{10.9091}{20} 
\glyphat{377.016}{718.017}{NewPXMI}{10.9091}{29} 
\glyphat{386.334}{721.977}{NewPXMI}{7.9701}{22} 
\wordat{392.666}{718.017}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{128.884}{701.068}{txexs}{11.4873}{213} 
\wordat{122.758}{675.956}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{126.743}{675.956}{pxsys}{7.9701}{20} 
\glyphat{132.713}{675.956}{NewPXMI}{7.9701}{61} 
\glyphat{137.542}{675.956}{pxsys}{7.9701}{20} 
\glyphat{143.512}{675.956}{NewPXMI}{7.9701}{29} 
\glyphat{152.025}{689.308}{NewPXMI_gnu}{10.9091}{24} 
\wordat{158.690}{693.813}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{163.174}{689.308}{pxsys}{10.9091}{185} 
\glyphat{167.167}{689.308}{NewPXMI}{10.9091}{61} 
\glyphat{173.778}{689.308}{pxsys}{10.9091}{186} 
\glyphat{177.552}{689.308}{NewPXMI_gnu}{10.9091}{24} 
\wordat{184.217}{693.813}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{188.700}{689.308}{pxsys}{10.9091}{185} 
\glyphat{192.693}{689.308}{NewPXMI}{10.9091}{61} 
\glyphat{201.725}{689.308}{pxsys}{10.9091}{184} 
\glyphat{212.100}{689.308}{NewPXMI}{10.9091}{17} 
\glyphat{218.100}{689.308}{pxsys}{10.9091}{186} 
\glyphat{224.907}{689.308}{pxmiaX}{10.9091}{61} 
\glyphat{235.456}{689.308}{NewPXMI}{10.9091}{29} 
\glyphat{246.438}{701.068}{txexs}{11.4873}{214} 
\glyphat{252.150}{676.566}{NewPXMI}{7.9701}{63} 
\glyphat{264.743}{705.521}{txexs}{11.4873}{18} 
\wordat{269.213}{689.308}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{277.089}{689.308}{pxsys}{10.9091}{0} 
\wordat{288.009}{699.184}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{295.885}{699.184}{pxsys}{10.9091}{0} 
\wordat{305.605}{699.184}{zpl-Bold-lf-t1}{10.9090}{5.4546}{1}
\glyphat{311.304}{696.752}{NewPXMI}{7.9701}{63} 
\wordat{315.688}{699.056}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{319.224}{696.752}{pxsys}{7.9701}{106} 
\glyphat{322.014}{696.752}{NewPXMI}{7.9701}{17} 
\glyphat{302.375}{681.379}{NewPXMI}{10.9091}{63} 
\wordat{308.375}{684.532}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{328.321}{705.521}{txexs}{11.4873}{19} 
\glyphat{335.904}{689.308}{pxsys}{10.9091}{184} 
\glyphat{345.842}{689.308}{NewPXMI}{10.9091}{36} 
\glyphat{354.819}{687.671}{NewPXMI}{7.9701}{22} 
\glyphat{362.070}{698.068}{txexs}{11.4873}{0} 
\glyphat{365.668}{699.461}{pxsys}{10.9091}{112} 
\glyphat{373.958}{689.308}{NewPXMI}{10.9091}{29} 
\glyphat{384.943}{689.308}{pxsys}{10.9091}{185} 
\wordat{388.718}{689.308}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
}
\layer{
\glyphat{403.914}{689.308}{pxsys}{10.9091}{185} 
\wordat{407.689}{689.308}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{413.362}{689.308}{NewPXMI}{10.9091}{29} 
\glyphat{422.525}{689.308}{pxsys}{10.9091}{186} 
\glyphat{426.300}{689.308}{pxsys}{10.9091}{186} 
\wordat{430.071}{693.813}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{434.784}{698.068}{txexs}{11.4873}{1} 
\glyphat{439.245}{689.308}{NewPXMI}{10.9091}{149} 
\wordat{485.183}{689.308}{zpl-Regular-lf-t1}{10.9090}{31.8110}{(11.11)}
\wordat{79.370}{656.648}{zpl-Regular-lf-t1}{10.9090}{35.8039}{Indeed,}
\wordat{117.643}{656.648}{zpl-Regular-lf-t1}{10.9090}{19.7889}{take}
\glyphat{140.055}{656.648}{NewPXMI}{10.9091}{33} 
\wordat{146.230}{655.012}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{150.713}{656.648}{pxsys}{10.9091}{185} 
\glyphat{154.597}{656.648}{NewPXMI}{10.9091}{67} 
\glyphat{158.884}{656.648}{pxsys}{10.9091}{186} 
\glyphat{165.691}{656.648}{pxmiaX}{10.9091}{61} 
\wordat{176.022}{656.648}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{183.178}{656.648}{pxsys}{10.9091}{184} 
\glyphat{192.298}{656.648}{NewPXMI}{10.9091}{67} 
\wordat{196.588}{656.648}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\glyphat{201.950}{656.648}{NewPXMI}{10.9091}{33} 
\wordat{208.124}{655.012}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{212.607}{656.648}{pxsys}{10.9091}{185} 
\glyphat{216.491}{656.648}{NewPXMI}{10.9091}{67} 
\glyphat{220.778}{656.648}{pxsys}{10.9091}{186} 
\glyphat{227.585}{656.648}{pxmiaX}{10.9091}{61} 
\wordat{237.916}{656.648}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{245.072}{656.648}{pxsys}{10.9091}{184} 
\glyphat{254.738}{656.648}{NewPXMI}{10.9091}{17} 
\glyphat{262.451}{656.648}{pxsys}{10.9091}{184} 
\glyphat{271.571}{656.648}{NewPXMI}{10.9091}{67} 
\wordat{278.263}{656.648}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{298.987}{656.648}{NewPXMI}{10.9091}{45} 
\glyphat{310.682}{656.648}{pxmiaX}{10.9091}{61} 
\glyphat{321.231}{656.648}{NewPXMI}{10.9091}{29} 
\glyphat{332.096}{656.648}{pxsys}{10.9091}{184} 
\glyphat{341.762}{656.648}{NewPXMI}{10.9091}{17} 
\wordat{347.764}{656.648}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{354.264}{656.648}{zpl-Regular-lf-t1}{10.9090}{64.7121}{Simultaneous}
\wordat{421.382}{656.648}{zpl-Regular-lf-t1}{10.9090}{70.0896}{squarefreeness}
\wordat{493.887}{656.648}{zpl-Regular-lf-t1}{10.9090}{22.0233}{does}
\wordat{79.370}{642.557}{zpl-Regular-lf-t1}{10.9090}{15.3842}{not}
\wordat{97.395}{642.557}{zpl-Regular-lf-t1}{10.9090}{34.2323}{require}
\wordat{134.279}{642.557}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{151.919}{642.557}{zpl-Regular-lf-t1}{10.9090}{37.6962}{product}
\wordat{192.255}{642.557}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{204.304}{642.557}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{221.944}{642.557}{zpl-Regular-lf-t1}{10.9090}{27.5398}{forms}
\wordat{252.135}{642.557}{zpl-Regular-lf-t1}{10.9090}{9.2049}{to}
\wordat{263.992}{642.557}{zpl-Regular-lf-t1}{10.9090}{11.0330}{be}
\wordat{277.676}{642.557}{zpl-Regular-lf-t1}{10.9090}{52.3534}{squarefree.}
\wordat{333.931}{642.557}{zpl-Regular-lf-t1}{10.9090}{7.1629}{If}
\glyphat{344.074}{642.557}{NewPXMI}{10.9091}{63} 
\glyphat{353.107}{642.557}{pxsys}{10.9091}{106} 
\glyphat{359.958}{642.557}{NewPXMI}{10.9091}{17} 
\wordat{365.953}{642.557}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{371.288}{642.557}{zpl-Regular-lf-t1}{10.9090}{21.4567}{both}
\wordat{395.396}{642.557}{zpl-Regular-lf-t1}{10.9090}{26.9090}{terms}
\wordat{424.956}{642.557}{zpl-Regular-lf-t1}{10.9090}{20.2914}{may}
\wordat{447.888}{642.557}{zpl-Regular-lf-t1}{10.9090}{11.0330}{be}
\wordat{461.573}{642.557}{zpl-Regular-lf-t1}{10.9090}{40.5827}{divisible}
\wordat{504.807}{642.557}{zpl-Regular-lf-t1}{10.9090}{11.5248}{by}
\glyphat{79.697}{628.466}{NewPXMI}{10.9091}{63} 
\wordat{88.424}{628.466}{zpl-Regular-lf-t1}{10.9090}{33.6764}{exactly}
\wordat{124.828}{628.466}{zpl-Regular-lf-t1}{10.9090}{25.1019}{once.}
\wordat{79.370}{604.033}{zpl-Bold-lf-t1}{10.9090}{21.8182}{11.2.}
\wordat{106.643}{604.033}{zpl-Bold-lf-t1}{10.9090}{61.1564}{Comparison}
\wordat{170.526}{604.033}{zpl-Bold-lf-t1}{10.9090}{23.2364}{with}
\wordat{196.490}{604.033}{zpl-Bold-lf-t1}{10.9090}{32.0073}{earlier}
\wordat{231.225}{604.033}{zpl-Bold-lf-t1}{10.9090}{37.5710}{bounds}
\wordat{79.370}{585.957}{zpl-Regular-lf-t1}{10.9090}{16.3633}{For}
\wordat{98.457}{585.957}{zpl-Regular-lf-t1}{10.9090}{15.5852}{the}
\wordat{116.765}{585.957}{zpl-Regular-lf-t1}{10.9090}{51.5355}{individual}
\wordat{171.024}{585.957}{zpl-Regular-lf-t1}{10.9090}{41.6641}{problem}
\wordat{215.401}{585.957}{zpl-Regular-lf-t1}{10.9090}{9.7046}{in}
\wordat{227.831}{585.957}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{231.464}{585.957}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.3}
\wordat{250.555}{585.957}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{254.187}{585.957}{zpl-Regular-lf-t1}{10.9090}{2.7791}{,}
\wordat{259.690}{585.957}{zpl-Regular-lf-t1}{10.9090}{32.0152}{Nunes}
\wordat{294.417}{585.957}{zpl-Regular-lf-t1}{10.9090}{3.7018}{[}
\wordat{298.124}{585.957}{zpl-Regular-lf-t1}{10.9090}{10.9091}{24}
\wordat{309.033}{585.957}{zpl-Regular-lf-t1}{10.9090}{3.7018}{]}
\wordat{315.458}{585.957}{zpl-Regular-lf-t1}{10.9090}{29.8475}{raised}
\wordat{348.029}{585.957}{zpl-Regular-lf-t1}{10.9090}{15.5851}{the}
\wordat{366.327}{585.957}{zpl-Regular-lf-t1}{10.9090}{40.1190}{classical}
\wordat{409.169}{585.957}{zpl-Regular-lf-t1}{10.9090}{45.6994}{exponent}
\wordat{457.591}{585.957}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{463.046}{585.957}{pxsys}{10.9091}{157} 
\wordat{468.326}{585.957}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\wordat{476.502}{585.957}{zpl-Regular-lf-t1}{10.9090}{9.5823}{to}
\wordat{488.807}{585.957}{zpl-Regular-lf-t1}{10.9090}{10.9091}{25}
\glyphat{499.716}{585.957}{pxsys}{10.9091}{157} 
\wordat{504.996}{585.957}{zpl-Regular-lf-t1}{10.9090}{10.9091}{36}
\wordat{79.010}{571.865}{zpl-Regular-lf-t1}{10.9090}{19.0833}{(see}
\wordat{101.120}{571.865}{zpl-Regular-lf-t1}{10.9090}{19.5951}{also}
\wordat{123.742}{571.865}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{127.449}{571.865}{zpl-Regular-lf-t1}{10.9090}{10.9091}{21}
\wordat{138.358}{571.865}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
}
\layer{
\wordat{144.244}{571.865}{zpl-Regular-lf-t1}{10.9090}{35.5294}{Section}
\wordat{182.800}{571.865}{zpl-Regular-lf-t1}{10.9090}{15.7562}{1]).}
\wordat{203.397}{571.865}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{225.051}{571.865}{zpl-Regular-lf-t1}{10.9090}{27.1951}{mean}
\wordat{255.272}{571.865}{zpl-Regular-lf-t1}{10.9090}{41.0930}{estimate}
\wordat{299.392}{571.865}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{312.199}{571.865}{zpl-Regular-lf-t1}{10.9090}{19.5284}{Liu,}
\wordat{334.832}{571.865}{zpl-Regular-lf-t1}{10.9090}{55.7365}{Shparlinski}
\wordat{393.596}{571.865}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{415.461}{571.865}{zpl-Regular-lf-t1}{10.9090}{32.1245}{Zhang}
\wordat{450.612}{571.865}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{454.316}{571.865}{zpl-Regular-lf-t1}{10.9090}{10.9091}{19}
\wordat{465.225}{571.865}{zpl-Regular-lf-t1}{10.9090}{3.7054}{]}
\wordat{471.957}{571.865}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\wordat{500.309}{571.865}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{79.370}{557.774}{zpl-Regular-lf-t1}{10.9090}{53.7781}{asymptotic}
\wordat{136.497}{557.774}{zpl-Regular-lf-t1}{10.9090}{14.0204}{for}
\wordat{153.856}{557.774}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{169.245}{557.774}{zpl-Regular-lf-t1}{10.9090}{40.3030}{reduced}
\wordat{212.897}{557.774}{zpl-Regular-lf-t1}{10.9090}{33.2261}{classes}
\wordat{249.473}{557.774}{zpl-Regular-lf-t1}{10.9090}{14.0204}{for}
\wordat{266.842}{557.774}{zpl-Regular-lf-t1}{10.9090}{32.8811}{almost}
\wordat{303.073}{557.774}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\glyphat{318.896}{557.774}{NewPXMI}{10.9091}{64} 
\glyphat{328.387}{557.774}{pxsys}{10.9091}{20} 
\glyphat{340.452}{557.774}{NewPXMI}{10.9091}{45} 
\wordat{349.113}{561.734}{zpl-Regular-lf-t1}{7.9700}{3.9850}{3}
\glyphat{353.098}{561.734}{pxsys}{7.9701}{157} 
\wordat{356.956}{561.734}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{360.941}{561.734}{pxsys}{7.9701}{0} 
\glyphat{366.512}{561.734}{NewPXMI_gnu}{7.9701}{17} 
\wordat{371.027}{557.774}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{379.606}{557.774}{zpl-Regular-lf-t1}{10.9090}{46.8347}{Mangerel}
\wordat{429.790}{557.774}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{433.494}{557.774}{zpl-Regular-lf-t1}{10.9090}{10.9091}{21}
\wordat{444.403}{557.774}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{450.690}{557.774}{zpl-Regular-lf-t1}{10.9090}{44.2531}{Theorem}
\wordat{498.292}{557.774}{zpl-Regular-lf-t1}{10.9090}{17.6145}{1.1]}
\wordat{79.370}{543.683}{zpl-Regular-lf-t1}{10.9090}{43.2629}{obtained}
\wordat{125.578}{543.683}{zpl-Regular-lf-t1}{10.9090}{16.3636}{196}
\glyphat{141.942}{543.683}{pxsys}{10.9091}{157} 
\wordat{147.222}{543.683}{zpl-Regular-lf-t1}{10.9090}{16.3636}{261}
\wordat{166.531}{543.683}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{183.489}{543.683}{zpl-Regular-lf-t1}{10.9090}{51.7085}{squarefree}
\wordat{238.146}{543.683}{zpl-Regular-lf-t1}{10.9090}{35.8855}{moduli}
\wordat{276.969}{543.683}{zpl-Regular-lf-t1}{10.9090}{29.7098}{under}
\wordat{309.628}{543.683}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{318.140}{543.683}{zpl-Regular-lf-t1}{10.9090}{58.0399}{smoothness}
\wordat{379.118}{543.683}{zpl-Regular-lf-t1}{10.9090}{55.9368}{hypothesis.}
\wordat{439.650}{543.683}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{459.413}{543.683}{NewPXMI}{10.9091}{64} 
\glyphat{468.348}{543.683}{pxmiaX}{10.9091}{61} 
\glyphat{479.300}{543.683}{NewPXMI}{10.9091}{63} 
\glyphat{485.700}{547.643}{NewPXMI}{7.9701}{58} 
\wordat{493.120}{543.683}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{79.697}{529.592}{NewPXMI}{10.9091}{63} 
\glyphat{88.959}{529.592}{NewPXMI_gnu}{10.9091}{55} 
\wordat{99.541}{529.592}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\wordat{107.723}{529.592}{zpl-Regular-lf-t1}{10.9090}{18.8200}{and}
\wordat{129.278}{529.592}{zpl-Regular-lf-t1}{10.9090}{24.3004}{fixed}
\glyphat{156.858}{529.592}{NewPXMI}{10.9091}{58} 
\glyphat{165.334}{529.592}{pxsys}{10.9091}{21} 
\wordat{176.331}{529.592}{zpl-Regular-lf-t1}{10.9090}{5.4545}{5}
\wordat{181.781}{529.592}{zpl-Regular-lf-t1}{10.9090}{2.7791}{,}
\wordat{187.295}{529.592}{zpl-Regular-lf-t1}{10.9090}{32.6043}{Zhong}
\wordat{222.634}{529.592}{zpl-Regular-lf-t1}{10.9090}{18.8200}{and}
\wordat{244.177}{529.592}{zpl-Regular-lf-t1}{10.9090}{32.0930}{Zhang}
\wordat{279.005}{529.592}{zpl-Regular-lf-t1}{10.9090}{3.7018}{[}
\wordat{282.707}{529.592}{zpl-Regular-lf-t1}{10.9090}{10.9091}{36}
\wordat{293.616}{529.592}{zpl-Regular-lf-t1}{10.9090}{2.7791}{,}
\wordat{299.130}{529.592}{zpl-Regular-lf-t1}{10.9090}{44.2098}{Theorem}
\wordat{346.074}{529.592}{zpl-Regular-lf-t1}{10.9090}{17.5972}{1.1]}
\wordat{366.395}{529.592}{zpl-Regular-lf-t1}{10.9090}{43.2205}{obtained}
\wordat{412.350}{529.592}{zpl-Regular-lf-t1}{10.9090}{50.4128}{exponents}
\wordat{465.497}{529.592}{zpl-Regular-lf-t1}{10.9090}{38.0958}{tending}
\wordat{506.317}{529.592}{zpl-Regular-lf-t1}{10.9090}{9.5934}{to}
\wordat{79.097}{515.501}{zpl-Regular-lf-t1}{10.9090}{10.9091}{13}
\glyphat{90.006}{515.501}{pxsys}{10.9091}{157} 
\wordat{95.286}{515.501}{zpl-Regular-lf-t1}{10.9090}{10.9091}{16}
\wordat{108.922}{515.501}{zpl-Regular-lf-t1}{10.9090}{10.0800}{as}
\glyphat{122.275}{515.501}{NewPXMI}{10.9091}{58} 
\wordat{130.446}{515.501}{zpl-Regular-lf-t1}{10.9090}{46.5600}{increases.}
\wordat{92.387}{501.410}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{111.726}{501.410}{zpl-Regular-lf-t1}{10.9090}{43.1293}{ordinary}
\wordat{157.815}{501.410}{zpl-Regular-lf-t1}{10.9090}{25.2923}{short}
\wordat{186.068}{501.410}{zpl-Regular-lf-t1}{10.9090}{45.5440}{intervals,}
\wordat{234.627}{501.410}{zpl-Regular-lf-t1}{10.9090}{36.4752}{Pandey}
\wordat{274.062}{501.410}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{277.766}{501.410}{zpl-Regular-lf-t1}{10.9090}{10.9091}{30}
\wordat{288.675}{501.410}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{294.415}{501.410}{zpl-Regular-lf-t1}{10.9090}{10.9091}{31}
\wordat{305.324}{501.410}{zpl-Regular-lf-t1}{10.9090}{3.7054}{]}
\wordat{311.989}{501.410}{zpl-Regular-lf-t1}{10.9090}{28.0296}{broke}
\wordat{342.979}{501.410}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{361.528}{501.410}{zpl-Regular-lf-t1}{10.9090}{45.7442}{exponent}
\wordat{410.233}{501.410}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{415.688}{501.410}{pxsys}{10.9091}{157} 
\wordat{420.968}{501.410}{zpl-Regular-lf-t1}{10.9090}{5.4546}{5}
\wordat{429.379}{501.410}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{451.177}{501.410}{zpl-Regular-lf-t1}{10.9090}{65.1502}{subsequently}
}
\layer{
\wordat{79.370}{487.319}{zpl-Regular-lf-t1}{10.9090}{22.3881}{gave}
\wordat{104.974}{487.319}{zpl-Regular-lf-t1}{10.9090}{12.0397}{an}
\wordat{120.241}{487.319}{zpl-Regular-lf-t1}{10.9090}{36.0413}{explicit}
\wordat{159.509}{487.319}{zpl-Regular-lf-t1}{10.9090}{53.6780}{formalized}
\wordat{216.402}{487.319}{zpl-Regular-lf-t1}{10.9090}{41.0930}{estimate}
\wordat{260.722}{487.319}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{273.140}{487.319}{zpl-Regular-lf-t1}{10.9090}{31.4902}{length}
\glyphat{308.075}{487.319}{NewPXMI}{10.9091}{45} 
\wordat{316.737}{491.279}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{320.722}{491.279}{pxsys}{7.9701}{157} 
\wordat{324.580}{491.279}{zpl-Regular-lf-t1}{7.9700}{3.9850}{5}
\glyphat{328.565}{491.279}{pxsys}{7.9701}{0} 
\wordat{333.897}{491.279}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{337.882}{491.279}{pxsys}{7.9701}{157} 
\wordat{341.739}{491.279}{zpl-Regular-lf-t1}{7.9700}{19.9252}{90935}
\glyphat{361.664}{491.279}{pxsys}{7.9701}{184} 
\glyphat{367.236}{491.279}{NewPXMI_gnu}{7.9701}{17} 
\wordat{374.973}{487.319}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{387.914}{487.319}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{406.730}{487.319}{zpl-Regular-lf-t1}{10.9090}{29.4984}{stated}
\wordat{439.456}{487.319}{zpl-Regular-lf-t1}{10.9090}{27.5623}{range}
\wordat{470.245}{487.319}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{483.575}{487.319}{NewPXMI_gnu}{10.9091}{17} 
\wordat{489.073}{487.319}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{497.274}{487.319}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{79.370}{473.228}{zpl-Regular-lf-t1}{10.9090}{35.9828}{density}
\wordat{118.072}{473.228}{zpl-Regular-lf-t1}{10.9090}{9.6754}{of}
\wordat{130.466}{473.228}{zpl-Regular-lf-t1}{10.9090}{21.7394}{long}
\wordat{154.924}{473.228}{zpl-Regular-lf-t1}{10.9090}{22.1687}{runs}
\wordat{179.811}{473.228}{zpl-Regular-lf-t1}{10.9090}{22.5429}{with}
\wordat{205.073}{473.228}{zpl-Regular-lf-t1}{10.9090}{12.4162}{no}
\wordat{220.208}{473.228}{zpl-Regular-lf-t1}{10.9090}{51.1508}{squarefree}
\wordat{274.078}{473.228}{zpl-Regular-lf-t1}{10.9090}{23.0382}{term}
\wordat{299.835}{473.228}{zpl-Regular-lf-t1}{10.9090}{7.8702}{is}
\wordat{310.424}{473.228}{zpl-Regular-lf-t1}{10.9090}{5.5036}{a}
\wordat{318.646}{473.228}{zpl-Regular-lf-t1}{10.9090}{36.1039}{distinct}
\wordat{357.469}{473.228}{zpl-Regular-lf-t1}{10.9090}{44.5355}{question,}
\wordat{404.734}{473.228}{zpl-Regular-lf-t1}{10.9090}{36.6543}{studied}
\wordat{444.107}{473.228}{zpl-Regular-lf-t1}{10.9090}{13.8582}{for}
\wordat{460.684}{473.228}{zpl-Regular-lf-t1}{10.9090}{41.0461}{example}
\wordat{504.449}{473.228}{zpl-Regular-lf-t1}{10.9090}{11.8769}{by}
\wordat{79.185}{459.137}{zpl-Regular-lf-t1}{10.9090}{24.6764}{Jiang}
\wordat{106.589}{459.137}{zpl-Regular-lf-t1}{10.9090}{3.6327}{[}
\wordat{110.221}{459.137}{zpl-Regular-lf-t1}{10.9090}{10.9091}{15}
\wordat{121.130}{459.137}{zpl-Regular-lf-t1}{10.9090}{6.3600}{].}
\wordat{92.387}{445.046}{zpl-Regular-lf-t1}{10.9090}{15.9297}{For}
\wordat{111.033}{445.046}{zpl-Regular-lf-t1}{10.9090}{33.1906}{several}
\wordat{146.951}{445.046}{zpl-Regular-lf-t1}{10.9090}{27.8662}{forms}
\wordat{177.544}{445.046}{zpl-Regular-lf-t1}{10.9090}{15.1722}{the}
\wordat{195.432}{445.046}{zpl-Regular-lf-t1}{10.9090}{22.4228}{local}
\wordat{220.572}{445.046}{zpl-Regular-lf-t1}{10.9090}{38.1578}{product}
\wordat{261.446}{445.046}{zpl-Regular-lf-t1}{10.9090}{21.6978}{goes}
\wordat{285.860}{445.046}{zpl-Regular-lf-t1}{10.9090}{22.2172}{back}
\wordat{310.793}{445.046}{zpl-Regular-lf-t1}{10.9090}{9.3284}{to}
\wordat{322.838}{445.046}{zpl-Regular-lf-t1}{10.9090}{15.1830}{the}
\wordat{340.737}{445.046}{zpl-Regular-lf-t1}{10.9090}{34.8896}{pattern}
\wordat{378.343}{445.046}{zpl-Regular-lf-t1}{10.9090}{45.1486}{problems}
\wordat{426.208}{445.046}{zpl-Regular-lf-t1}{10.9090}{9.5124}{of}
\wordat{438.437}{445.046}{zpl-Regular-lf-t1}{10.9090}{34.2836}{Mirsky}
\wordat{475.436}{445.046}{zpl-Regular-lf-t1}{10.9090}{3.6037}{[}
\wordat{479.043}{445.046}{zpl-Regular-lf-t1}{10.9090}{10.9091}{22}
\wordat{489.952}{445.046}{zpl-Regular-lf-t1}{10.9090}{6.3091}{].}
\wordat{500.200}{445.046}{zpl-Regular-lf-t1}{10.9090}{15.9189}{For}
\wordat{79.370}{430.955}{zpl-Regular-lf-t1}{10.9090}{23.3597}{fixed}
\wordat{105.263}{430.955}{zpl-Regular-lf-t1}{10.9090}{38.8080}{nonzero}
\glyphat{147.261}{430.955}{NewPXMI}{10.9091}{17} 
\wordat{153.261}{430.955}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{158.500}{430.955}{zpl-Regular-lf-t1}{10.9090}{27.5612}{Reuss}
\wordat{188.594}{430.955}{zpl-Regular-lf-t1}{10.9090}{3.5601}{[}
\wordat{192.153}{430.955}{zpl-Regular-lf-t1}{10.9090}{10.9091}{32}
\wordat{203.062}{430.955}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{208.301}{430.955}{zpl-Regular-lf-t1}{10.9090}{42.5178}{Theorem}
\wordat{253.352}{430.955}{zpl-Regular-lf-t1}{10.9090}{8.9056}{2]}
\wordat{264.791}{430.955}{zpl-Regular-lf-t1}{10.9090}{41.5663}{obtained}
\wordat{308.891}{430.955}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{326.414}{430.955}{zpl-Regular-lf-t1}{10.9090}{23.6269}{error}
\wordat{352.574}{430.955}{zpl-Regular-lf-t1}{10.9090}{43.9503}{exponent}
\glyphat{399.054}{430.955}{pxsys}{10.9091}{185} 
\wordat{402.829}{430.955}{zpl-Regular-lf-t1}{10.9090}{10.9091}{26}
\glyphat{415.723}{430.955}{pxsys}{10.9091}{184} 
\glyphat{425.015}{440.472}{pxsys}{10.9091}{112} 
\wordat{433.087}{430.955}{zpl-Regular-lf-t1}{10.9090}{16.3637}{433}
\glyphat{449.451}{430.955}{pxsys}{10.9091}{186} 
\glyphat{453.225}{430.955}{pxsys}{10.9091}{157} 
\wordat{458.505}{430.955}{zpl-Regular-lf-t1}{10.9090}{10.9091}{81}
\glyphat{471.400}{430.955}{pxsys}{10.9091}{184} 
\glyphat{481.022}{430.955}{NewPXMI_gnu}{10.9091}{17} 
\wordat{489.049}{430.955}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{500.916}{430.955}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{79.370}{416.864}{zpl-Regular-lf-t1}{10.9090}{50.0356}{squarefree}
\wordat{132.130}{416.864}{zpl-Regular-lf-t1}{10.9090}{19.2411}{pair}
\wordat{154.106}{416.864}{zpl-Regular-lf-t1}{10.9090}{43.0476}{problem.}
\wordat{201.094}{416.864}{zpl-Regular-lf-t1}{10.9090}{40.4742}{Formula}
\wordat{244.298}{416.864}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{247.931}{416.864}{zpl-Regular-lf-t1}{10.9090}{24.5455}{11.11}
\wordat{272.476}{416.864}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{278.838}{416.864}{zpl-Regular-lf-t1}{10.9090}{30.6329}{allows}
\wordat{312.206}{416.864}{zpl-Regular-lf-t1}{10.9090}{5.3836}{a}
\wordat{320.314}{416.864}{zpl-Regular-lf-t1}{10.9090}{36.5872}{moving}
\wordat{359.636}{416.864}{zpl-Regular-lf-t1}{10.9090}{23.8603}{shift.}
}
\layer{
\wordat{387.437}{416.864}{zpl-Regular-lf-t1}{10.9090}{31.3113}{Cheng}
\wordat{421.472}{416.864}{zpl-Regular-lf-t1}{10.9090}{3.5855}{[}
\wordat{425.062}{416.864}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{430.516}{416.864}{zpl-Regular-lf-t1}{10.9090}{2.6918}{,}
\wordat{435.943}{416.864}{zpl-Regular-lf-t1}{10.9090}{42.8215}{Theorem}
\wordat{481.488}{416.864}{zpl-Regular-lf-t1}{10.9090}{13.4591}{1.1}
\wordat{497.672}{416.864}{zpl-Regular-lf-t1}{10.9090}{18.2290}{and}
\wordat{79.370}{402.773}{zpl-Regular-lf-t1}{10.9090}{35.5294}{Section}
\wordat{117.659}{402.773}{zpl-Regular-lf-t1}{10.9090}{9.2690}{3]}
\wordat{129.688}{402.773}{zpl-Regular-lf-t1}{10.9090}{27.2618}{treats}
\wordat{159.709}{402.773}{zpl-Regular-lf-t1}{10.9090}{46.2116}{segments}
\wordat{208.680}{402.773}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{221.221}{402.773}{zpl-Regular-lf-t1}{10.9090}{31.5013}{length}
\wordat{255.482}{402.773}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{267.432}{402.773}{zpl-Regular-lf-t1}{10.9090}{22.3213}{least}
\glyphat{292.727}{402.773}{NewPXMI}{10.9091}{45} 
\glyphat{301.309}{406.733}{NewPXMI_gnu}{7.9701}{19} 
\wordat{308.968}{402.773}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{325.737}{402.773}{zpl-Regular-lf-t1}{10.9090}{24.3353}{fixed}
\glyphat{352.722}{402.773}{NewPXMI_gnu}{10.9091}{19} 
\glyphat{362.049}{402.773}{NewPXMI_gnu}{10.9091}{55} 
\wordat{372.664}{402.773}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{380.879}{402.773}{zpl-Regular-lf-t1}{10.9090}{29.7098}{under}
\wordat{413.348}{402.773}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{431.708}{402.773}{zpl-Regular-lf-t1}{10.9090}{55.2469}{hypotheses}
\wordat{489.715}{402.773}{zpl-Regular-lf-t1}{10.9090}{28.0963}{there.}
\wordat{79.032}{388.682}{zpl-Regular-lf-t1}{10.9090}{18.1157}{The}
\wordat{99.886}{388.682}{zpl-Regular-lf-t1}{10.9090}{57.8643}{dependence}
\wordat{160.488}{388.682}{zpl-Regular-lf-t1}{10.9090}{12.2070}{on}
\wordat{175.432}{388.682}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{190.628}{388.682}{pxsys}{10.9091}{185} 
\wordat{194.403}{388.682}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{200.076}{388.682}{NewPXMI}{10.9091}{45} 
\glyphat{208.738}{388.682}{pxsys}{10.9091}{186} 
\wordat{215.250}{388.682}{zpl-Regular-lf-t1}{10.9090}{20.9402}{here}
\wordat{238.928}{388.682}{zpl-Regular-lf-t1}{10.9090}{36.8916}{permits}
\wordat{278.558}{388.682}{zpl-Regular-lf-t1}{10.9090}{27.1844}{much}
\wordat{308.480}{388.682}{zpl-Regular-lf-t1}{10.9090}{34.0563}{shorter}
\wordat{345.274}{388.682}{zpl-Regular-lf-t1}{10.9090}{47.6485}{segments.}
\wordat{396.894}{388.682}{zpl-Regular-lf-t1}{10.9090}{15.9297}{For}
\wordat{415.562}{388.682}{zpl-Regular-lf-t1}{10.9090}{15.1722}{the}
\wordat{433.472}{388.682}{zpl-Regular-lf-t1}{10.9090}{23.9163}{error}
\wordat{460.126}{388.682}{zpl-Regular-lf-t1}{10.9090}{9.4474}{in}
\wordat{472.308}{388.682}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{475.941}{388.682}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.3}
\wordat{495.032}{388.682}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{498.664}{388.682}{zpl-Regular-lf-t1}{10.9090}{2.7054}{,}
\wordat{504.107}{388.682}{zpl-Regular-lf-t1}{10.9090}{11.7958}{Le}
\wordat{79.370}{374.591}{zpl-Regular-lf-t1}{10.9090}{35.7908}{Boudec}
\wordat{117.899}{374.591}{zpl-Regular-lf-t1}{10.9090}{3.6182}{[}
\wordat{121.515}{374.591}{zpl-Regular-lf-t1}{10.9090}{10.9091}{18}
\wordat{132.424}{374.591}{zpl-Regular-lf-t1}{10.9090}{2.7164}{,}
\wordat{137.878}{374.591}{zpl-Regular-lf-t1}{10.9090}{52.1216}{Conjecture}
\wordat{192.738}{374.591}{zpl-Regular-lf-t1}{10.9090}{9.0509}{1]}
\wordat{204.516}{374.591}{zpl-Regular-lf-t1}{10.9090}{38.8006}{predicts}
\glyphat{246.276}{374.591}{NewPXMI}{10.9091}{36} 
\glyphat{255.330}{372.954}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{259.845}{374.591}{pxsys}{10.9091}{185} 
\glyphat{263.620}{374.591}{pxsys}{10.9091}{185} 
\glyphat{267.612}{374.591}{NewPXMI}{10.9091}{45} 
\glyphat{276.274}{374.591}{pxsys}{10.9091}{157} 
\glyphat{281.990}{374.591}{NewPXMI}{10.9091}{64} 
\glyphat{287.587}{374.591}{pxsys}{10.9091}{186} 
\wordat{291.361}{378.551}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{295.346}{378.551}{pxsys}{7.9701}{157} 
\wordat{299.204}{378.551}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{303.905}{374.591}{NewPXMI}{10.9091}{45} 
\glyphat{312.806}{378.551}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{317.321}{374.591}{pxsys}{10.9091}{186} 
\wordat{321.095}{374.591}{zpl-Regular-lf-t1}{10.9090}{2.7164}{,}
\wordat{326.549}{374.591}{zpl-Regular-lf-t1}{10.9090}{29.6953}{which}
\wordat{358.983}{374.591}{zpl-Regular-lf-t1}{10.9090}{30.9123}{would}
\wordat{392.622}{374.591}{zpl-Regular-lf-t1}{10.9090}{39.9306}{improve}
\wordat{435.291}{374.591}{zpl-Regular-lf-t1}{10.9090}{16.7763}{our}
\wordat{454.805}{374.591}{zpl-Regular-lf-t1}{10.9090}{31.4555}{bound}
\wordat{488.988}{374.591}{zpl-Regular-lf-t1}{10.9090}{26.9137}{when}
\glyphat{79.588}{360.499}{NewPXMI}{10.9091}{45} 
\glyphat{88.250}{360.499}{pxsys}{10.9091}{157} 
\glyphat{93.966}{360.499}{NewPXMI}{10.9091}{64} 
\wordat{102.290}{360.499}{zpl-Regular-lf-t1}{10.9090}{16.4291}{has}
\wordat{121.446}{360.499}{zpl-Regular-lf-t1}{10.9090}{55.2219}{polynomial}
\wordat{179.395}{360.499}{zpl-Regular-lf-t1}{10.9090}{21.2073}{size.}
\wordat{204.541}{360.499}{zpl-Regular-lf-t1}{10.9090}{15.4255}{We}
\wordat{222.694}{360.499}{zpl-Regular-lf-t1}{10.9090}{16.4291}{use}
\wordat{241.850}{360.499}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{259.872}{360.499}{zpl-Regular-lf-t1}{10.9090}{34.0691}{divisor}
\wordat{296.668}{360.499}{zpl-Regular-lf-t1}{10.9090}{40.1891}{notation}
\wordat{339.585}{360.499}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{351.901}{360.499}{zpl-Regular-lf-t1}{10.9090}{36.6109}{Lemma}
\wordat{391.239}{360.499}{zpl-Regular-lf-t1}{10.9090}{13.6364}{5.2}
\wordat{404.875}{360.499}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{336.066}{zpl-Bold-lf-t1}{10.9090}{21.8182}{11.3.}
\wordat{106.643}{336.066}{zpl-Bold-lf-t1}{10.9090}{8.4873}{A}
\wordat{117.857}{336.066}{zpl-Bold-lf-t1}{10.9090}{34.5382}{second}
\wordat{155.123}{336.066}{zpl-Bold-lf-t1}{10.9090}{16.9637}{use}
\wordat{174.814}{336.066}{zpl-Bold-lf-t1}{10.9090}{10.3091}{of}
\wordat{187.850}{336.066}{zpl-Bold-lf-t1}{10.9090}{15.9709}{the}
\wordat{206.548}{336.066}{zpl-Bold-lf-t1}{10.9090}{30.7309}{excess}
\wordat{240.007}{336.066}{zpl-Bold-lf-t1}{10.9090}{41.8037}{estimate}
\wordat{79.370}{315.980}{zpl-Italic-lf-t1}{10.9090}{23.4109}{Proof}
}
\layer{
\wordat{105.508}{315.980}{zpl-Italic-lf-t1}{10.9090}{7.8764}{of}
\wordat{116.112}{315.980}{zpl-Italic-lf-t1}{10.9090}{37.9091}{Theorem}
\wordat{156.748}{315.980}{zpl-Italic-lf-t1}{10.9090}{19.0909}{11.1}
\wordat{175.839}{315.980}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{184.021}{315.980}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{203.655}{315.980}{NewPXMI}{10.9091}{29} 
\glyphat{216.266}{315.980}{pxmiaX}{10.9091}{61} 
\wordat{227.022}{315.980}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{235.508}{315.980}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{254.135}{315.980}{zpl-Regular-lf-t1}{10.9090}{28.0185}{result}
\wordat{285.191}{315.980}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{296.174}{315.980}{zpl-Regular-lf-t1}{10.9090}{55.5585}{immediate.}
\wordat{356.584}{315.980}{zpl-Regular-lf-t1}{10.9090}{22.9221}{Take}
\glyphat{382.752}{315.980}{NewPXMI}{10.9091}{29} 
\glyphat{395.363}{315.980}{pxsys}{10.9091}{21} 
\wordat{406.774}{315.980}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{415.259}{315.980}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{437.124}{315.980}{zpl-Regular-lf-t1}{10.9090}{17.0247}{put}
\glyphat{456.967}{315.980}{NewPXMI}{10.9091}{46} 
\glyphat{468.214}{315.980}{pxmiaX}{10.9091}{61} 
\glyphat{478.971}{325.581}{pxsys}{10.9091}{112} 
\glyphat{487.261}{315.980}{NewPXMI}{10.9091}{29} 
\wordat{496.425}{315.980}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{504.058}{315.980}{zpl-Regular-lf-t1}{10.9090}{11.8506}{At}
\wordat{79.370}{301.888}{zpl-Regular-lf-t1}{10.9090}{27.0437}{index}
\glyphat{109.250}{301.888}{NewPXMI}{10.9091}{67} 
\wordat{116.265}{301.888}{zpl-Regular-lf-t1}{10.9090}{13.4073}{set}
\glyphat{132.508}{301.888}{NewPXMI}{10.9091}{40} 
\glyphat{138.762}{300.252}{NewPXMI}{7.9701}{67} 
\glyphat{145.423}{301.888}{pxmiaX}{10.9091}{61} 
\glyphat{155.754}{301.888}{pxsys}{10.9091}{102} 
\glyphat{161.339}{301.888}{NewPXMI}{10.9091}{63} 
\wordat{170.372}{301.888}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{176.448}{301.888}{NewPXMI}{10.9091}{63} 
\wordat{182.452}{305.848}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{189.965}{301.888}{pxsys}{10.9091}{106} 
\glyphat{196.598}{301.888}{NewPXMI}{10.9091}{48} 
\glyphat{204.409}{301.888}{pxsys}{10.9091}{184} 
\glyphat{214.565}{301.888}{NewPXMI}{10.9091}{64} 
\glyphat{220.270}{301.888}{NewPXMI}{10.9091}{67} 
\glyphat{224.558}{301.888}{pxsys}{10.9091}{103} 
\wordat{229.816}{301.888}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{236.481}{301.888}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{257.471}{301.888}{zpl-Regular-lf-t1}{10.9090}{43.3746}{indicator}
\wordat{303.572}{301.888}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{315.998}{301.888}{NewPXMI}{10.9091}{40} 
\glyphat{322.254}{300.252}{NewPXMI}{7.9701}{67} 
\glyphat{328.915}{301.888}{pxmiaX}{10.9091}{61} 
\glyphat{339.246}{301.888}{pxsys}{10.9091}{156} 
\wordat{349.970}{301.888}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\glyphat{360.497}{301.888}{NewPXMI_gnu}{10.9091}{24} 
\wordat{367.160}{305.848}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{371.643}{301.888}{pxsys}{10.9091}{185} 
\glyphat{375.854}{301.888}{NewPXMI}{10.9091}{48} 
\glyphat{383.665}{301.888}{pxsys}{10.9091}{184} 
\glyphat{393.821}{301.888}{NewPXMI}{10.9091}{64} 
\glyphat{399.527}{301.888}{NewPXMI}{10.9091}{67} 
\glyphat{403.814}{301.888}{pxsys}{10.9091}{186} 
\wordat{407.588}{301.888}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{413.043}{301.888}{zpl-Regular-lf-t1}{10.9090}{27.0219}{while}
\glyphat{248.911}{278.812}{NewPXMI}{10.9091}{22} 
\glyphat{256.737}{277.175}{NewPXMI}{7.9701}{46} 
\glyphat{262.934}{278.812}{pxsys}{10.9091}{185} 
\glyphat{266.818}{278.812}{NewPXMI}{10.9091}{40} 
\glyphat{273.072}{277.175}{NewPXMI}{7.9701}{67} 
\glyphat{276.702}{278.812}{pxsys}{10.9091}{186} 
\glyphat{283.509}{278.812}{pxmiaX}{10.9091}{61} 
\glyphat{299.996}{290.572}{txexs}{11.4873}{213} 
\glyphat{299.927}{265.289}{NewPXMI}{7.9701}{51} 
\glyphat{304.151}{265.289}{pxsys}{7.9701}{20} 
\glyphat{309.802}{265.289}{NewPXMI}{7.9701}{46} 
\glyphat{294.074}{256.317}{NewPXMI}{7.9701}{51} 
\wordat{298.298}{259.210}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{301.835}{256.317}{pxsys}{7.9701}{106} 
\glyphat{304.465}{256.317}{NewPXMI}{7.9701}{48} 
\glyphat{308.402}{256.317}{pxsys}{7.9701}{184} 
\glyphat{314.053}{256.317}{NewPXMI}{7.9701}{64} 
\glyphat{318.222}{256.317}{NewPXMI}{7.9701}{67} 
\glyphat{323.172}{278.812}{NewPXMI_gnu}{10.9091}{24} 
\glyphat{329.837}{278.812}{pxsys}{10.9091}{185} 
\glyphat{333.939}{278.812}{NewPXMI}{10.9091}{51} 
\glyphat{339.721}{278.812}{pxsys}{10.9091}{186} 
\glyphat{343.670}{278.812}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{236.399}{zpl-Regular-lf-t1}{10.9090}{12.8328}{By}
\wordat{94.919}{236.399}{zpl-Regular-lf-t1}{10.9090}{63.0312}{admissibility}
\wordat{156.806}{236.399}{zpl-Regular-lf-t1}{10.9090}{2.7491}{,}
\wordat{162.272}{236.399}{zpl-Regular-lf-t1}{10.9090}{5.4982}{a}
\wordat{170.486}{236.399}{zpl-Regular-lf-t1}{10.9090}{34.3417}{divisor}
\glyphat{207.867}{236.399}{NewPXMI}{10.9091}{51} 
\wordat{216.364}{236.399}{zpl-Regular-lf-t1}{10.9090}{22.5206}{with}
\glyphat{241.599}{236.399}{pxsys}{10.9091}{185} 
\glyphat{245.701}{236.399}{NewPXMI}{10.9091}{51} 
\glyphat{251.810}{236.399}{NewPXMI}{10.9091}{150} 
\glyphat{257.014}{236.399}{NewPXMI}{10.9091}{64} 
\glyphat{262.610}{236.399}{pxsys}{10.9091}{186} 
\glyphat{269.635}{236.399}{NewPXMI_gnu}{10.9091}{55} 
\wordat{280.206}{236.399}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{288.378}{236.399}{zpl-Regular-lf-t1}{10.9090}{25.0168}{gives}
\wordat{316.111}{236.399}{zpl-Regular-lf-t1}{10.9090}{12.4039}{no}
\wordat{331.231}{236.399}{zpl-Regular-lf-t1}{10.9090}{63.0642}{contribution.}
}
\layer{
\wordat{398.232}{236.399}{zpl-Regular-lf-t1}{10.9090}{16.1867}{For}
\glyphat{417.134}{236.399}{pxsys}{10.9091}{185} 
\glyphat{421.236}{236.399}{NewPXMI}{10.9091}{51} 
\glyphat{427.345}{236.399}{NewPXMI}{10.9091}{150} 
\glyphat{432.549}{236.399}{NewPXMI}{10.9091}{64} 
\glyphat{438.145}{236.399}{pxsys}{10.9091}{186} 
\glyphat{444.941}{236.399}{pxmiaX}{10.9091}{61} 
\wordat{455.272}{236.399}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{463.444}{236.399}{zpl-Regular-lf-t1}{10.9090}{15.4169}{the}
\wordat{481.577}{236.399}{zpl-Regular-lf-t1}{10.9090}{34.3307}{indices}
\wordat{79.370}{222.308}{zpl-Regular-lf-t1}{10.9090}{23.9459}{form}
\wordat{106.521}{222.308}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{127.596}{222.308}{zpl-Regular-lf-t1}{10.9090}{23.1781}{class}
\wordat{153.978}{222.308}{zpl-Regular-lf-t1}{10.9090}{38.7229}{modulo}
\glyphat{196.231}{222.308}{NewPXMI}{10.9091}{51} 
\wordat{202.013}{226.268}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{209.698}{222.308}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{231.741}{222.308}{zpl-Regular-lf-t1}{10.9090}{23.2226}{their}
\wordat{258.168}{222.308}{zpl-Regular-lf-t1}{10.9090}{38.8898}{number}
\wordat{300.263}{222.308}{zpl-Regular-lf-t1}{10.9090}{31.2454}{differs}
\wordat{334.713}{222.308}{zpl-Regular-lf-t1}{10.9090}{24.0015}{from}
\glyphat{362.130}{222.308}{NewPXMI}{10.9091}{29} 
\glyphat{371.294}{222.308}{pxsys}{10.9091}{157} 
\glyphat{376.901}{222.308}{NewPXMI}{10.9091}{51} 
\wordat{382.683}{226.268}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{390.367}{222.308}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{405.578}{222.308}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{417.974}{222.308}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\wordat{445.258}{222.308}{zpl-Regular-lf-t1}{10.9090}{20.6634}{one.}
\wordat{471.285}{222.308}{zpl-Regular-lf-t1}{10.9090}{25.8264}{Since}
\wordat{500.305}{222.308}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{79.370}{208.217}{zpl-Regular-lf-t1}{10.9090}{25.9527}{Euler}
\wordat{108.050}{208.217}{zpl-Regular-lf-t1}{10.9090}{38.4655}{product}
\wordat{149.243}{208.217}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\glyphat{166.032}{208.217}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{171.792}{208.217}{pxsys}{10.9091}{185} 
\glyphat{176.003}{208.217}{NewPXMI}{10.9091}{64} 
\glyphat{181.599}{208.217}{pxsys}{10.9091}{186} 
\wordat{188.101}{208.217}{zpl-Regular-lf-t1}{10.9090}{40.5055}{expands}
\wordat{231.334}{208.217}{zpl-Regular-lf-t1}{10.9090}{49.5710}{absolutely}
\wordat{279.759}{208.217}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{190.467}{196.884}{txexs}{11.4873}{12} 
\glyphat{190.467}{189.990}{txexs}{11.4873}{12} 
\glyphat{190.467}{183.095}{txexs}{11.4873}{12} 
\glyphat{190.467}{176.201}{txexs}{11.4873}{12} 
\glyphat{190.467}{169.306}{txexs}{11.4873}{12} 
\glyphat{198.298}{188.451}{txexs}{11.4873}{213} 
\wordat{193.128}{163.340}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{197.113}{163.340}{pxsys}{7.9701}{20} 
\glyphat{203.003}{163.340}{NewPXMI}{7.9701}{67} 
\glyphat{206.303}{163.340}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{211.969}{163.340}{NewPXMI}{7.9701}{29} 
\glyphat{220.701}{176.691}{NewPXMI}{10.9091}{22} 
\glyphat{228.527}{175.055}{NewPXMI}{7.9701}{46} 
\glyphat{234.724}{176.691}{pxsys}{10.9091}{185} 
\glyphat{238.608}{176.691}{NewPXMI}{10.9091}{40} 
\glyphat{244.862}{175.055}{NewPXMI}{7.9701}{67} 
\glyphat{248.492}{176.691}{pxsys}{10.9091}{186} 
\glyphat{254.688}{176.691}{pxsys}{10.9091}{0} 
\glyphat{264.627}{176.691}{NewPXMI}{10.9091}{29} 
\glyphat{274.117}{176.691}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{279.878}{176.691}{pxsys}{10.9091}{185} 
\glyphat{284.088}{176.691}{NewPXMI}{10.9091}{64} 
\glyphat{289.685}{176.691}{pxsys}{10.9091}{186} 
\glyphat{293.464}{196.884}{txexs}{11.4873}{12} 
\glyphat{293.464}{189.990}{txexs}{11.4873}{12} 
\glyphat{293.464}{183.095}{txexs}{11.4873}{12} 
\glyphat{293.464}{176.201}{txexs}{11.4873}{12} 
\glyphat{293.464}{169.306}{txexs}{11.4873}{12} 
\glyphat{299.156}{176.691}{pxsys}{10.9091}{20} 
\glyphat{309.923}{176.691}{NewPXMI}{10.9091}{46} 
\glyphat{320.145}{176.691}{pxsys}{10.9091}{184} 
\glyphat{330.083}{176.691}{NewPXMI}{10.9091}{29} 
\glyphat{341.308}{188.451}{txexs}{11.4873}{213} 
\glyphat{341.306}{163.169}{NewPXMI}{7.9701}{51} 
\glyphat{345.698}{163.169}{NewPXMI_gnu}{7.9701}{55} 
\glyphat{351.045}{163.169}{NewPXMI}{7.9701}{46} 
\glyphat{358.890}{176.691}{NewPXMI}{10.9091}{51} 
\glyphat{364.672}{181.197}{pxsys}{7.9701}{0} 
\wordat{370.004}{181.197}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{377.517}{176.691}{pxsys}{10.9091}{20} 
\wordat{388.503}{176.691}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{393.739}{176.691}{NewPXMI}{10.9091}{46} 
\glyphat{401.866}{176.691}{NewPXMI}{10.9091}{150} 
\wordat{485.190}{176.691}{zpl-Regular-lf-t1}{10.9090}{31.8110}{(11.12)}
\wordat{78.912}{143.933}{zpl-Regular-lf-t1}{10.9090}{30.2073}{where}
\glyphat{111.846}{151.978}{txexs}{11.4873}{205} 
\glyphat{121.369}{141.401}{NewPXMI}{7.9701}{51} 
\glyphat{125.761}{141.401}{NewPXMI_gnu}{7.9701}{55} 
\glyphat{131.108}{141.401}{NewPXMI}{7.9701}{46} 
\glyphat{139.451}{143.933}{NewPXMI}{10.9091}{51} 
\glyphat{145.233}{147.893}{pxsys}{7.9701}{0} 
\wordat{150.565}{147.893}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{158.078}{143.933}{pxsys}{10.9091}{20} 
\glyphat{168.845}{143.933}{NewPXMI}{10.9091}{46} 
\glyphat{176.643}{147.893}{pxsys}{7.9701}{0} 
\wordat{181.975}{147.893}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{188.882}{143.933}{pxsys}{10.9091}{184} 
\glyphat{198.384}{143.933}{NewPXMI}{10.9091}{46} 
\glyphat{206.186}{147.893}{pxsys}{7.9701}{0} 
}
\layer{
\wordat{211.518}{147.893}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{216.002}{143.933}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{129.842}{zpl-Regular-lf-t1}{10.9090}{30.3839}{Apply}
\wordat{125.498}{129.842}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{129.131}{129.842}{zpl-Regular-lf-t1}{10.9090}{13.6364}{5.2}
\wordat{142.767}{129.842}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{149.129}{129.842}{zpl-Regular-lf-t1}{10.9090}{9.3472}{to}
\wordat{161.209}{129.842}{zpl-Regular-lf-t1}{10.9090}{21.7415}{each}
\glyphat{185.784}{129.842}{NewPXMI}{10.9091}{40} 
\glyphat{192.038}{128.205}{NewPXMI}{7.9701}{67} 
\wordat{198.397}{129.842}{zpl-Regular-lf-t1}{10.9090}{18.3583}{and}
\wordat{219.488}{129.842}{zpl-Regular-lf-t1}{10.9090}{29.4513}{group}
\wordat{251.661}{129.842}{zpl-Regular-lf-t1}{10.9090}{15.2136}{the}
\wordat{269.596}{129.842}{zpl-Regular-lf-t1}{10.9090}{23.3138}{right}
\wordat{295.643}{129.842}{zpl-Regular-lf-t1}{10.9090}{19.5728}{side}
\wordat{317.948}{129.842}{zpl-Regular-lf-t1}{10.9090}{11.6894}{by}
\glyphat{332.479}{129.842}{NewPXMI}{10.9091}{49} 
\glyphat{341.108}{129.842}{pxsys}{10.9091}{20} 
\glyphat{351.875}{129.842}{NewPXMI}{10.9091}{46} 
\wordat{359.675}{129.842}{zpl-Regular-lf-t1}{10.9090}{2.7109}{.}
\wordat{366.333}{129.842}{zpl-Regular-lf-t1}{10.9090}{23.7476}{Only}
\glyphat{392.804}{129.842}{pxsys}{10.9091}{185} 
\glyphat{396.688}{129.842}{NewPXMI}{10.9091}{49} 
\glyphat{402.611}{129.842}{NewPXMI}{10.9091}{150} 
\glyphat{407.815}{129.842}{NewPXMI}{10.9091}{64} 
\glyphat{413.411}{129.842}{pxsys}{10.9091}{186} 
\glyphat{420.219}{129.842}{pxmiaX}{10.9091}{61} 
\wordat{430.549}{129.842}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{438.729}{129.842}{zpl-Regular-lf-t1}{10.9090}{33.6804}{occurs.}
\wordat{476.356}{129.842}{zpl-Regular-lf-t1}{10.9090}{14.5630}{Fix}
\wordat{493.641}{129.842}{zpl-Regular-lf-t1}{10.9090}{22.2620}{such}
\wordat{79.370}{115.751}{zpl-Regular-lf-t1}{10.9090}{5.4546}{a}
\glyphat{87.661}{115.751}{NewPXMI}{10.9091}{49} 
\wordat{95.985}{115.751}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{117.181}{115.751}{zpl-Regular-lf-t1}{10.9090}{11.9564}{let}
\wordat{131.865}{115.751}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\glyphat{140.352}{115.751}{pxsys}{10.9091}{20} 
\glyphat{151.556}{115.751}{NewPXMI}{10.9091}{65} 
\glyphat{159.705}{115.751}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{170.385}{115.751}{NewPXMI}{10.9091}{49} 
\wordat{175.982}{119.711}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{183.192}{115.751}{zpl-Regular-lf-t1}{10.9090}{11.2582}{be}
\wordat{197.177}{115.751}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{215.199}{115.751}{zpl-Regular-lf-t1}{10.9090}{39.3709}{solution}
\wordat{257.298}{115.751}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{270.050}{115.751}{NewPXMI}{10.9091}{48} 
\glyphat{277.861}{115.751}{pxsys}{10.9091}{184} 
\glyphat{288.018}{115.751}{NewPXMI}{10.9091}{64} 
\glyphat{293.832}{115.751}{NewPXMI}{10.9091}{65} 
\glyphat{301.763}{115.751}{pxsys}{10.9091}{17} 
\wordat{312.094}{115.751}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{322.392}{115.751}{pxsys}{10.9091}{185} 
\wordat{326.167}{115.751}{zpl-Regular-lf-t1}{10.9090}{22.2545}{mod}
\glyphat{352.174}{115.751}{NewPXMI}{10.9091}{49} 
\wordat{357.767}{119.711}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{362.250}{115.751}{pxsys}{10.9091}{186} 
\wordat{366.025}{115.751}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{372.690}{115.751}{zpl-Regular-lf-t1}{10.9090}{14.9236}{On}
\wordat{390.341}{115.751}{zpl-Regular-lf-t1}{10.9090}{17.8691}{this}
\wordat{410.937}{115.751}{zpl-Regular-lf-t1}{10.9090}{22.7237}{class}
\wordat{436.388}{115.751}{zpl-Regular-lf-t1}{10.9090}{13.8873}{we}
\wordat{453.003}{115.751}{zpl-Regular-lf-t1}{10.9090}{22.3746}{have}
\glyphat{120.612}{90.427}{NewPXMI}{10.9091}{67} 
\glyphat{127.932}{90.427}{pxmiaX}{10.9091}{61} 
\glyphat{138.481}{90.427}{NewPXMI}{10.9091}{65} 
\glyphat{145.801}{90.427}{pxsys}{10.9091}{184} 
\glyphat{155.630}{90.427}{NewPXMI}{10.9091}{49} 
\wordat{161.226}{94.932}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{166.473}{90.427}{NewPXMI}{10.9091}{57} 
\glyphat{170.378}{90.427}{NewPXMI}{10.9091}{150} 
\glyphat{197.182}{90.427}{NewPXMI}{10.9091}{60} 
\glyphat{206.211}{94.932}{pxsys}{7.9701}{48} 
\glyphat{206.333}{86.763}{NewPXMI}{7.9701}{57} 
\glyphat{212.475}{90.427}{pxmiaX}{10.9091}{61} 
\glyphat{224.436}{98.696}{NewPXMI}{10.9091}{48} 
\glyphat{232.247}{98.696}{pxsys}{10.9091}{184} 
\glyphat{242.403}{98.696}{NewPXMI}{10.9091}{64} 
\glyphat{248.218}{98.696}{NewPXMI}{10.9091}{65} 
\glyphat{233.575}{82.498}{NewPXMI}{10.9091}{49} 
\wordat{239.171}{85.651}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{256.740}{90.427}{pxsys}{10.9091}{184} 
\glyphat{266.896}{90.427}{NewPXMI}{10.9091}{64} 
\glyphat{273.256}{90.427}{NewPXMI}{10.9091}{57} 
\glyphat{277.162}{90.427}{NewPXMI}{10.9091}{150} 
\wordat{303.747}{90.427}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{312.235}{90.427}{pxsys}{10.9091}{20} 
\glyphat{323.973}{90.427}{NewPXMI}{10.9091}{57} 
\glyphat{330.813}{90.427}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{341.602}{90.427}{NewPXMI}{10.9091}{29} 
\glyphat{350.169}{88.710}{NewPXMI}{7.9701}{49} 
\glyphat{357.786}{90.427}{pxmiaX}{10.9091}{61} 
\wordat{368.117}{90.427}{zpl-Regular-lf-t1}{10.9090}{5.4546}{\char35{}}
\glyphat{373.571}{90.427}{pxsys}{10.9091}{102} 
\glyphat{379.593}{90.427}{NewPXMI}{10.9091}{57} 
\glyphat{386.204}{90.427}{pxsys}{10.9091}{21} 
\wordat{397.179}{90.427}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{405.666}{90.427}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{411.644}{90.427}{NewPXMI}{10.9091}{65} 
\glyphat{418.964}{90.427}{pxsys}{10.9091}{184} 
\glyphat{428.793}{90.427}{NewPXMI}{10.9091}{49} 
}
\layer{
\wordat{434.392}{94.932}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{439.639}{90.427}{NewPXMI}{10.9091}{57} 
\glyphat{446.479}{90.427}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{457.268}{90.427}{NewPXMI}{10.9091}{29} 
\glyphat{466.432}{90.427}{pxsys}{10.9091}{103} 
\glyphat{471.865}{90.427}{NewPXMI}{10.9091}{149} 
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(288.009,691.942){\rule{38.886bp}{0.644bp}}
\put(373.740,699.462){\rule{9.382bp}{0.638bp}}
\put(433.087,440.472){\rule{16.364bp}{0.638bp}}
\put(487.043,325.581){\rule{9.382bp}{0.638bp}}
\put(223.999,93.061){\rule{29.121bp}{0.644bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(230.467,582.593){\hyperlink{sheet28}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(297.128,584.906){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.689bp}}}}
\put(126.452,570.815){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.689bp}}}}
\put(453.320,570.635){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.869bp}}}}
\put(432.498,556.724){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.688bp}}}}
\put(281.710,528.361){\hyperlink{sheet50}{\linkarea{\rule{12.902bp}{9.602bp}}}}
\put(276.770,500.179){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.602bp}}}}
\put(293.418,500.179){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.869bp}}}}
\put(109.225,457.906){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.869bp}}}}
\put(478.047,443.995){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.422bp}}}}
\put(191.156,429.724){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.602bp}}}}
\put(246.934,413.500){\hyperlink{sheet29}{\linkarea{\rule{26.538bp}{12.335bp}}}}
\put(424.065,415.813){\hyperlink{sheet48}{\linkarea{\rule{7.448bp}{9.422bp}}}}
\put(474.944,385.318){\hyperlink{sheet28}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(120.518,373.360){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.869bp}}}}
\put(390.242,356.427){\hyperlink{sheet13}{\linkarea{\rule{15.629bp}{13.349bp}}}}
\put(155.752,312.000){\hyperlink{sheet27}{\linkarea{\rule{21.083bp}{12.896bp}}}}
\put(128.134,126.478){\hyperlink{sheet13}{\linkarea{\rule{15.629bp}{12.334bp}}}}
}}
\finishsheet
\startsheet{30}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{30}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.370}{751.561}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{93.713}{751.561}{zpl-Regular-lf-t1}{10.9090}{48.3592}{particular}
\wordat{146.188}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{156.606}{751.561}{pxsys}{10.9091}{20} 
\glyphat{169.730}{751.561}{NewPXMI}{10.9091}{29} 
\glyphat{178.299}{749.844}{NewPXMI}{7.9701}{49} 
\glyphat{187.846}{751.561}{pxsys}{10.9091}{20} 
\glyphat{200.762}{751.561}{pxsys}{10.9091}{100} 
\glyphat{205.890}{751.561}{NewPXMI}{10.9091}{29} 
\glyphat{215.053}{751.561}{pxsys}{10.9091}{157} 
\glyphat{220.442}{751.561}{NewPXMI}{10.9091}{49} 
\wordat{226.034}{755.521}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{230.517}{751.561}{pxsys}{10.9091}{101} 
\glyphat{240.390}{751.561}{pxsys}{10.9091}{20} 
\wordat{253.295}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{258.968}{751.561}{NewPXMI}{10.9091}{29} 
\glyphat{268.132}{751.561}{pxsys}{10.9091}{157} 
\glyphat{273.521}{751.561}{NewPXMI}{10.9091}{49} 
\wordat{279.120}{755.521}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{283.603}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{294.485}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{317.230}{751.561}{zpl-Regular-lf-t1}{10.9090}{40.7481}{crossing}
\wordat{362.095}{751.561}{zpl-Regular-lf-t1}{10.9090}{29.4761}{prime}
\wordat{395.688}{751.561}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\glyphat{416.892}{751.561}{NewPXMI}{10.9091}{63} 
\put(427.849,751.561){\scalebox{0.9998}{$\nmid$}}
\glyphat{437.700}{751.561}{NewPXMI}{10.9091}{49} 
\glyphat{443.733}{751.561}{NewPXMI}{10.9091}{64} 
\wordat{449.327}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{456.900}{751.561}{NewPXMI}{10.9091}{63} 
\wordat{462.900}{755.521}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{472.343}{751.561}{pxsys}{10.9091}{106} 
\glyphat{480.688}{751.561}{NewPXMI}{10.9091}{60} 
\glyphat{489.717}{755.610}{pxsys}{7.9701}{48} 
\glyphat{489.838}{747.441}{NewPXMI}{7.9701}{57} 
\wordat{497.067}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{79.697}{734.769}{NewPXMI}{10.9091}{63} 
\wordat{85.697}{738.729}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{93.440}{734.769}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{104.229}{734.769}{NewPXMI}{10.9091}{29} 
\glyphat{113.393}{734.769}{pxsys}{10.9091}{157} 
\glyphat{118.782}{734.769}{NewPXMI}{10.9091}{49} 
\wordat{124.376}{738.729}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{128.859}{734.769}{zpl-Regular-lf-t1}{10.9090}{2.7682}{,}
\wordat{134.340}{734.769}{zpl-Regular-lf-t1}{10.9090}{28.4126}{hence}
\glyphat{165.800}{734.769}{NewPXMI}{10.9091}{63} 
\wordat{171.800}{738.729}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{179.313}{734.769}{pxsys}{10.9091}{21} 
\glyphat{190.517}{734.769}{NewPXMI}{10.9091}{29} 
\glyphat{199.081}{733.052}{NewPXMI}{7.9701}{49} 
\wordat{203.668}{734.769}{zpl-Regular-lf-t1}{10.9090}{2.7682}{.}
\wordat{210.367}{734.769}{zpl-Regular-lf-t1}{10.9090}{15.0589}{All}
\wordat{228.150}{734.769}{zpl-Regular-lf-t1}{10.9090}{27.8590}{terms}
\glyphat{258.947}{734.769}{NewPXMI}{10.9091}{60} 
\glyphat{267.979}{738.819}{pxsys}{7.9701}{48} 
\glyphat{268.101}{730.649}{NewPXMI}{7.9701}{57} 
\wordat{273.929}{734.769}{zpl-Regular-lf-t1}{10.9090}{15.2139}{are}
\wordat{291.856}{734.769}{zpl-Regular-lf-t1}{10.9090}{38.5775}{positive}
\wordat{333.146}{734.769}{zpl-Regular-lf-t1}{10.9090}{18.7462}{and}
\wordat{354.605}{734.769}{zpl-Regular-lf-t1}{10.9090}{44.1248}{bounded}
\wordat{401.443}{734.769}{zpl-Regular-lf-t1}{10.9090}{11.9586}{by}
\glyphat{416.333}{734.769}{NewPXMI}{10.9091}{45} 
\wordat{424.995}{734.769}{zpl-Regular-lf-t1}{10.9090}{2.7682}{.}
\wordat{431.694}{734.769}{zpl-Regular-lf-t1}{10.9090}{15.6679}{We}
\wordat{450.075}{734.769}{zpl-Regular-lf-t1}{10.9090}{21.0382}{may}
\wordat{473.826}{734.769}{zpl-Regular-lf-t1}{10.9090}{23.8396}{drop}
\wordat{500.389}{734.769}{zpl-Regular-lf-t1}{10.9090}{15.5129}{the}
\wordat{79.370}{719.443}{zpl-Regular-lf-t1}{10.9090}{70.6618}{squarefreeness}
\wordat{152.759}{719.443}{zpl-Regular-lf-t1}{10.9090}{48.3294}{restriction}
\wordat{203.804}{719.443}{zpl-Regular-lf-t1}{10.9090}{12.1578}{on}
\glyphat{218.800}{719.443}{NewPXMI}{10.9091}{49} 
\wordat{227.121}{719.443}{zpl-Regular-lf-t1}{10.9090}{18.2475}{and}
\wordat{248.095}{719.443}{zpl-Regular-lf-t1}{10.9090}{15.1110}{the}
\wordat{265.933}{719.443}{zpl-Regular-lf-t1}{10.9090}{45.4732}{condition}
\glyphat{314.456}{719.443}{NewPXMI}{10.9091}{63} 
\put(323.483,719.443){\scalebox{0.9998}{$\nmid$}}
\glyphat{331.404}{719.443}{NewPXMI}{10.9091}{49} 
\wordat{339.725}{719.443}{zpl-Regular-lf-t1}{10.9090}{9.4094}{in}
\wordat{351.861}{719.443}{zpl-Regular-lf-t1}{10.9090}{30.2975}{taking}
\wordat{384.886}{719.443}{zpl-Regular-lf-t1}{10.9090}{15.1111}{the}
\wordat{402.724}{719.443}{zpl-Regular-lf-t1}{10.9090}{28.8748}{upper}
\wordat{434.314}{719.443}{zpl-Regular-lf-t1}{10.9090}{31.2029}{bound}
\wordat{468.244}{719.443}{zpl-Regular-lf-t1}{10.9090}{23.2486}{from}
\wordat{494.218}{719.443}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{497.851}{719.443}{zpl-Regular-lf-t1}{10.9090}{13.6364}{4.2}
\wordat{511.487}{719.443}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{515.120}{719.443}{zpl-Regular-lf-t1}{10.9090}{2.6945}{.}
\wordat{79.370}{705.352}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{98.155}{705.352}{zpl-Regular-lf-t1}{10.9090}{21.8727}{each}
\glyphat{122.865}{705.352}{NewPXMI}{10.9091}{49} 
\wordat{131.188}{705.352}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{149.210}{705.352}{zpl-Regular-lf-t1}{10.9090}{21.4255}{total}
\wordat{173.363}{705.352}{zpl-Regular-lf-t1}{10.9090}{33.0327}{weight}
}
\layer{
\wordat{209.123}{705.352}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{219.650}{705.352}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{231.388}{705.352}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\wordat{257.723}{705.352}{zpl-Regular-lf-t1}{10.9090}{16.3637}{128}
\glyphat{274.086}{714.109}{pxsys}{10.9091}{112} 
\glyphat{282.377}{705.352}{NewPXMI}{10.9091}{29} 
\glyphat{290.944}{703.635}{NewPXMI}{7.9701}{49} 
\wordat{297.349}{705.352}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{312.545}{705.352}{pxsys}{10.9091}{185} 
\wordat{316.320}{705.352}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{321.993}{705.352}{NewPXMI}{10.9091}{45} 
\glyphat{330.654}{705.352}{pxsys}{10.9091}{186} 
\wordat{334.429}{705.352}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{339.884}{705.352}{zpl-Regular-lf-t1}{10.9090}{22.4182}{even}
\wordat{365.029}{705.352}{zpl-Regular-lf-t1}{10.9090}{6.8073}{if}
\glyphat{374.782}{705.352}{NewPXMI}{10.9091}{29} 
\glyphat{383.348}{703.635}{NewPXMI}{7.9701}{49} 
\glyphat{390.965}{705.352}{pxmiaX}{10.9091}{61} 
\wordat{401.296}{705.352}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{406.750}{705.352}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{691.261}{zpl-Regular-lf-t1}{10.9090}{28.7018}{Using}
\wordat{123.816}{691.261}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{127.449}{691.261}{zpl-Regular-lf-t1}{10.9090}{24.5455}{11.12}
\wordat{151.994}{691.261}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{158.354}{691.261}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{179.550}{699.306}{txexs}{11.4873}{205} 
\glyphat{188.913}{688.730}{NewPXMI}{7.9701}{49} 
\glyphat{193.002}{688.730}{pxsys}{7.9701}{20} 
\glyphat{198.652}{688.730}{NewPXMI}{7.9701}{46} 
\wordat{206.668}{691.261}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{212.123}{691.261}{pxsys}{10.9091}{157} 
\glyphat{217.512}{691.261}{NewPXMI}{10.9091}{49} 
\glyphat{226.141}{691.261}{pxsys}{10.9091}{20} 
\wordat{237.126}{691.261}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{245.003}{691.261}{pxsys}{10.9091}{184} 
\wordat{254.723}{691.261}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{271.523}{691.261}{NewPXMI}{10.9091}{46} 
\wordat{279.323}{691.261}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{284.777}{691.261}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{302.799}{691.261}{zpl-Regular-lf-t1}{10.9090}{58.1128}{discrepancy}
\wordat{363.639}{691.261}{zpl-Regular-lf-t1}{10.9090}{9.5237}{in}
\wordat{375.890}{691.261}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{379.523}{691.261}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.2}
\wordat{398.614}{691.261}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{404.974}{691.261}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{415.501}{691.261}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{427.239}{691.261}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\wordat{222.123}{662.102}{zpl-Regular-lf-t1}{10.9090}{5.4545}{3}
\glyphat{227.359}{662.102}{NewPXMI}{10.9091}{46} 
\glyphat{237.581}{662.102}{pxsys}{10.9091}{184} 
\wordat{247.301}{662.102}{zpl-Regular-lf-t1}{10.9090}{16.3636}{128}
\glyphat{263.670}{672.255}{pxsys}{10.9091}{112} 
\wordat{271.742}{662.102}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{277.415}{662.102}{NewPXMI}{10.9091}{29} 
\wordat{288.400}{662.102}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{303.597}{662.102}{pxsys}{10.9091}{185} 
\wordat{307.371}{662.102}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{313.044}{662.102}{NewPXMI}{10.9091}{45} 
\glyphat{321.706}{662.102}{pxsys}{10.9091}{186} 
\wordat{326.672}{670.387}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{334.548}{670.387}{pxsys}{10.9091}{184} 
\wordat{344.268}{670.387}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{361.068}{670.387}{NewPXMI}{10.9091}{46} 
\wordat{335.473}{654.618}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{352.273}{654.618}{NewPXMI}{10.9091}{46} 
\glyphat{370.240}{662.102}{NewPXMI}{10.9091}{149} 
\wordat{485.189}{662.102}{zpl-Regular-lf-t1}{10.9090}{31.8110}{(11.13)}
\wordat{79.370}{630.814}{zpl-Regular-lf-t1}{10.9090}{25.3200}{Since}
\wordat{107.417}{630.814}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{124.217}{630.814}{NewPXMI}{10.9091}{46} 
\glyphat{135.039}{630.814}{pxsys}{10.9091}{21} 
\wordat{146.025}{630.814}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{151.479}{630.814}{pxsys}{10.9091}{157} 
\wordat{156.759}{630.814}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\wordat{162.214}{630.814}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{167.670}{640.366}{pxsys}{10.9091}{112} 
\wordat{175.743}{630.814}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{184.230}{630.814}{pxsys}{10.9091}{20} 
\wordat{195.216}{630.814}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{203.398}{630.814}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{224.594}{630.814}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{239.790}{630.814}{pxsys}{10.9091}{185} 
\wordat{243.565}{630.814}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{249.238}{630.814}{NewPXMI}{10.9091}{45} 
\glyphat{257.899}{630.814}{pxsys}{10.9091}{186} 
\glyphat{264.696}{630.814}{pxsys}{10.9091}{21} 
\wordat{275.681}{630.814}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{281.136}{630.814}{pxsys}{10.9091}{157} 
\wordat{286.416}{630.814}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{291.870}{630.814}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{297.325}{630.814}{zpl-Regular-lf-t1}{10.9090}{17.8691}{this}
\wordat{317.921}{630.814}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{328.449}{630.814}{zpl-Regular-lf-t1}{10.9090}{43.4728}{bounded}
\wordat{374.649}{630.814}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\wordat{389.147}{630.814}{zpl-Regular-lf-t1}{10.9090}{21.8182}{1536}
\glyphat{410.965}{640.415}{pxsys}{10.9091}{112} 
\glyphat{419.256}{630.814}{NewPXMI}{10.9091}{29} 
\wordat{430.241}{630.814}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{445.438}{630.814}{pxsys}{10.9091}{185} 
\wordat{449.212}{630.814}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
}
\layer{
\glyphat{454.885}{630.814}{NewPXMI}{10.9091}{45} 
\glyphat{463.547}{630.814}{pxsys}{10.9091}{186} 
\wordat{467.321}{630.814}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(508.600,630.814){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{606.114}{zpl-Bold-lf-t1}{10.9090}{21.8182}{11.4.}
\wordat{106.643}{606.114}{zpl-Bold-lf-t1}{10.9090}{53.3237}{Individual}
\wordat{162.694}{606.114}{zpl-Bold-lf-t1}{10.9090}{18.7855}{and}
\wordat{184.206}{606.114}{zpl-Bold-lf-t1}{10.9090}{43.0255}{summed}
\wordat{229.959}{606.114}{zpl-Bold-lf-t1}{10.9090}{67.2437}{discrepancies}
\wordat{78.825}{588.038}{zpl-Regular-lf-t1}{10.9090}{26.5746}{Write}
\glyphat{108.236}{588.038}{NewPXMI}{10.9091}{40} 
\glyphat{114.629}{588.038}{pxsys}{10.9091}{185} 
\glyphat{118.621}{588.038}{NewPXMI}{10.9091}{45} 
\wordat{127.283}{588.038}{zpl-Regular-lf-t1}{10.9090}{2.7273}{;}
\glyphat{132.269}{588.038}{NewPXMI}{10.9091}{64} 
\glyphat{138.192}{588.038}{NewPXMI}{10.9091}{150} 
\glyphat{143.385}{588.038}{NewPXMI}{10.9091}{48} 
\glyphat{148.774}{588.038}{pxsys}{10.9091}{186} 
\wordat{155.276}{588.038}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{171.738}{588.038}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{189.760}{588.038}{zpl-Regular-lf-t1}{10.9090}{20.8364}{sum}
\wordat{213.323}{588.038}{zpl-Regular-lf-t1}{10.9090}{12.3055}{on}
\wordat{228.356}{588.038}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{246.378}{588.038}{zpl-Regular-lf-t1}{10.9090}{15.6982}{left}
\wordat{264.803}{588.038}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{277.207}{588.038}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{280.840}{588.038}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.3}
\wordat{299.931}{588.038}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\wordat{79.370}{565.332}{zpl-Italic-lf-t1}{10.9090}{23.4109}{Proof}
\wordat{105.508}{565.332}{zpl-Italic-lf-t1}{10.9090}{7.8764}{of}
\wordat{116.112}{565.332}{zpl-Italic-lf-t1}{10.9090}{41.7600}{Corollary}
\wordat{160.599}{565.332}{zpl-Italic-lf-t1}{10.9090}{19.0909}{11.2}
\wordat{179.690}{565.332}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{187.872}{565.332}{zpl-Regular-lf-t1}{10.9090}{36.5643}{Choose}
\wordat{228.676}{565.332}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{248.505}{565.332}{zpl-Regular-lf-t1}{10.9090}{22.3102}{least}
\wordat{275.054}{565.332}{zpl-Regular-lf-t1}{10.9090}{38.7675}{positive}
\wordat{318.050}{565.332}{zpl-Regular-lf-t1}{10.9090}{69.9015}{representative}
\glyphat{392.622}{565.332}{NewPXMI}{10.9091}{48} 
\wordat{397.793}{563.695}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{407.400}{565.332}{pxsys}{10.9091}{20} 
\glyphat{420.916}{565.332}{NewPXMI}{10.9091}{64} 
\wordat{426.510}{565.332}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{437.749}{565.332}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\glyphat{458.809}{565.332}{NewPXMI}{10.9091}{64} 
\glyphat{469.533}{565.332}{pxsys}{10.9091}{20} 
\glyphat{482.820}{565.332}{NewPXMI}{10.9091}{45} 
\wordat{491.487}{565.332}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{498.876}{565.332}{zpl-Regular-lf-t1}{10.9090}{17.0247}{put}
\glyphat{79.588}{551.241}{NewPXMI}{10.9091}{29} 
\glyphat{91.839}{551.241}{pxmiaX}{10.9091}{61} 
\wordat{102.224}{551.241}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{110.133}{551.241}{pxsys}{10.9091}{184} 
\glyphat{119.875}{551.241}{pxsys}{10.9091}{98} 
\glyphat{125.112}{551.241}{pxsys}{10.9091}{185} 
\glyphat{129.104}{551.241}{NewPXMI}{10.9091}{45} 
\glyphat{140.221}{551.241}{pxsys}{10.9091}{0} 
\glyphat{150.399}{551.241}{NewPXMI}{10.9091}{48} 
\wordat{155.569}{549.604}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{160.052}{551.241}{pxsys}{10.9091}{186} 
\glyphat{163.827}{551.241}{pxsys}{10.9091}{157} 
\glyphat{169.543}{551.241}{NewPXMI}{10.9091}{64} 
\glyphat{175.139}{551.241}{pxsys}{10.9091}{99} 
\wordat{180.048}{551.241}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{186.891}{551.241}{zpl-Regular-lf-t1}{10.9090}{25.1031}{Then}
\glyphat{214.768}{551.241}{pxsys}{10.9091}{106} 
\glyphat{218.150}{551.241}{NewPXMI}{10.9091}{29} 
\glyphat{229.757}{551.241}{pxsys}{10.9091}{0} 
\glyphat{239.728}{551.241}{NewPXMI}{10.9091}{45} 
\glyphat{248.390}{551.241}{pxsys}{10.9091}{157} 
\glyphat{254.106}{551.241}{NewPXMI}{10.9091}{64} 
\glyphat{259.703}{551.241}{pxsys}{10.9091}{106} 
\glyphat{265.953}{551.241}{pxsys}{10.9091}{20} 
\wordat{276.993}{551.241}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{285.219}{551.241}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{306.827}{551.241}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{315.369}{551.241}{pxsys}{10.9091}{20} 
\glyphat{326.627}{551.241}{NewPXMI}{10.9091}{29} 
\glyphat{338.889}{551.241}{pxsys}{10.9091}{20} 
\wordat{349.929}{551.241}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{355.602}{551.241}{NewPXMI}{10.9091}{45} 
\glyphat{364.263}{551.241}{pxsys}{10.9091}{157} 
\glyphat{369.980}{551.241}{NewPXMI}{10.9091}{64} 
\wordat{375.573}{551.241}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{382.416}{551.241}{zpl-Regular-lf-t1}{10.9090}{44.1975}{Inserting}
\wordat{429.385}{551.241}{zpl-Regular-lf-t1}{10.9090}{18.2265}{this}
\wordat{450.382}{551.241}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{462.864}{551.241}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{466.497}{551.241}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.2}
\wordat{485.588}{551.241}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{491.990}{551.241}{zpl-Regular-lf-t1}{10.9090}{23.9125}{costs}
\wordat{79.370}{537.150}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{91.108}{537.150}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\wordat{117.443}{537.150}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{125.625}{537.150}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{137.876}{537.150}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{155.897}{537.150}{zpl-Regular-lf-t1}{10.9090}{24.6109}{main}
\wordat{183.236}{537.150}{zpl-Regular-lf-t1}{10.9090}{22.8327}{term}
\wordat{208.796}{537.150}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{229.992}{537.150}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
}
\layer{
\glyphat{178.811}{524.223}{txexs}{11.4873}{12} 
\glyphat{178.811}{517.329}{txexs}{11.4873}{12} 
\glyphat{178.811}{510.434}{txexs}{11.4873}{12} 
\glyphat{178.811}{503.539}{txexs}{11.4873}{12} 
\glyphat{181.582}{507.478}{NewPXMI}{10.9091}{40} 
\glyphat{187.975}{507.478}{pxsys}{10.9091}{185} 
\glyphat{191.967}{507.478}{NewPXMI}{10.9091}{45} 
\wordat{200.629}{507.478}{zpl-Regular-lf-t1}{10.9090}{2.7273}{;}
\glyphat{205.615}{507.478}{NewPXMI}{10.9091}{64} 
\glyphat{211.538}{507.478}{NewPXMI}{10.9091}{150} 
\glyphat{216.731}{507.478}{NewPXMI}{10.9091}{48} 
\glyphat{222.120}{507.478}{pxsys}{10.9091}{186} 
\glyphat{228.328}{507.478}{pxsys}{10.9091}{0} 
\glyphat{239.458}{514.863}{NewPXMI}{10.9091}{45} 
\glyphat{241.100}{499.994}{NewPXMI}{10.9091}{64} 
\glyphat{249.643}{507.478}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{255.403}{507.478}{pxsys}{10.9091}{185} 
\glyphat{259.614}{507.478}{NewPXMI}{10.9091}{64} 
\glyphat{265.210}{507.478}{pxsys}{10.9091}{186} 
\glyphat{268.984}{524.223}{txexs}{11.4873}{12} 
\glyphat{268.984}{517.329}{txexs}{11.4873}{12} 
\glyphat{268.984}{510.434}{txexs}{11.4873}{12} 
\glyphat{268.984}{503.539}{txexs}{11.4873}{12} 
\glyphat{274.676}{507.478}{pxsys}{10.9091}{20} 
\glyphat{285.661}{507.478}{pxsys}{10.9091}{185} 
\wordat{289.436}{507.478}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{297.312}{507.478}{pxsys}{10.9091}{1} 
\wordat{302.680}{507.478}{zpl-Regular-lf-t1}{10.9090}{21.8182}{1536}
\glyphat{326.920}{507.478}{pxsys}{10.9091}{184} 
\wordat{336.651}{507.478}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{342.105}{507.478}{pxsys}{10.9091}{186} 
\glyphat{345.876}{517.776}{txexs}{11.4873}{112} 
\glyphat{354.505}{507.478}{NewPXMI}{10.9091}{45} 
\glyphat{363.167}{507.478}{pxsys}{10.9091}{157} 
\glyphat{368.883}{507.478}{NewPXMI}{10.9091}{64} 
\wordat{376.301}{507.478}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{391.498}{507.478}{pxsys}{10.9091}{185} 
\wordat{395.272}{507.478}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{400.945}{507.478}{NewPXMI}{10.9091}{45} 
\glyphat{409.607}{507.478}{pxsys}{10.9091}{186} 
\glyphat{413.556}{507.478}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{477.280}{zpl-Regular-lf-t1}{10.9090}{33.1758}{Divide}
\wordat{115.267}{477.280}{zpl-Regular-lf-t1}{10.9090}{11.8886}{by}
\glyphat{129.877}{477.280}{pxsys}{10.9091}{185} 
\glyphat{133.870}{477.280}{NewPXMI}{10.9091}{45} 
\glyphat{142.532}{477.280}{pxsys}{10.9091}{157} 
\glyphat{148.248}{477.280}{NewPXMI}{10.9091}{64} 
\glyphat{153.844}{477.280}{pxsys}{10.9091}{186} 
\glyphat{157.946}{477.280}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{163.706}{477.280}{pxsys}{10.9091}{185} 
\glyphat{167.917}{477.280}{NewPXMI}{10.9091}{64} 
\glyphat{173.513}{477.280}{pxsys}{10.9091}{186} 
\wordat{180.007}{477.280}{zpl-Regular-lf-t1}{10.9090}{18.6538}{and}
\wordat{201.382}{477.280}{zpl-Regular-lf-t1}{10.9090}{16.5934}{use}
\glyphat{221.020}{477.280}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{226.780}{477.280}{pxsys}{10.9091}{185} 
\glyphat{230.991}{477.280}{NewPXMI}{10.9091}{64} 
\glyphat{236.587}{477.280}{pxsys}{10.9091}{186} 
\glyphat{243.395}{477.280}{pxsys}{10.9091}{21} 
\wordat{254.380}{477.280}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{259.835}{477.280}{pxsys}{10.9091}{157} 
\glyphat{265.442}{477.280}{NewPXMI_gnu}{10.9091}{18} 
\glyphat{271.278}{477.280}{pxsys}{10.9091}{185} 
\wordat{275.053}{477.280}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{280.507}{477.280}{pxsys}{10.9091}{186} 
\glyphat{287.533}{477.280}{NewPXMI_gnu}{10.9091}{55} 
\wordat{298.104}{477.280}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{303.558}{477.280}{pxsys}{10.9091}{157} 
\wordat{308.838}{477.280}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{314.294}{477.280}{zpl-Regular-lf-t1}{10.9090}{2.7545}{.}
\wordat{320.982}{477.280}{zpl-Regular-lf-t1}{10.9090}{16.2188}{For}
\glyphat{340.361}{477.280}{NewPXMI}{10.9091}{64} 
\glyphat{348.990}{477.280}{pxsys}{10.9091}{20} 
\glyphat{360.194}{477.280}{NewPXMI}{10.9091}{45} 
\wordat{368.850}{481.240}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{372.835}{481.240}{pxsys}{7.9701}{0} 
\glyphat{378.406}{481.240}{NewPXMI_gnu}{7.9701}{17} 
\wordat{385.641}{477.280}{zpl-Regular-lf-t1}{10.9090}{15.4475}{the}
\wordat{403.810}{477.280}{zpl-Regular-lf-t1}{10.9090}{38.5527}{claimed}
\wordat{445.073}{477.280}{zpl-Regular-lf-t1}{10.9090}{36.2168}{relative}
\wordat{484.011}{477.280}{zpl-Regular-lf-t1}{10.9090}{31.8976}{bound}
\wordat{79.370}{463.188}{zpl-Regular-lf-t1}{10.9090}{37.7455}{follows.}
\put(508.596,463.188){\scalebox{0.9998}{$\square$}}
\wordat{92.387}{440.482}{zpl-Regular-lf-t1}{10.9090}{15.8655}{For}
\wordat{110.979}{440.482}{zpl-Regular-lf-t1}{10.9090}{15.1218}{the}
\wordat{128.828}{440.482}{zpl-Regular-lf-t1}{10.9090}{50.7545}{alternative}
\wordat{182.320}{440.482}{zpl-Regular-lf-t1}{10.9090}{24.3156}{main}
\wordat{209.363}{440.482}{zpl-Regular-lf-t1}{10.9090}{22.5587}{term}
\glyphat{234.769}{440.482}{NewPXMI}{10.9091}{40} 
\wordat{240.943}{438.845}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{245.426}{440.482}{pxsys}{10.9091}{185} 
\glyphat{249.419}{440.482}{NewPXMI}{10.9091}{45} 
\wordat{258.081}{440.482}{zpl-Regular-lf-t1}{10.9090}{2.7273}{;}
\glyphat{263.066}{440.482}{NewPXMI}{10.9091}{64} 
\glyphat{268.662}{440.482}{pxsys}{10.9091}{186} 
\glyphat{275.470}{440.482}{pxmiaX}{10.9091}{61} 
\glyphat{286.139}{440.482}{NewPXMI_gnu}{10.9091}{33} 
\glyphat{293.906}{440.482}{pxsys}{10.9091}{185} 
\glyphat{298.117}{440.482}{NewPXMI}{10.9091}{64} 
\glyphat{303.713}{440.482}{pxsys}{10.9091}{186} 
}
\layer{
\glyphat{307.488}{444.442}{pxsys}{7.9701}{0} 
\wordat{312.820}{444.442}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{319.121}{448.527}{txexs}{11.4873}{205} 
\glyphat{328.564}{437.951}{NewPXMI}{7.9701}{61} 
\glyphat{333.394}{437.951}{pxsys}{7.9701}{20} 
\glyphat{339.363}{437.951}{NewPXMI}{7.9701}{45} 
\glyphat{345.931}{437.951}{NewPXMI}{7.9701}{150} 
\glyphat{349.414}{437.951}{pxsys}{7.9701}{185} 
\glyphat{352.331}{437.951}{NewPXMI}{7.9701}{61} 
\glyphat{357.400}{437.951}{NewPXMI}{7.9701}{150} 
\glyphat{359.871}{437.951}{NewPXMI}{7.9701}{64} 
\glyphat{363.959}{437.951}{pxsys}{7.9701}{186} 
\glyphat{366.717}{437.951}{pxmiaX}{7.9701}{61} 
\wordat{372.049}{437.951}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{378.348}{440.482}{NewPXMI_gnu}{10.9091}{24} 
\wordat{385.013}{444.442}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{389.496}{440.482}{pxsys}{10.9091}{185} 
\glyphat{393.489}{440.482}{NewPXMI}{10.9091}{61} 
\glyphat{400.100}{440.482}{pxsys}{10.9091}{186} 
\wordat{403.874}{440.482}{zpl-Regular-lf-t1}{10.9090}{2.6945}{,}
\wordat{409.306}{440.482}{zpl-Regular-lf-t1}{10.9090}{36.2471}{average}
\wordat{448.282}{440.482}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{451.915}{440.482}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.3}
\wordat{471.006}{440.482}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{477.373}{440.482}{zpl-Regular-lf-t1}{10.9090}{20.6834}{over}
\wordat{500.794}{440.482}{zpl-Regular-lf-t1}{10.9090}{15.1111}{the}
\wordat{79.370}{426.391}{zpl-Regular-lf-t1}{10.9090}{39.5128}{reduced}
\wordat{121.610}{426.391}{zpl-Regular-lf-t1}{10.9090}{35.3018}{classes.}
\wordat{160.850}{426.391}{zpl-Regular-lf-t1}{10.9090}{55.3746}{Subtraction}
\wordat{218.952}{426.391}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\wordat{192.277}{401.879}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{189.691}{393.784}{pxsys}{7.9701}{185} 
\glyphat{192.767}{393.784}{NewPXMI}{7.9701}{48} 
\glyphat{196.944}{393.784}{NewPXMI}{7.9701}{150} 
\glyphat{199.415}{393.784}{NewPXMI}{7.9701}{64} 
\glyphat{203.503}{393.784}{pxsys}{7.9701}{186} 
\glyphat{206.261}{393.784}{pxmiaX}{7.9701}{61} 
\wordat{211.593}{393.784}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{217.396}{401.879}{pxsys}{10.9091}{106} 
\glyphat{220.669}{401.879}{NewPXMI}{10.9091}{40} 
\glyphat{227.061}{401.879}{pxsys}{10.9091}{185} 
\glyphat{231.054}{401.879}{NewPXMI}{10.9091}{45} 
\wordat{239.716}{401.879}{zpl-Regular-lf-t1}{10.9090}{2.7273}{;}
\glyphat{244.701}{401.879}{NewPXMI}{10.9091}{64} 
\glyphat{250.625}{401.879}{NewPXMI}{10.9091}{150} 
\glyphat{255.818}{401.879}{NewPXMI}{10.9091}{48} 
\glyphat{261.207}{401.879}{pxsys}{10.9091}{186} 
\glyphat{267.414}{401.879}{pxsys}{10.9091}{0} 
\glyphat{277.243}{401.879}{NewPXMI}{10.9091}{40} 
\wordat{283.415}{400.242}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{287.899}{401.879}{pxsys}{10.9091}{185} 
\glyphat{291.892}{401.879}{NewPXMI}{10.9091}{45} 
\wordat{300.554}{401.879}{zpl-Regular-lf-t1}{10.9090}{2.7273}{;}
\glyphat{305.539}{401.879}{NewPXMI}{10.9091}{64} 
\glyphat{311.135}{401.879}{pxsys}{10.9091}{186} 
\glyphat{314.910}{401.879}{pxsys}{10.9091}{106} 
\glyphat{321.095}{401.879}{pxsys}{10.9091}{28} 
\glyphat{334.995}{412.177}{txexs}{11.4873}{112} 
\glyphat{343.624}{401.879}{NewPXMI}{10.9091}{45} 
\glyphat{352.286}{401.879}{pxsys}{10.9091}{157} 
\glyphat{358.002}{401.879}{NewPXMI}{10.9091}{64} 
\wordat{365.420}{401.879}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{380.617}{401.879}{pxsys}{10.9091}{185} 
\wordat{384.391}{401.879}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{390.064}{401.879}{NewPXMI}{10.9091}{45} 
\glyphat{398.726}{401.879}{pxsys}{10.9091}{186} 
\glyphat{402.675}{401.879}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{372.578}{zpl-Regular-lf-t1}{10.9090}{66.6764}{Consequently}
\wordat{144.901}{372.578}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{150.355}{372.578}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{166.817}{372.578}{zpl-Regular-lf-t1}{10.9090}{26.6073}{every}
\wordat{196.152}{372.578}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{204.639}{372.578}{pxsys}{10.9091}{20} 
\glyphat{215.734}{372.578}{NewPXMI}{10.9091}{38} 
\glyphat{227.897}{372.578}{pxsys}{10.9091}{20} 
\glyphat{239.101}{372.578}{NewPXMI}{10.9091}{45} 
\wordat{247.763}{372.578}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{182.215}{359.652}{txexs}{11.4873}{213} 
\glyphat{181.644}{334.540}{NewPXMI}{7.9701}{64} 
\glyphat{185.733}{334.540}{pxsys}{7.9701}{20} 
\glyphat{191.623}{334.540}{NewPXMI}{7.9701}{38} 
\wordat{202.705}{347.892}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{200.119}{339.797}{pxsys}{7.9701}{185} 
\glyphat{203.195}{339.797}{NewPXMI}{7.9701}{48} 
\glyphat{207.372}{339.797}{NewPXMI}{7.9701}{150} 
\glyphat{209.843}{339.797}{NewPXMI}{7.9701}{64} 
\glyphat{213.931}{339.797}{pxsys}{7.9701}{186} 
\glyphat{216.689}{339.797}{pxmiaX}{7.9701}{61} 
\wordat{222.021}{339.797}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{227.825}{347.892}{pxsys}{10.9091}{106} 
\glyphat{231.098}{347.892}{NewPXMI}{10.9091}{40} 
\glyphat{237.490}{347.892}{pxsys}{10.9091}{185} 
\glyphat{241.483}{347.892}{NewPXMI}{10.9091}{45} 
\wordat{250.145}{347.892}{zpl-Regular-lf-t1}{10.9090}{2.7273}{;}
\glyphat{255.130}{347.892}{NewPXMI}{10.9091}{64} 
\glyphat{261.054}{347.892}{NewPXMI}{10.9091}{150} 
\glyphat{266.247}{347.892}{NewPXMI}{10.9091}{48} 
\glyphat{271.636}{347.892}{pxsys}{10.9091}{186} 
\glyphat{277.832}{347.892}{pxsys}{10.9091}{0} 
\glyphat{287.672}{347.892}{NewPXMI}{10.9091}{40} 
}
\layer{
\wordat{293.844}{346.255}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{298.327}{347.892}{pxsys}{10.9091}{185} 
\glyphat{302.320}{347.892}{NewPXMI}{10.9091}{45} 
\wordat{310.982}{347.892}{zpl-Regular-lf-t1}{10.9090}{2.7273}{;}
\glyphat{315.967}{347.892}{NewPXMI}{10.9091}{64} 
\glyphat{321.563}{347.892}{pxsys}{10.9091}{186} 
\glyphat{325.338}{347.892}{pxsys}{10.9091}{106} 
\glyphat{331.523}{347.892}{pxsys}{10.9091}{28} 
\glyphat{345.424}{358.329}{txexs}{11.4873}{112} 
\glyphat{354.053}{347.892}{NewPXMI}{10.9091}{45} 
\glyphat{362.824}{347.892}{NewPXMI}{10.9091}{38} 
\wordat{373.788}{347.892}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{388.984}{347.892}{pxsys}{10.9091}{185} 
\wordat{392.758}{347.892}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{398.431}{347.892}{NewPXMI}{10.9091}{45} 
\glyphat{407.093}{347.892}{pxsys}{10.9091}{186} 
\glyphat{411.042}{347.892}{NewPXMI}{10.9091}{149} 
\wordat{485.180}{347.892}{zpl-Regular-lf-t1}{10.9090}{31.8109}{(11.14)}
\wordat{79.370}{311.300}{zpl-Regular-lf-t1}{10.9090}{34.4835}{Indeed}
\glyphat{117.067}{319.345}{txexs}{11.4873}{205} 
\glyphat{126.670}{308.768}{NewPXMI}{7.9701}{64} 
\glyphat{130.759}{308.768}{pxsys}{7.9701}{20} 
\glyphat{136.649}{308.768}{NewPXMI}{7.9701}{38} 
\glyphat{146.080}{311.300}{NewPXMI}{10.9091}{64} 
\glyphat{151.676}{315.260}{pxsys}{7.9701}{0} 
\wordat{157.008}{315.260}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{160.993}{315.260}{pxsys}{7.9701}{157} 
\wordat{164.851}{315.260}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{173.040}{311.300}{pxsys}{10.9091}{20} 
\wordat{184.702}{311.300}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{190.154}{319.873}{pxsys}{10.9091}{112} 
\glyphat{198.335}{311.300}{NewPXMI}{10.9091}{38} 
\wordat{207.477}{311.300}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{215.656}{311.300}{zpl-Regular-lf-t1}{10.9090}{24.7248}{Thus}
\wordat{243.596}{311.300}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{260.821}{311.300}{zpl-Regular-lf-t1}{10.9090}{17.8481}{any}
\glyphat{282.099}{311.300}{NewPXMI}{10.9091}{22} 
\glyphat{294.023}{311.300}{NewPXMI_gnu}{10.9091}{55} 
\wordat{305.259}{311.300}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{313.933}{311.300}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{335.030}{311.300}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{355.004}{311.300}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{363.772}{311.300}{zpl-Regular-lf-t1}{10.9090}{21.8651}{total}
\wordat{388.853}{311.300}{zpl-Regular-lf-t1}{10.9090}{24.5912}{error}
\glyphat{416.874}{311.300}{NewPXMI}{10.9091}{36} 
\glyphat{426.016}{311.300}{pxsys}{10.9091}{185} 
\glyphat{430.009}{311.300}{NewPXMI}{10.9091}{45} 
\glyphat{438.670}{311.300}{pxsys}{10.9091}{185} 
\wordat{442.445}{311.300}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{457.641}{311.300}{pxsys}{10.9091}{185} 
\wordat{461.416}{311.300}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{467.089}{311.300}{NewPXMI}{10.9091}{45} 
\glyphat{475.750}{311.300}{pxsys}{10.9091}{186} 
\glyphat{479.525}{311.300}{pxsys}{10.9091}{186} 
\glyphat{483.299}{315.260}{pxsys}{7.9701}{0} 
\glyphat{488.790}{315.260}{NewPXMI}{7.9701}{22} 
\glyphat{495.123}{311.300}{pxsys}{10.9091}{186} 
\wordat{502.111}{311.300}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{79.479}{295.982}{NewPXMI}{10.9091}{38} 
\glyphat{91.654}{295.982}{pxsys}{10.9091}{20} 
\glyphat{102.857}{295.982}{NewPXMI}{10.9091}{45} 
\glyphat{111.519}{295.982}{pxsys}{10.9091}{185} 
\wordat{115.294}{295.982}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{130.490}{295.982}{pxsys}{10.9091}{185} 
\wordat{134.264}{295.982}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{139.937}{295.982}{NewPXMI}{10.9091}{45} 
\glyphat{148.599}{295.982}{pxsys}{10.9091}{186} 
\glyphat{152.374}{295.982}{pxsys}{10.9091}{186} 
\glyphat{156.143}{299.942}{pxsys}{7.9701}{0} 
\wordat{161.475}{299.942}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{165.619}{299.942}{NewPXMI}{7.9701}{22} 
\glyphat{171.454}{299.942}{pxsys}{7.9701}{0} 
\wordat{176.786}{299.942}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{181.269}{295.982}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{271.283}{zpl-Bold-lf-t1}{10.9090}{21.8182}{11.5.}
\wordat{106.643}{271.283}{zpl-Bold-lf-t1}{10.9090}{8.4873}{A}
\wordat{117.857}{271.283}{zpl-Bold-lf-t1}{10.9090}{43.0364}{common}
\wordat{163.621}{271.283}{zpl-Bold-lf-t1}{10.9090}{28.3200}{factor}
\wordat{194.668}{271.283}{zpl-Bold-lf-t1}{10.9090}{10.3091}{of}
\wordat{207.705}{271.283}{zpl-Bold-lf-t1}{10.9090}{15.9709}{the}
\wordat{226.403}{271.283}{zpl-Bold-lf-t1}{10.9090}{30.2837}{initial}
\wordat{259.414}{271.283}{zpl-Bold-lf-t1}{10.9090}{23.3018}{term}
\wordat{285.443}{271.283}{zpl-Bold-lf-t1}{10.9090}{18.7855}{and}
\wordat{306.956}{271.283}{zpl-Bold-lf-t1}{10.9090}{15.9709}{the}
\wordat{325.654}{271.283}{zpl-Bold-lf-t1}{10.9090}{20.5964}{step}
\wordat{79.370}{253.206}{zpl-Regular-lf-t1}{10.9090}{15.3083}{Let}
\glyphat{97.625}{253.206}{NewPXMI}{10.9091}{60} 
\glyphat{106.301}{251.570}{NewPXMI}{7.9701}{67} 
\glyphat{112.964}{253.206}{pxmiaX}{10.9091}{61} 
\glyphat{123.731}{253.206}{NewPXMI}{10.9091}{48} 
\glyphat{131.542}{253.206}{pxsys}{10.9091}{184} 
\glyphat{141.709}{253.206}{NewPXMI}{10.9091}{64} 
\glyphat{147.415}{253.206}{NewPXMI}{10.9091}{67} 
\glyphat{154.735}{253.206}{pxsys}{10.9091}{20} 
\glyphat{165.939}{253.206}{NewPXMI}{10.9091}{45} 
\wordat{177.325}{253.206}{zpl-Regular-lf-t1}{10.9090}{13.6109}{for}
\wordat{193.663}{253.206}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\glyphat{202.150}{253.206}{pxsys}{10.9091}{20} 
\glyphat{213.245}{253.206}{NewPXMI}{10.9091}{67} 
\glyphat{220.794}{253.206}{NewPXMI_gnu}{10.9091}{53} 
}
\layer{
\glyphat{231.583}{253.206}{NewPXMI}{10.9091}{29} 
\wordat{240.746}{253.206}{zpl-Regular-lf-t1}{10.9090}{2.7027}{,}
\wordat{246.173}{253.206}{zpl-Regular-lf-t1}{10.9090}{22.1516}{with}
\glyphat{271.485}{253.206}{NewPXMI}{10.9091}{48} 
\glyphat{277.201}{253.206}{NewPXMI}{10.9091}{150} 
\glyphat{282.405}{253.206}{NewPXMI}{10.9091}{64} 
\wordat{290.727}{253.206}{zpl-Regular-lf-t1}{10.9090}{37.6544}{positive}
\wordat{331.106}{253.206}{zpl-Regular-lf-t1}{10.9090}{37.9680}{integers}
\wordat{371.798}{253.206}{zpl-Regular-lf-t1}{10.9090}{18.3029}{and}
\glyphat{393.051}{253.206}{NewPXMI}{10.9091}{29} 
\glyphat{405.247}{253.206}{pxsys}{10.9091}{21} 
\wordat{416.233}{253.206}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{421.687}{253.206}{zpl-Regular-lf-t1}{10.9090}{2.7027}{.}
\wordat{428.336}{253.206}{zpl-Regular-lf-t1}{10.9090}{26.3246}{Write}
\glyphat{458.155}{253.206}{NewPXMI}{10.9091}{54} 
\glyphat{467.188}{253.206}{pxmiaX}{10.9091}{61} 
\glyphat{477.519}{253.206}{pxsys}{10.9091}{185} 
\glyphat{481.730}{253.206}{NewPXMI}{10.9091}{48} 
\glyphat{487.446}{253.206}{NewPXMI}{10.9091}{150} 
\glyphat{492.650}{253.206}{NewPXMI}{10.9091}{64} 
\glyphat{498.246}{253.206}{pxsys}{10.9091}{186} 
\wordat{502.016}{253.206}{zpl-Regular-lf-t1}{10.9090}{2.7027}{.}
\wordat{508.665}{253.206}{zpl-Regular-lf-t1}{10.9090}{7.2433}{If}
\glyphat{80.134}{239.115}{NewPXMI}{10.9091}{54} 
\wordat{88.861}{239.115}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{99.389}{239.115}{zpl-Regular-lf-t1}{10.9090}{41.4109}{divisible}
\wordat{143.527}{239.115}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\wordat{158.025}{239.115}{zpl-Regular-lf-t1}{10.9090}{5.4545}{a}
\wordat{166.207}{239.115}{zpl-Regular-lf-t1}{10.9090}{28.8982}{prime}
\wordat{197.832}{239.115}{zpl-Regular-lf-t1}{10.9090}{35.0291}{square,}
\wordat{235.589}{239.115}{zpl-Regular-lf-t1}{10.9090}{12.3055}{no}
\wordat{250.621}{239.115}{zpl-Regular-lf-t1}{10.9090}{22.8327}{term}
\wordat{276.181}{239.115}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{286.709}{239.115}{zpl-Regular-lf-t1}{10.9090}{53.4218}{squarefree.}
\wordat{344.069}{239.115}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{362.854}{239.115}{zpl-Regular-lf-t1}{10.9090}{50.6946}{squarefree}
\glyphat{417.040}{239.115}{NewPXMI}{10.9091}{54} 
\wordat{425.767}{239.115}{zpl-Regular-lf-t1}{10.9090}{30.0655}{define}
\glyphat{212.113}{214.429}{NewPXMI}{10.9091}{25} 
\glyphat{221.146}{214.429}{pxsys}{10.9091}{185} 
\glyphat{225.357}{214.429}{NewPXMI}{10.9091}{48} 
\glyphat{231.073}{214.429}{NewPXMI}{10.9091}{150} 
\glyphat{236.277}{214.429}{NewPXMI}{10.9091}{64} 
\glyphat{241.873}{214.429}{pxsys}{10.9091}{186} 
\glyphat{248.669}{214.429}{pxmiaX}{10.9091}{61} 
\glyphat{259.003}{226.189}{txexs}{11.4873}{214} 
\glyphat{260.765}{200.894}{NewPXMI}{7.9701}{63} 
\put(265.144,200.894){\scalebox{0.7304}{$\nmid$}}
\glyphat{268.955}{200.894}{NewPXMI}{7.9701}{64} 
\glyphat{274.570}{214.429}{pxsys}{10.9091}{185} 
\wordat{278.345}{214.429}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{286.221}{214.429}{pxsys}{10.9091}{0} 
\glyphat{296.268}{214.429}{NewPXMI}{10.9091}{63} 
\glyphat{302.273}{218.934}{pxsys}{7.9701}{0} 
\wordat{307.605}{218.934}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{312.088}{214.429}{pxsys}{10.9091}{186} 
\glyphat{320.557}{226.189}{txexs}{11.4873}{214} 
\glyphat{322.642}{200.623}{NewPXMI}{7.9701}{63} 
\glyphat{327.026}{200.623}{pxsys}{7.9701}{106} 
\glyphat{329.895}{200.623}{NewPXMI}{7.9701}{54} 
\glyphat{317.920}{190.927}{NewPXMI}{7.9701}{63} 
\put(322.299,190.927){\scalebox{0.7304}{$\nmid$}}
\glyphat{326.110}{190.927}{NewPXMI}{7.9701}{64} 
\glyphat{330.198}{190.927}{pxsys}{7.9701}{157} 
\glyphat{334.614}{190.927}{NewPXMI}{7.9701}{54} 
\glyphat{339.001}{214.429}{pxsys}{10.9091}{185} 
\wordat{342.776}{214.429}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{350.652}{214.429}{pxsys}{10.9091}{0} 
\glyphat{360.699}{214.429}{NewPXMI}{10.9091}{63} 
\glyphat{366.704}{218.934}{pxsys}{7.9701}{0} 
\wordat{372.036}{218.934}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{376.519}{214.429}{pxsys}{10.9091}{186} 
\glyphat{380.468}{214.429}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{162.508}{zpl-Bold-lf-t1}{10.9090}{47.6619}{Corollary}
\wordat{129.759}{162.508}{zpl-Bold-lf-t1}{10.9090}{21.8182}{11.5.}
\wordat{156.486}{162.508}{zpl-Italic-lf-t1}{10.9090}{14.8255}{For}
\wordat{174.039}{162.508}{zpl-Italic-lf-t1}{10.9090}{43.7455}{squarefree}
\glyphat{221.276}{162.508}{NewPXMI}{10.9091}{54} 
\wordat{227.276}{162.508}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{232.730}{162.508}{zpl-Italic-lf-t1}{10.9090}{20.9127}{fixed}
\wordat{256.370}{162.508}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{265.086}{162.508}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{275.548}{162.508}{NewPXMI_gnu}{10.9091}{19} 
\glyphat{284.592}{162.508}{pxsys}{10.9091}{20} 
\wordat{295.577}{162.508}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{301.032}{162.508}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{306.705}{162.508}{NewPXMI}{10.9091}{29} 
\glyphat{318.901}{162.508}{pxsys}{10.9091}{21} 
\glyphat{330.105}{162.508}{NewPXMI}{10.9091}{45} 
\glyphat{338.682}{166.468}{NewPXMI_gnu}{7.9701}{19} 
\wordat{346.307}{162.508}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\wordat{365.398}{162.508}{zpl-Italic-lf-t1}{10.9090}{16.2000}{any}
\glyphat{384.652}{162.508}{NewPXMI_gnu}{10.9091}{17} 
\glyphat{393.412}{162.508}{NewPXMI_gnu}{10.9091}{55} 
\wordat{403.983}{162.508}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{409.438}{162.508}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{197.749}{142.857}{NewPXMI}{7.9701}{29} 
\glyphat{204.444}{142.857}{pxsys}{7.9701}{0} 
\wordat{209.776}{142.857}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{198.077}{140.555}{txexs}{11.4873}{213} 
}
\layer{
\glyphat{199.490}{115.559}{NewPXMI}{7.9701}{67} 
\glyphat{202.622}{115.559}{pxmiaX}{7.9701}{61} 
\wordat{207.954}{115.559}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{215.579}{128.795}{NewPXMI_gnu}{10.9091}{24} 
\wordat{222.244}{133.301}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{226.728}{128.795}{pxsys}{10.9091}{185} 
\glyphat{230.721}{128.795}{NewPXMI}{10.9091}{60} 
\glyphat{239.396}{127.159}{NewPXMI}{7.9701}{67} 
\glyphat{243.027}{128.795}{pxsys}{10.9091}{186} 
\glyphat{249.834}{128.795}{pxmiaX}{10.9091}{61} 
\glyphat{260.383}{128.795}{NewPXMI}{10.9091}{29} 
\glyphat{269.765}{128.795}{NewPXMI}{10.9091}{25} 
\glyphat{278.798}{128.795}{pxsys}{10.9091}{185} 
\glyphat{283.009}{128.795}{NewPXMI}{10.9091}{48} 
\glyphat{288.725}{128.795}{NewPXMI}{10.9091}{150} 
\glyphat{293.918}{128.795}{NewPXMI}{10.9091}{64} 
\glyphat{299.514}{128.795}{pxsys}{10.9091}{186} 
\glyphat{304.210}{137.555}{txexs}{11.4873}{0} 
\wordat{307.807}{128.795}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{315.683}{128.795}{pxsys}{10.9091}{184} 
\glyphat{325.622}{128.795}{NewPXMI}{10.9091}{36} 
\glyphat{334.361}{127.159}{NewPXMI_gnu}{7.9701}{19} 
\glyphat{339.000}{127.159}{NewPXMI}{7.9701}{150} 
\glyphat{341.391}{127.159}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{345.906}{128.795}{pxsys}{10.9091}{185} 
\glyphat{349.899}{128.795}{NewPXMI}{10.9091}{29} 
\glyphat{359.062}{133.301}{pxsys}{7.9701}{0} 
\wordat{364.394}{133.301}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{368.379}{133.301}{pxsys}{7.9701}{157} 
\wordat{372.237}{133.301}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{376.222}{133.301}{pxsys}{7.9701}{184} 
\glyphat{381.793}{133.301}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{386.308}{128.795}{pxsys}{10.9091}{186} 
\glyphat{390.312}{137.555}{txexs}{11.4873}{1} 
\glyphat{394.773}{128.795}{NewPXMI}{10.9091}{149} 
\wordat{78.705}{96.484}{zpl-Italic-lf-t1}{10.9090}{16.3636}{The}
\wordat{97.796}{96.484}{zpl-Italic-lf-t1}{10.9090}{22.4291}{main}
\wordat{122.952}{96.484}{zpl-Italic-lf-t1}{10.9090}{20.3891}{term}
\wordat{146.069}{96.484}{zpl-Italic-lf-t1}{10.9090}{27.0000}{agrees}
\wordat{175.796}{96.484}{zpl-Italic-lf-t1}{10.9090}{19.7237}{with}
\wordat{198.247}{96.484}{zpl-Italic-lf-t1}{10.9090}{17.2909}{that}
\wordat{218.265}{96.484}{zpl-Italic-lf-t1}{10.9090}{9.0982}{in}
\wordat{230.091}{96.484}{zpl-Italic-lf-t1}{10.9090}{28.4946}{Cheng}
\wordat{261.312}{96.484}{zpl-Italic-lf-t1}{10.9090}{3.6327}{[}
\wordat{264.945}{96.484}{zpl-Italic-lf-t1}{10.9090}{5.4546}{2}
\wordat{270.400}{96.484}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{275.854}{96.484}{zpl-Italic-lf-t1}{10.9090}{37.9091}{Theorem}
\wordat{316.491}{96.484}{zpl-Italic-lf-t1}{10.9090}{19.9964}{1.1].}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(282.159,714.109){\rule{13.372bp}{0.638bp}}
\put(271.742,672.255){\rule{14.836bp}{0.638bp}}
\put(326.672,664.736){\rule{42.197bp}{0.644bp}}
\put(175.743,640.366){\rule{5.455bp}{0.638bp}}
\put(419.038,640.415){\rule{9.382bp}{0.638bp}}
\put(239.240,510.112){\rule{8.880bp}{0.644bp}}
\put(354.287,517.776){\rule{20.193bp}{0.644bp}}
\put(343.406,412.177){\rule{20.193bp}{0.644bp}}
\put(353.834,358.329){\rule{18.131bp}{0.644bp}}
\put(198.226,319.873){\rule{9.251bp}{0.638bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(496.855,716.079){\hyperlink{sheet11}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(126.452,687.897){\hyperlink{sheet29}{\linkarea{\rule{26.538bp}{12.335bp}}}}
\put(378.522,687.897){\hyperlink{sheet27}{\linkarea{\rule{21.083bp}{12.335bp}}}}
\put(279.846,584.675){\hyperlink{sheet28}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(159.603,561.352){\hyperlink{sheet28}{\linkarea{\rule{21.083bp}{12.896bp}}}}
\put(465.500,547.877){\hyperlink{sheet27}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(450.919,437.118){\hyperlink{sheet28}{\linkarea{\rule{21.083bp}{12.335bp}}}}
\put(263.948,95.423){\hyperlink{sheet48}{\linkarea{\rule{7.447bp}{9.699bp}}}}
}}
\finishsheet
\startsheet{31}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{31}
\wordat{79.370}{751.561}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.625}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.0427}{The}
\wordat{131.395}{751.561}{zpl-Regular-lf-t1}{10.9090}{27.3551}{linear}
\wordat{161.477}{751.561}{zpl-Regular-lf-t1}{10.9090}{54.5592}{polynomial}
\glyphat{218.975}{751.561}{NewPXMI}{10.9091}{27} 
\glyphat{225.477}{751.561}{pxsys}{10.9091}{185} 
\glyphat{229.033}{751.561}{NewPXMI}{10.9091}{41} 
\glyphat{236.397}{751.561}{pxsys}{10.9091}{186} 
\glyphat{243.204}{751.561}{pxmiaX}{10.9091}{61} 
\glyphat{253.971}{751.561}{NewPXMI}{10.9091}{48} 
\glyphat{261.782}{751.561}{pxsys}{10.9091}{0} 
\glyphat{271.939}{751.561}{NewPXMI}{10.9091}{64} 
\glyphat{279.957}{751.561}{pxsys}{10.9091}{184} 
\glyphat{290.113}{751.561}{NewPXMI}{10.9091}{64} 
\glyphat{295.491}{751.561}{NewPXMI}{10.9091}{41} 
\wordat{305.578}{751.561}{zpl-Regular-lf-t1}{10.9090}{16.2320}{has}
\wordat{324.537}{751.561}{zpl-Regular-lf-t1}{10.9090}{30.3514}{height}
\wordat{357.615}{751.561}{zpl-Regular-lf-t1}{10.9090}{8.9028}{at}
\wordat{369.245}{751.561}{zpl-Regular-lf-t1}{10.9090}{23.3240}{most}
\glyphat{395.509}{751.561}{NewPXMI}{10.9091}{45} 
\glyphat{407.204}{751.561}{pxsys}{10.9091}{20} 
\glyphat{418.407}{751.561}{NewPXMI}{10.9091}{29} 
\wordat{427.566}{755.521}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{431.551}{755.521}{pxsys}{7.9701}{157} 
\glyphat{435.329}{755.521}{NewPXMI_gnu}{7.9701}{19} 
\wordat{440.227}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.6945}{.}
\wordat{446.856}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.8655}{For}
\glyphat{465.775}{751.561}{NewPXMI}{10.9091}{63} 
\put(474.802,751.561){\scalebox{0.9998}{$\nmid$}}
\glyphat{483.050}{751.561}{NewPXMI}{10.9091}{64} 
\wordat{491.372}{751.561}{zpl-Regular-lf-t1}{10.9090}{24.5312}{there}
\wordat{79.370}{737.470}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{90.686}{737.470}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{111.940}{737.470}{zpl-Regular-lf-t1}{10.9090}{20.0068}{root}
\wordat{135.307}{737.470}{zpl-Regular-lf-t1}{10.9090}{38.7229}{modulo}
\glyphat{177.725}{737.470}{NewPXMI}{10.9091}{63} 
\wordat{183.725}{741.430}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{188.208}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{196.843}{737.470}{zpl-Regular-lf-t1}{10.9090}{28.3523}{There}
\wordat{228.556}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.2889}{are}
\wordat{247.205}{737.470}{zpl-Regular-lf-t1}{10.9090}{24.3576}{none}
\wordat{274.934}{737.470}{zpl-Regular-lf-t1}{10.9090}{6.9434}{if}
\glyphat{285.565}{737.470}{NewPXMI}{10.9091}{63} 
\glyphat{295.481}{737.470}{pxsys}{10.9091}{106} 
\glyphat{302.998}{737.470}{NewPXMI}{10.9091}{64} 
\wordat{311.955}{737.470}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{334.485}{737.470}{NewPXMI}{10.9091}{63} 
\put(344.397,737.470){\scalebox{0.9998}{$\nmid$}}
\glyphat{353.528}{737.470}{NewPXMI}{10.9091}{48} 
\wordat{358.919}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{367.554}{737.470}{zpl-Regular-lf-t1}{10.9090}{7.4553}{If}
\glyphat{378.696}{737.470}{NewPXMI}{10.9091}{63} 
\wordat{384.696}{741.430}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{393.094}{737.470}{pxsys}{10.9091}{106} 
\glyphat{400.610}{737.470}{NewPXMI}{10.9091}{64} 
\wordat{409.570}{737.470}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{432.100}{737.470}{NewPXMI}{10.9091}{63} 
\glyphat{442.016}{737.470}{pxsys}{10.9091}{106} 
\glyphat{449.533}{737.470}{NewPXMI}{10.9091}{48} 
\wordat{454.919}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{461.228}{737.470}{zpl-Regular-lf-t1}{10.9090}{22.0654}{then}
\glyphat{486.989}{737.470}{NewPXMI}{10.9091}{63} 
\wordat{492.989}{741.430}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\put(501.387,737.470){\scalebox{0.9998}{$\nmid$}}
\glyphat{510.518}{737.470}{NewPXMI}{10.9091}{48} 
\wordat{79.370}{723.379}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{94.180}{723.379}{zpl-Regular-lf-t1}{10.9090}{72.9505}{squarefreeness}
\wordat{169.935}{723.379}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{183.275}{723.379}{NewPXMI}{10.9091}{54} 
\wordat{189.275}{723.379}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{194.872}{723.379}{zpl-Regular-lf-t1}{10.9090}{10.7935}{so}
\wordat{208.470}{723.379}{zpl-Regular-lf-t1}{10.9090}{26.8613}{again}
\wordat{238.135}{723.379}{zpl-Regular-lf-t1}{10.9090}{25.3145}{there}
\wordat{266.254}{723.379}{zpl-Regular-lf-t1}{10.9090}{15.2888}{are}
\wordat{284.335}{723.379}{zpl-Regular-lf-t1}{10.9090}{12.5516}{no}
\wordat{299.691}{723.379}{zpl-Regular-lf-t1}{10.9090}{27.5067}{roots.}
\wordat{331.359}{723.379}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{344.378}{723.379}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{362.771}{723.379}{zpl-Regular-lf-t1}{10.9090}{50.7292}{remaining}
\wordat{416.305}{723.379}{zpl-Regular-lf-t1}{10.9090}{20.5521}{case}
\glyphat{439.982}{723.379}{NewPXMI}{10.9091}{63} 
\glyphat{449.113}{723.379}{pxsys}{10.9091}{106} 
\glyphat{456.171}{723.379}{NewPXMI}{10.9091}{54} 
\wordat{464.968}{723.379}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{486.933}{723.379}{NewPXMI}{10.9091}{63} 
\wordat{492.933}{727.339}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\put(500.546,723.379){\scalebox{0.9998}{$\nmid$}}
\glyphat{508.892}{723.379}{NewPXMI}{10.9091}{64} 
\wordat{514.487}{723.379}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{79.370}{709.288}{zpl-Regular-lf-t1}{10.9090}{38.4980}{division}
\wordat{120.551}{709.288}{zpl-Regular-lf-t1}{10.9090}{11.5248}{by}
\glyphat{135.084}{709.288}{NewPXMI}{10.9091}{63} 
\wordat{143.764}{709.288}{zpl-Regular-lf-t1}{10.9090}{24.3112}{gives}
}
\layer{
\wordat{170.759}{709.288}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{178.777}{709.288}{zpl-Regular-lf-t1}{10.9090}{27.1336}{linear}
\wordat{208.594}{709.288}{zpl-Regular-lf-t1}{10.9090}{54.9086}{congruence}
\wordat{266.175}{709.288}{zpl-Regular-lf-t1}{10.9090}{21.9057}{with}
\wordat{290.753}{709.288}{zpl-Regular-lf-t1}{10.9090}{44.6452}{invertible}
\wordat{338.071}{709.288}{zpl-Regular-lf-t1}{10.9090}{25.0274}{slope}
\wordat{365.782}{709.288}{zpl-Regular-lf-t1}{10.9090}{37.2044}{modulo}
\glyphat{405.995}{709.288}{NewPXMI}{10.9091}{63} 
\wordat{411.995}{709.288}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{417.362}{709.288}{zpl-Regular-lf-t1}{10.9090}{27.4329}{hence}
\wordat{447.467}{709.288}{zpl-Regular-lf-t1}{10.9090}{33.0028}{exactly}
\glyphat{483.474}{709.288}{NewPXMI}{10.9091}{63} 
\wordat{492.154}{709.288}{zpl-Regular-lf-t1}{10.9090}{23.7552}{roots}
\wordat{79.370}{695.197}{zpl-Regular-lf-t1}{10.9090}{38.7229}{modulo}
\glyphat{121.671}{695.197}{NewPXMI}{10.9091}{63} 
\wordat{127.671}{699.157}{zpl-Regular-lf-t1}{7.9700}{3.9851}{2}
\wordat{132.154}{695.197}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{140.444}{695.197}{zpl-Regular-lf-t1}{10.9090}{15.1331}{All}
\wordat{158.826}{695.197}{zpl-Regular-lf-t1}{10.9090}{23.0557}{local}
\wordat{185.131}{695.197}{zpl-Regular-lf-t1}{10.9090}{32.8144}{factors}
\wordat{221.195}{695.197}{zpl-Regular-lf-t1}{10.9090}{15.2889}{are}
\wordat{239.733}{695.197}{zpl-Regular-lf-t1}{10.9090}{38.7675}{positive}
\wordat{281.749}{695.197}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{303.837}{695.197}{zpl-Regular-lf-t1}{10.9090}{23.2337}{their}
\wordat{330.320}{695.197}{zpl-Regular-lf-t1}{10.9090}{39.2348}{product}
\wordat{372.804}{695.197}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\glyphat{384.229}{695.197}{NewPXMI}{10.9091}{25} 
\glyphat{393.262}{695.197}{pxsys}{10.9091}{185} 
\glyphat{397.473}{695.197}{NewPXMI}{10.9091}{48} 
\glyphat{403.189}{695.197}{NewPXMI}{10.9091}{150} 
\glyphat{408.393}{695.197}{NewPXMI}{10.9091}{64} 
\glyphat{413.989}{695.197}{pxsys}{10.9091}{186} 
\wordat{417.760}{695.197}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{426.050}{695.197}{zpl-Regular-lf-t1}{10.9090}{31.1898}{Apply}
\wordat{460.489}{695.197}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{479.327}{695.197}{zpl-Regular-lf-t1}{10.9090}{36.5754}{relative}
\wordat{79.370}{681.105}{zpl-Regular-lf-t1}{10.9090}{40.2873}{estimate}
\wordat{122.385}{681.105}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{134.635}{681.105}{zpl-Regular-lf-t1}{10.9090}{43.3855}{Theorem}
\wordat{180.748}{681.105}{zpl-Regular-lf-t1}{10.9090}{13.6364}{1.1}
\wordat{194.385}{681.105}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(508.602,681.105){\scalebox{0.9998}{$\square$}}
\wordat{92.387}{658.307}{zpl-Regular-lf-t1}{10.9090}{47.9381}{Condition}
\wordat{142.241}{658.307}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{145.874}{658.307}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.1}
\wordat{164.965}{658.307}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{170.514}{658.307}{zpl-Regular-lf-t1}{10.9090}{40.8500}{excludes}
\wordat{213.288}{658.307}{zpl-Regular-lf-t1}{10.9090}{31.6558}{square}
\wordat{246.858}{658.307}{zpl-Regular-lf-t1}{10.9090}{37.9207}{divisors}
\wordat{286.692}{658.307}{zpl-Regular-lf-t1}{10.9090}{32.4897}{arising}
\wordat{321.096}{658.307}{zpl-Regular-lf-t1}{10.9090}{23.0603}{from}
\wordat{346.080}{658.307}{zpl-Regular-lf-t1}{10.9090}{32.8532}{primes}
\wordat{380.847}{658.307}{zpl-Regular-lf-t1}{10.9090}{40.6041}{dividing}
\wordat{423.365}{658.307}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{440.278}{658.307}{zpl-Regular-lf-t1}{10.9090}{19.3933}{step}
\wordat{461.596}{658.307}{zpl-Regular-lf-t1}{10.9090}{54.3098}{throughout}
\wordat{79.370}{644.216}{zpl-Regular-lf-t1}{10.9090}{15.2793}{the}
\wordat{97.385}{644.216}{zpl-Regular-lf-t1}{10.9090}{43.3639}{segment.}
\wordat{144.694}{644.216}{zpl-Regular-lf-t1}{10.9090}{7.2255}{It}
\wordat{154.644}{644.216}{zpl-Regular-lf-t1}{10.9090}{37.1519}{permits}
\wordat{194.531}{644.216}{zpl-Regular-lf-t1}{10.9090}{15.2793}{the}
\wordat{212.535}{644.216}{zpl-Regular-lf-t1}{10.9090}{24.0850}{error}
\glyphat{239.568}{644.216}{NewPXMI}{10.9091}{36} 
\glyphat{248.710}{644.216}{pxsys}{10.9091}{185} 
\glyphat{252.485}{653.817}{pxsys}{10.9091}{112} 
\glyphat{260.776}{644.216}{NewPXMI}{10.9091}{29} 
\wordat{271.761}{644.216}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{286.958}{644.216}{pxsys}{10.9091}{185} 
\wordat{290.732}{644.216}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{296.405}{644.216}{NewPXMI}{10.9091}{45} 
\glyphat{305.067}{644.216}{pxsys}{10.9091}{186} 
\glyphat{308.841}{644.216}{pxsys}{10.9091}{186} 
\wordat{315.342}{644.216}{zpl-Regular-lf-t1}{10.9090}{22.3958}{even}
\wordat{340.462}{644.216}{zpl-Regular-lf-t1}{10.9090}{12.2932}{on}
\wordat{355.491}{644.216}{zpl-Regular-lf-t1}{10.9090}{21.4695}{very}
\wordat{379.685}{644.216}{zpl-Regular-lf-t1}{10.9090}{24.7715}{short}
\wordat{407.192}{644.216}{zpl-Regular-lf-t1}{10.9090}{47.9847}{segments.}
\wordat{459.122}{644.216}{zpl-Regular-lf-t1}{10.9090}{18.2436}{The}
\wordat{480.090}{644.216}{zpl-Regular-lf-t1}{10.9090}{35.8115}{present}
\wordat{79.370}{630.125}{zpl-Regular-lf-t1}{10.9090}{42.5392}{corollary}
\wordat{124.593}{630.125}{zpl-Regular-lf-t1}{10.9090}{18.8267}{also}
\wordat{146.103}{630.125}{zpl-Regular-lf-t1}{10.9090}{30.4156}{allows}
\wordat{179.202}{630.125}{zpl-Regular-lf-t1}{10.9090}{24.6426}{these}
\wordat{206.528}{630.125}{zpl-Regular-lf-t1}{10.9090}{32.8532}{primes}
\wordat{242.064}{630.125}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\wordat{253.963}{630.125}{zpl-Regular-lf-t1}{10.9090}{36.3171}{exclude}
\wordat{292.964}{630.125}{zpl-Regular-lf-t1}{10.9090}{24.9312}{some}
\wordat{320.579}{630.125}{zpl-Regular-lf-t1}{10.9090}{36.0498}{indices.}
\wordat{360.552}{630.125}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\wordat{378.962}{630.125}{zpl-Regular-lf-t1}{10.9090}{42.5392}{example,}
\glyphat{424.406}{630.125}{NewPXMI}{10.9091}{25} 
\glyphat{433.439}{630.125}{pxsys}{10.9091}{185} 
\wordat{437.213}{630.125}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{442.995}{630.125}{NewPXMI}{10.9091}{150} 
\wordat{447.762}{630.125}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{453.217}{630.125}{pxsys}{10.9091}{186} 
\glyphat{460.013}{630.125}{pxmiaX}{10.9091}{61} 
\glyphat{470.671}{630.125}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{476.431}{630.125}{pxsys}{10.9091}{185} 
\wordat{480.206}{630.125}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
}
\layer{
\glyphat{485.661}{630.125}{pxsys}{10.9091}{186} 
\glyphat{489.435}{630.125}{pxsys}{10.9091}{157} 
\wordat{494.715}{630.125}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{500.172}{630.125}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{505.539}{630.125}{zpl-Regular-lf-t1}{10.9090}{10.3702}{so}
\wordat{79.370}{616.034}{zpl-Regular-lf-t1}{10.9090}{26.7927}{using}
\glyphat{109.217}{616.034}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{114.977}{616.034}{pxsys}{10.9091}{185} 
\wordat{118.752}{616.034}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{124.206}{616.034}{pxsys}{10.9091}{186} 
\wordat{130.708}{616.034}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{147.170}{616.034}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{165.192}{616.034}{zpl-Regular-lf-t1}{10.9090}{35.6618}{density}
\wordat{203.581}{616.034}{zpl-Regular-lf-t1}{10.9090}{31.0364}{would}
\wordat{237.345}{616.034}{zpl-Regular-lf-t1}{10.9090}{46.6582}{introduce}
\wordat{286.730}{616.034}{zpl-Regular-lf-t1}{10.9090}{11.8036}{an}
\wordat{301.261}{616.034}{zpl-Regular-lf-t1}{10.9090}{24.1091}{error}
\wordat{328.097}{616.034}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{340.414}{616.034}{zpl-Regular-lf-t1}{10.9090}{26.3018}{order}
\glyphat{369.661}{616.034}{NewPXMI}{10.9091}{29} 
\wordat{378.825}{616.034}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{586.106}{zpl-Bold-lf-t1}{11.9550}{14.9440}{12.}
\wordat{100.531}{586.106}{zpl-Bold-lf-t1}{11.9550}{25.9787}{Very}
\wordat{129.498}{586.106}{zpl-Bold-lf-t1}{11.9550}{28.1904}{short}
\wordat{160.677}{586.106}{zpl-Bold-lf-t1}{11.9550}{51.1324}{segments}
\wordat{78.825}{565.041}{zpl-Regular-lf-t1}{10.9090}{15.5026}{We}
\wordat{97.047}{565.041}{zpl-Regular-lf-t1}{10.9090}{30.6434}{return}
\wordat{130.409}{565.041}{zpl-Regular-lf-t1}{10.9090}{9.4507}{to}
\wordat{142.579}{565.041}{zpl-Regular-lf-t1}{10.9090}{15.3710}{the}
\glyphat{160.880}{565.041}{NewPXMI}{10.9091}{65} 
\wordat{168.495}{565.041}{zpl-Regular-lf-t1}{10.9090}{28.2423}{forms}
\wordat{199.456}{565.041}{zpl-Regular-lf-t1}{10.9090}{9.5713}{in}
\wordat{211.742}{565.041}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{215.375}{565.041}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.7}
\wordat{234.466}{565.041}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{238.098}{565.041}{zpl-Regular-lf-t1}{10.9090}{5.4818}{\char21{}}
\wordat{243.580}{565.041}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{247.213}{565.041}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.8}
\wordat{266.304}{565.041}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{269.936}{565.041}{zpl-Regular-lf-t1}{10.9090}{2.7409}{.}
\wordat{276.613}{565.041}{zpl-Regular-lf-t1}{10.9090}{23.9556}{Here}
\wordat{303.287}{565.041}{zpl-Regular-lf-t1}{10.9090}{13.9567}{we}
\wordat{319.963}{565.041}{zpl-Regular-lf-t1}{10.9090}{27.4201}{count}
\wordat{350.091}{565.041}{zpl-Regular-lf-t1}{10.9090}{15.3710}{the}
\wordat{368.181}{565.041}{zpl-Regular-lf-t1}{10.9090}{34.2285}{indices}
\wordat{405.129}{565.041}{zpl-Regular-lf-t1}{10.9090}{42.6815}{removed}
\wordat{450.529}{565.041}{zpl-Regular-lf-t1}{10.9090}{11.8298}{by}
\wordat{465.078}{565.041}{zpl-Regular-lf-t1}{10.9090}{50.8275}{individual}
\wordat{79.370}{550.950}{zpl-Regular-lf-t1}{10.9090}{23.4131}{large}
\wordat{105.263}{550.950}{zpl-Regular-lf-t1}{10.9090}{28.3203}{prime}
\wordat{136.075}{550.950}{zpl-Regular-lf-t1}{10.9090}{38.8615}{squares.}
\wordat{178.785}{550.950}{zpl-Regular-lf-t1}{10.9090}{20.4196}{This}
\wordat{201.685}{550.950}{zpl-Regular-lf-t1}{10.9090}{45.1264}{preserves}
\wordat{249.291}{550.950}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{266.760}{550.950}{zpl-Regular-lf-t1}{10.9090}{33.3878}{divisor}
\wordat{302.633}{550.950}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{319.869}{550.950}{NewPXMI}{10.9091}{29} 
\wordat{331.510}{550.950}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{343.325}{550.950}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{346.958}{550.950}{zpl-Regular-lf-t1}{10.9090}{13.6364}{4.3}
\wordat{360.594}{550.950}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{364.226}{550.950}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{369.432}{550.950}{zpl-Regular-lf-t1}{10.9090}{29.2183}{which}
\wordat{401.131}{550.950}{zpl-Regular-lf-t1}{10.9090}{18.4632}{was}
\wordat{422.075}{550.950}{zpl-Regular-lf-t1}{10.9090}{16.8061}{lost}
\wordat{441.361}{550.950}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{453.174}{550.950}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{470.654}{550.950}{zpl-Regular-lf-t1}{10.9090}{45.2546}{harmonic}
\wordat{79.370}{536.859}{zpl-Regular-lf-t1}{10.9090}{20.8364}{sum}
\wordat{102.934}{536.859}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{115.185}{536.859}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{118.817}{536.859}{zpl-Regular-lf-t1}{10.9090}{24.5455}{11.13}
\wordat{143.363}{536.859}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\wordat{79.370}{512.068}{zpl-Bold-lf-t1}{10.9090}{21.8182}{12.1.}
\wordat{106.643}{512.068}{zpl-Bold-lf-t1}{10.9090}{19.3964}{The}
\wordat{128.766}{512.068}{zpl-Bold-lf-t1}{10.9090}{23.6291}{joint}
\wordat{155.123}{512.068}{zpl-Bold-lf-t1}{10.9090}{31.5164}{record}
\wordat{189.366}{512.068}{zpl-Bold-lf-t1}{10.9090}{18.7855}{and}
\wordat{210.879}{512.068}{zpl-Bold-lf-t1}{10.9090}{5.4545}{a}
\wordat{219.061}{512.068}{zpl-Bold-lf-t1}{10.9090}{62.6292}{finite-period}
\wordat{284.418}{512.068}{zpl-Bold-lf-t1}{10.9090}{41.8036}{estimate}
\wordat{78.945}{493.992}{zpl-Regular-lf-t1}{10.9090}{11.6769}{At}
\glyphat{93.467}{493.992}{NewPXMI}{10.9091}{67} 
\wordat{100.487}{493.992}{zpl-Regular-lf-t1}{10.9090}{30.2459}{define}
\wordat{133.466}{493.992}{zpl-Regular-lf-t1}{10.9090}{5.4873}{a}
\wordat{141.685}{493.992}{zpl-Regular-lf-t1}{10.9090}{31.3324}{record}
\glyphat{175.754}{493.992}{pxsys}{10.9091}{82} 
\glyphat{184.318}{493.992}{pxsys}{10.9091}{185} 
\glyphat{188.201}{493.992}{NewPXMI}{10.9091}{67} 
\glyphat{192.489}{493.992}{pxsys}{10.9091}{186} 
\wordat{198.997}{493.992}{zpl-Regular-lf-t1}{10.9090}{38.8938}{indexed}
\wordat{240.623}{493.992}{zpl-Regular-lf-t1}{10.9090}{11.8415}{by}
\wordat{255.198}{493.992}{zpl-Regular-lf-t1}{10.9090}{15.3863}{the}
\wordat{273.317}{493.992}{zpl-Regular-lf-t1}{10.9090}{36.4684}{primes.}
\wordat{313.747}{493.992}{zpl-Regular-lf-t1}{10.9090}{11.9293}{Its}
\glyphat{328.737}{493.992}{NewPXMI}{10.9091}{63} 
\wordat{334.737}{493.992}{zpl-Regular-lf-t1}{10.9090}{55.2898}{-coordinate}
\wordat{392.759}{493.992}{zpl-Regular-lf-t1}{10.9090}{7.8468}{is}
\glyphat{403.450}{493.992}{NewPXMI}{10.9091}{67} 
\wordat{410.770}{493.992}{zpl-Regular-lf-t1}{10.9090}{22.2545}{mod}
}
\layer{
\glyphat{436.385}{493.992}{NewPXMI}{10.9091}{63} 
\wordat{442.380}{497.952}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{449.597}{493.992}{zpl-Regular-lf-t1}{10.9090}{6.8481}{if}
\wordat{459.178}{493.992}{zpl-Regular-lf-t1}{10.9090}{17.9763}{this}
\wordat{479.887}{493.992}{zpl-Regular-lf-t1}{10.9090}{36.0185}{residue}
\wordat{79.370}{479.901}{zpl-Regular-lf-t1}{10.9090}{38.1777}{belongs}
\wordat{120.441}{479.901}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\glyphat{132.707}{479.901}{NewPXMI}{10.9091}{42} 
\glyphat{141.543}{478.265}{NewPXMI}{7.9701}{63} 
\wordat{149.316}{479.901}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{171.048}{479.901}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{181.897}{479.901}{zpl-Regular-lf-t1}{10.9090}{31.2231}{empty}
\wordat{216.013}{479.901}{zpl-Regular-lf-t1}{10.9090}{51.4637}{otherwise.}
\wordat{271.905}{479.901}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{285.024}{479.901}{zpl-Regular-lf-t1}{10.9090}{48.3591}{particular}
\wordat{336.277}{479.901}{zpl-Regular-lf-t1}{10.9090}{6.8655}{it}
\wordat{346.035}{479.901}{zpl-Regular-lf-t1}{10.9090}{41.6939}{specifies}
\wordat{390.622}{479.901}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{409.116}{479.901}{zpl-Regular-lf-t1}{10.9090}{16.8912}{full}
\wordat{428.900}{479.901}{zpl-Regular-lf-t1}{10.9090}{13.6754}{set}
\wordat{445.457}{479.901}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{458.131}{479.901}{zpl-Regular-lf-t1}{10.9090}{34.7393}{indices}
\glyphat{496.094}{479.901}{NewPXMI}{10.9091}{56} 
\wordat{502.564}{479.901}{zpl-Regular-lf-t1}{10.9090}{13.3416}{hit}
\wordat{79.370}{465.810}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\glyphat{91.912}{465.810}{NewPXMI}{10.9091}{63} 
\wordat{97.912}{465.810}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{103.787}{465.810}{zpl-Regular-lf-t1}{10.9090}{24.7026}{since}
\wordat{131.516}{465.810}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{150.143}{465.810}{zpl-Regular-lf-t1}{10.9090}{28.6639}{forms}
\wordat{181.823}{465.810}{zpl-Regular-lf-t1}{10.9090}{15.2889}{are}
\wordat{200.138}{465.810}{zpl-Regular-lf-t1}{10.9090}{37.0093}{known.}
\wordat{241.966}{465.810}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{261.383}{465.810}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{279.999}{465.810}{zpl-Regular-lf-t1}{10.9090}{62.5687}{independent}
\wordat{345.594}{465.810}{zpl-Regular-lf-t1}{10.9090}{31.2676}{model}
\wordat{379.877}{465.810}{zpl-Regular-lf-t1}{10.9090}{20.6077}{take}
\wordat{403.500}{465.810}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{412.091}{465.810}{zpl-Regular-lf-t1}{10.9090}{40.3698}{uniform}
\glyphat{455.594}{465.810}{NewPXMI}{10.9091}{67} 
\glyphat{459.684}{464.174}{NewPXMI}{7.9701}{63} 
\wordat{467.596}{465.810}{zpl-Regular-lf-t1}{10.9090}{22.2545}{mod}
\glyphat{493.211}{465.810}{NewPXMI}{10.9091}{63} 
\wordat{499.208}{469.770}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{506.714}{465.810}{zpl-Regular-lf-t1}{10.9090}{9.1912}{at}
\wordat{79.370}{451.719}{zpl-Regular-lf-t1}{10.9090}{21.8946}{each}
\wordat{103.995}{451.719}{zpl-Regular-lf-t1}{10.9090}{31.6571}{prime,}
\wordat{138.382}{451.719}{zpl-Regular-lf-t1}{10.9090}{70.3794}{independently}
\wordat{211.491}{451.719}{zpl-Regular-lf-t1}{10.9090}{13.7483}{for}
\wordat{227.980}{451.719}{zpl-Regular-lf-t1}{10.9090}{41.1794}{different}
\wordat{271.890}{451.719}{zpl-Regular-lf-t1}{10.9090}{36.2872}{primes,}
\wordat{310.907}{451.719}{zpl-Regular-lf-t1}{10.9090}{18.4875}{and}
\wordat{332.125}{451.719}{zpl-Regular-lf-t1}{10.9090}{23.4998}{form}
\glyphat{358.355}{451.719}{pxsys}{10.9091}{82} 
\glyphat{366.918}{455.679}{pxsys}{7.9701}{3} 
\wordat{373.248}{451.719}{zpl-Regular-lf-t1}{10.9090}{11.7827}{by}
\wordat{387.761}{451.719}{zpl-Regular-lf-t1}{10.9090}{15.3098}{the}
\wordat{405.801}{451.719}{zpl-Regular-lf-t1}{10.9090}{24.9631}{same}
\wordat{433.494}{451.719}{zpl-Regular-lf-t1}{10.9090}{19.4158}{rule}
\wordat{455.639}{451.719}{zpl-Regular-lf-t1}{10.9090}{26.8196}{using}
\glyphat{485.303}{451.719}{NewPXMI}{10.9091}{67} 
\glyphat{489.393}{450.083}{NewPXMI}{7.9701}{63} 
\wordat{497.006}{451.719}{zpl-Regular-lf-t1}{10.9090}{9.0199}{at}
\glyphat{509.085}{451.719}{NewPXMI}{10.9091}{63} 
\wordat{515.085}{451.719}{zpl-Regular-lf-t1}{10.9090}{2.7300}{.}
\wordat{78.945}{437.628}{zpl-Regular-lf-t1}{10.9090}{14.7770}{All}
\wordat{96.449}{437.628}{zpl-Regular-lf-t1}{10.9090}{27.9894}{forms}
\wordat{127.166}{437.628}{zpl-Regular-lf-t1}{10.9090}{8.9749}{at}
\wordat{138.868}{437.628}{zpl-Regular-lf-t1}{10.9090}{17.4608}{one}
\wordat{159.067}{437.628}{zpl-Regular-lf-t1}{10.9090}{28.7826}{prime}
\wordat{190.577}{437.628}{zpl-Regular-lf-t1}{10.9090}{16.3634}{use}
\wordat{209.667}{437.628}{zpl-Regular-lf-t1}{10.9090}{15.2334}{the}
\wordat{227.628}{437.628}{zpl-Italic-lf-t1}{10.9090}{21.7309}{same}
\glyphat{252.198}{437.628}{NewPXMI}{10.9091}{67} 
\glyphat{256.288}{435.992}{NewPXMI}{7.9701}{63} 
\wordat{261.170}{437.628}{zpl-Regular-lf-t1}{10.9090}{2.7164}{.}
\wordat{267.831}{437.628}{zpl-Regular-lf-t1}{10.9090}{18.1888}{The}
\wordat{288.747}{437.628}{zpl-Regular-lf-t1}{10.9090}{30.5320}{model}
\wordat{322.006}{437.628}{zpl-Regular-lf-t1}{10.9090}{16.3634}{has}
\wordat{341.096}{437.628}{zpl-Regular-lf-t1}{10.9090}{24.8058}{finite}
\wordat{368.640}{437.628}{zpl-Regular-lf-t1}{10.9090}{37.9857}{support}
\wordat{409.353}{437.628}{zpl-Regular-lf-t1}{10.9090}{32.1075}{almost}
\wordat{444.188}{437.628}{zpl-Regular-lf-t1}{10.9090}{29.5867}{surely}
\wordat{472.623}{437.628}{zpl-Regular-lf-t1}{10.9090}{2.7164}{,}
\wordat{478.077}{437.628}{zpl-Regular-lf-t1}{10.9090}{37.8336}{because}
\glyphat{79.370}{431.582}{txexs}{11.4873}{205} 
\glyphat{88.893}{421.006}{NewPXMI}{7.9701}{63} 
\glyphat{95.593}{423.537}{txmiaSTbb}{11.4873}{80} 
\glyphat{101.969}{423.537}{pxsys}{10.9091}{185} 
\glyphat{105.853}{423.537}{NewPXMI}{10.9091}{67} 
\glyphat{109.948}{421.901}{NewPXMI}{7.9701}{63} 
\glyphat{119.017}{423.537}{pxsys}{10.9091}{50} 
\glyphat{129.577}{423.537}{NewPXMI}{10.9091}{42} 
\glyphat{138.411}{421.901}{NewPXMI}{7.9701}{63} 
\glyphat{143.293}{423.537}{pxsys}{10.9091}{186} 
\glyphat{151.257}{423.537}{pxmiaX}{10.9091}{61} 
\glyphat{162.740}{431.582}{txexs}{11.4873}{205} 
\glyphat{172.263}{421.006}{NewPXMI}{7.9701}{63} 
\glyphat{179.072}{423.537}{NewPXMI}{10.9091}{68} 
\glyphat{185.376}{421.901}{NewPXMI}{7.9701}{63} 
}
\layer{
\glyphat{190.258}{423.537}{pxsys}{10.9091}{157} 
\glyphat{195.865}{423.537}{NewPXMI}{10.9091}{63} 
\wordat{201.865}{427.497}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{210.765}{423.537}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{222.492}{423.537}{pxsys}{10.9091}{49} 
\wordat{232.287}{423.537}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{241.512}{423.537}{zpl-Regular-lf-t1}{10.9090}{22.9778}{Both}
\wordat{268.050}{423.537}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{287.200}{423.537}{zpl-Regular-lf-t1}{10.9090}{35.1510}{sample}
\wordat{325.912}{423.537}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{348.311}{423.537}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{367.461}{423.537}{zpl-Regular-lf-t1}{10.9090}{31.2676}{model}
\wordat{402.290}{423.537}{zpl-Regular-lf-t1}{10.9090}{21.6982}{thus}
\wordat{427.548}{423.537}{zpl-Regular-lf-t1}{10.9090}{30.6667}{define}
\wordat{461.776}{423.537}{zpl-Regular-lf-t1}{10.9090}{54.5570}{probability}
\wordat{79.370}{409.446}{zpl-Regular-lf-t1}{10.9090}{46.5899}{measures}
\wordat{129.510}{409.446}{zpl-Regular-lf-t1}{10.9090}{12.5516}{on}
\wordat{145.600}{409.446}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{164.739}{409.446}{zpl-Regular-lf-t1}{10.9090}{48.1143}{countable}
\wordat{216.402}{409.446}{zpl-Regular-lf-t1}{10.9090}{13.6754}{set}
\wordat{233.616}{409.446}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{246.947}{409.446}{zpl-Regular-lf-t1}{10.9090}{25.4036}{finite}
\wordat{275.889}{409.446}{zpl-Regular-lf-t1}{10.9090}{39.2793}{records.}
\wordat{321.555}{409.446}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{340.850}{409.446}{zpl-Regular-lf-t1}{10.9090}{36.7311}{include}
\wordat{381.120}{409.446}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{396.709}{409.446}{zpl-Regular-lf-t1}{10.9090}{25.4036}{finite}
\wordat{425.651}{409.446}{zpl-Regular-lf-t1}{10.9090}{35.7186}{choices}
\wordat{464.919}{409.446}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{478.238}{409.446}{zpl-Regular-lf-t1}{10.9090}{37.6658}{marked}
\wordat{79.370}{395.355}{zpl-Regular-lf-t1}{10.9090}{33.2261}{classes}
\wordat{115.345}{395.355}{zpl-Regular-lf-t1}{10.9090}{10.4708}{or}
\wordat{128.575}{395.355}{zpl-Regular-lf-t1}{10.9090}{35.2290}{blanks,}
\wordat{166.563}{395.355}{zpl-Regular-lf-t1}{10.9090}{43.0181}{allowing}
\wordat{212.341}{395.355}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{220.653}{395.355}{zpl-Regular-lf-t1}{10.9090}{27.6179}{blank}
\wordat{251.031}{395.355}{zpl-Regular-lf-t1}{10.9090}{22.8777}{even}
\wordat{276.657}{395.355}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{288.607}{395.355}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{296.919}{395.355}{zpl-Regular-lf-t1}{10.9090}{29.4761}{prime}
\wordat{329.155}{395.355}{zpl-Regular-lf-t1}{10.9090}{22.7776}{with}
\glyphat{354.801}{395.355}{NewPXMI}{10.9091}{68} 
\glyphat{361.105}{393.718}{NewPXMI}{7.9701}{63} 
\glyphat{369.054}{395.355}{pxmiaX}{10.9091}{61} 
\glyphat{379.745}{395.355}{NewPXMI}{10.9091}{63} 
\wordat{385.747}{399.315}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{390.230}{395.355}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{397.029}{395.355}{zpl-Regular-lf-t1}{10.9090}{21.2531}{This}
\wordat{421.041}{395.355}{zpl-Regular-lf-t1}{10.9090}{54.1787}{convention}
\wordat{477.980}{395.355}{zpl-Regular-lf-t1}{10.9090}{37.9218}{permits}
\wordat{79.370}{381.264}{zpl-Regular-lf-t1}{10.9090}{42.6655}{arbitrary}
\wordat{124.763}{381.264}{zpl-Regular-lf-t1}{10.9090}{51.3273}{coordinate}
\wordat{178.817}{381.264}{zpl-Regular-lf-t1}{10.9090}{42.9164}{erasures.}
\wordat{92.387}{367.173}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{111.172}{367.173}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{119.660}{367.173}{pxsys}{10.9091}{20} 
\glyphat{131.409}{367.173}{NewPXMI}{10.9091}{54} 
\glyphat{140.431}{367.173}{pxsys}{10.9091}{20} 
\wordat{151.416}{367.173}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{159.598}{367.173}{zpl-Regular-lf-t1}{10.9090}{12.3055}{on}
\wordat{174.631}{367.173}{zpl-Regular-lf-t1}{10.9090}{17.8691}{this}
\wordat{195.227}{367.173}{zpl-Regular-lf-t1}{10.9090}{13.4073}{set}
\wordat{211.362}{367.173}{zpl-Regular-lf-t1}{10.9090}{16.6909}{put}
\glyphat{212.145}{333.503}{NewPXMI}{10.9091}{26} 
\glyphat{219.079}{331.867}{NewPXMI}{7.9701}{29} 
\glyphat{226.272}{333.503}{pxsys}{10.9091}{185} 
\glyphat{230.810}{333.503}{NewPXMI}{10.9091}{54} 
\glyphat{236.810}{333.503}{pxsys}{10.9091}{186} 
\glyphat{243.617}{333.503}{pxmiaX}{10.9091}{61} 
\glyphat{253.944}{353.696}{txexs}{11.4873}{12} 
\glyphat{253.944}{346.801}{txexs}{11.4873}{12} 
\glyphat{253.944}{339.907}{txexs}{11.4873}{12} 
\glyphat{253.944}{333.012}{txexs}{11.4873}{12} 
\glyphat{253.944}{326.117}{txexs}{11.4873}{12} 
\glyphat{261.775}{345.263}{txexs}{11.4873}{213} 
\wordat{256.606}{320.152}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{260.591}{320.152}{pxsys}{7.9701}{20} 
\glyphat{266.481}{320.152}{NewPXMI}{7.9701}{67} 
\glyphat{269.781}{320.152}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{275.447}{320.152}{NewPXMI}{7.9701}{29} 
\glyphat{284.724}{333.503}{NewPXMI}{10.9091}{54} 
\glyphat{290.724}{333.503}{pxsys}{10.9091}{185} 
\glyphat{294.499}{333.503}{pxsys}{10.9091}{82} 
\glyphat{303.062}{333.503}{pxsys}{10.9091}{185} 
\glyphat{306.946}{333.503}{NewPXMI}{10.9091}{67} 
\glyphat{311.233}{333.503}{pxsys}{10.9091}{186} 
\glyphat{315.008}{333.503}{pxsys}{10.9091}{186} 
\glyphat{321.204}{333.503}{pxsys}{10.9091}{0} 
\glyphat{331.142}{333.503}{NewPXMI}{10.9091}{29} 
\glyphat{342.134}{333.503}{txmiaSTbb}{11.4873}{69} 
\glyphat{349.905}{333.503}{NewPXMI}{10.9091}{54} 
\glyphat{355.905}{333.503}{pxsys}{10.9091}{185} 
\glyphat{359.680}{333.503}{pxsys}{10.9091}{82} 
\glyphat{368.244}{338.008}{pxsys}{7.9701}{3} 
\glyphat{371.843}{333.503}{pxsys}{10.9091}{186} 
\glyphat{375.617}{353.696}{txexs}{11.4873}{12} 
\glyphat{375.617}{346.801}{txexs}{11.4873}{12} 
\glyphat{375.617}{339.907}{txexs}{11.4873}{12} 
\glyphat{375.617}{333.012}{txexs}{11.4873}{12} 
\glyphat{375.617}{326.117}{txexs}{11.4873}{12} 
}
\layer{
\glyphat{380.272}{333.503}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{299.835}{zpl-Regular-lf-t1}{10.9090}{18.3166}{The}
\wordat{100.073}{299.835}{zpl-Regular-lf-t1}{10.9090}{53.2976}{supremum}
\wordat{156.095}{299.835}{zpl-Regular-lf-t1}{10.9090}{9.6179}{of}
\glyphat{168.486}{299.835}{NewPXMI}{10.9091}{26} 
\glyphat{175.420}{298.199}{NewPXMI}{7.9701}{29} 
\glyphat{182.613}{299.835}{pxsys}{10.9091}{185} 
\glyphat{187.151}{299.835}{NewPXMI}{10.9091}{54} 
\glyphat{193.151}{299.835}{pxsys}{10.9091}{186} 
\glyphat{196.926}{299.835}{pxsys}{10.9091}{157} 
\glyphat{202.424}{299.835}{NewPXMI}{10.9091}{29} 
\wordat{214.310}{299.835}{zpl-Regular-lf-t1}{10.9090}{7.8234}{is}
\wordat{224.858}{299.835}{zpl-Regular-lf-t1}{10.9090}{21.4897}{total}
\wordat{249.072}{299.835}{zpl-Regular-lf-t1}{10.9090}{43.3953}{variation}
\wordat{295.192}{299.835}{zpl-Regular-lf-t1}{10.9090}{39.8502}{distance}
\wordat{337.756}{299.835}{zpl-Regular-lf-t1}{10.9090}{9.5522}{in}
\wordat{350.032}{299.835}{zpl-Regular-lf-t1}{10.9090}{15.3405}{the}
\wordat{368.097}{299.835}{zpl-Regular-lf-t1}{10.9090}{53.2648}{convention}
\wordat{424.087}{299.835}{zpl-Regular-lf-t1}{10.9090}{17.7600}{sup}
\glyphat{442.006}{296.360}{NewPXMI}{7.9701}{22} 
\glyphat{450.156}{299.835}{pxsys}{10.9091}{106} 
\glyphat{453.538}{299.835}{NewPXMI_gnu}{10.9091}{25} 
\glyphat{459.298}{299.835}{pxsys}{10.9091}{185} 
\glyphat{463.291}{299.835}{NewPXMI}{10.9091}{22} 
\glyphat{471.276}{299.835}{pxsys}{10.9091}{186} 
\glyphat{477.461}{299.835}{pxsys}{10.9091}{0} 
\glyphat{487.389}{299.835}{NewPXMI_gnu}{10.9091}{25} 
\glyphat{493.154}{303.795}{pxsys}{7.9701}{48} 
\glyphat{496.163}{299.835}{pxsys}{10.9091}{185} 
\glyphat{500.156}{299.835}{NewPXMI}{10.9091}{22} 
\glyphat{508.141}{299.835}{pxsys}{10.9091}{186} 
\glyphat{511.916}{299.835}{pxsys}{10.9091}{106} 
\wordat{515.079}{299.835}{zpl-Regular-lf-t1}{10.9090}{2.7355}{.}
\wordat{79.370}{285.744}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{92.589}{285.744}{zpl-Regular-lf-t1}{10.9090}{48.3592}{particular}
\wordat{143.942}{285.744}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{162.535}{285.744}{zpl-Regular-lf-t1}{10.9090}{44.2421}{indicator}
\wordat{209.782}{285.744}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{222.556}{285.744}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{241.150}{285.744}{zpl-Regular-lf-t1}{10.9090}{31.2121}{empty}
\wordat{275.366}{285.744}{zpl-Regular-lf-t1}{10.9090}{31.7684}{record}
\wordat{310.128}{285.744}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\glyphat{338.501}{285.744}{NewPXMI}{10.9091}{26} 
\glyphat{345.435}{284.108}{NewPXMI}{7.9701}{29} 
\glyphat{352.628}{285.744}{pxsys}{10.9091}{185} 
\glyphat{357.166}{285.744}{NewPXMI}{10.9091}{54} 
\glyphat{363.166}{285.744}{pxsys}{10.9091}{186} 
\glyphat{370.344}{285.744}{pxmiaX}{10.9091}{61} 
\glyphat{381.046}{285.744}{pxsys}{10.9091}{106} 
\glyphat{384.537}{285.744}{NewPXMI}{10.9091}{35} 
\glyphat{396.537}{285.744}{pxsys}{10.9091}{0} 
\glyphat{406.617}{285.744}{NewPXMI}{10.9091}{29} 
\glyphat{415.781}{285.744}{pxmiaX}{10.9091}{83} 
\glyphat{424.530}{285.744}{pxsys}{10.9091}{106} 
\wordat{430.694}{285.744}{zpl-Regular-lf-t1}{10.9090}{29.7098}{under}
\wordat{463.398}{285.744}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{467.031}{285.744}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.1}
\wordat{486.122}{285.744}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{489.755}{285.744}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{497.277}{285.744}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{79.370}{271.653}{zpl-Regular-lf-t1}{10.9090}{57.2631}{comparison}
\wordat{139.368}{271.653}{zpl-Regular-lf-t1}{10.9090}{9.6946}{of}
\wordat{151.798}{271.653}{zpl-Regular-lf-t1}{10.9090}{15.4628}{the}
\wordat{169.996}{271.653}{zpl-Regular-lf-t1}{10.9090}{36.1644}{records}
\wordat{208.896}{271.653}{zpl-Regular-lf-t1}{10.9090}{53.8992}{themselves}
\wordat{265.530}{271.653}{zpl-Regular-lf-t1}{10.9090}{28.3999}{needs}
\wordat{296.665}{271.653}{zpl-Regular-lf-t1}{10.9090}{12.4408}{no}
\wordat{311.841}{271.653}{zpl-Regular-lf-t1}{10.9090}{63.2188}{admissibility}
\wordat{377.795}{271.653}{zpl-Regular-lf-t1}{10.9090}{49.2890}{condition,}
\wordat{429.820}{271.653}{zpl-Regular-lf-t1}{10.9090}{24.4846}{since}
\wordat{457.039}{271.653}{zpl-Regular-lf-t1}{10.9090}{21.4295}{they}
\wordat{481.193}{271.653}{zpl-Regular-lf-t1}{10.9090}{34.7085}{inspect}
\wordat{79.370}{257.562}{zpl-Regular-lf-t1}{10.9090}{21.2727}{only}
\glyphat{103.697}{257.562}{NewPXMI}{10.9091}{63} 
\put(112.724,257.562){\scalebox{0.9998}{$\nmid$}}
\glyphat{120.972}{257.562}{NewPXMI}{10.9091}{64} 
\glyphat{126.590}{255.926}{NewPXMI}{7.9701}{56} 
\wordat{129.702}{257.562}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{236.019}{zpl-Bold-lf-t1}{10.9090}{59.1091}{Proposition}
\wordat{141.195}{236.019}{zpl-Bold-lf-t1}{10.9090}{19.3964}{12.1}
\wordat{163.295}{236.019}{zpl-Regular-lf-t1}{10.9090}{30.0034}{(Short}
\wordat{196.014}{236.019}{zpl-Regular-lf-t1}{10.9090}{48.8013}{segments,}
\wordat{247.531}{236.019}{zpl-Regular-lf-t1}{10.9090}{16.8250}{full}
\wordat{267.060}{236.019}{zpl-Regular-lf-t1}{10.9090}{35.3458}{record)}
\wordat{302.406}{236.019}{zpl-Bold-lf-t1}{10.9090}{2.7709}{.}
\wordat{310.087}{236.019}{zpl-Italic-lf-t1}{10.9090}{15.0627}{For}
\wordat{327.865}{236.019}{zpl-Italic-lf-t1}{10.9090}{16.4592}{any}
\wordat{347.029}{236.019}{zpl-Italic-lf-t1}{10.9090}{30.9233}{integer}
\glyphat{380.992}{236.019}{NewPXMI}{10.9091}{73} 
\glyphat{389.414}{236.019}{pxsys}{10.9091}{21} 
\wordat{400.399}{236.019}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{408.560}{236.019}{zpl-Italic-lf-t1}{10.9090}{15.3952}{put}
\glyphat{427.103}{236.019}{NewPXMI}{10.9091}{34} 
\glyphat{437.749}{234.383}{NewPXMI}{7.9701}{73} 
\glyphat{445.215}{236.019}{pxmiaX}{10.9091}{61} 
\glyphat{455.543}{244.064}{txexs}{11.4873}{206} 
\glyphat{466.637}{233.488}{NewPXMI}{7.9701}{63} 
\glyphat{471.021}{233.488}{pxsys}{7.9701}{20} 
\glyphat{477.070}{233.488}{NewPXMI}{7.9701}{73} 
\glyphat{483.651}{236.019}{NewPXMI}{10.9091}{63} 
}
\layer{
\wordat{489.651}{239.979}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{494.134}{236.019}{zpl-Italic-lf-t1}{10.9090}{2.7709}{.}
\wordat{500.840}{236.019}{zpl-Italic-lf-t1}{10.9090}{15.0627}{For}
\glyphat{79.588}{221.928}{NewPXMI}{10.9091}{29} 
\glyphat{91.784}{221.928}{pxsys}{10.9091}{21} 
\wordat{102.770}{221.928}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{108.224}{221.928}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{181.357}{199.165}{zpl-Regular-lf-t1}{10.9090}{17.7600}{sup}
\wordat{177.971}{188.625}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{181.956}{188.625}{pxsys}{7.9701}{20} 
\glyphat{188.324}{188.625}{NewPXMI}{7.9701}{54} 
\glyphat{192.708}{188.625}{pxsys}{7.9701}{20} 
\wordat{198.518}{188.625}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{204.375}{199.165}{NewPXMI}{10.9091}{26} 
\glyphat{211.309}{197.529}{NewPXMI}{7.9701}{29} 
\glyphat{218.502}{199.165}{pxsys}{10.9091}{185} 
\glyphat{223.040}{199.165}{NewPXMI}{10.9091}{54} 
\glyphat{229.040}{199.165}{pxsys}{10.9091}{186} 
\glyphat{235.847}{199.165}{pxsys}{10.9091}{20} 
\glyphat{247.269}{199.165}{NewPXMI}{10.9091}{34} 
\glyphat{257.911}{197.529}{NewPXMI}{7.9701}{73} 
\glyphat{264.771}{199.165}{pxsys}{10.9091}{184} 
\glyphat{274.709}{199.165}{NewPXMI}{10.9091}{65} 
\glyphat{282.346}{218.755}{txexs}{11.4873}{32} 
\wordat{293.141}{206.551}{zpl-Regular-lf-t1}{10.9090}{10.9091}{32}
\glyphat{304.268}{206.551}{NewPXMI}{10.9091}{29} 
\glyphat{288.481}{191.682}{NewPXMI}{10.9091}{73} 
\wordat{295.692}{191.682}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{313.026}{191.682}{NewPXMI}{10.9091}{73} 
\glyphat{322.039}{199.165}{pxsys}{10.9091}{184} 
\wordat{332.957}{207.451}{zpl-Regular-lf-t1}{10.9090}{16.3637}{256}
\glyphat{349.320}{217.052}{pxsys}{10.9091}{112} 
\glyphat{357.611}{207.451}{NewPXMI}{10.9091}{29} 
\wordat{368.596}{207.451}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{383.793}{207.451}{pxsys}{10.9091}{185} 
\wordat{387.567}{207.451}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{393.240}{207.451}{NewPXMI}{10.9091}{45} 
\glyphat{401.902}{207.451}{pxsys}{10.9091}{186} 
\wordat{356.117}{191.682}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{373.353}{191.682}{NewPXMI}{10.9091}{29} 
\glyphat{407.098}{218.755}{txexs}{11.4873}{33} 
\glyphat{414.392}{199.165}{NewPXMI}{10.9091}{149} 
\wordat{490.636}{199.165}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(12.1)}
\wordat{79.370}{161.468}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.963}{161.468}{zpl-Regular-lf-t1}{10.9090}{30.2125}{Retain}
\wordat{143.720}{161.468}{zpl-Regular-lf-t1}{10.9090}{20.8473}{only}
\wordat{167.122}{161.468}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{184.666}{161.468}{zpl-Regular-lf-t1}{10.9090}{32.8532}{primes}
\wordat{220.074}{161.468}{zpl-Regular-lf-t1}{10.9090}{12.8719}{up}
\wordat{235.501}{161.468}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\glyphat{247.595}{161.468}{NewPXMI}{10.9091}{73} 
\wordat{252.984}{161.468}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{259.538}{161.468}{zpl-Regular-lf-t1}{10.9090}{23.3490}{Over}
\wordat{285.442}{161.468}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{293.342}{161.468}{zpl-Regular-lf-t1}{10.9090}{16.2288}{full}
\wordat{312.126}{161.468}{zpl-Regular-lf-t1}{10.9090}{31.2495}{period}
\wordat{345.931}{161.468}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{357.883}{161.468}{zpl-Regular-lf-t1}{10.9090}{30.2660}{length}
\glyphat{391.139}{161.468}{NewPXMI}{10.9091}{34} 
\glyphat{401.786}{159.831}{NewPXMI}{7.9701}{73} 
\wordat{408.775}{161.468}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{426.319}{161.468}{zpl-Regular-lf-t1}{10.9090}{37.9100}{Chinese}
\wordat{466.784}{161.468}{zpl-Regular-lf-t1}{10.9090}{49.3386}{remainder}
\wordat{79.370}{147.377}{zpl-Regular-lf-t1}{10.9090}{41.2266}{theorem}
\wordat{124.647}{147.377}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\wordat{154.023}{147.377}{zpl-Regular-lf-t1}{10.9090}{34.3499}{exactly}
\wordat{192.434}{147.377}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{212.085}{147.377}{zpl-Regular-lf-t1}{10.9090}{39.2348}{product}
\wordat{255.370}{147.377}{zpl-Regular-lf-t1}{10.9090}{17.6924}{law}
\wordat{277.124}{147.377}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{290.955}{147.377}{zpl-Regular-lf-t1}{10.9090}{23.2337}{their}
\wordat{318.239}{147.377}{zpl-Regular-lf-t1}{10.9090}{59.8536}{coordinates.}
\wordat{386.004}{147.377}{zpl-Regular-lf-t1}{10.9090}{8.6570}{A}
\wordat{398.712}{147.377}{zpl-Regular-lf-t1}{10.9090}{22.0097}{final}
\wordat{424.783}{147.377}{zpl-Regular-lf-t1}{10.9090}{54.5459}{incomplete}
\wordat{483.379}{147.377}{zpl-Regular-lf-t1}{10.9090}{32.5250}{period}
\wordat{79.370}{133.286}{zpl-Regular-lf-t1}{10.9090}{54.2073}{contributes}
\wordat{136.305}{133.286}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{148.043}{133.286}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\glyphat{174.814}{133.286}{NewPXMI}{10.9091}{34} 
\glyphat{185.460}{131.649}{NewPXMI}{7.9701}{73} 
\wordat{192.623}{133.286}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\wordat{204.754}{133.286}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{222.776}{133.286}{zpl-Regular-lf-t1}{10.9090}{58.1128}{discrepancy}
\wordat{283.616}{133.286}{zpl-Regular-lf-t1}{10.9090}{37.9855}{because}
\wordat{324.329}{133.286}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{332.816}{133.286}{pxsys}{10.9091}{20} 
\glyphat{344.554}{133.286}{NewPXMI}{10.9091}{54} 
\glyphat{353.587}{133.286}{pxsys}{10.9091}{20} 
\wordat{364.572}{133.286}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{370.027}{133.286}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{119.195}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{113.162}{119.195}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{133.157}{119.195}{zpl-Regular-lf-t1}{10.9090}{15.6672}{tail}
\wordat{153.220}{119.195}{zpl-Regular-lf-t1}{10.9090}{16.7577}{use}
\glyphat{174.482}{119.195}{NewPXMI_gnu}{10.9091}{39} 
\glyphat{181.475}{119.195}{pxsys}{10.9091}{185} 
\glyphat{185.795}{119.195}{NewPXMI}{10.9091}{72} 
\glyphat{191.795}{119.195}{pxsys}{10.9091}{186} 
\glyphat{200.915}{119.195}{pxmiaX}{10.9091}{61} 
}
\layer{
\glyphat{213.560}{127.240}{txexs}{11.4873}{205} 
\glyphat{223.083}{116.663}{NewPXMI}{7.9701}{63} 
\glyphat{227.467}{116.663}{pxsys}{7.9701}{20} 
\glyphat{233.675}{116.663}{NewPXMI}{7.9701}{72} 
\wordat{240.375}{119.195}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{257.720}{119.195}{NewPXMI}{10.9091}{63} 
\glyphat{269.066}{119.195}{pxsys}{10.9091}{20} 
\glyphat{282.910}{119.195}{NewPXMI}{10.9091}{72} 
\wordat{290.720}{119.195}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{307.739}{119.195}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\wordat{313.194}{119.195}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{324.922}{119.195}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{345.697}{119.195}{zpl-Regular-lf-t1}{10.9090}{34.3610}{integer}
\wordat{384.453}{119.195}{zpl-Regular-lf-t1}{10.9090}{52.7321}{arguments}
\wordat{441.569}{119.195}{zpl-Regular-lf-t1}{10.9090}{18.2265}{this}
\wordat{464.191}{119.195}{zpl-Regular-lf-t1}{10.9090}{35.7297}{follows}
\wordat{504.316}{119.195}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{79.370}{103.108}{zpl-Regular-lf-t1}{10.9090}{50.3621}{induction.}
\wordat{137.566}{103.108}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{151.820}{103.108}{zpl-Regular-lf-t1}{10.9090}{37.5880}{passing}
\wordat{193.436}{103.108}{zpl-Regular-lf-t1}{10.9090}{24.0016}{from}
\glyphat{221.681}{103.108}{NewPXMI}{10.9091}{60} 
\wordat{234.741}{103.108}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{248.361}{103.108}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{254.034}{103.108}{NewPXMI}{10.9091}{60} 
\wordat{267.093}{103.108}{zpl-Regular-lf-t1}{10.9090}{16.7577}{use}
\glyphat{288.796}{111.868}{txexs}{11.4873}{0} 
\wordat{292.394}{107.952}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{296.538}{107.952}{NewPXMI}{7.9701}{60} 
\glyphat{294.546}{99.345}{NewPXMI}{7.9701}{60} 
\glyphat{303.367}{111.868}{txexs}{11.4873}{1} 
\glyphat{312.488}{103.108}{pxsys}{10.9091}{20} 
\wordat{325.273}{103.108}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{330.731}{107.068}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{334.875}{107.068}{NewPXMI}{7.9701}{60} 
\wordat{341.972}{103.108}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{352.587}{103.108}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{366.841}{103.108}{zpl-Regular-lf-t1}{10.9090}{37.5879}{passing}
\wordat{408.457}{103.108}{zpl-Regular-lf-t1}{10.9090}{24.0015}{from}
\glyphat{436.704}{103.108}{NewPXMI}{10.9091}{60} 
\glyphat{448.879}{103.108}{pxsys}{10.9091}{184} 
\wordat{459.329}{103.108}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{468.808}{103.108}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{482.428}{103.108}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{488.101}{103.108}{NewPXMI}{10.9091}{60} 
\glyphat{500.275}{103.108}{pxsys}{10.9091}{184} 
\wordat{510.726}{103.108}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{79.370}{87.874}{zpl-Regular-lf-t1}{10.9090}{16.7577}{use}
\glyphat{100.622}{96.634}{txexs}{11.4873}{0} 
\wordat{104.219}{92.718}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{108.363}{92.718}{NewPXMI}{7.9701}{60} 
\glyphat{114.963}{92.718}{pxsys}{7.9701}{184} 
\wordat{120.295}{92.718}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{111.030}{84.110}{NewPXMI}{7.9701}{60} 
\glyphat{124.510}{96.634}{txexs}{11.4873}{1} 
\glyphat{133.004}{87.874}{pxsys}{10.9091}{20} 
\wordat{145.168}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{150.619}{91.834}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{154.763}{91.834}{NewPXMI}{7.9701}{60} 
\wordat{161.861}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{168.426}{87.874}{zpl-Regular-lf-t1}{10.9090}{24.7026}{since}
\wordat{196.712}{87.874}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{215.884}{87.874}{zpl-Regular-lf-t1}{10.9090}{35.2290}{middle}
\wordat{254.685}{87.874}{zpl-Regular-lf-t1}{10.9090}{43.8081}{binomial}
\wordat{302.065}{87.874}{zpl-Regular-lf-t1}{10.9090}{49.9392}{coefficient}
\wordat{355.576}{87.874}{zpl-Regular-lf-t1}{10.9090}{31.7795}{occurs}
\wordat{390.938}{87.874}{zpl-Regular-lf-t1}{10.9090}{29.1980}{twice.}
\wordat{426.612}{87.874}{zpl-Regular-lf-t1}{10.9090}{23.7790}{Each}
\wordat{453.963}{87.874}{zpl-Regular-lf-t1}{10.9090}{29.4761}{prime}
\wordat{487.022}{87.874}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{500.308}{87.874}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(260.558,653.817){\rule{9.382bp}{0.638bp}}
\put(288.154,201.800){\rule{30.265bp}{0.644bp}}
\put(357.393,217.052){\rule{9.382bp}{0.638bp}}
\put(332.957,201.800){\rule{72.716bp}{0.644bp}}
}

\pdfbookmark[1]{12 Very short segments}{heading12}
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(179.752,679.875){\hyperlink{sheet3}{\linkarea{\rule{15.629bp}{10.201bp}}}}
\put(144.878,654.944){\hyperlink{sheet27}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(214.378,561.678){\hyperlink{sheet28}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(246.216,561.678){\hyperlink{sheet28}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(345.961,547.587){\hyperlink{sheet11}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(117.821,533.496){\hyperlink{sheet30}{\linkarea{\rule{26.538bp}{12.334bp}}}}
\put(466.035,282.381){\hyperlink{sheet27}{\linkarea{\rule{21.083bp}{12.334bp}}}}
}}
\finishsheet
\startsheet{32}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{32}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.370}{751.561}{zpl-Regular-lf-t1}{10.9090}{68.9778}{corresponding}
\wordat{150.924}{751.561}{zpl-Regular-lf-t1}{10.9090}{45.2226}{open-left,}
\wordat{198.755}{751.561}{zpl-Regular-lf-t1}{10.9090}{56.4267}{closed-right}
\wordat{257.759}{751.561}{zpl-Regular-lf-t1}{10.9090}{36.5522}{interval}
\wordat{296.887}{751.561}{zpl-Regular-lf-t1}{10.9090}{34.9807}{divides}
\wordat{334.445}{751.561}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{352.020}{751.561}{zpl-Regular-lf-t1}{10.9090}{44.2069}{indicated}
\wordat{398.804}{751.561}{zpl-Regular-lf-t1}{10.9090}{42.0901}{binomial}
\wordat{443.471}{751.561}{zpl-Regular-lf-t1}{10.9090}{50.6535}{coefficient.}
\wordat{498.005}{751.561}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{79.370}{737.470}{zpl-Regular-lf-t1}{10.9090}{27.4691}{result}
\wordat{109.566}{737.470}{zpl-Regular-lf-t1}{10.9090}{35.0182}{follows}
\wordat{147.312}{737.470}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{163.774}{737.470}{zpl-Regular-lf-t1}{10.9090}{18.1637}{real}
\glyphat{185.210}{737.470}{NewPXMI}{10.9091}{72} 
\wordat{193.937}{737.470}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\wordat{208.436}{737.470}{zpl-Regular-lf-t1}{10.9090}{30.6655}{taking}
\wordat{241.828}{737.470}{zpl-Regular-lf-t1}{10.9090}{33.6873}{integer}
\wordat{278.243}{737.470}{zpl-Regular-lf-t1}{10.9090}{27.2291}{parts.}
\wordat{309.410}{737.470}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\glyphat{328.305}{737.470}{NewPXMI}{10.9091}{69} 
\glyphat{337.337}{737.470}{pxsys}{10.9091}{21} 
\wordat{348.323}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{356.505}{737.470}{zpl-Regular-lf-t1}{10.9090}{17.8691}{this}
\wordat{377.101}{737.470}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\glyphat{211.640}{717.966}{txexs}{11.4873}{213} 
\glyphat{204.808}{692.970}{NewPXMI}{7.9701}{69} 
\glyphat{209.359}{692.970}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{215.105}{692.970}{NewPXMI}{7.9701}{63} 
\glyphat{219.489}{692.970}{pxsys}{7.9701}{20} 
\wordat{225.299}{692.970}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{229.364}{692.970}{NewPXMI}{7.9701}{69} 
\wordat{236.761}{714.491}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{254.106}{714.491}{NewPXMI}{10.9091}{63} 
\glyphat{243.354}{698.277}{NewPXMI}{10.9091}{63} 
\wordat{249.354}{701.430}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{264.329}{706.206}{pxsys}{10.9091}{20} 
\wordat{276.834}{713.591}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{276.616}{698.722}{NewPXMI}{10.9091}{69} 
\glyphat{284.139}{706.206}{NewPXMI}{10.9091}{150} 
\glyphat{310.721}{717.966}{txexs}{11.4873}{213} 
\glyphat{311.321}{693.464}{NewPXMI}{7.9701}{63} 
\glyphat{315.872}{693.464}{NewPXMI_gnu}{7.9701}{55} 
\glyphat{321.618}{693.464}{NewPXMI}{7.9701}{73} 
\glyphat{328.063}{706.206}{NewPXMI}{10.9091}{63} 
\glyphat{334.063}{710.711}{pxsys}{7.9701}{0} 
\wordat{339.395}{710.711}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{346.908}{706.206}{pxsys}{10.9091}{20} 
\wordat{371.492}{713.591}{zpl-Regular-lf-t1}{10.9090}{5.4546}{8}
\glyphat{359.414}{698.722}{NewPXMI}{10.9091}{73} 
\wordat{366.625}{698.722}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{383.959}{698.722}{NewPXMI}{10.9091}{73} 
\wordat{79.370}{669.659}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\wordat{93.868}{669.659}{zpl-Regular-lf-t1}{10.9090}{46.0582}{summing}
\wordat{142.654}{669.659}{zpl-Regular-lf-t1}{10.9090}{20.9455}{over}
\wordat{166.326}{669.659}{zpl-Regular-lf-t1}{10.9090}{32.5964}{dyadic}
\wordat{201.650}{669.659}{zpl-Regular-lf-t1}{10.9090}{44.6509}{intervals.}
\wordat{92.387}{655.568}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\glyphat{110.793}{655.568}{NewPXMI}{10.9091}{73} 
\glyphat{119.444}{655.568}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{130.342}{655.568}{NewPXMI}{10.9091}{63} 
\glyphat{139.364}{655.568}{pxsys}{10.9091}{20} 
\glyphat{150.350}{665.169}{pxsys}{10.9091}{112} 
\glyphat{158.641}{655.568}{NewPXMI}{10.9091}{29} 
\wordat{167.804}{655.568}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{172.904}{655.568}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{190.244}{655.568}{zpl-Regular-lf-t1}{10.9090}{28.4806}{actual}
\wordat{221.066}{655.568}{zpl-Regular-lf-t1}{10.9090}{37.3648}{number}
\wordat{260.783}{655.568}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{272.522}{655.568}{zpl-Regular-lf-t1}{10.9090}{33.3770}{indices}
\wordat{308.251}{655.568}{zpl-Regular-lf-t1}{10.9090}{12.8184}{hit}
\wordat{323.410}{655.568}{zpl-Regular-lf-t1}{10.9090}{11.5355}{by}
\wordat{337.287}{655.568}{zpl-Regular-lf-t1}{10.9090}{17.1803}{one}
\wordat{356.819}{655.568}{zpl-Regular-lf-t1}{10.9090}{23.0069}{form}
\wordat{382.168}{655.568}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{392.164}{655.568}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{403.336}{655.568}{zpl-Regular-lf-t1}{10.9090}{23.1352}{most}
\glyphat{429.036}{655.568}{NewPXMI}{10.9091}{29} 
\glyphat{438.200}{655.568}{pxsys}{10.9091}{157} 
\glyphat{443.807}{655.568}{NewPXMI}{10.9091}{63} 
\wordat{449.807}{659.528}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{455.870}{655.568}{pxsys}{10.9091}{184} 
\wordat{464.750}{655.568}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{473.237}{655.568}{pxsys}{10.9091}{20} 
\wordat{484.212}{655.568}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{489.885}{655.568}{NewPXMI}{10.9091}{29} 
\glyphat{499.048}{655.568}{pxsys}{10.9091}{157} 
\glyphat{504.655}{655.568}{NewPXMI}{10.9091}{63} 
\wordat{510.659}{659.528}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{515.142}{655.568}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{79.370}{641.477}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{92.845}{641.477}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{111.695}{641.477}{zpl-Regular-lf-t1}{10.9090}{34.0495}{model,}
}
\layer{
\wordat{149.127}{641.477}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{164.416}{641.477}{zpl-Regular-lf-t1}{10.9090}{34.1942}{primes}
\wordat{201.870}{641.477}{zpl-Regular-lf-t1}{10.9090}{28.6973}{above}
\glyphat{234.145}{641.477}{NewPXMI}{10.9091}{73} 
\wordat{242.786}{641.477}{zpl-Regular-lf-t1}{10.9090}{22.8332}{have}
\wordat{268.879}{641.477}{zpl-Regular-lf-t1}{10.9090}{21.8540}{total}
\wordat{293.983}{641.477}{zpl-Regular-lf-t1}{10.9090}{54.5570}{probability}
\wordat{351.800}{641.477}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{364.830}{641.477}{zpl-Regular-lf-t1}{10.9090}{17.8481}{any}
\wordat{385.927}{641.477}{zpl-Regular-lf-t1}{10.9090}{13.3416}{hit}
\wordat{402.518}{641.477}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{414.958}{641.477}{zpl-Regular-lf-t1}{10.9090}{24.0905}{most}
\glyphat{442.513}{641.477}{NewPXMI}{10.9091}{65} 
\glyphat{449.230}{649.522}{txexs}{11.4873}{205} 
\glyphat{458.752}{638.946}{NewPXMI}{7.9701}{63} 
\glyphat{463.303}{638.946}{NewPXMI_gnu}{7.9701}{55} 
\glyphat{469.049}{638.946}{NewPXMI}{7.9701}{73} 
\glyphat{475.630}{641.477}{NewPXMI}{10.9091}{63} 
\glyphat{481.630}{645.437}{pxsys}{7.9701}{0} 
\wordat{486.962}{645.437}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{491.446}{641.477}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{499.736}{641.477}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{79.370}{624.836}{zpl-Regular-lf-t1}{10.9090}{15.5240}{the}
\wordat{97.607}{624.836}{zpl-Regular-lf-t1}{10.9090}{34.9788}{sample}
\wordat{135.298}{624.836}{zpl-Regular-lf-t1}{10.9090}{34.0265}{primes}
\glyphat{172.370}{624.836}{NewPXMI}{10.9091}{63} 
\glyphat{181.632}{624.836}{NewPXMI_gnu}{10.9091}{55} 
\wordat{192.203}{624.836}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{212.919}{624.836}{pxsys}{10.9091}{185} 
\glyphat{217.021}{624.836}{NewPXMI}{10.9091}{73} 
\glyphat{222.737}{624.836}{NewPXMI}{10.9091}{150} 
\glyphat{227.496}{634.437}{pxsys}{10.9091}{112} 
\glyphat{235.787}{624.836}{NewPXMI}{10.9091}{29} 
\glyphat{244.951}{624.836}{pxsys}{10.9091}{186} 
\wordat{248.725}{624.836}{zpl-Regular-lf-t1}{10.9090}{2.7682}{,}
\wordat{254.217}{624.836}{zpl-Regular-lf-t1}{10.9090}{16.6756}{use}
\wordat{273.606}{624.836}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{277.239}{624.836}{zpl-Regular-lf-t1}{10.9090}{13.6364}{4.3}
\wordat{290.875}{624.836}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{297.226}{624.836}{zpl-Regular-lf-t1}{10.9090}{13.9406}{for}
\wordat{313.891}{624.836}{zpl-Regular-lf-t1}{10.9090}{22.2008}{each}
\wordat{338.804}{624.836}{zpl-Regular-lf-t1}{10.9090}{26.5967}{form.}
\wordat{369.343}{624.836}{zpl-Regular-lf-t1}{10.9090}{41.8328}{Deleting}
\wordat{413.888}{624.836}{zpl-Regular-lf-t1}{10.9090}{15.5240}{the}
\wordat{432.125}{624.836}{zpl-Regular-lf-t1}{10.9090}{24.2714}{large}
\wordat{459.109}{624.836}{zpl-Regular-lf-t1}{10.9090}{56.7921}{coordinates}
\wordat{79.370}{610.745}{zpl-Regular-lf-t1}{10.9090}{38.0755}{changes}
\wordat{120.161}{610.745}{zpl-Regular-lf-t1}{10.9090}{15.0498}{the}
\wordat{137.927}{610.745}{zpl-Regular-lf-t1}{10.9090}{16.5312}{test}
\wordat{157.185}{610.745}{zpl-Regular-lf-t1}{10.9090}{20.9216}{only}
\wordat{180.822}{610.745}{zpl-Regular-lf-t1}{10.9090}{26.5895}{when}
\wordat{210.138}{610.745}{zpl-Regular-lf-t1}{10.9090}{5.3673}{a}
\wordat{218.221}{610.745}{zpl-Regular-lf-t1}{10.9090}{50.5060}{coordinate}
\wordat{271.443}{610.745}{zpl-Regular-lf-t1}{10.9090}{7.6752}{is}
\wordat{281.834}{610.745}{zpl-Regular-lf-t1}{10.9090}{15.5543}{hit,}
\wordat{300.115}{610.745}{zpl-Regular-lf-t1}{10.9090}{18.1736}{and}
\wordat{321.005}{610.745}{zpl-Regular-lf-t1}{10.9090}{11.5826}{by}
\wordat{335.303}{610.745}{zpl-Regular-lf-t1}{10.9090}{8.8667}{at}
\wordat{346.886}{610.745}{zpl-Regular-lf-t1}{10.9090}{23.2296}{most}
\wordat{372.831}{610.745}{zpl-Regular-lf-t1}{10.9090}{19.9340}{one.}
\wordat{396.705}{610.745}{zpl-Regular-lf-t1}{10.9090}{17.9696}{The}
\wordat{417.390}{610.745}{zpl-Regular-lf-t1}{10.9090}{21.0826}{total}
\wordat{441.189}{610.745}{zpl-Regular-lf-t1}{10.9090}{21.2007}{cost,}
\wordat{465.105}{610.745}{zpl-Regular-lf-t1}{10.9090}{24.9256}{apart}
\wordat{492.747}{610.745}{zpl-Regular-lf-t1}{10.9090}{23.1544}{from}
\wordat{79.370}{596.654}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{97.875}{596.654}{zpl-Regular-lf-t1}{10.9090}{57.5614}{large-prime}
\wordat{158.340}{596.654}{zpl-Regular-lf-t1}{10.9090}{23.2894}{term}
\wordat{184.534}{596.654}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{197.147}{596.654}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{200.780}{596.654}{zpl-Regular-lf-t1}{10.9090}{19.0909}{12.1}
\wordat{219.871}{596.654}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{223.503}{596.654}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{229.234}{596.654}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{240.094}{596.654}{zpl-Regular-lf-t1}{10.9090}{21.6870}{thus}
\wordat{264.685}{596.654}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{276.780}{596.654}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\wordat{303.766}{596.654}{zpl-Regular-lf-t1}{10.9090}{10.9091}{24}
\glyphat{314.893}{596.654}{NewPXMI}{10.9091}{65} 
\glyphat{320.010}{596.654}{NewPXMI}{10.9091}{29} 
\glyphat{329.173}{596.654}{pxsys}{10.9091}{157} 
\glyphat{334.453}{596.654}{pxsys}{10.9091}{185} 
\glyphat{338.555}{596.654}{NewPXMI}{10.9091}{73} 
\wordat{345.766}{596.654}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{363.101}{596.654}{NewPXMI}{10.9091}{73} 
\glyphat{368.490}{596.654}{pxsys}{10.9091}{186} 
\wordat{372.268}{596.654}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{379.512}{596.654}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{398.161}{596.654}{zpl-Regular-lf-t1}{10.9090}{22.8443}{have}
\wordat{423.910}{596.654}{zpl-Regular-lf-t1}{10.9090}{29.4984}{stated}
\wordat{456.312}{596.654}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{474.806}{596.654}{zpl-Regular-lf-t1}{10.9090}{41.1041}{estimate}
\wordat{78.912}{582.563}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\wordat{103.981}{582.563}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{122.003}{582.563}{zpl-Regular-lf-t1}{10.9090}{42.3709}{common}
\wordat{167.101}{582.563}{zpl-Regular-lf-t1}{10.9090}{40.5273}{constant}
\wordat{210.356}{582.563}{zpl-Regular-lf-t1}{10.9090}{10.9091}{32}
\wordat{223.992}{582.563}{zpl-Regular-lf-t1}{10.9090}{23.0946}{used}
\wordat{249.814}{582.563}{zpl-Regular-lf-t1}{10.9090}{9.5237}{in}
\wordat{262.065}{582.563}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
}
\layer{
\wordat{280.087}{582.563}{zpl-Regular-lf-t1}{10.9090}{32.1055}{formal}
\wordat{314.919}{582.563}{zpl-Regular-lf-t1}{10.9090}{29.1382}{proof.}
\put(508.602,582.563){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{550.539}{zpl-Italic-lf-t1}{10.9090}{23.4109}{Proof}
\wordat{105.508}{550.539}{zpl-Italic-lf-t1}{10.9090}{7.8764}{of}
\wordat{117.585}{550.539}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{121.217}{550.539}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.4}
\wordat{140.308}{550.539}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{146.668}{550.539}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\wordat{165.759}{550.539}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{169.392}{550.539}{zpl-Regular-lf-t1}{10.9090}{24.5455}{11.10}
\wordat{193.937}{550.539}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{197.570}{550.539}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{205.413}{550.539}{zpl-Regular-lf-t1}{10.9090}{22.9222}{Take}
\glyphat{232.201}{550.539}{NewPXMI}{10.9091}{73} 
\glyphat{241.746}{550.539}{pxmiaX}{10.9091}{61} 
\glyphat{253.212}{550.539}{pxsys}{10.9091}{98} 
\glyphat{258.448}{550.539}{pxsys}{10.9091}{185} 
\wordat{262.223}{550.539}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{279.448}{550.539}{NewPXMI}{10.9091}{29} 
\glyphat{288.612}{550.539}{pxsys}{10.9091}{186} 
\glyphat{292.386}{550.539}{pxsys}{10.9091}{157} 
\wordat{297.666}{550.539}{zpl-Regular-lf-t1}{10.9090}{5.4546}{8}
\glyphat{303.121}{550.539}{pxsys}{10.9091}{99} 
\wordat{308.033}{550.539}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{317.191}{550.539}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{337.117}{550.539}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{354.353}{550.539}{NewPXMI}{10.9091}{29} 
\glyphat{367.673}{550.539}{pxsys}{10.9091}{21} 
\wordat{379.783}{550.539}{zpl-Regular-lf-t1}{10.9090}{16.3637}{256}
\wordat{399.690}{550.539}{zpl-Regular-lf-t1}{10.9090}{14.1761}{we}
\wordat{417.405}{550.539}{zpl-Regular-lf-t1}{10.9090}{22.8332}{have}
\glyphat{444.110}{550.539}{NewPXMI}{10.9091}{73} 
\glyphat{453.655}{550.539}{pxsys}{10.9091}{21} 
\glyphat{465.775}{550.539}{pxsys}{10.9091}{185} 
\wordat{469.550}{550.539}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{486.775}{550.539}{NewPXMI}{10.9091}{29} 
\glyphat{495.939}{550.539}{pxsys}{10.9091}{186} 
\glyphat{499.714}{550.539}{pxsys}{10.9091}{157} 
\wordat{504.994}{550.539}{zpl-Regular-lf-t1}{10.9090}{10.9091}{16}
\wordat{79.370}{536.448}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{101.534}{536.448}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{118.879}{536.448}{NewPXMI}{10.9091}{73} 
\glyphat{128.130}{536.448}{pxsys}{10.9091}{21} 
\glyphat{139.945}{536.448}{pxsys}{10.9091}{185} 
\wordat{143.719}{536.448}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{160.727}{536.448}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{177.963}{536.448}{NewPXMI}{10.9091}{29} 
\glyphat{187.127}{536.448}{pxsys}{10.9091}{186} 
\glyphat{190.901}{536.448}{pxsys}{10.9091}{157} 
\wordat{196.181}{536.448}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{201.635}{536.448}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{210.147}{536.448}{zpl-Regular-lf-t1}{10.9090}{22.6885}{Also}
\wordat{236.165}{536.448}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{253.620}{536.448}{NewPXMI}{10.9091}{34} 
\glyphat{264.262}{534.812}{NewPXMI}{7.9701}{73} 
\glyphat{272.559}{536.448}{pxmiaX}{10.9091}{61} 
\wordat{283.719}{536.448}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{289.283}{536.448}{NewPXMI_gnu}{10.9091}{39} 
\glyphat{296.275}{536.448}{pxsys}{10.9091}{185} 
\glyphat{300.377}{536.448}{NewPXMI}{10.9091}{73} 
\glyphat{305.766}{536.448}{pxsys}{10.9091}{186} 
\glyphat{313.403}{536.448}{pxsys}{10.9091}{20} 
\wordat{325.217}{536.448}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{330.999}{536.448}{NewPXMI}{10.9091}{73} 
\wordat{336.387}{536.448}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{342.641}{536.448}{zpl-Regular-lf-t1}{10.9090}{10.7935}{so}
\glyphat{357.199}{536.448}{NewPXMI}{10.9091}{34} 
\glyphat{367.846}{534.812}{NewPXMI}{7.9701}{73} 
\glyphat{376.143}{536.448}{pxsys}{10.9091}{20} 
\glyphat{387.957}{546.049}{pxsys}{10.9091}{112} 
\glyphat{396.248}{536.448}{NewPXMI}{10.9091}{29} 
\wordat{405.411}{536.448}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{413.923}{536.448}{zpl-Regular-lf-t1}{10.9090}{24.7248}{Thus}
\wordat{441.977}{536.448}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{445.610}{536.448}{zpl-Regular-lf-t1}{10.9090}{19.0909}{12.1}
\wordat{464.701}{536.448}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{471.659}{536.448}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\wordat{500.312}{536.448}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{79.370}{522.357}{zpl-Regular-lf-t1}{10.9090}{35.3346}{explicit}
\wordat{117.432}{522.357}{zpl-Regular-lf-t1}{10.9090}{31.5818}{bound}
\wordat{166.045}{487.092}{zpl-Regular-lf-t1}{10.9090}{17.7600}{sup}
\wordat{162.659}{476.551}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{166.644}{476.551}{pxsys}{7.9701}{20} 
\glyphat{173.012}{476.551}{NewPXMI}{7.9701}{54} 
\glyphat{177.396}{476.551}{pxsys}{7.9701}{20} 
\wordat{183.206}{476.551}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{190.259}{495.361}{NewPXMI}{10.9091}{26} 
\glyphat{197.193}{493.724}{NewPXMI}{7.9701}{29} 
\glyphat{204.386}{495.361}{pxsys}{10.9091}{185} 
\glyphat{208.924}{495.361}{NewPXMI}{10.9091}{54} 
\glyphat{214.924}{495.361}{pxsys}{10.9091}{186} 
\glyphat{199.979}{479.608}{NewPXMI}{10.9091}{29} 
\glyphat{222.924}{487.092}{pxsys}{10.9091}{20} 
\wordat{241.103}{494.477}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{235.103}{486.519}{pxsys}{10.9091}{112} 
\glyphat{243.394}{476.918}{NewPXMI}{10.9091}{29} 
\glyphat{256.177}{487.092}{pxsys}{10.9091}{184} 
\glyphat{266.115}{487.092}{NewPXMI}{10.9091}{65} 
\glyphat{273.753}{506.682}{txexs}{11.4873}{32} 
}
\layer{
\wordat{304.464}{494.477}{zpl-Regular-lf-t1}{10.9090}{21.8182}{1024}
\wordat{279.560}{479.608}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{296.796}{479.608}{NewPXMI}{10.9091}{29} 
\wordat{307.771}{479.608}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{324.789}{479.608}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{342.026}{479.608}{NewPXMI}{10.9091}{29} 
\glyphat{354.805}{487.092}{pxsys}{10.9091}{184} 
\wordat{365.723}{495.377}{zpl-Regular-lf-t1}{10.9090}{16.3637}{256}
\wordat{383.908}{495.377}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{399.105}{495.377}{pxsys}{10.9091}{185} 
\wordat{402.879}{495.377}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{408.552}{495.377}{NewPXMI}{10.9091}{45} 
\glyphat{417.214}{495.377}{pxsys}{10.9091}{186} 
\glyphat{370.520}{486.519}{pxsys}{10.9091}{112} 
\glyphat{378.810}{476.918}{NewPXMI}{10.9091}{29} 
\wordat{389.795}{476.918}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{407.021}{476.918}{NewPXMI}{10.9091}{29} 
\glyphat{422.410}{506.682}{txexs}{11.4873}{33} 
\glyphat{429.704}{487.092}{NewPXMI}{10.9091}{149} 
\wordat{490.642}{487.092}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(12.2)}
\wordat{79.032}{451.376}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{100.021}{451.376}{zpl-Regular-lf-t1}{10.9090}{30.6000}{empty}
\wordat{133.348}{451.376}{zpl-Regular-lf-t1}{10.9090}{31.1455}{record}
\wordat{167.221}{451.376}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\wordat{194.767}{451.376}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{198.399}{451.376}{zpl-Regular-lf-t1}{10.9090}{24.5455}{11.10}
\wordat{222.945}{451.376}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\wordat{233.243}{451.376}{zpl-Regular-lf-t1}{10.9090}{7.3091}{If}
\glyphat{243.389}{451.376}{NewPXMI}{10.9091}{68} 
\glyphat{249.692}{449.740}{NewPXMI}{7.9701}{63} 
\glyphat{257.604}{451.376}{pxmiaX}{10.9091}{61} 
\glyphat{268.262}{451.376}{NewPXMI}{10.9091}{63} 
\wordat{274.260}{455.336}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{281.470}{451.376}{zpl-Regular-lf-t1}{10.9090}{21.6436}{then}
\wordat{305.841}{451.376}{zpl-Regular-lf-t1}{10.9090}{26.6073}{every}
\wordat{335.175}{451.376}{zpl-Regular-lf-t1}{10.9090}{27.0437}{index}
\wordat{364.946}{451.376}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{375.474}{451.376}{zpl-Regular-lf-t1}{10.9090}{42.4691}{removed}
\wordat{420.670}{451.376}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\glyphat{432.735}{451.376}{NewPXMI}{10.9091}{63} 
\wordat{438.735}{451.376}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{445.401}{451.376}{zpl-Regular-lf-t1}{10.9090}{50.5200}{Otherwise}
\glyphat{220.379}{423.789}{pxmiaX}{10.9091}{83} 
\glyphat{232.161}{423.789}{pxsys}{10.9091}{21} 
\glyphat{246.204}{435.549}{txexs}{11.4873}{214} 
\glyphat{243.380}{409.551}{NewPXMI}{7.9701}{63} 
\wordat{247.764}{411.855}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{251.301}{409.551}{pxsys}{7.9701}{20} 
\wordat{257.111}{409.551}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{261.256}{409.551}{NewPXMI}{7.9701}{65} 
\glyphat{266.979}{423.789}{NewPXMI}{10.9091}{63} 
\glyphat{272.979}{428.295}{pxsys}{7.9701}{0} 
\wordat{278.311}{428.295}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{287.608}{435.549}{txexs}{11.4873}{214} 
\glyphat{284.852}{409.551}{NewPXMI}{7.9701}{63} 
\wordat{289.235}{411.855}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{292.940}{409.551}{NewPXMI_gnu}{7.9701}{55} 
\wordat{298.447}{409.551}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{302.592}{409.551}{NewPXMI}{7.9701}{65} 
\glyphat{306.170}{423.789}{pxsys}{10.9091}{185} 
\wordat{309.945}{423.789}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{317.821}{423.789}{pxsys}{10.9091}{0} 
\glyphat{327.759}{423.789}{NewPXMI}{10.9091}{65} 
\glyphat{332.657}{423.789}{pxsys}{10.9091}{157} 
\glyphat{338.265}{423.789}{NewPXMI}{10.9091}{63} 
\wordat{344.269}{428.295}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{348.752}{423.789}{pxsys}{10.9091}{186} 
\glyphat{355.788}{423.789}{NewPXMI_gnu}{10.9091}{55} 
\wordat{366.359}{423.789}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{371.988}{423.789}{NewPXMI}{10.9091}{149} 
\wordat{490.636}{423.789}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(12.3)}
\wordat{79.370}{384.776}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{98.654}{384.776}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{119.439}{384.776}{zpl-Regular-lf-t1}{10.9090}{23.9570}{form}
\glyphat{146.295}{384.776}{pxmiaX}{10.9091}{83} 
\glyphat{158.317}{384.776}{pxmiaX}{10.9091}{61} 
\glyphat{169.215}{384.776}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{174.975}{384.776}{pxsys}{10.9091}{185} 
\glyphat{179.186}{384.776}{NewPXMI}{10.9091}{64} 
\glyphat{184.782}{384.776}{pxsys}{10.9091}{186} 
\wordat{188.562}{384.776}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{194.293}{384.776}{zpl-Regular-lf-t1}{10.9090}{31.6126}{giving}
\wordat{228.808}{384.776}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{232.441}{384.776}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.4}
\wordat{251.532}{384.776}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{255.164}{384.776}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{262.419}{384.776}{zpl-Regular-lf-t1}{10.9090}{11.7949}{To}
\wordat{277.118}{384.776}{zpl-Regular-lf-t1}{10.9090}{15.3779}{see}
\wordat{295.400}{384.776}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{313.905}{384.776}{zpl-Regular-lf-t1}{10.9090}{38.9343}{claimed}
\wordat{355.743}{384.776}{zpl-Regular-lf-t1}{10.9090}{47.3020}{threshold}
\wordat{405.950}{384.776}{zpl-Regular-lf-t1}{10.9090}{37.4767}{directly}
\wordat{442.280}{384.776}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{448.011}{384.776}{zpl-Regular-lf-t1}{10.9090}{12.1955}{let}
\glyphat{463.330}{384.776}{NewPXMI}{10.9091}{29} 
\glyphat{475.766}{384.776}{pxsys}{10.9091}{21} 
\glyphat{487.210}{384.776}{NewPXMI}{10.9091}{32} 
\glyphat{494.988}{384.776}{pxsys}{10.9091}{185} 
\glyphat{498.981}{384.776}{NewPXMI}{10.9091}{45} 
\glyphat{507.643}{384.776}{pxsys}{10.9091}{186} 
}
\layer{
\wordat{511.422}{388.736}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{78.912}{369.678}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{105.825}{369.678}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{123.061}{369.678}{NewPXMI}{10.9091}{29} 
\glyphat{137.200}{369.678}{pxsys}{10.9091}{21} 
\wordat{150.127}{369.678}{zpl-Regular-lf-t1}{10.9090}{16.3636}{256}
\wordat{166.489}{369.678}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{177.416}{369.678}{zpl-Regular-lf-t1}{10.9090}{12.9855}{By}
\wordat{194.530}{369.678}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{214.247}{369.678}{zpl-Regular-lf-t1}{10.9090}{55.4695}{elementary}
\wordat{273.845}{369.678}{zpl-Regular-lf-t1}{10.9090}{49.8391}{inequality}
\glyphat{327.810}{379.416}{txexs}{11.4873}{112} 
\wordat{336.221}{369.678}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{351.417}{369.678}{pxsys}{10.9091}{185} 
\wordat{355.192}{369.678}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{360.865}{369.678}{NewPXMI}{10.9091}{45} 
\glyphat{369.526}{369.678}{pxsys}{10.9091}{186} 
\glyphat{378.276}{369.678}{pxsys}{10.9091}{20} 
\wordat{391.203}{369.678}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{396.876}{369.678}{NewPXMI}{10.9091}{32} 
\glyphat{404.654}{369.678}{pxsys}{10.9091}{185} 
\glyphat{408.646}{369.678}{NewPXMI}{10.9091}{45} 
\glyphat{417.308}{369.678}{pxsys}{10.9091}{186} 
\wordat{425.213}{369.678}{zpl-Regular-lf-t1}{10.9090}{34.8618}{proved}
\wordat{464.203}{369.678}{zpl-Regular-lf-t1}{10.9090}{17.5032}{just}
\wordat{485.823}{369.678}{zpl-Regular-lf-t1}{10.9090}{29.8100}{below}
\wordat{514.487}{369.678}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{79.370}{355.587}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{96.388}{355.587}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{111.585}{355.587}{pxsys}{10.9091}{185} 
\wordat{115.359}{355.587}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{121.032}{355.587}{NewPXMI}{10.9091}{45} 
\glyphat{129.694}{355.587}{pxsys}{10.9091}{186} 
\glyphat{137.766}{355.587}{pxsys}{10.9091}{20} 
\wordat{150.006}{355.587}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{165.203}{355.587}{pxsys}{10.9091}{185} 
\wordat{168.977}{355.587}{zpl-Regular-lf-t1}{10.9090}{10.9091}{32}
\glyphat{180.105}{355.587}{NewPXMI}{10.9091}{29} 
\glyphat{189.268}{355.587}{pxsys}{10.9091}{186} 
\glyphat{197.341}{355.587}{pxsys}{10.9091}{20} 
\wordat{209.592}{355.587}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{216.868}{355.587}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{234.094}{355.587}{NewPXMI}{10.9091}{29} 
\wordat{243.261}{355.587}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{252.719}{355.587}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{274.985}{355.587}{zpl-Regular-lf-t1}{10.9090}{16.9802}{last}
\wordat{295.604}{355.587}{zpl-Regular-lf-t1}{10.9090}{23.2894}{term}
\wordat{322.532}{355.587}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{335.884}{355.587}{zpl-Regular-lf-t1}{10.9090}{58.8187}{parentheses}
\wordat{398.342}{355.587}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{411.691}{355.587}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{415.324}{355.587}{zpl-Regular-lf-t1}{10.9090}{19.0909}{12.2}
\wordat{434.415}{355.587}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{441.686}{355.587}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{453.281}{355.587}{zpl-Regular-lf-t1}{10.9090}{22.0765}{then}
\wordat{478.996}{355.587}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{491.825}{355.587}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\wordat{79.370}{341.496}{zpl-Regular-lf-t1}{10.9090}{16.3637}{512}
\glyphat{95.952}{341.496}{NewPXMI}{10.9091}{32} 
\glyphat{103.730}{341.496}{pxsys}{10.9091}{185} 
\glyphat{107.723}{341.496}{NewPXMI}{10.9091}{45} 
\glyphat{116.385}{341.496}{pxsys}{10.9091}{186} 
\glyphat{120.159}{341.496}{pxsys}{10.9091}{157} 
\glyphat{125.439}{351.097}{pxsys}{10.9091}{112} 
\glyphat{133.730}{341.496}{NewPXMI}{10.9091}{29} 
\wordat{142.894}{341.496}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{150.672}{341.496}{zpl-Regular-lf-t1}{10.9090}{21.2531}{This}
\wordat{175.007}{341.496}{zpl-Regular-lf-t1}{10.9090}{26.9503}{tends}
\wordat{205.040}{341.496}{zpl-Regular-lf-t1}{10.9090}{9.6028}{to}
\wordat{217.725}{341.496}{zpl-Regular-lf-t1}{10.9090}{21.3644}{zero}
\wordat{242.172}{341.496}{zpl-Regular-lf-t1}{10.9090}{27.5623}{when}
\glyphat{273.029}{341.496}{NewPXMI}{10.9091}{29} 
\glyphat{282.193}{341.496}{pxsys}{10.9091}{157} 
\glyphat{287.691}{341.496}{NewPXMI}{10.9091}{32} 
\glyphat{295.469}{341.496}{pxsys}{10.9091}{185} 
\glyphat{299.462}{341.496}{NewPXMI}{10.9091}{45} 
\glyphat{308.124}{341.496}{pxsys}{10.9091}{186} 
\wordat{311.898}{345.456}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{319.904}{341.496}{pxsys}{10.9091}{33} 
\glyphat{335.177}{341.496}{pxsys}{10.9091}{49} 
\wordat{344.972}{341.496}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{350.925}{341.496}{zpl-Regular-lf-t1}{10.9090}{49.5275}{uniformly}
\wordat{403.524}{341.496}{zpl-Regular-lf-t1}{10.9090}{22.8777}{even}
\wordat{429.484}{341.496}{zpl-Regular-lf-t1}{10.9090}{14.0204}{for}
\wordat{446.586}{341.496}{zpl-Regular-lf-t1}{10.9090}{21.8540}{tests}
\wordat{471.522}{341.496}{zpl-Regular-lf-t1}{10.9090}{19.4616}{that}
\wordat{494.066}{341.496}{zpl-Regular-lf-t1}{10.9090}{22.2657}{vary}
\wordat{78.912}{327.405}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\wordat{103.981}{327.405}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{122.003}{327.405}{zpl-Regular-lf-t1}{10.9090}{43.4073}{segment.}
\put(508.593,327.405){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{302.355}{zpl-Bold-lf-t1}{10.9090}{21.8182}{12.2.}
\wordat{106.643}{302.355}{zpl-Bold-lf-t1}{10.9090}{33.4909}{Sparse}
\wordat{142.861}{302.355}{zpl-Bold-lf-t1}{10.9090}{46.6582}{segments}
\wordat{79.370}{282.269}{zpl-Italic-lf-t1}{10.9090}{23.4109}{Proof}
\wordat{105.508}{282.269}{zpl-Italic-lf-t1}{10.9090}{7.8764}{of}
\wordat{117.585}{282.269}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{121.217}{282.269}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.5}
\wordat{140.308}{282.269}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{143.941}{282.269}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
}
\layer{
\wordat{151.697}{282.269}{zpl-Regular-lf-t1}{10.9090}{38.3911}{Assume}
\wordat{192.558}{282.269}{zpl-Regular-lf-t1}{10.9090}{18.5487}{first}
\wordat{213.565}{282.269}{zpl-Regular-lf-t1}{10.9090}{18.7091}{that}
\glyphat{234.956}{282.269}{NewPXMI}{10.9091}{29} 
\glyphat{247.152}{282.269}{pxsys}{10.9091}{21} 
\wordat{258.138}{282.269}{zpl-Regular-lf-t1}{10.9090}{10.9091}{64}
\wordat{269.042}{282.269}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{275.563}{282.269}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{295.930}{282.269}{zpl-Regular-lf-t1}{10.9090}{37.3647}{number}
\wordat{335.764}{282.269}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{347.631}{282.269}{zpl-Regular-lf-t1}{10.9090}{33.3770}{indices}
\wordat{383.467}{282.269}{zpl-Regular-lf-t1}{10.9090}{42.8599}{excluded}
\wordat{428.796}{282.269}{zpl-Regular-lf-t1}{10.9090}{11.5248}{by}
\wordat{442.791}{282.269}{zpl-Regular-lf-t1}{10.9090}{32.8532}{primes}
\glyphat{478.438}{282.269}{NewPXMI}{10.9091}{63} 
\glyphat{487.471}{282.269}{pxsys}{10.9091}{20} 
\glyphat{498.451}{291.870}{pxsys}{10.9091}{112} 
\glyphat{506.742}{282.269}{NewPXMI}{10.9091}{29} 
\wordat{79.370}{268.178}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{89.897}{268.178}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{101.635}{268.178}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\glyphat{214.418}{247.926}{NewPXMI}{10.9091}{29} 
\glyphat{229.419}{261.988}{pxsys}{7.9701}{49} 
\glyphat{225.400}{259.686}{txexs}{11.4873}{213} 
\glyphat{226.004}{234.690}{NewPXMI}{7.9701}{61} 
\glyphat{230.834}{234.690}{pxmiaX}{7.9701}{61} 
\wordat{236.166}{234.690}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{242.633}{247.926}{NewPXMI}{10.9091}{61} 
\glyphat{249.243}{252.431}{pxsys}{7.9701}{0} 
\wordat{254.575}{252.431}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{261.483}{247.926}{pxsys}{10.9091}{184} 
\glyphat{271.205}{258.079}{pxsys}{10.9091}{112} 
\glyphat{279.496}{247.926}{NewPXMI}{10.9091}{29} 
\glyphat{291.692}{247.926}{pxsys}{10.9091}{20} 
\wordat{303.868}{252.224}{zpl-Regular-lf-t1}{7.9700}{3.9850}{3}
\wordat{303.868}{244.162}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{309.267}{247.926}{NewPXMI}{10.9091}{29} 
\glyphat{320.852}{247.926}{pxsys}{10.9091}{184} 
\glyphat{330.577}{258.079}{pxsys}{10.9091}{112} 
\glyphat{338.868}{247.926}{NewPXMI}{10.9091}{29} 
\glyphat{351.064}{247.926}{pxsys}{10.9091}{20} 
\wordat{363.241}{252.224}{zpl-Regular-lf-t1}{7.9700}{3.9850}{7}
\wordat{363.241}{244.162}{zpl-Regular-lf-t1}{7.9700}{3.9850}{8}
\glyphat{368.639}{247.926}{NewPXMI}{10.9091}{29} 
\glyphat{378.130}{247.926}{NewPXMI}{10.9091}{150} 
\wordat{78.912}{215.177}{zpl-Regular-lf-t1}{10.9090}{30.8114}{where}
\glyphat{113.070}{223.222}{txexs}{11.4873}{205} 
\glyphat{122.353}{220.146}{pxsys}{7.9701}{49} 
\glyphat{122.513}{212.092}{NewPXMI}{7.9701}{61} 
\glyphat{127.343}{212.092}{pxmiaX}{7.9701}{61} 
\wordat{132.675}{212.092}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{139.194}{215.177}{NewPXMI}{10.9091}{61} 
\glyphat{145.805}{219.137}{pxsys}{7.9701}{0} 
\wordat{151.137}{219.137}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{159.511}{215.177}{pxsys}{10.9091}{20} 
\wordat{171.358}{215.177}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{176.813}{215.177}{pxsys}{10.9091}{157} 
\wordat{182.093}{215.177}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\glyphat{190.307}{215.177}{pxsys}{10.9091}{184} 
\glyphat{200.377}{225.260}{txexs}{11.4873}{175} 
\glyphat{208.734}{222.183}{pxsys}{7.9701}{49} 
\wordat{204.948}{210.608}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{218.534}{215.177}{NewPXMI}{10.9091}{71} 
\glyphat{224.534}{219.137}{pxsys}{7.9701}{0} 
\wordat{229.866}{219.137}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{236.168}{215.177}{zpl-Regular-lf-t1}{10.9090}{6.6655}{d}
\glyphat{243.161}{215.177}{NewPXMI}{10.9091}{71} 
\wordat{249.160}{215.177}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{257.739}{215.177}{zpl-Regular-lf-t1}{10.9090}{7.4553}{If}
\wordat{268.544}{215.177}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{281.073}{215.177}{zpl-Regular-lf-t1}{10.9090}{24.0905}{most}
\glyphat{308.725}{215.177}{NewPXMI}{10.9091}{29} 
\glyphat{317.889}{215.177}{pxsys}{10.9091}{157} 
\wordat{323.169}{215.177}{zpl-Regular-lf-t1}{10.9090}{10.9091}{16}
\wordat{337.424}{215.177}{zpl-Regular-lf-t1}{10.9090}{34.7393}{indices}
\wordat{375.513}{215.177}{zpl-Regular-lf-t1}{10.9090}{15.2888}{are}
\wordat{394.151}{215.177}{zpl-Regular-lf-t1}{10.9090}{54.4902}{squarefree,}
\wordat{452.135}{215.177}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{464.675}{215.177}{zpl-Regular-lf-t1}{10.9090}{22.3102}{least}
\glyphat{490.553}{215.177}{NewPXMI}{10.9091}{29} 
\glyphat{499.717}{215.177}{pxsys}{10.9091}{157} 
\wordat{504.997}{215.177}{zpl-Regular-lf-t1}{10.9090}{10.9091}{16}
\wordat{79.370}{201.086}{zpl-Regular-lf-t1}{10.9090}{24.5683}{must}
\wordat{106.660}{201.086}{zpl-Regular-lf-t1}{10.9090}{11.4158}{be}
\wordat{120.797}{201.086}{zpl-Regular-lf-t1}{10.9090}{13.2631}{hit}
\wordat{136.781}{201.086}{zpl-Regular-lf-t1}{10.9090}{11.9357}{by}
\wordat{151.438}{201.086}{zpl-Regular-lf-t1}{10.9090}{28.6059}{larger}
\wordat{182.765}{201.086}{zpl-Regular-lf-t1}{10.9090}{36.7585}{primes.}
\wordat{223.461}{201.086}{zpl-Regular-lf-t1}{10.9090}{12.9091}{By}
\wordat{239.092}{201.086}{zpl-Regular-lf-t1}{10.9090}{63.4064}{admissibility}
\wordat{305.208}{201.086}{zpl-Regular-lf-t1}{10.9090}{11.9689}{all}
\wordat{319.898}{201.086}{zpl-Regular-lf-t1}{10.9090}{26.2387}{those}
\wordat{348.858}{201.086}{zpl-Regular-lf-t1}{10.9090}{33.9930}{primes}
\wordat{385.573}{201.086}{zpl-Regular-lf-t1}{10.9090}{15.1989}{are}
\wordat{403.482}{201.086}{zpl-Regular-lf-t1}{10.9090}{40.2540}{coprime}
\wordat{446.457}{201.086}{zpl-Regular-lf-t1}{10.9090}{9.5353}{to}
\glyphat{459.151}{201.086}{NewPXMI}{10.9091}{64} 
\wordat{464.747}{201.086}{zpl-Regular-lf-t1}{10.9090}{2.7654}{.}
\wordat{471.450}{201.086}{zpl-Regular-lf-t1}{10.9090}{44.4575}{Equation}
\wordat{79.010}{186.995}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
}
\layer{
\wordat{82.643}{186.995}{zpl-Regular-lf-t1}{10.9090}{13.6364}{4.3}
\wordat{96.279}{186.995}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{102.639}{186.995}{zpl-Regular-lf-t1}{10.9090}{28.9309}{yields}
\glyphat{234.986}{181.646}{pxsys}{10.9091}{112} 
\glyphat{243.277}{171.492}{NewPXMI}{10.9091}{29} 
\wordat{256.073}{171.492}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{273.310}{171.492}{NewPXMI}{10.9091}{29} 
\glyphat{285.506}{171.492}{pxsys}{10.9091}{20} 
\wordat{296.492}{171.492}{zpl-Regular-lf-t1}{10.9090}{21.8182}{4096}
\wordat{320.121}{171.492}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{335.317}{171.492}{pxsys}{10.9091}{185} 
\wordat{339.092}{171.492}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{344.764}{171.492}{NewPXMI}{10.9091}{45} 
\glyphat{353.426}{171.492}{pxsys}{10.9091}{186} 
\glyphat{357.375}{171.492}{NewPXMI}{10.9091}{149} 
\wordat{490.641}{171.492}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(12.4)}
\wordat{92.387}{150.925}{zpl-Regular-lf-t1}{10.9090}{17.0581}{Put}
\glyphat{114.460}{150.925}{NewPXMI}{10.9091}{22} 
\glyphat{128.347}{150.925}{pxmiaX}{10.9091}{61} 
\wordat{141.558}{150.925}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{156.755}{150.925}{pxsys}{10.9091}{185} 
\wordat{160.529}{150.925}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{166.202}{150.925}{NewPXMI}{10.9091}{45} 
\glyphat{174.864}{150.925}{pxsys}{10.9091}{186} 
\wordat{178.635}{150.925}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{186.950}{150.925}{NewPXMI}{10.9091}{25} 
\glyphat{201.885}{150.925}{pxmiaX}{10.9091}{61} 
\wordat{215.095}{150.925}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{232.103}{150.925}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{247.299}{150.925}{pxsys}{10.9091}{185} 
\wordat{251.074}{150.925}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{256.746}{150.925}{NewPXMI}{10.9091}{45} 
\glyphat{265.408}{150.925}{pxsys}{10.9091}{186} 
\wordat{269.186}{150.925}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{282.116}{150.925}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{302.657}{150.925}{zpl-Regular-lf-t1}{10.9090}{22.8443}{have}
\glyphat{330.515}{150.925}{NewPXMI}{10.9091}{22} 
\glyphat{344.402}{150.925}{pxsys}{10.9091}{21} 
\wordat{358.268}{150.925}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{363.722}{150.925}{pxsys}{10.9091}{157} 
\wordat{369.002}{150.925}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{374.453}{150.925}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{382.768}{150.925}{NewPXMI}{10.9091}{25} 
\glyphat{397.703}{150.925}{pxsys}{10.9091}{21} 
\wordat{411.568}{150.925}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{428.575}{150.925}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{445.593}{150.925}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{457.179}{150.925}{NewPXMI_gnu}{10.9091}{55} 
\wordat{470.630}{150.925}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{476.084}{150.925}{pxsys}{10.9091}{157} 
\wordat{481.364}{150.925}{zpl-Regular-lf-t1}{10.9090}{10.9091}{16}
\wordat{497.067}{150.925}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{79.588}{136.834}{NewPXMI}{10.9091}{25} 
\glyphat{91.653}{136.834}{pxsys}{10.9091}{20} 
\wordat{102.639}{136.834}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{117.835}{136.834}{pxsys}{10.9091}{185} 
\wordat{121.610}{136.834}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{127.283}{136.834}{NewPXMI}{10.9091}{22} 
\glyphat{135.268}{136.834}{pxsys}{10.9091}{186} 
\glyphat{142.064}{136.834}{pxsys}{10.9091}{20} 
\wordat{153.050}{136.834}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{158.723}{136.834}{NewPXMI}{10.9091}{22} 
\wordat{166.709}{136.834}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{172.054}{136.834}{zpl-Regular-lf-t1}{10.9090}{36.3492}{whence}
\glyphat{211.273}{136.834}{NewPXMI}{10.9091}{32} 
\glyphat{219.051}{136.834}{pxsys}{10.9091}{185} 
\glyphat{223.044}{136.834}{NewPXMI}{10.9091}{45} 
\glyphat{231.706}{136.834}{pxsys}{10.9091}{186} 
\glyphat{238.513}{136.834}{pxsys}{10.9091}{21} 
\wordat{249.498}{136.834}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{254.953}{136.834}{pxsys}{10.9091}{157} 
\wordat{260.233}{136.834}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{265.683}{136.834}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{272.269}{136.834}{zpl-Regular-lf-t1}{10.9090}{21.7988}{Also}
\wordat{296.723}{136.834}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{311.919}{136.834}{pxsys}{10.9091}{185} 
\wordat{315.694}{136.834}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{321.367}{136.834}{NewPXMI}{10.9091}{22} 
\glyphat{329.352}{136.834}{pxsys}{10.9091}{186} 
\glyphat{336.159}{136.834}{pxmiaX}{10.9091}{61} 
\wordat{346.490}{136.834}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{363.498}{136.834}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{371.221}{136.834}{pxsys}{10.9091}{184} 
\wordat{380.778}{136.834}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{388.054}{136.834}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{405.066}{146.436}{pxsys}{10.9091}{112} 
\glyphat{413.357}{136.834}{NewPXMI}{10.9091}{22} 
\glyphat{424.375}{136.834}{pxsys}{10.9091}{20} 
\wordat{435.361}{136.834}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{440.810}{146.436}{pxsys}{10.9091}{112} 
\glyphat{449.101}{136.834}{NewPXMI}{10.9091}{22} 
\wordat{457.086}{136.834}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{463.672}{136.834}{zpl-Regular-lf-t1}{10.9090}{15.7370}{For}
\glyphat{482.278}{136.834}{NewPXMI}{10.9091}{29} 
\glyphat{494.703}{136.834}{NewPXMI_gnu}{10.9091}{53} 
\wordat{505.274}{136.834}{zpl-Regular-lf-t1}{10.9090}{10.9091}{64}
\wordat{79.370}{122.743}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{98.231}{122.743}{zpl-Regular-lf-t1}{10.9090}{27.6068}{lower}
\wordat{129.098}{122.743}{zpl-Regular-lf-t1}{10.9090}{32.2135}{bound}
\wordat{164.572}{122.743}{zpl-Regular-lf-t1}{10.9090}{12.5516}{on}
}
\layer{
\glyphat{180.597}{122.743}{NewPXMI}{10.9091}{32} 
\wordat{191.634}{122.743}{zpl-Regular-lf-t1}{10.9090}{39.1792}{suffices,}
\wordat{234.207}{122.743}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{256.306}{122.743}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{273.793}{122.743}{NewPXMI}{10.9091}{29} 
\glyphat{286.720}{122.743}{pxsys}{10.9091}{20} 
\glyphat{298.666}{122.743}{NewPXMI}{10.9091}{22} 
\wordat{309.910}{122.743}{zpl-Regular-lf-t1}{10.9090}{16.7577}{use}
\glyphat{329.927}{132.345}{pxsys}{10.9091}{112} 
\glyphat{338.218}{122.743}{NewPXMI}{10.9091}{29} 
\glyphat{351.145}{122.743}{pxsys}{10.9091}{20} 
\glyphat{362.872}{132.345}{pxsys}{10.9091}{112} 
\glyphat{371.163}{122.743}{NewPXMI}{10.9091}{22} 
\glyphat{382.912}{122.743}{pxsys}{10.9091}{20} 
\wordat{394.639}{122.743}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{400.312}{122.743}{NewPXMI}{10.9091}{32} 
\glyphat{408.090}{122.743}{pxsys}{10.9091}{185} 
\glyphat{412.083}{122.743}{NewPXMI}{10.9091}{45} 
\glyphat{420.745}{122.743}{pxsys}{10.9091}{186} 
\wordat{424.519}{122.743}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{432.831}{122.743}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{446.317}{122.743}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{465.178}{122.743}{zpl-Regular-lf-t1}{10.9090}{50.7292}{remaining}
\wordat{79.370}{108.652}{zpl-Regular-lf-t1}{10.9090}{24.7746}{cases}
\glyphat{107.090}{108.652}{NewPXMI}{10.9091}{25} 
\glyphat{119.155}{108.652}{pxsys}{10.9091}{20} 
\wordat{130.141}{108.652}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{145.337}{108.652}{pxsys}{10.9091}{185} 
\wordat{149.112}{108.652}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{154.785}{108.652}{NewPXMI}{10.9091}{29} 
\glyphat{163.948}{108.652}{pxsys}{10.9091}{186} 
\glyphat{170.745}{108.652}{pxsys}{10.9091}{20} 
\wordat{181.730}{108.652}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{189.006}{108.652}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{206.232}{108.652}{NewPXMI}{10.9091}{29} 
\wordat{215.396}{108.652}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{220.850}{108.652}{zpl-Regular-lf-t1}{10.9090}{30.9927}{giving}
\wordat{254.570}{108.652}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{258.203}{108.652}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.5}
\wordat{277.294}{108.652}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{283.654}{108.652}{zpl-Regular-lf-t1}{10.9090}{23.5309}{from}
\wordat{309.912}{108.652}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{313.545}{108.652}{zpl-Regular-lf-t1}{10.9090}{19.0909}{12.4}
\wordat{332.636}{108.652}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\put(508.594,108.652){\scalebox{0.9998}{$\square$}}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(236.761,708.840){\rule{23.342bp}{0.644bp}}
\put(276.507,708.840){\rule{6.109bp}{0.644bp}}
\put(359.086,708.840){\rule{30.265bp}{0.644bp}}
\put(158.423,665.169){\rule{9.382bp}{0.638bp}}
\put(235.568,634.437){\rule{9.382bp}{0.638bp}}
\put(396.030,546.049){\rule{9.382bp}{0.638bp}}
\put(190.205,489.726){\rule{28.494bp}{0.644bp}}
\put(235.103,489.726){\rule{17.455bp}{0.644bp}}
\put(243.176,486.519){\rule{9.382bp}{0.638bp}}
\put(279.560,489.726){\rule{71.625bp}{0.644bp}}
\put(365.723,489.726){\rule{55.262bp}{0.644bp}}
\put(378.592,486.519){\rule{9.382bp}{0.638bp}}
\put(336.221,379.416){\rule{37.080bp}{0.644bp}}
\put(133.512,351.097){\rule{9.382bp}{0.638bp}}
\put(506.524,291.870){\rule{9.382bp}{0.638bp}}
\put(279.278,258.080){\rule{9.382bp}{0.638bp}}
\put(303.868,250.560){\rule{3.985bp}{0.644bp}}
\put(338.650,258.080){\rule{9.382bp}{0.638bp}}
\put(363.241,250.560){\rule{3.985bp}{0.644bp}}
\put(243.059,181.646){\rule{9.382bp}{0.638bp}}
\put(413.139,146.436){\rule{8.204bp}{0.638bp}}
\put(448.883,146.436){\rule{8.204bp}{0.638bp}}
\put(338.000,132.345){\rule{9.382bp}{0.638bp}}
\put(370.945,132.345){\rule{8.204bp}{0.638bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(276.243,621.473){\hyperlink{sheet11}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(199.783,593.290){\hyperlink{sheet31}{\linkarea{\rule{21.084bp}{12.335bp}}}}
\put(120.221,547.175){\hyperlink{sheet28}{\linkarea{\rule{21.083bp}{12.335bp}}}}
\put(168.395,547.175){\hyperlink{sheet28}{\linkarea{\rule{26.538bp}{12.335bp}}}}
\put(444.614,533.084){\hyperlink{sheet31}{\linkarea{\rule{21.083bp}{12.335bp}}}}
\put(197.403,448.013){\hyperlink{sheet28}{\linkarea{\rule{26.538bp}{12.334bp}}}}
\put(231.444,381.412){\hyperlink{sheet28}{\linkarea{\rule{21.084bp}{12.335bp}}}}
\put(414.327,352.224){\hyperlink{sheet32}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(120.221,278.905){\hyperlink{sheet28}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(81.647,183.631){\hyperlink{sheet11}{\linkarea{\rule{15.628bp}{12.335bp}}}}
\put(257.211,105.289){\hyperlink{sheet28}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(312.552,105.289){\hyperlink{sheet32}{\linkarea{\rule{21.084bp}{12.334bp}}}}
}}
\finishsheet
\startsheet{33}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{33}
\wordat{79.370}{751.561}{zpl-Italic-lf-t1}{10.9090}{23.4109}{Proof}
\wordat{105.508}{751.561}{zpl-Italic-lf-t1}{10.9090}{7.8764}{of}
\wordat{117.585}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{121.217}{751.561}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.6}
\wordat{140.308}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{143.941}{751.561}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{152.123}{751.561}{zpl-Regular-lf-t1}{10.9090}{36.3492}{Choose}
\wordat{191.200}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{199.687}{751.561}{pxsys}{10.9091}{20} 
\glyphat{211.109}{751.561}{NewPXMI}{10.9091}{48} 
\wordat{216.277}{749.924}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{223.791}{751.561}{pxsys}{10.9091}{20} 
\glyphat{235.213}{751.561}{NewPXMI}{10.9091}{64} 
\wordat{243.536}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.6570}{in}
\wordat{255.925}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.4976}{the}
\wordat{274.155}{751.561}{zpl-Regular-lf-t1}{10.9090}{26.9245}{given}
\wordat{303.801}{751.561}{zpl-Regular-lf-t1}{10.9090}{40.0659}{reduced}
\wordat{346.599}{751.561}{zpl-Regular-lf-t1}{10.9090}{23.0418}{class}
\wordat{372.362}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.7277}{and}
\wordat{393.822}{751.561}{zpl-Regular-lf-t1}{10.9090}{20.4755}{take}
\glyphat{417.244}{751.561}{NewPXMI}{10.9091}{29} 
\glyphat{429.440}{751.561}{pxmiaX}{10.9091}{61} 
\glyphat{439.771}{751.561}{pxsys}{10.9091}{98} 
\glyphat{445.008}{751.561}{pxsys}{10.9091}{185} 
\wordat{448.782}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{454.234}{755.521}{zpl-Regular-lf-t1}{7.9700}{7.9701}{21}
\glyphat{462.921}{751.561}{NewPXMI}{10.9091}{32} 
\glyphat{470.699}{751.561}{pxsys}{10.9091}{185} 
\glyphat{474.910}{751.561}{NewPXMI}{10.9091}{64} 
\glyphat{480.506}{751.561}{pxsys}{10.9091}{186} 
\glyphat{484.281}{751.561}{pxsys}{10.9091}{186} 
\wordat{488.055}{755.521}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{492.538}{751.561}{pxsys}{10.9091}{99} 
\glyphat{499.869}{751.561}{pxsys}{10.9091}{184} 
\wordat{509.600}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{515.049}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7654}{.}
\wordat{79.032}{737.470}{zpl-Regular-lf-t1}{10.9090}{25.1031}{Then}
\glyphat{107.553}{737.470}{NewPXMI}{10.9091}{29} 
\glyphat{120.404}{737.470}{pxsys}{10.9091}{20} 
\wordat{132.044}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{137.497}{741.430}{zpl-Regular-lf-t1}{7.9700}{7.9701}{43}
\glyphat{146.183}{737.470}{NewPXMI}{10.9091}{32} 
\glyphat{153.961}{737.470}{pxsys}{10.9091}{185} 
\glyphat{158.172}{737.470}{NewPXMI}{10.9091}{64} 
\glyphat{163.768}{737.470}{pxsys}{10.9091}{186} 
\wordat{167.543}{741.430}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{172.026}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{178.124}{737.470}{zpl-Regular-lf-t1}{10.9090}{24.7026}{since}
\glyphat{206.246}{737.470}{NewPXMI}{10.9091}{32} 
\glyphat{214.024}{737.470}{pxsys}{10.9091}{185} 
\glyphat{218.235}{737.470}{NewPXMI}{10.9091}{64} 
\glyphat{223.831}{737.470}{pxsys}{10.9091}{186} 
\glyphat{231.293}{737.470}{pxsys}{10.9091}{21} 
\wordat{242.933}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{248.388}{737.470}{pxsys}{10.9091}{157} 
\wordat{253.668}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{259.121}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{267.255}{737.470}{zpl-Regular-lf-t1}{10.9090}{19.8510}{Our}
\wordat{290.311}{737.470}{zpl-Regular-lf-t1}{10.9090}{41.4936}{segment}
\wordat{334.998}{737.470}{zpl-Regular-lf-t1}{10.9090}{23.3228}{ends}
\wordat{361.525}{737.470}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{373.921}{737.470}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\wordat{401.194}{737.470}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\glyphat{414.025}{737.470}{NewPXMI}{10.9091}{64} 
\glyphat{419.840}{737.470}{NewPXMI}{10.9091}{29} 
\wordat{429.003}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{437.137}{737.470}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{458.969}{737.470}{zpl-Regular-lf-t1}{10.9090}{56.9382}{inequalities}
\glyphat{79.588}{723.379}{NewPXMI}{10.9091}{32} 
\glyphat{87.366}{723.379}{pxsys}{10.9091}{185} 
\glyphat{91.577}{723.379}{NewPXMI}{10.9091}{64} 
\glyphat{97.173}{723.379}{pxsys}{10.9091}{186} 
\glyphat{103.981}{723.379}{pxsys}{10.9091}{20} 
\wordat{114.966}{723.379}{zpl-Regular-lf-t1}{10.9090}{10.9091}{16}
\wordat{127.686}{723.379}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{142.883}{723.379}{pxsys}{10.9091}{185} 
\wordat{146.657}{723.379}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{152.548}{723.379}{NewPXMI}{10.9091}{64} 
\glyphat{158.144}{723.379}{pxsys}{10.9091}{186} 
\wordat{164.646}{723.379}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{185.843}{723.379}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{203.079}{723.379}{NewPXMI}{10.9091}{32} 
\glyphat{210.857}{723.379}{pxsys}{10.9091}{185} 
\glyphat{215.068}{723.379}{NewPXMI}{10.9091}{64} 
\glyphat{220.665}{723.379}{pxsys}{10.9091}{186} 
\glyphat{227.472}{723.379}{pxsys}{10.9091}{20} 
\glyphat{238.665}{723.379}{NewPXMI}{10.9091}{32} 
\glyphat{246.443}{723.379}{pxsys}{10.9091}{185} 
\glyphat{250.654}{723.379}{NewPXMI}{10.9091}{64} 
\glyphat{256.250}{723.379}{pxsys}{10.9091}{186} 
\wordat{262.752}{723.379}{zpl-Regular-lf-t1}{10.9090}{20.1927}{give}
\wordat{164.273}{698.329}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{179.469}{698.329}{pxsys}{10.9091}{185} 
}
\layer{
\wordat{183.244}{698.329}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{189.135}{698.329}{NewPXMI}{10.9091}{64} 
\glyphat{194.949}{698.329}{NewPXMI}{10.9091}{29} 
\glyphat{204.113}{698.329}{pxsys}{10.9091}{186} 
\glyphat{210.920}{698.329}{pxsys}{10.9091}{20} 
\wordat{221.906}{698.329}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{237.102}{698.329}{pxsys}{10.9091}{185} 
\wordat{240.877}{698.329}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{246.768}{698.329}{NewPXMI}{10.9091}{64} 
\glyphat{252.364}{698.329}{pxsys}{10.9091}{186} 
\glyphat{258.560}{698.329}{pxsys}{10.9091}{184} 
\wordat{268.280}{698.329}{zpl-Regular-lf-t1}{10.9090}{10.9091}{43}
\wordat{281.011}{698.329}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{298.019}{698.329}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{305.906}{698.329}{pxsys}{10.9091}{184} 
\wordat{315.626}{698.329}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{322.891}{698.329}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{340.128}{698.329}{NewPXMI}{10.9091}{32} 
\glyphat{347.906}{698.329}{pxsys}{10.9091}{185} 
\glyphat{352.117}{698.329}{NewPXMI}{10.9091}{64} 
\glyphat{357.713}{698.329}{pxsys}{10.9091}{186} 
\glyphat{364.520}{698.329}{pxsys}{10.9091}{20} 
\wordat{375.506}{698.329}{zpl-Regular-lf-t1}{10.9090}{16.3637}{120}
\wordat{393.681}{698.329}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{408.877}{698.329}{pxsys}{10.9091}{185} 
\wordat{412.651}{698.329}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{418.542}{698.329}{NewPXMI}{10.9091}{64} 
\glyphat{424.139}{698.329}{pxsys}{10.9091}{186} 
\glyphat{428.088}{698.329}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{673.279}{zpl-Regular-lf-t1}{10.9090}{25.8264}{Since}
\wordat{109.268}{673.279}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{126.286}{673.279}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{141.483}{673.279}{pxsys}{10.9091}{185} 
\wordat{145.257}{673.279}{zpl-Regular-lf-t1}{10.9090}{5.4545}{3}
\glyphat{151.148}{673.279}{NewPXMI}{10.9091}{64} 
\glyphat{156.963}{673.279}{NewPXMI}{10.9091}{29} 
\glyphat{166.126}{673.279}{pxsys}{10.9091}{186} 
\glyphat{174.788}{673.279}{pxsys}{10.9091}{21} 
\wordat{187.639}{673.279}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{204.657}{673.279}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{219.854}{673.279}{pxsys}{10.9091}{185} 
\wordat{223.628}{673.279}{zpl-Regular-lf-t1}{10.9090}{5.4545}{3}
\glyphat{229.519}{673.279}{NewPXMI}{10.9091}{64} 
\glyphat{235.115}{673.279}{pxsys}{10.9091}{186} 
\glyphat{244.017}{673.279}{NewPXMI_gnu}{10.9091}{55} 
\wordat{256.454}{673.279}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{261.905}{673.279}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{269.093}{673.279}{zpl-Regular-lf-t1}{10.9090}{14.1761}{we}
\wordat{287.342}{673.279}{zpl-Regular-lf-t1}{10.9090}{31.1341}{obtain}
\glyphat{322.761}{673.279}{NewPXMI}{10.9091}{32} 
\glyphat{330.539}{673.279}{pxsys}{10.9091}{185} 
\glyphat{334.750}{673.279}{NewPXMI}{10.9091}{64} 
\glyphat{340.565}{673.279}{NewPXMI}{10.9091}{29} 
\glyphat{349.728}{673.279}{pxsys}{10.9091}{186} 
\glyphat{358.401}{673.279}{pxsys}{10.9091}{20} 
\wordat{371.252}{673.279}{zpl-Regular-lf-t1}{10.9090}{16.3637}{120}
\glyphat{387.834}{673.279}{NewPXMI}{10.9091}{32} 
\glyphat{395.612}{673.279}{pxsys}{10.9091}{185} 
\glyphat{399.823}{673.279}{NewPXMI}{10.9091}{64} 
\glyphat{405.419}{673.279}{pxsys}{10.9091}{186} 
\wordat{409.191}{673.279}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{419.940}{673.279}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{434.239}{673.279}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{453.912}{673.279}{zpl-Regular-lf-t1}{10.9090}{38.5115}{absence}
\wordat{496.484}{673.279}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{510.338}{673.279}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{79.370}{659.188}{zpl-Regular-lf-t1}{10.9090}{50.6946}{squarefree}
\wordat{132.792}{659.188}{zpl-Regular-lf-t1}{10.9090}{25.5600}{term,}
\wordat{161.079}{659.188}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{164.712}{659.188}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.5}
\wordat{183.803}{659.188}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{190.163}{659.188}{zpl-Regular-lf-t1}{10.9090}{31.0364}{would}
\wordat{223.927}{659.188}{zpl-Regular-lf-t1}{10.9090}{20.1927}{give}
\wordat{246.847}{659.188}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{252.301}{663.148}{zpl-Regular-lf-t1}{7.9700}{7.9701}{21}
\glyphat{260.987}{659.188}{NewPXMI}{10.9091}{32} 
\glyphat{268.765}{659.188}{pxsys}{10.9091}{185} 
\glyphat{272.976}{659.188}{NewPXMI}{10.9091}{64} 
\glyphat{278.572}{659.188}{pxsys}{10.9091}{186} 
\glyphat{285.609}{659.188}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{296.175}{668.789}{pxsys}{10.9091}{112} 
\glyphat{304.466}{659.188}{NewPXMI}{10.9091}{29} 
\glyphat{316.662}{659.188}{pxsys}{10.9091}{20} 
\wordat{327.648}{659.188}{zpl-Regular-lf-t1}{10.9090}{21.8182}{8192}
\glyphat{351.888}{659.188}{pxsys}{10.9091}{1} 
\wordat{357.255}{659.188}{zpl-Regular-lf-t1}{10.9090}{16.3637}{120}
\glyphat{373.837}{659.188}{NewPXMI}{10.9091}{32} 
\glyphat{381.615}{659.188}{pxsys}{10.9091}{185} 
\glyphat{385.826}{659.188}{NewPXMI}{10.9091}{64} 
\glyphat{391.422}{659.188}{pxsys}{10.9091}{186} 
\wordat{395.197}{659.188}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{400.652}{659.188}{zpl-Regular-lf-t1}{10.9090}{5.4546}{a}
\wordat{408.833}{659.188}{zpl-Regular-lf-t1}{10.9090}{66.7527}{contradiction.}
\put(508.601,659.188){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{634.138}{zpl-Bold-lf-t1}{10.9090}{21.8182}{12.3.}
\wordat{106.643}{634.138}{zpl-Bold-lf-t1}{10.9090}{61.1564}{Comparison}
\wordat{170.526}{634.138}{zpl-Bold-lf-t1}{10.9090}{23.2364}{with}
\wordat{196.490}{634.138}{zpl-Bold-lf-t1}{10.9090}{5.4545}{a}
\wordat{204.672}{634.138}{zpl-Bold-lf-t1}{10.9090}{57.4037}{congruence}
\wordat{264.803}{634.138}{zpl-Bold-lf-t1}{10.9090}{62.0728}{construction}
}
\layer{
\wordat{79.032}{616.062}{zpl-Regular-lf-t1}{10.9090}{18.4445}{The}
\wordat{100.198}{616.062}{zpl-Regular-lf-t1}{10.9090}{18.1029}{gap}
\wordat{121.022}{616.062}{zpl-Regular-lf-t1}{10.9090}{40.6902}{estimate}
\wordat{164.445}{616.062}{zpl-Regular-lf-t1}{10.9090}{29.3414}{leaves}
\wordat{196.519}{616.062}{zpl-Regular-lf-t1}{10.9090}{5.5091}{a}
\wordat{204.750}{616.062}{zpl-Regular-lf-t1}{10.9090}{27.8209}{factor}
\wordat{235.292}{616.062}{zpl-Regular-lf-t1}{10.9090}{9.6850}{of}
\wordat{247.709}{616.062}{zpl-Regular-lf-t1}{10.9090}{26.5648}{order}
\glyphat{277.217}{616.062}{NewPXMI}{10.9091}{32} 
\glyphat{284.995}{616.062}{pxsys}{10.9091}{185} 
\glyphat{288.988}{616.062}{NewPXMI}{10.9091}{45} 
\glyphat{297.650}{616.062}{pxsys}{10.9091}{186} 
\wordat{304.151}{616.062}{zpl-Regular-lf-t1}{10.9090}{40.6791}{between}
\wordat{347.563}{616.062}{zpl-Regular-lf-t1}{10.9090}{18.3563}{two}
\wordat{368.651}{616.062}{zpl-Regular-lf-t1}{10.9090}{54.9257}{elementary}
\wordat{426.299}{616.062}{zpl-Regular-lf-t1}{10.9090}{30.9832}{scales.}
\wordat{461.226}{616.062}{zpl-Regular-lf-t1}{10.9090}{15.5797}{We}
\wordat{479.539}{616.062}{zpl-Regular-lf-t1}{10.9090}{36.3711}{include}
\wordat{79.370}{601.971}{zpl-Regular-lf-t1}{10.9090}{15.3251}{the}
\wordat{97.428}{601.971}{zpl-Regular-lf-t1}{10.9090}{56.7533}{comparison}
\wordat{156.914}{601.971}{zpl-Regular-lf-t1}{10.9090}{9.4224}{to}
\wordat{169.069}{601.971}{zpl-Regular-lf-t1}{10.9090}{16.7243}{put}
\wordat{188.537}{601.971}{zpl-Regular-lf-t1}{10.9090}{15.3252}{the}
\wordat{206.595}{601.971}{zpl-Regular-lf-t1}{10.9090}{58.4476}{dependence}
\wordat{267.775}{601.971}{zpl-Regular-lf-t1}{10.9090}{12.3301}{on}
\glyphat{283.275}{601.971}{NewPXMI}{10.9091}{64} 
\wordat{291.606}{601.971}{zpl-Regular-lf-t1}{10.9090}{18.5060}{and}
\glyphat{313.065}{601.971}{NewPXMI}{10.9091}{45} 
\wordat{324.461}{601.971}{zpl-Regular-lf-t1}{10.9090}{9.5427}{in}
\wordat{336.736}{601.971}{zpl-Regular-lf-t1}{10.9090}{57.8683}{perspective.}
\wordat{398.562}{601.971}{zpl-Regular-lf-t1}{10.9090}{16.1013}{For}
\wordat{417.396}{601.971}{zpl-Regular-lf-t1}{10.9090}{44.4342}{historical}
\wordat{464.563}{601.971}{zpl-Regular-lf-t1}{10.9090}{36.2797}{bounds}
\wordat{503.575}{601.971}{zpl-Regular-lf-t1}{10.9090}{12.3301}{on}
\wordat{79.370}{587.879}{zpl-Regular-lf-t1}{10.9090}{22.9890}{gaps}
\wordat{105.553}{587.879}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{127.573}{587.879}{zpl-Regular-lf-t1}{10.9090}{25.6261}{more}
\wordat{156.382}{587.879}{zpl-Regular-lf-t1}{10.9090}{34.6392}{precise}
\wordat{194.215}{587.879}{zpl-Regular-lf-t1}{10.9090}{46.0558}{constants}
\wordat{243.453}{587.879}{zpl-Regular-lf-t1}{10.9090}{15.3779}{see}
\wordat{262.013}{587.879}{zpl-Regular-lf-t1}{10.9090}{28.6305}{Erd\char174{}s}
\wordat{293.826}{587.879}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{297.532}{587.879}{zpl-Regular-lf-t1}{10.9090}{5.4546}{5}
\wordat{302.986}{587.879}{zpl-Regular-lf-t1}{10.9090}{3.7054}{]}
\wordat{309.874}{587.879}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{331.906}{587.879}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{350.689}{587.879}{zpl-Regular-lf-t1}{10.9090}{51.6306}{discussion}
\wordat{405.502}{587.879}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{418.398}{587.879}{zpl-Regular-lf-t1}{10.9090}{25.1699}{Jiang}
\wordat{446.762}{587.879}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{450.463}{587.879}{zpl-Regular-lf-t1}{10.9090}{10.9091}{15}
\wordat{461.372}{587.879}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{467.459}{587.879}{zpl-Regular-lf-t1}{10.9090}{40.2474}{Sections}
\wordat{510.888}{587.879}{zpl-Regular-lf-t1}{10.9090}{5.5637}{1}
\wordat{79.370}{573.788}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{100.566}{573.788}{zpl-Regular-lf-t1}{10.9090}{11.8146}{5].}
\wordat{79.370}{551.727}{zpl-Bold-lf-t1}{10.9090}{58.7600}{Proposition}
\wordat{140.852}{551.727}{zpl-Bold-lf-t1}{10.9090}{22.0364}{12.2.}
\wordat{167.802}{551.727}{zpl-Italic-lf-t1}{10.9090}{14.0812}{Let}
\glyphat{184.825}{551.727}{NewPXMI}{10.9091}{28} 
\glyphat{193.029}{551.727}{pxsys}{10.9091}{185} 
\glyphat{197.021}{551.727}{NewPXMI}{10.9091}{45} 
\glyphat{205.683}{551.727}{pxsys}{10.9091}{186} 
\wordat{212.183}{551.727}{zpl-Italic-lf-t1}{10.9090}{9.3875}{be}
\wordat{224.292}{551.727}{zpl-Italic-lf-t1}{10.9090}{13.1998}{the}
\wordat{240.213}{551.727}{zpl-Italic-lf-t1}{10.9090}{29.2313}{largest}
\wordat{272.166}{551.727}{zpl-Italic-lf-t1}{10.9090}{34.4980}{number}
\wordat{309.385}{551.727}{zpl-Italic-lf-t1}{10.9090}{7.9551}{of}
\wordat{320.073}{551.727}{zpl-Italic-lf-t1}{10.9090}{51.0473}{consecutive}
\wordat{373.842}{551.727}{zpl-Italic-lf-t1}{10.9090}{61.3383}{nonsquarefree}
\wordat{437.902}{551.727}{zpl-Italic-lf-t1}{10.9090}{34.9167}{integers}
\wordat{475.540}{551.727}{zpl-Italic-lf-t1}{10.9090}{9.1891}{in}
\glyphat{487.453}{551.727}{pxsys}{10.9091}{187} 
\wordat{491.271}{551.727}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{497.053}{551.727}{NewPXMI}{10.9091}{150} 
\glyphat{502.038}{551.727}{NewPXMI}{10.9091}{45} 
\glyphat{510.700}{551.727}{pxsys}{10.9091}{188} 
\wordat{514.515}{551.727}{zpl-Italic-lf-t1}{10.9090}{2.7546}{.}
\wordat{79.065}{537.636}{zpl-Italic-lf-t1}{10.9090}{14.8255}{For}
\wordat{96.618}{537.636}{zpl-Italic-lf-t1}{10.9090}{10.9091}{all}
\wordat{110.254}{537.636}{zpl-Italic-lf-t1}{10.9090}{48.1855}{sufficiently}
\wordat{161.167}{537.636}{zpl-Italic-lf-t1}{10.9090}{21.2728}{large}
\glyphat{185.385}{537.636}{NewPXMI}{10.9091}{45} 
\wordat{194.047}{537.636}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{240.294}{523.545}{NewPXMI}{10.9091}{32} 
\glyphat{248.072}{523.545}{pxsys}{10.9091}{185} 
\glyphat{252.065}{523.545}{NewPXMI}{10.9091}{45} 
\glyphat{260.727}{523.545}{pxsys}{10.9091}{186} 
\glyphat{267.534}{523.545}{pxsys}{10.9091}{28} 
\glyphat{281.650}{523.545}{NewPXMI}{10.9091}{28} 
\glyphat{289.854}{523.545}{pxsys}{10.9091}{185} 
\glyphat{293.847}{523.545}{NewPXMI}{10.9091}{45} 
\glyphat{302.509}{523.545}{pxsys}{10.9091}{186} 
\glyphat{309.305}{523.545}{pxsys}{10.9091}{28} 
\glyphat{323.421}{523.545}{NewPXMI}{10.9091}{32} 
\glyphat{331.199}{523.545}{pxsys}{10.9091}{185} 
\glyphat{335.192}{523.545}{NewPXMI}{10.9091}{45} 
\glyphat{343.854}{523.545}{pxsys}{10.9091}{186} 
\wordat{347.629}{528.050}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{352.287}{523.545}{NewPXMI}{10.9091}{149} 
}
\layer{
\wordat{79.065}{502.978}{zpl-Italic-lf-t1}{10.9090}{14.8255}{For}
\wordat{96.618}{502.978}{zpl-Italic-lf-t1}{10.9090}{39.8291}{infinitely}
\wordat{139.174}{502.978}{zpl-Italic-lf-t1}{10.9090}{24.6873}{many}
\wordat{166.589}{502.978}{zpl-Italic-lf-t1}{10.9090}{25.4618}{prime}
\wordat{194.778}{502.978}{zpl-Italic-lf-t1}{10.9090}{30.9164}{moduli}
\glyphat{228.858}{502.978}{NewPXMI}{10.9091}{64} 
\wordat{237.181}{502.978}{zpl-Italic-lf-t1}{10.9090}{21.8182}{some}
\wordat{261.727}{502.978}{zpl-Italic-lf-t1}{10.9090}{33.8728}{reduced}
\wordat{298.327}{502.978}{zpl-Italic-lf-t1}{10.9090}{20.8036}{class}
\glyphat{322.294}{502.978}{NewPXMI}{10.9091}{48} 
\wordat{330.716}{502.978}{zpl-Regular-lf-t1}{10.9090}{22.2545}{mod}
\glyphat{356.429}{502.978}{NewPXMI}{10.9091}{64} 
\wordat{364.753}{502.978}{zpl-Italic-lf-t1}{10.9090}{14.5418}{has}
\glyphat{382.240}{502.978}{NewPXMI}{10.9091}{33} 
\glyphat{388.414}{502.978}{pxsys}{10.9091}{185} 
\glyphat{392.625}{502.978}{NewPXMI}{10.9091}{64} 
\glyphat{398.549}{502.978}{NewPXMI}{10.9091}{150} 
\glyphat{403.753}{502.978}{NewPXMI}{10.9091}{48} 
\glyphat{409.142}{502.978}{pxsys}{10.9091}{186} 
\glyphat{415.949}{502.978}{pxsys}{10.9091}{29} 
\glyphat{430.283}{502.978}{NewPXMI}{10.9091}{64} 
\glyphat{436.098}{502.978}{NewPXMI}{10.9091}{32} 
\glyphat{443.876}{502.978}{pxsys}{10.9091}{185} 
\glyphat{448.087}{502.978}{NewPXMI}{10.9091}{64} 
\glyphat{453.683}{502.978}{pxsys}{10.9091}{186} 
\wordat{457.458}{502.978}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{473.943}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.625}{473.943}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{132.713}{473.943}{zpl-Regular-lf-t1}{10.9090}{29.8100}{upper}
\wordat{165.983}{473.943}{zpl-Regular-lf-t1}{10.9090}{32.2135}{bound}
\wordat{201.657}{473.943}{zpl-Regular-lf-t1}{10.9090}{35.7297}{follows}
\wordat{240.848}{473.943}{zpl-Regular-lf-t1}{10.9090}{24.0015}{from}
\wordat{268.307}{473.943}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{271.940}{473.943}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.5}
\wordat{291.031}{473.943}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{298.124}{473.943}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{324.373}{473.943}{zpl-Regular-lf-t1}{10.9090}{20.1960}{step}
\wordat{348.030}{473.943}{zpl-Regular-lf-t1}{10.9090}{20.6634}{one.}
\wordat{374.824}{473.943}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{394.675}{473.943}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{413.736}{473.943}{zpl-Regular-lf-t1}{10.9090}{27.6068}{lower}
\wordat{444.804}{473.943}{zpl-Regular-lf-t1}{10.9090}{36.9314}{bounds}
\wordat{485.196}{473.943}{zpl-Regular-lf-t1}{10.9090}{20.5966}{take}
\glyphat{509.906}{473.943}{NewPXMI}{10.9091}{17} 
\wordat{79.370}{459.852}{zpl-Regular-lf-t1}{10.9090}{24.0452}{large}
\wordat{106.148}{459.852}{zpl-Regular-lf-t1}{10.9090}{18.5799}{and}
\wordat{127.450}{459.852}{zpl-Regular-lf-t1}{10.9090}{12.0281}{let}
\glyphat{142.533}{459.852}{NewPXMI}{10.9091}{63} 
\wordat{148.315}{458.216}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{153.125}{459.852}{NewPXMI}{10.9091}{150} 
\glyphat{158.067}{459.852}{NewPXMI}{10.9091}{149} 
\glyphat{162.965}{459.852}{NewPXMI}{10.9091}{149} 
\glyphat{167.874}{459.852}{NewPXMI}{10.9091}{149} 
\glyphat{172.936}{459.852}{NewPXMI}{10.9091}{150} 
\glyphat{178.020}{459.852}{NewPXMI}{10.9091}{63} 
\glyphat{184.283}{458.135}{NewPXMI}{7.9701}{17} 
\glyphat{188.667}{458.135}{pxsys}{7.9701}{0} 
\wordat{193.999}{458.135}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{201.209}{459.852}{zpl-Regular-lf-t1}{10.9090}{11.3257}{be}
\wordat{215.256}{459.852}{zpl-Regular-lf-t1}{10.9090}{15.3863}{the}
\wordat{233.375}{459.852}{zpl-Regular-lf-t1}{10.9090}{19.0408}{first}
\glyphat{255.797}{459.852}{NewPXMI}{10.9091}{17} 
\wordat{264.524}{459.852}{zpl-Regular-lf-t1}{10.9090}{36.4684}{primes.}
\wordat{304.932}{459.852}{zpl-Regular-lf-t1}{10.9090}{15.5180}{We}
\wordat{323.183}{459.852}{zpl-Regular-lf-t1}{10.9090}{16.5276}{use}
\glyphat{342.434}{459.852}{NewPXMI_gnu}{10.9091}{27} 
\glyphat{349.678}{459.852}{pxsys}{10.9091}{185} 
\glyphat{353.998}{459.852}{NewPXMI}{10.9091}{72} 
\glyphat{359.998}{459.852}{pxsys}{10.9091}{186} 
\glyphat{366.805}{459.852}{pxsys}{10.9091}{29} 
\glyphat{381.249}{459.852}{NewPXMI}{10.9091}{72} 
\glyphat{387.249}{459.852}{pxsys}{10.9091}{157} 
\wordat{392.529}{459.852}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{410.081}{459.852}{NewPXMI}{10.9091}{72} 
\wordat{416.084}{459.852}{zpl-Regular-lf-t1}{10.9090}{2.7437}{,}
\wordat{421.549}{459.852}{zpl-Regular-lf-t1}{10.9090}{29.9934}{which}
\wordat{454.275}{459.852}{zpl-Regular-lf-t1}{10.9090}{35.2283}{follows}
\wordat{492.236}{459.852}{zpl-Regular-lf-t1}{10.9090}{23.6721}{from}
\wordat{79.097}{445.761}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{84.711}{449.721}{NewPXMI}{7.9701}{60} 
\glyphat{91.809}{445.761}{pxsys}{10.9091}{157} 
\glyphat{97.089}{445.761}{pxsys}{10.9091}{185} 
\wordat{100.864}{445.761}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{106.536}{445.761}{NewPXMI}{10.9091}{60} 
\glyphat{118.416}{445.761}{pxsys}{10.9091}{184} 
\wordat{128.562}{445.761}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{134.016}{445.761}{pxsys}{10.9091}{186} 
\glyphat{141.882}{445.761}{pxsys}{10.9091}{20} 
\glyphat{154.842}{454.521}{txexs}{11.4873}{0} 
\wordat{158.439}{450.605}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{162.583}{450.605}{NewPXMI}{7.9701}{60} 
\glyphat{160.591}{441.997}{NewPXMI}{7.9701}{60} 
\glyphat{169.413}{454.521}{txexs}{11.4873}{1} 
\glyphat{177.788}{445.761}{pxsys}{10.9091}{20} 
\glyphat{189.832}{445.761}{pxsys}{10.9091}{185} 
\wordat{193.606}{445.761}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{199.279}{445.761}{NewPXMI}{10.9091}{60} 
\glyphat{208.312}{445.761}{pxsys}{10.9091}{186} 
\glyphat{212.085}{449.721}{NewPXMI_gnu}{7.9701}{27} 
\glyphat{217.377}{449.721}{pxsys}{7.9701}{185} 
}
\layer{
\wordat{220.135}{449.721}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{224.279}{449.721}{NewPXMI}{7.9701}{60} 
\glyphat{230.878}{449.721}{pxsys}{7.9701}{186} 
\wordat{234.134}{445.761}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{243.147}{445.761}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{263.020}{445.761}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{282.104}{445.761}{zpl-Regular-lf-t1}{10.9090}{34.3388}{second}
\wordat{319.936}{445.761}{zpl-Regular-lf-t1}{10.9090}{49.8391}{inequality}
\wordat{373.258}{445.761}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{399.062}{445.761}{zpl-Regular-lf-t1}{10.9090}{23.2894}{term}
\wordat{425.835}{445.761}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{439.108}{453.807}{txexs}{11.4873}{205} 
\glyphat{448.949}{443.230}{NewPXMI}{7.9701}{57} 
\glyphat{451.563}{443.230}{pxsys}{7.9701}{21} 
\wordat{457.373}{443.230}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{461.857}{445.761}{pxsys}{10.9091}{185} 
\glyphat{465.632}{445.761}{pxsys}{10.9091}{98} 
\wordat{470.868}{445.761}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{476.541}{445.761}{NewPXMI}{10.9091}{60} 
\glyphat{485.573}{445.761}{pxsys}{10.9091}{157} 
\glyphat{491.181}{445.761}{NewPXMI}{10.9091}{63} 
\glyphat{497.738}{449.721}{NewPXMI}{7.9701}{57} 
\glyphat{500.850}{445.761}{pxsys}{10.9091}{99} 
\glyphat{508.606}{445.761}{pxsys}{10.9091}{0} 
\wordat{79.370}{430.272}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{84.825}{430.272}{pxsys}{10.9091}{98} 
\glyphat{90.279}{430.272}{NewPXMI}{10.9091}{60} 
\glyphat{99.312}{430.272}{pxsys}{10.9091}{157} 
\glyphat{104.919}{430.272}{NewPXMI}{10.9091}{63} 
\glyphat{111.477}{434.232}{NewPXMI}{7.9701}{57} 
\glyphat{114.589}{430.272}{pxsys}{10.9091}{99} 
\glyphat{119.498}{430.272}{pxsys}{10.9091}{186} 
\wordat{126.418}{430.272}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{137.523}{430.272}{zpl-Regular-lf-t1}{10.9090}{21.3644}{zero}
\wordat{162.025}{430.272}{zpl-Regular-lf-t1}{10.9090}{10.4708}{or}
\wordat{175.645}{430.272}{zpl-Regular-lf-t1}{10.9090}{20.6634}{one.}
\wordat{201.505}{430.272}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{214.869}{430.272}{zpl-Regular-lf-t1}{10.9090}{48.3591}{particular}
\glyphat{266.705}{430.272}{NewPXMI}{10.9091}{63} 
\glyphat{272.965}{428.555}{NewPXMI}{7.9701}{17} 
\glyphat{277.349}{428.555}{pxsys}{7.9701}{0} 
\wordat{282.681}{428.555}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{290.775}{430.272}{pxsys}{10.9091}{20} 
\glyphat{302.993}{430.272}{NewPXMI}{10.9091}{17} 
\wordat{308.993}{434.232}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{316.622}{430.272}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{333.780}{430.272}{zpl-Regular-lf-t1}{10.9090}{24.3910}{large}
\glyphat{361.966}{430.272}{NewPXMI}{10.9091}{17} 
\wordat{367.966}{430.272}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{375.944}{430.272}{zpl-Regular-lf-t1}{10.9090}{14.7993}{Set}
\glyphat{394.104}{430.272}{NewPXMI}{10.9091}{23} 
\glyphat{401.356}{428.555}{NewPXMI}{7.9701}{17} 
\glyphat{409.849}{430.272}{pxmiaX}{10.9091}{61} 
\glyphat{420.758}{438.317}{txexs}{11.4873}{206} 
\glyphat{431.852}{427.740}{NewPXMI}{7.9701}{56} 
\glyphat{434.634}{427.740}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{440.619}{427.740}{NewPXMI}{7.9701}{17} 
\glyphat{447.646}{430.272}{NewPXMI}{10.9091}{63} 
\wordat{453.646}{434.353}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{453.667}{426.152}{NewPXMI}{7.9701}{56} 
\glyphat{461.741}{430.272}{pxsys}{10.9091}{20} 
\glyphat{473.959}{430.272}{NewPXMI}{10.9091}{17} 
\wordat{479.959}{434.232}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{484.422}{434.232}{NewPXMI}{7.9701}{17} 
\wordat{489.304}{430.272}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{497.282}{430.272}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{79.370}{416.181}{zpl-Regular-lf-t1}{10.9090}{39.4573}{Chinese}
\wordat{121.954}{416.181}{zpl-Regular-lf-t1}{10.9090}{51.3524}{remainder}
\wordat{176.444}{416.181}{zpl-Regular-lf-t1}{10.9090}{41.2266}{theorem}
\wordat{220.798}{416.181}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\wordat{249.255}{416.181}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{258.299}{416.181}{pxsys}{10.9091}{20} 
\glyphat{270.070}{416.181}{NewPXMI}{10.9091}{61} 
\glyphat{280.270}{416.181}{pxsys}{10.9091}{20} 
\glyphat{292.030}{416.181}{NewPXMI}{10.9091}{23} 
\glyphat{299.286}{414.464}{NewPXMI}{7.9701}{17} 
\wordat{307.300}{416.181}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{333.545}{416.181}{NewPXMI}{10.9091}{63} 
\wordat{339.545}{420.262}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{339.566}{412.061}{NewPXMI}{7.9701}{56} 
\glyphat{347.621}{416.181}{pxsys}{10.9091}{106} 
\glyphat{354.592}{416.181}{NewPXMI}{10.9091}{61} 
\glyphat{363.854}{416.181}{pxsys}{10.9091}{184} 
\glyphat{374.130}{416.181}{NewPXMI}{10.9091}{56} 
\wordat{380.841}{416.181}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{397.988}{416.181}{zpl-Regular-lf-t1}{10.9090}{27.1394}{every}
\wordat{428.265}{416.181}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{437.309}{416.181}{pxsys}{10.9091}{20} 
\glyphat{449.189}{416.181}{NewPXMI}{10.9091}{56} 
\glyphat{456.585}{416.181}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{468.367}{416.181}{NewPXMI}{10.9091}{17} 
\wordat{474.371}{416.181}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{482.305}{416.181}{zpl-Regular-lf-t1}{10.9090}{33.6044}{Taking}
\glyphat{80.025}{402.090}{NewPXMI}{10.9091}{17} 
\glyphat{89.058}{402.090}{pxmiaX}{10.9091}{61} 
\glyphat{99.389}{402.090}{pxsys}{10.9091}{98} 
\glyphat{104.625}{402.090}{pxsys}{10.9091}{185} 
\wordat{108.400}{402.090}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{125.625}{402.090}{NewPXMI}{10.9091}{45} 
\glyphat{134.287}{402.090}{pxsys}{10.9091}{186} 
}
\layer{
\glyphat{138.061}{402.090}{pxsys}{10.9091}{157} 
\glyphat{143.341}{402.090}{pxsys}{10.9091}{185} 
\wordat{147.116}{402.090}{zpl-Regular-lf-t1}{10.9090}{5.4545}{8}
\wordat{154.392}{402.090}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{171.400}{402.090}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{188.636}{402.090}{NewPXMI}{10.9091}{45} 
\glyphat{197.298}{402.090}{pxsys}{10.9091}{186} 
\glyphat{201.072}{402.090}{pxsys}{10.9091}{99} 
\wordat{208.709}{402.090}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\glyphat{236.472}{402.090}{NewPXMI}{10.9091}{23} 
\glyphat{243.726}{400.373}{NewPXMI}{7.9701}{17} 
\glyphat{251.032}{402.090}{pxsys}{10.9091}{184} 
\glyphat{261.407}{402.090}{NewPXMI}{10.9091}{17} 
\glyphat{270.439}{402.090}{pxsys}{10.9091}{20} 
\glyphat{281.643}{402.090}{NewPXMI}{10.9091}{45} 
\wordat{293.032}{402.090}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{309.494}{402.090}{zpl-Regular-lf-t1}{10.9090}{23.9019}{large}
\glyphat{336.341}{402.090}{NewPXMI}{10.9091}{45} 
\wordat{345.003}{402.090}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{387.998}{zpl-Regular-lf-t1}{10.9090}{22.7289}{Next}
\wordat{117.810}{387.998}{zpl-Regular-lf-t1}{10.9090}{32.2973}{choose}
\wordat{152.801}{387.998}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{160.841}{387.998}{zpl-Regular-lf-t1}{10.9090}{28.3203}{prime}
\glyphat{192.076}{387.998}{NewPXMI}{10.9091}{23} 
\glyphat{199.329}{386.282}{NewPXMI}{7.9701}{17} 
\glyphat{207.470}{387.998}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{218.477}{387.998}{NewPXMI}{10.9091}{64} 
\glyphat{227.106}{387.998}{pxsys}{10.9091}{20} 
\glyphat{238.299}{387.998}{NewPXMI}{10.9091}{23} 
\wordat{245.186}{392.080}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{245.555}{383.707}{NewPXMI}{7.9701}{17} 
\wordat{250.437}{387.998}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{255.815}{387.998}{zpl-Regular-lf-t1}{10.9090}{29.2182}{which}
\wordat{287.716}{387.998}{zpl-Regular-lf-t1}{10.9090}{26.1393}{exists}
\wordat{316.550}{387.998}{zpl-Regular-lf-t1}{10.9090}{13.4599}{for}
\wordat{332.704}{387.998}{zpl-Regular-lf-t1}{10.9090}{23.4131}{large}
\glyphat{359.466}{387.998}{NewPXMI}{10.9091}{17} 
\wordat{368.160}{387.998}{zpl-Regular-lf-t1}{10.9090}{11.5248}{by}
\wordat{382.379}{387.998}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{400.072}{387.998}{zpl-Regular-lf-t1}{10.9090}{24.4395}{same}
\wordat{427.206}{387.998}{zpl-Regular-lf-t1}{10.9090}{30.9502}{bound}
\wordat{460.840}{387.998}{zpl-Regular-lf-t1}{10.9090}{13.4599}{for}
\glyphat{476.995}{387.998}{NewPXMI_gnu}{10.9091}{27} 
\wordat{484.238}{387.998}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{490.834}{387.998}{zpl-Regular-lf-t1}{10.9090}{25.0703}{Solve}
\glyphat{79.806}{373.907}{NewPXMI}{10.9091}{48} 
\glyphat{89.362}{373.907}{pxsys}{10.9091}{17} 
\glyphat{100.839}{373.907}{pxsys}{10.9091}{0} 
\glyphat{108.573}{373.907}{NewPXMI}{10.9091}{64} 
\glyphat{114.497}{373.907}{NewPXMI}{10.9091}{56} 
\glyphat{122.919}{373.907}{pxsys}{10.9091}{185} 
\wordat{126.693}{373.907}{zpl-Regular-lf-t1}{10.9090}{22.2546}{mod}
\glyphat{152.919}{373.907}{NewPXMI}{10.9091}{63} 
\wordat{158.913}{377.989}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{158.934}{369.787}{NewPXMI}{7.9701}{56} 
\glyphat{163.397}{373.907}{pxsys}{10.9091}{186} 
\wordat{170.720}{373.907}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{188.279}{373.907}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\glyphat{204.197}{373.907}{NewPXMI}{10.9091}{56} 
\glyphat{212.172}{373.907}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{224.542}{373.907}{NewPXMI}{10.9091}{17} 
\wordat{234.088}{373.907}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{260.422}{373.907}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{270.044}{373.907}{pxsys}{10.9091}{20} 
\glyphat{282.611}{373.907}{NewPXMI}{10.9091}{48} 
\glyphat{292.167}{373.907}{pxsys}{10.9091}{20} 
\glyphat{304.506}{373.907}{NewPXMI}{10.9091}{23} 
\glyphat{311.764}{372.190}{NewPXMI}{7.9701}{17} 
\wordat{316.645}{373.907}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{325.825}{373.907}{zpl-Regular-lf-t1}{10.9090}{25.1031}{Then}
\glyphat{354.482}{373.907}{pxsys}{10.9091}{185} 
\glyphat{358.693}{373.907}{NewPXMI}{10.9091}{48} 
\glyphat{364.409}{373.907}{NewPXMI}{10.9091}{150} 
\glyphat{369.613}{373.907}{NewPXMI}{10.9091}{64} 
\glyphat{375.209}{373.907}{pxsys}{10.9091}{186} 
\glyphat{383.151}{373.907}{pxmiaX}{10.9091}{61} 
\wordat{394.617}{373.907}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{403.624}{373.907}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{426.012}{373.907}{zpl-Regular-lf-t1}{10.9090}{24.3576}{none}
\wordat{453.919}{373.907}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{467.250}{373.907}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{486.389}{373.907}{zpl-Regular-lf-t1}{10.9090}{19.3169}{first}
\glyphat{509.906}{373.907}{NewPXMI}{10.9091}{17} 
\wordat{79.043}{359.816}{zpl-Regular-lf-t1}{10.9090}{37.3397}{positive}
\wordat{119.107}{359.816}{zpl-Regular-lf-t1}{10.9090}{71.8913}{representatives}
\wordat{193.722}{359.816}{zpl-Regular-lf-t1}{10.9090}{7.6674}{is}
\wordat{204.102}{359.816}{zpl-Regular-lf-t1}{10.9090}{52.5137}{squarefree.}
\wordat{260.551}{359.816}{zpl-Regular-lf-t1}{10.9090}{30.1978}{Hence}
\glyphat{293.692}{359.816}{NewPXMI}{10.9091}{33} 
\glyphat{299.867}{359.816}{pxsys}{10.9091}{185} 
\glyphat{304.077}{359.816}{NewPXMI}{10.9091}{64} 
\glyphat{310.001}{359.816}{NewPXMI}{10.9091}{150} 
\glyphat{315.205}{359.816}{NewPXMI}{10.9091}{48} 
\glyphat{320.594}{359.816}{pxsys}{10.9091}{186} 
\glyphat{327.619}{359.816}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{338.627}{359.816}{NewPXMI}{10.9091}{64} 
\glyphat{344.877}{359.816}{NewPXMI}{10.9091}{17} 
\wordat{350.880}{359.816}{zpl-Regular-lf-t1}{10.9090}{2.6809}{.}
\wordat{357.496}{359.816}{zpl-Regular-lf-t1}{10.9090}{24.8896}{Since}
\wordat{385.106}{359.816}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
}
\layer{
\glyphat{391.039}{363.776}{NewPXMI}{7.9701}{17} 
\glyphat{398.951}{359.816}{pxsys}{10.9091}{20} 
\glyphat{410.155}{359.816}{NewPXMI}{10.9091}{23} 
\glyphat{417.405}{358.099}{NewPXMI}{7.9701}{17} 
\glyphat{425.546}{359.816}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{436.553}{359.816}{NewPXMI}{10.9091}{64} 
\glyphat{445.182}{359.816}{pxsys}{10.9091}{20} 
\glyphat{456.811}{359.816}{NewPXMI}{10.9091}{17} 
\wordat{462.814}{363.776}{zpl-Regular-lf-t1}{7.9700}{3.9850}{8}
\glyphat{467.277}{363.776}{NewPXMI}{7.9701}{17} 
\wordat{472.159}{359.816}{zpl-Regular-lf-t1}{10.9090}{2.6809}{,}
\wordat{477.564}{359.816}{zpl-Regular-lf-t1}{10.9090}{13.6405}{we}
\wordat{493.928}{359.816}{zpl-Regular-lf-t1}{10.9090}{21.9727}{have}
\glyphat{79.588}{345.725}{NewPXMI}{10.9091}{32} 
\glyphat{87.366}{345.725}{pxsys}{10.9091}{185} 
\glyphat{91.577}{345.725}{NewPXMI}{10.9091}{64} 
\glyphat{97.173}{345.725}{pxsys}{10.9091}{186} 
\glyphat{103.981}{345.725}{pxsys}{10.9091}{28} 
\glyphat{118.533}{345.725}{NewPXMI}{10.9091}{17} 
\wordat{124.533}{345.725}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{129.988}{345.725}{zpl-Regular-lf-t1}{10.9090}{10.0800}{as}
\wordat{142.795}{345.725}{zpl-Regular-lf-t1}{10.9090}{38.6182}{desired.}
\put(508.595,345.725){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{315.280}{zpl-Bold-lf-t1}{11.9550}{14.9440}{13.}
\wordat{100.531}{315.280}{zpl-Bold-lf-t1}{11.9550}{9.3011}{A}
\wordat{112.821}{315.280}{zpl-Bold-lf-t1}{11.9550}{45.3461}{uniform}
\wordat{161.156}{315.280}{zpl-Bold-lf-t1}{11.9550}{26.8753}{error}
\wordat{191.020}{315.280}{zpl-Bold-lf-t1}{11.9550}{15.8287}{for}
\wordat{209.837}{315.280}{zpl-Bold-lf-t1}{11.9550}{38.2208}{several}
\wordat{251.047}{315.280}{zpl-Bold-lf-t1}{11.9550}{31.8726}{linear}
\wordat{285.908}{315.280}{zpl-Bold-lf-t1}{11.9550}{32.0639}{forms}
\wordat{78.825}{294.215}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{97.586}{294.215}{zpl-Regular-lf-t1}{10.9090}{28.0741}{prove}
\wordat{128.670}{294.215}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{132.303}{294.215}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.9}
\wordat{151.394}{294.215}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{158.042}{294.215}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{173.075}{294.215}{zpl-Regular-lf-t1}{10.9090}{48.1143}{bounding}
\wordat{224.205}{294.215}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{242.810}{294.215}{zpl-Regular-lf-t1}{10.9090}{24.5913}{error}
\wordat{270.416}{294.215}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{283.213}{294.215}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{291.792}{294.215}{zpl-Regular-lf-t1}{10.9090}{47.5802}{truncated}
\wordat{342.388}{294.215}{zpl-Regular-lf-t1}{10.9090}{50.3064}{expansion}
\wordat{395.710}{294.215}{zpl-Regular-lf-t1}{10.9090}{12.5516}{on}
\wordat{411.277}{294.215}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{429.893}{294.215}{zpl-Regular-lf-t1}{10.9090}{16.8912}{full}
\wordat{449.799}{294.215}{zpl-Regular-lf-t1}{10.9090}{27.2396}{space}
\wordat{480.054}{294.215}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{492.851}{294.215}{zpl-Regular-lf-t1}{10.9090}{23.0557}{local}
\wordat{79.370}{280.124}{zpl-Regular-lf-t1}{10.9090}{39.2682}{records.}
\wordat{122.577}{280.124}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{143.919}{280.124}{zpl-Regular-lf-t1}{10.9090}{37.2096}{simpler}
\wordat{183.844}{280.124}{zpl-Regular-lf-t1}{10.9090}{24.3576}{sieve}
\wordat{210.917}{280.124}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{223.346}{280.124}{zpl-Regular-lf-t1}{10.9090}{35.5294}{Section}
\wordat{261.579}{280.124}{zpl-Regular-lf-t1}{10.9090}{11.1273}{11}
\wordat{275.422}{280.124}{zpl-Regular-lf-t1}{10.9090}{23.5564}{used}
\wordat{301.693}{280.124}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{320.009}{280.124}{zpl-Regular-lf-t1}{10.9090}{58.7075}{cancellation}
\glyphat{381.426}{280.124}{NewPXMI_gnu}{10.9091}{24} 
\glyphat{388.091}{280.124}{pxsys}{10.9091}{185} 
\glyphat{391.975}{280.124}{NewPXMI}{10.9091}{49} 
\glyphat{397.899}{280.124}{NewPXMI}{10.9091}{63} 
\glyphat{403.899}{280.124}{pxsys}{10.9091}{186} 
\glyphat{410.706}{280.124}{pxmiaX}{10.9091}{61} 
\glyphat{421.037}{280.124}{pxsys}{10.9091}{0} 
\glyphat{428.335}{280.124}{NewPXMI_gnu}{10.9091}{24} 
\glyphat{435.001}{280.124}{pxsys}{10.9091}{185} 
\glyphat{438.884}{280.124}{NewPXMI}{10.9091}{49} 
\glyphat{444.481}{280.124}{pxsys}{10.9091}{186} 
\wordat{448.250}{280.124}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{454.971}{280.124}{zpl-Regular-lf-t1}{10.9090}{15.1331}{An}
\wordat{472.808}{280.124}{zpl-Regular-lf-t1}{10.9090}{43.5188}{arbitrary}
\wordat{79.370}{266.033}{zpl-Regular-lf-t1}{10.9090}{17.1192}{test}
\wordat{99.224}{266.033}{zpl-Regular-lf-t1}{10.9090}{9.7713}{of}
\wordat{111.730}{266.033}{zpl-Regular-lf-t1}{10.9090}{15.5852}{the}
\wordat{130.050}{266.033}{zpl-Regular-lf-t1}{10.9090}{31.7372}{record}
\wordat{164.521}{266.033}{zpl-Regular-lf-t1}{10.9090}{16.7413}{has}
\wordat{183.997}{266.033}{zpl-Regular-lf-t1}{10.9090}{12.5393}{no}
\wordat{199.271}{266.033}{zpl-Regular-lf-t1}{10.9090}{50.5573}{analogous}
\wordat{252.563}{266.033}{zpl-Regular-lf-t1}{10.9090}{20.5986}{sign}
\wordat{275.896}{266.033}{zpl-Regular-lf-t1}{10.9090}{22.5440}{rule.}
\wordat{302.398}{266.033}{zpl-Regular-lf-t1}{10.9090}{8.6485}{A}
\wordat{313.781}{266.033}{zpl-Regular-lf-t1}{10.9090}{32.1819}{bound}
\wordat{348.697}{266.033}{zpl-Regular-lf-t1}{10.9090}{13.9955}{for}
\wordat{365.428}{266.033}{zpl-Regular-lf-t1}{10.9090}{30.6367}{mixed}
\wordat{398.799}{266.033}{zpl-Regular-lf-t1}{10.9090}{53.2697}{differences}
\wordat{454.803}{266.033}{zpl-Regular-lf-t1}{10.9090}{40.1635}{replaces}
\wordat{497.701}{266.033}{zpl-Regular-lf-t1}{10.9090}{18.2086}{this}
\wordat{79.370}{251.941}{zpl-Regular-lf-t1}{10.9090}{60.2837}{cancellation.}
\wordat{79.370}{226.891}{zpl-Bold-lf-t1}{10.9090}{21.8182}{13.1.}
\wordat{106.643}{226.891}{zpl-Bold-lf-t1}{10.9090}{21.1200}{Two}
\wordat{130.490}{226.891}{zpl-Bold-lf-t1}{10.9090}{36.3491}{choices}
\wordat{169.566}{226.891}{zpl-Bold-lf-t1}{10.9090}{10.3091}{of}
\wordat{182.603}{226.891}{zpl-Bold-lf-t1}{10.9090}{17.5637}{test}
\wordat{79.370}{208.815}{zpl-Regular-lf-t1}{10.9090}{30.8291}{Retain}
\wordat{112.926}{208.815}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{130.948}{208.815}{zpl-Regular-lf-t1}{10.9090}{21.1309}{data}
\wordat{154.806}{208.815}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
}
\layer{
\wordat{167.123}{208.815}{zpl-Regular-lf-t1}{10.9090}{34.8328}{Section}
\wordat{204.683}{208.815}{zpl-Regular-lf-t1}{10.9090}{10.9091}{12}
\wordat{215.592}{208.815}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{222.257}{208.815}{zpl-Regular-lf-t1}{10.9090}{34.5710}{Define,}
\wordat{259.556}{208.815}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\glyphat{276.345}{208.815}{NewPXMI}{10.9091}{50} 
\glyphat{284.363}{208.815}{pxmiaX}{10.9091}{61} 
\wordat{294.694}{208.815}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{300.476}{208.815}{NewPXMI}{10.9091}{150} 
\wordat{305.232}{208.815}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{310.687}{208.815}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{164.533}{178.323}{pxsys}{10.9091}{69} 
\glyphat{172.353}{176.687}{NewPXMI}{7.9701}{50} 
\glyphat{176.494}{178.323}{pxsys}{10.9091}{185} 
\glyphat{180.487}{178.323}{NewPXMI}{10.9091}{65} 
\glyphat{185.712}{178.323}{NewPXMI}{10.9091}{150} 
\glyphat{190.698}{178.323}{NewPXMI}{10.9091}{29} 
\glyphat{200.189}{178.323}{NewPXMI}{10.9091}{150} 
\glyphat{205.163}{178.323}{NewPXMI}{10.9091}{45} 
\glyphat{213.825}{178.323}{pxsys}{10.9091}{186} 
\glyphat{220.632}{178.323}{pxmiaX}{10.9091}{61} 
\glyphat{231.290}{178.323}{NewPXMI}{10.9091}{52} 
\wordat{236.296}{182.828}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{240.281}{182.828}{pxsys}{7.9701}{157} 
\wordat{244.139}{182.828}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{248.622}{188.477}{pxsys}{10.9091}{112} 
\glyphat{256.913}{178.323}{NewPXMI}{10.9091}{29} 
\glyphat{267.898}{178.323}{pxsys}{10.9091}{185} 
\wordat{271.673}{178.323}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{279.549}{178.323}{pxsys}{10.9091}{184} 
\wordat{289.269}{178.323}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{306.506}{178.323}{NewPXMI}{10.9091}{29} 
\glyphat{315.669}{178.323}{pxsys}{10.9091}{186} 
\glyphat{319.680}{182.828}{NewPXMI}{7.9701}{50} 
\glyphat{323.482}{182.828}{NewPXMI}{7.9701}{65} 
\glyphat{330.296}{194.537}{txexs}{11.4873}{18} 
\wordat{334.766}{178.323}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{342.642}{178.323}{pxsys}{10.9091}{184} 
\wordat{353.562}{186.608}{zpl-Regular-lf-t1}{10.9090}{16.3637}{512}
\glyphat{370.253}{186.608}{NewPXMI}{10.9091}{50} 
\glyphat{375.457}{186.608}{NewPXMI}{10.9091}{65} 
\wordat{382.177}{186.608}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{397.373}{186.608}{pxsys}{10.9091}{185} 
\wordat{401.148}{186.608}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{406.820}{186.608}{NewPXMI}{10.9091}{45} 
\glyphat{415.482}{186.608}{pxsys}{10.9091}{186} 
\wordat{373.210}{170.839}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{390.446}{170.839}{NewPXMI}{10.9091}{29} 
\glyphat{420.678}{194.537}{txexs}{11.4873}{19} 
\glyphat{427.830}{178.323}{NewPXMI}{10.9091}{149} 
\wordat{490.645}{178.323}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(13.1)}
\wordat{79.370}{139.533}{zpl-Bold-lf-t1}{10.9090}{58.1782}{Proposition}
\wordat{140.275}{139.533}{zpl-Bold-lf-t1}{10.9090}{21.8182}{13.1.}
\wordat{167.003}{139.533}{zpl-Italic-lf-t1}{10.9090}{6.6655}{If}
\glyphat{176.614}{139.533}{NewPXMI}{10.9091}{65} 
\glyphat{184.545}{139.533}{pxsys}{10.9091}{21} 
\wordat{195.530}{139.533}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{203.712}{139.533}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\glyphat{223.021}{139.533}{NewPXMI}{10.9091}{29} 
\glyphat{235.206}{139.533}{pxsys}{10.9091}{21} 
\wordat{246.192}{139.533}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{251.646}{139.533}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{257.101}{139.533}{zpl-Italic-lf-t1}{10.9090}{19.1237}{then}
\glyphat{164.852}{114.483}{pxsys}{10.9091}{106} 
\glyphat{168.343}{114.483}{NewPXMI}{10.9091}{35} 
\glyphat{180.190}{114.483}{pxsys}{10.9091}{0} 
\glyphat{190.128}{114.483}{NewPXMI}{10.9091}{29} 
\glyphat{199.292}{114.483}{pxmiaX}{10.9091}{83} 
\glyphat{208.041}{114.483}{pxsys}{10.9091}{106} 
\glyphat{214.237}{114.483}{pxsys}{10.9091}{20} 
\glyphat{225.223}{114.483}{pxsys}{10.9091}{69} 
\wordat{232.804}{112.847}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{237.287}{114.483}{pxsys}{10.9091}{185} 
\glyphat{241.280}{114.483}{NewPXMI}{10.9091}{65} 
\glyphat{246.505}{114.483}{NewPXMI}{10.9091}{150} 
\glyphat{251.491}{114.483}{NewPXMI}{10.9091}{29} 
\glyphat{260.982}{114.483}{NewPXMI}{10.9091}{150} 
\glyphat{265.956}{114.483}{NewPXMI}{10.9091}{45} 
\glyphat{274.618}{114.483}{pxsys}{10.9091}{186} 
\glyphat{278.720}{114.483}{NewPXMI}{10.9091}{150} 
\wordat{308.687}{114.483}{zpl-Regular-lf-t1}{10.9090}{17.7600}{sup}
\wordat{305.305}{103.943}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{309.290}{103.943}{pxsys}{7.9701}{20} 
\glyphat{315.658}{103.943}{NewPXMI}{7.9701}{54} 
\glyphat{320.042}{103.943}{pxsys}{7.9701}{20} 
\wordat{325.852}{103.943}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{331.710}{114.483}{NewPXMI}{10.9091}{26} 
\glyphat{338.644}{112.847}{NewPXMI}{7.9701}{29} 
\glyphat{345.837}{114.483}{pxsys}{10.9091}{185} 
\glyphat{350.375}{114.483}{NewPXMI}{10.9091}{54} 
\glyphat{356.375}{114.483}{pxsys}{10.9091}{186} 
\glyphat{363.182}{114.483}{pxsys}{10.9091}{20} 
\glyphat{374.168}{114.483}{pxsys}{10.9091}{69} 
\wordat{381.745}{112.847}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{386.228}{114.483}{pxsys}{10.9091}{185} 
\glyphat{390.221}{114.483}{NewPXMI}{10.9091}{65} 
\glyphat{395.446}{114.483}{NewPXMI}{10.9091}{150} 
\glyphat{400.432}{114.483}{NewPXMI}{10.9091}{29} 
\glyphat{409.922}{114.483}{NewPXMI}{10.9091}{150} 
\glyphat{414.897}{114.483}{NewPXMI}{10.9091}{45} 
}
\layer{
\glyphat{423.559}{114.483}{pxsys}{10.9091}{186} 
\glyphat{427.508}{114.483}{NewPXMI}{10.9091}{149} 
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(304.247,668.789){\rule{9.382bp}{0.638bp}}
\put(256.695,188.477){\rule{9.382bp}{0.638bp}}
\put(353.562,180.957){\rule{65.691bp}{0.644bp}}
}

\pdfbookmark[1]{13 A uniform error for several linear forms}{heading13}
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(120.221,748.197){\hyperlink{sheet28}{\linkarea{\rule{21.083bp}{12.335bp}}}}
\put(163.715,655.824){\hyperlink{sheet28}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(296.536,586.649){\hyperlink{sheet48}{\linkarea{\rule{7.447bp}{9.601bp}}}}
\put(449.466,586.649){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.868bp}}}}
\put(270.944,470.580){\hyperlink{sheet28}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(131.306,290.851){\hyperlink{sheet28}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(260.588,276.051){\hyperlink{sheet27}{\linkarea{\rule{13.120bp}{13.349bp}}}}
\put(203.686,206.139){\hyperlink{sheet31}{\linkarea{\rule{12.902bp}{11.647bp}}}}
}}
\finishsheet
\startsheet{34}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{34}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.370}{751.561}{zpl-Italic-lf-t1}{10.9090}{23.3564}{More}
\wordat{105.454}{751.561}{zpl-Italic-lf-t1}{10.9090}{41.9237}{generally,}
\wordat{150.105}{751.561}{zpl-Italic-lf-t1}{10.9090}{11.9564}{for}
\wordat{164.788}{751.561}{zpl-Italic-lf-t1}{10.9090}{16.2000}{any}
\wordat{183.716}{751.561}{zpl-Italic-lf-t1}{10.9090}{16.0909}{real}
\wordat{202.534}{751.561}{zpl-Italic-lf-t1}{10.9090}{9.0873}{or}
\wordat{214.348}{751.561}{zpl-Italic-lf-t1}{10.9090}{35.6837}{complex}
\wordat{252.759}{751.561}{zpl-Italic-lf-t1}{10.9090}{32.0946}{Banach}
\wordat{287.581}{751.561}{zpl-Italic-lf-t1}{10.9090}{23.2255}{space}
\wordat{313.534}{751.561}{zpl-Italic-lf-t1}{10.9090}{16.3636}{and}
\wordat{332.625}{751.561}{zpl-Italic-lf-t1}{10.9090}{16.2000}{any}
\wordat{351.552}{751.561}{zpl-Italic-lf-t1}{10.9090}{15.3164}{test}
\wordat{369.596}{751.561}{zpl-Italic-lf-t1}{10.9090}{19.7236}{with}
\wordat{392.047}{751.561}{zpl-Regular-lf-t1}{10.9090}{17.7600}{sup}
\glyphat{410.045}{748.086}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{418.307}{751.561}{pxsys}{10.9091}{107} 
\glyphat{424.754}{751.561}{NewPXMI}{10.9091}{54} 
\glyphat{430.754}{751.561}{pxsys}{10.9091}{185} 
\glyphat{434.856}{751.561}{NewPXMI_gnu}{10.9091}{36} 
\glyphat{442.994}{751.561}{pxsys}{10.9091}{186} 
\glyphat{446.769}{751.561}{pxsys}{10.9091}{107} 
\glyphat{455.485}{751.561}{pxsys}{10.9091}{20} 
\wordat{466.471}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{471.925}{751.561}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{477.380}{751.561}{zpl-Italic-lf-t1}{10.9090}{15.1527}{one}
\wordat{495.260}{751.561}{zpl-Italic-lf-t1}{10.9090}{14.5418}{has}
\glyphat{176.661}{717.719}{NewPXMI}{10.9091}{26} 
\glyphat{183.595}{716.083}{NewPXMI}{7.9701}{29} 
\glyphat{190.788}{717.719}{pxsys}{10.9091}{185} 
\glyphat{195.326}{717.719}{NewPXMI}{10.9091}{54} 
\glyphat{201.326}{717.719}{pxsys}{10.9091}{186} 
\wordat{208.133}{717.719}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{210.861}{717.719}{pxmiaX}{10.9091}{61} 
\glyphat{221.187}{737.912}{txexs}{11.4873}{13} 
\glyphat{221.187}{731.017}{txexs}{11.4873}{13} 
\glyphat{221.187}{724.123}{txexs}{11.4873}{13} 
\glyphat{221.187}{717.228}{txexs}{11.4873}{13} 
\glyphat{221.187}{710.334}{txexs}{11.4873}{13} 
\glyphat{231.364}{729.479}{txexs}{11.4873}{213} 
\wordat{226.194}{704.368}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{230.179}{704.368}{pxsys}{7.9701}{20} 
\glyphat{236.069}{704.368}{NewPXMI}{7.9701}{67} 
\glyphat{239.369}{704.368}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{245.035}{704.368}{NewPXMI}{7.9701}{29} 
\glyphat{254.312}{717.719}{NewPXMI}{10.9091}{54} 
\glyphat{260.312}{717.719}{pxsys}{10.9091}{185} 
\glyphat{264.087}{717.719}{pxsys}{10.9091}{82} 
\glyphat{272.650}{717.719}{pxsys}{10.9091}{185} 
\glyphat{276.534}{717.719}{NewPXMI}{10.9091}{67} 
\glyphat{280.821}{717.719}{pxsys}{10.9091}{186} 
\glyphat{284.596}{717.719}{pxsys}{10.9091}{186} 
\glyphat{290.792}{717.719}{pxsys}{10.9091}{0} 
\glyphat{300.730}{717.719}{NewPXMI}{10.9091}{29} 
\glyphat{309.895}{717.719}{txmiaSTbb}{11.4873}{69} 
\glyphat{317.678}{717.719}{NewPXMI}{10.9091}{54} 
\glyphat{323.678}{717.719}{pxsys}{10.9091}{185} 
\glyphat{327.452}{717.719}{pxsys}{10.9091}{82} 
\glyphat{336.015}{722.225}{pxsys}{7.9701}{3} 
\glyphat{339.613}{717.719}{pxsys}{10.9091}{186} 
\glyphat{343.388}{737.912}{txexs}{11.4873}{13} 
\glyphat{343.388}{731.017}{txexs}{11.4873}{13} 
\glyphat{343.388}{724.123}{txexs}{11.4873}{13} 
\glyphat{343.388}{717.228}{txexs}{11.4873}{13} 
\glyphat{343.388}{710.334}{txexs}{11.4873}{13} 
\glyphat{351.425}{717.719}{pxsys}{10.9091}{20} 
\glyphat{362.410}{717.719}{pxsys}{10.9091}{69} 
\wordat{369.990}{716.083}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{374.473}{717.719}{pxsys}{10.9091}{185} 
\glyphat{378.466}{717.719}{NewPXMI}{10.9091}{65} 
\glyphat{383.691}{717.719}{NewPXMI}{10.9091}{150} 
\glyphat{388.677}{717.719}{NewPXMI}{10.9091}{29} 
\glyphat{398.167}{717.719}{NewPXMI}{10.9091}{150} 
\glyphat{403.142}{717.719}{NewPXMI}{10.9091}{45} 
\glyphat{411.804}{717.719}{pxsys}{10.9091}{186} 
\glyphat{415.753}{717.719}{NewPXMI}{10.9091}{149} 
\wordat{78.705}{684.659}{zpl-Italic-lf-t1}{10.9090}{19.4158}{This}
\wordat{100.840}{684.659}{zpl-Italic-lf-t1}{10.9090}{35.9596}{estimate}
\wordat{139.508}{684.659}{zpl-Italic-lf-t1}{10.9090}{16.9806}{also}
\wordat{159.207}{684.659}{zpl-Italic-lf-t1}{10.9090}{23.0521}{holds}
\wordat{184.979}{684.659}{zpl-Italic-lf-t1}{10.9090}{11.9683}{for}
\wordat{199.655}{684.659}{zpl-Italic-lf-t1}{10.9090}{31.1438}{records}
\wordat{233.518}{684.659}{zpl-Italic-lf-t1}{10.9090}{31.2531}{defined}
\wordat{267.490}{684.659}{zpl-Italic-lf-t1}{10.9090}{10.5160}{by}
\wordat{280.718}{684.659}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{284.351}{684.659}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.7}
\wordat{303.442}{684.659}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{309.790}{684.659}{zpl-Italic-lf-t1}{10.9090}{34.2997}{without}
\wordat{346.809}{684.659}{zpl-Italic-lf-t1}{10.9090}{13.0712}{the}
\wordat{362.588}{684.659}{zpl-Italic-lf-t1}{10.9090}{56.6312}{admissibility}
\wordat{421.938}{684.659}{zpl-Italic-lf-t1}{10.9090}{53.3661}{assumption.}
\wordat{479.236}{684.659}{zpl-Italic-lf-t1}{10.9090}{16.3800}{The}
\wordat{498.335}{684.659}{zpl-Italic-lf-t1}{10.9090}{17.5703}{first}
\wordat{79.370}{670.568}{zpl-Italic-lf-t1}{10.9090}{35.9237}{estimate}
}
\layer{
\wordat{118.021}{670.568}{zpl-Italic-lf-t1}{10.9090}{36.3709}{assumes}
\wordat{157.119}{670.568}{zpl-Italic-lf-t1}{10.9090}{58.9200}{admissibility.}
\wordat{79.370}{642.152}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.417}{642.152}{zpl-Regular-lf-t1}{10.9090}{26.0968}{Work}
\wordat{139.236}{642.152}{zpl-Regular-lf-t1}{10.9090}{18.8894}{first}
\wordat{160.847}{642.152}{zpl-Regular-lf-t1}{10.9090}{22.3080}{with}
\wordat{185.877}{642.152}{zpl-Regular-lf-t1}{10.9090}{17.4523}{any}
\wordat{206.051}{642.152}{zpl-Regular-lf-t1}{10.9090}{24.8557}{finite}
\wordat{233.628}{642.152}{zpl-Regular-lf-t1}{10.9090}{13.3805}{set}
\glyphat{249.848}{642.152}{NewPXMI}{10.9091}{37} 
\wordat{259.785}{642.152}{zpl-Regular-lf-t1}{10.9090}{9.5699}{of}
\wordat{272.077}{642.152}{zpl-Regular-lf-t1}{10.9090}{36.1784}{primes,}
\wordat{310.988}{642.152}{zpl-Regular-lf-t1}{10.9090}{57.8985}{interpreting}
\wordat{371.608}{642.152}{zpl-Regular-lf-t1}{10.9090}{11.7801}{all}
\wordat{386.110}{642.152}{zpl-Regular-lf-t1}{10.9090}{25.3456}{other}
\wordat{414.188}{642.152}{zpl-Regular-lf-t1}{10.9090}{55.8409}{coordinates}
\wordat{472.751}{642.152}{zpl-Regular-lf-t1}{10.9090}{10.0598}{as}
\wordat{485.533}{642.152}{zpl-Regular-lf-t1}{10.9090}{32.2807}{empty.}
\wordat{79.370}{628.061}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\glyphat{97.937}{628.061}{NewPXMI}{10.9091}{42} 
\glyphat{110.330}{628.061}{pxsys}{10.9091}{18} 
\glyphat{121.425}{628.061}{NewPXMI}{10.9091}{37} 
\wordat{131.363}{628.061}{zpl-Regular-lf-t1}{10.9090}{16.6909}{put}
\glyphat{141.997}{603.126}{NewPXMI}{10.9091}{49} 
\glyphat{147.593}{603.126}{pxsys}{10.9091}{185} 
\glyphat{151.150}{603.126}{NewPXMI}{10.9091}{42} 
\glyphat{160.510}{603.126}{pxsys}{10.9091}{186} 
\glyphat{167.317}{603.126}{pxmiaX}{10.9091}{61} 
\glyphat{177.917}{614.886}{txexs}{11.4873}{214} 
\glyphat{177.882}{589.775}{NewPXMI}{7.9701}{63} 
\glyphat{182.266}{589.775}{pxsys}{7.9701}{50} 
\glyphat{186.920}{589.775}{NewPXMI}{7.9701}{42} 
\glyphat{195.904}{603.126}{NewPXMI}{10.9091}{63} 
\glyphat{202.231}{603.126}{NewPXMI}{10.9091}{150} 
\glyphat{229.035}{603.126}{NewPXMI}{10.9091}{30} 
\glyphat{232.614}{601.490}{NewPXMI}{7.9701}{42} 
\glyphat{239.950}{603.126}{pxsys}{10.9091}{185} 
\glyphat{243.834}{603.126}{NewPXMI}{10.9091}{67} 
\glyphat{248.121}{603.126}{pxsys}{10.9091}{186} 
\glyphat{254.928}{603.126}{pxmiaX}{10.9091}{61} 
\glyphat{265.528}{614.886}{txexs}{11.4873}{214} 
\glyphat{265.493}{589.775}{NewPXMI}{7.9701}{63} 
\glyphat{269.877}{589.775}{pxsys}{7.9701}{50} 
\glyphat{274.531}{589.775}{NewPXMI}{7.9701}{42} 
\wordat{283.188}{603.126}{zpl-Bold-lf-t1}{10.9090}{5.4546}{1}
\glyphat{288.722}{600.694}{NewPXMI}{7.9701}{67} 
\wordat{294.070}{600.694}{zpl-Regular-lf-t1}{7.9700}{16.2590}{mod}
\glyphat{312.784}{600.694}{NewPXMI}{7.9701}{63} 
\wordat{317.164}{602.997}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{320.701}{600.694}{pxsys}{7.9701}{50} 
\glyphat{325.356}{600.694}{NewPXMI}{7.9701}{42} 
\glyphat{331.818}{599.499}{NewPXMI}{6.0772}{63} 
\glyphat{336.484}{603.126}{NewPXMI}{10.9091}{150} 
\glyphat{363.288}{603.126}{NewPXMI}{10.9091}{28} 
\glyphat{371.458}{601.490}{NewPXMI}{7.9701}{67} 
\glyphat{375.088}{603.126}{pxsys}{10.9091}{185} 
\glyphat{378.644}{603.126}{NewPXMI}{10.9091}{42} 
\glyphat{388.004}{603.126}{pxsys}{10.9091}{186} 
\glyphat{394.812}{603.126}{pxmiaX}{10.9091}{61} 
\glyphat{405.906}{603.126}{NewPXMI}{10.9091}{54} 
\glyphat{411.906}{603.126}{pxsys}{10.9091}{185} 
\glyphat{415.681}{603.126}{pxsys}{10.9091}{82} 
\glyphat{424.244}{603.126}{pxsys}{10.9091}{185} 
\glyphat{428.128}{603.126}{NewPXMI}{10.9091}{67} 
\glyphat{432.415}{603.126}{pxsys}{10.9091}{186} 
\glyphat{436.190}{603.126}{pxsys}{10.9091}{106} 
\glyphat{439.189}{601.490}{NewPXMI}{7.9701}{42} 
\glyphat{446.526}{603.126}{pxsys}{10.9091}{186} 
\glyphat{450.475}{603.126}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{568.321}{zpl-Regular-lf-t1}{10.9090}{23.7172}{Here}
\wordat{105.812}{568.321}{zpl-Regular-lf-t1}{10.9090}{15.2181}{the}
\wordat{123.754}{568.321}{zpl-Regular-lf-t1}{10.9090}{48.6718}{restriction}
\wordat{175.151}{568.321}{zpl-Regular-lf-t1}{10.9090}{32.5311}{retains}
\wordat{210.406}{568.321}{zpl-Regular-lf-t1}{10.9090}{15.2181}{the}
\wordat{228.349}{568.321}{zpl-Regular-lf-t1}{10.9090}{55.6730}{coordinates}
\wordat{286.735}{568.321}{zpl-Regular-lf-t1}{10.9090}{9.4760}{in}
\glyphat{298.721}{568.321}{NewPXMI}{10.9091}{42} 
\wordat{310.805}{568.321}{zpl-Regular-lf-t1}{10.9090}{18.3768}{and}
\wordat{331.906}{568.321}{zpl-Regular-lf-t1}{10.9090}{29.1553}{erases}
\wordat{363.786}{568.321}{zpl-Regular-lf-t1}{10.9090}{11.7446}{all}
\wordat{378.255}{568.321}{zpl-Regular-lf-t1}{10.9090}{32.5854}{others.}
\wordat{414.770}{568.321}{zpl-Regular-lf-t1}{10.9090}{15.9779}{For}
\glyphat{433.800}{568.321}{NewPXMI}{10.9091}{50} 
\glyphat{441.818}{568.321}{pxmiaX}{10.9091}{61} 
\wordat{452.149}{568.321}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{460.322}{568.321}{zpl-Regular-lf-t1}{10.9090}{20.0918}{take}
\glyphat{483.901}{568.321}{NewPXMI}{10.9091}{54} 
\wordat{492.624}{568.321}{zpl-Regular-lf-t1}{10.9090}{9.3566}{to}
\wordat{504.705}{568.321}{zpl-Regular-lf-t1}{10.9090}{11.2019}{be}
\wordat{79.370}{554.230}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{98.008}{554.230}{zpl-Regular-lf-t1}{10.9090}{66.4299}{empty-record}
\wordat{167.476}{554.230}{zpl-Regular-lf-t1}{10.9090}{46.2672}{indicator,}
\wordat{216.859}{554.230}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{238.735}{554.230}{zpl-Regular-lf-t1}{10.9090}{14.0204}{for}
\glyphat{256.122}{554.230}{NewPXMI}{10.9091}{50} 
\glyphat{264.577}{554.230}{pxmiaX}{10.9091}{61} 
\wordat{275.344}{554.230}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{283.837}{554.230}{zpl-Regular-lf-t1}{10.9090}{20.5966}{take}
\wordat{307.482}{554.230}{zpl-Regular-lf-t1}{10.9090}{17.8370}{any}
\wordat{328.368}{554.230}{zpl-Regular-lf-t1}{10.9090}{41.2488}{function}
}
\layer{
\wordat{372.655}{554.230}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{385.474}{554.230}{zpl-Regular-lf-t1}{10.9090}{26.8835}{norm}
\wordat{415.406}{554.230}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{427.635}{554.230}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\wordat{454.763}{554.230}{zpl-Regular-lf-t1}{10.9090}{20.6634}{one.}
\wordat{480.300}{554.230}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{493.575}{554.230}{zpl-Regular-lf-t1}{10.9090}{22.3325}{both}
\wordat{79.370}{540.139}{zpl-Regular-lf-t1}{10.9090}{24.7746}{cases}
\glyphat{241.897}{526.048}{pxsys}{10.9091}{107} 
\glyphat{247.581}{526.048}{pxmiaX}{10.9091}{1} 
\glyphat{254.938}{524.411}{NewPXMI}{7.9701}{42} 
\glyphat{262.493}{526.048}{NewPXMI}{10.9091}{28} 
\glyphat{270.667}{524.411}{NewPXMI}{7.9701}{67} 
\glyphat{274.297}{526.048}{pxsys}{10.9091}{185} 
\glyphat{277.853}{526.048}{NewPXMI}{10.9091}{43} 
\glyphat{286.624}{526.048}{pxsys}{10.9091}{186} 
\glyphat{290.399}{526.048}{pxsys}{10.9091}{107} 
\glyphat{299.115}{526.048}{pxsys}{10.9091}{20} 
\glyphat{310.428}{526.048}{NewPXMI}{10.9091}{50} 
\glyphat{315.409}{530.553}{pxsys}{7.9701}{106} 
\glyphat{317.561}{530.553}{NewPXMI}{7.9701}{42} 
\glyphat{324.399}{530.553}{pxsys}{7.9701}{106} 
\glyphat{327.427}{526.048}{NewPXMI}{10.9091}{30} 
\glyphat{331.009}{524.411}{NewPXMI}{7.9701}{42} 
\glyphat{338.345}{526.048}{pxsys}{10.9091}{185} 
\glyphat{342.229}{526.048}{NewPXMI}{10.9091}{67} 
\glyphat{346.516}{526.048}{pxsys}{10.9091}{186} 
\glyphat{350.465}{526.048}{NewPXMI}{10.9091}{149} 
\wordat{490.636}{526.048}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(13.2)}
\wordat{79.370}{506.409}{zpl-Regular-lf-t1}{10.9090}{37.2653}{Indeed,}
\wordat{119.495}{506.409}{zpl-Regular-lf-t1}{10.9090}{6.9434}{if}
\wordat{129.265}{506.409}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{149.973}{506.409}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{162.591}{506.409}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{181.018}{506.409}{zpl-Regular-lf-t1}{10.9090}{34.1942}{primes}
\wordat{218.038}{506.409}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{230.432}{506.409}{NewPXMI}{10.9091}{42} 
\wordat{242.622}{506.409}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{262.206}{506.409}{zpl-Regular-lf-t1}{10.9090}{12.5516}{no}
\wordat{277.595}{506.409}{zpl-Regular-lf-t1}{10.9090}{13.3416}{hit}
\wordat{293.763}{506.409}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\glyphat{305.893}{506.409}{NewPXMI}{10.9091}{67} 
\wordat{310.181}{506.409}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{315.823}{506.409}{zpl-Regular-lf-t1}{10.9090}{35.0620}{adding}
\wordat{353.711}{506.409}{zpl-Regular-lf-t1}{10.9090}{6.8655}{it}
\wordat{363.403}{506.409}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{382.998}{506.409}{zpl-Regular-lf-t1}{10.9090}{12.5516}{no}
\wordat{398.376}{506.409}{zpl-Regular-lf-t1}{10.9090}{25.9933}{effect}
\wordat{427.207}{506.409}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{448.871}{506.409}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{467.298}{506.409}{zpl-Regular-lf-t1}{10.9090}{48.6039}{difference}
\wordat{79.065}{492.318}{zpl-Regular-lf-t1}{10.9090}{44.1455}{vanishes.}
\wordat{127.172}{492.318}{zpl-Regular-lf-t1}{10.9090}{7.2726}{If}
\wordat{137.180}{492.318}{zpl-Regular-lf-t1}{10.9090}{11.7446}{all}
\wordat{151.660}{492.318}{zpl-Regular-lf-t1}{10.9090}{15.7283}{hit,}
\wordat{170.124}{492.318}{zpl-Regular-lf-t1}{10.9090}{15.2181}{the}
\wordat{188.077}{492.318}{zpl-Regular-lf-t1}{10.9090}{37.1226}{triangle}
\wordat{227.935}{492.318}{zpl-Regular-lf-t1}{10.9090}{48.6175}{inequality}
\wordat{279.288}{492.318}{zpl-Regular-lf-t1}{10.9090}{24.6941}{gives}
\wordat{306.716}{492.318}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{312.171}{496.278}{pxsys}{7.9701}{106} 
\glyphat{314.323}{496.278}{NewPXMI}{7.9701}{42} 
\glyphat{321.161}{496.278}{pxsys}{7.9701}{106} 
\wordat{323.971}{492.318}{zpl-Regular-lf-t1}{10.9090}{2.7137}{.}
\wordat{330.647}{492.318}{zpl-Regular-lf-t1}{10.9090}{15.9779}{For}
\wordat{349.360}{492.318}{zpl-Regular-lf-t1}{10.9090}{15.2181}{the}
\wordat{367.313}{492.318}{zpl-Regular-lf-t1}{10.9090}{64.7799}{empty-record}
\wordat{434.829}{492.318}{zpl-Regular-lf-t1}{10.9090}{43.1468}{indicator}
\wordat{480.711}{492.318}{zpl-Regular-lf-t1}{10.9090}{8.9659}{at}
\wordat{492.412}{492.318}{zpl-Regular-lf-t1}{10.9090}{23.4892}{most}
\wordat{79.370}{478.227}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{97.392}{478.227}{zpl-Regular-lf-t1}{10.9090}{48.9382}{summand}
\wordat{149.057}{478.227}{zpl-Regular-lf-t1}{10.9090}{70.3855}{corresponding}
\wordat{222.170}{478.227}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\wordat{234.301}{478.227}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{252.323}{478.227}{zpl-Regular-lf-t1}{10.9090}{30.6000}{empty}
\wordat{285.650}{478.227}{zpl-Regular-lf-t1}{10.9090}{30.6437}{subset}
\wordat{319.021}{478.227}{zpl-Regular-lf-t1}{10.9090}{16.6473}{can}
\wordat{338.396}{478.227}{zpl-Regular-lf-t1}{10.9090}{38.7491}{survive.}
\wordat{79.010}{461.457}{zpl-Italic-lf-t1}{10.9090}{54.2344}{Comparison}
\wordat{136.694}{461.457}{zpl-Italic-lf-t1}{10.9090}{8.0339}{of}
\wordat{148.177}{461.457}{zpl-Italic-lf-t1}{10.9090}{36.0413}{retained}
\wordat{187.668}{461.457}{zpl-Italic-lf-t1}{10.9090}{27.9072}{terms.}
\wordat{221.027}{461.457}{zpl-Regular-lf-t1}{10.9090}{27.1172}{Write}
\glyphat{251.377}{461.457}{NewPXMI}{10.9091}{46} 
\glyphat{263.213}{461.457}{pxmiaX}{10.9091}{61} 
\glyphat{274.537}{471.058}{pxsys}{10.9091}{112} 
\glyphat{282.828}{461.457}{NewPXMI}{10.9091}{29} 
\wordat{295.439}{461.457}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{317.727}{461.457}{zpl-Regular-lf-t1}{10.9090}{28.6305}{retain}
\glyphat{349.586}{461.457}{NewPXMI}{10.9091}{42} 
\wordat{362.393}{461.457}{zpl-Regular-lf-t1}{10.9090}{6.9434}{if}
\glyphat{372.894}{461.457}{NewPXMI}{10.9091}{49} 
\glyphat{382.516}{461.457}{pxmiaX}{10.9091}{61} 
\glyphat{393.959}{461.457}{NewPXMI}{10.9091}{49} 
\glyphat{399.556}{461.457}{pxsys}{10.9091}{185} 
\glyphat{403.112}{461.457}{NewPXMI}{10.9091}{42} 
\glyphat{412.472}{461.457}{pxsys}{10.9091}{186} 
\glyphat{420.272}{461.457}{pxsys}{10.9091}{20} 
\glyphat{432.043}{461.457}{NewPXMI}{10.9091}{46} 
}
\layer{
\wordat{439.843}{461.457}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{448.723}{461.457}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{468.551}{461.457}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{477.564}{461.457}{zpl-Regular-lf-t1}{10.9090}{24.3353}{fixed}
\glyphat{505.127}{461.457}{NewPXMI}{10.9091}{42} 
\wordat{514.487}{461.457}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{79.370}{447.365}{pxmiaX}{10.9091}{1} 
\glyphat{86.727}{445.729}{NewPXMI}{7.9701}{42} 
\glyphat{94.282}{447.365}{NewPXMI}{10.9091}{28} 
\glyphat{102.456}{445.729}{NewPXMI}{7.9701}{67} 
\glyphat{106.086}{447.365}{pxsys}{10.9091}{185} 
\glyphat{109.861}{447.365}{pxsys}{10.9091}{156} 
\glyphat{117.857}{447.365}{pxsys}{10.9091}{186} 
\wordat{124.215}{447.365}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{134.446}{447.365}{zpl-Regular-lf-t1}{10.9090}{39.1074}{periodic}
\wordat{176.130}{447.365}{zpl-Regular-lf-t1}{10.9090}{37.2044}{modulo}
\glyphat{216.031}{447.365}{NewPXMI}{10.9091}{49} 
\wordat{221.628}{451.325}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{228.695}{447.365}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{249.382}{447.365}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{259.602}{447.365}{zpl-Regular-lf-t1}{10.9090}{49.0285}{supported}
\wordat{311.218}{447.365}{zpl-Regular-lf-t1}{10.9090}{12.0594}{on}
\wordat{325.865}{447.365}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{337.272}{447.365}{zpl-Regular-lf-t1}{10.9090}{23.1352}{most}
\glyphat{362.991}{455.411}{txexs}{11.4873}{206} 
\glyphat{374.085}{444.834}{NewPXMI}{7.9701}{63} 
\glyphat{378.469}{444.834}{pxsys}{7.9701}{50} 
\glyphat{383.123}{444.834}{NewPXMI}{7.9701}{42} 
\glyphat{392.387}{447.365}{NewPXMI}{10.9091}{68} 
\glyphat{398.691}{445.729}{NewPXMI}{7.9701}{63} 
\glyphat{406.603}{447.365}{pxsys}{10.9091}{20} 
\glyphat{417.807}{447.365}{NewPXMI}{10.9091}{65} 
\glyphat{422.703}{451.325}{pxsys}{7.9701}{106} 
\glyphat{424.855}{451.325}{NewPXMI}{7.9701}{42} 
\glyphat{431.693}{451.325}{pxsys}{7.9701}{106} 
\wordat{437.086}{447.365}{zpl-Regular-lf-t1}{10.9090}{34.5958}{classes.}
\wordat{475.573}{447.365}{zpl-Regular-lf-t1}{10.9090}{11.6210}{Its}
\wordat{489.782}{447.365}{zpl-Regular-lf-t1}{10.9090}{26.1286}{mean}
\wordat{79.370}{433.274}{zpl-Regular-lf-t1}{10.9090}{21.3755}{over}
\wordat{104.284}{433.274}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{113.375}{433.274}{zpl-Regular-lf-t1}{10.9090}{16.8912}{full}
\wordat{133.805}{433.274}{zpl-Regular-lf-t1}{10.9090}{32.5251}{period}
\wordat{169.857}{433.274}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{181.352}{433.274}{zpl-Regular-lf-t1}{10.9090}{34.3499}{exactly}
\wordat{219.240}{433.274}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{238.368}{433.274}{zpl-Regular-lf-t1}{10.9090}{56.6379}{expectation}
\wordat{298.533}{433.274}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{311.852}{433.274}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{330.980}{433.274}{zpl-Regular-lf-t1}{10.9090}{71.7932}{corresponding}
\wordat{406.301}{433.274}{zpl-Regular-lf-t1}{10.9090}{31.2676}{model}
\wordat{441.107}{433.274}{zpl-Regular-lf-t1}{10.9090}{51.3857}{difference.}
\wordat{498.846}{433.274}{zpl-Regular-lf-t1}{10.9090}{17.0582}{Put}
\glyphat{79.588}{419.183}{NewPXMI}{10.9091}{60} 
\glyphat{91.653}{419.183}{pxmiaX}{10.9091}{61} 
\glyphat{102.312}{419.183}{NewPXMI}{10.9091}{50} 
\glyphat{107.515}{419.183}{NewPXMI}{10.9091}{65} 
\wordat{112.409}{419.183}{zpl-Regular-lf-t1}{10.9090}{2.7791}{.}
\wordat{119.123}{419.183}{zpl-Regular-lf-t1}{10.9090}{29.3806}{When}
\glyphat{151.332}{419.183}{NewPXMI}{10.9091}{49} 
\glyphat{159.961}{419.183}{pxsys}{10.9091}{20} 
\glyphat{170.728}{419.183}{NewPXMI}{10.9091}{46} 
\wordat{181.243}{419.183}{zpl-Regular-lf-t1}{10.9090}{15.5851}{the}
\wordat{199.541}{419.183}{zpl-Regular-lf-t1}{10.9090}{59.2169}{discrepancy}
\wordat{261.481}{419.183}{zpl-Regular-lf-t1}{10.9090}{23.9780}{from}
\wordat{288.182}{419.183}{zpl-Regular-lf-t1}{10.9090}{19.4314}{that}
\wordat{310.337}{419.183}{zpl-Regular-lf-t1}{10.9090}{27.1684}{mean}
\wordat{340.229}{419.183}{zpl-Regular-lf-t1}{10.9090}{26.7126}{times}
\glyphat{369.874}{419.183}{NewPXMI}{10.9091}{29} 
\wordat{381.757}{419.183}{zpl-Regular-lf-t1}{10.9090}{7.9482}{is}
\wordat{392.429}{419.183}{zpl-Regular-lf-t1}{10.9090}{9.1821}{at}
\wordat{404.323}{419.183}{zpl-Regular-lf-t1}{10.9090}{24.0670}{most}
\glyphat{431.323}{419.183}{NewPXMI}{10.9091}{60} 
\glyphat{440.356}{423.143}{pxsys}{7.9701}{106} 
\glyphat{442.508}{423.143}{NewPXMI}{7.9701}{42} 
\glyphat{449.346}{423.143}{pxsys}{7.9701}{106} 
\wordat{454.875}{419.183}{zpl-Regular-lf-t1}{10.9090}{12.0057}{by}
\wordat{469.593}{419.183}{zpl-Regular-lf-t1}{10.9090}{46.3109}{rounding}
\wordat{78.912}{405.092}{zpl-Regular-lf-t1}{10.9090}{31.7062}{within}
\wordat{113.332}{405.092}{zpl-Regular-lf-t1}{10.9090}{21.7634}{each}
\wordat{137.820}{405.092}{zpl-Regular-lf-t1}{10.9090}{25.3237}{class.}
\wordat{167.073}{405.092}{zpl-Regular-lf-t1}{10.9090}{15.9779}{For}
\glyphat{185.878}{405.092}{NewPXMI}{10.9091}{49} 
\glyphat{194.736}{405.092}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{205.089}{405.092}{NewPXMI}{10.9091}{46} 
\wordat{215.602}{405.092}{zpl-Regular-lf-t1}{10.9090}{15.2181}{the}
\wordat{233.534}{405.092}{zpl-Regular-lf-t1}{10.9090}{40.4006}{absolute}
\wordat{276.659}{405.092}{zpl-Regular-lf-t1}{10.9090}{26.1378}{value}
\wordat{305.510}{405.092}{zpl-Regular-lf-t1}{10.9090}{9.5411}{of}
\wordat{317.765}{405.092}{zpl-Regular-lf-t1}{10.9090}{15.2181}{the}
\wordat{335.708}{405.092}{zpl-Regular-lf-t1}{10.9090}{37.5784}{omitted}
\wordat{376.000}{405.092}{zpl-Regular-lf-t1}{10.9090}{30.5013}{model}
\wordat{409.215}{405.092}{zpl-Regular-lf-t1}{10.9090}{25.4322}{term,}
\wordat{437.371}{405.092}{zpl-Regular-lf-t1}{10.9090}{50.6581}{multiplied}
\wordat{490.743}{405.092}{zpl-Regular-lf-t1}{10.9090}{11.7121}{by}
\glyphat{505.392}{405.092}{NewPXMI}{10.9091}{29} 
\wordat{514.556}{405.092}{zpl-Regular-lf-t1}{10.9090}{2.7136}{,}
\wordat{79.370}{391.001}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{89.897}{391.001}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{101.635}{391.001}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\glyphat{128.188}{391.001}{NewPXMI}{10.9091}{29} 
}
\layer{
\glyphat{137.570}{391.001}{NewPXMI}{10.9091}{60} 
\glyphat{146.603}{394.961}{pxsys}{7.9701}{106} 
\glyphat{148.755}{394.961}{NewPXMI}{7.9701}{42} 
\glyphat{155.593}{394.961}{pxsys}{7.9701}{106} 
\glyphat{158.402}{391.001}{pxsys}{10.9091}{157} 
\glyphat{163.791}{391.001}{NewPXMI}{10.9091}{49} 
\wordat{169.388}{394.961}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{173.871}{391.001}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{180.536}{391.001}{zpl-Regular-lf-t1}{10.9090}{6.6873}{T}
\wordat{186.133}{391.001}{zpl-Regular-lf-t1}{10.9090}{36.6328}{ogether}
\wordat{225.493}{391.001}{zpl-Regular-lf-t1}{10.9090}{25.1455}{these}
\wordat{253.366}{391.001}{zpl-Regular-lf-t1}{10.9090}{18.8182}{cost}
\wordat{274.911}{391.001}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{286.649}{391.001}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\glyphat{200.268}{360.969}{NewPXMI}{10.9091}{25} 
\glyphat{208.915}{359.333}{NewPXMI}{7.9701}{60} 
\glyphat{216.012}{360.969}{pxsys}{10.9091}{185} 
\glyphat{219.896}{360.969}{NewPXMI}{10.9091}{37} 
\glyphat{227.434}{360.969}{NewPXMI}{10.9091}{150} 
\glyphat{232.419}{360.969}{NewPXMI}{10.9091}{29} 
\glyphat{241.583}{360.969}{pxsys}{10.9091}{186} 
\glyphat{248.379}{360.969}{pxmiaX}{10.9091}{61} 
\glyphat{260.033}{372.729}{txexs}{11.4873}{213} 
\glyphat{258.553}{347.618}{NewPXMI}{7.9701}{42} 
\glyphat{265.391}{347.618}{pxsys}{7.9701}{18} 
\glyphat{271.281}{347.618}{NewPXMI}{7.9701}{37} 
\glyphat{278.586}{360.969}{NewPXMI}{10.9091}{60} 
\glyphat{287.619}{365.475}{pxsys}{7.9701}{106} 
\glyphat{289.771}{365.475}{NewPXMI}{7.9701}{42} 
\glyphat{296.609}{365.475}{pxsys}{7.9701}{106} 
\wordat{301.237}{360.969}{zpl-Regular-lf-t1}{10.9090}{19.1564}{min}
\glyphat{321.312}{377.183}{txexs}{11.4873}{18} 
\glyphat{334.167}{368.355}{NewPXMI}{10.9091}{46} 
\glyphat{327.087}{353.393}{NewPXMI}{10.9091}{49} 
\glyphat{332.683}{353.393}{pxsys}{10.9091}{185} 
\glyphat{336.240}{353.393}{NewPXMI}{10.9091}{42} 
\glyphat{345.600}{353.393}{pxsys}{10.9091}{186} 
\glyphat{350.897}{360.969}{NewPXMI}{10.9091}{150} 
\glyphat{365.823}{368.355}{NewPXMI}{10.9091}{29} 
\glyphat{356.965}{353.041}{NewPXMI}{10.9091}{49} 
\glyphat{362.561}{353.041}{pxsys}{10.9091}{185} 
\glyphat{366.118}{353.041}{NewPXMI}{10.9091}{42} 
\glyphat{375.478}{353.041}{pxsys}{10.9091}{186} 
\wordat{379.252}{356.193}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{385.161}{377.183}{txexs}{11.4873}{19} 
\glyphat{392.313}{360.969}{NewPXMI}{10.9091}{149} 
\wordat{490.637}{360.969}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(13.3)}
\wordat{78.705}{325.230}{zpl-Italic-lf-t1}{10.9090}{16.0364}{The}
\wordat{97.318}{325.230}{zpl-Italic-lf-t1}{10.9090}{40.2513}{discarded}
\wordat{140.156}{325.230}{zpl-Italic-lf-t1}{10.9090}{29.5283}{sample}
\wordat{172.261}{325.230}{zpl-Italic-lf-t1}{10.9090}{26.8128}{terms.}
\wordat{204.526}{325.230}{zpl-Regular-lf-t1}{10.9090}{17.9714}{Use}
\wordat{225.074}{325.230}{zpl-Regular-lf-t1}{10.9090}{35.8787}{Lemma}
\wordat{263.530}{325.230}{zpl-Regular-lf-t1}{10.9090}{13.3636}{5.3}
\wordat{279.470}{325.230}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{290.877}{325.230}{zpl-Regular-lf-t1}{10.9090}{21.4353}{each}
\glyphat{315.004}{325.230}{NewPXMI}{10.9091}{67} 
\wordat{321.868}{325.230}{zpl-Regular-lf-t1}{10.9090}{21.8950}{with}
\glyphat{346.453}{325.230}{NewPXMI}{10.9091}{40} 
\glyphat{355.878}{325.230}{pxmiaX}{10.9091}{61} 
\glyphat{366.318}{325.230}{NewPXMI}{10.9091}{37} 
\wordat{373.525}{325.230}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\glyphat{378.914}{325.230}{NewPXMI}{10.9091}{70} 
\glyphat{387.357}{323.594}{NewPXMI}{7.9701}{63} 
\glyphat{395.269}{325.230}{pxmiaX}{10.9091}{61} 
\wordat{405.600}{325.230}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{422.934}{325.230}{NewPXMI}{10.9091}{63} 
\wordat{431.516}{325.230}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{451.975}{325.230}{NewPXMI}{10.9091}{41} 
\glyphat{462.371}{325.230}{pxmiaX}{10.9091}{61} 
\wordat{472.702}{325.230}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{489.491}{325.230}{NewPXMI}{10.9091}{46} 
\wordat{497.294}{325.230}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{503.858}{325.230}{zpl-Regular-lf-t1}{10.9090}{12.4763}{By}
\wordat{79.010}{311.139}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{82.643}{311.139}{zpl-Regular-lf-t1}{10.9090}{19.0909}{13.2}
\wordat{101.734}{311.139}{zpl-Regular-lf-t1}{10.9090}{6.3600}{),}
\wordat{110.821}{311.139}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{128.843}{311.139}{zpl-Regular-lf-t1}{10.9090}{20.8364}{sum}
\wordat{152.406}{311.139}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{164.723}{311.139}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{182.745}{311.139}{zpl-Regular-lf-t1}{10.9090}{28.7346}{errors}
\wordat{214.207}{311.139}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{224.734}{311.139}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{236.472}{311.139}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\wordat{207.194}{291.069}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{197.623}{276.200}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{214.423}{276.200}{NewPXMI}{10.9091}{46} 
\glyphat{236.241}{295.444}{txexs}{11.4873}{213} 
\glyphat{234.761}{270.333}{NewPXMI}{7.9701}{42} 
\glyphat{241.599}{270.333}{pxsys}{7.9701}{18} 
\glyphat{247.489}{270.333}{NewPXMI}{7.9701}{37} 
\glyphat{225.313}{262.382}{NewPXMI}{7.9701}{49} 
\glyphat{229.402}{262.382}{pxmiaX}{7.9701}{61} 
\glyphat{234.813}{262.382}{NewPXMI}{7.9701}{49} 
\glyphat{238.902}{262.382}{pxsys}{7.9701}{185} 
\glyphat{241.500}{262.382}{NewPXMI}{7.9701}{42} 
\glyphat{248.339}{262.382}{pxsys}{7.9701}{186} 
\glyphat{251.096}{262.382}{pxsys}{7.9701}{20} 
\glyphat{256.747}{262.382}{NewPXMI}{7.9701}{46} 
}
\layer{
\glyphat{264.591}{283.684}{NewPXMI}{10.9091}{50} 
\glyphat{269.576}{288.189}{pxsys}{7.9701}{106} 
\glyphat{271.728}{288.189}{NewPXMI}{7.9701}{42} 
\glyphat{278.566}{288.189}{pxsys}{7.9701}{106} 
\glyphat{280.878}{288.189}{pxsys}{7.9701}{184} 
\wordat{286.210}{288.189}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{298.177}{295.444}{txexs}{11.4873}{213} 
\wordat{293.007}{270.333}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{296.992}{270.333}{pxsys}{7.9701}{20} 
\glyphat{302.882}{270.333}{NewPXMI}{7.9701}{67} 
\glyphat{306.182}{270.333}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{311.848}{270.333}{NewPXMI}{7.9701}{29} 
\glyphat{292.671}{262.382}{NewPXMI}{7.9701}{30} 
\glyphat{295.283}{261.075}{NewPXMI}{6.0772}{42} 
\glyphat{300.995}{262.382}{pxsys}{7.9701}{185} 
\glyphat{303.832}{262.382}{NewPXMI}{7.9701}{67} 
\glyphat{306.965}{262.382}{pxsys}{7.9701}{186} 
\glyphat{309.722}{262.382}{pxmiaX}{7.9701}{61} 
\wordat{315.054}{262.382}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{339.495}{295.444}{txexs}{11.4873}{213} 
\glyphat{334.671}{269.878}{NewPXMI}{7.9701}{63} 
\glyphat{339.055}{269.878}{pxsys}{7.9701}{50} 
\glyphat{343.948}{269.878}{NewPXMI}{7.9701}{37} 
\glyphat{349.216}{269.878}{pxsys}{7.9701}{110} 
\glyphat{352.915}{269.878}{NewPXMI}{7.9701}{42} 
\glyphat{337.170}{260.466}{NewPXMI}{7.9701}{49} 
\glyphat{341.498}{260.466}{NewPXMI}{7.9701}{63} 
\glyphat{346.049}{260.466}{NewPXMI_gnu}{7.9701}{55} 
\glyphat{351.397}{260.466}{NewPXMI}{7.9701}{46} 
\glyphat{323.665}{249.748}{NewPXMI}{7.9701}{67} 
\wordat{329.013}{249.748}{zpl-Regular-lf-t1}{7.9700}{16.2590}{mod}
\glyphat{347.719}{249.748}{NewPXMI}{7.9701}{63} 
\wordat{352.106}{252.641}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{355.643}{249.748}{pxsys}{7.9701}{50} 
\glyphat{360.298}{249.748}{NewPXMI}{7.9701}{42} 
\glyphat{366.760}{248.553}{NewPXMI}{6.0772}{63} 
\wordat{372.419}{283.684}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{389.764}{283.684}{NewPXMI}{10.9091}{63} 
\glyphat{395.939}{283.684}{NewPXMI}{10.9091}{149} 
\wordat{490.641}{283.684}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(13.4)}
\wordat{79.370}{226.165}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{93.513}{226.165}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{115.322}{226.165}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{129.020}{226.165}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{148.537}{226.165}{zpl-Regular-lf-t1}{10.9090}{33.2261}{classes}
\wordat{185.680}{226.165}{zpl-Regular-lf-t1}{10.9090}{14.0204}{for}
\glyphat{203.835}{226.165}{NewPXMI}{10.9091}{30} 
\glyphat{207.417}{224.528}{NewPXMI}{7.9701}{42} 
\glyphat{214.754}{226.165}{pxsys}{10.9091}{185} 
\glyphat{218.638}{226.165}{NewPXMI}{10.9091}{67} 
\glyphat{222.925}{226.165}{pxsys}{10.9091}{186} 
\glyphat{231.390}{226.165}{pxmiaX}{10.9091}{61} 
\wordat{243.369}{226.165}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{252.747}{226.165}{zpl-Regular-lf-t1}{10.9090}{25.8709}{write}
\glyphat{282.647}{226.165}{NewPXMI}{10.9091}{67} 
\glyphat{291.625}{226.165}{pxmiaX}{10.9091}{61} 
\glyphat{303.712}{226.165}{NewPXMI}{10.9091}{69} 
\glyphat{312.800}{226.165}{pxsys}{10.9091}{184} 
\glyphat{323.294}{226.165}{NewPXMI}{10.9091}{49} 
\wordat{328.894}{230.125}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{334.141}{226.165}{NewPXMI}{10.9091}{57} 
\wordat{341.640}{226.165}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{368.346}{226.165}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{378.491}{226.165}{pxsys}{10.9091}{20} 
\glyphat{391.233}{226.165}{NewPXMI}{10.9091}{69} 
\glyphat{402.153}{226.165}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{414.492}{226.165}{NewPXMI}{10.9091}{49} 
\wordat{420.084}{230.125}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{424.567}{226.165}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{431.568}{226.165}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{441.713}{226.165}{pxsys}{10.9091}{20} 
\glyphat{455.110}{226.165}{NewPXMI}{10.9091}{57} 
\glyphat{463.608}{226.165}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{476.164}{226.165}{NewPXMI}{10.9091}{31} 
\wordat{480.503}{226.165}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{490.807}{226.165}{zpl-Regular-lf-t1}{10.9090}{25.1031}{Then}
\glyphat{79.697}{212.074}{NewPXMI}{10.9091}{31} 
\glyphat{87.072}{212.074}{pxsys}{10.9091}{20} 
\glyphat{98.057}{212.074}{pxsys}{10.9091}{100} 
\glyphat{103.184}{212.074}{NewPXMI}{10.9091}{29} 
\glyphat{112.348}{212.074}{pxsys}{10.9091}{157} 
\glyphat{117.737}{212.074}{NewPXMI}{10.9091}{49} 
\wordat{123.329}{216.034}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{127.812}{212.074}{pxsys}{10.9091}{101} 
\glyphat{135.754}{212.074}{pxsys}{10.9091}{20} 
\wordat{146.739}{212.074}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{152.412}{212.074}{NewPXMI}{10.9091}{29} 
\glyphat{161.576}{212.074}{pxsys}{10.9091}{157} 
\glyphat{166.965}{212.074}{NewPXMI}{10.9091}{49} 
\wordat{172.556}{216.034}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{177.039}{212.074}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{183.704}{212.074}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{202.490}{212.074}{zpl-Regular-lf-t1}{10.9090}{26.6073}{every}
\wordat{231.825}{212.074}{zpl-Regular-lf-t1}{10.9090}{28.8982}{prime}
\wordat{263.450}{212.074}{zpl-Regular-lf-t1}{10.9090}{9.5237}{in}
\wordat{275.701}{212.074}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{293.723}{212.074}{zpl-Regular-lf-t1}{10.9090}{25.4073}{inner}
\wordat{321.857}{212.074}{zpl-Regular-lf-t1}{10.9090}{20.8364}{sum}
\wordat{345.421}{212.074}{zpl-Regular-lf-t1}{10.9090}{24.8291}{there}
\wordat{372.977}{212.074}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
}
\layer{
\wordat{383.505}{212.074}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{395.243}{212.074}{zpl-Regular-lf-t1}{10.9090}{21.8728}{least}
\wordat{419.843}{212.074}{zpl-Regular-lf-t1}{10.9090}{17.5309}{one}
\glyphat{440.428}{212.074}{NewPXMI}{10.9091}{56} 
\wordat{446.734}{212.074}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{463.195}{212.074}{zpl-Regular-lf-t1}{10.9090}{29.8145}{which}
\glyphat{164.122}{188.880}{NewPXMI}{10.9091}{63} 
\put(173.149,188.880){\scalebox{0.9998}{$\nmid$}}
\glyphat{181.397}{188.880}{NewPXMI}{10.9091}{64} 
\glyphat{187.014}{187.244}{NewPXMI}{7.9701}{56} 
\glyphat{190.235}{188.880}{NewPXMI}{10.9091}{49} 
\wordat{195.832}{193.386}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{200.642}{188.880}{NewPXMI}{10.9091}{150} 
\glyphat{227.555}{188.880}{NewPXMI}{10.9091}{63} 
\wordat{233.551}{193.386}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{241.065}{188.880}{pxsys}{10.9091}{106} 
\glyphat{247.480}{188.880}{NewPXMI}{10.9091}{33} 
\glyphat{253.890}{187.244}{NewPXMI}{7.9701}{56} 
\glyphat{257.003}{188.880}{pxsys}{10.9091}{185} 
\glyphat{260.887}{188.880}{NewPXMI}{10.9091}{69} 
\glyphat{266.887}{188.880}{pxsys}{10.9091}{186} 
\glyphat{273.083}{188.880}{pxsys}{10.9091}{184} 
\glyphat{283.239}{188.880}{NewPXMI}{10.9091}{64} 
\glyphat{288.861}{187.244}{NewPXMI}{7.9701}{56} 
\glyphat{292.082}{188.880}{NewPXMI}{10.9091}{49} 
\wordat{297.679}{193.386}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{302.925}{188.880}{NewPXMI}{10.9091}{57} 
\glyphat{306.830}{188.880}{NewPXMI}{10.9091}{150} 
\glyphat{333.743}{188.880}{NewPXMI}{10.9091}{63} 
\wordat{339.740}{193.386}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{347.482}{188.880}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{358.271}{188.880}{NewPXMI}{10.9091}{29} 
\glyphat{367.435}{188.880}{pxsys}{10.9091}{157} 
\glyphat{372.824}{188.880}{NewPXMI}{10.9091}{49} 
\wordat{378.418}{193.386}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{383.229}{188.880}{NewPXMI}{10.9091}{150} 
\glyphat{399.233}{188.880}{NewPXMI}{10.9091}{63} 
\wordat{405.229}{193.386}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{412.742}{188.880}{pxsys}{10.9091}{21} 
\glyphat{424.055}{188.880}{NewPXMI}{10.9091}{31} 
\glyphat{428.571}{188.880}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{165.687}{zpl-Regular-lf-t1}{10.9090}{68.0544}{Overcounting}
\wordat{151.052}{165.687}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{166.708}{165.687}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\glyphat{186.153}{165.687}{NewPXMI}{10.9091}{65} 
\wordat{194.686}{165.687}{zpl-Regular-lf-t1}{10.9090}{40.1584}{possible}
\wordat{238.483}{165.687}{zpl-Regular-lf-t1}{10.9090}{28.6638}{forms}
\wordat{270.774}{165.687}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{293.251}{165.687}{zpl-Regular-lf-t1}{10.9090}{43.9861}{applying}
\wordat{340.876}{165.687}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{344.509}{165.687}{zpl-Regular-lf-t1}{10.9090}{13.6364}{4.2}
\wordat{358.145}{165.687}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{365.412}{165.687}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{378.642}{165.687}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{404.580}{165.687}{zpl-Regular-lf-t1}{10.9090}{49.2271}{shortened}
\wordat{457.446}{165.687}{zpl-Regular-lf-t1}{10.9090}{58.4627}{progression}
\wordat{79.370}{151.596}{zpl-Regular-lf-t1}{10.9090}{25.2015}{gives}
\wordat{107.295}{151.596}{zpl-Regular-lf-t1}{10.9090}{9.1461}{at}
\wordat{119.165}{151.596}{zpl-Regular-lf-t1}{10.9090}{23.9614}{most}
\wordat{145.860}{151.596}{zpl-Regular-lf-t1}{10.9090}{16.3636}{128}
\glyphat{162.442}{151.596}{NewPXMI}{10.9091}{65} 
\glyphat{167.340}{160.090}{pxsys}{10.9091}{112} 
\glyphat{175.740}{151.596}{NewPXMI}{10.9091}{31} 
\wordat{181.904}{151.596}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{197.100}{151.596}{pxsys}{10.9091}{185} 
\wordat{200.875}{151.596}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{206.547}{151.596}{NewPXMI}{10.9091}{45} 
\glyphat{215.209}{151.596}{pxsys}{10.9091}{186} 
\glyphat{222.006}{151.596}{pxsys}{10.9091}{20} 
\wordat{232.991}{151.596}{zpl-Regular-lf-t1}{10.9090}{16.3636}{256}
\glyphat{249.573}{151.596}{NewPXMI}{10.9091}{65} 
\glyphat{254.471}{151.596}{pxsys}{10.9091}{185} 
\glyphat{258.027}{151.596}{NewPXMI}{10.9091}{46} 
\glyphat{265.827}{151.596}{pxsys}{10.9091}{157} 
\glyphat{271.216}{151.596}{NewPXMI}{10.9091}{49} 
\glyphat{276.813}{151.596}{pxsys}{10.9091}{186} 
\wordat{282.409}{151.596}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{297.606}{151.596}{pxsys}{10.9091}{185} 
\wordat{301.380}{151.596}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{307.053}{151.596}{NewPXMI}{10.9091}{45} 
\glyphat{315.715}{151.596}{pxsys}{10.9091}{186} 
\wordat{322.216}{151.596}{zpl-Regular-lf-t1}{10.9090}{13.9406}{for}
\wordat{338.892}{151.596}{zpl-Regular-lf-t1}{10.9090}{18.1261}{this}
\wordat{359.753}{151.596}{zpl-Regular-lf-t1}{10.9090}{25.8327}{class.}
\wordat{389.516}{151.596}{zpl-Regular-lf-t1}{10.9090}{21.1490}{This}
\wordat{413.400}{151.596}{zpl-Regular-lf-t1}{10.9090}{20.0970}{step}
\wordat{436.221}{151.596}{zpl-Regular-lf-t1}{10.9090}{22.8098}{does}
\wordat{461.766}{151.596}{zpl-Regular-lf-t1}{10.9090}{15.9337}{not}
\wordat{480.423}{151.596}{zpl-Regular-lf-t1}{10.9090}{35.4771}{impose}
\wordat{79.370}{137.505}{zpl-Regular-lf-t1}{10.9090}{54.6127}{restrictions}
\wordat{137.276}{137.505}{zpl-Regular-lf-t1}{10.9090}{12.5516}{on}
\wordat{153.122}{137.505}{zpl-Regular-lf-t1}{10.9090}{34.1942}{primes}
\wordat{190.598}{137.505}{zpl-Regular-lf-t1}{10.9090}{42.2614}{dividing}
\wordat{236.153}{137.505}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{255.036}{137.505}{zpl-Regular-lf-t1}{10.9090}{24.9140}{steps}
\wordat{283.244}{137.505}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{296.319}{137.505}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{315.202}{137.505}{zpl-Regular-lf-t1}{10.9090}{25.9043}{other}
\wordat{344.400}{137.505}{zpl-Regular-lf-t1}{10.9090}{31.4457}{forms.}
\wordat{381.464}{137.505}{zpl-Regular-lf-t1}{10.9090}{59.0858}{Multiplying}
}
\layer{
\wordat{443.833}{137.505}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{459.133}{137.505}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{471.618}{137.505}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{499.208}{137.505}{NewPXMI}{10.9091}{65} 
\glyphat{504.106}{141.465}{pxsys}{7.9701}{106} 
\glyphat{506.258}{141.465}{NewPXMI}{7.9701}{42} 
\glyphat{513.096}{141.465}{pxsys}{7.9701}{106} 
\wordat{79.370}{123.414}{zpl-Regular-lf-t1}{10.9090}{32.5746}{classes}
\wordat{114.672}{123.414}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{135.868}{123.414}{zpl-Regular-lf-t1}{10.9090}{26.7927}{using}
\wordat{165.388}{123.414}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{182.188}{123.414}{NewPXMI}{10.9091}{46} 
\glyphat{193.010}{123.414}{pxmiaX}{10.9091}{61} 
\wordat{204.539}{127.712}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{204.539}{119.650}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{211.537}{123.414}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{228.773}{123.414}{NewPXMI}{10.9091}{29} 
\wordat{237.937}{123.414}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{243.392}{123.414}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{247.024}{123.414}{zpl-Regular-lf-t1}{10.9090}{19.0909}{13.4}
\wordat{266.115}{123.414}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{272.475}{123.414}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{283.003}{123.414}{zpl-Regular-lf-t1}{10.9090}{43.4728}{bounded}
\wordat{329.203}{123.414}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\wordat{240.277}{101.240}{zpl-Regular-lf-t1}{10.9090}{16.3636}{512}
\glyphat{256.859}{101.240}{NewPXMI}{10.9091}{60} 
\wordat{267.713}{101.240}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{282.910}{101.240}{pxsys}{10.9091}{185} 
\wordat{286.684}{101.240}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{292.357}{101.240}{NewPXMI}{10.9091}{45} 
\glyphat{301.019}{101.240}{pxsys}{10.9091}{186} 
\wordat{259.335}{85.471}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{276.571}{85.471}{NewPXMI}{10.9091}{29} 
\glyphat{308.021}{92.955}{NewPXMI}{10.9091}{25} 
\glyphat{316.668}{91.318}{NewPXMI}{7.9701}{60} 
\glyphat{323.765}{92.955}{pxsys}{10.9091}{185} 
\glyphat{327.649}{92.955}{NewPXMI}{10.9091}{37} 
\glyphat{335.187}{92.955}{NewPXMI}{10.9091}{150} 
\glyphat{340.172}{92.955}{NewPXMI}{10.9091}{29} 
\glyphat{349.336}{92.955}{pxsys}{10.9091}{186} 
\glyphat{353.285}{92.955}{NewPXMI}{10.9091}{149} 
\wordat{490.642}{92.955}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(13.5)}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(282.610,471.058){\rule{9.382bp}{0.638bp}}
\put(326.978,363.604){\rule{22.396bp}{0.644bp}}
\put(356.856,363.604){\rule{26.879bp}{0.644bp}}
\put(197.623,286.318){\rule{24.596bp}{0.644bp}}
\put(175.412,160.090){\rule{4.669bp}{0.638bp}}
\put(204.539,126.048){\rule{3.985bp}{0.644bp}}
\put(240.277,95.589){\rule{64.513bp}{0.644bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(283.355,681.296){\hyperlink{sheet28}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(262.536,320.362){\hyperlink{sheet13}{\linkarea{\rule{15.356bp}{13.839bp}}}}
\put(81.647,307.775){\hyperlink{sheet34}{\linkarea{\rule{21.083bp}{12.335bp}}}}
\put(343.513,162.324){\hyperlink{sheet11}{\linkarea{\rule{15.628bp}{12.334bp}}}}
\put(246.025,120.050){\hyperlink{sheet34}{\linkarea{\rule{21.083bp}{12.335bp}}}}
}}
\finishsheet
\startsheet{35}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{35}
\wordat{78.945}{751.561}{zpl-Italic-lf-t1}{10.9090}{49.8764}{Uniformity}
\wordat{131.549}{751.561}{zpl-Italic-lf-t1}{10.9090}{9.0982}{in}
\wordat{143.374}{751.561}{zpl-Italic-lf-t1}{10.9090}{13.0582}{the}
\wordat{159.160}{751.561}{zpl-Italic-lf-t1}{10.9090}{25.4618}{prime}
\wordat{187.349}{751.561}{zpl-Italic-lf-t1}{10.9090}{14.8473}{set.}
\wordat{207.651}{751.561}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\glyphat{226.327}{751.561}{NewPXMI_gnu}{10.9091}{19} 
\glyphat{235.382}{751.561}{pxmiaX}{10.9091}{61} 
\glyphat{245.702}{751.561}{pxsys}{10.9091}{185} 
\wordat{249.476}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{257.363}{751.561}{pxsys}{10.9091}{184} 
\wordat{267.083}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{284.320}{751.561}{NewPXMI}{10.9091}{29} 
\glyphat{293.483}{751.561}{pxsys}{10.9091}{186} 
\glyphat{297.253}{755.521}{pxsys}{7.9701}{0} 
\wordat{302.585}{755.521}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{309.795}{751.561}{zpl-Regular-lf-t1}{10.9090}{13.8873}{we}
\wordat{326.410}{751.561}{zpl-Regular-lf-t1}{10.9090}{22.3746}{have}
\glyphat{171.071}{724.769}{NewPXMI}{10.9091}{25} 
\glyphat{179.718}{723.133}{NewPXMI}{7.9701}{60} 
\glyphat{186.815}{724.769}{pxsys}{10.9091}{185} 
\glyphat{190.699}{724.769}{NewPXMI}{10.9091}{37} 
\glyphat{198.237}{724.769}{NewPXMI}{10.9091}{150} 
\glyphat{203.222}{724.769}{NewPXMI}{10.9091}{29} 
\glyphat{212.386}{724.769}{pxsys}{10.9091}{186} 
\glyphat{219.182}{724.769}{pxsys}{10.9091}{20} 
\glyphat{229.950}{724.769}{NewPXMI}{10.9091}{46} 
\wordat{237.752}{729.275}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{241.737}{729.275}{pxsys}{7.9701}{184} 
\glyphat{246.989}{729.275}{NewPXMI_gnu}{7.9701}{19} 
\glyphat{253.705}{736.529}{txexs}{11.4873}{214} 
\glyphat{254.335}{711.418}{NewPXMI}{7.9701}{63} 
\glyphat{258.719}{711.418}{pxsys}{7.9701}{50} 
\glyphat{263.612}{711.418}{NewPXMI}{7.9701}{37} 
\glyphat{269.272}{724.769}{pxsys}{10.9091}{185} 
\wordat{273.047}{724.769}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{280.923}{724.769}{pxsys}{10.9091}{184} 
\glyphat{290.861}{724.769}{NewPXMI}{10.9091}{60} 
\glyphat{300.221}{724.769}{NewPXMI}{10.9091}{63} 
\glyphat{306.226}{729.275}{pxsys}{7.9701}{0} 
\wordat{311.558}{729.275}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{315.543}{729.275}{pxsys}{7.9701}{0} 
\glyphat{320.795}{729.275}{NewPXMI_gnu}{7.9701}{19} 
\glyphat{325.693}{724.769}{pxsys}{10.9091}{186} 
\glyphat{219.187}{691.626}{pxsys}{10.9091}{20} 
\glyphat{230.500}{691.626}{NewPXMI}{10.9091}{52} 
\wordat{235.504}{696.131}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{239.489}{696.131}{pxsys}{7.9701}{157} 
\wordat{243.347}{696.131}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{247.830}{701.779}{pxsys}{10.9091}{112} 
\glyphat{256.121}{691.626}{NewPXMI}{10.9091}{29} 
\glyphat{267.434}{691.626}{NewPXMI_gnu}{10.9091}{18} 
\glyphat{273.270}{691.626}{pxsys}{10.9091}{185} 
\wordat{277.045}{691.626}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{284.921}{691.626}{pxsys}{10.9091}{184} 
\glyphat{294.532}{691.626}{NewPXMI_gnu}{10.9091}{19} 
\glyphat{300.554}{691.626}{pxsys}{10.9091}{186} 
\glyphat{304.489}{696.131}{NewPXMI}{7.9701}{60} 
\glyphat{314.616}{691.626}{pxsys}{10.9091}{20} 
\glyphat{325.929}{691.626}{NewPXMI}{10.9091}{52} 
\wordat{330.934}{696.131}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{334.919}{696.131}{pxsys}{7.9701}{157} 
\wordat{338.777}{696.131}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{343.260}{701.779}{pxsys}{10.9091}{112} 
\glyphat{351.551}{691.626}{NewPXMI}{10.9091}{29} 
\glyphat{362.536}{691.626}{pxsys}{10.9091}{185} 
\wordat{366.311}{691.626}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{374.187}{691.626}{pxsys}{10.9091}{184} 
\wordat{383.907}{691.626}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{401.144}{691.626}{NewPXMI}{10.9091}{29} 
\glyphat{410.307}{691.626}{pxsys}{10.9091}{186} 
\glyphat{414.238}{696.131}{NewPXMI}{7.9701}{60} 
\glyphat{421.510}{691.626}{NewPXMI}{10.9091}{149} 
\wordat{490.641}{691.626}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(13.6)}
\wordat{79.370}{666.576}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{100.044}{666.576}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{119.918}{666.576}{zpl-Regular-lf-t1}{10.9090}{19.3170}{first}
\wordat{143.519}{666.576}{zpl-Regular-lf-t1}{10.9090}{18.2821}{line}
\wordat{166.085}{666.576}{zpl-Regular-lf-t1}{10.9090}{16.7577}{use}
\wordat{187.128}{666.576}{zpl-Regular-lf-t1}{10.9090}{19.1564}{min}
\glyphat{206.284}{666.576}{pxsys}{10.9091}{185} 
\glyphat{210.386}{666.576}{NewPXMI}{10.9091}{71} 
\glyphat{216.713}{666.576}{NewPXMI}{10.9091}{150} 
\glyphat{221.808}{666.576}{NewPXMI}{10.9091}{71} 
\wordat{227.804}{670.536}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{232.287}{666.576}{pxsys}{10.9091}{186} 
\glyphat{241.254}{666.576}{pxsys}{10.9091}{20} 
\glyphat{254.727}{666.576}{NewPXMI}{10.9091}{71} 
\wordat{260.731}{670.536}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{264.716}{670.536}{pxsys}{7.9701}{184} 
\glyphat{269.968}{670.536}{NewPXMI_gnu}{7.9701}{19} 
\wordat{274.866}{666.576}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{286.260}{666.576}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
}
\layer{
\wordat{306.935}{666.576}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{326.808}{666.576}{zpl-Regular-lf-t1}{10.9090}{37.1206}{second,}
\wordat{368.609}{666.576}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{377.358}{666.576}{pxsys}{10.9091}{184} 
\glyphat{388.158}{666.576}{NewPXMI}{10.9091}{60} 
\glyphat{397.518}{666.576}{NewPXMI}{10.9091}{71} 
\glyphat{408.711}{666.576}{pxsys}{10.9091}{20} 
\glyphat{421.856}{666.576}{pxsys}{10.9091}{185} 
\wordat{425.631}{666.576}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{434.380}{666.576}{pxsys}{10.9091}{184} 
\glyphat{445.300}{666.576}{NewPXMI}{10.9091}{71} 
\glyphat{451.300}{666.576}{pxsys}{10.9091}{186} 
\glyphat{455.229}{670.536}{NewPXMI}{7.9701}{60} 
\wordat{466.612}{666.576}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{485.237}{666.576}{NewPXMI}{10.9091}{71} 
\glyphat{496.430}{666.576}{pxsys}{10.9091}{21} 
\wordat{509.575}{666.576}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{515.033}{666.576}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{79.370}{652.485}{zpl-Regular-lf-t1}{10.9090}{53.9673}{Expanding}
\glyphat{136.276}{660.530}{txexs}{11.4873}{206} 
\glyphat{147.370}{649.953}{NewPXMI}{7.9701}{63} 
\glyphat{151.754}{649.953}{pxsys}{7.9701}{50} 
\glyphat{156.647}{649.953}{NewPXMI}{7.9701}{37} 
\glyphat{162.413}{652.485}{pxsys}{10.9091}{185} 
\wordat{166.188}{652.485}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{174.184}{652.485}{pxsys}{10.9091}{184} 
\glyphat{184.351}{652.485}{NewPXMI}{10.9091}{63} 
\glyphat{190.351}{656.445}{pxsys}{7.9701}{0} 
\wordat{195.683}{656.445}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{199.668}{656.445}{pxsys}{7.9701}{0} 
\glyphat{204.920}{656.445}{NewPXMI_gnu}{7.9701}{19} 
\glyphat{209.818}{652.485}{pxsys}{10.9091}{186} 
\wordat{216.532}{652.485}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\wordat{244.795}{652.485}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{253.297}{652.485}{zpl-Regular-lf-t1}{10.9090}{21.2531}{sum}
\wordat{277.487}{652.485}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{290.317}{652.485}{NewPXMI}{10.9091}{49} 
\glyphat{295.913}{656.445}{pxsys}{7.9701}{0} 
\wordat{301.245}{656.445}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{305.230}{656.445}{pxsys}{7.9701}{0} 
\glyphat{310.482}{656.445}{NewPXMI_gnu}{7.9701}{19} 
\wordat{318.319}{652.485}{zpl-Regular-lf-t1}{10.9090}{21.3755}{over}
\wordat{342.632}{652.485}{zpl-Regular-lf-t1}{10.9090}{36.5086}{distinct}
\wordat{382.078}{652.485}{zpl-Regular-lf-t1}{10.9090}{51.7084}{squarefree}
\glyphat{436.832}{652.485}{NewPXMI}{10.9091}{49} 
\wordat{442.428}{652.485}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{448.203}{652.485}{zpl-Regular-lf-t1}{10.9090}{28.5526}{hence}
\wordat{479.693}{652.485}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{491.822}{652.485}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{79.697}{638.393}{NewPXMI_gnu}{10.9091}{18} 
\glyphat{85.533}{638.393}{pxsys}{10.9091}{185} 
\wordat{89.308}{638.393}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{95.842}{638.393}{pxsys}{10.9091}{184} 
\glyphat{104.101}{638.393}{NewPXMI_gnu}{10.9091}{19} 
\glyphat{110.122}{638.393}{pxsys}{10.9091}{186} 
\glyphat{116.930}{638.393}{pxsys}{10.9091}{20} 
\wordat{127.915}{638.393}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{134.439}{638.393}{pxsys}{10.9091}{184} 
\wordat{142.817}{638.393}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{148.272}{638.393}{pxsys}{10.9091}{157} 
\glyphat{153.443}{638.393}{NewPXMI_gnu}{10.9091}{19} 
\wordat{161.581}{638.393}{zpl-Regular-lf-t1}{10.9090}{11.5248}{by}
\wordat{175.233}{638.393}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{192.339}{638.393}{zpl-Regular-lf-t1}{10.9090}{36.5629}{integral}
\wordat{231.029}{638.393}{zpl-Regular-lf-t1}{10.9090}{58.1693}{comparison.}
\wordat{292.940}{638.393}{zpl-Regular-lf-t1}{10.9090}{53.3798}{Combining}
\wordat{348.435}{638.393}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{352.068}{638.393}{zpl-Regular-lf-t1}{10.9090}{19.0909}{13.3}
\wordat{371.159}{638.393}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{374.791}{638.393}{zpl-Regular-lf-t1}{10.9090}{5.3455}{\char21{}}
\wordat{380.137}{638.393}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{383.770}{638.393}{zpl-Regular-lf-t1}{10.9090}{19.0909}{13.6}
\wordat{402.861}{638.393}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{408.613}{638.393}{zpl-Regular-lf-t1}{10.9090}{31.4741}{proves}
\wordat{442.204}{638.393}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{459.320}{638.393}{zpl-Regular-lf-t1}{10.9090}{42.4109}{assertion}
\wordat{503.848}{638.393}{zpl-Regular-lf-t1}{10.9090}{12.0594}{on}
\glyphat{79.479}{624.302}{NewPXMI}{10.9091}{37} 
\wordat{86.690}{624.302}{zpl-Regular-lf-t1}{10.9090}{2.7055}{.}
\wordat{93.356}{624.302}{zpl-Regular-lf-t1}{10.9090}{13.0078}{As}
\glyphat{109.206}{624.302}{NewPXMI}{10.9091}{37} 
\wordat{119.151}{624.302}{zpl-Regular-lf-t1}{10.9090}{41.5450}{exhausts}
\wordat{163.434}{624.302}{zpl-Regular-lf-t1}{10.9090}{15.1722}{the}
\wordat{181.333}{624.302}{zpl-Regular-lf-t1}{10.9090}{35.9610}{primes,}
\wordat{220.032}{624.302}{zpl-Regular-lf-t1}{10.9090}{15.1722}{the}
\wordat{237.942}{624.302}{zpl-Regular-lf-t1}{10.9090}{34.1753}{sample}
\wordat{274.845}{624.302}{zpl-Regular-lf-t1}{10.9090}{35.4848}{records}
\wordat{313.067}{624.302}{zpl-Regular-lf-t1}{10.9090}{39.3914}{stabilize}
\wordat{355.186}{624.302}{zpl-Regular-lf-t1}{10.9090}{18.3214}{and}
\wordat{376.245}{624.302}{zpl-Regular-lf-t1}{10.9090}{15.1722}{the}
\wordat{394.155}{624.302}{zpl-Regular-lf-t1}{10.9090}{53.0594}{probability}
\wordat{449.942}{624.302}{zpl-Regular-lf-t1}{10.9090}{9.5124}{of}
\wordat{462.192}{624.302}{zpl-Regular-lf-t1}{10.9090}{17.3474}{any}
\wordat{482.277}{624.302}{zpl-Regular-lf-t1}{10.9090}{33.8507}{further}
\wordat{79.370}{610.211}{zpl-Regular-lf-t1}{10.9090}{30.0415}{model}
\wordat{112.106}{610.211}{zpl-Regular-lf-t1}{10.9090}{12.8184}{hit}
\wordat{127.629}{610.211}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{137.967}{610.211}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{149.502}{610.211}{zpl-Regular-lf-t1}{10.9090}{23.1245}{most}
\glyphat{175.329}{618.257}{txexs}{11.4873}{205} 
}
\layer{
\glyphat{184.851}{607.680}{NewPXMI}{7.9701}{63} 
\glyphat{189.235}{607.680}{pxmiaX}{7.9701}{56} 
\glyphat{193.809}{607.680}{NewPXMI}{7.9701}{37} 
\glyphat{201.613}{610.211}{NewPXMI}{10.9091}{65} 
\glyphat{206.511}{610.211}{pxsys}{10.9091}{157} 
\glyphat{212.118}{610.211}{NewPXMI}{10.9091}{63} 
\wordat{218.118}{614.171}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{225.631}{610.211}{pxsys}{10.9091}{33} 
\wordat{240.413}{610.211}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{245.865}{610.211}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{252.461}{610.211}{zpl-Regular-lf-t1}{10.9090}{14.6252}{On}
\wordat{269.791}{610.211}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{287.485}{610.211}{zpl-Regular-lf-t1}{10.9090}{46.2275}{countable}
\wordat{336.406}{610.211}{zpl-Regular-lf-t1}{10.9090}{30.5226}{record}
\wordat{369.623}{610.211}{zpl-Regular-lf-t1}{10.9090}{26.1714}{space}
\wordat{398.499}{610.211}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{416.182}{610.211}{zpl-Regular-lf-t1}{10.9090}{99.7248}{probability-weighted}
\wordat{79.065}{596.120}{zpl-Regular-lf-t1}{10.9090}{31.5236}{values}
\wordat{113.571}{596.120}{zpl-Regular-lf-t1}{10.9090}{23.9459}{form}
\wordat{140.510}{596.120}{zpl-Regular-lf-t1}{10.9090}{12.0397}{an}
\wordat{155.532}{596.120}{zpl-Regular-lf-t1}{10.9090}{50.5735}{absolutely}
\wordat{209.087}{596.120}{zpl-Regular-lf-t1}{10.9090}{53.9785}{convergent}
\wordat{266.059}{596.120}{zpl-Regular-lf-t1}{10.9090}{27.7291}{series}
\wordat{296.770}{596.120}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{309.478}{596.120}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{328.060}{596.120}{zpl-Regular-lf-t1}{10.9090}{35.8187}{Banach}
\wordat{366.861}{596.120}{zpl-Regular-lf-t1}{10.9090}{30.0214}{space.}
\wordat{401.600}{596.120}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{423.221}{596.120}{zpl-Regular-lf-t1}{10.9090}{48.6039}{difference}
\wordat{474.818}{596.120}{zpl-Regular-lf-t1}{10.9090}{41.0930}{between}
\wordat{79.370}{582.029}{zpl-Regular-lf-t1}{10.9090}{15.3099}{the}
\wordat{97.410}{582.029}{zpl-Regular-lf-t1}{10.9090}{46.6939}{truncated}
\wordat{146.834}{582.029}{zpl-Regular-lf-t1}{10.9090}{18.4876}{and}
\wordat{168.040}{582.029}{zpl-Regular-lf-t1}{10.9090}{16.5766}{full}
\wordat{187.347}{582.029}{zpl-Regular-lf-t1}{10.9090}{60.2129}{expectations}
\wordat{250.290}{582.029}{zpl-Regular-lf-t1}{10.9090}{16.4455}{has}
\wordat{269.465}{582.029}{zpl-Regular-lf-t1}{10.9090}{26.3827}{norm}
\wordat{298.578}{582.029}{zpl-Regular-lf-t1}{10.9090}{9.0199}{at}
\wordat{310.328}{582.029}{zpl-Regular-lf-t1}{10.9090}{23.6309}{most}
\wordat{336.678}{582.029}{zpl-Regular-lf-t1}{10.9090}{25.9241}{twice}
\wordat{365.332}{582.029}{zpl-Regular-lf-t1}{10.9090}{17.8870}{this}
\wordat{385.949}{582.029}{zpl-Regular-lf-t1}{10.9090}{15.3754}{tail}
\wordat{404.055}{582.029}{zpl-Regular-lf-t1}{10.9090}{55.2881}{probability.}
\wordat{463.285}{582.029}{zpl-Regular-lf-t1}{10.9090}{18.2801}{The}
\wordat{484.295}{582.029}{zpl-Regular-lf-t1}{10.9090}{31.6134}{bound}
\wordat{79.370}{567.938}{zpl-Regular-lf-t1}{10.9090}{44.6649}{therefore}
\wordat{126.939}{567.938}{zpl-Regular-lf-t1}{10.9090}{27.3064}{holds}
\wordat{157.150}{567.938}{zpl-Regular-lf-t1}{10.9090}{49.5275}{uniformly}
\wordat{209.581}{567.938}{zpl-Regular-lf-t1}{10.9090}{12.5516}{on}
\wordat{225.048}{567.938}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{243.542}{567.938}{zpl-Regular-lf-t1}{10.9090}{30.3997}{whole}
\wordat{276.857}{567.938}{zpl-Regular-lf-t1}{10.9090}{31.7684}{record}
\wordat{311.530}{567.938}{zpl-Regular-lf-t1}{10.9090}{30.0214}{space.}
\wordat{346.035}{567.938}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{365.319}{567.938}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{383.823}{567.938}{zpl-Regular-lf-t1}{10.9090}{66.4298}{empty-record}
\wordat{453.158}{567.938}{zpl-Regular-lf-t1}{10.9090}{44.2421}{indicator}
\wordat{500.304}{567.938}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{79.370}{553.847}{zpl-Regular-lf-t1}{10.9090}{30.6546}{model}
\wordat{112.752}{553.847}{zpl-Regular-lf-t1}{10.9090}{53.4873}{probability}
\wordat{168.966}{553.847}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\glyphat{179.494}{553.847}{pxmiaX}{10.9091}{83} 
\wordat{188.243}{553.847}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{193.697}{553.847}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{214.894}{553.847}{zpl-Regular-lf-t1}{10.9090}{62.5310}{admissibility}
\wordat{280.152}{553.847}{zpl-Regular-lf-t1}{10.9090}{44.5964}{identifies}
\wordat{327.476}{553.847}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{345.498}{553.847}{zpl-Regular-lf-t1}{10.9090}{34.4510}{sample}
\wordat{382.676}{553.847}{zpl-Regular-lf-t1}{10.9090}{27.2836}{count}
\wordat{412.687}{553.847}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\glyphat{438.083}{553.847}{NewPXMI}{10.9091}{35} 
\wordat{447.508}{553.847}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(508.603,553.847){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{521.823}{zpl-Italic-lf-t1}{10.9090}{50.7491}{Completion}
\wordat{132.846}{521.823}{zpl-Italic-lf-t1}{10.9090}{7.8764}{of}
\wordat{143.450}{521.823}{zpl-Italic-lf-t1}{10.9090}{37.9091}{Theorem}
\wordat{184.086}{521.823}{zpl-Italic-lf-t1}{10.9090}{19.0909}{11.4}
\wordat{203.177}{521.823}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{211.359}{521.823}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{230.720}{521.823}{NewPXMI}{10.9091}{29} 
\glyphat{242.960}{521.823}{pxsys}{10.9091}{21} 
\wordat{253.978}{521.823}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{262.196}{521.823}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{280.556}{521.823}{zpl-Regular-lf-t1}{10.9090}{38.7563}{positive}
\wordat{322.072}{521.823}{zpl-Regular-lf-t1}{10.9090}{20.2071}{step}
\wordat{345.027}{521.823}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{357.568}{521.823}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{382.638}{521.823}{zpl-Regular-lf-t1}{10.9090}{58.4627}{progression}
\wordat{443.860}{521.823}{zpl-Regular-lf-t1}{10.9090}{36.0524}{implies}
\glyphat{482.890}{521.823}{NewPXMI}{10.9091}{45} 
\glyphat{494.628}{521.823}{pxsys}{10.9091}{21} 
\glyphat{505.865}{521.823}{NewPXMI}{10.9091}{29} 
\wordat{515.033}{521.823}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{79.032}{507.732}{zpl-Regular-lf-t1}{10.9090}{17.9879}{The}
\wordat{99.749}{507.732}{zpl-Regular-lf-t1}{10.9090}{31.1081}{bound}
\glyphat{133.597}{507.732}{pxsys}{10.9091}{69} 
\wordat{141.179}{506.096}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{148.397}{507.732}{zpl-Regular-lf-t1}{10.9090}{9.3808}{in}
\wordat{160.513}{507.732}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{164.146}{507.732}{zpl-Regular-lf-t1}{10.9090}{19.0909}{13.1}
}
\layer{
\wordat{183.237}{507.732}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{189.604}{507.732}{zpl-Regular-lf-t1}{10.9090}{43.1323}{therefore}
\wordat{235.466}{507.732}{zpl-Regular-lf-t1}{10.9090}{16.1827}{has}
\wordat{254.388}{507.732}{zpl-Regular-lf-t1}{10.9090}{25.9073}{order}
\wordat{283.025}{507.732}{zpl-Regular-lf-t1}{10.9090}{8.8758}{at}
\wordat{294.641}{507.732}{zpl-Regular-lf-t1}{10.9090}{23.2532}{most}
\glyphat{320.624}{517.334}{pxsys}{10.9091}{112} 
\glyphat{328.915}{507.732}{NewPXMI}{10.9091}{29} 
\glyphat{339.900}{507.732}{pxsys}{10.9091}{185} 
\wordat{343.675}{507.732}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{358.871}{507.732}{pxsys}{10.9091}{185} 
\wordat{362.646}{507.732}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{368.319}{507.732}{NewPXMI}{10.9091}{29} 
\glyphat{377.482}{507.732}{pxsys}{10.9091}{186} 
\glyphat{381.257}{507.732}{pxsys}{10.9091}{186} 
\glyphat{385.187}{511.692}{NewPXMI}{7.9701}{65} 
\glyphat{388.766}{511.692}{pxsys}{7.9701}{0} 
\wordat{394.098}{511.692}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{400.398}{507.732}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{415.594}{507.732}{pxsys}{10.9091}{185} 
\wordat{419.369}{507.732}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{425.042}{507.732}{NewPXMI}{10.9091}{45} 
\glyphat{433.703}{507.732}{pxsys}{10.9091}{186} 
\wordat{440.213}{507.732}{zpl-Regular-lf-t1}{10.9090}{12.9376}{up}
\wordat{455.891}{507.732}{zpl-Regular-lf-t1}{10.9090}{9.2519}{to}
\wordat{467.883}{507.732}{zpl-Regular-lf-t1}{10.9090}{5.3727}{a}
\wordat{475.985}{507.732}{zpl-Regular-lf-t1}{10.9090}{39.9194}{constant}
\wordat{79.370}{493.641}{zpl-Regular-lf-t1}{10.9090}{51.4923}{depending}
\wordat{133.592}{493.641}{zpl-Regular-lf-t1}{10.9090}{20.9429}{only}
\wordat{157.264}{493.641}{zpl-Regular-lf-t1}{10.9090}{12.1209}{on}
\glyphat{172.333}{493.641}{NewPXMI}{10.9091}{65} 
\wordat{177.231}{493.641}{zpl-Regular-lf-t1}{10.9090}{2.6864}{.}
\wordat{183.850}{493.641}{zpl-Regular-lf-t1}{10.9090}{20.5238}{This}
\wordat{207.103}{493.641}{zpl-Regular-lf-t1}{10.9090}{7.6830}{is}
\wordat{217.517}{493.641}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{221.150}{493.641}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.9}
\wordat{240.241}{493.641}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{243.873}{493.641}{zpl-Regular-lf-t1}{10.9090}{2.6864}{.}
\wordat{250.492}{493.641}{zpl-Regular-lf-t1}{10.9090}{17.9879}{The}
\wordat{271.209}{493.641}{zpl-Regular-lf-t1}{10.9090}{48.9885}{remaining}
\wordat{322.927}{493.641}{zpl-Regular-lf-t1}{10.9090}{47.1833}{assertions}
\wordat{372.840}{493.641}{zpl-Regular-lf-t1}{10.9090}{23.0598}{were}
\wordat{398.629}{493.641}{zpl-Regular-lf-t1}{10.9090}{33.6441}{proved}
\wordat{435.003}{493.641}{zpl-Regular-lf-t1}{10.9090}{9.3808}{in}
\wordat{447.113}{493.641}{zpl-Regular-lf-t1}{10.9090}{34.3102}{Section}
\wordat{484.141}{493.641}{zpl-Regular-lf-t1}{10.9090}{10.7455}{12}
\wordat{494.887}{493.641}{zpl-Regular-lf-t1}{10.9090}{2.6864}{.}
\put(508.596,493.641){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{470.584}{zpl-Bold-lf-t1}{10.9090}{39.4801}{Remark}
\wordat{121.580}{470.584}{zpl-Bold-lf-t1}{10.9090}{19.1864}{13.2}
\wordat{143.485}{470.584}{zpl-Regular-lf-t1}{10.9090}{43.7559}{(Optimal}
\wordat{189.971}{470.584}{zpl-Regular-lf-t1}{10.9090}{30.5886}{power}
\wordat{223.290}{470.584}{zpl-Regular-lf-t1}{10.9090}{13.8032}{for}
\wordat{239.823}{470.584}{zpl-Regular-lf-t1}{10.9090}{43.6901}{bounded}
\wordat{286.232}{470.584}{zpl-Regular-lf-t1}{10.9090}{25.1835}{tests)}
\wordat{311.416}{470.584}{zpl-Bold-lf-t1}{10.9090}{2.7409}{.}
\wordat{319.145}{470.584}{zpl-Regular-lf-t1}{10.9090}{16.1385}{For}
\wordat{338.002}{470.584}{zpl-Regular-lf-t1}{10.9090}{5.4818}{a}
\wordat{346.214}{470.584}{zpl-Regular-lf-t1}{10.9090}{28.7577}{single}
\wordat{377.702}{470.584}{zpl-Regular-lf-t1}{10.9090}{23.5938}{form}
\glyphat{404.237}{470.584}{NewPXMI}{10.9091}{33} 
\glyphat{410.412}{470.584}{pxsys}{10.9091}{185} 
\glyphat{414.295}{470.584}{NewPXMI}{10.9091}{67} 
\glyphat{418.582}{470.584}{pxsys}{10.9091}{186} 
\glyphat{425.390}{470.584}{pxmiaX}{10.9091}{61} 
\wordat{435.710}{470.584}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{443.586}{470.584}{pxsys}{10.9091}{184} 
\glyphat{453.415}{470.584}{NewPXMI}{10.9091}{67} 
\wordat{460.433}{470.584}{zpl-Regular-lf-t1}{10.9090}{20.2937}{take}
\glyphat{483.671}{470.584}{NewPXMI}{10.9091}{45} 
\glyphat{495.366}{470.584}{pxmiaX}{10.9091}{61} 
\glyphat{505.915}{470.584}{NewPXMI}{10.9091}{29} 
\wordat{515.074}{470.584}{zpl-Regular-lf-t1}{10.9090}{2.7409}{.}
\wordat{79.370}{456.493}{zpl-Regular-lf-t1}{10.9090}{15.7562}{Let}
\glyphat{98.742}{456.493}{NewPXMI}{10.9091}{23} 
\wordat{109.024}{456.493}{zpl-Regular-lf-t1}{10.9090}{11.4834}{be}
\wordat{123.901}{456.493}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{142.895}{456.493}{zpl-Regular-lf-t1}{10.9090}{39.2348}{product}
\wordat{185.535}{456.493}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{198.710}{456.493}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{217.704}{456.493}{zpl-Regular-lf-t1}{10.9090}{34.1942}{primes}
\wordat{255.303}{456.493}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{267.888}{456.493}{zpl-Regular-lf-t1}{10.9090}{30.4109}{which}
\wordat{301.693}{456.493}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{320.687}{456.493}{zpl-Regular-lf-t1}{10.9090}{31.7795}{record}
\wordat{355.860}{456.493}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{367.210}{456.493}{zpl-Regular-lf-t1}{10.9090}{52.0534}{nonempty.}
\wordat{425.217}{456.493}{zpl-Regular-lf-t1}{10.9090}{15.2221}{On}
\wordat{443.833}{456.493}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{462.827}{456.493}{zpl-Regular-lf-t1}{10.9090}{37.9329}{sample,}
\glyphat{504.539}{456.493}{NewPXMI}{10.9091}{23} 
\wordat{511.422}{460.453}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{79.370}{442.402}{zpl-Regular-lf-t1}{10.9090}{35.6946}{divides}
\wordat{117.792}{442.402}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{125.668}{442.402}{pxsys}{10.9091}{184} 
\glyphat{135.497}{442.402}{NewPXMI}{10.9091}{67} 
\wordat{139.785}{442.402}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{145.239}{442.402}{zpl-Regular-lf-t1}{10.9090}{10.5818}{so}
\glyphat{158.766}{442.402}{NewPXMI}{10.9091}{23} 
\glyphat{168.683}{442.402}{pxsys}{10.9091}{20} 
}
\layer{
\glyphat{179.668}{452.003}{pxsys}{10.9091}{112} 
\glyphat{187.959}{442.402}{NewPXMI}{10.9091}{29} 
\wordat{197.123}{442.402}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{203.788}{442.402}{zpl-Regular-lf-t1}{10.9090}{10.0255}{In}
\wordat{216.541}{442.402}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{234.563}{442.402}{zpl-Regular-lf-t1}{10.9090}{33.3819}{model,}
\wordat{270.672}{442.402}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{287.134}{442.402}{zpl-Regular-lf-t1}{10.9090}{50.6946}{squarefree}
\glyphat{340.665}{442.402}{NewPXMI}{10.9091}{49} 
\wordat{346.261}{442.402}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{205.277}{415.610}{txmiaSTbb}{11.4873}{80} 
\glyphat{211.653}{415.610}{pxsys}{10.9091}{185} 
\glyphat{215.646}{415.610}{NewPXMI}{10.9091}{23} 
\glyphat{225.562}{415.610}{pxmiaX}{10.9091}{61} 
\glyphat{236.002}{415.610}{NewPXMI}{10.9091}{49} 
\glyphat{241.599}{415.610}{pxsys}{10.9091}{186} 
\glyphat{248.406}{415.610}{pxmiaX}{10.9091}{61} 
\glyphat{258.846}{415.610}{NewPXMI}{10.9091}{49} 
\glyphat{264.438}{420.116}{pxsys}{7.9701}{0} 
\wordat{269.770}{420.116}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{276.071}{427.370}{txexs}{11.4873}{214} 
\glyphat{277.953}{402.075}{NewPXMI}{7.9701}{63} 
\put(282.332,402.075){\scalebox{0.7304}{$\nmid$}}
\glyphat{285.903}{402.075}{NewPXMI}{7.9701}{49} 
\glyphat{291.638}{415.610}{pxsys}{10.9091}{185} 
\wordat{295.413}{415.610}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{303.289}{415.610}{pxsys}{10.9091}{0} 
\glyphat{313.336}{415.610}{NewPXMI}{10.9091}{63} 
\glyphat{319.341}{420.116}{pxsys}{7.9701}{0} 
\wordat{324.673}{420.116}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{329.156}{415.610}{pxsys}{10.9091}{186} 
\glyphat{335.963}{415.610}{pxsys}{10.9091}{21} 
\glyphat{347.058}{415.610}{NewPXMI}{10.9091}{49} 
\glyphat{352.649}{420.116}{pxsys}{7.9701}{0} 
\wordat{357.981}{420.116}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{362.465}{415.610}{pxsys}{10.9091}{157} 
\glyphat{368.072}{415.610}{NewPXMI_gnu}{10.9091}{18} 
\glyphat{373.909}{415.610}{pxsys}{10.9091}{185} 
\wordat{377.683}{415.610}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{383.138}{415.610}{pxsys}{10.9091}{186} 
\glyphat{387.087}{415.610}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{375.862}{zpl-Regular-lf-t1}{10.9090}{28.3523}{There}
\wordat{110.166}{375.862}{zpl-Regular-lf-t1}{10.9090}{15.2889}{are}
\glyphat{128.241}{375.862}{pxsys}{10.9091}{29} 
\glyphat{142.215}{385.463}{pxsys}{10.9091}{112} 
\glyphat{150.506}{375.862}{NewPXMI}{10.9091}{29} 
\wordat{162.454}{375.862}{zpl-Regular-lf-t1}{10.9090}{51.7085}{squarefree}
\glyphat{217.055}{375.862}{NewPXMI}{10.9091}{49} 
\wordat{225.436}{375.862}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\glyphat{237.934}{375.862}{pxsys}{10.9091}{185} 
\glyphat{241.708}{385.463}{pxsys}{10.9091}{112} 
\glyphat{249.999}{375.862}{NewPXMI}{10.9091}{29} 
\glyphat{259.490}{375.862}{NewPXMI}{10.9091}{150} 
\wordat{264.257}{375.862}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{269.708}{385.463}{pxsys}{10.9091}{112} 
\glyphat{277.999}{375.862}{NewPXMI}{10.9091}{29} 
\glyphat{287.163}{375.862}{pxsys}{10.9091}{188} 
\wordat{290.981}{375.862}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{297.869}{375.862}{zpl-Regular-lf-t1}{10.9090}{34.4834}{Indeed}
\wordat{335.134}{375.862}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{353.516}{375.862}{zpl-Regular-lf-t1}{10.9090}{28.9754}{union}
\wordat{385.274}{375.862}{zpl-Regular-lf-t1}{10.9090}{32.2135}{bound}
\wordat{420.280}{375.862}{zpl-Regular-lf-t1}{10.9090}{27.3286}{using}
\wordat{450.390}{375.862}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{465.212}{375.862}{zpl-Regular-lf-t1}{10.9090}{37.6658}{squares}
\glyphat{506.426}{375.862}{NewPXMI}{10.9091}{57} 
\wordat{510.004}{379.822}{zpl-Regular-lf-t1}{7.9700}{3.9851}{2}
\wordat{514.487}{375.862}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{80.134}{361.770}{NewPXMI}{10.9091}{57} 
\glyphat{87.596}{361.770}{pxsys}{10.9091}{21} 
\wordat{99.443}{361.770}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{104.897}{361.770}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{111.184}{361.770}{zpl-Regular-lf-t1}{10.9090}{41.2488}{removes}
\wordat{155.771}{361.770}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{168.311}{361.770}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\wordat{195.740}{361.770}{zpl-Regular-lf-t1}{10.9090}{5.4545}{3}
\glyphat{201.195}{371.372}{pxsys}{10.9091}{112} 
\glyphat{209.486}{361.770}{NewPXMI}{10.9091}{29} 
\glyphat{218.650}{361.770}{pxsys}{10.9091}{157} 
\wordat{223.930}{361.770}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\glyphat{232.155}{361.770}{pxsys}{10.9091}{184} 
\glyphat{242.431}{361.770}{NewPXMI}{10.9091}{36} 
\glyphat{251.573}{361.770}{pxsys}{10.9091}{185} 
\glyphat{255.566}{361.770}{NewPXMI}{10.9091}{29} 
\wordat{264.734}{365.730}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{268.719}{365.730}{pxsys}{7.9701}{157} 
\wordat{272.577}{365.730}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{277.060}{361.770}{pxsys}{10.9091}{186} 
\wordat{284.180}{361.770}{zpl-Regular-lf-t1}{10.9090}{39.0790}{integers}
\wordat{326.608}{361.770}{zpl-Regular-lf-t1}{10.9090}{28.1075}{there.}
\wordat{360.502}{361.770}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{382.478}{361.770}{zpl-Regular-lf-t1}{10.9090}{44.2421}{indicator}
\wordat{430.070}{361.770}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{443.189}{361.770}{zpl-Regular-lf-t1}{10.9090}{18.2265}{this}
\wordat{464.765}{361.770}{zpl-Regular-lf-t1}{10.9090}{27.5623}{range}
\wordat{495.676}{361.770}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{509.022}{361.770}{NewPXMI}{10.9091}{23} 
\wordat{79.370}{347.679}{zpl-Regular-lf-t1}{10.9090}{42.9133}{therefore}
\wordat{124.764}{347.679}{zpl-Regular-lf-t1}{10.9090}{24.3112}{gives}
\glyphat{151.606}{347.679}{NewPXMI}{10.9091}{26} 
}
\layer{
\glyphat{158.540}{346.043}{NewPXMI}{7.9701}{29} 
\glyphat{165.733}{347.679}{pxsys}{10.9091}{185} 
\glyphat{170.271}{347.679}{NewPXMI}{10.9091}{54} 
\glyphat{176.271}{347.679}{pxsys}{10.9091}{186} 
\glyphat{183.078}{347.679}{pxsys}{10.9091}{29} 
\glyphat{196.971}{357.281}{pxsys}{10.9091}{112} 
\glyphat{205.262}{347.679}{NewPXMI}{10.9091}{29} 
\wordat{214.426}{347.679}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{220.958}{347.679}{zpl-Regular-lf-t1}{10.9090}{20.4196}{This}
\wordat{243.847}{347.679}{zpl-Regular-lf-t1}{10.9090}{31.4741}{proves}
\wordat{277.802}{347.679}{zpl-Regular-lf-t1}{10.9090}{47.3180}{sharpness}
\wordat{327.600}{347.679}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{339.467}{347.679}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{356.947}{347.679}{zpl-Regular-lf-t1}{10.9090}{29.8063}{power}
\wordat{389.233}{347.679}{zpl-Regular-lf-t1}{10.9090}{13.4599}{for}
\wordat{405.163}{347.679}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{422.632}{347.679}{zpl-Regular-lf-t1}{10.9090}{22.2692}{class}
\wordat{447.381}{347.679}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{459.259}{347.679}{zpl-Regular-lf-t1}{10.9090}{11.5676}{all}
\wordat{473.307}{347.679}{zpl-Regular-lf-t1}{10.9090}{42.6033}{bounded}
\wordat{79.370}{333.588}{zpl-Regular-lf-t1}{10.9090}{24.1527}{tests,}
\wordat{106.250}{333.588}{zpl-Regular-lf-t1}{10.9090}{35.2255}{leaving}
\wordat{144.203}{333.588}{zpl-Regular-lf-t1}{10.9090}{24.0873}{open}
\wordat{171.017}{333.588}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{189.039}{333.588}{zpl-Regular-lf-t1}{10.9090}{37.2873}{optimal}
\wordat{229.054}{333.588}{zpl-Regular-lf-t1}{10.9090}{24.1091}{error}
\wordat{255.890}{333.588}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{272.352}{333.588}{zpl-Regular-lf-t1}{10.9090}{11.8036}{an}
\wordat{286.883}{333.588}{zpl-Regular-lf-t1}{10.9090}{50.5746}{individual}
\wordat{340.185}{333.588}{zpl-Regular-lf-t1}{10.9090}{55.0364}{correlation.}
\wordat{79.370}{303.143}{zpl-Bold-lf-t1}{11.9550}{14.9440}{14.}
\wordat{100.531}{303.143}{zpl-Bold-lf-t1}{11.9550}{58.9989}{Power-free}
\wordat{162.518}{303.143}{zpl-Bold-lf-t1}{11.9550}{34.9570}{values}
\wordat{200.464}{303.143}{zpl-Bold-lf-t1}{11.9550}{13.9517}{on}
\wordat{217.405}{303.143}{zpl-Bold-lf-t1}{11.9550}{28.1904}{short}
\wordat{248.584}{303.143}{zpl-Bold-lf-t1}{11.9550}{69.9140}{progressions}
\wordat{79.032}{282.078}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{101.787}{282.078}{zpl-Regular-lf-t1}{10.9090}{41.0931}{estimate}
\wordat{147.015}{282.078}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{150.648}{282.078}{zpl-Regular-lf-t1}{10.9090}{13.6364}{4.2}
\wordat{164.284}{282.078}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{172.047}{282.078}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{190.184}{282.078}{zpl-Regular-lf-t1}{10.9090}{29.4762}{prime}
\wordat{223.800}{282.078}{zpl-Regular-lf-t1}{10.9090}{37.6658}{squares}
\wordat{265.594}{282.078}{zpl-Regular-lf-t1}{10.9090}{19.5951}{also}
\wordat{289.317}{282.078}{zpl-Regular-lf-t1}{10.9090}{39.5464}{controls}
\wordat{332.992}{282.078}{zpl-Regular-lf-t1}{10.9090}{32.1022}{higher}
\wordat{369.222}{282.078}{zpl-Regular-lf-t1}{10.9090}{35.7742}{powers}
\wordat{409.136}{282.078}{zpl-Regular-lf-t1}{10.9090}{12.5516}{on}
\wordat{425.816}{282.078}{zpl-Regular-lf-t1}{10.9090}{63.1695}{progressions}
\wordat{493.125}{282.078}{zpl-Regular-lf-t1}{10.9090}{22.7776}{with}
\wordat{79.370}{267.987}{zpl-Regular-lf-t1}{10.9090}{58.2546}{unrestricted}
\wordat{140.352}{267.987}{zpl-Regular-lf-t1}{10.9090}{28.0582}{initial}
\wordat{171.137}{267.987}{zpl-Regular-lf-t1}{10.9090}{22.8327}{term}
\wordat{196.697}{267.987}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{217.894}{267.987}{zpl-Regular-lf-t1}{10.9090}{22.5273}{step.}
\wordat{244.359}{267.987}{zpl-Regular-lf-t1}{10.9090}{14.6509}{Fix}
\wordat{261.737}{267.987}{zpl-Regular-lf-t1}{10.9090}{11.8036}{an}
\wordat{276.268}{267.987}{zpl-Regular-lf-t1}{10.9090}{33.6873}{integer}
\glyphat{313.228}{267.987}{NewPXMI}{10.9091}{58} 
\glyphat{321.705}{267.987}{pxsys}{10.9091}{21} 
\wordat{332.690}{267.987}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{340.872}{267.987}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{362.068}{267.987}{zpl-Regular-lf-t1}{10.9090}{25.3636}{write}
\glyphat{199.445}{241.195}{NewPXMI}{10.9091}{53} 
\glyphat{202.877}{239.478}{NewPXMI}{7.9701}{58} 
\glyphat{207.352}{241.195}{pxsys}{10.9091}{185} 
\glyphat{211.345}{241.195}{NewPXMI}{10.9091}{61} 
\glyphat{217.956}{241.195}{pxsys}{10.9091}{186} 
\glyphat{224.763}{241.195}{pxmiaX}{10.9091}{61} 
\wordat{235.094}{241.195}{zpl-Bold-lf-t1}{10.9090}{5.4545}{1}
\glyphat{240.543}{238.544}{pxsys}{7.9701}{56} 
\glyphat{245.381}{238.544}{NewPXMI}{7.9701}{63} 
\glyphat{250.004}{238.544}{NewPXMI}{7.9701}{150} 
\glyphat{255.120}{238.544}{NewPXMI}{7.9701}{63} 
\glyphat{259.809}{240.848}{NewPXMI}{6.0772}{58} 
\put(263.340,238.544){\scalebox{0.7304}{$\nmid$}}
\glyphat{266.991}{238.544}{NewPXMI}{7.9701}{61} 
\glyphat{272.646}{241.195}{NewPXMI}{10.9091}{150} 
\glyphat{299.559}{241.195}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{305.713}{239.478}{NewPXMI}{7.9701}{58} 
\glyphat{310.188}{241.195}{pxsys}{10.9091}{185} 
\glyphat{314.399}{241.195}{NewPXMI}{10.9091}{64} 
\glyphat{319.995}{241.195}{pxsys}{10.9091}{186} 
\glyphat{326.803}{241.195}{pxmiaX}{10.9091}{61} 
\glyphat{337.129}{252.955}{txexs}{11.4873}{214} 
\glyphat{338.891}{227.660}{NewPXMI}{7.9701}{63} 
\put(343.271,227.660){\scalebox{0.7304}{$\nmid$}}
\glyphat{347.081}{227.660}{NewPXMI}{7.9701}{64} 
\glyphat{352.696}{241.195}{pxsys}{10.9091}{185} 
\wordat{356.471}{241.195}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{364.347}{241.195}{pxsys}{10.9091}{0} 
\glyphat{374.394}{241.195}{NewPXMI}{10.9091}{63} 
\glyphat{380.399}{245.700}{pxsys}{7.9701}{0} 
\glyphat{386.130}{245.700}{NewPXMI}{7.9701}{58} 
\glyphat{390.605}{241.195}{pxsys}{10.9091}{186} 
\glyphat{394.554}{241.195}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{204.350}{zpl-Regular-lf-t1}{10.9090}{15.4473}{Let}
\glyphat{97.981}{204.350}{NewPXMI}{10.9091}{48} 
\glyphat{103.697}{204.350}{NewPXMI}{10.9091}{150} 
}
\layer{
\glyphat{108.901}{204.350}{NewPXMI}{10.9091}{64} 
\glyphat{114.825}{204.350}{NewPXMI}{10.9091}{150} 
\glyphat{119.799}{204.350}{NewPXMI}{10.9091}{29} 
\glyphat{129.290}{204.350}{NewPXMI}{10.9091}{150} 
\glyphat{134.275}{204.350}{NewPXMI}{10.9091}{45} 
\wordat{145.665}{204.350}{zpl-Regular-lf-t1}{10.9090}{11.2582}{be}
\wordat{159.650}{204.350}{zpl-Regular-lf-t1}{10.9090}{37.9964}{positive}
\wordat{200.374}{204.350}{zpl-Regular-lf-t1}{10.9090}{41.0400}{integers,}
\wordat{244.141}{204.350}{zpl-Regular-lf-t1}{10.9090}{16.6909}{put}
\glyphat{263.777}{204.350}{NewPXMI}{10.9091}{60} 
\glyphat{272.453}{202.713}{NewPXMI}{7.9701}{67} 
\glyphat{279.113}{204.350}{pxmiaX}{10.9091}{61} 
\glyphat{289.880}{204.350}{NewPXMI}{10.9091}{48} 
\glyphat{297.691}{204.350}{pxsys}{10.9091}{184} 
\glyphat{307.848}{204.350}{NewPXMI}{10.9091}{64} 
\glyphat{313.553}{204.350}{NewPXMI}{10.9091}{67} 
\glyphat{320.873}{204.350}{pxsys}{10.9091}{20} 
\glyphat{332.077}{204.350}{NewPXMI}{10.9091}{45} 
\wordat{343.466}{204.350}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{359.928}{204.350}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{368.415}{204.350}{pxsys}{10.9091}{20} 
\glyphat{379.498}{204.350}{NewPXMI}{10.9091}{67} 
\glyphat{387.048}{204.350}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{397.837}{204.350}{NewPXMI}{10.9091}{29} 
\wordat{407.000}{204.350}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{412.455}{204.350}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{433.651}{204.350}{zpl-Regular-lf-t1}{10.9090}{36.1418}{assume}
\glyphat{212.921}{179.300}{NewPXMI}{10.9091}{63} 
\glyphat{221.954}{179.300}{pxsys}{10.9091}{106} 
\glyphat{228.586}{179.300}{NewPXMI}{10.9091}{64} 
\glyphat{248.114}{179.300}{pxmiaX}{10.9091}{61} 
\glyphat{253.808}{179.300}{pxsys}{10.9091}{41} 
\glyphat{279.827}{179.300}{NewPXMI}{10.9091}{63} 
\glyphat{286.224}{183.805}{NewPXMI}{7.9701}{58} 
\put(293.729,179.300){\scalebox{0.9998}{$\nmid$}}
\glyphat{301.759}{179.300}{NewPXMI}{10.9091}{60} 
\glyphat{310.432}{177.663}{NewPXMI}{7.9701}{67} 
\glyphat{324.971}{179.300}{pxsys}{10.9091}{185} 
\wordat{328.746}{179.300}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{337.233}{179.300}{pxsys}{10.9091}{20} 
\glyphat{348.327}{179.300}{NewPXMI}{10.9091}{67} 
\glyphat{355.866}{179.300}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{366.655}{179.300}{NewPXMI}{10.9091}{29} 
\glyphat{375.818}{179.300}{pxsys}{10.9091}{186} 
\glyphat{379.767}{179.300}{NewPXMI}{10.9091}{149} 
\wordat{490.637}{179.300}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(14.1)}
\wordat{79.370}{154.250}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{99.183}{154.250}{NewPXMI}{10.9091}{64} 
\glyphat{108.172}{154.250}{pxmiaX}{10.9091}{61} 
\glyphat{119.201}{154.250}{NewPXMI}{10.9091}{63} 
\glyphat{125.597}{158.210}{NewPXMI}{7.9701}{58} 
\wordat{133.063}{154.250}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{159.167}{154.250}{NewPXMI}{10.9091}{63} 
\wordat{168.159}{154.250}{zpl-Regular-lf-t1}{10.9090}{32.2580}{prime,}
\wordat{203.477}{154.250}{zpl-Regular-lf-t1}{10.9090}{18.2153}{this}
\wordat{224.686}{154.250}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{235.635}{154.250}{zpl-Regular-lf-t1}{10.9090}{51.7085}{equivalent}
\wordat{290.337}{154.250}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\glyphat{303.243}{154.250}{NewPXMI}{10.9091}{63} 
\glyphat{309.642}{158.210}{NewPXMI}{7.9701}{58} 
\put(317.514,154.250){\scalebox{0.9998}{$\nmid$}}
\glyphat{326.122}{154.250}{NewPXMI}{10.9091}{48} 
\wordat{331.515}{154.250}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{339.026}{154.250}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{360.646}{154.250}{zpl-Regular-lf-t1}{10.9090}{20.5521}{case}
\glyphat{384.734}{154.250}{NewPXMI}{10.9091}{58} 
\glyphat{393.570}{154.250}{pxmiaX}{10.9091}{61} 
\wordat{404.272}{154.250}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{412.716}{154.250}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{425.575}{154.250}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{429.208}{154.250}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.1}
\wordat{448.299}{154.250}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{454.923}{154.250}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{465.870}{154.250}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{469.503}{154.250}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.1}
\wordat{488.594}{154.250}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{492.227}{154.250}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{499.738}{154.250}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{79.370}{140.159}{zpl-Regular-lf-t1}{10.9090}{28.1263}{larger}
\glyphat{110.763}{140.159}{NewPXMI}{10.9091}{58} 
\wordat{118.930}{140.159}{zpl-Regular-lf-t1}{10.9090}{15.2487}{the}
\wordat{136.898}{140.159}{zpl-Regular-lf-t1}{10.9090}{20.7739}{sum}
\wordat{160.402}{140.159}{zpl-Regular-lf-t1}{10.9090}{20.8718}{over}
\wordat{184.003}{140.159}{zpl-Regular-lf-t1}{10.9090}{15.2487}{the}
\wordat{201.971}{140.159}{zpl-Regular-lf-t1}{10.9090}{35.0763}{moduli}
\wordat{239.766}{140.159}{zpl-Regular-lf-t1}{10.9090}{9.4951}{in}
\wordat{251.992}{140.159}{zpl-Regular-lf-t1}{10.9090}{15.2487}{the}
\wordat{269.959}{140.159}{zpl-Regular-lf-t1}{10.9090}{50.0857}{truncation}
\wordat{322.775}{140.159}{zpl-Regular-lf-t1}{10.9090}{46.9098}{argument}
\wordat{372.415}{140.159}{zpl-Regular-lf-t1}{10.9090}{50.1836}{converges,}
\wordat{425.328}{140.159}{zpl-Regular-lf-t1}{10.9090}{31.3566}{saving}
\wordat{459.404}{140.159}{zpl-Regular-lf-t1}{10.9090}{5.4382}{a}
\wordat{467.561}{140.159}{zpl-Regular-lf-t1}{10.9090}{50.2489}{logarithm.}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(255.903,701.779){\rule{9.382bp}{0.638bp}}
\put(351.332,701.779){\rule{9.382bp}{0.638bp}}
\put(328.696,517.334){\rule{9.382bp}{0.638bp}}
\put(187.741,452.003){\rule{9.382bp}{0.638bp}}
\put(150.288,385.463){\rule{9.382bp}{0.638bp}}
\put(249.781,385.463){\rule{9.382bp}{0.638bp}}
}
\layer{
\put(277.781,385.463){\rule{9.382bp}{0.638bp}}
\put(209.268,371.372){\rule{9.382bp}{0.638bp}}
\put(205.044,357.281){\rule{9.382bp}{0.638bp}}
}

\pdfbookmark[1]{14 Power-free values on short progressions}{heading14}
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(351.071,635.030){\hyperlink{sheet34}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(382.773,635.030){\hyperlink{sheet35}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(183.090,517.843){\hyperlink{sheet28}{\linkarea{\rule{21.083bp}{12.897bp}}}}
\put(163.149,504.369){\hyperlink{sheet33}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(220.153,490.278){\hyperlink{sheet28}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(483.150,489.569){\hyperlink{sheet31}{\linkarea{\rule{12.738bp}{13.043bp}}}}
\put(149.652,278.714){\hyperlink{sheet11}{\linkarea{\rule{15.628bp}{12.334bp}}}}
\put(428.212,150.886){\hyperlink{sheet35}{\linkarea{\rule{21.083bp}{12.335bp}}}}
\put(468.507,150.886){\hyperlink{sheet27}{\linkarea{\rule{21.083bp}{12.335bp}}}}
}}
\finishsheet
\startsheet{36}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{36}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.010}{751.561}{zpl-Bold-lf-t1}{10.9090}{44.8582}{Theorem}
\wordat{126.595}{751.561}{zpl-Bold-lf-t1}{10.9090}{21.8182}{14.1.}
\wordat{153.323}{751.561}{zpl-Italic-lf-t1}{10.9090}{14.8255}{For}
\glyphat{171.421}{751.561}{NewPXMI}{10.9091}{58} 
\glyphat{179.897}{751.561}{pxsys}{10.9091}{21} 
\wordat{190.883}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4545}{3}
\wordat{196.337}{751.561}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{201.792}{751.561}{zpl-Italic-lf-t1}{10.9090}{26.0727}{under}
\wordat{230.592}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{234.225}{751.561}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.1}
\wordat{253.316}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{256.948}{751.561}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{199.390}{731.334}{txexs}{11.4873}{213} 
\wordat{194.220}{706.222}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{198.205}{706.222}{pxsys}{7.9701}{20} 
\glyphat{204.095}{706.222}{NewPXMI}{7.9701}{67} 
\glyphat{207.395}{706.222}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{213.061}{706.222}{NewPXMI}{7.9701}{29} 
\glyphat{223.211}{719.574}{NewPXMI}{10.9091}{53} 
\glyphat{226.642}{717.857}{NewPXMI}{7.9701}{58} 
\glyphat{231.117}{719.574}{pxsys}{10.9091}{185} 
\glyphat{235.110}{719.574}{NewPXMI}{10.9091}{60} 
\glyphat{243.786}{717.937}{NewPXMI}{7.9701}{67} 
\glyphat{247.416}{719.574}{pxsys}{10.9091}{186} 
\glyphat{254.223}{719.574}{pxmiaX}{10.9091}{61} 
\glyphat{264.772}{719.574}{NewPXMI}{10.9091}{29} 
\glyphat{274.263}{719.574}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{280.417}{717.857}{NewPXMI}{7.9701}{58} 
\glyphat{284.892}{719.574}{pxsys}{10.9091}{185} 
\glyphat{289.103}{719.574}{NewPXMI}{10.9091}{64} 
\glyphat{294.699}{719.574}{pxsys}{10.9091}{186} 
\glyphat{300.896}{719.574}{pxsys}{10.9091}{184} 
\glyphat{310.834}{719.574}{NewPXMI}{10.9091}{36} 
\glyphat{320.052}{717.857}{NewPXMI}{7.9701}{58} 
\glyphat{327.264}{739.164}{txexs}{11.4873}{32} 
\glyphat{333.071}{737.461}{pxsys}{10.9091}{112} 
\glyphat{341.362}{727.859}{NewPXMI}{10.9091}{29} 
\wordat{352.347}{727.859}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{367.544}{727.859}{pxsys}{10.9091}{185} 
\wordat{371.318}{727.859}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{376.991}{727.859}{NewPXMI}{10.9091}{45} 
\glyphat{385.653}{727.859}{pxsys}{10.9091}{186} 
\wordat{342.457}{711.997}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{357.653}{711.997}{pxsys}{10.9091}{185} 
\wordat{361.428}{711.997}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{367.101}{711.997}{NewPXMI}{10.9091}{29} 
\glyphat{376.264}{711.997}{pxsys}{10.9091}{186} 
\glyphat{390.849}{739.164}{txexs}{11.4873}{33} 
\glyphat{398.143}{719.574}{NewPXMI}{10.9091}{149} 
\wordat{490.641}{719.574}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(14.2)}
\wordat{79.370}{676.653}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.625}{676.653}{zpl-Regular-lf-t1}{10.9090}{18.4262}{The}
\wordat{131.781}{676.653}{zpl-Regular-lf-t1}{10.9090}{43.6659}{assertion}
\wordat{178.177}{676.653}{zpl-Regular-lf-t1}{10.9090}{13.8582}{for}
\glyphat{194.978}{676.653}{NewPXMI}{10.9091}{29} 
\glyphat{207.174}{676.653}{pxmiaX}{10.9091}{61} 
\wordat{217.505}{676.653}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{225.684}{676.653}{zpl-Regular-lf-t1}{10.9090}{7.8702}{is}
\wordat{236.284}{676.653}{zpl-Regular-lf-t1}{10.9090}{54.9594}{immediate.}
\wordat{295.184}{676.653}{zpl-Regular-lf-t1}{10.9090}{16.2027}{For}
\glyphat{314.332}{676.653}{NewPXMI}{10.9091}{29} 
\glyphat{326.528}{676.653}{pxsys}{10.9091}{21} 
\wordat{337.514}{676.653}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{345.693}{676.653}{zpl-Regular-lf-t1}{10.9090}{16.8412}{put}
\glyphat{365.371}{676.653}{NewPXMI}{10.9091}{37} 
\glyphat{372.007}{675.017}{NewPXMI}{7.9701}{67} 
\glyphat{378.669}{676.653}{pxmiaX}{10.9091}{61} 
\glyphat{389.000}{676.653}{pxsys}{10.9091}{102} 
\glyphat{394.585}{676.653}{NewPXMI}{10.9091}{63} 
\wordat{403.618}{676.653}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{409.705}{676.653}{NewPXMI}{10.9091}{63} 
\glyphat{416.099}{680.613}{NewPXMI}{7.9701}{58} 
\glyphat{423.605}{676.653}{pxsys}{10.9091}{106} 
\glyphat{430.020}{676.653}{NewPXMI}{10.9091}{60} 
\glyphat{438.694}{675.017}{NewPXMI}{7.9701}{67} 
\glyphat{442.324}{676.653}{pxsys}{10.9091}{103} 
\wordat{450.310}{676.653}{zpl-Regular-lf-t1}{10.9090}{18.6353}{and}
\glyphat{471.892}{676.653}{NewPXMI}{10.9091}{47} 
\glyphat{482.637}{676.653}{pxmiaX}{10.9091}{61} 
\glyphat{493.187}{676.653}{NewPXMI}{10.9091}{29} 
\wordat{502.346}{680.613}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{506.331}{680.613}{pxsys}{7.9701}{157} 
\glyphat{510.587}{680.613}{NewPXMI}{7.9701}{58} 
\wordat{515.063}{676.653}{zpl-Regular-lf-t1}{10.9090}{2.7518}{.}
\wordat{79.370}{662.562}{zpl-Regular-lf-t1}{10.9090}{10.0255}{In}
\wordat{92.123}{662.562}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{110.145}{662.562}{zpl-Regular-lf-t1}{10.9090}{40.1891}{notation}
\wordat{153.061}{662.562}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{165.377}{662.562}{zpl-Regular-lf-t1}{10.9090}{36.6109}{Lemma}
\wordat{204.716}{662.562}{zpl-Regular-lf-t1}{10.9090}{13.6364}{5.2}
\wordat{218.352}{662.562}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{252.703}{648.471}{NewPXMI}{10.9091}{22} 
\glyphat{260.848}{646.835}{NewPXMI}{7.9701}{47} 
}
\layer{
\glyphat{266.981}{648.471}{pxsys}{10.9091}{185} 
\glyphat{270.865}{648.471}{NewPXMI}{10.9091}{37} 
\glyphat{277.501}{646.835}{NewPXMI}{7.9701}{67} 
\glyphat{281.131}{648.471}{pxsys}{10.9091}{186} 
\glyphat{287.938}{648.471}{pxmiaX}{10.9091}{61} 
\glyphat{300.517}{660.231}{txexs}{11.4873}{213} 
\glyphat{300.308}{634.948}{NewPXMI}{7.9701}{49} 
\glyphat{304.397}{634.948}{pxsys}{7.9701}{20} 
\glyphat{310.366}{634.948}{NewPXMI}{7.9701}{47} 
\glyphat{298.344}{625.757}{NewPXMI}{7.9701}{49} 
\glyphat{302.736}{628.651}{NewPXMI}{6.0772}{58} 
\glyphat{306.267}{625.757}{pxsys}{7.9701}{106} 
\glyphat{308.738}{625.757}{NewPXMI}{7.9701}{60} 
\glyphat{315.079}{624.562}{NewPXMI}{6.0772}{67} 
\glyphat{319.784}{648.471}{NewPXMI_gnu}{10.9091}{24} 
\glyphat{326.449}{648.471}{pxsys}{10.9091}{185} 
\glyphat{330.333}{648.471}{NewPXMI}{10.9091}{49} 
\glyphat{335.929}{648.471}{pxsys}{10.9091}{186} 
\glyphat{339.879}{648.471}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{607.021}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\glyphat{97.696}{607.021}{pxsys}{10.9091}{185} 
\glyphat{101.580}{607.021}{NewPXMI}{10.9091}{49} 
\glyphat{107.503}{607.021}{NewPXMI}{10.9091}{150} 
\glyphat{112.707}{607.021}{NewPXMI}{10.9091}{64} 
\glyphat{118.303}{607.021}{pxsys}{10.9091}{186} 
\glyphat{125.100}{607.021}{pxmiaX}{10.9091}{61} 
\wordat{135.431}{607.021}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{143.482}{607.021}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{161.069}{607.021}{zpl-Regular-lf-t1}{10.9090}{33.3770}{indices}
\wordat{197.044}{607.021}{zpl-Regular-lf-t1}{10.9090}{23.0069}{form}
\wordat{222.638}{607.021}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{230.581}{607.021}{zpl-Regular-lf-t1}{10.9090}{28.0423}{single}
\wordat{261.221}{607.021}{zpl-Regular-lf-t1}{10.9090}{22.2692}{class}
\wordat{286.077}{607.021}{zpl-Regular-lf-t1}{10.9090}{37.2044}{modulo}
\glyphat{325.988}{607.021}{NewPXMI}{10.9091}{49} 
\glyphat{331.983}{610.981}{NewPXMI}{7.9701}{58} 
\wordat{336.458}{607.021}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{343.022}{607.021}{zpl-Regular-lf-t1}{10.9090}{14.5396}{All}
\wordat{360.160}{607.021}{zpl-Regular-lf-t1}{10.9090}{24.8884}{other}
\glyphat{387.751}{607.021}{NewPXMI}{10.9091}{49} 
\wordat{395.942}{607.021}{zpl-Regular-lf-t1}{10.9090}{21.9057}{have}
\wordat{420.446}{607.021}{zpl-Regular-lf-t1}{10.9090}{20.5266}{zero}
\wordat{443.570}{607.021}{zpl-Regular-lf-t1}{10.9090}{58.6396}{contribution}
\wordat{504.797}{607.021}{zpl-Regular-lf-t1}{10.9090}{11.5355}{by}
\wordat{79.010}{592.929}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{82.643}{592.929}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.1}
\wordat{101.734}{592.929}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\wordat{112.032}{592.929}{zpl-Regular-lf-t1}{10.9090}{48.1528}{Rounding}
\wordat{162.912}{592.929}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{180.934}{592.929}{zpl-Regular-lf-t1}{10.9090}{31.9091}{counts}
\wordat{215.570}{592.929}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{236.766}{592.929}{zpl-Regular-lf-t1}{10.9090}{54.3165}{completing}
\wordat{293.810}{592.929}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{311.832}{592.929}{zpl-Regular-lf-t1}{10.9090}{25.9528}{Euler}
\wordat{340.512}{592.929}{zpl-Regular-lf-t1}{10.9090}{38.4655}{product}
\wordat{381.705}{592.929}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\glyphat{156.145}{580.467}{txexs}{11.4873}{12} 
\glyphat{156.145}{573.572}{txexs}{11.4873}{12} 
\glyphat{156.145}{566.678}{txexs}{11.4873}{12} 
\glyphat{156.145}{559.783}{txexs}{11.4873}{12} 
\glyphat{156.145}{552.889}{txexs}{11.4873}{12} 
\glyphat{163.977}{572.034}{txexs}{11.4873}{213} 
\wordat{158.807}{546.923}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{162.792}{546.923}{pxsys}{7.9701}{20} 
\glyphat{168.682}{546.923}{NewPXMI}{7.9701}{67} 
\glyphat{171.982}{546.923}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{177.648}{546.923}{NewPXMI}{7.9701}{29} 
\glyphat{186.380}{560.274}{NewPXMI}{10.9091}{22} 
\glyphat{194.525}{558.638}{NewPXMI}{7.9701}{47} 
\glyphat{200.658}{560.274}{pxsys}{10.9091}{185} 
\glyphat{204.542}{560.274}{NewPXMI}{10.9091}{37} 
\glyphat{211.177}{558.638}{NewPXMI}{7.9701}{67} 
\glyphat{214.808}{560.274}{pxsys}{10.9091}{186} 
\glyphat{221.004}{560.274}{pxsys}{10.9091}{0} 
\glyphat{230.943}{560.274}{NewPXMI}{10.9091}{29} 
\glyphat{240.433}{560.274}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{246.596}{558.557}{NewPXMI}{7.9701}{58} 
\glyphat{251.072}{560.274}{pxsys}{10.9091}{185} 
\glyphat{255.283}{560.274}{NewPXMI}{10.9091}{64} 
\glyphat{260.879}{560.274}{pxsys}{10.9091}{186} 
\glyphat{264.653}{580.467}{txexs}{11.4873}{12} 
\glyphat{264.653}{573.572}{txexs}{11.4873}{12} 
\glyphat{264.653}{566.678}{txexs}{11.4873}{12} 
\glyphat{264.653}{559.783}{txexs}{11.4873}{12} 
\glyphat{264.653}{552.889}{txexs}{11.4873}{12} 
\glyphat{270.345}{560.274}{pxsys}{10.9091}{20} 
\glyphat{281.549}{560.274}{NewPXMI}{10.9091}{47} 
\glyphat{291.683}{560.274}{pxsys}{10.9091}{184} 
\glyphat{301.621}{560.274}{NewPXMI}{10.9091}{29} 
\glyphat{311.707}{569.034}{txexs}{11.4873}{0} 
\glyphat{315.522}{560.274}{NewPXMI}{10.9091}{47} 
\glyphat{323.235}{564.780}{pxsys}{7.9701}{0} 
\glyphat{328.965}{564.780}{NewPXMI}{7.9701}{58} 
\glyphat{335.865}{560.274}{pxsys}{10.9091}{184} 
\glyphat{345.803}{560.274}{NewPXMI}{10.9091}{47} 
\wordat{353.518}{564.780}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{357.503}{564.780}{pxsys}{7.9701}{0} 
\glyphat{363.234}{564.780}{NewPXMI}{7.9701}{58} 
\glyphat{367.709}{560.274}{pxsys}{10.9091}{157} 
\glyphat{372.989}{560.274}{pxsys}{10.9091}{185} 
}
\layer{
\glyphat{377.309}{560.274}{NewPXMI}{10.9091}{58} 
\glyphat{385.174}{560.274}{pxsys}{10.9091}{0} 
\wordat{394.894}{560.274}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{400.349}{560.274}{pxsys}{10.9091}{186} 
\glyphat{404.358}{569.034}{txexs}{11.4873}{1} 
\glyphat{411.675}{560.274}{pxsys}{10.9091}{20} 
\wordat{422.660}{560.274}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{428.333}{560.274}{NewPXMI}{10.9091}{47} 
\glyphat{436.220}{560.274}{NewPXMI}{10.9091}{149} 
\wordat{92.387}{527.621}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{112.383}{527.621}{zpl-Regular-lf-t1}{10.9090}{39.0901}{integers}
\glyphat{154.862}{527.621}{NewPXMI}{10.9091}{46} 
\glyphat{166.917}{527.621}{pxsys}{10.9091}{21} 
\wordat{179.135}{527.621}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{184.589}{527.621}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{191.210}{527.621}{zpl-Regular-lf-t1}{10.9090}{12.1955}{let}
\glyphat{207.231}{527.621}{NewPXMI}{10.9091}{22} 
\glyphat{215.615}{525.904}{NewPXMI}{7.9701}{58} 
\glyphat{220.090}{527.621}{pxsys}{10.9091}{185} 
\glyphat{223.646}{527.621}{NewPXMI}{10.9091}{46} 
\wordat{231.446}{527.621}{zpl-Regular-lf-t1}{10.9090}{2.7273}{;}
\glyphat{236.214}{527.621}{NewPXMI}{10.9091}{45} 
\glyphat{244.876}{527.621}{pxsys}{10.9091}{186} 
\wordat{252.259}{527.621}{zpl-Regular-lf-t1}{10.9090}{11.4833}{be}
\wordat{267.359}{527.621}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{286.564}{527.621}{zpl-Regular-lf-t1}{10.9090}{56.9828}{supremum,}
\wordat{347.386}{527.621}{zpl-Regular-lf-t1}{10.9090}{21.3755}{over}
\wordat{372.378}{527.621}{zpl-Regular-lf-t1}{10.9090}{38.7563}{positive}
\wordat{414.751}{527.621}{zpl-Regular-lf-t1}{10.9090}{34.3610}{integer}
\wordat{452.728}{527.621}{zpl-Regular-lf-t1}{10.9090}{63.1806}{progressions}
\glyphat{79.588}{513.530}{NewPXMI}{10.9091}{60} 
\glyphat{88.621}{517.580}{pxsys}{7.9701}{48} 
\glyphat{88.743}{509.410}{NewPXMI}{7.9701}{57} 
\glyphat{94.885}{513.530}{pxmiaX}{10.9091}{61} 
\glyphat{105.652}{513.530}{NewPXMI}{10.9091}{48} 
\glyphat{111.039}{517.490}{pxsys}{7.9701}{48} 
\glyphat{116.472}{513.530}{pxsys}{10.9091}{184} 
\glyphat{126.628}{513.530}{NewPXMI}{10.9091}{64} 
\glyphat{132.227}{517.490}{pxsys}{7.9701}{48} 
\glyphat{135.999}{513.530}{NewPXMI}{10.9091}{57} 
\glyphat{142.610}{513.530}{pxsys}{10.9091}{20} 
\glyphat{153.814}{513.530}{NewPXMI}{10.9091}{45} 
\wordat{165.203}{513.530}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{177.519}{513.530}{zpl-Regular-lf-t1}{10.9090}{30.8837}{length}
\glyphat{210.912}{513.530}{NewPXMI}{10.9091}{46} 
\wordat{218.712}{513.530}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{224.166}{513.530}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{253.714}{497.788}{txexs}{11.4873}{213} 
\wordat{249.222}{472.677}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{253.207}{472.677}{pxsys}{7.9701}{20} 
\glyphat{259.575}{472.677}{NewPXMI}{7.9701}{57} 
\glyphat{262.357}{472.677}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{267.705}{472.677}{NewPXMI}{7.9701}{46} 
\glyphat{290.279}{497.788}{txexs}{11.4873}{213} 
\glyphat{278.188}{470.982}{NewPXMI}{7.9701}{63} 
\put(282.567,470.982){\scalebox{0.7304}{$\nmid$}}
\glyphat{286.378}{470.982}{NewPXMI}{7.9701}{64} 
\glyphat{290.469}{473.875}{pxsys}{6.0772}{48} 
\glyphat{293.121}{470.982}{NewPXMI}{7.9701}{150} 
\glyphat{298.238}{470.982}{NewPXMI}{7.9701}{63} 
\glyphat{302.927}{473.875}{NewPXMI}{6.0772}{58} 
\glyphat{306.457}{470.982}{pxsys}{7.9701}{21} 
\glyphat{312.108}{470.982}{NewPXMI}{7.9701}{46} 
\glyphat{288.054}{460.046}{NewPXMI}{7.9701}{63} 
\glyphat{292.742}{462.939}{NewPXMI}{6.0772}{58} 
\glyphat{296.272}{460.046}{pxsys}{7.9701}{106} 
\glyphat{298.743}{460.046}{NewPXMI}{7.9701}{60} 
\glyphat{305.342}{463.004}{pxsys}{6.0772}{48} 
\glyphat{305.449}{456.857}{NewPXMI}{6.0772}{57} 
\wordat{319.625}{486.028}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{336.970}{486.028}{NewPXMI}{10.9091}{63} 
\glyphat{343.145}{486.028}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{436.341}{zpl-Regular-lf-t1}{10.9090}{18.3382}{Use}
\wordat{100.435}{436.341}{zpl-Regular-lf-t1}{10.9090}{20.9455}{zero}
\wordat{124.108}{436.341}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{140.570}{436.341}{zpl-Regular-lf-t1}{10.9090}{11.8036}{an}
\wordat{155.101}{436.341}{zpl-Regular-lf-t1}{10.9090}{30.6000}{empty}
\wordat{188.428}{436.341}{zpl-Regular-lf-t1}{10.9090}{30.7528}{family}
\wordat{221.908}{436.341}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{243.105}{436.341}{zpl-Regular-lf-t1}{10.9090}{13.4073}{set}
\glyphat{259.457}{436.341}{NewPXMI}{10.9091}{22} 
\glyphat{267.841}{434.624}{NewPXMI}{7.9701}{58} 
\glyphat{272.316}{436.341}{pxsys}{10.9091}{185} 
\wordat{276.091}{436.341}{zpl-Regular-lf-t1}{10.9090}{8.1818}{0;}
\glyphat{286.312}{436.341}{NewPXMI}{10.9091}{45} 
\glyphat{294.974}{436.341}{pxsys}{10.9091}{186} 
\glyphat{301.771}{436.341}{pxmiaX}{10.9091}{61} 
\wordat{312.101}{436.341}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{317.556}{436.341}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{324.221}{436.341}{zpl-Regular-lf-t1}{10.9090}{12.7309}{By}
\wordat{339.680}{436.341}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{343.312}{436.341}{zpl-Regular-lf-t1}{10.9090}{13.6364}{4.2}
\wordat{356.949}{436.341}{zpl-Regular-lf-t1}{10.9090}{6.3600}{),}
\glyphat{141.258}{412.448}{NewPXMI}{10.9091}{22} 
\wordat{149.244}{410.812}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{153.727}{412.448}{pxsys}{10.9091}{185} 
\glyphat{157.283}{412.448}{NewPXMI}{10.9091}{46} 
\wordat{165.083}{412.448}{zpl-Regular-lf-t1}{10.9090}{2.7273}{;}
\glyphat{169.851}{412.448}{NewPXMI}{10.9091}{45} 
\glyphat{178.513}{412.448}{pxsys}{10.9091}{186} 
}
\layer{
\glyphat{185.309}{412.448}{pxsys}{10.9091}{20} 
\wordat{196.294}{412.448}{zpl-Regular-lf-t1}{10.9090}{16.3636}{128}
\glyphat{212.660}{422.602}{pxsys}{10.9091}{112} 
\glyphat{220.514}{412.448}{NewPXMI}{10.9091}{46} 
\wordat{230.136}{412.448}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{245.332}{412.448}{pxsys}{10.9091}{185} 
\wordat{249.107}{412.448}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{254.779}{412.448}{NewPXMI}{10.9091}{45} 
\glyphat{263.441}{412.448}{pxsys}{10.9091}{186} 
\glyphat{267.543}{412.448}{NewPXMI}{10.9091}{150} 
\glyphat{294.336}{412.448}{NewPXMI}{10.9091}{22} 
\glyphat{302.723}{410.732}{NewPXMI}{7.9701}{58} 
\glyphat{307.199}{412.448}{pxsys}{10.9091}{185} 
\glyphat{310.755}{412.448}{NewPXMI}{10.9091}{46} 
\wordat{318.555}{412.448}{zpl-Regular-lf-t1}{10.9090}{2.7273}{;}
\glyphat{323.323}{412.448}{NewPXMI}{10.9091}{45} 
\glyphat{331.985}{412.448}{pxsys}{10.9091}{186} 
\glyphat{338.781}{412.448}{pxsys}{10.9091}{28} 
\glyphat{352.681}{422.602}{pxsys}{10.9091}{112} 
\glyphat{360.535}{412.448}{NewPXMI}{10.9091}{46} 
\wordat{370.157}{412.448}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{385.353}{412.448}{pxsys}{10.9091}{185} 
\wordat{389.128}{412.448}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{394.800}{412.448}{NewPXMI}{10.9091}{45} 
\glyphat{403.462}{412.448}{pxsys}{10.9091}{186} 
\glyphat{418.146}{412.448}{pxsys}{10.9091}{185} 
\glyphat{422.466}{412.448}{NewPXMI}{10.9091}{58} 
\glyphat{430.931}{412.448}{pxsys}{10.9091}{21} 
\wordat{441.917}{412.448}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{447.371}{412.448}{pxsys}{10.9091}{186} 
\glyphat{451.320}{412.448}{NewPXMI}{10.9091}{149} 
\wordat{490.637}{412.448}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(14.3)}
\wordat{79.370}{389.968}{zpl-Regular-lf-t1}{10.9090}{33.1311}{Indeed}
\wordat{115.238}{389.968}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{132.953}{389.968}{zpl-Regular-lf-t1}{10.9090}{18.5487}{first}
\wordat{154.238}{389.968}{zpl-Regular-lf-t1}{10.9090}{30.9502}{bound}
\wordat{187.915}{389.968}{zpl-Regular-lf-t1}{10.9090}{29.7956}{covers}
\wordat{220.437}{389.968}{zpl-Regular-lf-t1}{10.9090}{14.9994}{the}
\wordat{238.162}{389.968}{zpl-Regular-lf-t1}{10.9090}{26.4707}{range}
\glyphat{267.697}{389.968}{NewPXMI}{10.9091}{63} 
\wordat{273.697}{393.928}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{281.217}{389.968}{pxsys}{10.9091}{21} 
\glyphat{291.984}{389.968}{NewPXMI}{10.9091}{46} 
\wordat{302.520}{389.968}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{314.590}{389.968}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{332.305}{389.968}{zpl-Regular-lf-t1}{10.9090}{35.6649}{second.}
\wordat{371.925}{389.968}{zpl-Regular-lf-t1}{10.9090}{7.1629}{If}
\glyphat{382.148}{389.968}{NewPXMI}{10.9091}{63} 
\wordat{388.148}{393.928}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{395.897}{389.968}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{406.250}{389.968}{NewPXMI}{10.9091}{46} 
\glyphat{417.093}{389.968}{pxsys}{10.9091}{20} 
\glyphat{428.406}{389.968}{NewPXMI}{10.9091}{63} 
\glyphat{434.805}{393.928}{NewPXMI}{7.9701}{58} 
\wordat{442.013}{389.968}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{463.171}{389.968}{NewPXMI}{10.9091}{63} 
\put(472.210,389.968){\scalebox{0.9998}{$\nmid$}}
\glyphat{480.457}{389.968}{NewPXMI}{10.9091}{64} 
\glyphat{486.056}{393.928}{pxsys}{7.9701}{48} 
\wordat{489.064}{389.968}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{494.474}{389.968}{zpl-Regular-lf-t1}{10.9090}{21.4353}{each}
\wordat{79.043}{375.876}{zpl-Regular-lf-t1}{10.9090}{28.3202}{prime}
\wordat{110.089}{375.876}{zpl-Regular-lf-t1}{10.9090}{30.5333}{occurs}
\wordat{143.338}{375.876}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{154.895}{375.876}{zpl-Regular-lf-t1}{10.9090}{23.1245}{most}
\wordat{180.746}{375.876}{zpl-Regular-lf-t1}{10.9090}{24.5998}{once.}
\wordat{209.280}{375.876}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{229.903}{375.876}{zpl-Regular-lf-t1}{10.9090}{48.6330}{additional}
\wordat{281.251}{375.876}{zpl-Regular-lf-t1}{10.9090}{18.4418}{cost}
\wordat{302.419}{375.876}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{312.779}{375.876}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{324.335}{375.876}{zpl-Regular-lf-t1}{10.9090}{23.1245}{most}
\glyphat{350.185}{383.922}{txexs}{11.4873}{205} 
\glyphat{359.708}{371.979}{NewPXMI}{7.9701}{63} 
\glyphat{364.259}{371.979}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{369.766}{378.993}{pxsys}{7.9701}{112} 
\glyphat{375.505}{371.979}{NewPXMI}{7.9701}{46} 
\wordat{383.520}{375.876}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{400.865}{375.876}{NewPXMI}{10.9091}{63} 
\glyphat{409.887}{375.876}{pxsys}{10.9091}{28} 
\glyphat{423.788}{385.478}{pxsys}{10.9091}{112} 
\glyphat{431.642}{375.876}{NewPXMI}{10.9091}{46} 
\wordat{442.164}{375.876}{zpl-Regular-lf-t1}{10.9090}{11.5248}{by}
\wordat{456.415}{375.876}{zpl-Regular-lf-t1}{10.9090}{59.4950}{Chebyshev\char39{}s}
\wordat{79.370}{361.785}{zpl-Regular-lf-t1}{10.9090}{43.0146}{estimate.}
\wordat{91.961}{347.694}{zpl-Regular-lf-t1}{10.9090}{31.1898}{Apply}
\wordat{126.804}{347.694}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{130.437}{347.694}{zpl-Regular-lf-t1}{10.9090}{13.6364}{5.2}
\wordat{144.073}{347.694}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{151.365}{347.694}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{164.618}{347.694}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\glyphat{190.696}{347.694}{NewPXMI}{10.9091}{37} 
\glyphat{197.332}{346.058}{NewPXMI}{7.9701}{67} 
\wordat{204.621}{347.694}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{227.120}{347.694}{zpl-Regular-lf-t1}{10.9090}{30.2217}{group}
\wordat{260.992}{347.694}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{280.253}{347.694}{zpl-Regular-lf-t1}{10.9090}{23.9236}{right}
\wordat{307.838}{347.694}{zpl-Regular-lf-t1}{10.9090}{20.0847}{side}
\wordat{331.583}{347.694}{zpl-Regular-lf-t1}{10.9090}{12.0063}{by}
\glyphat{347.359}{347.694}{NewPXMI}{10.9091}{49} 
}
\layer{
\wordat{352.955}{347.694}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{362.469}{347.694}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\glyphat{382.623}{347.694}{NewPXMI}{10.9091}{49} 
\glyphat{392.539}{347.694}{pxsys}{10.9091}{20} 
\glyphat{405.041}{347.694}{NewPXMI}{10.9091}{47} 
\wordat{416.410}{347.694}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{442.854}{347.694}{pxsys}{10.9091}{185} 
\glyphat{446.738}{347.694}{NewPXMI}{10.9091}{49} 
\glyphat{452.661}{347.694}{NewPXMI}{10.9091}{150} 
\glyphat{457.865}{347.694}{NewPXMI}{10.9091}{64} 
\glyphat{463.461}{347.694}{pxsys}{10.9091}{186} 
\glyphat{471.556}{347.694}{pxmiaX}{10.9091}{61} 
\wordat{483.174}{347.694}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{488.633}{347.694}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{495.309}{347.694}{zpl-Regular-lf-t1}{10.9090}{20.5966}{take}
\wordat{79.370}{333.603}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{87.857}{333.603}{pxsys}{10.9091}{20} 
\glyphat{99.061}{333.603}{NewPXMI}{10.9091}{65} 
\glyphat{107.210}{333.603}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{117.890}{333.603}{NewPXMI}{10.9091}{49} 
\glyphat{123.886}{337.563}{NewPXMI}{7.9701}{58} 
\wordat{131.088}{333.603}{zpl-Regular-lf-t1}{10.9090}{46.7237}{satisfying}
\glyphat{180.975}{333.603}{NewPXMI}{10.9091}{48} 
\glyphat{188.786}{333.603}{pxsys}{10.9091}{184} 
\glyphat{198.943}{333.603}{NewPXMI}{10.9091}{64} 
\glyphat{204.757}{333.603}{NewPXMI}{10.9091}{65} 
\glyphat{212.688}{333.603}{pxsys}{10.9091}{17} 
\wordat{223.019}{333.603}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\glyphat{233.317}{333.603}{pxsys}{10.9091}{185} 
\wordat{237.092}{333.603}{zpl-Regular-lf-t1}{10.9090}{22.2546}{mod}
\glyphat{263.099}{333.603}{NewPXMI}{10.9091}{49} 
\glyphat{269.091}{337.563}{NewPXMI}{7.9701}{58} 
\glyphat{273.566}{333.603}{pxsys}{10.9091}{186} 
\wordat{277.341}{333.603}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{284.006}{333.603}{zpl-Regular-lf-t1}{10.9090}{16.7237}{Put}
\glyphat{134.446}{311.122}{NewPXMI}{10.9091}{43} 
\glyphat{141.584}{309.405}{NewPXMI}{7.9701}{49} 
\glyphat{149.201}{311.122}{pxmiaX}{10.9091}{61} 
\glyphat{159.750}{311.122}{NewPXMI}{10.9091}{29} 
\glyphat{168.914}{311.122}{pxsys}{10.9091}{157} 
\glyphat{174.303}{311.122}{NewPXMI}{10.9091}{49} 
\glyphat{180.295}{315.628}{NewPXMI}{7.9701}{58} 
\glyphat{187.801}{311.122}{pxsys}{10.9091}{21} 
\wordat{198.786}{311.122}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{204.568}{311.122}{NewPXMI}{10.9091}{150} 
\glyphat{220.452}{311.122}{NewPXMI}{10.9091}{29} 
\glyphat{229.024}{309.405}{NewPXMI}{7.9701}{49} 
\glyphat{236.641}{311.122}{pxmiaX}{10.9091}{61} 
\wordat{246.972}{311.122}{zpl-Regular-lf-t1}{10.9090}{5.4545}{\char35{}}
\glyphat{252.426}{311.122}{pxsys}{10.9091}{102} 
\glyphat{258.448}{311.122}{NewPXMI}{10.9091}{57} 
\glyphat{265.059}{311.122}{pxsys}{10.9091}{21} 
\wordat{276.034}{311.122}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{284.521}{311.122}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{290.499}{311.122}{NewPXMI}{10.9091}{65} 
\glyphat{297.819}{311.122}{pxsys}{10.9091}{184} 
\glyphat{307.648}{311.122}{NewPXMI}{10.9091}{49} 
\glyphat{313.646}{315.628}{NewPXMI}{7.9701}{58} 
\glyphat{318.885}{311.122}{NewPXMI}{10.9091}{57} 
\glyphat{325.725}{311.122}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{336.514}{311.122}{NewPXMI}{10.9091}{29} 
\glyphat{345.678}{311.122}{pxsys}{10.9091}{103} 
\glyphat{351.263}{311.122}{NewPXMI}{10.9091}{150} 
\glyphat{378.056}{311.122}{NewPXMI}{10.9091}{29} 
\glyphat{386.625}{309.405}{NewPXMI}{7.9701}{49} 
\glyphat{394.242}{311.122}{pxsys}{10.9091}{20} 
\glyphat{405.228}{311.122}{pxsys}{10.9091}{100} 
\glyphat{409.918}{311.122}{NewPXMI}{10.9091}{43} 
\glyphat{417.054}{309.405}{NewPXMI}{7.9701}{49} 
\glyphat{421.640}{311.122}{pxsys}{10.9091}{101} 
\glyphat{429.582}{311.122}{pxsys}{10.9091}{20} 
\wordat{440.567}{311.122}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{445.804}{311.122}{NewPXMI}{10.9091}{43} 
\glyphat{452.937}{309.405}{NewPXMI}{7.9701}{49} 
\glyphat{457.698}{311.122}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{288.641}{zpl-Regular-lf-t1}{10.9090}{14.9237}{On}
\wordat{97.021}{288.641}{zpl-Regular-lf-t1}{10.9090}{41.4328}{dividing}
\wordat{141.181}{288.641}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{159.203}{288.641}{zpl-Regular-lf-t1}{10.9090}{27.4582}{terms}
\wordat{189.388}{288.641}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{201.639}{288.641}{zpl-Regular-lf-t1}{10.9090}{17.8691}{this}
\wordat{222.236}{288.641}{zpl-Regular-lf-t1}{10.9090}{22.7236}{class}
\wordat{247.687}{288.641}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\glyphat{262.294}{288.641}{NewPXMI}{10.9091}{49} 
\glyphat{268.288}{292.601}{NewPXMI}{7.9701}{58} 
\wordat{275.491}{288.641}{zpl-Regular-lf-t1}{10.9090}{13.8873}{we}
\wordat{292.106}{288.641}{zpl-Regular-lf-t1}{10.9090}{30.5237}{obtain}
\glyphat{205.677}{266.160}{NewPXMI}{10.9091}{60} 
\glyphat{214.710}{270.666}{pxsys}{7.9701}{48} 
\glyphat{214.831}{262.496}{NewPXMI}{7.9701}{57} 
\glyphat{220.974}{266.160}{pxmiaX}{10.9091}{61} 
\glyphat{231.305}{266.160}{pxsys}{10.9091}{185} 
\glyphat{235.516}{266.160}{NewPXMI}{10.9091}{48} 
\glyphat{243.327}{266.160}{pxsys}{10.9091}{184} 
\glyphat{253.483}{266.160}{NewPXMI}{10.9091}{64} 
\glyphat{259.298}{266.160}{NewPXMI}{10.9091}{65} 
\glyphat{264.196}{266.160}{pxsys}{10.9091}{186} 
\glyphat{267.970}{266.160}{pxsys}{10.9091}{157} 
\glyphat{273.360}{266.160}{NewPXMI}{10.9091}{49} 
\glyphat{279.356}{270.666}{NewPXMI}{7.9701}{58} 
}
\layer{
\glyphat{286.256}{266.160}{pxsys}{10.9091}{184} 
\glyphat{296.412}{266.160}{NewPXMI}{10.9091}{64} 
\glyphat{302.772}{266.160}{NewPXMI}{10.9091}{57} 
\glyphat{328.169}{266.160}{pxsys}{10.9091}{185} 
\wordat{331.943}{266.160}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{340.431}{266.160}{pxsys}{10.9091}{20} 
\glyphat{352.180}{266.160}{NewPXMI}{10.9091}{57} 
\glyphat{359.020}{266.160}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{369.798}{266.160}{NewPXMI}{10.9091}{29} 
\glyphat{378.368}{264.443}{NewPXMI}{7.9701}{49} 
\glyphat{382.955}{266.160}{pxsys}{10.9091}{186} 
\glyphat{386.904}{266.160}{NewPXMI}{10.9091}{149} 
\wordat{78.945}{241.148}{zpl-Regular-lf-t1}{10.9090}{8.4533}{A}
\wordat{90.126}{241.148}{zpl-Regular-lf-t1}{10.9090}{28.7826}{prime}
\wordat{121.635}{241.148}{zpl-Regular-lf-t1}{10.9090}{39.0179}{counted}
\wordat{163.381}{241.148}{zpl-Regular-lf-t1}{10.9090}{12.2562}{on}
\wordat{178.364}{241.148}{zpl-Regular-lf-t1}{10.9090}{15.2334}{the}
\wordat{196.325}{241.148}{zpl-Regular-lf-t1}{10.9090}{23.3607}{right}
\wordat{222.413}{241.148}{zpl-Regular-lf-t1}{10.9090}{9.5507}{of}
\wordat{234.780}{241.148}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{238.413}{241.148}{zpl-Regular-lf-t1}{10.9090}{13.6364}{5.2}
\wordat{252.049}{241.148}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{258.409}{241.148}{zpl-Regular-lf-t1}{10.9090}{37.7358}{satisfies}
\glyphat{299.199}{241.148}{NewPXMI}{10.9091}{63} 
\put(308.226,241.148){\scalebox{0.9998}{$\nmid$}}
\glyphat{316.147}{241.148}{NewPXMI}{10.9091}{49} 
\wordat{321.744}{241.148}{zpl-Regular-lf-t1}{10.9090}{2.7164}{,}
\wordat{327.188}{241.148}{zpl-Regular-lf-t1}{10.9090}{10.5395}{so}
\glyphat{340.782}{241.148}{NewPXMI}{10.9091}{63} 
\glyphat{347.181}{245.108}{NewPXMI}{7.9701}{58} 
\glyphat{354.687}{241.148}{pxsys}{10.9091}{106} 
\glyphat{361.102}{241.148}{NewPXMI}{10.9091}{60} 
\glyphat{370.132}{245.198}{pxsys}{7.9701}{48} 
\glyphat{370.253}{237.028}{NewPXMI}{7.9701}{57} 
\wordat{373.366}{241.148}{zpl-Regular-lf-t1}{10.9090}{2.7164}{.}
\wordat{380.016}{241.148}{zpl-Regular-lf-t1}{10.9090}{22.1547}{Also}
\glyphat{405.230}{241.148}{NewPXMI}{10.9091}{63} 
\put(414.257,241.148){\scalebox{0.9998}{$\nmid$}}
\glyphat{422.505}{241.148}{NewPXMI}{10.9091}{64} 
\wordat{428.102}{241.148}{zpl-Regular-lf-t1}{10.9090}{2.7164}{,}
\wordat{433.546}{241.148}{zpl-Regular-lf-t1}{10.9090}{18.3952}{and}
\glyphat{454.778}{241.148}{NewPXMI}{10.9091}{49} 
\glyphat{460.702}{241.148}{NewPXMI}{10.9091}{63} 
\glyphat{469.964}{241.148}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{480.753}{241.148}{NewPXMI}{10.9091}{47} 
\wordat{491.188}{241.148}{zpl-Regular-lf-t1}{10.9090}{24.7189}{gives}
\glyphat{79.697}{224.070}{NewPXMI}{10.9091}{63} 
\glyphat{86.096}{228.030}{NewPXMI}{7.9701}{58} 
\glyphat{93.830}{224.070}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{104.183}{224.070}{NewPXMI}{10.9091}{43} 
\glyphat{111.319}{222.353}{NewPXMI}{7.9701}{49} 
\wordat{115.905}{224.070}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{121.090}{224.070}{zpl-Regular-lf-t1}{10.9090}{27.4329}{hence}
\glyphat{151.310}{224.070}{NewPXMI}{10.9091}{63} 
\glyphat{157.709}{228.030}{NewPXMI}{7.9701}{58} 
\glyphat{165.214}{224.070}{pxsys}{10.9091}{21} 
\glyphat{176.418}{224.070}{NewPXMI}{10.9091}{29} 
\glyphat{184.983}{222.353}{NewPXMI}{7.9701}{49} 
\wordat{189.569}{224.070}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{196.090}{224.070}{zpl-Regular-lf-t1}{10.9090}{46.4627}{Dropping}
\wordat{245.012}{224.070}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{262.460}{224.070}{zpl-Regular-lf-t1}{10.9090}{52.4710}{restrictions}
\wordat{317.390}{224.070}{zpl-Regular-lf-t1}{10.9090}{18.6984}{that}
\glyphat{338.661}{224.070}{NewPXMI}{10.9091}{49} 
\wordat{346.717}{224.070}{zpl-Regular-lf-t1}{10.9090}{11.0330}{be}
\wordat{360.209}{224.070}{zpl-Regular-lf-t1}{10.9090}{49.6807}{squarefree}
\wordat{412.349}{224.070}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{433.236}{224.070}{NewPXMI}{10.9091}{63} 
\put(442.263,224.070){\scalebox{0.9998}{$\nmid$}}
\glyphat{450.184}{224.070}{NewPXMI}{10.9091}{49} 
\wordat{458.239}{224.070}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{470.031}{224.070}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{487.479}{224.070}{zpl-Regular-lf-t1}{10.9090}{28.6410}{upper}
\wordat{79.370}{209.979}{zpl-Regular-lf-t1}{10.9090}{31.5818}{bound}
\wordat{113.679}{209.979}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\glyphat{170.950}{205.906}{txexs}{11.4873}{12} 
\glyphat{170.950}{199.012}{txexs}{11.4873}{12} 
\glyphat{170.950}{192.117}{txexs}{11.4873}{12} 
\glyphat{170.950}{185.223}{txexs}{11.4873}{12} 
\glyphat{170.950}{178.328}{txexs}{11.4873}{12} 
\glyphat{178.782}{197.474}{txexs}{11.4873}{213} 
\wordat{173.612}{172.362}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{177.597}{172.362}{pxsys}{7.9701}{20} 
\glyphat{183.487}{172.362}{NewPXMI}{7.9701}{67} 
\glyphat{186.787}{172.362}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{192.453}{172.362}{NewPXMI}{7.9701}{29} 
\glyphat{202.603}{185.714}{NewPXMI}{10.9091}{53} 
\glyphat{206.034}{183.997}{NewPXMI}{7.9701}{58} 
\glyphat{210.509}{185.714}{pxsys}{10.9091}{185} 
\glyphat{214.502}{185.714}{NewPXMI}{10.9091}{60} 
\glyphat{223.178}{184.077}{NewPXMI}{7.9701}{67} 
\glyphat{226.808}{185.714}{pxsys}{10.9091}{186} 
\glyphat{233.004}{185.714}{pxsys}{10.9091}{0} 
\glyphat{242.943}{185.714}{NewPXMI}{10.9091}{29} 
\glyphat{252.433}{185.714}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{258.597}{183.997}{NewPXMI}{7.9701}{58} 
\glyphat{263.072}{185.714}{pxsys}{10.9091}{185} 
\glyphat{267.283}{185.714}{NewPXMI}{10.9091}{64} 
\glyphat{272.879}{185.714}{pxsys}{10.9091}{186} 
\glyphat{276.654}{205.906}{txexs}{11.4873}{12} 
}
\layer{
\glyphat{276.654}{199.012}{txexs}{11.4873}{12} 
\glyphat{276.654}{192.117}{txexs}{11.4873}{12} 
\glyphat{276.654}{185.223}{txexs}{11.4873}{12} 
\glyphat{276.654}{178.328}{txexs}{11.4873}{12} 
\glyphat{282.346}{185.714}{pxsys}{10.9091}{20} 
\wordat{293.331}{185.714}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{299.004}{185.714}{NewPXMI}{10.9091}{47} 
\glyphat{309.139}{185.714}{pxsys}{10.9091}{184} 
\wordat{329.802}{193.099}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{320.056}{178.230}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{337.292}{178.230}{NewPXMI}{10.9091}{47} 
\glyphat{351.499}{197.474}{txexs}{11.4873}{213} 
\wordat{346.313}{172.191}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{350.298}{172.191}{pxsys}{7.9701}{20} 
\glyphat{356.188}{172.191}{NewPXMI}{7.9701}{49} 
\glyphat{360.277}{172.191}{pxsys}{7.9701}{20} 
\glyphat{366.246}{172.191}{NewPXMI}{7.9701}{47} 
\glyphat{346.197}{164.241}{pxsys}{7.9701}{185} 
\glyphat{349.034}{164.241}{NewPXMI}{7.9701}{49} 
\glyphat{353.362}{164.241}{NewPXMI}{7.9701}{150} 
\glyphat{355.833}{164.241}{NewPXMI}{7.9701}{64} 
\glyphat{359.922}{164.241}{pxsys}{7.9701}{186} 
\glyphat{362.679}{164.241}{pxmiaX}{7.9701}{61} 
\wordat{368.011}{164.241}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{374.033}{185.714}{NewPXMI}{10.9091}{22} 
\glyphat{382.417}{183.997}{NewPXMI}{7.9701}{58} 
\glyphat{386.892}{185.714}{pxsys}{10.9091}{185} 
\glyphat{390.885}{185.714}{NewPXMI}{10.9091}{29} 
\glyphat{399.452}{183.997}{NewPXMI}{7.9701}{49} 
\wordat{404.038}{185.714}{zpl-Regular-lf-t1}{10.9090}{2.7273}{;}
\glyphat{408.805}{185.714}{NewPXMI}{10.9091}{45} 
\glyphat{417.467}{185.714}{pxsys}{10.9091}{186} 
\glyphat{421.416}{185.714}{NewPXMI}{10.9091}{149} 
\wordat{490.645}{185.714}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(14.4)}
\wordat{79.370}{144.663}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{99.344}{144.663}{NewPXMI}{10.9091}{58} 
\glyphat{108.486}{144.663}{NewPXMI_gnu}{10.9091}{55} 
\wordat{119.493}{144.663}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{124.949}{144.663}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{130.853}{152.708}{txexs}{11.4873}{205} 
\glyphat{140.217}{142.132}{NewPXMI}{7.9701}{49} 
\glyphat{144.306}{142.132}{pxsys}{7.9701}{21} 
\wordat{150.116}{142.132}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{156.526}{144.663}{NewPXMI}{10.9091}{49} 
\glyphat{162.122}{148.623}{pxsys}{7.9701}{0} 
\glyphat{167.852}{148.623}{NewPXMI}{7.9701}{58} 
\glyphat{171.830}{148.623}{pxsys}{7.9701}{157} 
\wordat{175.687}{148.623}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{183.214}{144.663}{zpl-Regular-lf-t1}{10.9090}{51.3747}{converges.}
\wordat{239.474}{144.663}{zpl-Regular-lf-t1}{10.9090}{28.2967}{Insert}
\wordat{270.817}{144.663}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{274.450}{144.663}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.3}
\wordat{293.541}{144.663}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{297.174}{144.663}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{303.083}{144.663}{zpl-Regular-lf-t1}{10.9090}{16.7577}{use}
\glyphat{323.098}{144.663}{NewPXMI}{10.9091}{29} 
\glyphat{331.665}{142.946}{NewPXMI}{7.9701}{49} 
\glyphat{339.721}{144.663}{pxsys}{10.9091}{20} 
\wordat{351.143}{144.663}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{356.816}{144.663}{NewPXMI}{10.9091}{29} 
\glyphat{365.979}{144.663}{pxsys}{10.9091}{157} 
\glyphat{371.368}{144.663}{NewPXMI}{10.9091}{49} 
\glyphat{377.364}{148.623}{NewPXMI}{7.9701}{58} 
\wordat{384.883}{144.663}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{406.765}{144.663}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{424.001}{144.663}{NewPXMI}{10.9091}{47} 
\glyphat{435.183}{144.663}{pxmiaX}{10.9091}{61} 
\glyphat{445.951}{144.663}{pxsys}{10.9091}{185} 
\wordat{449.725}{144.663}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{466.951}{144.663}{NewPXMI}{10.9091}{29} 
\glyphat{476.114}{144.663}{pxsys}{10.9091}{186} 
\glyphat{479.889}{144.663}{pxsys}{10.9091}{157} 
\glyphat{485.714}{144.663}{NewPXMI}{10.9091}{58} 
\wordat{491.162}{144.663}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{497.071}{144.663}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{79.370}{130.572}{zpl-Regular-lf-t1}{10.9090}{32.4109}{absorb}
\wordat{114.508}{130.572}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{120.181}{130.572}{NewPXMI}{10.9091}{47} 
\wordat{130.621}{130.572}{zpl-Regular-lf-t1}{10.9090}{26.7927}{using}
\glyphat{160.359}{130.572}{NewPXMI}{10.9091}{29} 
\glyphat{172.556}{130.572}{pxsys}{10.9091}{20} 
\glyphat{183.759}{130.572}{NewPXMI}{10.9091}{45} 
\wordat{192.421}{130.572}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{199.086}{130.572}{zpl-Regular-lf-t1}{10.9090}{20.8364}{This}
\wordat{222.650}{130.572}{zpl-Regular-lf-t1}{10.9090}{32.1273}{proves}
\wordat{257.505}{130.572}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{261.137}{130.572}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.2}
\wordat{280.228}{130.572}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\put(508.592,130.572){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{105.950}{zpl-Bold-lf-t1}{10.9090}{21.8182}{14.1.}
\wordat{106.643}{105.950}{zpl-Bold-lf-t1}{10.9090}{69.1855}{Simultaneous}
\wordat{178.556}{105.950}{zpl-Bold-lf-t1}{10.9090}{22.4073}{tests}
\wordat{203.690}{105.950}{zpl-Bold-lf-t1}{10.9090}{18.7855}{and}
\wordat{225.203}{105.950}{zpl-Bold-lf-t1}{10.9090}{23.0291}{gaps}
\wordat{79.370}{87.874}{zpl-Regular-lf-t1}{10.9090}{10.0255}{In}
\wordat{92.123}{87.874}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{110.145}{87.874}{zpl-Regular-lf-t1}{10.9090}{20.7600}{next}
\wordat{133.632}{87.874}{zpl-Regular-lf-t1}{10.9090}{40.4182}{theorem}
\glyphat{176.996}{87.874}{NewPXMI}{10.9091}{65} 
\glyphat{182.221}{87.874}{NewPXMI}{10.9091}{150} 
}
\layer{
\glyphat{187.534}{87.874}{NewPXMI}{10.9091}{58} 
\wordat{195.705}{87.874}{zpl-Regular-lf-t1}{10.9090}{14.9891}{are}
\wordat{213.421}{87.874}{zpl-Regular-lf-t1}{10.9090}{26.5746}{fixed,}
\glyphat{243.268}{87.874}{NewPXMI}{10.9091}{58} 
\glyphat{251.734}{87.874}{pxsys}{10.9091}{21} 
\wordat{262.719}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{268.174}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{273.628}{87.874}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{295.043}{87.874}{NewPXMI}{10.9091}{29} 
\glyphat{307.239}{87.874}{pxsys}{10.9091}{33} 
\glyphat{322.021}{87.874}{pxsys}{10.9091}{49} 
\wordat{331.818}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(341.144,737.461){\rule{9.382bp}{0.638bp}}
\put(333.071,722.208){\rule{56.353bp}{0.644bp}}
\put(220.732,422.602){\rule{7.582bp}{0.638bp}}
\put(360.754,422.602){\rule{7.582bp}{0.638bp}}
\put(375.664,378.994){\rule{5.539bp}{0.466bp}}
\put(431.860,385.478){\rule{7.582bp}{0.638bp}}
\put(320.056,188.348){\rule{24.945bp}{0.644bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(233.223,748.197){\hyperlink{sheet35}{\linkarea{\rule{21.083bp}{12.335bp}}}}
\put(203.719,659.886){\hyperlink{sheet13}{\linkarea{\rule{15.629bp}{11.647bp}}}}
\put(81.647,589.566){\hyperlink{sheet35}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(342.318,432.977){\hyperlink{sheet11}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(129.441,344.331){\hyperlink{sheet13}{\linkarea{\rule{15.628bp}{12.334bp}}}}
\put(237.416,237.785){\hyperlink{sheet13}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(273.454,141.299){\hyperlink{sheet36}{\linkarea{\rule{21.083bp}{12.335bp}}}}
\put(260.136,127.208){\hyperlink{sheet36}{\linkarea{\rule{21.083bp}{12.335bp}}}}
}}
\finishsheet
\startsheet{37}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{37}
\wordat{79.010}{751.561}{zpl-Bold-lf-t1}{10.9090}{45.4414}{Theorem}
\wordat{127.181}{751.561}{zpl-Bold-lf-t1}{10.9090}{19.3391}{14.2}
\wordat{149.261}{751.561}{zpl-Regular-lf-t1}{10.9090}{70.5712}{(Simultaneous}
\wordat{222.561}{751.561}{zpl-Regular-lf-t1}{10.9090}{52.8234}{power-free}
\wordat{278.125}{751.561}{zpl-Regular-lf-t1}{10.9090}{31.2962}{values}
\wordat{312.162}{751.561}{zpl-Regular-lf-t1}{10.9090}{12.4655}{on}
\wordat{327.357}{751.561}{zpl-Regular-lf-t1}{10.9090}{25.1187}{short}
\wordat{355.206}{751.561}{zpl-Regular-lf-t1}{10.9090}{66.4271}{progressions)}
\wordat{421.633}{751.561}{zpl-Bold-lf-t1}{10.9090}{2.7627}{.}
\wordat{429.302}{751.561}{zpl-Italic-lf-t1}{10.9090}{14.1231}{Let}
\glyphat{446.382}{751.561}{NewPXMI}{10.9091}{33} 
\glyphat{452.795}{749.924}{NewPXMI}{7.9701}{56} 
\glyphat{455.908}{751.561}{pxsys}{10.9091}{185} 
\glyphat{459.792}{751.561}{NewPXMI}{10.9091}{67} 
\glyphat{464.079}{751.561}{pxsys}{10.9091}{186} 
\glyphat{470.897}{751.561}{pxmiaX}{10.9091}{61} 
\glyphat{481.664}{751.561}{NewPXMI}{10.9091}{48} 
\glyphat{487.077}{749.924}{NewPXMI}{7.9701}{56} 
\glyphat{492.617}{751.561}{pxsys}{10.9091}{184} 
\glyphat{502.784}{751.561}{NewPXMI}{10.9091}{64} 
\glyphat{508.397}{749.924}{NewPXMI}{7.9701}{56} 
\glyphat{511.618}{751.561}{NewPXMI}{10.9091}{67} 
\wordat{79.370}{737.470}{zpl-Italic-lf-t1}{10.9090}{11.7172}{for}
\wordat{93.649}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{102.136}{737.470}{pxsys}{10.9091}{20} 
\glyphat{113.449}{737.470}{NewPXMI}{10.9091}{56} 
\glyphat{120.049}{737.470}{pxsys}{10.9091}{20} 
\glyphat{131.253}{737.470}{NewPXMI}{10.9091}{65} 
\wordat{138.716}{737.470}{zpl-Italic-lf-t1}{10.9090}{9.1087}{be}
\wordat{150.390}{737.470}{zpl-Italic-lf-t1}{10.9090}{53.5615}{progressions}
\wordat{206.518}{737.470}{zpl-Italic-lf-t1}{10.9090}{7.7188}{of}
\wordat{216.802}{737.470}{zpl-Italic-lf-t1}{10.9090}{33.0991}{positive}
\wordat{252.457}{737.470}{zpl-Italic-lf-t1}{10.9090}{33.8581}{integers}
\wordat{288.881}{737.470}{zpl-Italic-lf-t1}{10.9090}{19.3292}{with}
\wordat{310.776}{737.470}{zpl-Italic-lf-t1}{10.9090}{33.0884}{positive}
\wordat{346.430}{737.470}{zpl-Italic-lf-t1}{10.9090}{23.6162}{steps,}
\wordat{372.644}{737.470}{zpl-Italic-lf-t1}{10.9090}{36.4346}{bounded}
\wordat{411.644}{737.470}{zpl-Italic-lf-t1}{10.9090}{10.2953}{by}
\glyphat{424.725}{737.470}{NewPXMI}{10.9091}{45} 
\wordat{435.952}{737.470}{zpl-Italic-lf-t1}{10.9090}{11.7172}{for}
\wordat{450.231}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{458.718}{737.470}{pxsys}{10.9091}{20} 
\glyphat{469.813}{737.470}{NewPXMI}{10.9091}{67} 
\glyphat{477.351}{737.470}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{488.140}{737.470}{NewPXMI}{10.9091}{29} 
\wordat{499.869}{737.470}{zpl-Italic-lf-t1}{10.9090}{16.0364}{and}
\wordat{79.370}{723.379}{zpl-Italic-lf-t1}{10.9090}{18.7636}{each}
\wordat{100.861}{723.379}{zpl-Italic-lf-t1}{10.9090}{43.0364}{satisfying}
\wordat{146.625}{723.379}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{150.257}{723.379}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.1}
\wordat{169.348}{723.379}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{172.981}{723.379}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{179.646}{723.379}{zpl-Italic-lf-t1}{10.9090}{24.9055}{Write}
\glyphat{99.365}{700.634}{NewPXMI}{10.9091}{42} 
\glyphat{108.201}{698.998}{NewPXMI}{7.9701}{63} 
\glyphat{116.113}{700.634}{pxmiaX}{10.9091}{61} 
\glyphat{126.444}{700.634}{pxsys}{10.9091}{102} 
\glyphat{131.811}{700.634}{NewPXMI}{10.9091}{68} 
\wordat{141.455}{700.634}{zpl-Regular-lf-t1}{10.9090}{22.2546}{mod}
\glyphat{167.059}{700.634}{NewPXMI}{10.9091}{63} 
\glyphat{173.460}{705.140}{NewPXMI}{7.9701}{58} 
\wordat{180.965}{700.634}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{186.725}{700.634}{pxsys}{10.9091}{57} 
\glyphat{193.892}{700.634}{NewPXMI}{10.9091}{56} 
\glyphat{197.798}{700.634}{NewPXMI}{10.9091}{150} 
\glyphat{205.609}{700.634}{NewPXMI}{10.9091}{63} 
\put(214.647,700.634){\scalebox{0.9998}{$\nmid$}}
\glyphat{222.884}{700.634}{NewPXMI}{10.9091}{64} 
\glyphat{228.506}{698.998}{NewPXMI}{7.9701}{56} 
\glyphat{231.946}{700.634}{NewPXMI}{10.9091}{150} 
\glyphat{239.768}{700.634}{NewPXMI}{10.9091}{63} 
\glyphat{246.162}{705.140}{NewPXMI}{7.9701}{58} 
\glyphat{253.668}{700.634}{pxsys}{10.9091}{106} 
\glyphat{260.301}{700.634}{NewPXMI}{10.9091}{48} 
\glyphat{265.708}{698.998}{NewPXMI}{7.9701}{56} 
\glyphat{271.244}{700.634}{pxsys}{10.9091}{184} 
\glyphat{281.400}{700.634}{NewPXMI}{10.9091}{64} 
\glyphat{287.020}{698.998}{NewPXMI}{7.9701}{56} 
\glyphat{290.242}{700.634}{NewPXMI}{10.9091}{68} 
\glyphat{296.853}{700.634}{pxsys}{10.9091}{103} 
\glyphat{302.438}{700.634}{NewPXMI}{10.9091}{150} 
\glyphat{325.707}{700.634}{NewPXMI}{10.9091}{68} 
\glyphat{332.011}{698.998}{NewPXMI}{7.9701}{63} 
\glyphat{339.922}{700.634}{pxmiaX}{10.9091}{61} 
\glyphat{350.253}{700.634}{pxsys}{10.9091}{106} 
\glyphat{353.198}{700.634}{NewPXMI}{10.9091}{42} 
\glyphat{362.032}{698.998}{NewPXMI}{7.9701}{63} 
\glyphat{366.913}{700.634}{pxsys}{10.9091}{106} 
\glyphat{370.404}{700.634}{NewPXMI}{10.9091}{150} 
\glyphat{104.333}{679.666}{pxmiaX}{10.9091}{83} 
\glyphat{116.115}{679.666}{pxmiaX}{10.9091}{61} 
\glyphat{126.441}{691.426}{txexs}{11.4873}{214} 
\glyphat{132.152}{666.924}{NewPXMI}{7.9701}{63} 
}
\layer{
\glyphat{142.008}{679.666}{pxsys}{10.9091}{185} 
\wordat{145.783}{679.666}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{153.659}{679.666}{pxsys}{10.9091}{0} 
\glyphat{163.488}{679.666}{NewPXMI}{10.9091}{68} 
\glyphat{169.797}{678.029}{NewPXMI}{7.9701}{63} 
\glyphat{174.679}{679.666}{pxsys}{10.9091}{157} 
\glyphat{180.286}{679.666}{NewPXMI}{10.9091}{63} 
\glyphat{186.685}{684.171}{NewPXMI}{7.9701}{58} 
\glyphat{191.160}{679.666}{pxsys}{10.9091}{186} 
\glyphat{195.262}{679.666}{NewPXMI}{10.9091}{150} 
\glyphat{327.469}{679.666}{NewPXMI}{10.9091}{35} 
\glyphat{339.927}{679.666}{pxmiaX}{10.9091}{61} 
\wordat{350.247}{679.666}{zpl-Regular-lf-t1}{10.9090}{5.4546}{\char35{}}
\glyphat{355.702}{679.666}{pxsys}{10.9091}{102} 
\wordat{360.960}{679.666}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{369.448}{679.666}{pxsys}{10.9091}{20} 
\glyphat{380.542}{679.666}{NewPXMI}{10.9091}{67} 
\glyphat{388.091}{679.666}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{398.869}{679.666}{NewPXMI}{10.9091}{29} 
\wordat{411.066}{679.666}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{418.462}{679.666}{NewPXMI}{10.9091}{53} 
\glyphat{421.893}{677.949}{NewPXMI}{7.9701}{58} 
\glyphat{426.368}{679.666}{pxsys}{10.9091}{185} 
\glyphat{430.361}{679.666}{NewPXMI}{10.9091}{33} 
\glyphat{436.774}{678.029}{NewPXMI}{7.9701}{56} 
\glyphat{439.886}{679.666}{pxsys}{10.9091}{185} 
\glyphat{443.770}{679.666}{NewPXMI}{10.9091}{67} 
\glyphat{448.057}{679.666}{pxsys}{10.9091}{186} 
\glyphat{451.832}{679.666}{pxsys}{10.9091}{186} 
\glyphat{458.639}{679.666}{pxmiaX}{10.9091}{61} 
\wordat{468.970}{679.666}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{477.151}{679.666}{pxsys}{10.9091}{56} 
\glyphat{483.773}{679.666}{NewPXMI}{10.9091}{56} 
\glyphat{487.351}{679.666}{pxsys}{10.9091}{103} 
\glyphat{492.784}{679.666}{NewPXMI}{10.9091}{149} 
\wordat{78.705}{645.973}{zpl-Italic-lf-t1}{10.9090}{22.4291}{Then}
\glyphat{185.049}{644.846}{txexs}{11.4873}{12} 
\glyphat{185.049}{637.952}{txexs}{11.4873}{12} 
\glyphat{185.049}{631.057}{txexs}{11.4873}{12} 
\glyphat{185.049}{624.162}{txexs}{11.4873}{12} 
\glyphat{189.233}{635.486}{NewPXMI}{10.9091}{35} 
\glyphat{189.310}{620.617}{NewPXMI}{10.9091}{29} 
\glyphat{202.279}{628.101}{pxsys}{10.9091}{0} 
\glyphat{211.999}{628.101}{pxmiaX}{10.9091}{83} 
\glyphat{220.750}{644.846}{txexs}{11.4873}{12} 
\glyphat{220.750}{637.952}{txexs}{11.4873}{12} 
\glyphat{220.750}{631.057}{txexs}{11.4873}{12} 
\glyphat{220.750}{624.162}{txexs}{11.4873}{12} 
\glyphat{226.442}{628.101}{pxsys}{10.9091}{28} 
\glyphat{237.542}{626.384}{NewPXMI}{7.9701}{58} 
\glyphat{241.758}{626.384}{NewPXMI}{7.9701}{150} 
\glyphat{244.070}{626.384}{NewPXMI}{7.9701}{65} 
\wordat{296.328}{635.486}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{252.372}{619.885}{pxsys}{10.9091}{185} 
\wordat{256.147}{619.885}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{273.383}{619.885}{NewPXMI}{10.9091}{29} 
\glyphat{282.547}{619.885}{pxsys}{10.9091}{186} 
\glyphat{286.716}{623.038}{NewPXMI}{7.9701}{58} 
\glyphat{290.693}{623.038}{pxsys}{7.9701}{0} 
\wordat{296.025}{623.038}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{302.327}{619.885}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{319.345}{619.885}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{336.571}{619.885}{NewPXMI}{10.9091}{29} 
\glyphat{349.357}{628.101}{pxsys}{10.9091}{184} 
\wordat{364.569}{636.386}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{379.765}{636.386}{pxsys}{10.9091}{185} 
\wordat{383.540}{636.386}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{389.213}{636.386}{NewPXMI}{10.9091}{45} 
\glyphat{397.874}{636.386}{pxsys}{10.9091}{186} 
\glyphat{360.275}{627.528}{pxsys}{10.9091}{112} 
\glyphat{368.566}{617.927}{NewPXMI}{10.9091}{29} 
\wordat{379.551}{617.927}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{396.777}{617.927}{NewPXMI}{10.9091}{29} 
\glyphat{407.314}{628.101}{NewPXMI}{10.9091}{149} 
\wordat{490.638}{628.101}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(14.5)}
\wordat{78.705}{598.805}{zpl-Italic-lf-t1}{10.9090}{16.6909}{The}
\wordat{98.233}{598.805}{zpl-Italic-lf-t1}{10.9090}{22.2546}{right}
\wordat{123.325}{598.805}{zpl-Italic-lf-t1}{10.9090}{17.3140}{side}
\wordat{143.477}{598.805}{zpl-Italic-lf-t1}{10.9090}{23.8903}{tends}
\wordat{170.205}{598.805}{zpl-Italic-lf-t1}{10.9090}{8.4233}{to}
\wordat{181.465}{598.805}{zpl-Italic-lf-t1}{10.9090}{18.3266}{zero}
\wordat{202.630}{598.805}{zpl-Italic-lf-t1}{10.9090}{6.1868}{if}
\glyphat{211.867}{598.805}{NewPXMI}{10.9091}{29} 
\glyphat{221.031}{598.805}{pxsys}{10.9091}{157} 
\glyphat{226.529}{598.805}{NewPXMI}{10.9091}{32} 
\glyphat{234.307}{598.805}{pxsys}{10.9091}{185} 
\glyphat{238.300}{598.805}{NewPXMI}{10.9091}{45} 
\glyphat{246.962}{598.805}{pxsys}{10.9091}{186} 
\wordat{250.736}{602.765}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{258.402}{598.805}{pxsys}{10.9091}{33} 
\glyphat{273.337}{598.805}{pxsys}{10.9091}{49} 
\wordat{283.129}{598.805}{zpl-Italic-lf-t1}{10.9090}{2.7818}{.}
\wordat{290.173}{598.805}{zpl-Italic-lf-t1}{10.9090}{6.7988}{If}
\wordat{299.809}{598.805}{zpl-Italic-lf-t1}{10.9090}{22.2546}{some}
\glyphat{325.013}{598.805}{NewPXMI}{10.9091}{68} 
\glyphat{331.318}{597.168}{NewPXMI}{7.9701}{63} 
\glyphat{339.381}{598.805}{pxmiaX}{10.9091}{61} 
\glyphat{350.192}{598.805}{NewPXMI}{10.9091}{63} 
\glyphat{356.588}{602.765}{NewPXMI}{7.9701}{58} 
\wordat{361.063}{598.805}{zpl-Italic-lf-t1}{10.9090}{2.7818}{,}
}
\layer{
\wordat{366.705}{598.805}{zpl-Italic-lf-t1}{10.9090}{19.5172}{then}
\glyphat{389.384}{598.805}{NewPXMI}{10.9091}{35} 
\glyphat{401.995}{598.805}{pxmiaX}{10.9091}{61} 
\wordat{412.468}{598.805}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{417.926}{598.805}{zpl-Italic-lf-t1}{10.9090}{2.7818}{.}
\wordat{424.970}{598.805}{zpl-Italic-lf-t1}{10.9090}{46.1003}{Otherwise}
\glyphat{473.906}{598.805}{pxmiaX}{10.9091}{83} 
\glyphat{485.841}{598.805}{pxsys}{10.9091}{29} 
\glyphat{496.937}{597.088}{NewPXMI}{7.9701}{58} 
\glyphat{501.153}{597.088}{NewPXMI}{7.9701}{150} 
\glyphat{503.465}{597.088}{NewPXMI}{7.9701}{65} 
\wordat{510.724}{598.805}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{79.370}{584.714}{zpl-Italic-lf-t1}{10.9090}{16.3637}{and}
\wordat{98.461}{584.714}{zpl-Italic-lf-t1}{10.9090}{11.9564}{we}
\wordat{113.145}{584.714}{zpl-Italic-lf-t1}{10.9090}{19.6146}{have}
\wordat{135.486}{584.714}{zpl-Italic-lf-t1}{10.9090}{4.8436}{a}
\wordat{143.057}{584.714}{zpl-Italic-lf-t1}{10.9090}{32.2909}{relative}
\wordat{178.076}{584.714}{zpl-Italic-lf-t1}{10.9090}{47.3564}{asymptotic}
\wordat{228.159}{584.714}{zpl-Italic-lf-t1}{10.9090}{9.0982}{in}
\wordat{239.985}{584.714}{zpl-Italic-lf-t1}{10.9090}{16.0909}{this}
\wordat{258.803}{584.714}{zpl-Italic-lf-t1}{10.9090}{27.0327}{range.}
\wordat{289.774}{584.714}{zpl-Italic-lf-t1}{10.9090}{16.3637}{The}
\wordat{308.865}{584.714}{zpl-Italic-lf-t1}{10.9090}{15.3164}{test}
\wordat{326.908}{584.714}{zpl-Italic-lf-t1}{10.9090}{7.2764}{is}
\wordat{336.912}{584.714}{zpl-Italic-lf-t1}{10.9090}{35.5964}{imposed}
\wordat{375.236}{584.714}{zpl-Italic-lf-t1}{10.9090}{43.4728}{separately}
\wordat{421.436}{584.714}{zpl-Italic-lf-t1}{10.9090}{10.9091}{on}
\wordat{435.072}{584.714}{zpl-Italic-lf-t1}{10.9090}{18.7637}{each}
\wordat{456.563}{584.714}{zpl-Italic-lf-t1}{10.9090}{23.4764}{value}
\glyphat{482.985}{584.714}{NewPXMI}{10.9091}{33} 
\glyphat{489.397}{583.077}{NewPXMI}{7.9701}{56} 
\glyphat{492.509}{584.714}{pxsys}{10.9091}{185} 
\glyphat{496.393}{584.714}{NewPXMI}{10.9091}{67} 
\glyphat{500.680}{584.714}{pxsys}{10.9091}{186} 
\wordat{504.454}{584.714}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{556.447}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.417}{556.447}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{130.335}{556.447}{zpl-Regular-lf-t1}{10.9090}{22.8332}{have}
\wordat{157.336}{556.447}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\glyphat{167.820}{556.447}{pxsys}{10.9091}{20} 
\glyphat{180.911}{556.447}{NewPXMI}{10.9091}{68} 
\glyphat{187.215}{554.811}{NewPXMI}{7.9701}{63} 
\glyphat{197.125}{556.447}{pxsys}{10.9091}{20} 
\glyphat{210.325}{556.447}{NewPXMI}{10.9091}{65} 
\wordat{215.223}{556.447}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{226.261}{556.447}{zpl-Regular-lf-t1}{10.9090}{22.9222}{Take}
\glyphat{253.673}{556.447}{NewPXMI}{10.9091}{73} 
\glyphat{264.091}{556.447}{pxmiaX}{10.9091}{61} 
\glyphat{276.746}{556.447}{NewPXMI}{10.9091}{50} 
\glyphat{281.911}{554.730}{NewPXMI}{7.9701}{58} 
\wordat{288.205}{556.447}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{305.441}{556.447}{NewPXMI}{10.9091}{29} 
\wordat{314.601}{556.447}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{325.639}{556.447}{zpl-Regular-lf-t1}{10.9090}{25.8264}{Since}
\glyphat{355.740}{556.447}{NewPXMI_gnu}{10.9091}{39} 
\glyphat{362.733}{556.447}{pxsys}{10.9091}{185} 
\glyphat{366.835}{556.447}{NewPXMI}{10.9091}{73} 
\glyphat{372.224}{556.447}{pxsys}{10.9091}{186} 
\glyphat{381.027}{556.447}{pxmiaX}{10.9091}{61} 
\glyphat{393.354}{564.493}{txexs}{11.4873}{205} 
\glyphat{402.876}{553.916}{NewPXMI}{7.9701}{63} 
\glyphat{407.260}{553.916}{pxsys}{7.9701}{20} 
\glyphat{413.309}{553.916}{NewPXMI}{7.9701}{73} 
\wordat{419.563}{556.447}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{436.908}{556.447}{NewPXMI}{10.9091}{63} 
\glyphat{447.938}{556.447}{pxsys}{10.9091}{28} 
\glyphat{464.159}{556.447}{NewPXMI}{10.9091}{73} 
\wordat{469.544}{556.447}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{476.855}{556.447}{zpl-Regular-lf-t1}{10.9090}{14.1761}{we}
\wordat{495.192}{556.447}{zpl-Regular-lf-t1}{10.9090}{21.1418}{may}
\wordat{79.370}{539.806}{zpl-Regular-lf-t1}{10.9090}{12.4737}{fix}
\glyphat{95.827}{539.806}{NewPXMI}{10.9091}{50} 
\glyphat{100.993}{538.089}{NewPXMI}{7.9701}{58} 
\glyphat{110.017}{539.806}{NewPXMI_gnu}{10.9091}{55} 
\wordat{121.875}{539.806}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{130.986}{539.806}{zpl-Regular-lf-t1}{10.9090}{26.5831}{small}
\wordat{161.230}{539.806}{zpl-Regular-lf-t1}{10.9090}{37.2541}{enough}
\wordat{202.134}{539.806}{zpl-Regular-lf-t1}{10.9090}{19.4616}{that}
\glyphat{225.685}{539.806}{NewPXMI}{10.9091}{34} 
\glyphat{240.958}{539.806}{pxmiaX}{10.9091}{61} 
\glyphat{252.576}{547.852}{txexs}{11.4873}{206} 
\glyphat{263.670}{537.275}{NewPXMI}{7.9701}{63} 
\glyphat{268.054}{537.275}{pxsys}{7.9701}{20} 
\glyphat{274.103}{537.275}{NewPXMI}{7.9701}{73} 
\glyphat{280.683}{539.806}{NewPXMI}{10.9091}{63} 
\glyphat{287.082}{543.766}{NewPXMI}{7.9701}{58} 
\glyphat{295.877}{539.806}{pxsys}{10.9091}{20} 
\glyphat{308.150}{549.408}{pxsys}{10.9091}{112} 
\glyphat{316.441}{539.806}{NewPXMI}{10.9091}{29} 
\wordat{325.604}{539.806}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{335.107}{539.806}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{348.994}{539.806}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{358.207}{539.806}{zpl-Regular-lf-t1}{10.9090}{44.8429}{complete}
\wordat{406.700}{539.806}{zpl-Regular-lf-t1}{10.9090}{32.5250}{period}
\wordat{442.886}{539.806}{zpl-Regular-lf-t1}{10.9090}{38.7229}{modulo}
\glyphat{485.700}{539.806}{NewPXMI}{10.9091}{34} 
\wordat{500.308}{539.806}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{79.043}{524.317}{zpl-Regular-lf-t1}{10.9090}{53.7336}{proportion}
\wordat{135.503}{524.317}{zpl-Regular-lf-t1}{10.9090}{43.0403}{avoiding}
\wordat{181.269}{524.317}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
}
\layer{
\wordat{199.585}{524.317}{zpl-Regular-lf-t1}{10.9090}{33.2261}{classes}
\glyphat{235.316}{524.317}{NewPXMI}{10.9091}{42} 
\glyphat{244.152}{522.681}{NewPXMI}{7.9701}{63} 
\wordat{251.756}{524.317}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{268.818}{524.317}{NewPXMI}{10.9091}{63} 
\glyphat{277.851}{524.317}{pxsys}{10.9091}{20} 
\glyphat{289.163}{524.317}{NewPXMI}{10.9091}{73} 
\wordat{297.270}{524.317}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\glyphat{307.948}{532.362}{txexs}{11.4873}{206} 
\glyphat{319.042}{521.786}{NewPXMI}{7.9701}{63} 
\glyphat{323.426}{521.786}{pxsys}{7.9701}{20} 
\glyphat{329.475}{521.786}{NewPXMI}{7.9701}{73} 
\glyphat{333.910}{524.317}{pxsys}{10.9091}{185} 
\wordat{337.685}{524.317}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{345.550}{524.317}{pxsys}{10.9091}{0} 
\glyphat{355.368}{524.317}{NewPXMI}{10.9091}{68} 
\glyphat{361.677}{522.681}{NewPXMI}{7.9701}{63} 
\glyphat{366.559}{524.317}{pxsys}{10.9091}{157} 
\glyphat{372.166}{524.317}{NewPXMI}{10.9091}{63} 
\glyphat{378.565}{528.277}{NewPXMI}{7.9701}{58} 
\glyphat{383.040}{524.317}{pxsys}{10.9091}{186} 
\wordat{389.537}{524.317}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{404.270}{524.317}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{422.596}{524.317}{zpl-Regular-lf-t1}{10.9090}{39.4573}{Chinese}
\wordat{464.768}{524.317}{zpl-Regular-lf-t1}{10.9090}{51.3524}{remainder}
\wordat{79.370}{510.226}{zpl-Regular-lf-t1}{10.9090}{42.2826}{theorem.}
\wordat{125.384}{510.226}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{145.365}{510.226}{zpl-Regular-lf-t1}{10.9090}{52.3962}{incomplete}
\wordat{199.846}{510.226}{zpl-Regular-lf-t1}{10.9090}{31.2496}{period}
\wordat{233.180}{510.226}{zpl-Regular-lf-t1}{10.9090}{50.2580}{introduces}
\wordat{285.523}{510.226}{zpl-Regular-lf-t1}{10.9090}{11.5676}{an}
\wordat{299.175}{510.226}{zpl-Regular-lf-t1}{10.9090}{23.6269}{error}
\glyphat{325.104}{510.226}{NewPXMI}{10.9091}{36} 
\glyphat{334.246}{510.226}{pxsys}{10.9091}{185} 
\glyphat{338.457}{510.226}{NewPXMI}{10.9091}{34} 
\glyphat{349.409}{510.226}{pxsys}{10.9091}{157} 
\glyphat{354.908}{510.226}{NewPXMI}{10.9091}{29} 
\glyphat{364.071}{510.226}{pxsys}{10.9091}{186} 
\wordat{369.930}{510.226}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{381.348}{510.226}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{398.421}{510.226}{zpl-Regular-lf-t1}{10.9090}{54.2991}{proportion.}
\wordat{456.452}{510.226}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{476.422}{510.226}{zpl-Regular-lf-t1}{10.9090}{39.4816}{estimate}
\glyphat{79.370}{496.135}{NewPXMI_gnu}{10.9091}{27} 
\glyphat{86.614}{496.135}{pxsys}{10.9091}{185} 
\glyphat{90.934}{496.135}{NewPXMI}{10.9091}{72} 
\glyphat{96.934}{496.135}{pxsys}{10.9091}{186} 
\glyphat{103.741}{496.135}{pxsys}{10.9091}{28} 
\glyphat{118.185}{496.135}{NewPXMI}{10.9091}{72} 
\glyphat{124.185}{496.135}{pxsys}{10.9091}{157} 
\wordat{129.465}{496.135}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{147.017}{496.135}{NewPXMI}{10.9091}{72} 
\wordat{155.745}{496.135}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\glyphat{216.627}{486.590}{txexs}{11.4873}{213} 
\glyphat{217.228}{462.089}{NewPXMI}{7.9701}{63} 
\glyphat{221.779}{462.089}{NewPXMI_gnu}{7.9701}{55} 
\glyphat{227.525}{462.089}{NewPXMI}{7.9701}{73} 
\glyphat{233.969}{474.830}{NewPXMI}{10.9091}{63} 
\glyphat{239.969}{479.336}{pxsys}{7.9701}{0} 
\glyphat{245.700}{479.336}{NewPXMI}{7.9701}{58} 
\glyphat{253.205}{474.830}{pxsys}{10.9091}{28} 
\glyphat{264.305}{473.113}{NewPXMI}{7.9701}{58} 
\glyphat{271.811}{486.590}{txexs}{11.4873}{213} 
\glyphat{273.483}{461.479}{NewPXMI}{7.9701}{57} 
\glyphat{276.097}{461.479}{pxsys}{7.9701}{21} 
\wordat{281.907}{461.479}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{290.524}{482.336}{pxsys}{10.9091}{185} 
\wordat{294.299}{482.336}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{300.311}{486.296}{NewPXMI}{7.9701}{57} 
\glyphat{303.750}{482.336}{NewPXMI}{10.9091}{73} 
\glyphat{309.139}{482.336}{pxsys}{10.9091}{186} 
\wordat{312.914}{486.296}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{316.899}{486.296}{pxsys}{7.9701}{0} 
\glyphat{322.630}{486.296}{NewPXMI}{7.9701}{58} 
\wordat{290.021}{466.438}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{305.217}{466.438}{pxsys}{10.9091}{185} 
\wordat{308.992}{466.438}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{315.004}{469.939}{NewPXMI}{7.9701}{57} 
\glyphat{318.444}{466.438}{NewPXMI}{10.9091}{73} 
\glyphat{323.833}{466.438}{pxsys}{10.9091}{186} 
\glyphat{331.833}{474.830}{pxsys}{10.9091}{28} 
\glyphat{342.934}{473.113}{NewPXMI}{7.9701}{58} 
\glyphat{353.374}{482.216}{NewPXMI}{10.9091}{73} 
\wordat{358.763}{486.176}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{362.748}{486.176}{pxsys}{7.9701}{0} 
\glyphat{368.479}{486.176}{NewPXMI}{7.9701}{58} 
\wordat{351.635}{467.347}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{368.980}{467.347}{NewPXMI}{10.9091}{73} 
\glyphat{375.735}{474.830}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{441.769}{zpl-Regular-lf-t1}{10.9090}{21.0656}{This}
\wordat{102.822}{441.769}{zpl-Regular-lf-t1}{10.9090}{36.6056}{bounds}
\wordat{142.163}{441.769}{zpl-Regular-lf-t1}{10.9090}{15.4518}{the}
\wordat{160.350}{441.769}{zpl-Regular-lf-t1}{10.9090}{24.3743}{error}
\wordat{187.448}{441.769}{zpl-Regular-lf-t1}{10.9090}{9.6284}{in}
\wordat{199.801}{441.769}{zpl-Regular-lf-t1}{10.9090}{54.9139}{completing}
\wordat{257.450}{441.769}{zpl-Regular-lf-t1}{10.9090}{15.4628}{the}
\wordat{275.637}{441.769}{zpl-Regular-lf-t1}{10.9090}{38.8886}{product}
\wordat{317.250}{441.769}{zpl-Regular-lf-t1}{10.9090}{13.2790}{up}
\wordat{333.253}{441.769}{zpl-Regular-lf-t1}{10.9090}{9.5071}{to}
\wordat{345.495}{441.769}{zpl-Regular-lf-t1}{10.9090}{5.5146}{a}
}
\layer{
\wordat{353.734}{441.769}{zpl-Regular-lf-t1}{10.9090}{27.8375}{factor}
\glyphat{384.519}{441.769}{NewPXMI}{10.9091}{65} 
\wordat{389.418}{441.769}{zpl-Regular-lf-t1}{10.9090}{2.7573}{.}
\wordat{396.113}{441.769}{zpl-Regular-lf-t1}{10.9090}{18.4627}{The}
\wordat{417.300}{441.769}{zpl-Regular-lf-t1}{10.9090}{33.8924}{primes}
\glyphat{454.250}{441.769}{NewPXMI}{10.9091}{73} 
\glyphat{462.901}{441.769}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{473.799}{441.769}{NewPXMI}{10.9091}{63} 
\glyphat{482.821}{441.769}{pxsys}{10.9091}{20} 
\glyphat{494.025}{441.769}{NewPXMI}{10.9091}{29} 
\wordat{503.189}{445.729}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{507.174}{445.729}{pxsys}{7.9701}{157} 
\glyphat{511.430}{445.729}{NewPXMI}{7.9701}{58} 
\wordat{79.370}{427.678}{zpl-Regular-lf-t1}{10.9090}{35.0769}{remove}
\wordat{116.917}{427.678}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{128.217}{427.678}{zpl-Regular-lf-t1}{10.9090}{23.1351}{most}
\glyphat{154.042}{427.678}{NewPXMI}{10.9091}{65} 
\glyphat{160.758}{435.724}{txexs}{11.4873}{205} 
\glyphat{170.281}{424.812}{NewPXMI}{7.9701}{73} 
\glyphat{174.386}{424.812}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{180.132}{424.812}{NewPXMI}{7.9701}{63} 
\glyphat{184.516}{424.812}{pxsys}{7.9701}{20} 
\glyphat{190.485}{424.812}{NewPXMI}{7.9701}{29} 
\wordat{197.180}{427.115}{zpl-Regular-lf-t1}{6.0800}{3.0386}{1}
\glyphat{200.219}{427.115}{pxsys}{6.0772}{157} 
\glyphat{203.464}{427.115}{NewPXMI}{6.0772}{58} 
\glyphat{207.493}{427.678}{pxsys}{10.9091}{185} 
\glyphat{211.486}{427.678}{NewPXMI}{10.9091}{29} 
\glyphat{220.649}{427.678}{pxsys}{10.9091}{157} 
\glyphat{226.257}{427.678}{NewPXMI}{10.9091}{63} 
\glyphat{232.655}{431.638}{NewPXMI}{7.9701}{58} 
\glyphat{238.988}{427.678}{pxsys}{10.9091}{184} 
\wordat{248.141}{427.678}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{253.595}{427.678}{pxsys}{10.9091}{186} 
\wordat{259.846}{427.678}{zpl-Regular-lf-t1}{10.9090}{36.0498}{indices.}
\wordat{299.745}{427.678}{zpl-Regular-lf-t1}{10.9090}{42.3467}{Dividing}
\wordat{344.572}{427.678}{zpl-Regular-lf-t1}{10.9090}{11.5248}{by}
\glyphat{358.788}{427.678}{NewPXMI}{10.9091}{29} 
\wordat{370.424}{427.678}{zpl-Regular-lf-t1}{10.9090}{24.3112}{gives}
\glyphat{397.428}{427.678}{NewPXMI}{10.9091}{36} 
\glyphat{406.641}{425.961}{NewPXMI}{7.9701}{58} 
\glyphat{410.857}{425.961}{NewPXMI}{7.9701}{150} 
\glyphat{413.169}{425.961}{NewPXMI}{7.9701}{65} 
\glyphat{417.245}{427.678}{pxsys}{10.9091}{185} 
\glyphat{421.347}{427.678}{NewPXMI}{10.9091}{73} 
\wordat{426.736}{431.638}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{430.721}{431.638}{pxsys}{7.9701}{0} 
\glyphat{436.452}{431.638}{NewPXMI}{7.9701}{58} 
\glyphat{440.927}{427.678}{pxsys}{10.9091}{157} 
\wordat{446.207}{427.678}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{463.552}{427.678}{NewPXMI}{10.9091}{73} 
\glyphat{470.796}{427.678}{pxsys}{10.9091}{184} 
\glyphat{480.167}{427.678}{NewPXMI}{10.9091}{29} 
\wordat{489.334}{431.638}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{493.319}{431.638}{pxsys}{7.9701}{157} 
\glyphat{497.575}{431.638}{NewPXMI}{7.9701}{58} 
\glyphat{501.552}{431.638}{pxsys}{7.9701}{0} 
\wordat{506.884}{431.638}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{511.367}{427.678}{pxsys}{10.9091}{186} 
\wordat{515.142}{427.678}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{79.370}{411.571}{zpl-Regular-lf-t1}{10.9090}{16.3472}{For}
\glyphat{98.777}{411.571}{NewPXMI}{10.9091}{63} 
\glyphat{108.039}{411.571}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{118.828}{411.571}{NewPXMI}{10.9091}{29} 
\wordat{127.988}{415.531}{zpl-Regular-lf-t1}{7.9700}{3.9851}{1}
\glyphat{131.973}{415.531}{pxsys}{7.9701}{157} 
\glyphat{136.229}{415.531}{NewPXMI}{7.9701}{58} 
\wordat{143.432}{411.571}{zpl-Regular-lf-t1}{10.9090}{16.7248}{use}
\wordat{162.885}{411.571}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{166.518}{411.571}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.3}
\wordat{185.609}{411.571}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{191.969}{411.571}{zpl-Regular-lf-t1}{10.9090}{12.5270}{on}
\wordat{207.228}{411.571}{zpl-Regular-lf-t1}{10.9090}{22.2665}{each}
\wordat{232.215}{411.571}{zpl-Regular-lf-t1}{10.9090}{58.3481}{progression}
\wordat{293.295}{411.571}{zpl-Regular-lf-t1}{10.9090}{18.8015}{and}
\wordat{314.818}{411.571}{zpl-Regular-lf-t1}{10.9090}{31.6284}{divide}
\wordat{349.178}{411.571}{zpl-Regular-lf-t1}{10.9090}{11.9828}{by}
\glyphat{363.893}{411.571}{pxsys}{10.9091}{185} 
\wordat{367.668}{411.571}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{384.904}{411.571}{NewPXMI}{10.9091}{29} 
\glyphat{394.068}{411.571}{pxsys}{10.9091}{186} 
\glyphat{397.842}{411.571}{pxsys}{10.9091}{157} 
\glyphat{403.668}{411.571}{NewPXMI}{10.9091}{58} 
\wordat{411.835}{411.571}{zpl-Regular-lf-t1}{10.9090}{9.5729}{to}
\wordat{424.140}{411.571}{zpl-Regular-lf-t1}{10.9090}{32.1503}{bound}
\wordat{459.011}{411.571}{zpl-Regular-lf-t1}{10.9090}{15.5699}{the}
\wordat{477.313}{411.571}{zpl-Regular-lf-t1}{10.9090}{38.8136}{number}
\wordat{79.370}{397.480}{zpl-Regular-lf-t1}{10.9090}{9.4836}{of}
\wordat{91.583}{397.480}{zpl-Regular-lf-t1}{10.9090}{43.2535}{excluded}
\wordat{137.566}{397.480}{zpl-Regular-lf-t1}{10.9090}{33.6836}{indices}
\wordat{173.969}{397.480}{zpl-Regular-lf-t1}{10.9090}{11.6414}{by}
\glyphat{188.557}{397.480}{NewPXMI}{10.9091}{36} 
\glyphat{197.770}{395.763}{NewPXMI}{7.9701}{58} 
\glyphat{201.986}{395.763}{NewPXMI}{7.9701}{150} 
\glyphat{204.298}{395.763}{NewPXMI}{7.9701}{65} 
\glyphat{208.375}{397.480}{pxsys}{10.9091}{185} 
\glyphat{212.149}{407.081}{pxsys}{10.9091}{112} 
\glyphat{220.440}{397.480}{NewPXMI}{10.9091}{29} 
\wordat{231.425}{397.480}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{246.622}{397.480}{pxsys}{10.9091}{185} 
}
\layer{
\wordat{250.396}{397.480}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{256.069}{397.480}{NewPXMI}{10.9091}{45} 
\glyphat{264.731}{397.480}{pxsys}{10.9091}{186} 
\glyphat{268.505}{397.480}{pxsys}{10.9091}{157} 
\wordat{273.785}{397.480}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{291.011}{397.480}{NewPXMI}{10.9091}{29} 
\glyphat{300.175}{397.480}{pxsys}{10.9091}{186} 
\wordat{303.953}{397.480}{zpl-Regular-lf-t1}{10.9090}{2.6973}{.}
\wordat{310.588}{397.480}{zpl-Regular-lf-t1}{10.9090}{60.4405}{Throughout,}
\wordat{373.761}{397.480}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{377.394}{397.480}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.1}
\wordat{396.485}{397.480}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{402.846}{397.480}{zpl-Regular-lf-t1}{10.9090}{41.2359}{excludes}
\wordat{446.812}{397.480}{zpl-Regular-lf-t1}{10.9090}{17.2842}{any}
\wordat{466.825}{397.480}{zpl-Regular-lf-t1}{10.9090}{49.0796}{additional}
\wordat{79.370}{383.389}{zpl-Regular-lf-t1}{10.9090}{28.2327}{losses}
\wordat{110.330}{383.389}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{122.068}{383.389}{zpl-Regular-lf-t1}{10.9090}{33.5237}{primes}
\wordat{158.319}{383.389}{zpl-Regular-lf-t1}{10.9090}{41.4328}{dividing}
\wordat{202.479}{383.389}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{220.501}{383.389}{zpl-Regular-lf-t1}{10.9090}{48.4691}{respective}
\wordat{271.697}{383.389}{zpl-Regular-lf-t1}{10.9090}{27.1527}{steps.}
\wordat{302.788}{383.389}{zpl-Regular-lf-t1}{10.9090}{20.8364}{This}
\wordat{326.352}{383.389}{zpl-Regular-lf-t1}{10.9090}{32.1273}{proves}
\wordat{361.207}{383.389}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{364.839}{383.389}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.5}
\wordat{383.930}{383.389}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\wordat{92.387}{369.298}{zpl-Regular-lf-t1}{10.9090}{7.2214}{If}
\wordat{102.335}{369.298}{zpl-Regular-lf-t1}{10.9090}{24.5312}{there}
\wordat{129.583}{369.298}{zpl-Regular-lf-t1}{10.9090}{7.7064}{is}
\wordat{140.016}{369.298}{zpl-Regular-lf-t1}{10.9090}{12.1578}{no}
\wordat{154.890}{369.298}{zpl-Regular-lf-t1}{10.9090}{22.3324}{local}
\wordat{179.949}{369.298}{zpl-Regular-lf-t1}{10.9090}{56.9196}{obstruction,}
\wordat{239.585}{369.298}{zpl-Regular-lf-t1}{10.9090}{15.1218}{the}
\wordat{257.423}{369.298}{zpl-Regular-lf-t1}{10.9090}{31.7741}{factors}
\wordat{291.913}{369.298}{zpl-Regular-lf-t1}{10.9090}{22.0845}{with}
\glyphat{317.043}{369.298}{NewPXMI}{10.9091}{63} 
\glyphat{323.441}{373.258}{NewPXMI}{7.9701}{58} 
\glyphat{330.947}{369.298}{pxsys}{10.9091}{20} 
\wordat{341.932}{369.298}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{347.605}{369.298}{NewPXMI}{10.9091}{65} 
\wordat{355.222}{369.298}{zpl-Regular-lf-t1}{10.9090}{14.8092}{are}
\wordat{372.758}{369.298}{zpl-Regular-lf-t1}{10.9090}{8.9028}{at}
\wordat{384.377}{369.298}{zpl-Regular-lf-t1}{10.9090}{21.6103}{least}
\glyphat{409.036}{369.298}{NewPXMI}{10.9091}{63} 
\glyphat{415.036}{373.258}{pxsys}{7.9701}{0} 
\glyphat{420.767}{373.258}{NewPXMI}{7.9701}{58} 
\wordat{427.964}{369.298}{zpl-Regular-lf-t1}{10.9090}{18.2475}{and}
\wordat{448.938}{369.298}{zpl-Regular-lf-t1}{10.9090}{15.1111}{the}
\wordat{466.766}{369.298}{zpl-Regular-lf-t1}{10.9090}{49.1378}{remaining}
\wordat{79.043}{355.206}{zpl-Regular-lf-t1}{10.9090}{38.5424}{product}
\wordat{120.318}{355.206}{zpl-Regular-lf-t1}{10.9090}{7.8156}{is}
\wordat{130.866}{355.206}{zpl-Regular-lf-t1}{10.9090}{9.0289}{at}
\wordat{142.617}{355.206}{zpl-Regular-lf-t1}{10.9090}{21.9165}{least}
\glyphat{167.268}{363.252}{txexs}{11.4873}{206} 
\glyphat{178.362}{352.556}{NewPXMI}{7.9701}{63} 
\glyphat{183.049}{354.859}{NewPXMI}{6.0772}{58} 
\glyphat{186.747}{352.556}{NewPXMI_gnu}{7.9701}{55} 
\wordat{192.254}{352.556}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{196.399}{352.556}{NewPXMI}{7.9701}{65} 
\glyphat{200.476}{355.206}{pxsys}{10.9091}{185} 
\wordat{204.251}{355.206}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{212.127}{355.206}{pxsys}{10.9091}{0} 
\glyphat{222.076}{355.206}{NewPXMI}{10.9091}{65} 
\glyphat{227.301}{355.206}{NewPXMI}{10.9091}{63} 
\glyphat{233.299}{359.166}{pxsys}{7.9701}{0} 
\glyphat{239.029}{359.166}{NewPXMI}{7.9701}{58} 
\glyphat{243.504}{355.206}{pxsys}{10.9091}{186} 
\glyphat{250.540}{355.206}{NewPXMI_gnu}{10.9091}{55} 
\wordat{261.111}{355.206}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{266.570}{355.206}{zpl-Regular-lf-t1}{10.9090}{2.7327}{.}
\wordat{273.249}{355.206}{zpl-Regular-lf-t1}{10.9090}{33.0332}{Finally}
\glyphat{309.234}{355.206}{NewPXMI}{10.9091}{29} 
\glyphat{321.430}{355.206}{pxsys}{10.9091}{21} 
\glyphat{332.634}{355.206}{NewPXMI}{10.9091}{32} 
\glyphat{340.412}{355.206}{pxsys}{10.9091}{185} 
\glyphat{344.405}{355.206}{NewPXMI}{10.9091}{45} 
\glyphat{353.067}{355.206}{pxsys}{10.9091}{186} 
\wordat{356.845}{359.166}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{364.058}{355.206}{zpl-Regular-lf-t1}{10.9090}{35.4162}{implies}
\wordat{402.205}{355.206}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{419.441}{355.206}{NewPXMI}{10.9091}{29} 
\glyphat{431.638}{355.206}{pxsys}{10.9091}{29} 
\wordat{445.536}{355.206}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{462.554}{355.206}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{477.751}{355.206}{pxsys}{10.9091}{185} 
\wordat{481.525}{355.206}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{487.198}{355.206}{NewPXMI}{10.9091}{45} 
\glyphat{495.860}{355.206}{pxsys}{10.9091}{186} 
\wordat{502.361}{355.206}{zpl-Regular-lf-t1}{10.9090}{13.7620}{for}
\wordat{79.370}{338.446}{zpl-Regular-lf-t1}{10.9090}{23.9018}{large}
\glyphat{106.217}{338.446}{NewPXMI}{10.9091}{45} 
\wordat{114.879}{338.446}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{120.334}{338.446}{zpl-Regular-lf-t1}{10.9090}{10.5818}{so}
\wordat{133.643}{338.446}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{151.665}{338.446}{zpl-Regular-lf-t1}{10.9090}{33.6655}{second}
\wordat{188.057}{338.446}{zpl-Regular-lf-t1}{10.9090}{22.8327}{term}
\wordat{213.617}{338.446}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\glyphat{224.145}{338.446}{pxsys}{10.9091}{28} 
\glyphat{238.261}{338.446}{NewPXMI}{10.9091}{32} 
}
\layer{
\glyphat{246.039}{338.446}{pxsys}{10.9091}{185} 
\glyphat{250.032}{338.446}{NewPXMI}{10.9091}{45} 
\glyphat{258.694}{338.446}{pxsys}{10.9091}{186} 
\glyphat{262.468}{338.446}{pxsys}{10.9091}{157} 
\glyphat{267.745}{348.047}{pxsys}{10.9091}{112} 
\glyphat{276.036}{338.446}{NewPXMI}{10.9091}{29} 
\wordat{285.200}{338.446}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(508.598,338.446){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{308.571}{zpl-Bold-lf-t1}{10.9090}{46.7193}{Corollary}
\wordat{128.366}{308.571}{zpl-Bold-lf-t1}{10.9090}{21.3818}{14.3.}
\wordat{154.655}{308.571}{zpl-Italic-lf-t1}{10.9090}{6.5322}{If}
\wordat{163.465}{308.571}{zpl-Italic-lf-t1}{10.9090}{10.6909}{all}
\glyphat{176.647}{308.571}{NewPXMI}{10.9091}{29} 
\wordat{188.087}{308.571}{zpl-Italic-lf-t1}{10.9090}{24.1401}{terms}
\wordat{214.504}{308.571}{zpl-Italic-lf-t1}{10.9090}{7.7188}{of}
\wordat{224.490}{308.571}{zpl-Italic-lf-t1}{10.9090}{4.7468}{a}
\wordat{231.514}{308.571}{zpl-Italic-lf-t1}{10.9090}{49.4027}{progression}
\wordat{283.193}{308.571}{zpl-Italic-lf-t1}{10.9090}{42.1757}{satisfying}
\wordat{327.650}{308.571}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{331.283}{308.571}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.1}
\wordat{350.374}{308.571}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{356.282}{308.571}{zpl-Italic-lf-t1}{10.9090}{12.7970}{are}
\wordat{371.345}{308.571}{zpl-Italic-lf-t1}{10.9090}{35.8466}{divisible}
\wordat{409.469}{308.571}{zpl-Italic-lf-t1}{10.9090}{10.2953}{by}
\wordat{422.042}{308.571}{zpl-Italic-lf-t1}{10.9090}{43.3624}{nontrivial}
\glyphat{468.229}{308.571}{NewPXMI}{10.9091}{58} 
\wordat{473.673}{308.571}{zpl-Italic-lf-t1}{10.9090}{8.6276}{th}
\wordat{484.578}{308.571}{zpl-Italic-lf-t1}{10.9090}{32.6928}{powers,}
\wordat{79.370}{294.480}{zpl-Italic-lf-t1}{10.9090}{19.1236}{then}
\glyphat{266.349}{280.389}{NewPXMI}{10.9091}{29} 
\glyphat{278.545}{280.389}{pxsys}{10.9091}{28} 
\glyphat{289.643}{278.672}{NewPXMI}{7.9701}{58} 
\glyphat{297.367}{280.389}{NewPXMI}{10.9091}{32} 
\glyphat{305.145}{280.389}{pxsys}{10.9091}{185} 
\glyphat{309.138}{280.389}{NewPXMI}{10.9091}{45} 
\glyphat{317.800}{280.389}{pxsys}{10.9091}{186} 
\wordat{321.574}{284.895}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{326.232}{280.389}{NewPXMI}{10.9091}{149} 
\wordat{490.643}{280.389}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(14.6)}
\wordat{79.065}{260.975}{zpl-Italic-lf-t1}{10.9090}{14.8255}{For}
\glyphat{96.618}{260.975}{pxsys}{10.9091}{185} 
\glyphat{100.829}{260.975}{NewPXMI}{10.9091}{48} 
\glyphat{106.545}{260.975}{NewPXMI}{10.9091}{150} 
\glyphat{111.749}{260.975}{NewPXMI}{10.9091}{64} 
\glyphat{117.345}{260.975}{pxsys}{10.9091}{186} 
\glyphat{124.141}{260.975}{pxmiaX}{10.9091}{61} 
\wordat{134.472}{260.975}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{139.927}{260.975}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{145.381}{260.975}{zpl-Italic-lf-t1}{10.9090}{13.0582}{the}
\wordat{161.167}{260.975}{zpl-Italic-lf-t1}{10.9090}{19.7782}{least}
\wordat{183.672}{260.975}{zpl-Italic-lf-t1}{10.9090}{33.7746}{positive}
\glyphat{220.720}{260.975}{NewPXMI}{10.9091}{58} 
\wordat{226.163}{260.975}{zpl-Italic-lf-t1}{10.9090}{19.1237}{-free}
\wordat{248.014}{260.975}{zpl-Italic-lf-t1}{10.9090}{30.4255}{integer}
\glyphat{281.385}{260.975}{NewPXMI}{10.9091}{33} 
\glyphat{287.959}{259.258}{NewPXMI}{7.9701}{58} 
\glyphat{292.435}{260.975}{pxsys}{10.9091}{185} 
\glyphat{296.646}{260.975}{NewPXMI}{10.9091}{64} 
\glyphat{302.570}{260.975}{NewPXMI}{10.9091}{150} 
\glyphat{307.773}{260.975}{NewPXMI}{10.9091}{48} 
\glyphat{313.162}{260.975}{pxsys}{10.9091}{186} 
\wordat{319.664}{260.975}{zpl-Italic-lf-t1}{10.9090}{9.0982}{in}
\wordat{331.490}{260.975}{zpl-Italic-lf-t1}{10.9090}{13.0582}{the}
\wordat{347.275}{260.975}{zpl-Italic-lf-t1}{10.9090}{20.8036}{class}
\glyphat{371.242}{260.975}{NewPXMI}{10.9091}{48} 
\wordat{379.653}{260.975}{zpl-Regular-lf-t1}{10.9090}{22.2545}{mod}
\glyphat{405.377}{260.975}{NewPXMI}{10.9091}{64} 
\wordat{413.700}{260.975}{zpl-Italic-lf-t1}{10.9090}{34.2437}{satisfies}
\glyphat{251.565}{238.231}{NewPXMI}{10.9091}{33} 
\glyphat{258.138}{236.514}{NewPXMI}{7.9701}{58} 
\glyphat{262.613}{238.231}{pxsys}{10.9091}{185} 
\glyphat{266.824}{238.231}{NewPXMI}{10.9091}{64} 
\glyphat{272.748}{238.231}{NewPXMI}{10.9091}{150} 
\glyphat{277.951}{238.231}{NewPXMI}{10.9091}{48} 
\glyphat{283.340}{238.231}{pxsys}{10.9091}{186} 
\glyphat{290.137}{238.231}{pxsys}{10.9091}{28} 
\glyphat{301.242}{236.514}{NewPXMI}{7.9701}{58} 
\glyphat{309.184}{238.231}{NewPXMI}{10.9091}{64} 
\glyphat{314.999}{238.231}{NewPXMI}{10.9091}{32} 
\glyphat{322.777}{238.231}{pxsys}{10.9091}{185} 
\glyphat{326.988}{238.231}{NewPXMI}{10.9091}{64} 
\glyphat{332.584}{238.231}{pxsys}{10.9091}{186} 
\wordat{336.358}{242.736}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{341.016}{238.231}{NewPXMI}{10.9091}{149} 
\wordat{490.645}{238.231}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(14.7)}
\wordat{79.370}{215.487}{zpl-Italic-lf-t1}{10.9090}{9.8922}{In}
\wordat{92.778}{215.487}{zpl-Italic-lf-t1}{10.9090}{44.7094}{particular}
\wordat{136.242}{215.487}{zpl-Italic-lf-t1}{10.9090}{2.7818}{,}
\wordat{142.740}{215.487}{zpl-Italic-lf-t1}{10.9090}{4.9405}{a}
\wordat{151.208}{215.487}{zpl-Italic-lf-t1}{10.9090}{16.7020}{run}
\wordat{171.426}{215.487}{zpl-Italic-lf-t1}{10.9090}{8.0339}{of}
\wordat{182.987}{215.487}{zpl-Italic-lf-t1}{10.9090}{51.5527}{consecutive}
\wordat{238.056}{215.487}{zpl-Italic-lf-t1}{10.9090}{35.2624}{integers}
\wordat{276.846}{215.487}{zpl-Italic-lf-t1}{10.9090}{9.2802}{in}
\glyphat{289.646}{215.487}{pxsys}{10.9091}{187} 
\wordat{293.464}{215.487}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{299.246}{215.487}{NewPXMI}{10.9091}{150} 
\glyphat{304.231}{215.487}{NewPXMI}{10.9091}{45} 
\glyphat{312.893}{215.487}{pxsys}{10.9091}{188} 
\wordat{320.229}{215.487}{zpl-Italic-lf-t1}{10.9090}{48.2590}{containing}
}
\layer{
\wordat{372.015}{215.487}{zpl-Italic-lf-t1}{10.9090}{11.1273}{no}
\wordat{386.659}{215.487}{zpl-Italic-lf-t1}{10.9090}{44.6427}{squarefree}
\wordat{434.818}{215.487}{zpl-Italic-lf-t1}{10.9090}{31.0451}{integer}
\wordat{469.379}{215.487}{zpl-Italic-lf-t1}{10.9090}{14.8327}{has}
\wordat{487.739}{215.487}{zpl-Italic-lf-t1}{10.9090}{28.1632}{length}
\glyphat{79.588}{201.396}{NewPXMI}{10.9091}{36} 
\glyphat{88.730}{201.396}{pxsys}{10.9091}{185} 
\glyphat{92.723}{201.396}{NewPXMI}{10.9091}{32} 
\glyphat{100.501}{201.396}{pxsys}{10.9091}{185} 
\glyphat{104.493}{201.396}{NewPXMI}{10.9091}{45} 
\glyphat{113.155}{201.396}{pxsys}{10.9091}{186} 
\wordat{116.930}{205.356}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{121.413}{201.396}{pxsys}{10.9091}{186} 
\wordat{125.188}{201.396}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{173.129}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.963}{173.129}{zpl-Regular-lf-t1}{10.9090}{23.7649}{Here}
\wordat{137.458}{173.129}{zpl-Regular-lf-t1}{10.9090}{7.7766}{is}
\wordat{147.964}{173.129}{zpl-Regular-lf-t1}{10.9090}{5.4382}{a}
\wordat{156.122}{173.129}{zpl-Regular-lf-t1}{10.9090}{27.6913}{direct}
\wordat{186.543}{173.129}{zpl-Regular-lf-t1}{10.9090}{26.3317}{proof}
\wordat{215.605}{173.129}{zpl-Regular-lf-t1}{10.9090}{42.0589}{avoiding}
\wordat{260.383}{173.129}{zpl-Regular-lf-t1}{10.9090}{15.2595}{the}
\wordat{278.361}{173.129}{zpl-Regular-lf-t1}{10.9090}{35.5549}{density}
\wordat{316.646}{173.129}{zpl-Regular-lf-t1}{10.9090}{41.0692}{product.}
\wordat{361.652}{173.129}{zpl-Regular-lf-t1}{10.9090}{18.2070}{The}
\wordat{382.590}{173.129}{zpl-Regular-lf-t1}{10.9090}{38.0129}{number}
\wordat{423.332}{173.129}{zpl-Regular-lf-t1}{10.9090}{9.5603}{of}
\wordat{435.623}{173.129}{zpl-Regular-lf-t1}{10.9090}{33.9561}{indices}
\wordat{472.298}{173.129}{zpl-Regular-lf-t1}{10.9090}{43.6034}{excluded}
\wordat{79.370}{159.038}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\glyphat{94.195}{159.038}{NewPXMI}{10.9091}{63} 
\glyphat{103.228}{159.038}{pxsys}{10.9091}{20} 
\glyphat{114.432}{159.038}{NewPXMI}{10.9091}{29} 
\wordat{123.590}{162.998}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{127.575}{162.998}{pxsys}{7.9701}{157} 
\glyphat{131.831}{162.998}{NewPXMI}{7.9701}{58} 
\wordat{139.034}{159.038}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{149.561}{159.038}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{161.299}{159.038}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\glyphat{226.787}{135.944}{NewPXMI}{10.9091}{29} 
\glyphat{241.788}{150.006}{pxsys}{7.9701}{49} 
\glyphat{237.768}{147.704}{txexs}{11.4873}{213} 
\glyphat{238.373}{122.709}{NewPXMI}{7.9701}{61} 
\glyphat{243.203}{122.709}{pxmiaX}{7.9701}{61} 
\wordat{248.535}{122.709}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{255.001}{135.944}{NewPXMI}{10.9091}{61} 
\glyphat{261.612}{140.450}{pxsys}{7.9701}{0} 
\glyphat{267.342}{140.450}{NewPXMI}{7.9701}{58} 
\glyphat{274.242}{135.944}{pxsys}{10.9091}{184} 
\glyphat{284.180}{135.944}{NewPXMI}{10.9091}{29} 
\wordat{293.346}{140.450}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{297.331}{140.450}{pxsys}{7.9701}{157} 
\glyphat{301.587}{140.450}{NewPXMI}{7.9701}{58} 
\glyphat{309.093}{135.944}{pxsys}{10.9091}{20} 
\wordat{321.271}{140.243}{zpl-Regular-lf-t1}{7.9700}{3.9850}{3}
\wordat{321.271}{132.181}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{326.670}{135.944}{NewPXMI}{10.9091}{29} 
\glyphat{338.255}{135.944}{pxsys}{10.9091}{184} 
\glyphat{347.980}{146.098}{pxsys}{10.9091}{112} 
\glyphat{356.271}{135.944}{NewPXMI}{10.9091}{29} 
\glyphat{365.762}{135.944}{NewPXMI}{10.9091}{150} 
\wordat{79.370}{104.348}{zpl-Regular-lf-t1}{10.9090}{24.7026}{since}
\glyphat{107.359}{112.394}{txexs}{11.4873}{205} 
\glyphat{116.643}{109.317}{pxsys}{7.9701}{49} 
\glyphat{116.802}{101.263}{NewPXMI}{7.9701}{61} 
\glyphat{121.632}{101.263}{pxmiaX}{7.9701}{61} 
\wordat{126.964}{101.263}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{133.484}{104.348}{NewPXMI}{10.9091}{61} 
\glyphat{140.094}{108.308}{pxsys}{7.9701}{0} 
\wordat{145.426}{108.308}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{153.717}{104.348}{pxsys}{10.9091}{20} 
\wordat{165.477}{104.348}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{170.932}{104.348}{pxsys}{10.9091}{157} 
\wordat{176.212}{104.348}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\glyphat{184.404}{104.348}{pxsys}{10.9091}{184} 
\glyphat{194.434}{114.431}{txexs}{11.4873}{175} 
\glyphat{202.790}{111.355}{pxsys}{7.9701}{49} 
\wordat{199.005}{99.780}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{212.373}{104.348}{NewPXMI}{10.9091}{67} 
\glyphat{216.660}{108.308}{pxsys}{7.9701}{0} 
\wordat{221.992}{108.308}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{226.802}{104.348}{NewPXMI}{10.9091}{51} 
\glyphat{232.366}{104.348}{NewPXMI}{10.9091}{67} 
\glyphat{240.460}{104.348}{pxmiaX}{10.9091}{61} 
\wordat{251.566}{104.348}{zpl-Regular-lf-t1}{10.9090}{5.4545}{3}
\glyphat{257.020}{104.348}{pxsys}{10.9091}{157} 
\wordat{262.300}{104.348}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\wordat{267.755}{104.348}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{276.156}{104.348}{zpl-Regular-lf-t1}{10.9090}{7.4553}{If}
\glyphat{287.113}{104.348}{NewPXMI}{10.9091}{29} 
\glyphat{300.084}{104.348}{pxsys}{10.9091}{21} 
\wordat{311.844}{104.348}{zpl-Regular-lf-t1}{10.9090}{10.9091}{64}
\wordat{322.752}{104.348}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{328.961}{104.348}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{341.435}{104.348}{zpl-Regular-lf-t1}{10.9090}{22.3213}{least}
\glyphat{367.257}{104.348}{NewPXMI}{10.9091}{29} 
\glyphat{376.421}{104.348}{pxsys}{10.9091}{157} 
\wordat{381.701}{104.348}{zpl-Regular-lf-t1}{10.9090}{5.4546}{8}
\wordat{390.441}{104.348}{zpl-Regular-lf-t1}{10.9090}{34.7393}{indices}
\wordat{428.463}{104.348}{zpl-Regular-lf-t1}{10.9090}{24.7248}{must}
}
\layer{
\wordat{456.470}{104.348}{zpl-Regular-lf-t1}{10.9090}{44.6649}{therefore}
\wordat{504.418}{104.348}{zpl-Regular-lf-t1}{10.9090}{11.4834}{be}
\wordat{79.370}{87.874}{zpl-Regular-lf-t1}{10.9090}{38.3694}{covered}
\wordat{120.471}{87.874}{zpl-Regular-lf-t1}{10.9090}{11.9828}{by}
\wordat{135.175}{87.874}{zpl-Regular-lf-t1}{10.9090}{28.7298}{larger}
\wordat{166.626}{87.874}{zpl-Regular-lf-t1}{10.9090}{36.9034}{primes.}
\wordat{207.472}{87.874}{zpl-Regular-lf-t1}{10.9090}{12.9601}{By}
\wordat{223.155}{87.874}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{226.788}{87.874}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.3}
\wordat{245.879}{87.874}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{249.511}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7764}{,}
\glyphat{255.013}{97.475}{pxsys}{10.9091}{112} 
\glyphat{263.304}{87.874}{NewPXMI}{10.9091}{29} 
\wordat{274.289}{87.874}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{291.515}{87.874}{NewPXMI}{10.9091}{29} 
\glyphat{303.711}{87.874}{pxsys}{10.9091}{28} 
\glyphat{314.812}{86.157}{NewPXMI}{7.9701}{58} 
\wordat{322.318}{87.874}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{337.514}{87.874}{pxsys}{10.9091}{185} 
\wordat{341.289}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{346.962}{87.874}{NewPXMI}{10.9091}{45} 
\glyphat{355.623}{87.874}{pxsys}{10.9091}{186} 
\wordat{359.398}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7764}{.}
\wordat{366.117}{87.874}{zpl-Regular-lf-t1}{10.9090}{16.3472}{For}
\glyphat{385.407}{87.874}{NewPXMI}{10.9091}{29} 
\glyphat{397.603}{87.874}{pxsys}{10.9091}{20} 
\wordat{408.589}{87.874}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{423.785}{87.874}{pxsys}{10.9091}{185} 
\wordat{427.560}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{433.233}{87.874}{NewPXMI}{10.9091}{45} 
\glyphat{441.894}{87.874}{pxsys}{10.9091}{186} 
\wordat{445.663}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7764}{,}
\wordat{451.165}{87.874}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{454.798}{87.874}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.6}
\wordat{473.889}{87.874}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{480.246}{87.874}{zpl-Regular-lf-t1}{10.9090}{35.6596}{follows}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(188.906,630.735){\rule{9.753bp}{0.644bp}}
\put(252.372,630.735){\rule{93.365bp}{0.644bp}}
\put(360.275,630.735){\rule{45.669bp}{0.644bp}}
\put(368.348,627.528){\rule{9.382bp}{0.638bp}}
\put(316.223,549.408){\rule{9.382bp}{0.638bp}}
\put(290.021,477.465){\rule{37.586bp}{0.644bp}}
\put(351.635,477.465){\rule{22.731bp}{0.644bp}}
\put(220.222,407.081){\rule{9.382bp}{0.638bp}}
\put(275.818,348.048){\rule{9.382bp}{0.638bp}}
\put(321.271,138.579){\rule{3.985bp}{0.644bp}}
\put(356.053,146.098){\rule{9.382bp}{0.638bp}}
\put(263.085,97.475){\rule{9.382bp}{0.638bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(149.261,720.015){\hyperlink{sheet35}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(165.521,408.207){\hyperlink{sheet36}{\linkarea{\rule{21.084bp}{12.335bp}}}}
\put(376.397,394.116){\hyperlink{sheet35}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(363.842,380.025){\hyperlink{sheet37}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(330.286,305.208){\hyperlink{sheet35}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(225.791,84.510){\hyperlink{sheet36}{\linkarea{\rule{21.084bp}{12.335bp}}}}
\put(453.801,84.510){\hyperlink{sheet37}{\linkarea{\rule{21.084bp}{12.335bp}}}}
}}
\finishsheet
\startsheet{38}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{38}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.370}{751.495}{zpl-Regular-lf-t1}{10.9090}{23.7192}{from}
\glyphat{105.819}{761.232}{txexs}{11.4873}{112} 
\wordat{114.230}{751.495}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{129.426}{751.495}{pxsys}{10.9091}{185} 
\wordat{133.201}{751.495}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{138.874}{751.495}{NewPXMI}{10.9091}{45} 
\glyphat{147.535}{751.495}{pxsys}{10.9091}{186} 
\glyphat{154.343}{751.495}{pxsys}{10.9091}{20} 
\wordat{165.328}{751.495}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\glyphat{171.001}{751.495}{NewPXMI}{10.9091}{32} 
\glyphat{178.779}{751.495}{pxsys}{10.9091}{185} 
\glyphat{182.772}{751.495}{NewPXMI}{10.9091}{45} 
\glyphat{191.434}{751.495}{pxsys}{10.9091}{186} 
\wordat{195.212}{751.495}{zpl-Regular-lf-t1}{10.9090}{2.7491}{.}
\wordat{201.909}{751.495}{zpl-Regular-lf-t1}{10.9090}{50.9242}{Otherwise}
\wordat{255.560}{751.495}{zpl-Regular-lf-t1}{10.9090}{16.5605}{use}
\wordat{274.850}{751.495}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{292.086}{751.495}{NewPXMI}{10.9091}{29} 
\glyphat{304.512}{751.495}{NewPXMI_gnu}{10.9091}{55} 
\wordat{315.083}{751.495}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{332.101}{751.495}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{347.297}{751.495}{pxsys}{10.9091}{185} 
\wordat{351.072}{751.495}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{356.745}{751.495}{NewPXMI}{10.9091}{45} 
\glyphat{365.406}{751.495}{pxsys}{10.9091}{186} 
\wordat{371.907}{751.495}{zpl-Regular-lf-t1}{10.9090}{9.4789}{to}
\wordat{384.113}{751.495}{zpl-Regular-lf-t1}{10.9090}{14.7461}{get}
\wordat{401.595}{751.495}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{405.228}{751.495}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.6}
\wordat{424.319}{751.495}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{427.951}{751.495}{zpl-Regular-lf-t1}{10.9090}{2.7491}{.}
\wordat{434.648}{751.495}{zpl-Regular-lf-t1}{10.9090}{44.4583}{Bounded}
\glyphat{482.054}{751.495}{NewPXMI}{10.9091}{45} 
\wordat{493.446}{751.495}{zpl-Regular-lf-t1}{10.9090}{10.3476}{or}
\glyphat{506.742}{751.495}{NewPXMI}{10.9091}{29} 
\wordat{79.370}{737.404}{zpl-Regular-lf-t1}{10.9090}{14.9891}{are}
\wordat{97.086}{737.404}{zpl-Regular-lf-t1}{10.9090}{44.3019}{absorbed}
\wordat{144.116}{737.404}{zpl-Regular-lf-t1}{10.9090}{18.9273}{into}
\wordat{165.770}{737.404}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{183.792}{737.404}{zpl-Regular-lf-t1}{10.9090}{43.2546}{constant.}
\wordat{92.049}{723.313}{zpl-Regular-lf-t1}{10.9090}{22.9222}{Take}
\wordat{117.891}{723.313}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{126.651}{723.313}{pxsys}{10.9091}{20} 
\glyphat{138.346}{723.313}{NewPXMI}{10.9091}{48} 
\wordat{143.511}{721.676}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{151.297}{723.313}{pxsys}{10.9091}{20} 
\glyphat{162.992}{723.313}{NewPXMI}{10.9091}{64} 
\wordat{171.509}{723.313}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{184.150}{723.313}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{202.665}{723.313}{zpl-Regular-lf-t1}{10.9090}{27.0838}{given}
\wordat{232.676}{723.313}{zpl-Regular-lf-t1}{10.9090}{23.1781}{class}
\wordat{258.769}{723.313}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{280.534}{723.313}{zpl-Regular-lf-t1}{10.9090}{13.6754}{set}
\glyphat{297.352}{723.313}{NewPXMI}{10.9091}{29} 
\glyphat{309.821}{723.313}{pxmiaX}{10.9091}{61} 
\glyphat{320.425}{723.313}{pxsys}{10.9091}{100} 
\glyphat{325.552}{723.313}{NewPXMI}{10.9091}{24} 
\glyphat{333.701}{723.313}{NewPXMI}{10.9091}{32} 
\glyphat{341.479}{723.313}{pxsys}{10.9091}{185} 
\glyphat{345.690}{723.313}{NewPXMI}{10.9091}{64} 
\glyphat{351.287}{723.313}{pxsys}{10.9091}{186} 
\wordat{355.056}{727.273}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{359.539}{723.313}{pxsys}{10.9091}{101} 
\wordat{364.448}{723.313}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{371.759}{723.313}{zpl-Regular-lf-t1}{10.9090}{7.4553}{If}
\wordat{382.140}{723.313}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{400.656}{723.313}{zpl-Regular-lf-t1}{10.9090}{19.3058}{first}
\glyphat{423.106}{723.313}{NewPXMI}{10.9091}{29} 
\wordat{435.193}{723.313}{zpl-Regular-lf-t1}{10.9090}{28.0073}{terms}
\wordat{466.127}{723.313}{zpl-Regular-lf-t1}{10.9090}{37.6658}{starting}
\wordat{506.719}{723.313}{zpl-Regular-lf-t1}{10.9090}{9.1912}{at}
\glyphat{79.806}{709.222}{NewPXMI}{10.9091}{48} 
\wordat{84.977}{707.585}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\wordat{92.316}{709.222}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{117.953}{709.222}{zpl-Regular-lf-t1}{10.9090}{20.2072}{step}
\glyphat{141.448}{709.222}{NewPXMI}{10.9091}{64} 
\wordat{149.899}{709.222}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{164.798}{709.222}{zpl-Regular-lf-t1}{10.9090}{18.4156}{fail,}
\wordat{186.096}{709.222}{zpl-Regular-lf-t1}{10.9090}{22.0765}{then}
\glyphat{211.246}{709.222}{NewPXMI}{10.9091}{29} 
\glyphat{223.617}{709.222}{pxsys}{10.9091}{28} 
\glyphat{234.718}{707.505}{NewPXMI}{7.9701}{58} 
\glyphat{242.620}{709.222}{NewPXMI}{10.9091}{32} 
\glyphat{250.398}{709.222}{pxsys}{10.9091}{185} 
\glyphat{254.609}{709.222}{NewPXMI}{10.9091}{64} 
\glyphat{260.424}{709.222}{NewPXMI}{10.9091}{29} 
\glyphat{269.587}{709.222}{pxsys}{10.9091}{186} 
\wordat{273.362}{713.182}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{280.700}{709.222}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{306.337}{709.222}{zpl-Regular-lf-t1}{10.9090}{12.0397}{an}
\wordat{321.237}{709.222}{zpl-Regular-lf-t1}{10.9090}{38.1332}{implied}
\wordat{362.230}{709.222}{zpl-Regular-lf-t1}{10.9090}{41.3379}{constant}
\wordat{406.427}{709.222}{zpl-Regular-lf-t1}{10.9090}{62.5687}{independent}
}
\layer{
\wordat{471.844}{709.222}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{484.704}{709.222}{NewPXMI}{10.9091}{24} 
\wordat{492.635}{709.222}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{499.734}{709.222}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{79.370}{695.130}{zpl-Regular-lf-t1}{10.9090}{24.3242}{fixed}
\glyphat{107.296}{695.130}{NewPXMI}{10.9091}{24} 
\wordat{115.227}{695.130}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{121.768}{695.130}{NewPXMI}{10.9091}{32} 
\glyphat{129.546}{695.130}{pxsys}{10.9091}{185} 
\glyphat{133.757}{695.130}{NewPXMI}{10.9091}{64} 
\glyphat{139.572}{695.130}{NewPXMI}{10.9091}{29} 
\glyphat{148.735}{695.130}{pxsys}{10.9091}{186} 
\glyphat{152.510}{695.130}{pxsys}{10.9091}{157} 
\glyphat{158.008}{695.130}{NewPXMI}{10.9091}{32} 
\glyphat{165.786}{695.130}{pxsys}{10.9091}{185} 
\glyphat{169.997}{695.130}{NewPXMI}{10.9091}{64} 
\glyphat{175.594}{695.130}{pxsys}{10.9091}{186} 
\glyphat{183.306}{695.130}{pxsys}{10.9091}{33} 
\wordat{198.983}{695.130}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{207.818}{695.130}{zpl-Regular-lf-t1}{10.9090}{10.2816}{as}
\glyphat{221.914}{695.130}{NewPXMI}{10.9091}{64} 
\glyphat{231.449}{695.130}{pxsys}{10.9091}{33} 
\glyphat{247.125}{695.130}{pxsys}{10.9091}{49} 
\wordat{256.924}{695.130}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{265.592}{695.130}{zpl-Regular-lf-t1}{10.9090}{47.1352}{Choosing}
\glyphat{316.329}{695.130}{NewPXMI}{10.9091}{24} 
\wordat{327.638}{695.130}{zpl-Regular-lf-t1}{10.9090}{54.1676}{sufficiently}
\wordat{385.188}{695.130}{zpl-Regular-lf-t1}{10.9090}{24.3910}{large}
\wordat{412.951}{695.130}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\wordat{441.659}{695.130}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{450.594}{695.130}{zpl-Regular-lf-t1}{10.9090}{65.3060}{contradiction}
\wordat{79.370}{681.039}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{96.105}{681.039}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{110.871}{681.039}{zpl-Regular-lf-t1}{10.9090}{24.3910}{large}
\glyphat{138.422}{681.039}{NewPXMI}{10.9091}{64} 
\wordat{144.019}{681.039}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{150.740}{681.039}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{169.845}{681.039}{zpl-Regular-lf-t1}{10.9090}{17.8482}{any}
\wordat{190.420}{681.039}{zpl-Regular-lf-t1}{10.9090}{50.7293}{remaining}
\wordat{243.875}{681.039}{zpl-Regular-lf-t1}{10.9090}{25.9599}{class,}
\wordat{272.561}{681.039}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{290.888}{681.039}{zpl-Regular-lf-t1}{10.9090}{38.5115}{absence}
\wordat{332.126}{681.039}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{344.633}{681.039}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\glyphat{353.462}{681.039}{NewPXMI}{10.9091}{58} 
\wordat{358.906}{681.039}{zpl-Regular-lf-t1}{10.9090}{22.4659}{-free}
\wordat{384.098}{681.039}{zpl-Regular-lf-t1}{10.9090}{69.9015}{representative}
\wordat{456.726}{681.039}{zpl-Regular-lf-t1}{10.9090}{31.6571}{would}
\wordat{491.109}{681.039}{zpl-Regular-lf-t1}{10.9090}{24.7916}{yield}
\glyphat{79.588}{666.948}{NewPXMI}{10.9091}{29} 
\glyphat{91.959}{666.948}{pxsys}{10.9091}{28} 
\glyphat{103.062}{665.231}{NewPXMI}{7.9701}{58} 
\glyphat{110.966}{666.948}{NewPXMI}{10.9091}{32} 
\glyphat{118.744}{666.948}{pxsys}{10.9091}{185} 
\glyphat{122.955}{666.948}{NewPXMI}{10.9091}{64} 
\glyphat{128.770}{666.948}{NewPXMI}{10.9091}{29} 
\glyphat{137.933}{666.948}{pxsys}{10.9091}{186} 
\wordat{141.708}{670.908}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{149.401}{666.948}{pxmiaX}{10.9091}{61} 
\glyphat{160.234}{666.948}{NewPXMI}{10.9091}{62} 
\glyphat{165.623}{666.948}{pxsys}{10.9091}{185} 
\glyphat{169.616}{666.948}{NewPXMI}{10.9091}{29} 
\glyphat{178.779}{666.948}{pxsys}{10.9091}{186} 
\wordat{185.413}{666.948}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{200.283}{666.948}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{203.916}{666.948}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.6}
\wordat{223.007}{666.948}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{229.496}{666.948}{zpl-Regular-lf-t1}{10.9090}{10.2816}{as}
\glyphat{242.852}{666.948}{NewPXMI}{10.9091}{29} 
\glyphat{255.223}{666.948}{pxsys}{10.9091}{33} 
\glyphat{270.190}{666.948}{pxsys}{10.9091}{49} 
\wordat{282.838}{666.948}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{308.917}{666.948}{NewPXMI}{10.9091}{64} 
\wordat{317.370}{666.948}{zpl-Regular-lf-t1}{10.9090}{27.1060}{fixed.}
\wordat{348.805}{666.948}{zpl-Regular-lf-t1}{10.9090}{15.1331}{An}
\wordat{366.797}{666.948}{zpl-Regular-lf-t1}{10.9090}{39.9914}{increase}
\wordat{409.648}{666.948}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{422.222}{666.948}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{440.671}{666.948}{zpl-Regular-lf-t1}{10.9090}{41.3379}{constant}
\wordat{484.869}{666.948}{zpl-Regular-lf-t1}{10.9090}{31.0340}{covers}
\wordat{79.370}{652.857}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{97.392}{652.857}{zpl-Regular-lf-t1}{10.9090}{33.8727}{finitely}
\wordat{133.992}{652.857}{zpl-Regular-lf-t1}{10.9090}{27.1200}{many}
\wordat{163.839}{652.857}{zpl-Regular-lf-t1}{10.9090}{49.7346}{remaining}
\wordat{216.301}{652.857}{zpl-Regular-lf-t1}{10.9090}{35.3018}{classes.}
\put(508.597,652.857){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{622.412}{zpl-Bold-lf-t1}{11.9550}{14.9440}{15.}
\wordat{100.531}{622.412}{zpl-Bold-lf-t1}{11.9550}{51.0128}{Repeated}
\wordat{154.532}{622.412}{zpl-Bold-lf-t1}{11.9550}{36.0330}{blocks}
\wordat{193.554}{622.412}{zpl-Bold-lf-t1}{11.9550}{20.5869}{and}
\wordat{217.130}{622.412}{zpl-Bold-lf-t1}{11.9550}{17.5024}{the}
\wordat{237.621}{622.412}{zpl-Bold-lf-t1}{11.9550}{21.4237}{first}
\wordat{262.033}{622.412}{zpl-Bold-lf-t1}{11.9550}{34.1680}{return}
\wordat{79.370}{601.347}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{98.155}{601.347}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{116.177}{601.347}{zpl-Regular-lf-t1}{10.9090}{43.3746}{indicator}
\glyphat{163.916}{601.347}{NewPXMI}{10.9091}{53} 
\glyphat{167.347}{599.630}{NewPXMI}{7.9701}{58} 
\wordat{174.549}{601.347}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{187.411}{601.347}{NewPXMI}{10.9091}{58} 
}
\layer{
\wordat{192.854}{601.347}{zpl-Regular-lf-t1}{10.9090}{22.0255}{-free}
\wordat{217.607}{601.347}{zpl-Regular-lf-t1}{10.9090}{37.9964}{positive}
\wordat{258.331}{601.347}{zpl-Regular-lf-t1}{10.9090}{41.0400}{integers,}
\wordat{302.098}{601.347}{zpl-Regular-lf-t1}{10.9090}{11.9564}{let}
\glyphat{159.326}{576.297}{NewPXMI}{10.9091}{41} 
\glyphat{165.081}{574.580}{NewPXMI}{7.9701}{58} 
\glyphat{169.556}{576.297}{pxsys}{10.9091}{185} 
\glyphat{173.658}{576.297}{NewPXMI}{10.9091}{35} 
\glyphat{183.083}{576.297}{pxsys}{10.9091}{186} 
\glyphat{189.891}{576.297}{pxmiaX}{10.9091}{61} 
\wordat{200.221}{576.297}{zpl-Regular-lf-t1}{10.9090}{19.1564}{min}
\glyphat{219.378}{576.297}{pxsys}{10.9091}{102} 
\glyphat{224.745}{576.297}{NewPXMI}{10.9091}{67} 
\glyphat{232.054}{576.297}{pxsys}{10.9091}{50} 
\glyphat{241.676}{576.297}{txmiaSTbb}{11.4873}{90} 
\wordat{251.717}{576.297}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{257.586}{576.297}{NewPXMI}{10.9091}{67} 
\glyphat{264.906}{576.297}{pxsys}{10.9091}{21} 
\wordat{275.891}{576.297}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{281.673}{576.297}{NewPXMI}{10.9091}{150} 
\glyphat{290.793}{576.297}{NewPXMI}{10.9091}{53} 
\glyphat{294.229}{574.580}{NewPXMI}{7.9701}{58} 
\glyphat{298.704}{576.297}{pxsys}{10.9091}{185} 
\glyphat{302.806}{576.297}{NewPXMI}{10.9091}{56} 
\glyphat{308.806}{576.297}{pxsys}{10.9091}{184} 
\glyphat{318.635}{576.297}{NewPXMI}{10.9091}{67} 
\glyphat{322.922}{576.297}{pxsys}{10.9091}{186} 
\glyphat{329.729}{576.297}{pxmiaX}{10.9091}{61} 
\glyphat{341.697}{576.297}{NewPXMI}{10.9091}{53} 
\glyphat{345.128}{574.580}{NewPXMI}{7.9701}{58} 
\glyphat{349.603}{576.297}{pxsys}{10.9091}{185} 
\glyphat{353.705}{576.297}{NewPXMI}{10.9091}{56} 
\glyphat{357.283}{576.297}{pxsys}{10.9091}{186} 
\wordat{363.785}{576.297}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{380.247}{576.297}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{388.734}{576.297}{pxsys}{10.9091}{20} 
\glyphat{400.047}{576.297}{NewPXMI}{10.9091}{56} 
\glyphat{406.647}{576.297}{pxsys}{10.9091}{20} 
\glyphat{417.959}{576.297}{NewPXMI}{10.9091}{35} 
\glyphat{427.385}{576.297}{pxsys}{10.9091}{103} 
\glyphat{432.818}{576.297}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{551.247}{zpl-Regular-lf-t1}{10.9090}{15.6172}{Let}
\glyphat{97.920}{551.247}{NewPXMI}{10.9091}{33} 
\wordat{104.095}{557.544}{zpl-Regular-lf-t1}{7.9700}{11.7559}{rep}
\glyphat{104.493}{546.955}{NewPXMI}{7.9701}{58} 
\glyphat{116.349}{551.247}{pxsys}{10.9091}{185} 
\glyphat{120.342}{551.247}{NewPXMI}{10.9091}{45} 
\glyphat{129.004}{551.247}{pxsys}{10.9091}{186} 
\wordat{135.493}{551.247}{zpl-Regular-lf-t1}{10.9090}{11.3820}{be}
\wordat{149.588}{551.247}{zpl-Regular-lf-t1}{10.9090}{15.4628}{the}
\wordat{167.764}{551.247}{zpl-Regular-lf-t1}{10.9090}{50.2817}{maximum}
\wordat{220.759}{551.247}{zpl-Regular-lf-t1}{10.9090}{31.2234}{length}
\wordat{254.696}{551.247}{zpl-Regular-lf-t1}{10.9090}{9.6946}{of}
\wordat{267.114}{551.247}{zpl-Regular-lf-t1}{10.9090}{18.3745}{two}
\wordat{288.202}{551.247}{zpl-Regular-lf-t1}{10.9090}{31.1461}{blocks}
\wordat{322.061}{551.247}{zpl-Regular-lf-t1}{10.9090}{9.6946}{of}
\wordat{334.469}{551.247}{zpl-Regular-lf-t1}{10.9090}{56.7336}{consecutive}
\wordat{393.916}{551.247}{zpl-Regular-lf-t1}{10.9090}{38.4143}{positive}
\wordat{435.054}{551.247}{zpl-Regular-lf-t1}{10.9090}{38.7342}{integers}
\wordat{476.502}{551.247}{zpl-Regular-lf-t1}{10.9090}{9.6284}{in}
\glyphat{488.844}{551.247}{pxsys}{10.9091}{187} 
\wordat{492.662}{551.247}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{498.444}{551.247}{NewPXMI}{10.9091}{150} 
\glyphat{503.429}{551.247}{NewPXMI}{10.9091}{45} 
\glyphat{512.091}{551.247}{pxsys}{10.9091}{188} 
\wordat{78.912}{537.156}{zpl-Regular-lf-t1}{10.9090}{22.4535}{with}
\wordat{104.095}{537.156}{zpl-Regular-lf-t1}{10.9090}{35.9607}{distinct}
\wordat{142.786}{537.156}{zpl-Regular-lf-t1}{10.9090}{37.1119}{starting}
\wordat{182.628}{537.156}{zpl-Regular-lf-t1}{10.9090}{30.3693}{points}
\wordat{215.727}{537.156}{zpl-Regular-lf-t1}{10.9090}{18.5615}{and}
\wordat{237.019}{537.156}{zpl-Regular-lf-t1}{10.9090}{41.8263}{identical}
\wordat{281.586}{537.156}{zpl-Regular-lf-t1}{10.9090}{32.7046}{strings}
\wordat{317.020}{537.156}{zpl-Regular-lf-t1}{10.9090}{9.6370}{of}
\glyphat{331.021}{537.156}{NewPXMI}{10.9091}{53} 
\glyphat{334.452}{535.439}{NewPXMI}{7.9701}{58} 
\wordat{338.927}{537.156}{zpl-Regular-lf-t1}{10.9090}{37.4408}{-values.}
\wordat{380.315}{537.156}{zpl-Regular-lf-t1}{10.9090}{18.3531}{The}
\wordat{401.398}{537.156}{zpl-Regular-lf-t1}{10.9090}{30.9614}{blocks}
\wordat{435.089}{537.156}{zpl-Regular-lf-t1}{10.9090}{20.8309}{may}
\wordat{458.650}{537.156}{zpl-Regular-lf-t1}{10.9090}{38.7236}{overlap.}
\wordat{501.320}{537.156}{zpl-Regular-lf-t1}{10.9090}{14.5816}{Set}
\wordat{79.370}{523.065}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{97.392}{523.065}{zpl-Regular-lf-t1}{10.9090}{49.7346}{maximum}
\wordat{149.854}{523.065}{zpl-Regular-lf-t1}{10.9090}{26.5418}{equal}
\wordat{179.123}{523.065}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\wordat{191.254}{523.065}{zpl-Regular-lf-t1}{10.9090}{20.9455}{zero}
\wordat{214.927}{523.065}{zpl-Regular-lf-t1}{10.9090}{6.8073}{if}
\wordat{224.461}{523.065}{zpl-Regular-lf-t1}{10.9090}{12.3055}{no}
\wordat{239.494}{523.065}{zpl-Regular-lf-t1}{10.9090}{22.3964}{such}
\wordat{264.617}{523.065}{zpl-Regular-lf-t1}{10.9090}{30.8073}{blocks}
\wordat{298.152}{523.065}{zpl-Regular-lf-t1}{10.9090}{24.7746}{exist.}
\wordat{79.010}{501.003}{zpl-Bold-lf-t1}{10.9090}{43.9611}{Theorem}
\wordat{125.462}{501.003}{zpl-Bold-lf-t1}{10.9090}{21.3818}{15.1.}
\wordat{151.751}{501.003}{zpl-Italic-lf-t1}{10.9090}{14.5290}{For}
\wordat{168.771}{501.003}{zpl-Italic-lf-t1}{10.9090}{20.4945}{fixed}
\glyphat{192.300}{501.003}{NewPXMI}{10.9091}{58} 
\glyphat{200.776}{501.003}{pxsys}{10.9091}{21} 
\wordat{211.762}{501.003}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{217.211}{501.003}{zpl-Italic-lf-t1}{10.9090}{2.6727}{,}
\wordat{222.417}{501.003}{zpl-Italic-lf-t1}{10.9090}{12.7970}{the}
}
\layer{
\wordat{237.705}{501.003}{zpl-Italic-lf-t1}{10.9090}{42.7850}{minimum}
\wordat{282.982}{501.003}{zpl-Italic-lf-t1}{10.9090}{35.3549}{defining}
\glyphat{320.611}{501.003}{NewPXMI}{10.9091}{41} 
\glyphat{326.366}{499.286}{NewPXMI}{7.9701}{58} 
\glyphat{330.841}{501.003}{pxsys}{10.9091}{185} 
\glyphat{334.943}{501.003}{NewPXMI}{10.9091}{35} 
\glyphat{344.368}{501.003}{pxsys}{10.9091}{186} 
\wordat{350.635}{501.003}{zpl-Italic-lf-t1}{10.9090}{24.0225}{exists}
\wordat{377.148}{501.003}{zpl-Italic-lf-t1}{10.9090}{11.7172}{for}
\wordat{391.357}{501.003}{zpl-Italic-lf-t1}{10.9090}{23.1672}{every}
\wordat{417.015}{501.003}{zpl-Italic-lf-t1}{10.9090}{33.0991}{positive}
\wordat{452.605}{501.003}{zpl-Italic-lf-t1}{10.9090}{29.8063}{integer}
\glyphat{485.232}{501.003}{NewPXMI}{10.9091}{35} 
\wordat{494.658}{501.003}{zpl-Italic-lf-t1}{10.9090}{2.6727}{,}
\wordat{499.864}{501.003}{zpl-Italic-lf-t1}{10.9090}{16.0364}{and}
\glyphat{193.042}{475.953}{NewPXMI}{10.9091}{33} 
\wordat{199.216}{482.250}{zpl-Regular-lf-t1}{7.9700}{11.7559}{rep}
\glyphat{199.615}{471.662}{NewPXMI}{7.9701}{58} 
\glyphat{211.470}{475.953}{pxsys}{10.9091}{185} 
\glyphat{215.463}{475.953}{NewPXMI}{10.9091}{45} 
\glyphat{224.125}{475.953}{pxsys}{10.9091}{186} 
\glyphat{230.932}{475.953}{pxsys}{10.9091}{28} 
\glyphat{242.030}{474.236}{NewPXMI}{7.9701}{58} 
\glyphat{249.535}{475.953}{pxsys}{10.9091}{185} 
\wordat{253.310}{475.953}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{268.506}{475.953}{pxsys}{10.9091}{185} 
\wordat{272.280}{475.953}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{277.953}{475.953}{NewPXMI}{10.9091}{45} 
\glyphat{286.615}{475.953}{pxsys}{10.9091}{186} 
\glyphat{290.390}{475.953}{pxsys}{10.9091}{186} 
\glyphat{294.563}{480.459}{NewPXMI}{7.9701}{58} 
\glyphat{299.256}{475.953}{NewPXMI}{10.9091}{32} 
\glyphat{307.034}{475.953}{pxsys}{10.9091}{185} 
\glyphat{311.027}{475.953}{NewPXMI}{10.9091}{45} 
\glyphat{319.689}{475.953}{pxsys}{10.9091}{186} 
\wordat{323.463}{480.459}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{328.274}{475.953}{NewPXMI}{10.9091}{150} 
\wordat{490.645}{475.953}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(15.1)}
\glyphat{196.789}{456.596}{NewPXMI}{10.9091}{35} 
\wordat{206.215}{460.556}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{210.200}{460.556}{pxsys}{7.9701}{157} 
\glyphat{214.456}{460.556}{NewPXMI}{7.9701}{58} 
\glyphat{188.908}{440.712}{NewPXMI}{10.9091}{32} 
\glyphat{196.686}{440.712}{pxsys}{10.9091}{185} 
\glyphat{200.788}{440.712}{NewPXMI}{10.9091}{35} 
\glyphat{210.213}{440.712}{pxsys}{10.9091}{186} 
\wordat{213.988}{443.865}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{217.973}{443.865}{pxsys}{7.9701}{157} 
\glyphat{222.229}{443.865}{NewPXMI}{7.9701}{58} 
\glyphat{230.930}{449.210}{pxsys}{10.9091}{28} 
\glyphat{242.030}{447.493}{NewPXMI}{7.9701}{58} 
\wordat{249.535}{449.210}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{266.335}{449.210}{NewPXMI}{10.9091}{41} 
\glyphat{272.087}{447.493}{NewPXMI}{7.9701}{58} 
\glyphat{276.562}{449.210}{pxsys}{10.9091}{185} 
\glyphat{280.664}{449.210}{NewPXMI}{10.9091}{35} 
\glyphat{290.089}{449.210}{pxsys}{10.9091}{186} 
\glyphat{296.897}{449.210}{pxsys}{10.9091}{28} 
\glyphat{307.994}{447.493}{NewPXMI}{7.9701}{58} 
\glyphat{315.827}{449.210}{NewPXMI}{10.9091}{35} 
\wordat{325.252}{453.716}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{329.237}{453.716}{pxsys}{7.9701}{157} 
\glyphat{333.493}{453.716}{NewPXMI}{7.9701}{58} 
\glyphat{359.787}{449.210}{pxsys}{10.9091}{185} 
\glyphat{363.889}{449.210}{NewPXMI}{10.9091}{35} 
\glyphat{376.347}{449.210}{pxsys}{10.9091}{33} 
\glyphat{391.129}{449.210}{pxsys}{10.9091}{49} 
\glyphat{400.925}{449.210}{pxsys}{10.9091}{186} 
\glyphat{404.874}{449.210}{NewPXMI}{10.9091}{149} 
\wordat{490.642}{449.210}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(15.2)}
\wordat{79.370}{418.540}{zpl-Italic-lf-t1}{10.9090}{9.6982}{In}
\wordat{91.795}{418.540}{zpl-Italic-lf-t1}{10.9090}{43.8328}{particular}
\wordat{134.374}{418.540}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\wordat{244.458}{397.995}{zpl-Regular-lf-t1}{10.9090}{15.9818}{lim}
\glyphat{241.255}{390.447}{NewPXMI}{7.9701}{35} 
\glyphat{248.141}{390.447}{pxsys}{7.9701}{33} 
\glyphat{256.725}{390.447}{pxsys}{7.9701}{49} 
\wordat{266.896}{406.280}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{283.914}{406.280}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{300.703}{406.280}{NewPXMI}{10.9091}{41} 
\glyphat{306.461}{404.563}{NewPXMI}{7.9701}{58} 
\glyphat{310.937}{406.280}{pxsys}{10.9091}{185} 
\glyphat{315.039}{406.280}{NewPXMI}{10.9091}{35} 
\glyphat{324.464}{406.280}{pxsys}{10.9091}{186} 
\wordat{284.183}{390.511}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{301.528}{390.511}{NewPXMI}{10.9091}{35} 
\glyphat{332.464}{397.995}{pxmiaX}{10.9091}{61} 
\wordat{344.255}{405.380}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{344.533}{390.511}{NewPXMI}{10.9091}{58} 
\glyphat{351.347}{397.995}{NewPXMI}{10.9091}{149} 
\wordat{490.645}{397.995}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(15.3)}
\wordat{92.387}{371.989}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\glyphat{111.718}{371.989}{NewPXMI}{10.9091}{58} 
\glyphat{120.194}{371.989}{pxmiaX}{10.9091}{61} 
\wordat{130.525}{371.989}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{138.707}{371.989}{zpl-Regular-lf-t1}{10.9090}{25.1455}{these}
\wordat{166.580}{371.989}{zpl-Regular-lf-t1}{10.9090}{36.2073}{bounds}
\wordat{205.514}{371.989}{zpl-Regular-lf-t1}{10.9090}{20.1927}{give}
\glyphat{147.475}{339.156}{NewPXMI}{10.9091}{33} 
\wordat{153.650}{345.453}{zpl-Regular-lf-t1}{7.9700}{11.7559}{rep}
}
\layer{
\wordat{153.650}{335.152}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{165.904}{339.156}{pxsys}{10.9091}{185} 
\glyphat{169.897}{339.156}{NewPXMI}{10.9091}{45} 
\glyphat{178.559}{339.156}{pxsys}{10.9091}{186} 
\glyphat{185.366}{339.156}{pxsys}{10.9091}{28} 
\glyphat{208.962}{347.442}{pxsys}{10.9091}{185} 
\wordat{212.737}{347.442}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{229.973}{347.442}{NewPXMI}{10.9091}{45} 
\glyphat{238.635}{347.442}{pxsys}{10.9091}{186} 
\wordat{242.405}{351.402}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{200.454}{331.228}{pxsys}{10.9091}{185} 
\wordat{204.229}{331.228}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{221.247}{331.228}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{238.472}{331.228}{NewPXMI}{10.9091}{45} 
\glyphat{247.134}{331.228}{pxsys}{10.9091}{186} 
\wordat{250.912}{334.381}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{256.918}{339.156}{NewPXMI}{10.9091}{150} 
\glyphat{283.500}{349.310}{pxsys}{10.9091}{112} 
\glyphat{291.900}{339.156}{NewPXMI}{10.9091}{35} 
\wordat{304.339}{347.442}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{321.357}{347.442}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{338.692}{347.442}{NewPXMI}{10.9091}{35} 
\wordat{312.846}{331.673}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{330.191}{331.673}{NewPXMI}{10.9091}{35} 
\glyphat{352.347}{339.156}{pxsys}{10.9091}{28} 
\wordat{366.245}{339.156}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{383.034}{339.156}{NewPXMI}{10.9091}{41} 
\wordat{388.395}{337.520}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{392.878}{339.156}{pxsys}{10.9091}{185} 
\glyphat{396.980}{339.156}{NewPXMI}{10.9091}{35} 
\glyphat{406.405}{339.156}{pxsys}{10.9091}{186} 
\glyphat{413.213}{339.156}{pxsys}{10.9091}{28} 
\glyphat{427.106}{349.310}{pxsys}{10.9091}{112} 
\glyphat{435.506}{339.156}{NewPXMI}{10.9091}{35} 
\glyphat{445.106}{339.156}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{308.222}{zpl-Regular-lf-t1}{10.9090}{28.6194}{Erd\char174{}s}
\wordat{110.727}{308.222}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{114.437}{308.222}{zpl-Regular-lf-t1}{10.9090}{5.4546}{8}
\wordat{119.891}{308.222}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{125.410}{308.222}{zpl-Regular-lf-t1}{10.9090}{9.4693}{p.}
\wordat{137.628}{308.222}{zpl-Regular-lf-t1}{10.9090}{19.4727}{181,}
\wordat{159.838}{308.222}{zpl-Regular-lf-t1}{10.9090}{22.7330}{after}
\wordat{185.308}{308.222}{zpl-Regular-lf-t1}{10.9090}{25.0253}{(3.8)]}
\wordat{213.071}{308.222}{zpl-Regular-lf-t1}{10.9090}{28.4859}{asked}
\wordat{244.294}{308.222}{zpl-Regular-lf-t1}{10.9090}{28.1298}{about}
\wordat{275.161}{308.222}{zpl-Regular-lf-t1}{10.9090}{36.7757}{disjoint}
\wordat{314.685}{308.222}{zpl-Regular-lf-t1}{10.9090}{34.1942}{blocks.}
\wordat{352.852}{308.222}{zpl-Regular-lf-t1}{10.9090}{17.2139}{His}
\wordat{372.814}{308.222}{zpl-Regular-lf-t1}{10.9090}{24.5690}{open}
\wordat{400.120}{308.222}{zpl-Regular-lf-t1}{10.9090}{42.7621}{intervals}
\wordat{445.620}{308.222}{zpl-Regular-lf-t1}{10.9090}{22.8332}{have}
\wordat{471.201}{308.222}{zpl-Regular-lf-t1}{10.9090}{44.7094}{endpoint}
\wordat{79.370}{294.131}{zpl-Regular-lf-t1}{10.9090}{48.6040}{difference}
\wordat{131.234}{294.131}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\wordat{152.376}{294.131}{zpl-Regular-lf-t1}{10.9090}{34.9842}{greater}
\wordat{190.621}{294.131}{zpl-Regular-lf-t1}{10.9090}{22.3102}{than}
\wordat{216.180}{294.131}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{235.030}{294.131}{zpl-Regular-lf-t1}{10.9090}{38.8898}{number}
\wordat{277.180}{294.131}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{290.221}{294.131}{zpl-Regular-lf-t1}{10.9090}{30.7780}{terms.}
\wordat{326.529}{294.131}{zpl-Regular-lf-t1}{10.9090}{14.5879}{He}
\wordat{344.377}{294.131}{zpl-Regular-lf-t1}{10.9090}{19.5951}{also}
\wordat{367.222}{294.131}{zpl-Regular-lf-t1}{10.9090}{28.4858}{asked}
\wordat{398.968}{294.131}{zpl-Regular-lf-t1}{10.9090}{28.1298}{about}
\wordat{430.358}{294.131}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{449.207}{294.131}{zpl-Regular-lf-t1}{10.9090}{19.3058}{first}
\wordat{471.773}{294.131}{zpl-Regular-lf-t1}{10.9090}{31.1007}{return}
\wordat{506.123}{294.131}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{79.370}{280.040}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{98.119}{280.040}{zpl-Regular-lf-t1}{10.9090}{28.6194}{initial}
\wordat{129.899}{280.040}{zpl-Regular-lf-t1}{10.9090}{26.5942}{block}
\wordat{159.653}{280.040}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{163.358}{280.040}{zpl-Regular-lf-t1}{10.9090}{5.4545}{7}
\wordat{168.813}{280.040}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{174.855}{280.040}{zpl-Regular-lf-t1}{10.9090}{17.6145}{{\normalfont\S}5].}
\wordat{197.699}{280.040}{zpl-Regular-lf-t1}{10.9090}{15.3334}{Ho}
\wordat{216.193}{280.040}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{219.899}{280.040}{zpl-Regular-lf-t1}{10.9090}{10.9091}{14}
\wordat{230.808}{280.040}{zpl-Regular-lf-t1}{10.9090}{3.7054}{]}
\wordat{237.674}{280.040}{zpl-Regular-lf-t1}{10.9090}{43.2628}{obtained}
\wordat{284.091}{280.040}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{300.891}{280.040}{NewPXMI}{10.9091}{41} 
\wordat{306.243}{278.403}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{310.726}{280.040}{pxsys}{10.9091}{185} 
\glyphat{314.828}{280.040}{NewPXMI}{10.9091}{35} 
\glyphat{324.253}{280.040}{pxsys}{10.9091}{186} 
\glyphat{331.890}{280.040}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{343.377}{280.040}{NewPXMI}{10.9091}{35} 
\glyphat{353.042}{284.000}{NewPXMI}{7.9701}{50} 
\wordat{360.340}{280.040}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{377.509}{280.040}{zpl-Regular-lf-t1}{10.9090}{17.8481}{any}
\wordat{398.518}{280.040}{zpl-Regular-lf-t1}{10.9090}{24.3242}{fixed}
\wordat{425.999}{280.040}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{435.315}{280.040}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{446.803}{280.040}{NewPXMI}{10.9091}{50} 
\glyphat{455.650}{280.040}{NewPXMI_gnu}{10.9091}{53} 
\wordat{466.810}{280.040}{zpl-Regular-lf-t1}{10.9090}{10.9091}{25}
\glyphat{477.719}{280.040}{pxsys}{10.9091}{157} 
\wordat{482.999}{280.040}{zpl-Regular-lf-t1}{10.9090}{10.9091}{72}
\wordat{497.067}{280.040}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
}
\layer{
\wordat{79.370}{265.949}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\wordat{94.258}{265.949}{zpl-Regular-lf-t1}{10.9090}{54.1787}{sufficiently}
\wordat{151.286}{265.949}{zpl-Regular-lf-t1}{10.9090}{24.3910}{large}
\glyphat{178.852}{265.949}{NewPXMI}{10.9091}{35} 
\wordat{188.278}{265.949}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{195.366}{265.949}{zpl-Regular-lf-t1}{10.9090}{32.3581}{Cheng}
\wordat{230.584}{265.949}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{234.287}{265.949}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{239.741}{265.949}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{245.405}{265.949}{zpl-Regular-lf-t1}{10.9090}{44.2532}{Theorem}
\wordat{292.507}{265.949}{zpl-Regular-lf-t1}{10.9090}{17.6145}{1.3]}
\wordat{312.981}{265.949}{zpl-Regular-lf-t1}{10.9090}{34.8618}{proved}
\wordat{350.691}{265.949}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{369.140}{265.949}{zpl-Regular-lf-t1}{10.9090}{29.8100}{upper}
\wordat{401.810}{265.949}{zpl-Regular-lf-t1}{10.9090}{32.2135}{bound}
\wordat{436.870}{265.949}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{453.670}{265.949}{NewPXMI}{10.9091}{41} 
\wordat{459.023}{264.312}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{463.506}{265.949}{pxsys}{10.9091}{185} 
\glyphat{467.608}{265.949}{NewPXMI}{10.9091}{35} 
\glyphat{477.033}{265.949}{pxsys}{10.9091}{186} 
\glyphat{484.015}{265.949}{pxsys}{10.9091}{28} 
\glyphat{498.080}{275.550}{pxsys}{10.9091}{112} 
\glyphat{506.480}{265.949}{NewPXMI}{10.9091}{35} 
\wordat{79.370}{251.858}{zpl-Regular-lf-t1}{10.9090}{78.0801}{unconditionally}
\wordat{160.933}{251.858}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{183.246}{251.858}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{200.046}{251.858}{NewPXMI}{10.9091}{41} 
\wordat{205.399}{250.221}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{209.882}{251.858}{pxsys}{10.9091}{185} 
\glyphat{213.984}{251.858}{NewPXMI}{10.9091}{35} 
\glyphat{223.409}{251.858}{pxsys}{10.9091}{186} 
\glyphat{231.253}{251.858}{pxmiaX}{10.9091}{61} 
\glyphat{242.947}{251.858}{NewPXMI}{10.9091}{35} 
\wordat{252.376}{255.818}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{256.361}{255.818}{pxsys}{7.9701}{157} 
\wordat{260.219}{255.818}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{264.204}{255.818}{pxsys}{7.9701}{184} 
\glyphat{269.775}{255.818}{NewPXMI}{7.9701}{62} 
\glyphat{273.712}{255.818}{pxsys}{7.9701}{185} 
\wordat{276.470}{255.818}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{280.455}{255.818}{pxsys}{7.9701}{186} 
\wordat{287.186}{251.858}{zpl-Regular-lf-t1}{10.9090}{29.7098}{under}
\wordat{320.368}{251.858}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{339.451}{251.858}{zpl-Regular-lf-t1}{10.9090}{34.3610}{integer}
\glyphat{377.724}{251.858}{NewPXMI}{10.9091}{48} 
\glyphat{383.222}{251.858}{NewPXMI}{10.9091}{49} 
\glyphat{389.146}{251.858}{NewPXMI}{10.9091}{50} 
\wordat{397.607}{251.858}{zpl-Regular-lf-t1}{10.9090}{53.2107}{conjecture.}
\wordat{457.004}{251.858}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{476.232}{251.858}{zpl-Regular-lf-t1}{10.9090}{20.5966}{give}
\wordat{500.312}{251.858}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{79.370}{237.767}{zpl-Regular-lf-t1}{10.9090}{54.5771}{logarithmic}
\wordat{136.545}{237.767}{zpl-Regular-lf-t1}{10.9090}{18.0142}{loss}
\wordat{157.157}{237.767}{zpl-Regular-lf-t1}{10.9090}{43.4051}{explicitly}
\wordat{203.160}{237.767}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{215.091}{237.767}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{232.678}{237.767}{zpl-Regular-lf-t1}{10.9090}{26.5028}{lower}
\wordat{261.779}{237.767}{zpl-Regular-lf-t1}{10.9090}{30.9502}{bound}
\wordat{295.316}{237.767}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{316.014}{237.767}{zpl-Regular-lf-t1}{10.9090}{26.9197}{adapt}
\wordat{345.531}{237.767}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{363.118}{237.767}{zpl-Regular-lf-t1}{10.9090}{23.3810}{sieve}
\wordat{389.097}{237.767}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{401.028}{237.767}{zpl-Regular-lf-t1}{10.9090}{3.5601}{[}
\wordat{404.583}{237.767}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{410.037}{237.767}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{415.329}{237.767}{zpl-Regular-lf-t1}{10.9090}{55.0796}{Proposition}
\wordat{473.006}{237.767}{zpl-Regular-lf-t1}{10.9090}{16.9237}{4.1]}
\wordat{492.528}{237.767}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\wordat{504.342}{237.767}{zpl-Regular-lf-t1}{10.9090}{11.5676}{all}
\glyphat{79.916}{223.675}{NewPXMI}{10.9091}{58} 
\glyphat{88.392}{223.675}{pxsys}{10.9091}{21} 
\wordat{99.378}{223.675}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{104.832}{223.675}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{111.498}{223.675}{zpl-Regular-lf-t1}{10.9090}{19.4618}{Our}
\wordat{133.687}{223.675}{zpl-Regular-lf-t1}{10.9090}{36.2073}{bounds}
\wordat{172.622}{223.675}{zpl-Regular-lf-t1}{10.9090}{24.4255}{leave}
\wordat{199.774}{223.675}{zpl-Regular-lf-t1}{10.9090}{24.0764}{open}
\wordat{226.578}{223.675}{zpl-Regular-lf-t1}{10.9090}{40.2764}{whether}
\wordat{269.582}{223.675}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{286.382}{223.675}{NewPXMI}{10.9091}{41} 
\wordat{291.739}{222.039}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{296.222}{223.675}{pxsys}{10.9091}{185} 
\glyphat{300.324}{223.675}{NewPXMI}{10.9091}{35} 
\glyphat{309.749}{223.675}{pxsys}{10.9091}{186} 
\glyphat{316.557}{223.675}{pxsys}{10.9091}{16} 
\glyphat{326.992}{233.277}{pxsys}{10.9091}{112} 
\glyphat{335.392}{223.675}{NewPXMI}{10.9091}{35} 
\wordat{344.817}{223.675}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{198.626}{zpl-Bold-lf-t1}{10.9090}{21.8182}{15.1.}
\wordat{106.643}{198.626}{zpl-Bold-lf-t1}{10.9090}{15.1527}{An}
\wordat{124.523}{198.626}{zpl-Bold-lf-t1}{10.9090}{29.6946}{upper}
\wordat{156.945}{198.626}{zpl-Bold-lf-t1}{10.9090}{32.7273}{bound}
\wordat{192.399}{198.626}{zpl-Bold-lf-t1}{10.9090}{14.4436}{for}
\wordat{209.570}{198.626}{zpl-Bold-lf-t1}{10.9090}{18.5128}{two}
\wordat{230.810}{198.626}{zpl-Bold-lf-t1}{10.9090}{46.6582}{matching}
\wordat{280.196}{198.626}{zpl-Bold-lf-t1}{10.9090}{32.8800}{blocks}
\wordat{79.370}{180.549}{zpl-Regular-lf-t1}{10.9090}{40.6896}{Suppose}
\glyphat{123.005}{180.549}{NewPXMI}{10.9091}{60} 
}
\layer{
\glyphat{135.070}{180.549}{pxsys}{10.9091}{21} 
\wordat{146.056}{180.549}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{151.506}{180.549}{zpl-Regular-lf-t1}{10.9090}{2.6918}{,}
\glyphat{157.253}{180.549}{NewPXMI}{10.9091}{51} 
\glyphat{166.068}{180.549}{pxsys}{10.9091}{21} 
\wordat{177.053}{180.549}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{182.503}{180.549}{zpl-Regular-lf-t1}{10.9090}{2.6918}{,}
\glyphat{188.140}{180.549}{NewPXMI}{10.9091}{60} 
\glyphat{199.595}{180.549}{pxsys}{10.9091}{184} 
\glyphat{209.533}{180.549}{NewPXMI}{10.9091}{33} 
\glyphat{218.740}{180.549}{pxsys}{10.9091}{20} 
\glyphat{229.944}{180.549}{NewPXMI}{10.9091}{45} 
\wordat{238.606}{180.549}{zpl-Regular-lf-t1}{10.9090}{2.6918}{,}
\wordat{244.022}{180.549}{zpl-Regular-lf-t1}{10.9090}{18.2290}{and}
\glyphat{266.619}{180.549}{NewPXMI}{10.9091}{53} 
\glyphat{270.050}{178.832}{NewPXMI}{7.9701}{58} 
\glyphat{274.525}{180.549}{pxsys}{10.9091}{185} 
\glyphat{278.518}{180.549}{NewPXMI}{10.9091}{60} 
\glyphat{289.972}{180.549}{pxsys}{10.9091}{184} 
\glyphat{300.020}{180.549}{NewPXMI}{10.9091}{56} 
\glyphat{303.598}{180.549}{pxsys}{10.9091}{186} 
\glyphat{310.405}{180.549}{pxmiaX}{10.9091}{61} 
\glyphat{322.372}{180.549}{NewPXMI}{10.9091}{53} 
\glyphat{325.804}{178.832}{NewPXMI}{7.9701}{58} 
\glyphat{330.279}{180.549}{pxsys}{10.9091}{185} 
\glyphat{334.272}{180.549}{NewPXMI}{10.9091}{60} 
\glyphat{345.726}{180.549}{pxsys}{10.9091}{184} 
\glyphat{355.774}{180.549}{NewPXMI}{10.9091}{51} 
\glyphat{363.988}{180.549}{pxsys}{10.9091}{184} 
\glyphat{374.035}{180.549}{NewPXMI}{10.9091}{56} 
\glyphat{377.614}{180.549}{pxsys}{10.9091}{186} 
\wordat{384.115}{180.549}{zpl-Regular-lf-t1}{10.9090}{13.5560}{for}
\wordat{400.396}{180.549}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{408.883}{180.549}{pxsys}{10.9091}{20} 
\glyphat{420.196}{180.549}{NewPXMI}{10.9091}{56} 
\glyphat{426.796}{180.549}{pxsys}{10.9091}{20} 
\glyphat{438.000}{180.549}{NewPXMI}{10.9091}{33} 
\wordat{444.176}{180.549}{zpl-Regular-lf-t1}{10.9090}{2.6918}{.}
\wordat{450.809}{180.549}{zpl-Regular-lf-t1}{10.9090}{7.2141}{If}
\glyphat{461.076}{180.549}{NewPXMI}{10.9091}{63} 
\glyphat{467.474}{184.509}{NewPXMI}{7.9701}{58} 
\put(474.980,180.549){\scalebox{0.9998}{$\nmid$}}
\glyphat{483.119}{180.549}{NewPXMI}{10.9091}{51} 
\wordat{488.898}{180.549}{zpl-Regular-lf-t1}{10.9090}{2.6918}{,}
\wordat{494.314}{180.549}{zpl-Regular-lf-t1}{10.9090}{21.5884}{each}
\glyphat{79.697}{166.458}{NewPXMI}{10.9091}{56} 
\glyphat{86.308}{166.458}{pxsys}{10.9091}{17} 
\glyphat{96.639}{166.458}{pxsys}{10.9091}{0} 
\glyphat{104.155}{166.458}{NewPXMI}{10.9091}{60} 
\glyphat{114.792}{166.458}{pxsys}{10.9091}{0} 
\glyphat{124.032}{166.458}{NewPXMI}{10.9091}{51} 
\wordat{132.835}{166.458}{zpl-Regular-lf-t1}{10.9090}{22.2546}{mod}
\glyphat{158.450}{166.458}{NewPXMI}{10.9091}{63} 
\glyphat{164.849}{170.418}{NewPXMI}{7.9701}{58} 
\wordat{171.685}{166.458}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{183.381}{166.458}{zpl-Regular-lf-t1}{10.9090}{17.5117}{this}
\wordat{203.255}{166.458}{zpl-Regular-lf-t1}{10.9090}{26.4707}{range}
\wordat{232.089}{166.458}{zpl-Regular-lf-t1}{10.9090}{16.1005}{has}
\glyphat{252.185}{166.458}{NewPXMI}{10.9091}{53} 
\glyphat{255.616}{164.741}{NewPXMI}{7.9701}{58} 
\glyphat{260.092}{166.458}{pxsys}{10.9091}{185} 
\glyphat{264.085}{166.458}{NewPXMI}{10.9091}{60} 
\glyphat{274.721}{166.458}{pxsys}{10.9091}{184} 
\glyphat{283.961}{166.458}{NewPXMI}{10.9091}{51} 
\glyphat{291.347}{166.458}{pxsys}{10.9091}{184} 
\glyphat{300.587}{166.458}{NewPXMI}{10.9091}{56} 
\glyphat{304.165}{166.458}{pxsys}{10.9091}{186} 
\glyphat{310.972}{166.458}{pxmiaX}{10.9091}{61} 
\wordat{321.292}{166.458}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{326.752}{166.458}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{331.862}{166.458}{zpl-Regular-lf-t1}{10.9090}{27.4329}{hence}
\glyphat{363.288}{166.458}{NewPXMI}{10.9091}{53} 
\glyphat{366.719}{164.741}{NewPXMI}{7.9701}{58} 
\glyphat{371.194}{166.458}{pxsys}{10.9091}{185} 
\glyphat{375.187}{166.458}{NewPXMI}{10.9091}{60} 
\glyphat{385.834}{166.458}{pxsys}{10.9091}{184} 
\glyphat{395.063}{166.458}{NewPXMI}{10.9091}{56} 
\glyphat{398.641}{166.458}{pxsys}{10.9091}{186} 
\glyphat{405.448}{166.458}{pxmiaX}{10.9091}{61} 
\wordat{415.779}{166.458}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{421.229}{166.458}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{427.718}{166.458}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{447.978}{166.458}{zpl-Regular-lf-t1}{10.9090}{41.8977}{numbers}
\glyphat{492.451}{166.458}{NewPXMI}{10.9091}{60} 
\glyphat{503.098}{166.458}{pxsys}{10.9091}{184} 
\glyphat{512.327}{166.458}{NewPXMI}{10.9091}{56} 
\wordat{79.370}{152.367}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\wordat{90.884}{152.367}{zpl-Regular-lf-t1}{10.9090}{24.6426}{these}
\wordat{118.210}{152.367}{zpl-Regular-lf-t1}{10.9090}{33.3770}{indices}
\wordat{154.271}{152.367}{zpl-Regular-lf-t1}{10.9090}{23.0068}{form}
\wordat{179.961}{152.367}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{187.990}{152.367}{zpl-Regular-lf-t1}{10.9090}{56.1701}{progression}
\wordat{246.843}{152.367}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{258.924}{152.367}{zpl-Regular-lf-t1}{10.9090}{19.3933}{step}
\glyphat{281.332}{152.367}{NewPXMI}{10.9091}{63} 
\glyphat{287.730}{156.327}{NewPXMI}{7.9701}{58} 
\wordat{294.888}{152.367}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{306.905}{152.367}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{324.577}{152.367}{zpl-Regular-lf-t1}{10.9090}{18.5487}{first}
\wordat{345.809}{152.367}{zpl-Regular-lf-t1}{10.9090}{28.2240}{block.}
}
\layer{
\wordat{377.956}{152.367}{zpl-Regular-lf-t1}{10.9090}{11.6210}{Its}
\wordat{392.261}{152.367}{zpl-Regular-lf-t1}{10.9090}{35.0876}{residue}
\glyphat{430.026}{152.367}{pxsys}{10.9091}{0} 
\glyphat{437.651}{152.367}{NewPXMI}{10.9091}{51} 
\wordat{446.466}{152.367}{zpl-Regular-lf-t1}{10.9090}{22.2545}{mod}
\glyphat{472.081}{152.367}{NewPXMI}{10.9091}{63} 
\glyphat{478.474}{156.327}{NewPXMI}{7.9701}{58} 
\wordat{485.631}{152.367}{zpl-Regular-lf-t1}{10.9090}{30.2767}{makes}
\wordat{79.370}{138.276}{zpl-Regular-lf-t1}{10.9090}{6.8521}{it}
\wordat{88.954}{138.276}{zpl-Regular-lf-t1}{10.9090}{52.7176}{admissible}
\wordat{144.404}{138.276}{zpl-Regular-lf-t1}{10.9090}{9.6951}{in}
\wordat{156.831}{138.276}{zpl-Regular-lf-t1}{10.9090}{15.5699}{the}
\wordat{175.132}{138.276}{zpl-Regular-lf-t1}{10.9090}{26.5198}{sense}
\wordat{204.384}{138.276}{zpl-Regular-lf-t1}{10.9090}{9.7617}{of}
\wordat{216.970}{138.276}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{220.603}{138.276}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.1}
\wordat{239.694}{138.276}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{243.327}{138.276}{zpl-Regular-lf-t1}{10.9090}{2.7764}{.}
\wordat{250.057}{138.276}{zpl-Regular-lf-t1}{10.9090}{12.0716}{Its}
\wordat{264.860}{138.276}{zpl-Regular-lf-t1}{10.9090}{31.4396}{length}
\glyphat{299.252}{138.276}{NewPXMI}{10.9091}{29} 
\wordat{311.149}{138.276}{zpl-Regular-lf-t1}{10.9090}{7.9404}{is}
\wordat{321.821}{138.276}{zpl-Regular-lf-t1}{10.9090}{9.1731}{at}
\wordat{333.726}{138.276}{zpl-Regular-lf-t1}{10.9090}{22.2776}{least}
\glyphat{358.732}{138.276}{pxsys}{10.9091}{98} 
\glyphat{364.187}{138.276}{NewPXMI}{10.9091}{33} 
\glyphat{370.361}{138.276}{pxsys}{10.9091}{157} 
\glyphat{375.968}{138.276}{NewPXMI}{10.9091}{63} 
\glyphat{382.367}{142.236}{NewPXMI}{7.9701}{58} 
\glyphat{386.842}{138.276}{pxsys}{10.9091}{99} 
\wordat{391.751}{138.276}{zpl-Regular-lf-t1}{10.9090}{2.7764}{.}
\wordat{398.481}{138.276}{zpl-Regular-lf-t1}{10.9090}{12.9601}{By}
\wordat{414.177}{138.276}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{417.810}{138.276}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.6}
\wordat{436.901}{138.276}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{440.533}{138.276}{zpl-Regular-lf-t1}{10.9090}{2.7764}{,}
\wordat{446.041}{138.276}{zpl-Regular-lf-t1}{10.9090}{18.8015}{and}
\wordat{467.575}{138.276}{zpl-Regular-lf-t1}{10.9090}{38.6693}{trivially}
\wordat{508.976}{138.276}{zpl-Regular-lf-t1}{10.9090}{6.9298}{if}
\glyphat{79.588}{124.185}{NewPXMI}{10.9091}{29} 
\glyphat{91.784}{124.185}{pxmiaX}{10.9091}{61} 
\wordat{102.115}{124.185}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{107.570}{124.185}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{232.370}{110.094}{NewPXMI}{10.9091}{33} 
\glyphat{241.577}{110.094}{pxsys}{10.9091}{20} 
\glyphat{252.890}{110.094}{NewPXMI}{10.9091}{63} 
\glyphat{259.284}{114.600}{NewPXMI}{7.9701}{58} 
\glyphat{263.759}{110.094}{pxsys}{10.9091}{185} 
\glyphat{267.752}{110.094}{NewPXMI}{10.9091}{29} 
\glyphat{279.337}{110.094}{pxsys}{10.9091}{184} 
\wordat{289.057}{110.094}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{294.512}{110.094}{pxsys}{10.9091}{186} 
\glyphat{301.319}{110.094}{pxsys}{10.9091}{28} 
\glyphat{312.421}{108.377}{NewPXMI}{7.9701}{58} 
\glyphat{320.254}{110.094}{NewPXMI}{10.9091}{63} 
\glyphat{326.653}{114.599}{NewPXMI}{7.9701}{58} 
\glyphat{331.346}{110.094}{NewPXMI}{10.9091}{32} 
\glyphat{339.124}{110.094}{pxsys}{10.9091}{185} 
\glyphat{343.117}{110.094}{NewPXMI}{10.9091}{45} 
\glyphat{351.779}{110.094}{pxsys}{10.9091}{186} 
\wordat{355.553}{114.599}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{360.211}{110.094}{NewPXMI}{10.9091}{149} 
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(114.230,761.232){\rule{37.080bp}{0.644bp}}
\put(188.689,451.845){\rule{38.014bp}{0.644bp}}
\put(266.896,400.629){\rule{61.343bp}{0.644bp}}
\put(343.988,400.629){\rule{5.989bp}{0.644bp}}
\put(200.454,341.791){\rule{54.941bp}{0.644bp}}
\put(291.573,349.310){\rule{9.753bp}{0.638bp}}
\put(304.339,341.791){\rule{43.782bp}{0.644bp}}
\put(435.179,349.310){\rule{9.753bp}{0.638bp}}
\put(506.153,275.550){\rule{9.753bp}{0.638bp}}
\put(335.065,233.277){\rule{9.753bp}{0.638bp}}
}

\pdfbookmark[1]{15 Repeated blocks and the first return}{heading15}
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(404.231,748.131){\hyperlink{sheet37}{\linkarea{\rule{21.084bp}{12.335bp}}}}
\put(202.919,663.585){\hyperlink{sheet37}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(113.441,306.991){\hyperlink{sheet48}{\linkarea{\rule{7.447bp}{9.602bp}}}}
\put(162.362,278.989){\hyperlink{sheet48}{\linkarea{\rule{7.447bp}{9.422bp}}}}
\put(218.902,278.989){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.689bp}}}}
\put(233.291,264.898){\hyperlink{sheet48}{\linkarea{\rule{7.447bp}{9.421bp}}}}
\put(403.586,236.716){\hyperlink{sheet48}{\linkarea{\rule{7.448bp}{9.421bp}}}}
\put(219.607,134.913){\hyperlink{sheet35}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(416.814,134.913){\hyperlink{sheet37}{\linkarea{\rule{21.083bp}{12.334bp}}}}
}}
\finishsheet
\startsheet{39}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{39}
\wordat{79.370}{751.561}{zpl-Regular-lf-t1}{10.9090}{23.9794}{Here}
\wordat{106.082}{751.561}{zpl-Regular-lf-t1}{10.9090}{13.9706}{we}
\wordat{122.785}{751.561}{zpl-Regular-lf-t1}{10.9090}{16.5277}{use}
\glyphat{142.267}{751.561}{NewPXMI}{10.9091}{32} 
\glyphat{150.045}{751.561}{pxsys}{10.9091}{185} 
\glyphat{154.038}{751.561}{NewPXMI}{10.9091}{45} 
\glyphat{162.700}{751.561}{pxsys}{10.9091}{186} 
\glyphat{169.518}{751.561}{pxsys}{10.9091}{21} 
\wordat{180.503}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{185.958}{751.561}{pxsys}{10.9091}{157} 
\wordat{191.238}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{196.692}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7436}{.}
\wordat{203.386}{751.561}{zpl-Regular-lf-t1}{10.9090}{35.0417}{Section}
\wordat{241.161}{751.561}{zpl-Regular-lf-t1}{10.9090}{10.9745}{12}
\wordat{254.868}{751.561}{zpl-Regular-lf-t1}{10.9090}{24.9781}{gives}
\wordat{282.579}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.3863}{the}
\wordat{300.698}{751.561}{zpl-Regular-lf-t1}{10.9090}{54.7081}{elementary}
\wordat{358.139}{751.561}{zpl-Regular-lf-t1}{10.9090}{40.5290}{estimate}
\glyphat{401.397}{751.561}{NewPXMI_gnu}{10.9091}{27} 
\glyphat{408.641}{751.561}{pxsys}{10.9091}{185} 
\glyphat{412.742}{751.561}{NewPXMI}{10.9091}{73} 
\glyphat{418.132}{751.561}{pxsys}{10.9091}{186} 
\glyphat{424.939}{751.561}{pxsys}{10.9091}{29} 
\glyphat{439.175}{751.561}{NewPXMI}{10.9091}{73} 
\glyphat{444.564}{751.561}{pxsys}{10.9091}{157} 
\wordat{449.844}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{467.190}{751.561}{NewPXMI}{10.9091}{73} 
\wordat{475.308}{751.561}{zpl-Regular-lf-t1}{10.9090}{13.8170}{for}
\wordat{491.858}{751.561}{zpl-Regular-lf-t1}{10.9090}{24.0453}{large}
\glyphat{79.697}{737.470}{NewPXMI}{10.9091}{73} 
\wordat{85.086}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{91.584}{737.470}{zpl-Regular-lf-t1}{10.9090}{28.5526}{hence}
\glyphat{123.756}{737.470}{NewPXMI_gnu}{10.9091}{39} 
\glyphat{130.749}{737.470}{pxsys}{10.9091}{185} 
\glyphat{134.851}{737.470}{NewPXMI}{10.9091}{73} 
\glyphat{140.240}{737.470}{pxsys}{10.9091}{186} 
\glyphat{148.138}{737.470}{pxsys}{10.9091}{21} 
\glyphat{160.214}{737.470}{pxsys}{10.9091}{185} 
\glyphat{163.989}{737.470}{NewPXMI_gnu}{10.9091}{27} 
\glyphat{171.232}{737.470}{pxsys}{10.9091}{185} 
\glyphat{175.334}{737.470}{NewPXMI}{10.9091}{73} 
\glyphat{180.723}{737.470}{pxsys}{10.9091}{186} 
\glyphat{187.356}{737.470}{pxsys}{10.9091}{0} 
\glyphat{197.519}{745.841}{pxsys}{10.9091}{112} 
\glyphat{205.919}{737.470}{NewPXMI}{10.9091}{73} 
\glyphat{211.308}{737.470}{pxsys}{10.9091}{186} 
\wordat{216.904}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{234.239}{737.470}{NewPXMI}{10.9091}{73} 
\glyphat{239.628}{737.470}{pxsys}{10.9091}{157} 
\wordat{244.908}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{254.486}{737.470}{pxsys}{10.9091}{29} 
\glyphat{269.803}{737.470}{NewPXMI}{10.9091}{73} 
\wordat{275.196}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{284.276}{737.470}{zpl-Regular-lf-t1}{10.9090}{28.3523}{There}
\wordat{316.144}{737.470}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{327.617}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{336.696}{737.470}{zpl-Regular-lf-t1}{10.9090}{29.4761}{prime}
\glyphat{370.011}{737.470}{NewPXMI}{10.9091}{63} 
\glyphat{380.135}{737.470}{pxsys}{10.9091}{28} 
\wordat{395.124}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{410.320}{737.470}{pxsys}{10.9091}{185} 
\wordat{414.095}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{419.876}{737.470}{NewPXMI}{10.9091}{51} 
\glyphat{425.658}{737.470}{pxsys}{10.9091}{186} 
\wordat{432.948}{737.470}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{459.575}{737.470}{NewPXMI}{10.9091}{63} 
\put(469.693,737.470){\scalebox{0.9998}{$\nmid$}}
\glyphat{478.923}{737.470}{NewPXMI}{10.9091}{51} 
\wordat{484.710}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{491.208}{737.470}{zpl-Regular-lf-t1}{10.9090}{24.7025}{since}
\wordat{79.370}{723.379}{zpl-Regular-lf-t1}{10.9090}{47.7382}{otherwise}
\wordat{129.835}{723.379}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{147.181}{723.379}{NewPXMI}{10.9091}{51} 
\glyphat{155.985}{723.379}{pxsys}{10.9091}{21} 
\glyphat{167.079}{723.379}{NewPXMI_gnu}{10.9091}{39} 
\glyphat{174.072}{723.379}{pxsys}{10.9091}{185} 
\glyphat{178.065}{723.379}{NewPXMI}{10.9091}{24} 
\wordat{187.817}{723.379}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{203.014}{723.379}{pxsys}{10.9091}{185} 
\wordat{206.788}{723.379}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{212.570}{723.379}{NewPXMI}{10.9091}{51} 
\glyphat{218.352}{723.379}{pxsys}{10.9091}{186} 
\glyphat{222.126}{723.379}{pxsys}{10.9091}{186} 
\glyphat{229.163}{723.379}{NewPXMI_gnu}{10.9091}{55} 
\wordat{239.723}{723.379}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{257.068}{723.379}{NewPXMI}{10.9091}{51} 
\wordat{265.577}{723.379}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{282.039}{723.379}{zpl-Regular-lf-t1}{10.9090}{5.4546}{a}
\wordat{290.221}{723.379}{zpl-Regular-lf-t1}{10.9090}{53.1055}{sufficiently}
\wordat{346.054}{723.379}{zpl-Regular-lf-t1}{10.9090}{23.9019}{large}
\wordat{372.683}{723.379}{zpl-Regular-lf-t1}{10.9090}{40.6037}{absolute}
\glyphat{416.232}{723.379}{NewPXMI}{10.9091}{24} 
\wordat{424.163}{723.379}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
}
\layer{
\wordat{430.828}{723.379}{zpl-Regular-lf-t1}{10.9090}{66.6764}{Consequently}
\glyphat{204.452}{700.570}{NewPXMI}{10.9091}{33} 
\glyphat{213.659}{700.570}{pxsys}{10.9091}{28} 
\glyphat{224.758}{698.853}{NewPXMI}{7.9701}{58} 
\glyphat{232.263}{700.570}{pxsys}{10.9091}{185} 
\wordat{236.038}{700.570}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{251.234}{700.570}{pxsys}{10.9091}{185} 
\wordat{255.008}{700.570}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{260.790}{700.570}{NewPXMI}{10.9091}{51} 
\glyphat{266.572}{700.570}{pxsys}{10.9091}{186} 
\glyphat{270.347}{700.570}{pxsys}{10.9091}{186} 
\glyphat{274.520}{705.075}{NewPXMI}{7.9701}{58} 
\glyphat{279.213}{700.570}{NewPXMI}{10.9091}{32} 
\glyphat{286.991}{700.570}{pxsys}{10.9091}{185} 
\glyphat{290.984}{700.570}{NewPXMI}{10.9091}{45} 
\glyphat{299.646}{700.570}{pxsys}{10.9091}{186} 
\wordat{303.420}{705.075}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{329.722}{700.570}{pxsys}{10.9091}{185} 
\glyphat{333.715}{700.570}{NewPXMI}{10.9091}{60} 
\glyphat{345.169}{700.570}{pxsys}{10.9091}{184} 
\glyphat{355.107}{700.570}{NewPXMI}{10.9091}{33} 
\glyphat{364.315}{700.570}{pxsys}{10.9091}{20} 
\glyphat{375.518}{700.570}{NewPXMI}{10.9091}{45} 
\glyphat{384.180}{700.570}{pxsys}{10.9091}{186} 
\glyphat{388.129}{700.570}{NewPXMI}{10.9091}{149} 
\wordat{490.642}{700.570}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(15.4)}
\wordat{79.370}{677.761}{zpl-Regular-lf-t1}{10.9090}{23.8909}{Only}
\wordat{105.988}{677.761}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{124.010}{677.761}{zpl-Regular-lf-t1}{10.9090}{18.9273}{first}
\wordat{145.665}{677.761}{zpl-Regular-lf-t1}{10.9090}{26.0728}{block}
\wordat{174.465}{677.761}{zpl-Regular-lf-t1}{10.9090}{28.0909}{needs}
\wordat{205.283}{677.761}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\wordat{217.414}{677.761}{zpl-Regular-lf-t1}{10.9090}{11.5746}{lie}
\wordat{231.716}{677.761}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\glyphat{243.967}{677.761}{pxsys}{10.9091}{187} 
\wordat{247.785}{677.761}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{253.567}{677.761}{NewPXMI}{10.9091}{150} 
\glyphat{258.552}{677.761}{NewPXMI}{10.9091}{45} 
\glyphat{267.214}{677.761}{pxsys}{10.9091}{188} 
\wordat{271.032}{677.761}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{277.697}{677.761}{zpl-Regular-lf-t1}{10.9090}{7.3091}{If}
\wordat{287.734}{677.761}{zpl-Regular-lf-t1}{10.9090}{21.8946}{both}
\wordat{312.356}{677.761}{zpl-Regular-lf-t1}{10.9090}{30.8073}{blocks}
\wordat{345.890}{677.761}{zpl-Regular-lf-t1}{10.9090}{15.3491}{do,}
\wordat{363.967}{677.761}{zpl-Regular-lf-t1}{10.9090}{21.6436}{then}
\glyphat{388.665}{677.761}{NewPXMI}{10.9091}{51} 
\glyphat{397.468}{677.761}{pxsys}{10.9091}{20} 
\glyphat{408.672}{677.761}{NewPXMI}{10.9091}{45} 
\wordat{417.334}{677.761}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{422.788}{677.761}{zpl-Regular-lf-t1}{10.9090}{30.9928}{giving}
\wordat{456.508}{677.761}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{460.141}{677.761}{zpl-Regular-lf-t1}{10.9090}{19.0909}{15.1}
\wordat{479.232}{677.761}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\wordat{79.370}{653.085}{zpl-Bold-lf-t1}{10.9090}{21.8182}{15.2.}
\wordat{106.643}{653.085}{zpl-Bold-lf-t1}{10.9090}{50.4000}{Necessary}
\wordat{159.770}{653.085}{zpl-Bold-lf-t1}{10.9090}{55.7346}{divisibility}
\wordat{218.232}{653.085}{zpl-Bold-lf-t1}{10.9090}{14.4436}{for}
\wordat{235.403}{653.085}{zpl-Bold-lf-t1}{10.9090}{5.4545}{a}
\wordat{243.585}{653.085}{zpl-Bold-lf-t1}{10.9090}{31.1782}{return}
\wordat{277.490}{653.085}{zpl-Bold-lf-t1}{10.9090}{10.3091}{of}
\wordat{290.527}{653.085}{zpl-Bold-lf-t1}{10.9090}{15.9709}{the}
\wordat{309.225}{653.085}{zpl-Bold-lf-t1}{10.9090}{30.2836}{initial}
\wordat{342.236}{653.085}{zpl-Bold-lf-t1}{10.9090}{27.8727}{block}
\wordat{79.370}{635.009}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{98.542}{635.009}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{106.888}{635.009}{zpl-Regular-lf-t1}{10.9090}{31.1008}{return}
\wordat{140.770}{635.009}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{153.333}{635.009}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{171.715}{635.009}{zpl-Regular-lf-t1}{10.9090}{28.6194}{initial}
\wordat{203.128}{635.009}{zpl-Regular-lf-t1}{10.9090}{26.5942}{block}
\wordat{232.504}{635.009}{zpl-Regular-lf-t1}{10.9090}{13.6754}{set}
\glyphat{249.181}{635.009}{NewPXMI}{10.9091}{60} 
\glyphat{261.323}{635.009}{pxmiaX}{10.9091}{61} 
\wordat{271.730}{635.009}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{277.187}{635.009}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{282.987}{635.009}{NewPXMI}{10.9091}{45} 
\glyphat{294.758}{635.009}{pxmiaX}{10.9091}{61} 
\glyphat{305.383}{635.009}{NewPXMI}{10.9091}{33} 
\glyphat{314.667}{635.009}{pxmiaX}{10.9091}{61} 
\glyphat{325.402}{635.009}{NewPXMI}{10.9091}{35} 
\wordat{337.617}{635.009}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{359.568}{635.009}{NewPXMI}{10.9091}{51} 
\glyphat{368.459}{635.009}{pxmiaX}{10.9091}{61} 
\glyphat{378.975}{635.009}{NewPXMI}{10.9091}{67} 
\wordat{383.265}{635.009}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{390.153}{635.009}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{411.573}{635.009}{zpl-Regular-lf-t1}{10.9090}{25.4369}{same}
\wordat{439.792}{635.009}{zpl-Regular-lf-t1}{10.9090}{48.0031}{argument}
\wordat{490.588}{635.009}{zpl-Regular-lf-t1}{10.9090}{25.3146}{gives}
\glyphat{79.370}{620.918}{pxsys}{10.9091}{98} 
\glyphat{84.934}{620.918}{NewPXMI}{10.9091}{35} 
\glyphat{94.359}{620.918}{pxsys}{10.9091}{157} 
\glyphat{99.966}{620.918}{NewPXMI}{10.9091}{63} 
\glyphat{106.365}{624.878}{NewPXMI}{7.9701}{58} 
\glyphat{110.840}{620.918}{pxsys}{10.9091}{99} 
\glyphat{118.782}{620.918}{pxsys}{10.9091}{20} 
\glyphat{129.985}{620.918}{NewPXMI}{10.9091}{24} 
\glyphat{137.874}{619.201}{NewPXMI}{7.9701}{58} 
\glyphat{142.567}{620.918}{NewPXMI}{10.9091}{32} 
\glyphat{150.345}{620.918}{pxsys}{10.9091}{185} 
}
\layer{
\glyphat{154.447}{620.918}{NewPXMI}{10.9091}{35} 
\glyphat{163.872}{620.918}{pxsys}{10.9091}{186} 
\wordat{167.647}{624.878}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{174.593}{620.918}{zpl-Regular-lf-t1}{10.9090}{46.4414}{whenever}
\glyphat{223.824}{620.918}{NewPXMI}{10.9091}{63} 
\glyphat{230.223}{624.878}{NewPXMI}{7.9701}{58} 
\put(237.728,620.918){\scalebox{0.9998}{$\nmid$}}
\glyphat{245.649}{620.918}{NewPXMI}{10.9091}{67} 
\wordat{249.933}{620.918}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{256.454}{620.918}{zpl-Regular-lf-t1}{10.9090}{12.8505}{As}
\glyphat{271.987}{620.918}{NewPXMI}{10.9091}{32} 
\glyphat{279.765}{620.918}{pxsys}{10.9091}{185} 
\glyphat{283.867}{620.918}{NewPXMI}{10.9091}{35} 
\glyphat{293.292}{620.918}{pxsys}{10.9091}{186} 
\glyphat{300.100}{620.918}{pxsys}{10.9091}{21} 
\wordat{311.085}{620.918}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{316.540}{620.918}{pxsys}{10.9091}{157} 
\wordat{321.820}{620.918}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{327.270}{620.918}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{332.455}{620.918}{zpl-Regular-lf-t1}{10.9090}{42.4536}{choosing}
\glyphat{377.702}{620.918}{NewPXMI}{10.9091}{50} 
\glyphat{382.868}{619.201}{NewPXMI}{7.9701}{58} 
\glyphat{390.602}{620.918}{NewPXMI_gnu}{10.9091}{55} 
\wordat{401.173}{620.918}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{409.088}{620.918}{zpl-Regular-lf-t1}{10.9090}{52.0434}{sufficiently}
\wordat{463.590}{620.918}{zpl-Regular-lf-t1}{10.9090}{25.5406}{small}
\wordat{491.590}{620.918}{zpl-Regular-lf-t1}{10.9090}{24.3112}{gives}
\wordat{79.370}{606.827}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{97.392}{606.827}{zpl-Regular-lf-t1}{10.9090}{46.8873}{necessary}
\wordat{147.006}{606.827}{zpl-Regular-lf-t1}{10.9090}{46.0255}{condition}
\glyphat{272.263}{602.754}{txexs}{11.4873}{214} 
\glyphat{246.744}{576.322}{NewPXMI}{7.9701}{63} 
\glyphat{251.128}{576.322}{pxsys}{7.9701}{20} 
\glyphat{257.177}{576.322}{NewPXMI}{7.9701}{50} 
\glyphat{260.964}{574.883}{NewPXMI}{6.0772}{58} 
\glyphat{264.734}{576.322}{NewPXMI}{7.9701}{35} 
\wordat{271.620}{578.625}{zpl-Regular-lf-t1}{6.0800}{3.0386}{1}
\glyphat{274.659}{578.625}{pxsys}{6.0772}{157} 
\glyphat{277.904}{578.625}{NewPXMI}{6.0772}{58} 
\glyphat{281.434}{576.322}{pxsys}{7.9701}{157} 
\glyphat{285.451}{576.322}{NewPXMI}{7.9701}{32} 
\glyphat{291.134}{576.322}{pxsys}{7.9701}{185} 
\glyphat{294.130}{576.322}{NewPXMI}{7.9701}{35} 
\glyphat{301.017}{576.322}{pxsys}{7.9701}{186} 
\wordat{303.774}{578.625}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{306.813}{578.625}{pxsys}{6.0772}{157} 
\glyphat{310.058}{578.625}{NewPXMI}{6.0772}{58} 
\glyphat{315.734}{590.994}{NewPXMI}{10.9091}{63} 
\glyphat{322.133}{595.500}{NewPXMI}{7.9701}{58} 
\glyphat{332.366}{590.994}{pxsys}{10.9091}{106} 
\glyphat{341.399}{590.994}{NewPXMI}{10.9091}{67} 
\glyphat{345.861}{590.994}{NewPXMI}{10.9091}{149} 
\wordat{490.635}{590.994}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(15.5)}
\wordat{79.032}{558.309}{zpl-Regular-lf-t1}{10.9090}{32.9237}{Taking}
\wordat{114.683}{558.309}{zpl-Regular-lf-t1}{10.9090}{52.2982}{logarithms}
\wordat{169.708}{558.309}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{190.905}{558.309}{zpl-Regular-lf-t1}{10.9090}{26.7927}{using}
\glyphat{220.534}{558.309}{NewPXMI_gnu}{10.9091}{39} 
\glyphat{227.527}{558.309}{pxsys}{10.9091}{185} 
\glyphat{231.628}{558.309}{NewPXMI}{10.9091}{73} 
\glyphat{237.018}{558.309}{pxsys}{10.9091}{186} 
\glyphat{243.825}{558.309}{pxsys}{10.9091}{29} 
\glyphat{258.050}{558.309}{NewPXMI}{10.9091}{73} 
\wordat{266.167}{558.309}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\wordat{293.712}{558.309}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{311.734}{558.309}{zpl-Regular-lf-t1}{10.9090}{27.0545}{lower}
\wordat{341.516}{558.309}{zpl-Regular-lf-t1}{10.9090}{31.5818}{bound}
\wordat{375.825}{558.309}{zpl-Regular-lf-t1}{10.9090}{9.5237}{in}
\wordat{388.076}{558.309}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{391.708}{558.309}{zpl-Regular-lf-t1}{10.9090}{19.0909}{15.2}
\wordat{410.799}{558.309}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{417.159}{558.309}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{433.621}{558.309}{zpl-Regular-lf-t1}{10.9090}{26.6073}{every}
\wordat{462.956}{558.309}{zpl-Regular-lf-t1}{10.9090}{22.3964}{such}
\glyphat{488.188}{558.309}{NewPXMI}{10.9091}{67} 
\wordat{492.476}{558.309}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{533.633}{zpl-Bold-lf-t1}{10.9090}{21.8182}{15.3.}
\wordat{106.643}{533.633}{zpl-Bold-lf-t1}{10.9090}{15.1527}{An}
\wordat{124.523}{533.633}{zpl-Bold-lf-t1}{10.9090}{56.2473}{elementary}
\wordat{183.497}{533.633}{zpl-Bold-lf-t1}{10.9090}{62.0728}{construction}
\wordat{248.297}{533.633}{zpl-Bold-lf-t1}{10.9090}{10.3091}{of}
\wordat{261.334}{533.633}{zpl-Bold-lf-t1}{10.9090}{5.4546}{a}
\wordat{269.516}{533.633}{zpl-Bold-lf-t1}{10.9090}{31.1783}{return}
\wordat{78.825}{515.557}{zpl-Regular-lf-t1}{10.9090}{15.4255}{We}
\wordat{96.978}{515.557}{zpl-Regular-lf-t1}{10.9090}{27.5018}{prove}
\wordat{127.207}{515.557}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{145.229}{515.557}{zpl-Regular-lf-t1}{10.9090}{35.3346}{explicit}
\wordat{183.290}{515.557}{zpl-Regular-lf-t1}{10.9090}{31.5818}{bound}
\wordat{194.462}{492.748}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{211.262}{492.748}{NewPXMI}{10.9091}{41} 
\glyphat{217.013}{491.031}{NewPXMI}{7.9701}{58} 
\glyphat{221.488}{492.748}{pxsys}{10.9091}{185} 
\glyphat{225.590}{492.748}{NewPXMI}{10.9091}{35} 
\glyphat{235.015}{492.748}{pxsys}{10.9091}{186} 
\glyphat{241.823}{492.748}{pxsys}{10.9091}{20} 
\wordat{252.808}{492.748}{zpl-Regular-lf-t1}{10.9090}{10.9091}{40}
\glyphat{263.717}{492.748}{pxsys}{10.9091}{185} 
\wordat{267.492}{492.748}{zpl-Regular-lf-t1}{10.9090}{21.8182}{1026}
\glyphat{289.855}{492.748}{NewPXMI}{10.9091}{58} 
\glyphat{297.721}{492.748}{pxsys}{10.9091}{184} 
}
\layer{
\wordat{307.441}{492.748}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{312.895}{492.748}{pxsys}{10.9091}{186} 
\glyphat{316.997}{492.748}{NewPXMI}{10.9091}{35} 
\wordat{326.422}{497.254}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{330.407}{497.254}{pxsys}{7.9701}{157} 
\glyphat{334.663}{497.254}{NewPXMI}{7.9701}{58} 
\glyphat{360.957}{492.748}{pxsys}{10.9091}{185} 
\glyphat{365.059}{492.748}{NewPXMI}{10.9091}{35} 
\glyphat{377.517}{492.748}{pxsys}{10.9091}{21} 
\wordat{388.502}{492.748}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{393.957}{492.748}{pxsys}{10.9091}{186} 
\glyphat{397.906}{492.748}{NewPXMI}{10.9091}{149} 
\wordat{490.644}{492.748}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(15.6)}
\wordat{79.032}{469.940}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{100.021}{469.940}{zpl-Regular-lf-t1}{10.9090}{40.5273}{constant}
\wordat{143.276}{469.940}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{153.803}{469.940}{zpl-Regular-lf-t1}{10.9090}{27.2727}{82120}
\wordat{183.803}{469.940}{zpl-Regular-lf-t1}{10.9090}{27.0218}{when}
\glyphat{214.097}{469.940}{NewPXMI}{10.9091}{58} 
\glyphat{222.574}{469.940}{pxmiaX}{10.9091}{61} 
\wordat{232.905}{469.940}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{238.359}{469.940}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{444.641}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.963}{444.641}{zpl-Italic-lf-t1}{10.9090}{44.6291}{Candidate}
\wordat{158.319}{444.641}{zpl-Italic-lf-t1}{10.9090}{26.4764}{shifts.}
\wordat{190.250}{444.641}{zpl-Regular-lf-t1}{10.9090}{14.5091}{Set}
\glyphat{83.375}{420.183}{NewPXMI}{10.9091}{72} 
\glyphat{92.408}{420.183}{pxmiaX}{10.9091}{61} 
\wordat{102.739}{420.183}{zpl-Regular-lf-t1}{10.9090}{10.9091}{20}
\glyphat{113.648}{420.183}{pxsys}{10.9091}{185} 
\glyphat{117.422}{420.183}{pxsys}{10.9091}{98} 
\glyphat{122.986}{420.183}{NewPXMI}{10.9091}{35} 
\wordat{132.406}{424.689}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{136.391}{424.689}{pxsys}{7.9701}{157} 
\glyphat{140.647}{424.689}{NewPXMI}{7.9701}{58} 
\glyphat{145.123}{420.183}{pxsys}{10.9091}{99} 
\glyphat{152.454}{420.183}{pxsys}{10.9091}{184} 
\wordat{162.174}{420.183}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{167.628}{420.183}{pxsys}{10.9091}{186} 
\glyphat{171.730}{420.183}{NewPXMI}{10.9091}{150} 
\glyphat{187.516}{420.183}{NewPXMI}{10.9091}{38} 
\glyphat{199.690}{420.183}{pxmiaX}{10.9091}{61} 
\glyphat{210.017}{431.943}{txexs}{11.4873}{214} 
\glyphat{210.432}{407.441}{NewPXMI}{7.9701}{63} 
\glyphat{214.815}{407.441}{pxsys}{7.9701}{20} 
\glyphat{221.024}{407.441}{NewPXMI}{7.9701}{72} 
\glyphat{227.730}{420.183}{NewPXMI}{10.9091}{63} 
\glyphat{234.128}{424.688}{NewPXMI}{7.9701}{58} 
\glyphat{238.931}{420.183}{NewPXMI}{10.9091}{150} 
\glyphat{247.156}{420.183}{NewPXMI}{10.9091}{34} 
\glyphat{261.142}{420.183}{pxmiaX}{10.9091}{61} 
\glyphat{271.472}{429.551}{txexs}{11.4873}{6} 
\glyphat{276.065}{420.183}{NewPXMI}{10.9091}{52} 
\wordat{281.072}{424.688}{zpl-Regular-lf-t1}{7.9700}{15.9402}{1024}
\glyphat{297.411}{424.688}{NewPXMI}{7.9701}{58} 
\glyphat{301.786}{424.688}{NewPXMI}{7.9701}{72} 
\glyphat{306.668}{429.551}{txexs}{11.4873}{7} 
\glyphat{313.079}{420.183}{NewPXMI}{10.9091}{150} 
\glyphat{328.864}{420.183}{NewPXMI}{10.9091}{40} 
\glyphat{338.279}{420.183}{pxmiaX}{10.9091}{61} 
\glyphat{348.610}{420.183}{pxsys}{10.9091}{102} 
\wordat{353.868}{420.183}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{362.355}{420.183}{pxsys}{10.9091}{20} 
\glyphat{373.668}{420.183}{NewPXMI}{10.9091}{56} 
\glyphat{380.279}{420.183}{pxsys}{10.9091}{20} 
\glyphat{391.581}{420.183}{NewPXMI}{10.9091}{35} 
\wordat{404.039}{420.183}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{411.435}{420.183}{NewPXMI}{10.9091}{53} 
\glyphat{414.865}{418.466}{NewPXMI}{7.9701}{58} 
\glyphat{419.340}{420.183}{pxsys}{10.9091}{185} 
\glyphat{423.442}{420.183}{NewPXMI}{10.9091}{56} 
\glyphat{427.020}{420.183}{pxsys}{10.9091}{186} 
\glyphat{433.827}{420.183}{pxmiaX}{10.9091}{61} 
\wordat{444.158}{420.183}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{449.613}{420.183}{pxsys}{10.9091}{103} 
\glyphat{455.198}{420.183}{NewPXMI}{10.9091}{150} 
\glyphat{471.082}{420.183}{NewPXMI}{10.9091}{39} 
\wordat{478.688}{418.547}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{486.201}{420.183}{pxmiaX}{10.9091}{61} 
\glyphat{496.532}{420.183}{pxsys}{10.9091}{106} 
\glyphat{499.805}{420.183}{NewPXMI}{10.9091}{40} 
\glyphat{506.197}{420.183}{pxsys}{10.9091}{106} 
\glyphat{509.535}{420.183}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{384.337}{zpl-Regular-lf-t1}{10.9090}{25.1031}{Then}
\wordat{108.143}{384.337}{zpl-Regular-lf-t1}{10.9090}{10.9091}{20}
\glyphat{123.863}{384.337}{pxsys}{10.9091}{20} 
\glyphat{137.172}{384.337}{NewPXMI}{10.9091}{72} 
\glyphat{147.972}{384.337}{pxsys}{10.9091}{20} 
\wordat{160.736}{384.337}{zpl-Regular-lf-t1}{10.9090}{10.9091}{40}
\glyphat{171.972}{384.337}{NewPXMI}{10.9091}{35} 
\wordat{181.399}{388.297}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{185.384}{388.297}{pxsys}{7.9701}{157} 
\glyphat{189.640}{388.297}{NewPXMI}{7.9701}{58} 
\wordat{198.123}{384.337}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{220.969}{384.337}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{231.234}{384.337}{pxsys}{10.9091}{20} 
\glyphat{244.216}{384.337}{NewPXMI}{10.9091}{39} 
\wordat{251.816}{382.701}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{261.108}{384.337}{pxsys}{10.9091}{20} 
\glyphat{274.199}{384.337}{NewPXMI}{10.9091}{35} 
}
\layer{
\glyphat{288.435}{384.337}{pxsys}{10.9091}{20} 
\glyphat{301.733}{384.337}{NewPXMI}{10.9091}{72} 
\glyphat{308.136}{388.297}{NewPXMI}{7.9701}{58} 
\glyphat{312.611}{384.337}{pxsys}{10.9091}{157} 
\wordat{317.891}{384.337}{zpl-Regular-lf-t1}{10.9090}{16.3637}{400}
\wordat{334.255}{384.337}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{344.815}{384.337}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{365.208}{384.337}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{375.473}{384.337}{pxsys}{10.9091}{20} 
\glyphat{388.455}{384.337}{NewPXMI}{10.9091}{60} 
\glyphat{402.517}{384.337}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{415.303}{384.337}{NewPXMI}{10.9091}{34} 
\wordat{430.265}{384.337}{zpl-Regular-lf-t1}{10.9090}{14.3764}{try}
\glyphat{448.755}{384.337}{NewPXMI}{10.9091}{67} 
\glyphat{457.853}{384.337}{pxmiaX}{10.9091}{61} 
\glyphat{470.071}{384.337}{NewPXMI}{10.9091}{38} 
\glyphat{479.213}{384.337}{pxsys}{10.9091}{185} 
\glyphat{483.206}{384.337}{NewPXMI}{10.9091}{60} 
\glyphat{495.370}{384.337}{pxsys}{10.9091}{184} 
\wordat{505.799}{384.337}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{511.253}{384.337}{pxsys}{10.9091}{186} 
\wordat{515.033}{384.337}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{79.370}{370.246}{zpl-Regular-lf-t1}{10.9090}{55.0133}{Divisibility}
\wordat{137.143}{370.246}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\glyphat{152.253}{370.246}{NewPXMI}{10.9091}{63} 
\glyphat{158.651}{374.206}{NewPXMI}{7.9701}{58} 
\wordat{165.891}{370.246}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{182.996}{370.246}{NewPXMI}{10.9091}{63} 
\glyphat{192.083}{370.246}{pxsys}{10.9091}{20} 
\glyphat{203.658}{370.246}{NewPXMI}{10.9091}{72} 
\wordat{212.424}{370.246}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{223.140}{370.246}{zpl-Regular-lf-t1}{10.9090}{51.8420}{preserved,}
\wordat{277.752}{370.246}{zpl-Regular-lf-t1}{10.9090}{10.7935}{so}
\wordat{291.316}{370.246}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{303.790}{370.246}{zpl-Regular-lf-t1}{10.9090}{48.3591}{particular}
\glyphat{356.551}{370.246}{NewPXMI}{10.9091}{53} 
\glyphat{359.982}{368.529}{NewPXMI}{7.9701}{58} 
\glyphat{364.457}{370.246}{pxsys}{10.9091}{185} 
\glyphat{368.559}{370.246}{NewPXMI}{10.9091}{56} 
\glyphat{374.581}{370.246}{pxsys}{10.9091}{184} 
\glyphat{384.432}{370.246}{NewPXMI}{10.9091}{67} 
\glyphat{388.719}{370.246}{pxsys}{10.9091}{186} 
\glyphat{395.581}{370.246}{pxmiaX}{10.9091}{61} 
\wordat{405.955}{370.246}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{414.179}{370.246}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{431.283}{370.246}{NewPXMI}{10.9091}{56} 
\glyphat{437.948}{370.246}{pxmiaX}{10.9091}{56} 
\glyphat{447.287}{370.246}{NewPXMI}{10.9091}{40} 
\wordat{456.445}{370.246}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{468.930}{370.246}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{487.290}{370.246}{zpl-Regular-lf-t1}{10.9090}{28.6194}{initial}
\wordat{79.370}{356.155}{zpl-Regular-lf-t1}{10.9090}{28.8000}{block.}
\wordat{112.108}{356.155}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\glyphat{131.221}{356.155}{NewPXMI}{10.9091}{63} 
\glyphat{140.483}{356.155}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{151.599}{356.155}{NewPXMI}{10.9091}{72} 
\wordat{160.326}{356.155}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{178.348}{356.155}{zpl-Regular-lf-t1}{10.9090}{47.8473}{forbidden}
\wordat{228.923}{356.155}{zpl-Regular-lf-t1}{10.9090}{50.6510}{conditions}
\wordat{282.301}{356.155}{zpl-Regular-lf-t1}{10.9090}{14.9891}{are}
\glyphat{233.250}{333.346}{NewPXMI}{10.9091}{63} 
\glyphat{239.649}{337.852}{NewPXMI}{7.9701}{58} 
\glyphat{247.154}{333.346}{pxsys}{10.9091}{106} 
\glyphat{253.678}{333.346}{NewPXMI}{10.9091}{56} 
\glyphat{259.678}{333.346}{pxsys}{10.9091}{184} 
\glyphat{269.507}{333.346}{NewPXMI}{10.9091}{38} 
\glyphat{281.070}{333.346}{pxsys}{10.9091}{184} 
\glyphat{290.910}{333.346}{NewPXMI}{10.9091}{38} 
\glyphat{300.270}{333.346}{NewPXMI}{10.9091}{60} 
\glyphat{309.630}{333.346}{NewPXMI}{10.9091}{150} 
\glyphat{336.532}{333.346}{NewPXMI}{10.9091}{56} 
\glyphat{343.143}{333.346}{pxsys}{10.9091}{50} 
\glyphat{352.874}{333.346}{NewPXMI}{10.9091}{40} 
\glyphat{359.441}{333.346}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{310.538}{zpl-Regular-lf-t1}{10.9090}{23.6804}{They}
\wordat{105.107}{310.538}{zpl-Regular-lf-t1}{10.9090}{19.7782}{give}
\wordat{127.291}{310.538}{zpl-Regular-lf-t1}{10.9090}{35.0662}{distinct}
\wordat{164.752}{310.538}{zpl-Regular-lf-t1}{10.9090}{31.9231}{classes}
\wordat{199.070}{310.538}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\glyphat{211.090}{310.538}{NewPXMI}{10.9091}{60} 
\wordat{223.155}{310.538}{zpl-Regular-lf-t1}{10.9090}{22.2546}{mod}
\glyphat{248.770}{310.538}{NewPXMI}{10.9091}{63} 
\glyphat{255.163}{314.498}{NewPXMI}{7.9701}{58} 
\wordat{259.639}{310.538}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{264.781}{310.538}{zpl-Regular-lf-t1}{10.9090}{23.7338}{since}
\glyphat{291.238}{310.538}{NewPXMI}{10.9091}{63} 
\put(300.265,310.538){\scalebox{0.9998}{$\nmid$}}
\glyphat{308.186}{310.538}{NewPXMI}{10.9091}{38} 
\wordat{319.727}{310.538}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{340.554}{310.538}{NewPXMI}{10.9091}{63} 
\glyphat{346.953}{314.498}{NewPXMI}{7.9701}{58} 
\glyphat{354.687}{310.538}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{365.585}{310.538}{NewPXMI}{10.9091}{35} 
\wordat{375.008}{310.538}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{381.508}{310.538}{zpl-Regular-lf-t1}{10.9090}{26.0323}{Write}
\glyphat{410.268}{310.538}{NewPXMI}{10.9091}{71} 
\glyphat{416.289}{308.901}{NewPXMI}{7.9701}{63} 
\glyphat{421.171}{310.538}{pxsys}{10.9091}{185} 
\glyphat{425.164}{310.538}{NewPXMI}{10.9091}{60} 
\glyphat{434.196}{310.538}{pxsys}{10.9091}{186} 
}
\layer{
\wordat{440.371}{310.538}{zpl-Regular-lf-t1}{10.9090}{13.4599}{for}
\wordat{456.226}{310.538}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{473.620}{310.538}{zpl-Regular-lf-t1}{10.9090}{42.5071}{indicator}
\wordat{79.370}{296.447}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{91.686}{296.447}{zpl-Regular-lf-t1}{10.9090}{22.7782}{their}
\wordat{117.192}{296.447}{zpl-Regular-lf-t1}{10.9090}{28.4073}{union}
\wordat{148.326}{296.447}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{169.850}{296.447}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{175.849}{294.810}{NewPXMI}{7.9701}{63} 
\glyphat{183.761}{296.447}{pxmiaX}{10.9091}{61} 
\glyphat{194.310}{296.447}{NewPXMI}{10.9091}{39} 
\wordat{201.911}{294.810}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{206.394}{296.447}{pxsys}{10.9091}{157} 
\glyphat{212.001}{296.447}{NewPXMI}{10.9091}{63} 
\glyphat{218.400}{300.407}{NewPXMI}{7.9701}{58} 
\wordat{225.603}{296.447}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{242.065}{296.447}{zpl-Regular-lf-t1}{10.9090}{11.3564}{its}
\wordat{256.148}{296.447}{zpl-Regular-lf-t1}{10.9090}{37.4073}{density.}
\wordat{79.370}{279.740}{zpl-Italic-lf-t1}{10.9090}{56.4376}{Intermediate}
\wordat{138.667}{279.740}{zpl-Italic-lf-t1}{10.9090}{33.0814}{primes.}
\wordat{177.201}{279.740}{zpl-Regular-lf-t1}{10.9090}{15.7562}{Let}
\glyphat{195.818}{279.740}{pxsys}{10.9091}{80} 
\glyphat{208.134}{279.740}{pxmiaX}{10.9091}{61} 
\glyphat{218.651}{279.740}{pxsys}{10.9091}{102} 
\glyphat{224.236}{279.740}{NewPXMI}{10.9091}{63} 
\wordat{233.443}{279.740}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{239.934}{279.740}{NewPXMI}{10.9091}{72} 
\glyphat{249.382}{279.740}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{260.465}{279.740}{NewPXMI}{10.9091}{63} 
\glyphat{269.673}{279.740}{pxsys}{10.9091}{20} 
\glyphat{281.389}{279.740}{NewPXMI}{10.9091}{72} 
\wordat{287.390}{283.700}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{291.774}{283.700}{NewPXMI}{7.9701}{58} 
\glyphat{296.249}{279.740}{pxsys}{10.9091}{103} 
\wordat{301.507}{279.740}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{307.074}{279.740}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{317.154}{279.740}{pxmiaX}{10.9091}{61} 
\glyphat{327.665}{287.786}{txexs}{11.4873}{205} 
\glyphat{337.188}{277.209}{NewPXMI}{7.9701}{63} 
\glyphat{341.572}{277.209}{pxsys}{7.9701}{50} 
\glyphat{346.385}{277.209}{pxsys}{7.9701}{80} 
\glyphat{355.676}{279.740}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{361.675}{278.104}{NewPXMI}{7.9701}{63} 
\wordat{369.418}{279.740}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{390.899}{279.740}{NewPXMI}{10.9091}{43} 
\glyphat{402.888}{279.740}{pxmiaX}{10.9091}{61} 
\glyphat{413.399}{287.786}{txexs}{11.4873}{206} 
\glyphat{424.493}{277.209}{NewPXMI}{7.9701}{63} 
\glyphat{428.877}{277.209}{pxsys}{7.9701}{50} 
\glyphat{433.690}{277.209}{pxsys}{7.9701}{80} 
\glyphat{440.835}{279.740}{pxsys}{10.9091}{185} 
\wordat{444.610}{279.740}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{452.562}{279.740}{pxsys}{10.9091}{0} 
\glyphat{462.686}{279.740}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{468.686}{278.104}{NewPXMI}{7.9701}{63} 
\glyphat{473.567}{279.740}{pxsys}{10.9091}{186} 
\wordat{477.342}{279.740}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{484.463}{279.740}{zpl-Regular-lf-t1}{10.9090}{12.9855}{By}
\wordat{500.309}{279.740}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{79.370}{264.538}{zpl-Regular-lf-t1}{10.9090}{55.2520}{elementary}
\wordat{137.349}{264.538}{zpl-Regular-lf-t1}{10.9090}{32.0872}{bound}
\glyphat{172.269}{264.538}{NewPXMI_gnu}{10.9091}{39} 
\glyphat{179.262}{264.538}{pxsys}{10.9091}{185} 
\glyphat{183.145}{264.538}{NewPXMI}{10.9091}{68} 
\glyphat{189.756}{264.538}{pxsys}{10.9091}{186} 
\glyphat{196.564}{264.538}{pxsys}{10.9091}{20} 
\wordat{207.549}{264.538}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{213.113}{264.538}{NewPXMI}{10.9091}{68} 
\wordat{222.445}{264.538}{zpl-Regular-lf-t1}{10.9090}{9.6760}{in}
\wordat{234.848}{264.538}{zpl-Regular-lf-t1}{10.9090}{35.3901}{Section}
\wordat{272.964}{264.538}{zpl-Regular-lf-t1}{10.9090}{11.0836}{12}
\wordat{284.048}{264.538}{zpl-Regular-lf-t1}{10.9090}{2.7709}{,}
\wordat{289.545}{264.538}{zpl-Regular-lf-t1}{10.9090}{33.1179}{dyadic}
\wordat{325.390}{264.538}{zpl-Regular-lf-t1}{10.9090}{55.8394}{summation}
\wordat{383.956}{264.538}{zpl-Regular-lf-t1}{10.9090}{25.2264}{gives}
\glyphat{411.908}{272.583}{txexs}{11.4873}{205} 
\glyphat{421.431}{262.007}{NewPXMI}{7.9701}{63} 
\glyphat{425.982}{262.007}{NewPXMI_gnu}{7.9701}{55} 
\glyphat{431.888}{262.007}{NewPXMI}{7.9701}{72} 
\glyphat{436.769}{264.538}{pxsys}{10.9091}{185} 
\wordat{440.544}{264.538}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{457.889}{264.538}{NewPXMI}{10.9091}{63} 
\glyphat{463.889}{264.538}{pxsys}{10.9091}{186} 
\glyphat{467.664}{264.538}{pxsys}{10.9091}{157} 
\glyphat{473.271}{264.538}{NewPXMI}{10.9091}{63} 
\wordat{479.267}{268.498}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{486.781}{264.538}{pxsys}{10.9091}{20} 
\wordat{497.767}{264.538}{zpl-Regular-lf-t1}{10.9090}{5.4546}{8}
\glyphat{503.221}{264.538}{pxsys}{10.9091}{157} 
\glyphat{509.047}{264.538}{NewPXMI}{10.9091}{72} 
\wordat{515.044}{264.538}{zpl-Regular-lf-t1}{10.9090}{2.7709}{.}
\wordat{79.370}{250.447}{zpl-Regular-lf-t1}{10.9090}{30.7200}{Hence}
\glyphat{134.794}{232.983}{NewPXMI_gnu}{10.9091}{23} 
\wordat{143.478}{232.983}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{161.030}{232.983}{NewPXMI}{10.9091}{72} 
\glyphat{170.063}{232.983}{pxsys}{10.9091}{20} 
\glyphat{181.267}{232.983}{NewPXMI}{10.9091}{39} 
\wordat{188.869}{231.347}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{193.898}{232.983}{NewPXMI}{10.9091}{72} 
\wordat{199.898}{237.489}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
}
\layer{
\glyphat{203.883}{237.489}{pxsys}{7.9701}{0} 
\glyphat{209.614}{237.489}{NewPXMI}{7.9701}{58} 
\glyphat{215.907}{244.743}{txexs}{11.4873}{213} 
\glyphat{216.204}{220.241}{NewPXMI}{7.9701}{63} 
\glyphat{220.755}{220.241}{NewPXMI_gnu}{7.9701}{55} 
\glyphat{226.661}{220.241}{NewPXMI}{7.9701}{72} 
\wordat{234.117}{241.269}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{251.462}{241.269}{NewPXMI}{10.9091}{63} 
\glyphat{240.710}{225.055}{NewPXMI}{10.9091}{63} 
\wordat{246.710}{228.208}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{261.684}{232.983}{pxsys}{10.9091}{20} 
\wordat{272.669}{232.983}{zpl-Regular-lf-t1}{10.9090}{5.4546}{8}
\glyphat{278.669}{232.983}{NewPXMI}{10.9091}{72} 
\glyphat{284.997}{232.983}{NewPXMI}{10.9091}{150} 
\glyphat{311.462}{232.983}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{321.357}{232.983}{pxsys}{10.9091}{20} 
\wordat{332.342}{232.983}{zpl-Regular-lf-t1}{10.9090}{10.9091}{16}
\glyphat{343.797}{232.983}{NewPXMI}{10.9091}{72} 
\glyphat{350.124}{232.983}{NewPXMI}{10.9091}{150} 
\glyphat{376.491}{232.983}{NewPXMI}{10.9091}{43} 
\glyphat{388.284}{232.983}{pxsys}{10.9091}{21} 
\glyphat{399.597}{232.983}{NewPXMI}{10.9091}{52} 
\glyphat{404.606}{237.489}{pxsys}{7.9701}{0} 
\wordat{409.938}{237.489}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{413.843}{237.489}{NewPXMI_gnu}{7.9701}{23} 
\glyphat{422.385}{232.983}{pxsys}{10.9091}{21} 
\glyphat{433.698}{232.983}{NewPXMI}{10.9091}{52} 
\glyphat{438.703}{237.489}{pxsys}{7.9701}{0} 
\wordat{444.035}{237.489}{zpl-Regular-lf-t1}{7.9700}{7.9701}{32}
\glyphat{452.404}{237.489}{NewPXMI}{7.9701}{72} 
\glyphat{457.459}{232.983}{NewPXMI}{10.9091}{149} 
\wordat{490.644}{232.983}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(15.7)}
\wordat{78.825}{202.229}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{98.420}{202.229}{zpl-Regular-lf-t1}{10.9090}{23.5565}{used}
\wordat{125.813}{202.229}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{143.377}{202.229}{NewPXMI}{10.9091}{72} 
\glyphat{153.948}{202.229}{pxsys}{10.9091}{21} 
\wordat{166.482}{202.229}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{171.937}{202.229}{pxsys}{10.9091}{157} 
\wordat{177.217}{202.229}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{186.514}{202.229}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{209.194}{202.229}{pxsys}{10.9091}{0} 
\wordat{218.314}{202.229}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{233.510}{202.229}{pxsys}{10.9091}{185} 
\wordat{237.285}{202.229}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{245.783}{202.229}{pxsys}{10.9091}{0} 
\glyphat{256.234}{202.229}{NewPXMI}{10.9091}{68} 
\glyphat{262.845}{202.229}{pxsys}{10.9091}{186} 
\glyphat{271.190}{202.229}{pxsys}{10.9091}{20} 
\wordat{283.725}{202.229}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{289.289}{202.229}{NewPXMI}{10.9091}{68} 
\wordat{299.742}{202.229}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{317.596}{202.229}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{327.632}{202.229}{pxsys}{10.9091}{20} 
\glyphat{340.265}{202.229}{NewPXMI}{10.9091}{68} 
\glyphat{351.458}{202.229}{pxsys}{10.9091}{20} 
\wordat{363.992}{202.229}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{369.447}{202.229}{pxsys}{10.9091}{157} 
\wordat{374.727}{202.229}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{380.180}{202.229}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{387.079}{202.229}{zpl-Regular-lf-t1}{10.9090}{30.4109}{which}
\wordat{421.340}{202.229}{zpl-Regular-lf-t1}{10.9090}{35.4626}{applies}
\wordat{460.641}{202.229}{zpl-Regular-lf-t1}{10.9090}{24.7025}{since}
\wordat{489.183}{202.229}{zpl-Regular-lf-t1}{10.9090}{27.1505}{every}
\glyphat{79.697}{188.138}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{85.696}{186.502}{NewPXMI}{7.9701}{63} 
\glyphat{93.608}{188.138}{pxsys}{10.9091}{20} 
\wordat{104.593}{188.138}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{110.048}{188.138}{pxsys}{10.9091}{157} 
\wordat{115.328}{188.138}{zpl-Regular-lf-t1}{10.9090}{16.3636}{400}
\wordat{131.692}{188.138}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{78.977}{171.432}{zpl-Italic-lf-t1}{10.9090}{13.9418}{An}
\wordat{95.646}{171.432}{zpl-Italic-lf-t1}{10.9090}{40.1673}{auxiliary}
\wordat{138.541}{171.432}{zpl-Italic-lf-t1}{10.9090}{52.8328}{congruence.}
\wordat{196.828}{171.432}{zpl-Regular-lf-t1}{10.9090}{15.4473}{Let}
\glyphat{215.112}{171.432}{NewPXMI}{10.9091}{49} 
\glyphat{223.741}{171.432}{pxsys}{10.9091}{21} 
\wordat{234.726}{171.432}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{242.908}{171.432}{zpl-Regular-lf-t1}{10.9090}{11.2582}{be}
\wordat{256.894}{171.432}{zpl-Regular-lf-t1}{10.9090}{39.6982}{coprime}
\wordat{299.319}{171.432}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\glyphat{311.559}{171.432}{NewPXMI}{10.9091}{38} 
\glyphat{322.514}{179.477}{txexs}{11.4873}{206} 
\glyphat{333.607}{168.901}{NewPXMI}{7.9701}{63} 
\glyphat{337.991}{168.901}{pxsys}{7.9701}{50} 
\glyphat{342.804}{168.901}{pxsys}{7.9701}{80} 
\glyphat{352.095}{171.432}{NewPXMI}{10.9091}{63} 
\wordat{358.095}{171.432}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{364.760}{171.432}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\glyphat{383.764}{171.432}{NewPXMI}{10.9091}{22} 
\glyphat{394.782}{171.432}{pxsys}{10.9091}{50} 
\glyphat{404.404}{171.432}{txmiaSTbb}{11.4873}{90} 
\wordat{414.139}{171.432}{zpl-Regular-lf-t1}{10.9090}{16.6909}{put}
\glyphat{202.636}{145.191}{NewPXMI}{10.9091}{40} 
\glyphat{209.029}{145.191}{pxsys}{10.9091}{185} 
\glyphat{212.912}{145.191}{NewPXMI}{10.9091}{49} 
\glyphat{218.836}{145.191}{NewPXMI}{10.9091}{150} 
\glyphat{223.821}{145.191}{NewPXMI}{10.9091}{22} 
\glyphat{231.807}{145.191}{pxsys}{10.9091}{186} 
\glyphat{238.603}{145.191}{pxmiaX}{10.9091}{61} 
}
\layer{
\glyphat{256.613}{156.951}{txexs}{11.4873}{213} 
\wordat{248.937}{131.840}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{252.922}{131.840}{pxsys}{7.9701}{20} 
\glyphat{258.892}{131.840}{NewPXMI}{7.9701}{60} 
\glyphat{265.658}{131.840}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{271.484}{131.840}{NewPXMI}{7.9701}{34} 
\wordat{281.304}{145.191}{zpl-Bold-lf-t1}{10.9090}{5.4546}{1}
\glyphat{286.838}{143.191}{NewPXMI}{7.9701}{49} 
\glyphat{290.927}{143.191}{pxsys}{7.9701}{106} 
\glyphat{293.397}{143.191}{NewPXMI}{7.9701}{22} 
\glyphat{299.232}{143.191}{pxsys}{7.9701}{184} 
\glyphat{304.643}{143.191}{NewPXMI}{7.9701}{38} 
\glyphat{311.482}{143.191}{NewPXMI}{7.9701}{60} 
\glyphat{320.656}{156.951}{txexs}{11.4873}{214} 
\glyphat{320.636}{131.752}{NewPXMI}{7.9701}{63} 
\glyphat{325.020}{131.752}{pxsys}{7.9701}{50} 
\glyphat{329.833}{131.752}{pxsys}{7.9701}{80} 
\glyphat{336.481}{145.191}{pxsys}{10.9091}{185} 
\wordat{340.256}{145.191}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{348.132}{145.191}{pxsys}{10.9091}{0} 
\glyphat{358.179}{145.191}{NewPXMI}{10.9091}{71} 
\glyphat{364.205}{143.555}{NewPXMI}{7.9701}{63} 
\glyphat{369.087}{145.191}{pxsys}{10.9091}{185} 
\glyphat{373.080}{145.191}{NewPXMI}{10.9091}{60} 
\glyphat{382.112}{145.191}{pxsys}{10.9091}{186} 
\glyphat{385.887}{145.191}{pxsys}{10.9091}{186} 
\glyphat{389.836}{145.191}{NewPXMI}{10.9091}{149} 
\wordat{78.825}{110.683}{zpl-Regular-lf-t1}{10.9090}{15.4255}{We}
\wordat{96.978}{110.683}{zpl-Regular-lf-t1}{10.9090}{26.2800}{claim}
\wordat{125.985}{110.683}{zpl-Regular-lf-t1}{10.9090}{19.0800}{that}
\wordat{147.792}{110.683}{zpl-Regular-lf-t1}{10.9090}{22.4182}{even}
\wordat{172.938}{110.683}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\glyphat{189.509}{110.683}{NewPXMI}{10.9091}{49} 
\glyphat{198.367}{110.683}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{209.374}{110.683}{NewPXMI}{10.9091}{34} 
\wordat{220.327}{110.683}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{175.436}{97.725}{txexs}{11.4873}{12} 
\glyphat{175.436}{90.830}{txexs}{11.4873}{12} 
\glyphat{178.206}{87.874}{NewPXMI}{10.9091}{40} 
\glyphat{184.599}{87.874}{pxsys}{10.9091}{185} 
\glyphat{188.482}{87.874}{NewPXMI}{10.9091}{49} 
\glyphat{194.406}{87.874}{NewPXMI}{10.9091}{150} 
\glyphat{199.391}{87.874}{NewPXMI}{10.9091}{22} 
\glyphat{207.377}{87.874}{pxsys}{10.9091}{186} 
\glyphat{213.573}{87.874}{pxsys}{10.9091}{0} 
\glyphat{223.293}{87.874}{pxsys}{10.9091}{185} 
\glyphat{227.504}{87.874}{NewPXMI}{10.9091}{34} 
\glyphat{238.457}{87.874}{pxsys}{10.9091}{157} 
\glyphat{243.846}{87.874}{NewPXMI}{10.9091}{49} 
\glyphat{249.442}{87.874}{pxsys}{10.9091}{186} 
\glyphat{252.999}{87.874}{NewPXMI}{10.9091}{43} 
\glyphat{261.771}{97.725}{txexs}{11.4873}{12} 
\glyphat{261.771}{90.830}{txexs}{11.4873}{12} 
\glyphat{267.463}{87.874}{pxsys}{10.9091}{20} 
\wordat{279.642}{92.172}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{279.642}{84.110}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{284.822}{87.874}{pxsys}{10.9091}{185} 
\glyphat{289.033}{87.874}{NewPXMI}{10.9091}{34} 
\glyphat{299.986}{87.874}{pxsys}{10.9091}{157} 
\glyphat{305.375}{87.874}{NewPXMI}{10.9091}{49} 
\glyphat{310.971}{87.874}{pxsys}{10.9091}{186} 
\glyphat{314.527}{87.874}{NewPXMI}{10.9091}{43} 
\glyphat{325.720}{87.874}{pxsys}{10.9091}{184} 
\glyphat{335.495}{87.874}{NewPXMI}{10.9091}{26} 
\glyphat{342.815}{87.874}{NewPXMI}{10.9091}{150} 
\glyphat{369.455}{87.874}{NewPXMI}{10.9091}{26} 
\glyphat{379.480}{87.874}{pxmiaX}{10.9091}{61} 
\glyphat{390.138}{87.874}{NewPXMI}{10.9091}{52} 
\wordat{395.142}{92.379}{zpl-Regular-lf-t1}{7.9700}{11.9551}{436}
\glyphat{407.496}{92.379}{NewPXMI}{7.9701}{58} 
\glyphat{411.871}{92.379}{NewPXMI}{7.9701}{72} 
\glyphat{416.927}{87.874}{NewPXMI}{10.9091}{149} 
\wordat{490.640}{87.874}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(15.8)}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(205.592,745.841){\rule{5.716bp}{0.638bp}}
\put(234.117,235.618){\rule{23.342bp}{0.644bp}}
\put(279.642,90.508){\rule{3.985bp}{0.644bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(240.169,747.488){\hyperlink{sheet31}{\linkarea{\rule{12.968bp}{13.349bp}}}}
\put(459.146,674.398){\hyperlink{sheet38}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(390.706,554.946){\hyperlink{sheet38}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(271.967,258.775){\hyperlink{sheet31}{\linkarea{\rule{13.077bp}{16.199bp}}}}
}}
\finishsheet
\startsheet{40}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{40}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.370}{751.561}{zpl-Regular-lf-t1}{10.9090}{16.2669}{For}
\glyphat{98.147}{751.561}{NewPXMI}{10.9091}{42} 
\glyphat{110.540}{751.561}{pxsys}{10.9091}{18} 
\glyphat{121.525}{751.561}{pxsys}{10.9091}{80} 
\wordat{133.343}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.4934}{the}
\wordat{151.555}{751.561}{zpl-Regular-lf-t1}{10.9090}{57.0780}{intersection}
\wordat{211.363}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.7138}{of}
\wordat{223.795}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.4934}{the}
\wordat{242.018}{751.561}{zpl-Regular-lf-t1}{10.9090}{56.7354}{congruence}
\glyphat{301.592}{751.561}{NewPXMI}{10.9091}{49} 
\glyphat{310.221}{751.561}{pxsys}{10.9091}{106} 
\glyphat{316.636}{751.561}{NewPXMI}{10.9091}{22} 
\glyphat{327.032}{751.561}{pxsys}{10.9091}{184} 
\glyphat{336.861}{751.561}{NewPXMI}{10.9091}{38} 
\glyphat{346.221}{751.561}{NewPXMI}{10.9091}{60} 
\wordat{357.977}{751.561}{zpl-Regular-lf-t1}{10.9090}{22.6323}{with}
\wordat{383.328}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.4934}{the}
\wordat{401.551}{751.561}{zpl-Regular-lf-t1}{10.9090}{48.4693}{forbidden}
\wordat{452.739}{751.561}{zpl-Regular-lf-t1}{10.9090}{51.3094}{conditions}
\wordat{506.778}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.1281}{at}
\wordat{79.370}{735.712}{zpl-Regular-lf-t1}{10.9090}{12.0397}{all}
\glyphat{94.495}{735.712}{NewPXMI}{10.9091}{63} 
\glyphat{103.571}{735.712}{pxsys}{10.9091}{50} 
\glyphat{113.019}{735.712}{NewPXMI}{10.9091}{42} 
\wordat{125.132}{735.712}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{144.649}{735.712}{zpl-Regular-lf-t1}{10.9090}{18.8496}{size}
\glyphat{166.256}{735.712}{pxsys}{10.9091}{185} 
\glyphat{170.467}{735.712}{NewPXMI}{10.9091}{34} 
\glyphat{181.420}{735.712}{pxsys}{10.9091}{157} 
\glyphat{186.809}{735.712}{NewPXMI}{10.9091}{49} 
\glyphat{192.405}{735.712}{pxsys}{10.9091}{186} 
\glyphat{197.997}{743.757}{txexs}{11.4873}{206} 
\glyphat{209.091}{733.180}{NewPXMI}{7.9701}{63} 
\glyphat{213.475}{733.180}{pxsys}{7.9701}{50} 
\glyphat{218.129}{733.180}{NewPXMI}{7.9701}{42} 
\glyphat{227.611}{735.712}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{233.610}{734.075}{NewPXMI}{7.9701}{63} 
\wordat{241.250}{735.712}{zpl-Regular-lf-t1}{10.9090}{13.3972}{up}
\wordat{257.407}{735.712}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{269.758}{735.712}{zpl-Regular-lf-t1}{10.9090}{12.0397}{an}
\wordat{284.557}{735.712}{zpl-Regular-lf-t1}{10.9090}{24.5912}{error}
\wordat{311.908}{735.712}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{324.449}{735.712}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{336.399}{735.712}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{363.454}{735.712}{NewPXMI}{10.9091}{39} 
\glyphat{371.057}{741.439}{pxsys}{7.9701}{106} 
\glyphat{373.209}{741.439}{NewPXMI}{7.9701}{42} 
\glyphat{380.047}{741.439}{pxsys}{7.9701}{106} 
\wordat{371.057}{731.707}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\wordat{382.857}{735.712}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{389.667}{735.712}{zpl-Regular-lf-t1}{10.9090}{34.4834}{Indeed}
\wordat{426.910}{735.712}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\glyphat{445.486}{735.712}{NewPXMI}{10.9091}{39} 
\glyphat{453.090}{741.439}{pxsys}{7.9701}{106} 
\glyphat{455.242}{741.439}{NewPXMI}{7.9701}{42} 
\glyphat{462.080}{741.439}{pxsys}{7.9701}{106} 
\wordat{453.090}{731.707}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\wordat{467.648}{735.712}{zpl-Regular-lf-t1}{10.9090}{35.7186}{choices}
\wordat{506.126}{735.712}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{79.370}{720.222}{zpl-Regular-lf-t1}{10.9090}{47.8473}{forbidden}
\wordat{129.945}{720.222}{zpl-Regular-lf-t1}{10.9090}{32.5746}{classes}
\wordat{165.246}{720.222}{zpl-Regular-lf-t1}{10.9090}{21.8727}{each}
\wordat{189.846}{720.222}{zpl-Regular-lf-t1}{10.9090}{20.1927}{give}
\wordat{212.766}{720.222}{zpl-Regular-lf-t1}{10.9090}{5.4545}{a}
\wordat{220.948}{720.222}{zpl-Regular-lf-t1}{10.9090}{28.6146}{single}
\wordat{252.290}{720.222}{zpl-Regular-lf-t1}{10.9090}{22.7237}{class}
\wordat{277.741}{720.222}{zpl-Regular-lf-t1}{10.9090}{37.9637}{modulo}
\glyphat{318.541}{720.222}{NewPXMI}{10.9091}{49} 
\glyphat{325.955}{728.268}{txexs}{11.4873}{206} 
\glyphat{337.049}{717.691}{NewPXMI}{7.9701}{63} 
\glyphat{341.433}{717.691}{pxsys}{7.9701}{50} 
\glyphat{346.087}{717.691}{NewPXMI}{7.9701}{42} 
\glyphat{355.569}{720.222}{NewPXMI}{10.9091}{63} 
\glyphat{361.967}{724.182}{NewPXMI}{7.9701}{58} 
\wordat{366.442}{720.222}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{706.131}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{111.172}{706.131}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{119.660}{706.131}{pxsys}{10.9091}{20} 
\glyphat{130.754}{706.131}{NewPXMI}{10.9091}{68} 
\glyphat{137.053}{704.495}{NewPXMI}{7.9701}{63} 
\glyphat{144.965}{706.131}{pxsys}{10.9091}{20} 
\wordat{155.950}{706.131}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{164.132}{706.131}{zpl-Regular-lf-t1}{10.9090}{25.3637}{write}
\glyphat{140.551}{681.331}{NewPXMI}{10.9091}{44} 
\glyphat{151.896}{681.331}{pxsys}{10.9091}{185} 
\glyphat{155.780}{681.331}{NewPXMI}{10.9091}{68} 
\glyphat{162.391}{681.331}{pxsys}{10.9091}{186} 
\glyphat{169.198}{681.331}{pxmiaX}{10.9091}{61} 
\glyphat{179.782}{693.091}{txexs}{11.4873}{214} 
\glyphat{179.763}{667.892}{NewPXMI}{7.9701}{63} 
\glyphat{184.147}{667.892}{pxsys}{7.9701}{50} 
\glyphat{188.961}{667.892}{pxsys}{7.9701}{80} 
\glyphat{195.608}{681.331}{pxsys}{10.9091}{185} 
}
\layer{
\wordat{199.383}{681.331}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{207.259}{681.331}{pxsys}{10.9091}{0} 
\glyphat{217.088}{681.331}{NewPXMI}{10.9091}{68} 
\glyphat{223.397}{679.694}{NewPXMI}{7.9701}{63} 
\glyphat{228.279}{681.331}{pxsys}{10.9091}{186} 
\glyphat{232.381}{681.331}{NewPXMI}{10.9091}{150} 
\glyphat{248.385}{681.331}{NewPXMI}{10.9091}{52} 
\glyphat{253.400}{679.694}{NewPXMI}{7.9701}{57} 
\glyphat{256.512}{681.331}{pxsys}{10.9091}{185} 
\glyphat{260.396}{681.331}{NewPXMI}{10.9091}{68} 
\glyphat{267.007}{681.331}{pxsys}{10.9091}{186} 
\glyphat{273.814}{681.331}{pxmiaX}{10.9091}{61} 
\glyphat{286.445}{693.091}{txexs}{11.4873}{213} 
\glyphat{284.315}{667.892}{NewPXMI}{7.9701}{42} 
\glyphat{291.153}{667.892}{pxsys}{7.9701}{18} 
\glyphat{296.964}{667.892}{pxsys}{7.9701}{80} 
\glyphat{284.140}{659.942}{pxsys}{7.9701}{106} 
\glyphat{286.292}{659.942}{NewPXMI}{7.9701}{42} 
\glyphat{293.130}{659.942}{pxsys}{7.9701}{106} 
\glyphat{295.442}{659.942}{pxmiaX}{7.9701}{61} 
\glyphat{301.332}{659.942}{NewPXMI}{7.9701}{57} 
\glyphat{306.038}{693.091}{txexs}{11.4873}{214} 
\glyphat{306.003}{667.979}{NewPXMI}{7.9701}{63} 
\glyphat{310.387}{667.979}{pxsys}{7.9701}{50} 
\glyphat{315.041}{667.979}{NewPXMI}{7.9701}{42} 
\glyphat{323.807}{681.331}{NewPXMI}{10.9091}{68} 
\glyphat{330.111}{679.695}{NewPXMI}{7.9701}{63} 
\glyphat{335.320}{681.331}{NewPXMI}{10.9091}{150} 
\glyphat{351.215}{681.331}{NewPXMI}{10.9091}{23} 
\glyphat{358.225}{679.695}{NewPXMI}{7.9701}{31} 
\glyphat{361.895}{681.331}{pxsys}{10.9091}{185} 
\glyphat{365.779}{681.331}{NewPXMI}{10.9091}{68} 
\glyphat{372.390}{681.331}{pxsys}{10.9091}{186} 
\glyphat{379.197}{681.331}{pxmiaX}{10.9091}{61} 
\glyphat{389.523}{693.091}{txexs}{11.4873}{213} 
\glyphat{391.550}{667.980}{NewPXMI}{7.9701}{57} 
\glyphat{394.332}{667.980}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{400.078}{667.980}{NewPXMI}{7.9701}{31} 
\glyphat{404.719}{681.331}{pxsys}{10.9091}{185} 
\glyphat{408.494}{681.331}{pxsys}{10.9091}{0} 
\wordat{415.792}{681.331}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{421.246}{681.331}{pxsys}{10.9091}{186} 
\glyphat{425.579}{685.836}{NewPXMI}{7.9701}{57} 
\glyphat{429.018}{681.331}{NewPXMI}{10.9091}{52} 
\glyphat{434.038}{679.695}{NewPXMI}{7.9701}{57} 
\glyphat{437.150}{681.331}{pxsys}{10.9091}{185} 
\glyphat{441.034}{681.331}{NewPXMI}{10.9091}{68} 
\glyphat{447.645}{681.331}{pxsys}{10.9091}{186} 
\glyphat{451.594}{681.331}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{639.112}{zpl-Regular-lf-t1}{10.9090}{25.1031}{Then}
\glyphat{106.909}{639.112}{pxsys}{10.9091}{106} 
\glyphat{109.854}{639.112}{NewPXMI}{10.9091}{44} 
\glyphat{121.200}{639.112}{pxsys}{10.9091}{185} 
\glyphat{125.084}{639.112}{NewPXMI}{10.9091}{68} 
\glyphat{131.694}{639.112}{pxsys}{10.9091}{186} 
\glyphat{137.924}{639.112}{pxsys}{10.9091}{0} 
\glyphat{147.884}{639.112}{NewPXMI}{10.9091}{23} 
\glyphat{154.898}{637.476}{NewPXMI}{7.9701}{31} 
\glyphat{158.569}{639.112}{pxsys}{10.9091}{185} 
\glyphat{162.453}{639.112}{NewPXMI}{10.9091}{68} 
\glyphat{169.064}{639.112}{pxsys}{10.9091}{186} 
\glyphat{172.838}{639.112}{pxsys}{10.9091}{106} 
\glyphat{179.100}{639.112}{pxsys}{10.9091}{20} 
\glyphat{190.467}{639.112}{NewPXMI}{10.9091}{52} 
\glyphat{195.171}{637.476}{NewPXMI}{7.9701}{31} 
\glyphat{198.842}{639.112}{pxsys}{10.9091}{185} 
\glyphat{202.726}{639.112}{NewPXMI}{10.9091}{68} 
\glyphat{209.337}{639.112}{pxsys}{10.9091}{186} 
\wordat{215.884}{639.112}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{232.998}{639.112}{NewPXMI}{10.9091}{31} 
\glyphat{240.438}{639.112}{pxsys}{10.9091}{21} 
\wordat{251.478}{639.112}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{256.936}{639.112}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{263.790}{639.112}{zpl-Regular-lf-t1}{10.9090}{21.2531}{This}
\wordat{287.825}{639.112}{zpl-Regular-lf-t1}{10.9090}{27.3063}{holds}
\wordat{317.902}{639.112}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{335.015}{639.112}{NewPXMI}{10.9091}{31} 
\glyphat{342.455}{639.112}{pxmiaX}{10.9091}{61} 
\wordat{352.840}{639.112}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{361.072}{639.112}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{382.681}{639.112}{zpl-Regular-lf-t1}{10.9090}{14.0204}{for}
\wordat{399.472}{639.112}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{417.843}{639.112}{zpl-Regular-lf-t1}{10.9090}{31.2231}{empty}
\wordat{451.837}{639.112}{zpl-Regular-lf-t1}{10.9090}{13.6754}{set}
\wordat{468.283}{639.112}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{480.835}{639.112}{zpl-Regular-lf-t1}{10.9090}{36.9759}{primes.}
\wordat{79.370}{625.021}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{99.332}{625.021}{NewPXMI}{10.9091}{31} 
\glyphat{107.427}{625.021}{pxsys}{10.9091}{21} 
\wordat{119.143}{625.021}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{127.845}{625.021}{zpl-Regular-lf-t1}{10.9090}{55.2581}{distinguish}
\wordat{186.352}{625.021}{zpl-Regular-lf-t1}{10.9090}{17.8815}{one}
\glyphat{207.815}{625.021}{NewPXMI}{10.9091}{63} 
\wordat{213.815}{625.021}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{219.980}{625.021}{zpl-Regular-lf-t1}{10.9090}{27.3286}{using}
\wordat{250.557}{625.021}{zpl-Regular-lf-t1}{10.9090}{34.1941}{primes}
\wordat{288.001}{625.021}{zpl-Regular-lf-t1}{10.9090}{12.5516}{on}
\wordat{303.801}{625.021}{zpl-Regular-lf-t1}{10.9090}{40.9150}{symbols}
\wordat{347.965}{625.021}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{365.235}{625.021}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
}
\layer{
\wordat{384.073}{625.021}{zpl-Regular-lf-t1}{10.9090}{48.7597}{quantities}
\wordat{436.082}{625.021}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{462.450}{625.021}{NewPXMI}{10.9091}{63} 
\wordat{471.700}{625.021}{zpl-Regular-lf-t1}{10.9090}{46.1114}{removed.}
\wordat{79.032}{610.930}{zpl-Regular-lf-t1}{10.9090}{24.6109}{Then}
\glyphat{161.342}{596.839}{NewPXMI}{10.9091}{44} 
\glyphat{175.109}{596.839}{pxsys}{10.9091}{0} 
\glyphat{185.047}{596.839}{NewPXMI}{10.9091}{23} 
\glyphat{192.066}{595.203}{NewPXMI}{7.9701}{31} 
\glyphat{198.766}{596.839}{pxmiaX}{10.9091}{61} 
\glyphat{209.097}{596.839}{pxsys}{10.9091}{185} 
\glyphat{212.653}{596.839}{NewPXMI}{10.9091}{44} 
\glyphat{223.996}{601.345}{pxsys}{7.9701}{48} 
\glyphat{229.429}{596.839}{pxsys}{10.9091}{0} 
\glyphat{239.367}{596.839}{NewPXMI}{10.9091}{23} 
\glyphat{246.254}{601.345}{pxsys}{7.9701}{48} 
\glyphat{246.384}{593.175}{NewPXMI}{7.9701}{31} 
\glyphat{250.054}{596.839}{pxsys}{10.9091}{186} 
\glyphat{256.250}{596.839}{pxsys}{10.9091}{0} 
\glyphat{266.079}{596.839}{NewPXMI}{10.9091}{68} 
\glyphat{272.389}{595.203}{NewPXMI}{7.9701}{63} 
\glyphat{277.270}{596.839}{pxsys}{10.9091}{185} 
\glyphat{280.826}{596.839}{NewPXMI}{10.9091}{44} 
\glyphat{292.172}{601.345}{pxsys}{7.9701}{48} 
\glyphat{297.605}{596.839}{pxsys}{10.9091}{0} 
\glyphat{307.543}{596.839}{NewPXMI}{10.9091}{23} 
\glyphat{314.429}{601.345}{pxsys}{7.9701}{48} 
\glyphat{314.559}{593.175}{NewPXMI}{7.9701}{31} 
\glyphat{317.731}{593.175}{pxsys}{7.9701}{0} 
\wordat{323.063}{593.175}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{327.546}{596.839}{pxsys}{10.9091}{186} 
\glyphat{331.648}{596.839}{NewPXMI}{10.9091}{150} 
\glyphat{358.561}{596.839}{NewPXMI}{10.9091}{52} 
\glyphat{363.258}{595.203}{NewPXMI}{7.9701}{31} 
\glyphat{369.959}{596.839}{pxmiaX}{10.9091}{61} 
\glyphat{380.617}{596.839}{NewPXMI}{10.9091}{52} 
\glyphat{385.622}{601.345}{pxsys}{7.9701}{48} 
\glyphat{385.315}{593.175}{NewPXMI}{7.9701}{31} 
\glyphat{391.410}{596.839}{pxsys}{10.9091}{184} 
\glyphat{401.239}{596.839}{NewPXMI}{10.9091}{68} 
\glyphat{407.546}{595.203}{NewPXMI}{7.9701}{63} 
\glyphat{412.755}{596.839}{NewPXMI}{10.9091}{52} 
\glyphat{417.762}{601.345}{pxsys}{7.9701}{48} 
\glyphat{417.456}{593.175}{NewPXMI}{7.9701}{31} 
\glyphat{420.628}{593.175}{pxsys}{7.9701}{0} 
\wordat{425.960}{593.175}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{430.770}{596.839}{NewPXMI}{10.9091}{150} 
\wordat{79.370}{577.666}{zpl-Regular-lf-t1}{10.9090}{10.5818}{so}
\wordat{92.679}{577.666}{zpl-Regular-lf-t1}{10.9090}{46.6473}{induction}
\wordat{142.054}{577.666}{zpl-Regular-lf-t1}{10.9090}{12.3055}{on}
\wordat{157.086}{577.666}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{175.108}{577.666}{zpl-Regular-lf-t1}{10.9090}{38.1273}{number}
\wordat{215.963}{577.666}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{228.279}{577.666}{zpl-Regular-lf-t1}{10.9090}{33.5237}{primes}
\wordat{264.530}{577.666}{zpl-Regular-lf-t1}{10.9090}{32.1273}{proves}
\wordat{299.385}{577.666}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{317.406}{577.666}{zpl-Regular-lf-t1}{10.9090}{43.0146}{estimate.}
\wordat{92.049}{563.575}{zpl-Regular-lf-t1}{10.9090}{22.4509}{Take}
\glyphat{117.554}{563.575}{NewPXMI}{10.9091}{31} 
\glyphat{124.929}{563.575}{pxmiaX}{10.9091}{61} 
\glyphat{135.260}{563.575}{pxsys}{10.9091}{100} 
\wordat{140.169}{563.575}{zpl-Regular-lf-t1}{10.9090}{10.9091}{16}
\glyphat{151.078}{563.575}{pxsys}{10.9091}{185} 
\glyphat{154.733}{563.575}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{164.027}{563.575}{pxsys}{10.9091}{184} 
\wordat{173.747}{563.575}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{179.202}{563.575}{pxsys}{10.9091}{186} 
\glyphat{182.976}{563.575}{pxsys}{10.9091}{101} 
\wordat{187.885}{563.575}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{194.551}{563.575}{zpl-Regular-lf-t1}{10.9090}{15.4255}{We}
\wordat{212.704}{563.575}{zpl-Regular-lf-t1}{10.9090}{22.3745}{have}
\wordat{174.135}{541.311}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{179.829}{545.817}{NewPXMI}{7.9701}{31} 
\glyphat{183.826}{541.311}{NewPXMI}{10.9091}{52} 
\glyphat{188.527}{539.675}{NewPXMI}{7.9701}{31} 
\glyphat{192.197}{541.311}{pxsys}{10.9091}{185} 
\glyphat{196.299}{541.311}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{202.059}{541.311}{pxsys}{10.9091}{186} 
\glyphat{208.866}{541.311}{pxsys}{10.9091}{20} 
\glyphat{220.105}{553.071}{txexs}{11.4873}{214} 
\glyphat{220.086}{527.872}{NewPXMI}{7.9701}{63} 
\glyphat{224.470}{527.872}{pxsys}{7.9701}{50} 
\glyphat{229.283}{527.872}{pxsys}{7.9701}{80} 
\glyphat{235.930}{541.311}{pxsys}{10.9091}{185} 
\wordat{239.705}{541.311}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{247.581}{541.311}{pxsys}{10.9091}{184} 
\wordat{257.301}{541.311}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{263.083}{541.311}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{269.087}{539.675}{NewPXMI}{7.9701}{63} 
\glyphat{273.969}{541.311}{pxsys}{10.9091}{186} 
\glyphat{280.776}{541.311}{pxsys}{10.9091}{20} 
\glyphat{292.089}{541.311}{NewPXMI}{10.9091}{52} 
\wordat{297.091}{545.817}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{300.996}{545.817}{NewPXMI_gnu}{7.9701}{23} 
\glyphat{306.835}{541.311}{NewPXMI}{10.9091}{150} 
\wordat{333.420}{541.311}{zpl-Regular-lf-t1}{10.9090}{5.4546}{8}
\glyphat{339.202}{541.311}{NewPXMI}{10.9091}{52} 
\glyphat{343.899}{539.675}{NewPXMI}{7.9701}{31} 
\glyphat{347.570}{541.311}{pxsys}{10.9091}{185} 
\glyphat{351.672}{541.311}{NewPXMI_gnu}{10.9091}{16} 
}
\layer{
\glyphat{357.432}{541.311}{pxsys}{10.9091}{186} 
\glyphat{364.239}{541.311}{pxsys}{10.9091}{20} 
\glyphat{375.552}{541.311}{NewPXMI}{10.9091}{52} 
\glyphat{380.554}{545.817}{pxsys}{7.9701}{0} 
\wordat{385.886}{545.817}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{389.791}{545.817}{NewPXMI_gnu}{7.9701}{23} 
\glyphat{398.333}{541.311}{pxsys}{10.9091}{20} 
\glyphat{409.100}{541.311}{NewPXMI}{10.9091}{43} 
\glyphat{418.198}{541.311}{NewPXMI}{10.9091}{150} 
\wordat{79.370}{505.597}{zpl-Regular-lf-t1}{10.9090}{24.7026}{since}
\glyphat{108.884}{505.597}{NewPXMI}{10.9091}{31} 
\wordat{115.048}{505.597}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{132.055}{505.597}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{142.986}{505.597}{pxsys}{10.9091}{21} 
\wordat{156.404}{505.597}{zpl-Regular-lf-t1}{10.9090}{5.4545}{8}
\glyphat{161.859}{505.597}{pxsys}{10.9091}{185} 
\glyphat{165.524}{505.597}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{175.789}{505.597}{pxsys}{10.9091}{184} 
\wordat{186.480}{505.597}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{191.935}{505.597}{pxsys}{10.9091}{186} 
\glyphat{201.186}{505.597}{pxsys}{10.9091}{21} 
\wordat{214.604}{505.597}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\glyphat{219.950}{505.597}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{230.215}{505.597}{pxsys}{10.9091}{184} 
\wordat{240.917}{505.597}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{257.924}{505.597}{zpl-Regular-lf-t1}{10.9090}{5.4546}{8}
\wordat{263.382}{505.597}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{275.366}{505.597}{zpl-Regular-lf-t1}{10.9090}{14.7993}{Set}
\glyphat{294.764}{505.597}{NewPXMI}{10.9091}{69} 
\glyphat{306.229}{505.597}{pxmiaX}{10.9091}{61} 
\glyphat{319.549}{505.597}{NewPXMI}{10.9091}{72} 
\wordat{325.547}{509.557}{zpl-Regular-lf-t1}{7.9700}{3.9850}{3}
\glyphat{329.931}{509.557}{NewPXMI}{7.9701}{58} 
\wordat{334.406}{505.597}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{346.401}{505.597}{zpl-Regular-lf-t1}{10.9090}{25.1031}{Then}
\glyphat{375.983}{505.597}{pxsys}{10.9091}{106} 
\glyphat{379.147}{505.597}{pxsys}{10.9091}{80} 
\glyphat{388.245}{505.597}{pxsys}{10.9091}{106} 
\glyphat{391.627}{505.597}{NewPXMI}{10.9091}{39} 
\wordat{399.230}{503.960}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{409.183}{505.597}{pxsys}{10.9091}{20} 
\glyphat{422.710}{505.597}{NewPXMI}{10.9091}{69} 
\wordat{428.715}{505.597}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{436.415}{505.597}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{459.742}{505.597}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{463.375}{505.597}{zpl-Regular-lf-t1}{10.9090}{19.0909}{15.7}
\wordat{482.466}{505.597}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{490.582}{505.597}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\glyphat{79.697}{491.506}{NewPXMI}{10.9091}{31} 
\wordat{85.861}{491.506}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{103.413}{491.506}{NewPXMI}{10.9091}{72} 
\glyphat{112.446}{491.506}{pxsys}{10.9091}{20} 
\wordat{123.432}{491.506}{zpl-Regular-lf-t1}{10.9090}{16.3636}{128}
\glyphat{140.341}{491.506}{NewPXMI}{10.9091}{72} 
\glyphat{148.762}{491.506}{pxsys}{10.9091}{184} 
\wordat{158.482}{491.506}{zpl-Regular-lf-t1}{10.9090}{10.9091}{17}
\wordat{171.213}{491.506}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{188.777}{491.506}{NewPXMI}{10.9091}{72} 
\glyphat{197.799}{491.506}{pxsys}{10.9091}{20} 
\wordat{208.784}{491.506}{zpl-Regular-lf-t1}{10.9090}{16.3636}{145}
\glyphat{225.693}{491.506}{NewPXMI}{10.9091}{72} 
\wordat{231.693}{491.506}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{238.359}{491.506}{zpl-Regular-lf-t1}{10.9090}{24.2400}{Thus}
\wordat{265.326}{491.506}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{283.348}{491.506}{zpl-Regular-lf-t1}{10.9090}{21.4255}{total}
\wordat{307.501}{491.506}{zpl-Regular-lf-t1}{10.9090}{45.4473}{rounding}
\wordat{355.675}{491.506}{zpl-Regular-lf-t1}{10.9090}{18.8182}{cost}
\wordat{377.221}{491.506}{zpl-Regular-lf-t1}{10.9090}{39.3273}{through}
\wordat{419.275}{491.506}{zpl-Regular-lf-t1}{10.9090}{26.3018}{order}
\glyphat{448.632}{491.506}{NewPXMI}{10.9091}{31} 
\wordat{455.701}{491.506}{zpl-Regular-lf-t1}{10.9090}{37.8873}{satisfies}
\glyphat{153.849}{462.404}{NewPXMI}{10.9091}{25} 
\glyphat{165.914}{462.404}{pxmiaX}{10.9091}{61} 
\glyphat{176.240}{474.164}{txexs}{11.4873}{213} 
\glyphat{178.200}{449.052}{NewPXMI}{7.9701}{57} 
\glyphat{180.814}{449.052}{pxsys}{7.9701}{20} 
\glyphat{186.864}{449.052}{NewPXMI}{7.9701}{31} 
\glyphat{194.174}{478.617}{txexs}{11.4873}{18} 
\glyphat{198.644}{469.789}{pxsys}{10.9091}{106} 
\glyphat{201.808}{469.789}{pxsys}{10.9091}{80} 
\glyphat{210.906}{469.789}{pxsys}{10.9091}{106} 
\glyphat{204.949}{454.920}{NewPXMI}{10.9091}{57} 
\glyphat{214.299}{478.617}{txexs}{11.4873}{19} 
\glyphat{219.676}{462.404}{NewPXMI}{10.9091}{39} 
\glyphat{227.838}{468.689}{NewPXMI}{7.9701}{57} 
\wordat{227.280}{458.399}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{234.793}{462.404}{pxsys}{10.9091}{20} 
\glyphat{245.888}{462.404}{NewPXMI}{10.9091}{69} 
\glyphat{252.125}{466.909}{NewPXMI}{7.9701}{31} 
\glyphat{255.795}{462.404}{pxsys}{10.9091}{185} 
\wordat{259.570}{462.404}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{267.446}{462.404}{pxsys}{10.9091}{184} 
\glyphat{277.384}{462.404}{NewPXMI}{10.9091}{39} 
\wordat{284.992}{460.767}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{289.475}{462.404}{pxsys}{10.9091}{157} 
\glyphat{294.864}{462.404}{NewPXMI}{10.9091}{69} 
\glyphat{300.864}{462.404}{pxsys}{10.9091}{186} 
\glyphat{304.639}{466.909}{pxsys}{7.9701}{106} 
\glyphat{306.950}{466.909}{pxsys}{7.9701}{80} 
\glyphat{313.597}{466.909}{pxsys}{7.9701}{106} 
}
\layer{
\glyphat{319.437}{462.404}{pxsys}{10.9091}{20} 
\glyphat{330.750}{462.404}{NewPXMI}{10.9091}{52} 
\wordat{335.755}{466.909}{zpl-Regular-lf-t1}{7.9700}{3.9850}{3}
\glyphat{340.139}{466.909}{NewPXMI}{7.9701}{58} 
\glyphat{344.355}{466.909}{NewPXMI}{7.9701}{31} 
\wordat{348.858}{466.909}{zpl-Regular-lf-t1}{7.9700}{11.1024}{log}
\glyphat{361.682}{466.909}{NewPXMI}{7.9701}{72} 
\glyphat{366.065}{466.909}{pxsys}{7.9701}{184} 
\wordat{371.397}{466.909}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{376.210}{462.404}{NewPXMI}{10.9091}{150} 
\wordat{402.796}{462.404}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{408.468}{462.404}{NewPXMI}{10.9091}{25} 
\glyphat{420.523}{462.404}{pxsys}{10.9091}{20} 
\glyphat{431.563}{462.404}{NewPXMI}{10.9091}{26} 
\glyphat{438.730}{462.404}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{428.223}{zpl-Regular-lf-t1}{10.9090}{30.3107}{Inside}
\wordat{112.563}{428.223}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{131.045}{428.223}{zpl-Regular-lf-t1}{10.9090}{44.0307}{auxiliary}
\wordat{177.958}{428.223}{zpl-Regular-lf-t1}{10.9090}{57.1386}{congruence}
\wordat{237.978}{428.223}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{256.450}{428.223}{zpl-Regular-lf-t1}{10.9090}{21.8651}{total}
\wordat{281.197}{428.223}{zpl-Regular-lf-t1}{10.9090}{19.1946}{cost}
\wordat{303.273}{428.223}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{315.936}{428.223}{zpl-Regular-lf-t1}{10.9090}{46.0558}{replacing}
\glyphat{364.655}{428.223}{NewPXMI}{10.9091}{44} 
\glyphat{376.000}{428.223}{pxsys}{10.9091}{185} 
\glyphat{380.102}{428.223}{NewPXMI}{10.9091}{71} 
\glyphat{386.102}{428.223}{pxsys}{10.9091}{185} 
\glyphat{390.095}{428.223}{NewPXMI}{10.9091}{60} 
\glyphat{399.128}{428.223}{pxsys}{10.9091}{186} 
\glyphat{402.902}{428.223}{pxsys}{10.9091}{186} 
\wordat{409.559}{428.223}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\glyphat{424.671}{428.223}{NewPXMI}{10.9091}{23} 
\glyphat{431.685}{426.586}{NewPXMI}{7.9701}{31} 
\glyphat{435.355}{428.223}{pxsys}{10.9091}{185} 
\glyphat{439.457}{428.223}{NewPXMI}{10.9091}{71} 
\glyphat{445.457}{428.223}{pxsys}{10.9091}{185} 
\glyphat{449.450}{428.223}{NewPXMI}{10.9091}{60} 
\glyphat{458.482}{428.223}{pxsys}{10.9091}{186} 
\glyphat{462.257}{428.223}{pxsys}{10.9091}{186} 
\wordat{468.913}{428.223}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{479.751}{428.223}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{491.824}{428.223}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{79.370}{414.132}{pxsys}{10.9091}{185} 
\glyphat{83.581}{414.132}{NewPXMI}{10.9091}{34} 
\glyphat{94.534}{414.132}{pxsys}{10.9091}{157} 
\glyphat{99.923}{414.132}{NewPXMI}{10.9091}{49} 
\glyphat{105.519}{414.132}{pxsys}{10.9091}{186} 
\glyphat{109.621}{414.132}{NewPXMI}{10.9091}{52} 
\glyphat{114.322}{412.495}{NewPXMI}{7.9701}{31} 
\glyphat{117.992}{414.132}{pxsys}{10.9091}{185} 
\glyphat{122.094}{414.132}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{127.854}{414.132}{pxsys}{10.9091}{186} 
\glyphat{134.039}{414.132}{pxsys}{10.9091}{184} 
\glyphat{143.967}{414.132}{NewPXMI}{10.9091}{25} 
\wordat{152.997}{414.132}{zpl-Regular-lf-t1}{10.9090}{2.7518}{,}
\wordat{158.468}{414.132}{zpl-Regular-lf-t1}{10.9090}{11.8878}{by}
\wordat{173.074}{414.132}{zpl-Regular-lf-t1}{10.9090}{46.4727}{summing}
\wordat{222.266}{414.132}{zpl-Regular-lf-t1}{10.9090}{15.4322}{the}
\wordat{240.417}{414.132}{zpl-Regular-lf-t1}{10.9090}{48.1459}{pointwise}
\wordat{291.281}{414.132}{zpl-Regular-lf-t1}{10.9090}{50.7986}{remainder}
\wordat{344.799}{414.132}{zpl-Regular-lf-t1}{10.9090}{34.6179}{bound.}
\wordat{383.357}{414.132}{zpl-Regular-lf-t1}{10.9090}{36.7754}{Passing}
\wordat{422.852}{414.132}{zpl-Regular-lf-t1}{10.9090}{9.4993}{to}
\glyphat{435.067}{414.132}{pxsys}{10.9091}{185} 
\glyphat{439.278}{414.132}{NewPXMI}{10.9091}{34} 
\glyphat{450.231}{414.132}{pxsys}{10.9091}{157} 
\glyphat{455.620}{414.132}{NewPXMI}{10.9091}{49} 
\glyphat{461.216}{414.132}{pxsys}{10.9091}{186} 
\glyphat{465.209}{414.132}{NewPXMI}{10.9091}{23} 
\glyphat{472.222}{412.495}{NewPXMI}{7.9701}{31} 
\glyphat{475.892}{414.132}{pxsys}{10.9091}{185} 
\glyphat{479.994}{414.132}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{485.754}{414.132}{pxsys}{10.9091}{186} 
\wordat{492.249}{414.132}{zpl-Regular-lf-t1}{10.9090}{23.6547}{costs}
\wordat{79.370}{400.041}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{91.108}{400.041}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\glyphat{117.661}{400.041}{NewPXMI}{10.9091}{25} 
\wordat{129.421}{400.041}{zpl-Regular-lf-t1}{10.9090}{27.8510}{more.}
\wordat{161.210}{400.041}{zpl-Regular-lf-t1}{10.9090}{57.2073}{Completing}
\wordat{221.145}{400.041}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{239.167}{400.041}{zpl-Regular-lf-t1}{10.9090}{38.4655}{product}
\wordat{280.359}{400.041}{zpl-Regular-lf-t1}{10.9090}{23.4436}{costs}
\wordat{306.530}{400.041}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{318.268}{400.041}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\glyphat{344.603}{400.041}{pxsys}{10.9091}{185} 
\glyphat{348.814}{400.041}{NewPXMI}{10.9091}{34} 
\glyphat{359.767}{400.041}{pxsys}{10.9091}{157} 
\glyphat{365.156}{400.041}{NewPXMI}{10.9091}{49} 
\glyphat{370.752}{400.041}{pxsys}{10.9091}{186} 
\glyphat{374.854}{400.041}{NewPXMI}{10.9091}{52} 
\glyphat{379.554}{398.404}{NewPXMI}{7.9701}{31} 
\glyphat{383.224}{400.041}{pxsys}{10.9091}{185} 
\glyphat{387.326}{400.041}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{393.086}{400.041}{pxsys}{10.9091}{186} 
\wordat{396.860}{400.041}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{403.526}{400.041}{zpl-Regular-lf-t1}{10.9090}{20.8364}{This}
\wordat{427.089}{400.041}{zpl-Regular-lf-t1}{10.9090}{32.1273}{proves}
\wordat{461.944}{400.041}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{465.577}{400.041}{zpl-Regular-lf-t1}{10.9090}{19.0909}{15.8}
}
\layer{
\wordat{484.668}{400.041}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\wordat{79.010}{383.425}{zpl-Italic-lf-t1}{10.9090}{45.4862}{Removing}
\wordat{127.217}{383.425}{zpl-Italic-lf-t1}{10.9090}{13.2410}{the}
\wordat{143.180}{383.425}{zpl-Italic-lf-t1}{10.9090}{45.8402}{remaining}
\wordat{191.741}{383.425}{zpl-Italic-lf-t1}{10.9090}{32.8868}{primes.}
\wordat{230.081}{383.425}{zpl-Regular-lf-t1}{10.9090}{15.6635}{Let}
\glyphat{248.248}{383.425}{NewPXMI}{10.9091}{42} 
\wordat{256.844}{381.789}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{264.358}{383.425}{pxmiaX}{10.9091}{61} 
\glyphat{275.016}{383.425}{NewPXMI}{10.9091}{35} 
\glyphat{286.853}{383.425}{pxsys}{10.9091}{184} 
\glyphat{296.671}{383.425}{NewPXMI}{10.9091}{38} 
\glyphat{306.249}{383.425}{NewPXMI}{10.9091}{34} 
\wordat{319.924}{383.425}{zpl-Regular-lf-t1}{10.9090}{18.7277}{and}
\glyphat{341.592}{383.425}{NewPXMI}{10.9091}{23} 
\wordat{348.366}{381.789}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{355.880}{383.425}{pxmiaX}{10.9091}{61} 
\glyphat{366.647}{383.425}{NewPXMI}{10.9091}{34} 
\glyphat{377.382}{383.425}{NewPXMI}{10.9091}{43} 
\wordat{386.150}{383.425}{zpl-Regular-lf-t1}{10.9090}{2.7654}{.}
\wordat{392.853}{383.425}{zpl-Regular-lf-t1}{10.9090}{24.2144}{With}
\glyphat{419.899}{383.425}{NewPXMI}{10.9091}{49} 
\glyphat{428.528}{383.425}{pxmiaX}{10.9091}{61} 
\wordat{438.859}{383.425}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{444.308}{383.425}{zpl-Regular-lf-t1}{10.9090}{2.7654}{,}
\wordat{449.797}{383.425}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{453.430}{383.425}{zpl-Regular-lf-t1}{10.9090}{19.0909}{15.8}
\wordat{472.521}{383.425}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{478.875}{383.425}{zpl-Regular-lf-t1}{10.9090}{25.1768}{gives}
\wordat{506.773}{383.425}{zpl-Regular-lf-t1}{10.9090}{9.1371}{at}
\wordat{79.370}{369.334}{zpl-Regular-lf-t1}{10.9090}{21.4353}{least}
\wordat{103.524}{369.334}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{109.197}{369.334}{NewPXMI}{10.9091}{23} 
\wordat{115.971}{367.698}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{120.454}{369.334}{pxsys}{10.9091}{157} 
\wordat{125.734}{369.334}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\glyphat{133.599}{369.334}{pxsys}{10.9091}{0} 
\glyphat{143.363}{369.334}{NewPXMI}{10.9091}{26} 
\wordat{153.081}{369.334}{zpl-Regular-lf-t1}{10.9090}{47.4463}{survivors.}
\wordat{204.462}{369.334}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\wordat{222.914}{369.334}{zpl-Regular-lf-t1}{10.9090}{21.4353}{each}
\glyphat{247.397}{369.334}{NewPXMI}{10.9091}{63} 
\glyphat{256.659}{369.334}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{267.775}{369.334}{NewPXMI}{10.9091}{72} 
\wordat{273.770}{373.294}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{278.154}{373.294}{NewPXMI}{7.9701}{58} 
\wordat{285.351}{369.334}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{306.500}{369.334}{NewPXMI}{10.9091}{56} 
\glyphat{313.111}{369.334}{pxsys}{10.9091}{50} 
\glyphat{322.842}{369.334}{NewPXMI}{10.9091}{40} 
\wordat{331.951}{369.334}{zpl-Regular-lf-t1}{10.9090}{26.9839}{apply}
\wordat{361.650}{369.334}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{379.365}{369.334}{zpl-Regular-lf-t1}{10.9090}{24.4395}{same}
\wordat{406.531}{369.334}{zpl-Regular-lf-t1}{10.9090}{30.9502}{bound}
\wordat{440.197}{369.334}{zpl-Regular-lf-t1}{10.9090}{21.9057}{with}
\glyphat{464.928}{369.334}{NewPXMI}{10.9091}{49} 
\glyphat{473.557}{369.334}{pxmiaX}{10.9091}{61} 
\glyphat{484.215}{369.334}{NewPXMI}{10.9091}{63} 
\glyphat{490.609}{373.294}{NewPXMI}{7.9701}{58} 
\wordat{497.806}{369.334}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{79.588}{355.243}{NewPXMI}{10.9091}{22} 
\glyphat{90.617}{355.243}{pxmiaX}{10.9091}{61} 
\glyphat{101.275}{355.243}{NewPXMI}{10.9091}{56} 
\glyphat{107.275}{355.243}{pxsys}{10.9091}{184} 
\glyphat{117.115}{355.243}{NewPXMI}{10.9091}{38} 
\wordat{126.257}{355.243}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{132.944}{355.243}{zpl-Regular-lf-t1}{10.9090}{23.8909}{Only}
\glyphat{159.890}{355.243}{NewPXMI}{10.9091}{63} 
\glyphat{166.289}{359.203}{NewPXMI}{7.9701}{58} 
\glyphat{173.802}{355.243}{pxsys}{10.9091}{20} 
\glyphat{184.569}{355.243}{NewPXMI}{10.9091}{42} 
\wordat{193.171}{353.607}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\wordat{200.387}{355.243}{zpl-Regular-lf-t1}{10.9090}{16.6473}{can}
\wordat{219.762}{355.243}{zpl-Regular-lf-t1}{10.9090}{28.6037}{occur.}
\wordat{252.325}{355.243}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{273.325}{355.243}{zpl-Regular-lf-t1}{10.9090}{38.1273}{number}
\wordat{314.180}{355.243}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{326.507}{355.243}{zpl-Regular-lf-t1}{10.9090}{34.1236}{further}
\wordat{363.358}{355.243}{zpl-Regular-lf-t1}{10.9090}{49.9091}{exclusions}
\wordat{416.005}{355.243}{zpl-Regular-lf-t1}{10.9090}{33.4582}{among}
\wordat{452.191}{355.243}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{470.224}{355.243}{zpl-Regular-lf-t1}{10.9090}{45.6873}{survivors}
\wordat{79.370}{341.152}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{89.897}{341.152}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{101.635}{341.152}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\wordat{233.737}{332.421}{zpl-Regular-lf-t1}{10.9090}{5.4545}{5}
\wordat{233.737}{317.552}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\glyphat{240.605}{325.036}{NewPXMI}{10.9091}{23} 
\wordat{247.380}{323.400}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{252.081}{325.036}{NewPXMI}{10.9091}{39} 
\wordat{259.685}{323.400}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{269.364}{336.796}{txexs}{11.4873}{213} 
\glyphat{266.225}{310.579}{NewPXMI}{7.9701}{63} 
\glyphat{270.776}{310.579}{NewPXMI_gnu}{7.9701}{55} 
\glyphat{276.682}{310.579}{NewPXMI}{7.9701}{72} 
\wordat{281.066}{312.883}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{284.408}{312.883}{NewPXMI}{6.0772}{58} 
\glyphat{290.084}{325.036}{NewPXMI}{10.9091}{63} 
\glyphat{296.084}{329.541}{pxsys}{7.9701}{0} 
\glyphat{301.814}{329.541}{NewPXMI}{7.9701}{58} 
}
\layer{
\glyphat{308.714}{325.036}{pxsys}{10.9091}{184} 
\glyphat{318.652}{325.036}{NewPXMI}{10.9091}{39} 
\wordat{326.258}{323.400}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{330.523}{325.036}{NewPXMI}{10.9091}{42} 
\wordat{339.883}{330.763}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{343.868}{330.763}{pxsys}{7.9701}{157} 
\glyphat{348.124}{330.763}{NewPXMI}{7.9701}{58} 
\wordat{339.119}{321.031}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{352.654}{325.036}{NewPXMI}{10.9091}{26} 
\glyphat{359.821}{325.036}{NewPXMI}{10.9091}{149} 
\wordat{490.643}{325.036}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(15.9)}
\wordat{79.032}{291.393}{zpl-Regular-lf-t1}{10.9090}{17.9331}{The}
\wordat{99.686}{291.393}{zpl-Regular-lf-t1}{10.9090}{18.5866}{first}
\wordat{121.005}{291.393}{zpl-Regular-lf-t1}{10.9090}{22.4218}{term}
\wordat{146.147}{291.393}{zpl-Regular-lf-t1}{10.9090}{7.6596}{is}
\wordat{156.539}{291.393}{zpl-Regular-lf-t1}{10.9090}{8.8487}{at}
\wordat{168.108}{291.393}{zpl-Regular-lf-t1}{10.9090}{23.1824}{most}
\glyphat{194.232}{291.393}{NewPXMI}{10.9091}{23} 
\wordat{201.007}{289.757}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{205.490}{291.393}{pxsys}{10.9091}{157} 
\wordat{210.770}{291.393}{zpl-Regular-lf-t1}{10.9090}{16.3636}{160}
\wordat{229.859}{291.393}{zpl-Regular-lf-t1}{10.9090}{11.5483}{by}
\glyphat{244.138}{299.439}{txexs}{11.4873}{205} 
\glyphat{253.581}{288.743}{NewPXMI}{7.9701}{61} 
\glyphat{258.411}{288.743}{pxsys}{7.9701}{21} 
\glyphat{264.620}{288.743}{NewPXMI}{7.9701}{72} 
\glyphat{269.307}{291.046}{NewPXMI}{6.0772}{58} 
\glyphat{275.372}{291.393}{NewPXMI}{10.9091}{61} 
\glyphat{281.983}{295.353}{pxsys}{7.9701}{0} 
\wordat{287.315}{295.353}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{294.828}{291.393}{pxsys}{10.9091}{20} 
\wordat{305.813}{291.393}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{311.268}{291.393}{pxsys}{10.9091}{157} 
\glyphat{317.093}{291.393}{NewPXMI}{10.9091}{72} 
\glyphat{323.490}{295.353}{NewPXMI}{7.9701}{58} 
\wordat{330.691}{291.393}{zpl-Regular-lf-t1}{10.9090}{18.1366}{and}
\glyphat{351.771}{291.393}{NewPXMI}{10.9091}{39} 
\wordat{359.375}{289.757}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{366.888}{291.393}{pxsys}{10.9091}{20} 
\glyphat{378.419}{291.393}{NewPXMI}{10.9091}{72} 
\glyphat{384.815}{295.353}{NewPXMI}{7.9701}{58} 
\glyphat{389.290}{291.393}{pxsys}{10.9091}{157} 
\wordat{394.570}{291.393}{zpl-Regular-lf-t1}{10.9090}{16.3637}{400}
\wordat{410.934}{291.393}{zpl-Regular-lf-t1}{10.9090}{2.6782}{.}
\wordat{417.554}{291.393}{zpl-Regular-lf-t1}{10.9090}{39.5621}{Keeping}
\wordat{459.848}{291.393}{zpl-Regular-lf-t1}{10.9090}{15.0193}{the}
\wordat{477.589}{291.393}{zpl-Regular-lf-t1}{10.9090}{27.0390}{factor}
\glyphat{507.135}{291.393}{NewPXMI}{10.9091}{43} 
\wordat{79.370}{277.302}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\glyphat{91.839}{277.302}{NewPXMI}{10.9091}{23} 
\wordat{98.614}{275.666}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\wordat{105.824}{277.302}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{116.351}{277.302}{zpl-Regular-lf-t1}{10.9090}{48.3273}{important}
\wordat{167.406}{277.302}{zpl-Regular-lf-t1}{10.9090}{23.8364}{here.}
\wordat{92.387}{263.211}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{111.172}{263.211}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{129.194}{263.211}{zpl-Regular-lf-t1}{10.9090}{33.6655}{second}
\wordat{165.587}{263.211}{zpl-Regular-lf-t1}{10.9090}{22.8327}{term}
\wordat{191.147}{263.211}{zpl-Regular-lf-t1}{10.9090}{16.4291}{use}
\wordat{210.303}{263.211}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{227.431}{263.211}{NewPXMI}{10.9091}{38} 
\glyphat{239.594}{263.211}{pxsys}{10.9091}{20} 
\wordat{250.580}{263.211}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{256.580}{263.211}{NewPXMI}{10.9091}{58} 
\glyphat{262.569}{263.211}{NewPXMI}{10.9091}{72} 
\wordat{268.569}{263.211}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{274.351}{263.211}{NewPXMI}{10.9091}{52} 
\wordat{279.359}{267.171}{zpl-Regular-lf-t1}{7.9700}{15.9402}{1024}
\glyphat{295.698}{267.171}{NewPXMI}{7.9701}{58} 
\glyphat{300.073}{267.171}{NewPXMI}{7.9701}{72} 
\glyphat{307.986}{263.211}{pxsys}{10.9091}{20} 
\glyphat{319.408}{263.211}{NewPXMI}{10.9091}{34} 
\glyphat{333.393}{263.211}{pxsys}{10.9091}{20} 
\glyphat{344.695}{263.211}{NewPXMI}{10.9091}{52} 
\glyphat{349.705}{267.171}{pxsys}{7.9701}{185} 
\wordat{352.463}{267.171}{zpl-Regular-lf-t1}{7.9700}{15.9402}{1024}
\glyphat{368.801}{267.171}{NewPXMI}{7.9701}{58} 
\glyphat{372.778}{267.171}{pxsys}{7.9701}{184} 
\wordat{378.110}{267.171}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{382.095}{267.171}{pxsys}{7.9701}{186} 
\glyphat{385.252}{267.171}{NewPXMI}{7.9701}{72} 
\wordat{392.861}{263.211}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{414.385}{263.211}{NewPXMI}{10.9091}{35} 
\glyphat{426.843}{263.211}{pxsys}{10.9091}{20} 
\glyphat{438.374}{263.211}{NewPXMI}{10.9091}{72} 
\glyphat{444.767}{267.171}{NewPXMI}{7.9701}{58} 
\glyphat{452.273}{263.211}{pxsys}{10.9091}{20} 
\glyphat{463.586}{263.211}{NewPXMI}{10.9091}{52} 
\glyphat{468.989}{267.171}{NewPXMI}{7.9701}{58} 
\glyphat{473.365}{267.171}{NewPXMI}{7.9701}{72} 
\wordat{478.246}{263.211}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{484.911}{263.211}{zpl-Regular-lf-t1}{10.9090}{24.2400}{Thus}
\glyphat{129.551}{239.190}{NewPXMI}{10.9091}{42} 
\wordat{138.147}{237.554}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{145.660}{239.190}{pxsys}{10.9091}{20} 
\glyphat{156.973}{239.190}{NewPXMI}{10.9091}{52} 
\glyphat{161.978}{243.695}{pxsys}{7.9701}{185} 
\wordat{164.736}{243.695}{zpl-Regular-lf-t1}{7.9700}{15.9402}{1026}
\glyphat{181.074}{243.695}{NewPXMI}{7.9701}{58} 
\glyphat{185.051}{243.695}{pxsys}{7.9701}{184} 
}
\layer{
\wordat{190.383}{243.695}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{194.368}{243.695}{pxsys}{7.9701}{186} 
\glyphat{197.525}{243.695}{NewPXMI}{7.9701}{72} 
\glyphat{202.734}{239.190}{NewPXMI}{10.9091}{150} 
\glyphat{353.498}{239.190}{NewPXMI}{10.9091}{39} 
\wordat{361.099}{237.554}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{365.364}{239.190}{NewPXMI}{10.9091}{42} 
\wordat{374.724}{244.917}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{378.709}{244.917}{pxsys}{7.9701}{157} 
\glyphat{382.965}{244.917}{NewPXMI}{7.9701}{58} 
\wordat{373.961}{235.185}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{387.495}{239.190}{NewPXMI}{10.9091}{26} 
\glyphat{397.521}{239.190}{pxsys}{10.9091}{20} 
\glyphat{408.833}{239.190}{NewPXMI}{10.9091}{52} 
\glyphat{413.835}{243.695}{pxsys}{7.9701}{185} 
\wordat{416.593}{243.695}{zpl-Regular-lf-t1}{7.9700}{11.9551}{437}
\glyphat{428.946}{243.695}{NewPXMI}{7.9701}{58} 
\glyphat{432.923}{243.695}{pxsys}{7.9701}{184} 
\wordat{438.255}{243.695}{zpl-Regular-lf-t1}{7.9700}{15.9402}{1027}
\glyphat{454.196}{243.695}{pxsys}{7.9701}{186} 
\glyphat{457.352}{243.695}{NewPXMI}{7.9701}{72} 
\glyphat{462.561}{239.190}{NewPXMI}{10.9091}{150} 
\glyphat{131.372}{219.427}{NewPXMI}{10.9091}{23} 
\wordat{138.147}{217.790}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{145.660}{219.427}{pxsys}{10.9091}{21} 
\glyphat{156.973}{219.427}{NewPXMI}{10.9091}{52} 
\glyphat{161.978}{223.932}{pxsys}{7.9701}{185} 
\wordat{164.736}{223.932}{zpl-Regular-lf-t1}{7.9700}{15.9402}{1024}
\glyphat{181.074}{223.932}{NewPXMI}{7.9701}{58} 
\glyphat{185.051}{223.932}{pxsys}{7.9701}{0} 
\wordat{190.383}{223.932}{zpl-Regular-lf-t1}{7.9700}{7.9701}{32}
\glyphat{198.354}{223.932}{pxsys}{7.9701}{186} 
\glyphat{201.510}{223.932}{NewPXMI}{7.9701}{72} 
\glyphat{206.719}{219.427}{NewPXMI}{10.9091}{150} 
\glyphat{260.065}{219.427}{pxsys}{10.9091}{185} 
\wordat{263.839}{219.427}{zpl-Regular-lf-t1}{10.9090}{21.8182}{1024}
\glyphat{286.203}{219.427}{NewPXMI}{10.9091}{58} 
\glyphat{294.068}{219.427}{pxsys}{10.9091}{0} 
\wordat{303.788}{219.427}{zpl-Regular-lf-t1}{10.9090}{10.9091}{32}
\glyphat{314.697}{219.427}{pxsys}{10.9091}{186} 
\glyphat{320.905}{219.427}{pxsys}{10.9091}{0} 
\glyphat{330.625}{219.427}{pxsys}{10.9091}{185} 
\wordat{334.399}{219.427}{zpl-Regular-lf-t1}{10.9090}{16.3637}{437}
\glyphat{351.308}{219.427}{NewPXMI}{10.9091}{58} 
\glyphat{359.174}{219.427}{pxsys}{10.9091}{184} 
\wordat{368.894}{219.427}{zpl-Regular-lf-t1}{10.9090}{21.8182}{1027}
\glyphat{390.712}{219.427}{pxsys}{10.9091}{186} 
\glyphat{397.519}{219.427}{pxsys}{10.9091}{21} 
\wordat{408.505}{219.427}{zpl-Regular-lf-t1}{10.9090}{16.3637}{115}
\glyphat{425.043}{219.427}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{197.163}{zpl-Regular-lf-t1}{10.9090}{22.9778}{Both}
\wordat{106.509}{197.163}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{126.260}{197.163}{zpl-Regular-lf-t1}{10.9090}{34.3388}{second}
\wordat{164.761}{197.163}{zpl-Regular-lf-t1}{10.9090}{23.2894}{term}
\wordat{192.201}{197.163}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{215.254}{197.163}{NewPXMI}{10.9091}{26} 
\wordat{226.405}{197.163}{zpl-Regular-lf-t1}{10.9090}{15.2889}{are}
\wordat{245.855}{197.163}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{259.197}{197.163}{zpl-Regular-lf-t1}{10.9090}{24.0905}{most}
\glyphat{287.660}{197.163}{NewPXMI}{10.9091}{23} 
\wordat{294.435}{195.527}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{298.918}{197.163}{pxsys}{10.9091}{157} 
\wordat{304.198}{197.163}{zpl-Regular-lf-t1}{10.9090}{10.9091}{16}
\wordat{315.107}{197.163}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{326.123}{197.163}{zpl-Regular-lf-t1}{10.9090}{8.6570}{A}
\wordat{338.931}{197.163}{zpl-Regular-lf-t1}{10.9090}{47.7583}{surviving}
\wordat{390.839}{197.163}{zpl-Regular-lf-t1}{10.9090}{21.8762}{shift}
\wordat{416.877}{197.163}{zpl-Regular-lf-t1}{10.9090}{44.6649}{therefore}
\wordat{465.704}{197.163}{zpl-Regular-lf-t1}{10.9090}{27.2062}{exists}
\wordat{497.071}{197.163}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{79.370}{183.072}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{96.170}{183.072}{NewPXMI}{10.9091}{41} 
\glyphat{101.921}{181.355}{NewPXMI}{7.9701}{58} 
\glyphat{106.396}{183.072}{pxsys}{10.9091}{185} 
\glyphat{110.498}{183.072}{NewPXMI}{10.9091}{35} 
\glyphat{119.923}{183.072}{pxsys}{10.9091}{186} 
\glyphat{126.731}{183.072}{pxsys}{10.9091}{20} 
\wordat{137.716}{183.072}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{152.912}{183.072}{pxsys}{10.9091}{185} 
\glyphat{156.796}{183.072}{NewPXMI}{10.9091}{38} 
\glyphat{166.374}{183.072}{NewPXMI}{10.9091}{34} 
\glyphat{177.327}{183.072}{pxsys}{10.9091}{186} 
\glyphat{184.123}{183.072}{pxsys}{10.9091}{20} 
\glyphat{195.109}{183.072}{pxsys}{10.9091}{185} 
\wordat{198.883}{183.072}{zpl-Regular-lf-t1}{10.9090}{21.8182}{1026}
\glyphat{221.247}{183.072}{NewPXMI}{10.9091}{58} 
\glyphat{229.112}{183.072}{pxsys}{10.9091}{184} 
\wordat{238.843}{183.072}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{244.298}{183.072}{pxsys}{10.9091}{186} 
\glyphat{248.618}{183.072}{NewPXMI}{10.9091}{72} 
\wordat{254.618}{183.072}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{260.072}{183.072}{zpl-Regular-lf-t1}{10.9090}{38.3018}{proving}
\wordat{301.102}{183.072}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{304.734}{183.072}{zpl-Regular-lf-t1}{10.9090}{19.0909}{15.6}
\wordat{323.825}{183.072}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\put(508.594,183.072){\scalebox{0.9998}{$\square$}}
\wordat{92.387}{160.479}{zpl-Regular-lf-t1}{10.9090}{6.5535}{T}
\wordat{97.850}{160.479}{zpl-Regular-lf-t1}{10.9090}{35.9001}{ogether}
\wordat{136.209}{160.479}{zpl-Regular-lf-t1}{10.9090}{21.8950}{with}
\wordat{160.558}{160.479}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
}
\layer{
\wordat{164.191}{160.479}{zpl-Regular-lf-t1}{10.9090}{19.0909}{15.5}
\wordat{183.282}{160.479}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{189.369}{160.479}{zpl-Regular-lf-t1}{10.9090}{17.5117}{this}
\wordat{209.340}{160.479}{zpl-Regular-lf-t1}{10.9090}{24.3112}{gives}
\wordat{236.109}{160.479}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{239.742}{160.479}{zpl-Regular-lf-t1}{10.9090}{19.0909}{15.2}
\wordat{258.833}{160.479}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{264.920}{160.479}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{285.476}{160.479}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{289.109}{160.479}{zpl-Regular-lf-t1}{10.9090}{19.0909}{15.3}
\wordat{308.200}{160.479}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{311.832}{160.479}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{317.017}{160.479}{zpl-Regular-lf-t1}{10.9090}{23.7338}{since}
\wordat{343.204}{160.479}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{360.440}{160.479}{NewPXMI}{10.9091}{32} 
\glyphat{368.219}{160.479}{pxsys}{10.9091}{185} 
\glyphat{372.320}{160.479}{NewPXMI}{10.9091}{35} 
\glyphat{381.746}{160.479}{pxsys}{10.9091}{186} 
\glyphat{388.542}{160.479}{pxmiaX}{10.9091}{61} 
\glyphat{399.200}{160.479}{NewPXMI}{10.9091}{62} 
\glyphat{404.589}{160.479}{pxsys}{10.9091}{185} 
\wordat{408.364}{160.479}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{425.709}{160.479}{NewPXMI}{10.9091}{35} 
\glyphat{435.135}{160.479}{pxsys}{10.9091}{186} 
\wordat{438.908}{160.479}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{445.429}{160.479}{zpl-Regular-lf-t1}{10.9090}{20.4196}{This}
\wordat{468.308}{160.479}{zpl-Regular-lf-t1}{10.9090}{47.5959}{completes}
\wordat{79.370}{146.388}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{97.392}{146.388}{zpl-Regular-lf-t1}{10.9090}{26.4109}{proof}
\wordat{126.530}{146.388}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{138.846}{146.388}{zpl-Regular-lf-t1}{10.9090}{43.3855}{Theorem}
\wordat{184.959}{146.388}{zpl-Regular-lf-t1}{10.9090}{19.0909}{15.1}
\wordat{204.050}{146.388}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{132.297}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\wordat{110.284}{132.297}{zpl-Regular-lf-t1}{10.9090}{58.1693}{comparison,}
\glyphat{170.950}{132.297}{NewPXMI}{10.9091}{33} 
\wordat{177.125}{138.594}{zpl-Regular-lf-t1}{7.9700}{11.7559}{rep}
\glyphat{177.523}{128.006}{NewPXMI}{7.9701}{58} 
\glyphat{189.379}{132.297}{pxsys}{10.9091}{185} 
\glyphat{193.372}{132.297}{NewPXMI}{10.9091}{45} 
\glyphat{202.034}{132.297}{pxsys}{10.9091}{186} 
\glyphat{208.841}{132.297}{pxsys}{10.9091}{29} 
\glyphat{219.938}{130.580}{NewPXMI}{7.9701}{58} 
\glyphat{227.444}{132.297}{pxsys}{10.9091}{185} 
\wordat{231.219}{132.297}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{248.455}{132.297}{NewPXMI}{10.9091}{45} 
\glyphat{257.117}{132.297}{pxsys}{10.9091}{186} 
\glyphat{261.286}{136.257}{NewPXMI}{7.9701}{58} 
\wordat{267.923}{132.297}{zpl-Regular-lf-t1}{10.9090}{21.9591}{even}
\wordat{292.042}{132.297}{zpl-Regular-lf-t1}{10.9090}{13.4599}{for}
\wordat{307.661}{132.297}{zpl-Regular-lf-t1}{10.9090}{35.3335}{disjoint}
\wordat{345.165}{132.297}{zpl-Regular-lf-t1}{10.9090}{32.8639}{blocks.}
\wordat{381.781}{132.297}{zpl-Regular-lf-t1}{10.9090}{33.1312}{Indeed}
\wordat{417.072}{132.297}{zpl-Regular-lf-t1}{10.9090}{19.7889}{take}
\glyphat{439.346}{132.297}{NewPXMI}{10.9091}{35} 
\glyphat{451.804}{132.297}{pxmiaX}{10.9091}{61} 
\glyphat{462.135}{132.297}{pxsys}{10.9091}{98} 
\glyphat{467.699}{132.297}{NewPXMI}{10.9091}{50} 
\glyphat{472.684}{132.297}{pxsys}{10.9091}{185} 
\wordat{476.459}{132.297}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{493.684}{132.297}{NewPXMI}{10.9091}{45} 
\glyphat{502.346}{132.297}{pxsys}{10.9091}{186} 
\glyphat{506.521}{136.257}{NewPXMI}{7.9701}{58} 
\glyphat{510.996}{132.297}{pxsys}{10.9091}{99} 
\wordat{78.912}{116.056}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{105.315}{116.056}{NewPXMI}{10.9091}{50} 
\glyphat{114.337}{116.056}{NewPXMI_gnu}{10.9091}{55} 
\wordat{125.693}{116.056}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{134.438}{116.056}{zpl-Regular-lf-t1}{10.9090}{54.1676}{sufficiently}
\wordat{191.899}{116.056}{zpl-Regular-lf-t1}{10.9090}{26.5831}{small}
\wordat{221.776}{116.056}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{234.784}{116.056}{zpl-Regular-lf-t1}{10.9090}{27.9962}{terms}
\wordat{266.074}{116.056}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{279.692}{116.056}{NewPXMI}{10.9091}{58} 
\wordat{285.136}{116.056}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{293.548}{116.056}{zpl-Regular-lf-t1}{10.9090}{25.1031}{Then}
\wordat{321.939}{116.056}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{325.572}{116.056}{zpl-Regular-lf-t1}{10.9090}{19.0909}{15.6}
\wordat{344.663}{116.056}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{351.586}{116.056}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\glyphat{379.981}{116.056}{NewPXMI}{10.9091}{41} 
\glyphat{385.736}{114.339}{NewPXMI}{7.9701}{58} 
\glyphat{390.211}{116.056}{pxsys}{10.9091}{185} 
\glyphat{394.313}{116.056}{NewPXMI}{10.9091}{35} 
\glyphat{403.738}{116.056}{pxsys}{10.9091}{186} 
\glyphat{411.331}{116.056}{pxsys}{10.9091}{20} 
\glyphat{423.091}{125.657}{pxsys}{10.9091}{112} 
\glyphat{431.382}{116.056}{NewPXMI}{10.9091}{45} 
\wordat{440.044}{116.056}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{446.253}{116.056}{zpl-Regular-lf-t1}{10.9090}{41.0930}{whereas}
\wordat{490.640}{116.056}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{494.273}{116.056}{zpl-Regular-lf-t1}{10.9090}{19.0909}{15.2}
\wordat{513.364}{116.056}{zpl-Regular-lf-t1}{10.9090}{3.6328}{)}
\wordat{79.370}{101.965}{zpl-Regular-lf-t1}{10.9090}{24.5204}{gives}
\glyphat{106.393}{101.965}{NewPXMI}{10.9091}{41} 
\glyphat{112.148}{100.248}{NewPXMI}{7.9701}{58} 
\glyphat{116.623}{101.965}{pxsys}{10.9091}{185} 
\glyphat{120.725}{101.965}{NewPXMI}{10.9091}{35} 
\glyphat{130.150}{101.965}{pxsys}{10.9091}{186} 
\glyphat{137.187}{101.965}{NewPXMI_gnu}{10.9091}{55} 
}
\layer{
\glyphat{148.085}{101.965}{NewPXMI}{10.9091}{35} 
\wordat{160.231}{101.965}{zpl-Regular-lf-t1}{10.9090}{13.5697}{for}
\wordat{176.528}{101.965}{zpl-Regular-lf-t1}{10.9090}{23.6042}{large}
\glyphat{203.079}{101.965}{NewPXMI}{10.9091}{45} 
\wordat{211.741}{101.965}{zpl-Regular-lf-t1}{10.9090}{2.6945}{.}
\wordat{218.370}{101.965}{zpl-Regular-lf-t1}{10.9090}{30.3514}{Hence}
\wordat{251.448}{101.965}{zpl-Regular-lf-t1}{10.9090}{15.1110}{the}
\wordat{269.286}{101.965}{zpl-Regular-lf-t1}{10.9090}{27.7215}{initial}
\wordat{299.734}{101.965}{zpl-Regular-lf-t1}{10.9090}{25.7599}{block}
\wordat{328.221}{101.965}{zpl-Regular-lf-t1}{10.9090}{18.2475}{and}
\wordat{349.195}{101.965}{zpl-Regular-lf-t1}{10.9090}{11.2201}{its}
\wordat{363.142}{101.965}{zpl-Regular-lf-t1}{10.9090}{18.7002}{first}
\wordat{384.569}{101.965}{zpl-Regular-lf-t1}{10.9090}{30.1251}{return}
\wordat{417.421}{101.965}{zpl-Regular-lf-t1}{10.9090}{14.8092}{are}
\wordat{434.957}{101.965}{zpl-Regular-lf-t1}{10.9090}{35.6219}{disjoint}
\wordat{473.306}{101.965}{zpl-Regular-lf-t1}{10.9090}{18.2475}{and}
\wordat{494.270}{101.965}{zpl-Regular-lf-t1}{10.9090}{21.6318}{both}
\wordat{79.370}{87.874}{zpl-Regular-lf-t1}{10.9090}{18.2400}{end}
\wordat{100.337}{87.874}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\glyphat{115.054}{87.874}{NewPXMI}{10.9091}{45} 
\wordat{123.715}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{130.381}{87.874}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\glyphat{149.712}{87.874}{NewPXMI}{10.9091}{58} 
\glyphat{158.188}{87.874}{pxmiaX}{10.9091}{61} 
\wordat{168.519}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{176.701}{87.874}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{194.723}{87.874}{zpl-Regular-lf-t1}{10.9090}{27.0546}{lower}
\wordat{224.505}{87.874}{zpl-Regular-lf-t1}{10.9090}{31.5818}{bound}
\wordat{258.814}{87.874}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{271.130}{87.874}{zpl-Regular-lf-t1}{10.9090}{17.8691}{this}
\wordat{291.727}{87.874}{zpl-Regular-lf-t1}{10.9090}{26.3018}{order}
\wordat{320.756}{87.874}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{331.283}{87.874}{zpl-Regular-lf-t1}{10.9090}{18.4691}{due}
\wordat{352.479}{87.874}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\wordat{364.610}{87.874}{zpl-Regular-lf-t1}{10.9090}{28.0582}{Erd\char174{}s}
\wordat{395.396}{87.874}{zpl-Regular-lf-t1}{10.9090}{3.6327}{[}
\wordat{399.028}{87.874}{zpl-Regular-lf-t1}{10.9090}{5.4546}{8}
\wordat{404.483}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{409.937}{87.874}{zpl-Regular-lf-t1}{10.9090}{9.2836}{p.}
\wordat{421.948}{87.874}{zpl-Regular-lf-t1}{10.9090}{22.7237}{182].}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(233.737,327.670){\rule{5.455bp}{0.644bp}}
\put(431.164,125.658){\rule{8.880bp}{0.638bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(462.379,502.233){\hyperlink{sheet39}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(464.580,396.677){\hyperlink{sheet39}{\linkarea{\rule{21.084bp}{12.335bp}}}}
\put(452.433,380.062){\hyperlink{sheet39}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(303.733,179.709){\hyperlink{sheet39}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(163.194,157.116){\hyperlink{sheet39}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(238.745,157.116){\hyperlink{sheet38}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(288.112,157.116){\hyperlink{sheet38}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(183.963,142.316){\hyperlink{sheet38}{\linkarea{\rule{21.083bp}{13.043bp}}}}
\put(324.575,112.693){\hyperlink{sheet39}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(493.277,112.693){\hyperlink{sheet38}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(398.026,86.643){\hyperlink{sheet48}{\linkarea{\rule{7.447bp}{9.602bp}}}}
}}
\finishsheet
\startsheet{41}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{41}
\wordat{79.370}{751.561}{zpl-Bold-lf-t1}{11.9550}{14.9440}{16.}
\wordat{100.531}{751.561}{zpl-Bold-lf-t1}{11.9550}{31.6932}{Equal}
\wordat{135.213}{751.561}{zpl-Bold-lf-t1}{11.9550}{38.5197}{divisor}
\wordat{176.721}{751.561}{zpl-Bold-lf-t1}{11.9550}{35.8536}{counts}
\wordat{78.825}{730.496}{zpl-Regular-lf-t1}{10.9090}{27.1172}{Write}
\glyphat{108.906}{730.496}{NewPXMI_gnu}{10.9091}{31} 
\glyphat{114.688}{730.496}{pxsys}{10.9091}{185} 
\glyphat{118.681}{730.496}{NewPXMI}{10.9091}{61} 
\glyphat{125.291}{730.496}{pxsys}{10.9091}{186} 
\wordat{131.920}{730.496}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{148.789}{730.496}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{167.238}{730.496}{zpl-Regular-lf-t1}{10.9090}{38.8898}{number}
\wordat{208.988}{730.496}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{221.617}{730.496}{zpl-Regular-lf-t1}{10.9090}{38.7674}{positive}
\wordat{263.233}{730.496}{zpl-Regular-lf-t1}{10.9090}{39.4684}{divisors}
\wordat{305.561}{730.496}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{318.413}{730.496}{NewPXMI}{10.9091}{61} 
\wordat{327.879}{730.496}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{349.899}{730.496}{NewPXMI_gnu}{10.9091}{36} 
\glyphat{358.037}{730.496}{pxsys}{10.9091}{185} 
\glyphat{362.030}{730.496}{NewPXMI}{10.9091}{61} 
\glyphat{368.641}{730.496}{pxsys}{10.9091}{186} 
\wordat{375.269}{730.496}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{392.138}{730.496}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{410.587}{730.496}{zpl-Regular-lf-t1}{10.9090}{38.8898}{number}
\wordat{452.336}{730.496}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{464.966}{730.496}{zpl-Regular-lf-t1}{10.9090}{11.5835}{its}
\wordat{479.409}{730.496}{zpl-Regular-lf-t1}{10.9090}{36.4975}{distinct}
\wordat{79.043}{716.405}{zpl-Regular-lf-t1}{10.9090}{28.9849}{prime}
\wordat{110.763}{716.405}{zpl-Regular-lf-t1}{10.9090}{34.9920}{factors.}
\wordat{149.727}{716.405}{zpl-Regular-lf-t1}{10.9090}{15.4936}{Let}
\glyphat{168.172}{716.405}{NewPXMI}{10.9091}{27} 
\glyphat{174.674}{716.405}{pxsys}{10.9091}{185} 
\glyphat{178.667}{716.405}{NewPXMI}{10.9091}{45} 
\glyphat{187.328}{716.405}{pxsys}{10.9091}{186} 
\wordat{193.839}{716.405}{zpl-Regular-lf-t1}{10.9090}{11.2920}{be}
\wordat{207.866}{716.405}{zpl-Regular-lf-t1}{10.9090}{15.3404}{the}
\wordat{225.942}{716.405}{zpl-Regular-lf-t1}{10.9090}{49.8838}{maximum}
\wordat{278.562}{716.405}{zpl-Regular-lf-t1}{10.9090}{30.9763}{length}
\wordat{312.273}{716.405}{zpl-Regular-lf-t1}{10.9090}{9.6179}{of}
\wordat{324.638}{716.405}{zpl-Regular-lf-t1}{10.9090}{5.4709}{a}
\wordat{332.844}{716.405}{zpl-Regular-lf-t1}{10.9090}{17.3975}{run}
\wordat{352.977}{716.405}{zpl-Regular-lf-t1}{10.9090}{9.6179}{of}
\wordat{365.330}{716.405}{zpl-Regular-lf-t1}{10.9090}{56.2739}{consecutive}
\wordat{424.340}{716.405}{zpl-Regular-lf-t1}{10.9090}{38.1104}{positive}
\wordat{465.185}{716.405}{zpl-Regular-lf-t1}{10.9090}{38.4277}{integers}
\wordat{506.349}{716.405}{zpl-Regular-lf-t1}{10.9090}{9.5522}{in}
\glyphat{79.370}{702.314}{pxsys}{10.9091}{187} 
\wordat{83.188}{702.314}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{88.970}{702.314}{NewPXMI}{10.9091}{150} 
\glyphat{93.955}{702.314}{NewPXMI}{10.9091}{45} 
\glyphat{102.617}{702.314}{pxsys}{10.9091}{188} 
\wordat{109.163}{702.314}{zpl-Regular-lf-t1}{10.9090}{12.3055}{on}
\wordat{124.195}{702.314}{zpl-Regular-lf-t1}{10.9090}{29.8146}{which}
\wordat{156.737}{702.314}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{174.759}{702.314}{zpl-Regular-lf-t1}{10.9090}{30.8946}{values}
\wordat{208.381}{702.314}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{220.806}{702.314}{NewPXMI_gnu}{10.9091}{31} 
\wordat{229.316}{702.314}{zpl-Regular-lf-t1}{10.9090}{14.9891}{are}
\wordat{247.032}{702.314}{zpl-Regular-lf-t1}{10.9090}{41.8364}{pairwise}
\wordat{291.596}{702.314}{zpl-Regular-lf-t1}{10.9090}{38.5091}{distinct.}
\wordat{334.043}{702.314}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{352.828}{702.314}{zpl-Regular-lf-t1}{10.9090}{58.3746}{background}
\wordat{413.930}{702.314}{zpl-Regular-lf-t1}{10.9090}{15.0764}{see}
\wordat{431.734}{702.314}{zpl-Regular-lf-t1}{10.9090}{3.6327}{[}
\wordat{435.367}{702.314}{zpl-Regular-lf-t1}{10.9090}{5.4546}{9}
\wordat{440.821}{702.314}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{446.276}{702.314}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{451.730}{702.314}{zpl-Regular-lf-t1}{10.9090}{6.3600}{].}
\wordat{79.010}{680.253}{zpl-Bold-lf-t1}{10.9090}{43.9611}{Theorem}
\wordat{124.949}{680.253}{zpl-Bold-lf-t1}{10.9090}{21.3818}{16.1.}
\wordat{151.238}{680.253}{zpl-Italic-lf-t1}{10.9090}{13.8233}{We}
\wordat{167.039}{680.253}{zpl-Italic-lf-t1}{10.9090}{19.2116}{have}
\glyphat{188.449}{680.253}{NewPXMI}{10.9091}{27} 
\glyphat{194.951}{680.253}{pxsys}{10.9091}{185} 
\glyphat{198.944}{680.253}{NewPXMI}{10.9091}{45} 
\glyphat{207.605}{680.253}{pxsys}{10.9091}{186} 
\glyphat{214.413}{680.253}{pxsys}{10.9091}{28} 
\glyphat{228.529}{680.253}{NewPXMI}{10.9091}{32} 
\glyphat{236.307}{680.253}{pxsys}{10.9091}{185} 
\glyphat{240.300}{680.253}{NewPXMI}{10.9091}{45} 
\glyphat{248.962}{680.253}{pxsys}{10.9091}{186} 
\wordat{252.731}{684.213}{zpl-Regular-lf-t1}{7.9700}{3.9851}{2}
\wordat{257.214}{680.253}{zpl-Italic-lf-t1}{10.9090}{2.6727}{.}
\wordat{263.575}{680.253}{zpl-Italic-lf-t1}{10.9090}{22.8892}{More}
\wordat{288.442}{680.253}{zpl-Italic-lf-t1}{10.9090}{39.1501}{precisely,}
\wordat{329.720}{680.253}{zpl-Italic-lf-t1}{10.9090}{10.6909}{let}
\glyphat{342.606}{680.253}{NewPXMI}{10.9091}{60} 
\glyphat{351.441}{678.616}{NewPXMI}{7.9701}{56} 
\glyphat{357.584}{680.253}{pxmiaX}{10.9091}{61} 
\glyphat{368.351}{680.253}{NewPXMI}{10.9091}{48} 
\glyphat{374.504}{680.253}{pxsys}{10.9091}{184} 
\glyphat{383.002}{680.253}{NewPXMI}{10.9091}{64} 
}
\layer{
\glyphat{388.926}{680.253}{NewPXMI}{10.9091}{56} 
\wordat{392.500}{680.253}{zpl-Italic-lf-t1}{10.9090}{2.6727}{,}
\wordat{397.302}{680.253}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{405.789}{680.253}{pxsys}{10.9091}{20} 
\glyphat{417.102}{680.253}{NewPXMI}{10.9091}{56} 
\glyphat{423.931}{680.253}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{434.720}{680.253}{NewPXMI}{10.9091}{29} 
\wordat{443.885}{680.253}{zpl-Italic-lf-t1}{10.9090}{2.6727}{,}
\wordat{448.685}{680.253}{zpl-Italic-lf-t1}{10.9090}{9.1086}{be}
\wordat{459.772}{680.253}{zpl-Italic-lf-t1}{10.9090}{4.7468}{a}
\wordat{466.507}{680.253}{zpl-Italic-lf-t1}{10.9090}{49.4026}{progression}
\wordat{79.370}{666.162}{zpl-Italic-lf-t1}{10.9090}{7.7819}{of}
\wordat{89.879}{666.162}{zpl-Italic-lf-t1}{10.9090}{33.3693}{positive}
\wordat{125.964}{666.162}{zpl-Italic-lf-t1}{10.9090}{34.1453}{integers}
\wordat{162.826}{666.162}{zpl-Italic-lf-t1}{10.9090}{19.4870}{with}
\wordat{185.039}{666.162}{zpl-Italic-lf-t1}{10.9090}{33.3693}{positive}
\wordat{221.125}{666.162}{zpl-Italic-lf-t1}{10.9090}{19.6271}{step,}
\wordat{243.479}{666.162}{zpl-Italic-lf-t1}{10.9090}{36.7321}{bounded}
\wordat{282.927}{666.162}{zpl-Italic-lf-t1}{10.9090}{10.3794}{by}
\glyphat{296.252}{666.162}{NewPXMI}{10.9091}{45} 
\wordat{307.637}{666.162}{zpl-Italic-lf-t1}{10.9090}{16.1673}{and}
\wordat{326.531}{666.162}{zpl-Italic-lf-t1}{10.9090}{42.5200}{satisfying}
\wordat{371.772}{666.162}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{375.405}{666.162}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.1}
\wordat{394.496}{666.162}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{398.129}{666.162}{zpl-Italic-lf-t1}{10.9090}{2.6945}{.}
\wordat{404.758}{666.162}{zpl-Italic-lf-t1}{10.9090}{6.5855}{If}
\glyphat{414.070}{675.763}{pxsys}{10.9091}{112} 
\glyphat{422.361}{666.162}{NewPXMI}{10.9091}{29} 
\glyphat{434.786}{666.162}{NewPXMI_gnu}{10.9091}{55} 
\wordat{445.357}{666.162}{zpl-Regular-lf-t1}{10.9090}{21.8182}{8192}
\glyphat{467.394}{666.162}{NewPXMI}{10.9091}{32} 
\glyphat{475.172}{666.162}{pxsys}{10.9091}{185} 
\glyphat{479.165}{666.162}{NewPXMI}{10.9091}{45} 
\glyphat{487.827}{666.162}{pxsys}{10.9091}{186} 
\wordat{491.596}{666.162}{zpl-Italic-lf-t1}{10.9090}{2.6945}{,}
\wordat{497.017}{666.162}{zpl-Italic-lf-t1}{10.9090}{18.8834}{then}
\wordat{141.045}{634.398}{zpl-Regular-lf-t1}{10.9090}{5.4545}{\char35{}}
\glyphat{146.500}{634.398}{pxsys}{10.9091}{102} 
\glyphat{151.758}{634.398}{pxsys}{10.9091}{185} 
\glyphat{155.860}{634.398}{NewPXMI}{10.9091}{56} 
\glyphat{159.765}{634.398}{NewPXMI}{10.9091}{150} 
\glyphat{165.296}{634.398}{NewPXMI}{10.9091}{57} 
\glyphat{168.874}{634.398}{pxsys}{10.9091}{186} 
\wordat{175.670}{634.398}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{181.758}{634.398}{NewPXMI}{10.9091}{56} 
\glyphat{188.369}{634.398}{pxmiaX}{10.9091}{60} 
\glyphat{199.463}{634.398}{NewPXMI}{10.9091}{57} 
\glyphat{203.369}{634.398}{NewPXMI}{10.9091}{150} 
\glyphat{210.852}{634.398}{NewPXMI_gnu}{10.9091}{24} 
\wordat{217.523}{638.903}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{222.006}{634.398}{pxsys}{10.9091}{185} 
\glyphat{225.999}{634.398}{NewPXMI}{10.9091}{60} 
\glyphat{234.834}{632.761}{NewPXMI}{7.9701}{56} 
\glyphat{237.946}{634.398}{pxsys}{10.9091}{186} 
\glyphat{244.753}{634.398}{pxmiaX}{10.9091}{61} 
\glyphat{255.084}{634.398}{NewPXMI_gnu}{10.9091}{24} 
\wordat{261.745}{638.903}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{266.228}{634.398}{pxsys}{10.9091}{185} 
\glyphat{270.221}{634.398}{NewPXMI}{10.9091}{60} 
\glyphat{279.375}{632.761}{NewPXMI}{7.9701}{57} 
\glyphat{282.487}{634.398}{pxsys}{10.9091}{186} 
\glyphat{289.294}{634.398}{pxmiaX}{10.9091}{61} 
\wordat{299.625}{634.398}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{305.407}{634.398}{NewPXMI}{10.9091}{150} 
\glyphat{313.000}{634.398}{NewPXMI_gnu}{10.9091}{31} 
\glyphat{318.782}{634.398}{pxsys}{10.9091}{185} 
\glyphat{322.774}{634.398}{NewPXMI}{10.9091}{60} 
\glyphat{331.612}{632.761}{NewPXMI}{7.9701}{56} 
\glyphat{334.725}{634.398}{pxsys}{10.9091}{186} 
\glyphat{341.532}{634.398}{pxmiaX}{10.9091}{61} 
\glyphat{351.972}{634.398}{NewPXMI_gnu}{10.9091}{31} 
\glyphat{357.754}{634.398}{pxsys}{10.9091}{185} 
\glyphat{361.736}{634.398}{NewPXMI}{10.9091}{60} 
\glyphat{370.896}{632.761}{NewPXMI}{7.9701}{57} 
\glyphat{374.008}{634.398}{pxsys}{10.9091}{186} 
\glyphat{377.783}{634.398}{pxsys}{10.9091}{103} 
\glyphat{388.801}{634.398}{pxsys}{10.9091}{21} 
\glyphat{420.111}{641.783}{NewPXMI}{10.9091}{29} 
\wordat{429.275}{645.743}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{403.704}{626.821}{zpl-Regular-lf-t1}{10.9090}{21.8182}{6144}
\glyphat{425.740}{626.821}{NewPXMI}{10.9091}{32} 
\glyphat{433.519}{626.821}{pxsys}{10.9091}{185} 
\glyphat{437.511}{626.821}{NewPXMI}{10.9091}{45} 
\glyphat{446.173}{626.821}{pxsys}{10.9091}{186} 
\glyphat{451.317}{634.398}{NewPXMI}{10.9091}{149} 
\wordat{490.644}{634.398}{zpl-Regular-lf-t1}{10.9090}{26.3564}{(16.1)}
\wordat{78.705}{603.131}{zpl-Italic-lf-t1}{10.9090}{16.3636}{The}
\wordat{97.796}{603.131}{zpl-Italic-lf-t1}{10.9090}{25.0473}{count}
\wordat{125.571}{603.131}{zpl-Italic-lf-t1}{10.9090}{7.2764}{is}
\wordat{135.574}{603.131}{zpl-Italic-lf-t1}{10.9090}{34.8546}{ordered,}
\wordat{173.156}{603.131}{zpl-Italic-lf-t1}{10.9090}{9.0873}{so}
\wordat{184.971}{603.131}{zpl-Italic-lf-t1}{10.9090}{21.2728}{there}
\wordat{208.971}{603.131}{zpl-Italic-lf-t1}{10.9090}{13.0582}{are}
\wordat{224.756}{603.131}{zpl-Italic-lf-t1}{10.9090}{8.4764}{at}
\wordat{235.960}{603.131}{zpl-Italic-lf-t1}{10.9090}{19.7782}{least}
\glyphat{258.683}{603.131}{NewPXMI}{10.9091}{29} 
\wordat{267.846}{607.091}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{272.329}{603.131}{pxsys}{10.9091}{157} 
\glyphat{277.609}{603.131}{pxsys}{10.9091}{185} 
}
\layer{
\wordat{281.384}{603.131}{zpl-Regular-lf-t1}{10.9090}{27.2728}{12288}
\glyphat{308.875}{603.131}{NewPXMI}{10.9091}{32} 
\glyphat{316.653}{603.131}{pxsys}{10.9091}{185} 
\glyphat{320.645}{603.131}{NewPXMI}{10.9091}{45} 
\glyphat{329.307}{603.131}{pxsys}{10.9091}{186} 
\glyphat{333.082}{603.131}{pxsys}{10.9091}{186} 
\wordat{339.584}{603.131}{zpl-Italic-lf-t1}{10.9090}{44.2583}{unordered}
\wordat{386.569}{603.131}{zpl-Italic-lf-t1}{10.9090}{21.7091}{pairs}
\wordat{411.005}{603.131}{zpl-Italic-lf-t1}{10.9090}{7.8763}{of}
\wordat{421.609}{603.131}{zpl-Italic-lf-t1}{10.9090}{33.3164}{distinct}
\wordat{457.653}{603.131}{zpl-Italic-lf-t1}{10.9090}{33.2400}{indices.}
\wordat{79.370}{574.096}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.963}{574.095}{zpl-Regular-lf-t1}{10.9090}{12.9855}{By}
\wordat{126.797}{574.095}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{130.430}{574.095}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.5}
\wordat{149.521}{574.095}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{156.002}{574.095}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{174.451}{574.095}{zpl-Regular-lf-t1}{10.9090}{13.6754}{set}
\glyphat{191.081}{574.095}{NewPXMI}{10.9091}{40} 
\glyphat{200.670}{574.095}{pxmiaX}{10.9091}{61} 
\glyphat{211.165}{574.095}{pxsys}{10.9091}{102} 
\wordat{216.423}{574.095}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\glyphat{225.085}{574.095}{pxsys}{10.9091}{20} 
\glyphat{236.561}{574.095}{NewPXMI}{10.9091}{56} 
\glyphat{243.565}{574.095}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{254.517}{574.095}{NewPXMI}{10.9091}{29} 
\wordat{266.888}{574.095}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{272.812}{574.095}{NewPXMI_gnu}{10.9091}{24} 
\wordat{279.475}{578.055}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{283.959}{574.095}{pxsys}{10.9091}{185} 
\glyphat{287.952}{574.095}{NewPXMI}{10.9091}{60} 
\glyphat{296.787}{572.459}{NewPXMI}{7.9701}{56} 
\glyphat{299.899}{574.095}{pxsys}{10.9091}{186} 
\glyphat{306.870}{574.095}{pxmiaX}{10.9091}{61} 
\wordat{317.364}{574.095}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{322.819}{574.095}{pxsys}{10.9091}{103} 
\wordat{330.931}{574.095}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{350.537}{574.095}{zpl-Regular-lf-t1}{10.9090}{18.8496}{size}
\glyphat{372.563}{574.095}{NewPXMI}{10.9091}{66} 
\glyphat{380.887}{574.095}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{391.839}{574.095}{NewPXMI}{10.9091}{29} 
\glyphat{401.003}{574.095}{pxsys}{10.9091}{157} 
\wordat{406.283}{574.095}{zpl-Regular-lf-t1}{10.9090}{10.9091}{16}
\wordat{417.197}{574.095}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{424.285}{574.095}{zpl-Regular-lf-t1}{10.9090}{11.8060}{To}
\wordat{438.940}{574.095}{zpl-Regular-lf-t1}{10.9090}{32.2135}{bound}
\glyphat{474.324}{574.095}{NewPXMI_gnu}{10.9091}{36} 
\glyphat{482.462}{574.095}{pxsys}{10.9091}{185} 
\glyphat{486.455}{574.095}{NewPXMI}{10.9091}{60} 
\glyphat{495.488}{574.095}{pxsys}{10.9091}{186} 
\wordat{502.111}{574.095}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{79.097}{560.004}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{88.315}{560.004}{pxsys}{10.9091}{20} 
\glyphat{100.261}{560.004}{NewPXMI}{10.9091}{60} 
\glyphat{113.057}{560.004}{pxsys}{10.9091}{20} 
\glyphat{124.992}{560.004}{NewPXMI}{10.9091}{45} 
\wordat{133.653}{560.004}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{139.829}{560.004}{zpl-Regular-lf-t1}{10.9090}{17.0247}{put}
\glyphat{160.325}{560.004}{NewPXMI}{10.9091}{22} 
\glyphat{172.074}{560.004}{pxmiaX}{10.9091}{61} 
\wordat{183.136}{560.004}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{198.332}{560.004}{pxsys}{10.9091}{185} 
\wordat{202.107}{560.004}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{207.780}{560.004}{NewPXMI}{10.9091}{45} 
\glyphat{216.441}{560.004}{pxsys}{10.9091}{186} 
\wordat{220.221}{560.004}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{226.611}{560.004}{NewPXMI}{10.9091}{25} 
\glyphat{239.407}{560.004}{pxmiaX}{10.9091}{61} 
\wordat{250.469}{560.004}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{267.487}{560.004}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{282.684}{560.004}{pxsys}{10.9091}{185} 
\wordat{286.458}{560.004}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{292.131}{560.004}{NewPXMI}{10.9091}{45} 
\glyphat{300.793}{560.004}{pxsys}{10.9091}{186} 
\wordat{307.826}{560.004}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{330.031}{560.004}{NewPXMI}{10.9091}{49} 
\glyphat{339.391}{560.004}{pxmiaX}{10.9091}{61} 
\glyphat{350.458}{569.606}{pxsys}{10.9091}{112} 
\wordat{358.530}{560.004}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{364.203}{560.004}{NewPXMI}{10.9091}{22} 
\wordat{372.189}{560.004}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{380.501}{560.004}{zpl-Regular-lf-t1}{10.9090}{28.3523}{There}
\wordat{412.103}{560.004}{zpl-Regular-lf-t1}{10.9090}{15.2888}{are}
\wordat{430.652}{560.004}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{443.103}{560.004}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{470.551}{560.004}{NewPXMI}{10.9091}{49} 
\wordat{479.405}{560.004}{zpl-Regular-lf-t1}{10.9090}{36.4975}{distinct}
\wordat{79.043}{545.913}{zpl-Regular-lf-t1}{10.9090}{29.4762}{prime}
\wordat{111.423}{545.913}{zpl-Regular-lf-t1}{10.9090}{32.8032}{factors}
\wordat{147.131}{545.913}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{159.226}{545.913}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{186.316}{545.913}{NewPXMI}{10.9091}{49} 
\wordat{191.913}{545.913}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{197.644}{545.913}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{219.598}{545.913}{NewPXMI}{10.9091}{25} 
\glyphat{231.903}{545.913}{pxsys}{10.9091}{20} 
\wordat{243.129}{545.913}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\glyphat{248.584}{555.515}{pxsys}{10.9091}{112} 
\glyphat{256.875}{545.913}{NewPXMI}{10.9091}{22} 
\wordat{267.762}{545.913}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
}
\layer{
\glyphat{296.096}{545.913}{NewPXMI}{10.9091}{49} 
\glyphat{304.965}{545.913}{pxsys}{10.9091}{20} 
\wordat{316.191}{545.913}{zpl-Regular-lf-t1}{10.9090}{5.4546}{8}
\glyphat{321.863}{545.913}{NewPXMI}{10.9091}{32} 
\glyphat{329.641}{545.913}{pxsys}{10.9091}{185} 
\glyphat{333.634}{545.913}{NewPXMI}{10.9091}{45} 
\glyphat{342.296}{545.913}{pxsys}{10.9091}{186} 
\wordat{346.070}{545.913}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{353.314}{545.913}{zpl-Regular-lf-t1}{10.9090}{15.1331}{All}
\wordat{371.351}{545.913}{zpl-Regular-lf-t1}{10.9090}{50.7292}{remaining}
\wordat{424.985}{545.913}{zpl-Regular-lf-t1}{10.9090}{29.4761}{prime}
\wordat{457.354}{545.913}{zpl-Regular-lf-t1}{10.9090}{32.8143}{factors}
\wordat{493.072}{545.913}{zpl-Regular-lf-t1}{10.9090}{22.8332}{have}
\wordat{79.370}{531.822}{zpl-Regular-lf-t1}{10.9090}{48.6262}{logarithm}
\wordat{130.767}{531.822}{zpl-Regular-lf-t1}{10.9090}{34.9953}{greater}
\wordat{168.544}{531.822}{zpl-Regular-lf-t1}{10.9090}{22.2991}{than}
\wordat{193.622}{531.822}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{210.749}{531.822}{NewPXMI}{10.9091}{49} 
\glyphat{219.444}{531.822}{pxsys}{10.9091}{21} 
\glyphat{230.702}{531.822}{NewPXMI}{10.9091}{25} 
\glyphat{239.735}{531.822}{pxsys}{10.9091}{157} 
\wordat{245.015}{531.822}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{250.474}{531.822}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{256.049}{531.822}{zpl-Regular-lf-t1}{10.9090}{24.7025}{since}
\wordat{283.522}{531.822}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{289.195}{531.822}{NewPXMI}{10.9091}{22} 
\glyphat{300.278}{531.822}{pxsys}{10.9091}{21} 
\wordat{311.329}{531.822}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{326.526}{531.822}{pxsys}{10.9091}{185} 
\wordat{330.300}{531.822}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{335.973}{531.822}{NewPXMI}{10.9091}{45} 
\glyphat{344.635}{531.822}{pxsys}{10.9091}{186} 
\wordat{348.407}{531.822}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{355.273}{531.822}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{376.670}{531.822}{zpl-Regular-lf-t1}{10.9090}{21.2531}{sum}
\wordat{400.705}{531.822}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{413.257}{531.822}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{431.628}{531.822}{zpl-Regular-lf-t1}{10.9090}{53.3441}{logarithms}
\wordat{487.754}{531.822}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{500.305}{531.822}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{79.370}{517.731}{zpl-Regular-lf-t1}{10.9090}{35.7818}{distinct}
\wordat{117.879}{517.731}{zpl-Regular-lf-t1}{10.9090}{28.8982}{prime}
\wordat{149.505}{517.731}{zpl-Regular-lf-t1}{10.9090}{32.1600}{factors}
\wordat{184.392}{517.731}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{194.919}{517.731}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{206.657}{517.731}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\wordat{232.992}{517.731}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{250.228}{517.731}{NewPXMI}{10.9091}{60} 
\glyphat{262.283}{517.731}{pxsys}{10.9091}{20} 
\glyphat{273.487}{517.731}{NewPXMI}{10.9091}{22} 
\wordat{281.472}{517.731}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{288.137}{517.731}{zpl-Regular-lf-t1}{10.9090}{24.2400}{Thus}
\glyphat{177.950}{492.681}{NewPXMI_gnu}{10.9091}{36} 
\glyphat{186.088}{492.681}{pxsys}{10.9091}{185} 
\glyphat{190.081}{492.681}{NewPXMI}{10.9091}{60} 
\glyphat{199.114}{492.681}{pxsys}{10.9091}{186} 
\glyphat{205.921}{492.681}{pxsys}{10.9091}{20} 
\wordat{216.906}{492.681}{zpl-Regular-lf-t1}{10.9090}{10.9091}{10}
\glyphat{228.034}{492.681}{NewPXMI}{10.9091}{32} 
\glyphat{235.812}{492.681}{pxsys}{10.9091}{185} 
\glyphat{239.805}{492.681}{NewPXMI}{10.9091}{45} 
\glyphat{248.466}{492.681}{pxsys}{10.9091}{186} 
\glyphat{252.568}{492.681}{NewPXMI}{10.9091}{150} 
\glyphat{279.252}{492.681}{NewPXMI}{10.9091}{68} 
\wordat{288.896}{492.681}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{291.623}{492.681}{pxmiaX}{10.9091}{61} 
\glyphat{301.954}{492.681}{pxsys}{10.9091}{98} 
\wordat{307.190}{492.681}{zpl-Regular-lf-t1}{10.9090}{10.9091}{10}
\glyphat{318.317}{492.681}{NewPXMI}{10.9091}{32} 
\glyphat{326.096}{492.681}{pxsys}{10.9091}{185} 
\glyphat{330.088}{492.681}{NewPXMI}{10.9091}{45} 
\glyphat{338.750}{492.681}{pxsys}{10.9091}{186} 
\glyphat{342.525}{492.681}{pxsys}{10.9091}{99} 
\glyphat{349.856}{492.681}{pxsys}{10.9091}{184} 
\wordat{359.576}{492.681}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{368.063}{492.681}{pxsys}{10.9091}{20} 
\wordat{379.048}{492.681}{zpl-Regular-lf-t1}{10.9090}{10.9091}{12}
\glyphat{390.176}{492.681}{NewPXMI}{10.9091}{32} 
\glyphat{397.954}{492.681}{pxsys}{10.9091}{185} 
\glyphat{401.947}{492.681}{NewPXMI}{10.9091}{45} 
\glyphat{410.608}{492.681}{pxsys}{10.9091}{186} 
\glyphat{414.710}{492.681}{NewPXMI}{10.9091}{150} 
\wordat{79.370}{467.631}{zpl-Regular-lf-t1}{10.9090}{26.2569}{using}
\glyphat{108.547}{467.631}{NewPXMI}{10.9091}{32} 
\glyphat{116.325}{467.631}{pxsys}{10.9091}{185} 
\glyphat{120.318}{467.631}{NewPXMI}{10.9091}{45} 
\glyphat{128.980}{467.631}{pxsys}{10.9091}{186} 
\glyphat{135.787}{467.631}{pxsys}{10.9091}{21} 
\wordat{146.772}{467.631}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{152.227}{467.631}{pxsys}{10.9091}{157} 
\wordat{157.507}{467.631}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{162.956}{467.631}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{169.563}{467.631}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\wordat{187.994}{467.631}{zpl-Regular-lf-t1}{10.9090}{49.6807}{squarefree}
\glyphat{240.592}{467.631}{NewPXMI}{10.9091}{60} 
\wordat{252.326}{467.631}{zpl-Regular-lf-t1}{10.9090}{13.5988}{we}
\wordat{268.630}{467.631}{zpl-Regular-lf-t1}{10.9090}{21.9057}{have}
\glyphat{293.350}{467.631}{NewPXMI_gnu}{10.9091}{31} 
\glyphat{299.132}{467.631}{pxsys}{10.9091}{185} 
\glyphat{303.125}{467.631}{NewPXMI}{10.9091}{60} 
}
\layer{
\glyphat{312.157}{467.631}{pxsys}{10.9091}{186} 
\glyphat{318.965}{467.631}{pxmiaX}{10.9091}{61} 
\wordat{329.295}{467.631}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{334.984}{471.591}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{340.930}{471.591}{pxsys}{7.9701}{185} 
\glyphat{343.847}{471.591}{NewPXMI}{7.9701}{60} 
\glyphat{350.446}{471.591}{pxsys}{7.9701}{186} 
\wordat{353.702}{467.631}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{360.309}{467.631}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\wordat{378.737}{467.631}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{387.224}{467.631}{pxsys}{10.9091}{20} 
\glyphat{398.973}{467.631}{NewPXMI}{10.9091}{57} 
\glyphat{405.802}{467.631}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{416.482}{467.631}{NewPXMI}{10.9091}{68} 
\wordat{425.796}{467.631}{zpl-Regular-lf-t1}{10.9090}{11.7172}{let}
\glyphat{440.433}{467.631}{NewPXMI}{10.9091}{61} 
\glyphat{447.275}{465.995}{NewPXMI}{7.9701}{57} 
\wordat{453.089}{467.631}{zpl-Regular-lf-t1}{10.9090}{26.7380}{count}
\wordat{482.532}{467.631}{zpl-Regular-lf-t1}{10.9090}{33.3770}{indices}
\glyphat{79.697}{453.540}{NewPXMI}{10.9091}{56} 
\glyphat{86.308}{453.540}{pxsys}{10.9091}{50} 
\glyphat{96.039}{453.540}{NewPXMI}{10.9091}{40} 
\wordat{105.151}{453.540}{zpl-Regular-lf-t1}{10.9090}{22.0291}{with}
\glyphat{130.235}{453.540}{NewPXMI_gnu}{10.9091}{36} 
\glyphat{138.373}{453.540}{pxsys}{10.9091}{185} 
\glyphat{142.366}{453.540}{NewPXMI}{10.9091}{60} 
\glyphat{151.201}{451.904}{NewPXMI}{7.9701}{56} 
\glyphat{154.313}{453.540}{pxsys}{10.9091}{186} 
\glyphat{161.120}{453.540}{pxmiaX}{10.9091}{61} 
\glyphat{172.215}{453.540}{NewPXMI}{10.9091}{57} 
\wordat{175.788}{453.540}{zpl-Regular-lf-t1}{10.9090}{2.6891}{.}
\wordat{182.414}{453.540}{zpl-Regular-lf-t1}{10.9090}{26.1918}{Write}
\glyphat{211.442}{453.540}{NewPXMI}{10.9091}{37} 
\wordat{221.378}{453.540}{zpl-Regular-lf-t1}{10.9090}{13.5423}{for}
\wordat{237.642}{453.540}{zpl-Regular-lf-t1}{10.9090}{15.0804}{the}
\wordat{255.454}{453.540}{zpl-Regular-lf-t1}{10.9090}{26.9017}{count}
\wordat{285.077}{453.540}{zpl-Regular-lf-t1}{10.9090}{12.1332}{on}
\wordat{299.932}{453.540}{zpl-Regular-lf-t1}{10.9090}{15.0805}{the}
\wordat{317.744}{453.540}{zpl-Regular-lf-t1}{10.9090}{15.4785}{left}
\wordat{335.944}{453.540}{zpl-Regular-lf-t1}{10.9090}{9.4549}{of}
\wordat{348.212}{453.540}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{351.845}{453.540}{zpl-Regular-lf-t1}{10.9090}{19.0909}{16.1}
\wordat{370.936}{453.540}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{374.568}{453.540}{zpl-Regular-lf-t1}{10.9090}{2.6891}{.}
\wordat{381.194}{453.540}{zpl-Regular-lf-t1}{10.9090}{35.9801}{Among}
\wordat{419.895}{453.540}{zpl-Regular-lf-t1}{10.9090}{15.0912}{the}
\glyphat{437.924}{453.540}{NewPXMI}{10.9091}{61} 
\wordat{444.535}{457.622}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{444.766}{449.420}{NewPXMI}{7.9701}{57} 
\wordat{451.743}{453.540}{zpl-Regular-lf-t1}{10.9090}{37.6581}{ordered}
\wordat{492.122}{453.540}{zpl-Regular-lf-t1}{10.9090}{23.7823}{pairs}
\wordat{79.370}{438.214}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{91.621}{438.214}{zpl-Regular-lf-t1}{10.9090}{17.5309}{one}
\wordat{111.879}{438.214}{zpl-Regular-lf-t1}{10.9090}{32.3564}{group,}
\glyphat{147.181}{438.214}{NewPXMI}{10.9091}{61} 
\glyphat{154.022}{436.577}{NewPXMI}{7.9701}{57} 
\wordat{159.862}{438.214}{zpl-Regular-lf-t1}{10.9090}{11.5746}{lie}
\wordat{174.164}{438.214}{zpl-Regular-lf-t1}{10.9090}{12.3055}{on}
\wordat{189.197}{438.214}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{207.218}{438.214}{zpl-Regular-lf-t1}{10.9090}{45.0219}{diagonal.}
\wordat{256.178}{438.214}{zpl-Regular-lf-t1}{10.9090}{44.0291}{Cauchy\char39{}s}
\wordat{302.935}{438.214}{zpl-Regular-lf-t1}{10.9090}{48.8619}{inequality}
\wordat{354.524}{438.214}{zpl-Regular-lf-t1}{10.9090}{43.7891}{therefore}
\wordat{401.040}{438.214}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\glyphat{239.968}{410.627}{NewPXMI}{10.9091}{66} 
\wordat{244.866}{415.132}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{252.380}{410.627}{pxsys}{10.9091}{20} 
\glyphat{263.475}{410.627}{NewPXMI}{10.9091}{68} 
\glyphat{271.901}{422.387}{txexs}{11.4873}{213} 
\glyphat{278.471}{397.275}{NewPXMI}{7.9701}{57} 
\glyphat{289.134}{410.627}{NewPXMI}{10.9091}{61} 
\wordat{295.744}{415.132}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{295.975}{406.931}{NewPXMI}{7.9701}{57} 
\glyphat{303.258}{410.627}{pxmiaX}{10.9091}{61} 
\glyphat{313.698}{410.627}{NewPXMI}{10.9091}{68} 
\glyphat{320.309}{410.627}{pxsys}{10.9091}{185} 
\glyphat{324.411}{410.627}{NewPXMI}{10.9091}{66} 
\glyphat{331.731}{410.627}{pxsys}{10.9091}{184} 
\glyphat{341.560}{410.627}{NewPXMI}{10.9091}{37} 
\glyphat{348.771}{410.627}{pxsys}{10.9091}{186} 
\glyphat{352.720}{410.627}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{371.061}{zpl-Regular-lf-t1}{10.9090}{25.8264}{Since}
\glyphat{108.873}{371.061}{NewPXMI}{10.9091}{29} 
\glyphat{122.084}{371.061}{pxsys}{10.9091}{21} 
\glyphat{134.079}{380.663}{pxsys}{10.9091}{112} 
\glyphat{142.370}{371.061}{NewPXMI}{10.9091}{29} 
\glyphat{155.810}{371.061}{NewPXMI_gnu}{10.9091}{55} 
\wordat{167.395}{371.061}{zpl-Regular-lf-t1}{10.9090}{21.8182}{8192}
\glyphat{189.432}{371.061}{NewPXMI}{10.9091}{32} 
\glyphat{197.210}{371.061}{pxsys}{10.9091}{185} 
\glyphat{201.203}{371.061}{NewPXMI}{10.9091}{45} 
\glyphat{209.865}{371.061}{pxsys}{10.9091}{186} 
\wordat{217.093}{371.061}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{239.717}{371.061}{NewPXMI}{10.9091}{66} 
\glyphat{248.892}{371.061}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{260.695}{371.061}{NewPXMI}{10.9091}{29} 
\glyphat{269.859}{371.061}{pxsys}{10.9091}{157} 
\wordat{275.139}{371.061}{zpl-Regular-lf-t1}{10.9090}{10.9091}{16}
\wordat{286.043}{371.061}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{292.463}{371.061}{zpl-Regular-lf-t1}{10.9090}{14.1761}{we}
}
\layer{
\wordat{310.100}{371.061}{zpl-Regular-lf-t1}{10.9090}{22.8332}{have}
\wordat{336.394}{371.061}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{341.958}{371.061}{NewPXMI}{10.9091}{68} 
\glyphat{352.616}{371.061}{pxsys}{10.9091}{20} 
\glyphat{364.943}{371.061}{NewPXMI}{10.9091}{66} 
\wordat{369.837}{371.061}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{376.257}{371.061}{zpl-Regular-lf-t1}{10.9090}{37.8327}{whence}
\glyphat{417.877}{371.061}{NewPXMI}{10.9091}{66} 
\wordat{422.775}{375.021}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{431.304}{371.061}{pxsys}{10.9091}{20} 
\wordat{443.304}{371.061}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{448.868}{371.061}{NewPXMI}{10.9091}{68} 
\glyphat{455.588}{371.061}{NewPXMI}{10.9091}{37} 
\wordat{462.796}{371.061}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{471.709}{371.061}{zpl-Regular-lf-t1}{10.9090}{44.1975}{Inserting}
\wordat{79.370}{356.970}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{98.242}{356.970}{zpl-Regular-lf-t1}{10.9090}{36.9314}{bounds}
\wordat{138.445}{356.970}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{156.058}{356.970}{NewPXMI}{10.9091}{66} 
\glyphat{161.283}{356.970}{NewPXMI}{10.9091}{150} 
\glyphat{166.160}{356.970}{NewPXMI}{10.9091}{68} 
\wordat{176.040}{356.970}{zpl-Regular-lf-t1}{10.9090}{29.5096}{yields}
\wordat{208.823}{356.970}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{212.456}{356.970}{zpl-Regular-lf-t1}{10.9090}{19.0909}{16.1}
\wordat{231.547}{356.970}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{235.179}{356.970}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{243.536}{356.970}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\glyphat{263.631}{356.970}{NewPXMI}{10.9091}{64} 
\glyphat{273.013}{356.970}{pxmiaX}{10.9091}{61} 
\wordat{284.107}{356.970}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{289.557}{356.970}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{295.744}{356.970}{zpl-Regular-lf-t1}{10.9090}{42.6731}{pairwise}
\wordat{341.688}{356.970}{zpl-Regular-lf-t1}{10.9090}{36.4975}{distinct}
\wordat{381.468}{356.970}{zpl-Regular-lf-t1}{10.9090}{34.7505}{divisor}
\wordat{419.490}{356.970}{zpl-Regular-lf-t1}{10.9090}{32.5473}{counts}
\wordat{455.309}{356.970}{zpl-Regular-lf-t1}{10.9090}{21.6982}{thus}
\wordat{480.279}{356.970}{zpl-Regular-lf-t1}{10.9090}{35.6295}{require}
\glyphat{79.588}{342.879}{NewPXMI}{10.9091}{29} 
\glyphat{91.784}{342.879}{pxsys}{10.9091}{20} 
\wordat{102.770}{342.879}{zpl-Regular-lf-t1}{10.9090}{21.8182}{8192}
\wordat{124.583}{346.839}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{129.285}{342.879}{NewPXMI}{10.9091}{32} 
\glyphat{137.063}{342.879}{pxsys}{10.9091}{185} 
\glyphat{141.056}{342.879}{NewPXMI}{10.9091}{45} 
\glyphat{149.718}{342.879}{pxsys}{10.9091}{186} 
\wordat{153.492}{346.839}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{157.975}{342.879}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(508.595,342.879){\scalebox{0.9998}{$\square$}}
\wordat{92.387}{319.822}{zpl-Regular-lf-t1}{10.9090}{18.2984}{The}
\wordat{113.407}{319.822}{zpl-Regular-lf-t1}{10.9090}{18.2109}{two}
\wordat{134.340}{319.822}{zpl-Regular-lf-t1}{10.9090}{34.1263}{indices}
\wordat{171.188}{319.822}{zpl-Regular-lf-t1}{10.9090}{23.5124}{need}
\wordat{197.433}{319.822}{zpl-Regular-lf-t1}{10.9090}{15.7296}{not}
\wordat{215.885}{319.822}{zpl-Regular-lf-t1}{10.9090}{11.2807}{be}
\wordat{229.887}{319.822}{zpl-Regular-lf-t1}{10.9090}{42.9148}{adjacent.}
\wordat{276.737}{319.822}{zpl-Regular-lf-t1}{10.9090}{18.2983}{The}
\wordat{297.757}{319.822}{zpl-Regular-lf-t1}{10.9090}{20.8015}{next}
\wordat{321.280}{319.822}{zpl-Regular-lf-t1}{10.9090}{43.4942}{corollary}
\wordat{367.496}{319.822}{zpl-Regular-lf-t1}{10.9090}{24.8678}{gives}
\wordat{395.097}{319.822}{zpl-Regular-lf-t1}{10.9090}{18.2109}{two}
\wordat{416.030}{319.822}{zpl-Regular-lf-t1}{10.9090}{62.4702}{formulations}
\wordat{481.222}{319.822}{zpl-Regular-lf-t1}{10.9090}{13.7620}{for}
\wordat{497.706}{319.822}{zpl-Regular-lf-t1}{10.9090}{18.2000}{real}
\wordat{79.370}{305.731}{zpl-Regular-lf-t1}{10.9090}{51.1855}{endpoints.}
\wordat{79.370}{283.670}{zpl-Bold-lf-t1}{10.9090}{48.6040}{Corollary}
\wordat{131.668}{283.670}{zpl-Bold-lf-t1}{10.9090}{22.2546}{16.2.}
\wordat{158.841}{283.670}{zpl-Italic-lf-t1}{10.9090}{14.2207}{Set}
\glyphat{176.971}{283.670}{NewPXMI}{10.9091}{27} 
\glyphat{183.473}{283.670}{pxsys}{10.9091}{185} 
\glyphat{187.575}{283.670}{NewPXMI}{10.9091}{71} 
\glyphat{193.575}{283.670}{pxsys}{10.9091}{186} 
\glyphat{201.724}{283.670}{pxmiaX}{10.9091}{61} 
\glyphat{213.615}{283.670}{NewPXMI}{10.9091}{27} 
\glyphat{220.116}{283.670}{pxsys}{10.9091}{185} 
\glyphat{223.891}{283.670}{pxsys}{10.9091}{98} 
\glyphat{229.455}{283.670}{NewPXMI}{10.9091}{71} 
\glyphat{235.455}{283.670}{pxsys}{10.9091}{99} 
\glyphat{240.364}{283.670}{pxsys}{10.9091}{186} 
\wordat{247.834}{283.670}{zpl-Italic-lf-t1}{10.9090}{12.1955}{for}
\wordat{263.724}{283.670}{zpl-Italic-lf-t1}{10.9090}{16.4239}{real}
\glyphat{284.169}{283.670}{NewPXMI}{10.9091}{71} 
\glyphat{294.544}{283.670}{pxsys}{10.9091}{21} 
\wordat{306.871}{283.670}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{312.326}{283.670}{zpl-Italic-lf-t1}{10.9090}{2.7818}{.}
\wordat{321.951}{283.670}{zpl-Italic-lf-t1}{10.9090}{15.1331}{For}
\wordat{340.778}{283.670}{zpl-Italic-lf-t1}{10.9090}{24.1128}{every}
\wordat{368.586}{283.670}{zpl-Italic-lf-t1}{10.9090}{49.1492}{sufficiently}
\wordat{421.429}{283.670}{zpl-Italic-lf-t1}{10.9090}{21.7094}{large}
\wordat{446.833}{283.670}{zpl-Italic-lf-t1}{10.9090}{16.4239}{real}
\glyphat{467.278}{283.670}{NewPXMI}{10.9091}{71} 
\wordat{473.278}{283.670}{zpl-Italic-lf-t1}{10.9090}{2.7818}{,}
\wordat{479.999}{283.670}{zpl-Italic-lf-t1}{10.9090}{12.1955}{we}
\wordat{495.889}{283.670}{zpl-Italic-lf-t1}{10.9090}{20.0179}{have}
\glyphat{79.588}{269.578}{NewPXMI}{10.9091}{27} 
\glyphat{86.090}{269.578}{pxsys}{10.9091}{185} 
\glyphat{90.192}{269.578}{NewPXMI}{10.9091}{71} 
\glyphat{96.192}{269.578}{pxsys}{10.9091}{186} 
\glyphat{102.999}{269.578}{pxsys}{10.9091}{20} 
\glyphat{113.984}{269.578}{pxsys}{10.9091}{185} 
\wordat{117.759}{269.578}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
}
\layer{
\glyphat{135.093}{269.578}{NewPXMI}{10.9091}{71} 
\glyphat{141.093}{269.578}{pxsys}{10.9091}{186} 
\wordat{144.870}{273.538}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{149.354}{269.578}{zpl-Italic-lf-t1}{10.9090}{2.7818}{,}
\wordat{154.851}{269.578}{zpl-Italic-lf-t1}{10.9090}{16.6909}{and}
\wordat{174.257}{269.578}{zpl-Italic-lf-t1}{10.9090}{13.3305}{the}
\wordat{190.302}{269.578}{zpl-Italic-lf-t1}{10.9090}{34.8506}{interval}
\glyphat{227.872}{269.578}{pxsys}{10.9091}{187} 
\glyphat{232.017}{269.578}{NewPXMI}{10.9091}{71} 
\glyphat{238.345}{269.578}{NewPXMI}{10.9091}{150} 
\glyphat{243.439}{269.578}{NewPXMI}{10.9091}{71} 
\glyphat{251.828}{269.578}{pxsys}{10.9091}{184} 
\glyphat{261.527}{269.578}{pxsys}{10.9091}{185} 
\wordat{265.301}{269.578}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{282.647}{269.578}{NewPXMI}{10.9091}{71} 
\glyphat{288.647}{269.578}{pxsys}{10.9091}{186} 
\wordat{292.419}{273.538}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{296.902}{269.578}{pxsys}{10.9091}{188} 
\wordat{303.435}{269.578}{zpl-Italic-lf-t1}{10.9090}{37.7438}{contains}
\wordat{343.894}{269.578}{zpl-Italic-lf-t1}{10.9090}{16.5685}{two}
\wordat{363.177}{269.578}{zpl-Italic-lf-t1}{10.9090}{33.9938}{distinct}
\wordat{399.886}{269.578}{zpl-Italic-lf-t1}{10.9090}{44.6316}{squarefree}
\wordat{447.233}{269.578}{zpl-Italic-lf-t1}{10.9090}{35.2624}{integers}
\wordat{485.210}{269.578}{zpl-Italic-lf-t1}{10.9090}{30.7002}{having}
\wordat{79.370}{255.487}{zpl-Italic-lf-t1}{10.9090}{13.0582}{the}
\wordat{95.155}{255.487}{zpl-Italic-lf-t1}{10.9090}{21.8182}{same}
\wordat{119.701}{255.487}{zpl-Italic-lf-t1}{10.9090}{34.1564}{number}
\wordat{156.585}{255.487}{zpl-Italic-lf-t1}{10.9090}{7.8764}{of}
\wordat{167.188}{255.487}{zpl-Italic-lf-t1}{10.9090}{37.1673}{divisors.}
\wordat{79.370}{226.452}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.963}{226.452}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{132.058}{226.452}{NewPXMI}{10.9091}{71} 
\glyphat{143.393}{226.452}{pxsys}{10.9091}{20} 
\glyphat{156.996}{226.452}{NewPXMI}{10.9091}{73} 
\glyphat{167.720}{226.452}{pxsys}{10.9091}{20} 
\glyphat{181.334}{226.452}{NewPXMI}{10.9091}{71} 
\wordat{187.329}{230.412}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{196.196}{226.452}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{219.745}{226.452}{NewPXMI}{10.9091}{71} 
\wordat{230.129}{226.452}{zpl-Regular-lf-t1}{10.9090}{54.1676}{sufficiently}
\wordat{288.681}{226.452}{zpl-Regular-lf-t1}{10.9090}{27.1728}{large,}
\wordat{320.651}{226.452}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{335.847}{226.452}{pxsys}{10.9091}{185} 
\wordat{339.622}{226.452}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{345.076}{226.452}{pxsys}{10.9091}{98} 
\glyphat{350.640}{226.452}{NewPXMI}{10.9091}{73} 
\glyphat{356.029}{226.452}{pxsys}{10.9091}{99} 
\glyphat{360.938}{226.452}{pxsys}{10.9091}{186} 
\glyphat{370.047}{226.452}{pxsys}{10.9091}{20} 
\wordat{383.324}{226.452}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\wordat{390.600}{226.452}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{407.946}{226.452}{NewPXMI}{10.9091}{71} 
\wordat{418.324}{226.452}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{441.546}{226.452}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{458.564}{226.452}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{473.761}{226.452}{pxsys}{10.9091}{185} 
\wordat{477.535}{226.452}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{482.990}{226.452}{pxsys}{10.9091}{98} 
\glyphat{488.553}{226.452}{NewPXMI}{10.9091}{73} 
\glyphat{493.942}{226.452}{pxsys}{10.9091}{99} 
\glyphat{498.851}{226.452}{pxsys}{10.9091}{186} 
\glyphat{507.950}{226.452}{pxsys}{10.9091}{21} 
\wordat{79.370}{212.361}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{96.388}{212.361}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{113.723}{212.361}{NewPXMI}{10.9091}{71} 
\glyphat{123.748}{212.361}{pxsys}{10.9091}{21} 
\wordat{135.715}{212.361}{zpl-Regular-lf-t1}{10.9090}{27.2727}{65536}
\wordat{162.990}{212.361}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{171.847}{212.361}{zpl-Regular-lf-t1}{10.9090}{7.3774}{It}
\wordat{182.663}{212.361}{zpl-Regular-lf-t1}{10.9090}{35.7297}{follows}
\wordat{221.831}{212.361}{zpl-Regular-lf-t1}{10.9090}{19.4616}{that}
\glyphat{244.728}{212.361}{pxsys}{10.9091}{185} 
\wordat{248.503}{212.361}{zpl-Regular-lf-t1}{10.9090}{21.8182}{8192}
\glyphat{270.539}{212.361}{NewPXMI}{10.9091}{32} 
\glyphat{278.317}{212.361}{pxsys}{10.9091}{185} 
\glyphat{282.092}{212.361}{pxsys}{10.9091}{98} 
\glyphat{287.655}{212.361}{NewPXMI}{10.9091}{73} 
\glyphat{293.044}{212.361}{pxsys}{10.9091}{99} 
\glyphat{297.953}{212.361}{pxsys}{10.9091}{186} 
\glyphat{301.728}{212.361}{pxsys}{10.9091}{186} 
\wordat{305.503}{216.321}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{314.005}{212.361}{pxsys}{10.9091}{20} 
\glyphat{325.972}{212.361}{pxsys}{10.9091}{185} 
\wordat{329.747}{212.361}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{347.092}{212.361}{NewPXMI}{10.9091}{71} 
\glyphat{353.092}{212.361}{pxsys}{10.9091}{186} 
\wordat{356.867}{216.321}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{361.351}{212.361}{pxsys}{10.9091}{157} 
\wordat{366.631}{212.361}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\wordat{372.085}{212.361}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{380.942}{212.361}{zpl-Regular-lf-t1}{10.9090}{33.5932}{Taking}
\glyphat{418.306}{212.361}{NewPXMI}{10.9091}{73} 
\glyphat{427.710}{212.361}{pxmiaX}{10.9091}{61} 
\glyphat{439.361}{212.361}{NewPXMI}{10.9091}{71} 
\wordat{448.798}{212.361}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\wordat{477.562}{212.361}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{496.601}{212.361}{zpl-Regular-lf-t1}{10.9090}{19.3058}{first}
\wordat{79.370}{198.270}{zpl-Regular-lf-t1}{10.9090}{46.9238}{assertion.}
\wordat{132.870}{198.270}{zpl-Regular-lf-t1}{10.9090}{23.6788}{Next}
\wordat{160.154}{198.270}{zpl-Regular-lf-t1}{10.9090}{20.5966}{take}
}
\layer{
\glyphat{184.683}{198.270}{NewPXMI}{10.9091}{73} 
\glyphat{194.327}{198.270}{pxmiaX}{10.9091}{61} 
\glyphat{206.196}{198.270}{NewPXMI}{10.9091}{71} 
\glyphat{215.108}{198.270}{pxsys}{10.9091}{184} 
\glyphat{225.319}{198.270}{pxsys}{10.9091}{185} 
\wordat{229.094}{198.270}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{246.439}{198.270}{NewPXMI}{10.9091}{71} 
\glyphat{252.439}{198.270}{pxsys}{10.9091}{186} 
\wordat{256.216}{202.230}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{264.951}{198.270}{pxsys}{10.9091}{20} 
\glyphat{277.486}{198.270}{NewPXMI}{10.9091}{71} 
\wordat{283.482}{202.230}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{287.965}{198.270}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{297.323}{198.270}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{319.555}{198.270}{zpl-Regular-lf-t1}{10.9090}{39.0901}{integers}
\wordat{362.251}{198.270}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\glyphat{375.569}{198.270}{pxsys}{10.9091}{185} 
\glyphat{379.344}{198.270}{pxsys}{10.9091}{98} 
\glyphat{384.907}{198.270}{NewPXMI}{10.9091}{71} 
\glyphat{390.907}{198.270}{pxsys}{10.9091}{99} 
\glyphat{396.144}{198.270}{NewPXMI}{10.9091}{150} 
\glyphat{400.911}{198.270}{pxsys}{10.9091}{98} 
\glyphat{406.474}{198.270}{NewPXMI}{10.9091}{73} 
\glyphat{411.863}{198.270}{pxsys}{10.9091}{99} 
\glyphat{416.773}{198.270}{pxsys}{10.9091}{188} 
\wordat{424.193}{198.270}{zpl-Regular-lf-t1}{10.9090}{11.8060}{lie}
\wordat{439.604}{198.270}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{452.924}{198.270}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{472.129}{198.270}{zpl-Regular-lf-t1}{10.9090}{43.7747}{specified}
\wordat{79.370}{184.179}{zpl-Regular-lf-t1}{10.9090}{37.2982}{interval}
\wordat{119.395}{184.179}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{140.592}{184.179}{zpl-Regular-lf-t1}{10.9090}{38.1273}{number}
\glyphat{181.446}{184.179}{pxsys}{10.9091}{98} 
\glyphat{187.010}{184.179}{NewPXMI}{10.9091}{73} 
\glyphat{192.399}{184.179}{pxsys}{10.9091}{99} 
\glyphat{199.730}{184.179}{pxsys}{10.9091}{0} 
\glyphat{209.450}{184.179}{pxsys}{10.9091}{98} 
\glyphat{215.014}{184.179}{NewPXMI}{10.9091}{71} 
\glyphat{221.014}{184.179}{pxsys}{10.9091}{99} 
\glyphat{229.185}{184.179}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{239.756}{184.179}{pxsys}{10.9091}{185} 
\wordat{243.530}{184.179}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{260.876}{184.179}{NewPXMI}{10.9091}{71} 
\glyphat{266.876}{184.179}{pxsys}{10.9091}{186} 
\wordat{270.646}{188.139}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{277.553}{184.179}{pxsys}{10.9091}{0} 
\wordat{287.273}{184.179}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{292.728}{184.179}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{299.393}{184.179}{zpl-Regular-lf-t1}{10.9090}{30.5673}{Apply}
\wordat{332.688}{184.179}{zpl-Regular-lf-t1}{10.9090}{43.3855}{Theorem}
\wordat{378.800}{184.179}{zpl-Regular-lf-t1}{10.9090}{19.0909}{16.1}
\wordat{400.618}{184.179}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\wordat{425.688}{184.179}{zpl-Regular-lf-t1}{10.9090}{19.8000}{step}
\wordat{448.215}{184.179}{zpl-Regular-lf-t1}{10.9090}{20.2582}{one.}
\put(508.598,184.179){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{153.733}{zpl-Bold-lf-t1}{11.9550}{12.4095}{A.}
\wordat{97.996}{153.733}{zpl-Bold-lf-t1}{11.9550}{9.3011}{A}
\wordat{110.286}{153.733}{zpl-Bold-lf-t1}{11.9550}{63.6973}{comparison}
\wordat{176.972}{153.733}{zpl-Bold-lf-t1}{11.9550}{30.5455}{using}
\wordat{210.507}{153.733}{zpl-Bold-lf-t1}{11.9550}{41.6758}{moving}
\wordat{255.171}{153.733}{zpl-Bold-lf-t1}{11.9550}{36.2840}{binary}
\wordat{294.444}{153.733}{zpl-Bold-lf-t1}{11.9550}{32.0639}{forms}
\wordat{79.032}{132.669}{zpl-Regular-lf-t1}{10.9090}{21.2531}{This}
\wordat{103.868}{132.669}{zpl-Regular-lf-t1}{10.9090}{46.5232}{appendix}
\wordat{153.963}{132.669}{zpl-Regular-lf-t1}{10.9090}{36.5086}{isolates}
\wordat{194.055}{132.669}{zpl-Regular-lf-t1}{10.9090}{24.9474}{what}
\wordat{222.585}{132.669}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{231.732}{132.669}{zpl-Regular-lf-t1}{10.9090}{41.9610}{different}
\wordat{277.276}{132.669}{zpl-Regular-lf-t1}{10.9090}{26.5163}{input}
\wordat{307.375}{132.669}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\wordat{336.272}{132.669}{zpl-Regular-lf-t1}{10.9090}{14.0204}{for}
\wordat{353.865}{132.669}{zpl-Regular-lf-t1}{10.9090}{24.3353}{fixed}
\glyphat{381.998}{132.669}{NewPXMI}{10.9091}{27} 
\wordat{388.499}{132.669}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{397.779}{132.669}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{417.107}{132.669}{zpl-Regular-lf-t1}{10.9090}{42.0388}{combine}
\wordat{462.729}{132.669}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{481.901}{132.669}{zpl-Regular-lf-t1}{10.9090}{34.0050}{shifted}
\wordat{79.043}{118.577}{zpl-Regular-lf-t1}{10.9090}{42.2291}{products}
\wordat{123.453}{118.577}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{135.031}{118.577}{zpl-Regular-lf-t1}{10.9090}{43.8969}{Granville}
\wordat{181.120}{118.577}{zpl-Regular-lf-t1}{10.9090}{3.5601}{[}
\wordat{184.675}{118.577}{zpl-Regular-lf-t1}{10.9090}{10.9091}{11}
\wordat{195.584}{118.577}{zpl-Regular-lf-t1}{10.9090}{3.5601}{]}
\wordat{201.325}{118.577}{zpl-Regular-lf-t1}{10.9090}{21.8950}{with}
\wordat{225.412}{118.577}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{242.581}{118.577}{zpl-Regular-lf-t1}{10.9090}{24.3004}{short}
\wordat{269.063}{118.577}{zpl-Regular-lf-t1}{10.9090}{30.2019}{blocks}
\wordat{301.445}{118.577}{zpl-Regular-lf-t1}{10.9090}{22.6327}{used}
\wordat{326.259}{118.577}{zpl-Regular-lf-t1}{10.9090}{13.4599}{for}
\wordat{341.900}{118.577}{zpl-Regular-lf-t1}{10.9090}{27.1335}{linear}
\wordat{371.214}{118.577}{zpl-Regular-lf-t1}{10.9090}{27.5398}{forms}
\wordat{400.935}{118.577}{zpl-Regular-lf-t1}{10.9090}{11.5248}{by}
\wordat{414.652}{118.577}{zpl-Regular-lf-t1}{10.9090}{31.0892}{Cheng}
\wordat{447.922}{118.577}{zpl-Regular-lf-t1}{10.9090}{3.5601}{[}
\wordat{451.480}{118.577}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{456.935}{118.577}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{461.896}{118.577}{zpl-Regular-lf-t1}{10.9090}{34.1361}{Section}
\wordat{498.223}{118.577}{zpl-Regular-lf-t1}{10.9090}{19.5965}{3.2].}
\wordat{79.032}{104.486}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
}
\layer{
\wordat{100.021}{104.486}{zpl-Regular-lf-t1}{10.9090}{40.2873}{estimate}
\wordat{143.036}{104.486}{zpl-Regular-lf-t1}{10.9090}{29.2146}{below}
\wordat{174.978}{104.486}{zpl-Regular-lf-t1}{10.9090}{25.4400}{plays}
\wordat{203.145}{104.486}{zpl-Regular-lf-t1}{10.9090}{12.3055}{no}
\wordat{218.178}{104.486}{zpl-Regular-lf-t1}{10.9090}{18.6655}{role}
\wordat{239.570}{104.486}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{251.821}{104.486}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{269.843}{104.486}{zpl-Regular-lf-t1}{10.9090}{48.4146}{preceding}
\wordat{320.985}{104.486}{zpl-Regular-lf-t1}{10.9090}{33.7636}{proofs.}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(422.142,675.763){\rule{9.382bp}{0.638bp}}
\put(403.704,637.032){\rule{46.244bp}{0.644bp}}
\put(358.530,569.606){\rule{13.658bp}{0.638bp}}
\put(256.657,555.515){\rule{8.204bp}{0.638bp}}
\put(142.152,380.663){\rule{9.382bp}{0.638bp}}
}

\pdfbookmark[1]{16 Equal divisor counts}{heading16}
\pdfbookmark[1]{A A comparison using moving binary forms}{heading17}
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(434.366,701.083){\hyperlink{sheet49}{\linkarea{\rule{7.447bp}{9.602bp}}}}
\put(445.275,701.263){\hyperlink{sheet48}{\linkarea{\rule{7.447bp}{9.689bp}}}}
\put(374.409,662.798){\hyperlink{sheet27}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(129.433,570.732){\hyperlink{sheet28}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(350.848,450.177){\hyperlink{sheet41}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(211.459,353.607){\hyperlink{sheet41}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(377.806,180.107){\hyperlink{sheet41}{\linkarea{\rule{21.084bp}{14.508bp}}}}
\put(183.678,117.527){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.689bp}}}}
\put(450.484,117.527){\hyperlink{sheet48}{\linkarea{\rule{7.447bp}{9.421bp}}}}
}}
\finishsheet
\startsheet{42}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{42}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.370}{751.561}{zpl-Bold-lf-t1}{10.9090}{59.3418}{Proposition}
\wordat{142.573}{751.561}{zpl-Bold-lf-t1}{10.9090}{19.8956}{A.1.}
\wordat{167.376}{751.561}{zpl-Italic-lf-t1}{10.9090}{35.8632}{Assume}
\wordat{207.100}{751.561}{zpl-Italic-lf-t1}{10.9090}{13.3194}{the}
\wordat{224.281}{751.561}{zpl-Italic-lf-t1}{10.9090}{34.0050}{moving}
\wordat{262.147}{751.561}{zpl-Italic-lf-t1}{10.9090}{29.4316}{binary}
\wordat{295.428}{751.561}{zpl-Italic-lf-t1}{10.9090}{20.8636}{form}
\wordat{320.142}{751.561}{zpl-Italic-lf-t1}{10.9090}{45.1879}{inequality}
\wordat{369.191}{751.561}{zpl-Italic-lf-t1}{10.9090}{8.0339}{of}
\wordat{381.075}{751.561}{zpl-Italic-lf-t1}{10.9090}{3.7054}{[}
\wordat{384.785}{751.561}{zpl-Italic-lf-t1}{10.9090}{10.9091}{26}
\wordat{395.694}{751.561}{zpl-Italic-lf-t1}{10.9090}{2.7818}{,}
\wordat{402.615}{751.561}{zpl-Italic-lf-t1}{10.9090}{38.6784}{Theorem}
\wordat{445.155}{751.561}{zpl-Italic-lf-t1}{10.9090}{10.5042}{B]}
\wordat{459.509}{751.561}{zpl-Italic-lf-t1}{10.9090}{19.0054}{over}
\glyphat{482.370}{751.561}{txmiaSTbb}{11.4873}{81} 
\wordat{490.661}{751.561}{zpl-Italic-lf-t1}{10.9090}{2.7818}{.}
\wordat{500.776}{751.561}{zpl-Italic-lf-t1}{10.9090}{15.1331}{For}
\wordat{79.370}{737.470}{zpl-Italic-lf-t1}{10.9090}{21.3310}{fixed}
\wordat{104.863}{737.470}{zpl-Italic-lf-t1}{10.9090}{40.7259}{separable}
\glyphat{149.970}{737.470}{NewPXMI}{10.9091}{27} 
\glyphat{161.490}{737.470}{pxsys}{10.9091}{50} 
\glyphat{173.099}{737.470}{txmiaSTbb}{11.4873}{90} 
\glyphat{180.118}{737.470}{pxsys}{10.9091}{187} 
\glyphat{183.718}{737.470}{NewPXMI}{10.9091}{41} 
\glyphat{191.082}{737.470}{pxsys}{10.9091}{188} 
\wordat{199.055}{737.470}{zpl-Italic-lf-t1}{10.9090}{8.0339}{of}
\wordat{211.251}{737.470}{zpl-Italic-lf-t1}{10.9090}{28.1631}{degree}
\glyphat{243.904}{737.470}{NewPXMI}{10.9091}{51} 
\glyphat{254.704}{737.470}{pxsys}{10.9091}{21} 
\wordat{267.675}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{273.132}{737.470}{zpl-Italic-lf-t1}{10.9090}{2.7818}{,}
\wordat{280.431}{737.470}{zpl-Italic-lf-t1}{10.9090}{21.7094}{there}
\wordat{306.302}{737.470}{zpl-Italic-lf-t1}{10.9090}{25.0142}{exists}
\glyphat{335.808}{737.470}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{341.807}{735.753}{NewPXMI}{7.9701}{51} 
\glyphat{351.778}{737.470}{NewPXMI_gnu}{10.9091}{55} 
\wordat{364.334}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{373.950}{737.470}{zpl-Italic-lf-t1}{10.9090}{46.3785}{depending}
\wordat{424.490}{737.470}{zpl-Italic-lf-t1}{10.9090}{19.5061}{only}
\wordat{448.158}{737.470}{zpl-Italic-lf-t1}{10.9090}{11.1273}{on}
\glyphat{463.773}{737.470}{NewPXMI}{10.9091}{51} 
\wordat{473.714}{737.470}{zpl-Italic-lf-t1}{10.9090}{20.3852}{such}
\wordat{498.261}{737.470}{zpl-Italic-lf-t1}{10.9090}{17.6479}{that}
\glyphat{79.697}{723.379}{NewPXMI}{10.9091}{35} 
\glyphat{89.122}{723.379}{pxsys}{10.9091}{185} 
\glyphat{93.115}{723.379}{NewPXMI}{10.9091}{27} 
\glyphat{99.944}{723.379}{NewPXMI}{10.9091}{150} 
\glyphat{104.930}{723.379}{NewPXMI}{10.9091}{29} 
\glyphat{114.093}{723.379}{pxsys}{10.9091}{186} 
\glyphat{120.890}{723.379}{pxmiaX}{10.9091}{61} 
\glyphat{131.439}{723.379}{NewPXMI}{10.9091}{29} 
\glyphat{140.603}{723.379}{pxmiaX}{10.9091}{83} 
\glyphat{149.352}{723.379}{pxsys}{10.9091}{185} 
\glyphat{153.344}{723.379}{NewPXMI}{10.9091}{27} 
\glyphat{159.846}{723.379}{pxsys}{10.9091}{186} 
\glyphat{166.043}{723.379}{pxsys}{10.9091}{184} 
\glyphat{175.992}{723.379}{NewPXMI}{10.9091}{36} 
\glyphat{184.962}{721.742}{NewPXMI}{7.9701}{27} 
\glyphat{190.210}{723.379}{pxsys}{10.9091}{185} 
\glyphat{194.203}{723.379}{NewPXMI}{10.9091}{29} 
\wordat{203.366}{727.339}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{207.351}{727.339}{pxsys}{7.9701}{0} 
\glyphat{212.922}{727.339}{NewPXMI_gnu}{7.9701}{16} 
\glyphat{217.313}{725.900}{NewPXMI}{6.0772}{51} 
\glyphat{221.530}{723.379}{pxsys}{10.9091}{186} 
\wordat{225.305}{723.379}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{694.349}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.963}{694.349}{zpl-Regular-lf-t1}{10.9090}{19.9290}{Call}
\glyphat{134.880}{694.349}{NewPXMI}{10.9091}{61} 
\wordat{145.260}{694.349}{zpl-Regular-lf-t1}{10.9090}{55.7588}{exceptional}
\wordat{204.791}{694.349}{zpl-Regular-lf-t1}{10.9090}{6.9434}{if}
\glyphat{215.719}{694.349}{NewPXMI}{10.9091}{27} 
\glyphat{222.221}{694.349}{pxsys}{10.9091}{185} 
\glyphat{226.214}{694.349}{NewPXMI}{10.9091}{61} 
\glyphat{232.824}{694.349}{pxsys}{10.9091}{186} 
\glyphat{241.072}{694.349}{pxmiaX}{10.9091}{60} 
\wordat{252.854}{694.349}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{262.077}{694.349}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{284.794}{694.349}{NewPXMI}{10.9091}{49} 
\wordat{290.391}{698.309}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{299.352}{694.349}{pxsys}{10.9091}{106} 
\glyphat{307.207}{694.349}{NewPXMI}{10.9091}{27} 
\glyphat{313.708}{694.349}{pxsys}{10.9091}{185} 
\glyphat{317.701}{694.349}{NewPXMI}{10.9091}{61} 
\glyphat{324.312}{694.349}{pxsys}{10.9091}{186} 
\wordat{331.862}{694.349}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{349.643}{694.349}{zpl-Regular-lf-t1}{10.9090}{25.9488}{some}
\glyphat{379.471}{694.349}{NewPXMI}{10.9091}{49} 
\glyphat{389.780}{694.349}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{401.791}{703.951}{pxsys}{10.9091}{112} 
\glyphat{410.082}{694.349}{NewPXMI}{10.9091}{29} 
\wordat{419.246}{694.349}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
}
\layer{
\wordat{429.094}{694.349}{zpl-Regular-lf-t1}{10.9090}{25.1031}{Then}
\wordat{457.966}{694.349}{zpl-Regular-lf-t1}{10.9090}{16.2655}{rad}
\glyphat{476.053}{694.349}{pxsys}{10.9091}{106} 
\glyphat{479.435}{694.349}{NewPXMI}{10.9091}{27} 
\glyphat{485.937}{694.349}{pxsys}{10.9091}{185} 
\glyphat{489.930}{694.349}{NewPXMI}{10.9091}{61} 
\glyphat{496.541}{694.349}{pxsys}{10.9091}{186} 
\glyphat{500.315}{694.349}{pxsys}{10.9091}{106} 
\glyphat{507.951}{694.349}{pxsys}{10.9091}{20} 
\glyphat{79.370}{680.258}{pxsys}{10.9091}{106} 
\glyphat{82.752}{680.258}{NewPXMI}{10.9091}{27} 
\glyphat{89.254}{680.258}{pxsys}{10.9091}{185} 
\glyphat{93.246}{680.258}{NewPXMI}{10.9091}{61} 
\glyphat{99.857}{680.258}{pxsys}{10.9091}{186} 
\glyphat{103.632}{680.258}{pxsys}{10.9091}{106} 
\glyphat{106.795}{680.258}{pxsys}{10.9091}{157} 
\glyphat{112.185}{680.258}{NewPXMI}{10.9091}{49} 
\wordat{117.781}{680.258}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{123.126}{680.258}{zpl-Regular-lf-t1}{10.9090}{23.7338}{since}
\glyphat{149.638}{680.258}{NewPXMI}{10.9091}{49} 
\glyphat{158.267}{680.258}{pxsys}{10.9091}{106} 
\glyphat{164.463}{680.258}{pxsys}{10.9091}{106} 
\glyphat{167.845}{680.258}{NewPXMI}{10.9091}{27} 
\glyphat{174.347}{680.258}{pxsys}{10.9091}{185} 
\glyphat{178.340}{680.258}{NewPXMI}{10.9091}{61} 
\glyphat{184.951}{680.258}{pxsys}{10.9091}{186} 
\glyphat{188.725}{680.258}{pxsys}{10.9091}{106} 
\glyphat{191.889}{680.258}{pxsys}{10.9091}{157} 
\wordat{197.169}{680.258}{zpl-Regular-lf-t1}{10.9090}{16.2655}{rad}
\glyphat{215.245}{680.258}{pxsys}{10.9091}{106} 
\glyphat{218.627}{680.258}{NewPXMI}{10.9091}{27} 
\glyphat{225.129}{680.258}{pxsys}{10.9091}{185} 
\glyphat{229.122}{680.258}{NewPXMI}{10.9091}{61} 
\glyphat{235.733}{680.258}{pxsys}{10.9091}{186} 
\glyphat{239.507}{680.258}{pxsys}{10.9091}{106} 
\wordat{242.673}{680.258}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{249.259}{680.258}{zpl-Regular-lf-t1}{10.9090}{14.2189}{Set}
\glyphat{266.364}{680.258}{NewPXMI}{10.9091}{33} 
\glyphat{275.571}{680.258}{pxmiaX}{10.9091}{61} 
\glyphat{285.902}{680.258}{pxsys}{10.9091}{98} 
\glyphat{291.357}{680.258}{NewPXMI}{10.9091}{29} 
\glyphat{300.436}{684.218}{NewPXMI_gnu}{7.9701}{23} 
\glyphat{305.947}{680.258}{pxsys}{10.9091}{99} 
\wordat{313.521}{680.258}{zpl-Regular-lf-t1}{10.9090}{21.8950}{with}
\wordat{338.083}{680.258}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{346.799}{680.258}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{357.261}{680.258}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{367.374}{680.258}{NewPXMI_gnu}{10.9091}{53} 
\wordat{377.945}{680.258}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{383.399}{680.258}{pxsys}{10.9091}{157} 
\wordat{388.679}{680.258}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{396.800}{680.258}{zpl-Regular-lf-t1}{10.9090}{9.2156}{to}
\wordat{408.678}{680.258}{zpl-Regular-lf-t1}{10.9090}{11.0330}{be}
\wordat{422.373}{680.258}{zpl-Regular-lf-t1}{10.9090}{35.3549}{chosen.}
\wordat{461.651}{680.258}{zpl-Regular-lf-t1}{10.9090}{36.5950}{Discard}
\wordat{500.919}{680.258}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{79.370}{666.167}{zpl-Regular-lf-t1}{10.9090}{18.6623}{first}
\glyphat{100.984}{666.167}{NewPXMI}{10.9091}{33} 
\wordat{109.893}{666.167}{zpl-Regular-lf-t1}{10.9090}{33.5814}{indices}
\wordat{146.207}{666.167}{zpl-Regular-lf-t1}{10.9090}{18.2105}{and}
\wordat{167.160}{666.167}{zpl-Regular-lf-t1}{10.9090}{41.4981}{partition}
\wordat{211.390}{666.167}{zpl-Regular-lf-t1}{10.9090}{15.0804}{the}
\wordat{229.203}{666.167}{zpl-Regular-lf-t1}{10.9090}{49.6407}{remainder}
\wordat{281.586}{666.167}{zpl-Regular-lf-t1}{10.9090}{18.6623}{into}
\wordat{302.981}{666.167}{zpl-Regular-lf-t1}{10.9090}{30.3760}{blocks}
\wordat{336.089}{666.167}{zpl-Regular-lf-t1}{10.9090}{9.4549}{of}
\wordat{348.287}{666.167}{zpl-Regular-lf-t1}{10.9090}{8.8848}{at}
\wordat{359.903}{666.167}{zpl-Regular-lf-t1}{10.9090}{23.2768}{most}
\glyphat{386.130}{666.167}{NewPXMI}{10.9091}{33} 
\wordat{395.040}{666.167}{zpl-Regular-lf-t1}{10.9090}{55.3093}{consecutive}
\wordat{453.092}{666.167}{zpl-Regular-lf-t1}{10.9090}{29.7629}{terms,}
\wordat{485.587}{666.167}{zpl-Regular-lf-t1}{10.9090}{11.6384}{all}
\wordat{499.968}{666.167}{zpl-Regular-lf-t1}{10.9090}{15.9409}{but}
\wordat{79.043}{652.076}{zpl-Regular-lf-t1}{10.9090}{39.9382}{possibly}
\wordat{121.708}{652.076}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{139.730}{652.076}{zpl-Regular-lf-t1}{10.9090}{16.6473}{last}
\wordat{159.105}{652.076}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{171.421}{652.076}{zpl-Regular-lf-t1}{10.9090}{30.8837}{length}
\glyphat{205.250}{652.076}{NewPXMI}{10.9091}{33} 
\wordat{211.425}{652.076}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{637.985}{zpl-Regular-lf-t1}{10.9090}{7.4553}{If}
\wordat{102.746}{637.985}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{111.203}{637.985}{zpl-Regular-lf-t1}{10.9090}{26.5942}{block}
\wordat{140.702}{637.985}{zpl-Regular-lf-t1}{10.9090}{37.6658}{starting}
\wordat{181.272}{637.985}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\glyphat{193.576}{637.985}{NewPXMI}{10.9091}{60} 
\glyphat{206.111}{637.985}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{217.129}{637.985}{NewPXMI}{10.9091}{33} 
\wordat{226.208}{637.985}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{245.870}{637.985}{zpl-Regular-lf-t1}{10.9090}{25.6261}{more}
\wordat{274.389}{637.985}{zpl-Regular-lf-t1}{10.9090}{22.3102}{than}
\wordat{299.598}{637.985}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{305.380}{637.985}{NewPXMI}{10.9091}{51} 
\wordat{311.162}{641.945}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{318.545}{637.985}{zpl-Regular-lf-t1}{10.9090}{55.7588}{exceptional}
\wordat{377.197}{637.985}{zpl-Regular-lf-t1}{10.9090}{37.5212}{indices,}
\wordat{417.667}{637.985}{zpl-Regular-lf-t1}{10.9090}{33.6155}{choose}
\wordat{454.175}{637.985}{zpl-Regular-lf-t1}{10.9090}{20.7301}{four}
\wordat{477.799}{637.985}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{490.484}{637.985}{zpl-Regular-lf-t1}{10.9090}{25.4258}{them}
}
\layer{
\glyphat{79.588}{623.894}{NewPXMI}{10.9091}{60} 
\glyphat{91.043}{623.894}{pxsys}{10.9091}{184} 
\glyphat{101.428}{623.894}{NewPXMI}{10.9091}{17} 
\glyphat{107.447}{622.258}{NewPXMI}{7.9701}{56} 
\wordat{113.291}{623.894}{zpl-Regular-lf-t1}{10.9090}{22.2971}{with}
\wordat{138.321}{623.894}{zpl-Regular-lf-t1}{10.9090}{41.7527}{pairwise}
\wordat{182.806}{623.894}{zpl-Regular-lf-t1}{10.9090}{35.9825}{disjoint}
\wordat{221.521}{623.894}{zpl-Regular-lf-t1}{10.9090}{17.9967}{sets}
\wordat{242.251}{623.894}{zpl-Regular-lf-t1}{10.9090}{9.5699}{of}
\wordat{254.543}{623.894}{zpl-Regular-lf-t1}{10.9090}{24.1916}{roots}
\wordat{281.467}{623.894}{zpl-Regular-lf-t1}{10.9090}{13.7071}{for}
\glyphat{298.125}{623.894}{NewPXMI}{10.9091}{27} 
\glyphat{304.627}{623.894}{pxsys}{10.9091}{185} 
\glyphat{308.183}{623.894}{NewPXMI}{10.9091}{41} 
\glyphat{317.969}{623.894}{pxsys}{10.9091}{184} 
\glyphat{328.354}{623.894}{NewPXMI}{10.9091}{17} 
\glyphat{334.373}{622.258}{NewPXMI}{7.9701}{56} 
\glyphat{337.486}{623.894}{pxsys}{10.9091}{186} 
\wordat{341.260}{623.894}{zpl-Regular-lf-t1}{10.9090}{2.7218}{.}
\wordat{347.934}{623.894}{zpl-Regular-lf-t1}{10.9090}{33.7397}{Indeed}
\wordat{384.406}{623.894}{zpl-Regular-lf-t1}{10.9090}{21.8290}{each}
\wordat{408.968}{623.894}{zpl-Regular-lf-t1}{10.9090}{38.4648}{selected}
\wordat{450.155}{623.894}{zpl-Regular-lf-t1}{10.9090}{21.4044}{shift}
\wordat{474.292}{623.894}{zpl-Regular-lf-t1}{10.9090}{41.6112}{excludes}
\wordat{79.370}{609.803}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{91.310}{609.803}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{118.468}{609.803}{NewPXMI}{10.9091}{51} 
\wordat{124.250}{613.763}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{131.482}{609.803}{zpl-Regular-lf-t1}{10.9090}{29.3760}{shifts,}
\wordat{163.606}{609.803}{zpl-Regular-lf-t1}{10.9090}{27.0838}{given}
\wordat{193.439}{609.803}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{208.205}{609.803}{zpl-Regular-lf-t1}{10.9090}{53.3219}{differences}
\wordat{264.275}{609.803}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{276.804}{609.803}{zpl-Regular-lf-t1}{10.9090}{24.7248}{roots}
\wordat{304.278}{609.803}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{325.864}{609.803}{zpl-Regular-lf-t1}{10.9090}{47.3021}{including}
\wordat{375.915}{609.803}{zpl-Regular-lf-t1}{10.9090}{26.6387}{itself.}
\wordat{406.559}{609.803}{zpl-Regular-lf-t1}{10.9090}{24.3576}{With}
\glyphat{433.775}{609.803}{NewPXMI}{10.9091}{37} 
\glyphat{444.040}{609.803}{pxmiaX}{10.9091}{61} 
\glyphat{454.404}{617.849}{txexs}{11.4873}{206} 
\glyphat{465.497}{607.272}{NewPXMI}{7.9701}{56} 
\glyphat{470.646}{609.803}{NewPXMI}{10.9091}{27} 
\glyphat{477.148}{609.803}{pxsys}{10.9091}{185} 
\glyphat{481.141}{609.803}{NewPXMI}{10.9091}{60} 
\glyphat{492.606}{609.803}{pxsys}{10.9091}{184} 
\glyphat{503.002}{609.803}{NewPXMI}{10.9091}{17} 
\glyphat{509.019}{608.167}{NewPXMI}{7.9701}{56} 
\glyphat{512.131}{609.803}{pxsys}{10.9091}{186} 
\wordat{78.912}{595.712}{zpl-Regular-lf-t1}{10.9090}{13.8873}{we}
\wordat{95.527}{595.712}{zpl-Regular-lf-t1}{10.9090}{30.5237}{obtain}
\wordat{199.815}{581.621}{zpl-Regular-lf-t1}{10.9090}{16.2655}{rad}
\glyphat{217.902}{581.621}{pxsys}{10.9091}{106} 
\glyphat{221.175}{581.621}{NewPXMI}{10.9091}{37} 
\glyphat{228.386}{581.621}{pxsys}{10.9091}{106} 
\glyphat{234.571}{581.621}{pxsys}{10.9091}{20} 
\glyphat{245.559}{593.381}{txexs}{11.4873}{214} 
\glyphat{252.155}{568.270}{NewPXMI}{7.9701}{56} 
\wordat{262.944}{581.621}{zpl-Regular-lf-t1}{10.9090}{16.2655}{rad}
\glyphat{281.031}{581.621}{pxsys}{10.9091}{106} 
\glyphat{284.413}{581.621}{NewPXMI}{10.9091}{27} 
\glyphat{290.915}{581.621}{pxsys}{10.9091}{185} 
\glyphat{294.908}{581.621}{NewPXMI}{10.9091}{60} 
\glyphat{306.362}{581.621}{pxsys}{10.9091}{184} 
\glyphat{316.737}{581.621}{NewPXMI}{10.9091}{17} 
\glyphat{322.759}{579.985}{NewPXMI}{7.9701}{56} 
\glyphat{325.871}{581.621}{pxsys}{10.9091}{186} 
\glyphat{329.646}{581.621}{pxsys}{10.9091}{106} 
\glyphat{335.842}{581.621}{pxsys}{10.9091}{28} 
\glyphat{346.701}{579.985}{NewPXMI}{7.9701}{27} 
\glyphat{355.198}{581.621}{NewPXMI}{10.9091}{60} 
\wordat{364.230}{586.126}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{368.454}{586.126}{NewPXMI}{7.9701}{51} 
\glyphat{373.395}{581.621}{NewPXMI}{10.9091}{29} 
\glyphat{382.558}{586.126}{pxsys}{7.9701}{0} 
\wordat{387.890}{586.126}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{392.548}{581.621}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{549.061}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{100.708}{549.061}{zpl-Regular-lf-t1}{10.9090}{69.0559}{homogeneous}
\wordat{172.813}{549.061}{zpl-Regular-lf-t1}{10.9090}{23.9459}{form}
\glyphat{200.025}{549.061}{NewPXMI}{10.9091}{28} 
\glyphat{208.229}{549.061}{pxsys}{10.9091}{185} 
\glyphat{211.785}{549.061}{NewPXMI}{10.9091}{42} 
\glyphat{221.472}{549.061}{NewPXMI}{10.9091}{150} 
\glyphat{226.021}{549.061}{NewPXMI}{10.9091}{43} 
\glyphat{234.792}{549.061}{pxsys}{10.9091}{186} 
\glyphat{242.036}{549.061}{pxmiaX}{10.9091}{61} 
\glyphat{252.596}{549.061}{NewPXMI}{10.9091}{43} 
\glyphat{263.180}{557.107}{txexs}{11.4873}{206} 
\wordat{274.035}{554.030}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{274.274}{545.829}{NewPXMI}{7.9701}{56} 
\glyphat{276.888}{545.829}{pxmiaX}{7.9701}{61} 
\wordat{282.220}{545.829}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{286.703}{549.061}{pxsys}{10.9091}{185} 
\glyphat{290.259}{549.061}{NewPXMI}{10.9091}{43} 
\glyphat{299.269}{553.021}{NewPXMI}{7.9701}{51} 
\glyphat{304.210}{549.061}{NewPXMI}{10.9091}{27} 
\glyphat{310.712}{549.061}{pxsys}{10.9091}{185} 
\glyphat{314.268}{549.061}{NewPXMI}{10.9091}{42} 
\glyphat{323.628}{549.061}{pxsys}{10.9091}{157} 
}
\layer{
\glyphat{328.690}{549.061}{NewPXMI}{10.9091}{43} 
\glyphat{340.057}{549.061}{pxsys}{10.9091}{184} 
\glyphat{350.617}{549.061}{NewPXMI}{10.9091}{17} 
\glyphat{356.638}{547.425}{NewPXMI}{7.9701}{56} 
\glyphat{359.750}{549.061}{pxsys}{10.9091}{186} 
\glyphat{363.525}{549.061}{pxsys}{10.9091}{186} 
\wordat{370.346}{549.061}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{381.351}{549.061}{zpl-Regular-lf-t1}{10.9090}{51.7084}{squarefree}
\wordat{436.108}{549.061}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{448.927}{549.061}{zpl-Regular-lf-t1}{10.9090}{33.5376}{degree}
\wordat{485.513}{549.061}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{491.295}{549.061}{NewPXMI}{10.9091}{51} 
\glyphat{499.673}{549.061}{pxsys}{10.9091}{184} 
\wordat{509.578}{549.061}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{515.033}{549.061}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{79.032}{534.970}{zpl-Regular-lf-t1}{10.9090}{18.2253}{The}
\wordat{99.979}{534.970}{zpl-Regular-lf-t1}{10.9090}{25.5416}{point}
\wordat{128.253}{534.970}{zpl-Regular-lf-t1}{10.9090}{8.9929}{at}
\wordat{139.968}{534.970}{zpl-Regular-lf-t1}{10.9090}{35.1986}{infinity}
\wordat{177.899}{534.970}{zpl-Regular-lf-t1}{10.9090}{7.7844}{is}
\wordat{188.406}{534.970}{zpl-Regular-lf-t1}{10.9090}{5.4436}{a}
\wordat{196.571}{534.970}{zpl-Regular-lf-t1}{10.9090}{32.1066}{simple}
\wordat{231.410}{534.970}{zpl-Regular-lf-t1}{10.9090}{23.6254}{zero.}
\wordat{258.966}{534.970}{zpl-Regular-lf-t1}{10.9090}{18.2253}{The}
\wordat{279.924}{534.970}{zpl-Regular-lf-t1}{10.9090}{55.5796}{logarithmic}
\wordat{338.225}{534.970}{zpl-Regular-lf-t1}{10.9090}{47.0331}{projective}
\wordat{387.980}{534.970}{zpl-Regular-lf-t1}{10.9090}{48.8621}{coefficient}
\wordat{439.575}{534.970}{zpl-Regular-lf-t1}{10.9090}{30.6586}{height}
\wordat{472.956}{534.970}{zpl-Regular-lf-t1}{10.9090}{9.5699}{of}
\glyphat{485.472}{534.970}{NewPXMI}{10.9091}{28} 
\wordat{496.402}{534.970}{zpl-Regular-lf-t1}{10.9090}{7.7844}{is}
\wordat{506.908}{534.970}{zpl-Regular-lf-t1}{10.9090}{8.9929}{at}
\wordat{79.370}{520.879}{zpl-Regular-lf-t1}{10.9090}{23.1351}{most}
\wordat{104.938}{520.879}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{110.720}{520.879}{NewPXMI}{10.9091}{51} 
\wordat{118.323}{520.879}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{133.520}{520.879}{pxsys}{10.9091}{185} 
\wordat{137.294}{520.879}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{142.967}{520.879}{NewPXMI}{10.9091}{33} 
\glyphat{149.142}{520.879}{pxsys}{10.9091}{186} 
\glyphat{154.694}{520.879}{pxsys}{10.9091}{184} 
\glyphat{163.989}{520.879}{NewPXMI}{10.9091}{36} 
\glyphat{172.958}{519.243}{NewPXMI}{7.9701}{27} 
\glyphat{178.206}{520.879}{pxsys}{10.9091}{185} 
\wordat{181.981}{520.879}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{187.435}{520.879}{pxsys}{10.9091}{186} 
\wordat{191.210}{520.879}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{197.721}{520.879}{zpl-Regular-lf-t1}{10.9090}{11.3645}{At}
\glyphat{211.527}{520.879}{pxsys}{10.9091}{185} 
\glyphat{215.520}{520.879}{NewPXMI}{10.9091}{60} 
\glyphat{224.880}{520.879}{NewPXMI}{10.9091}{150} 
\wordat{229.647}{520.879}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{235.102}{520.879}{pxsys}{10.9091}{186} 
\wordat{241.308}{520.879}{zpl-Regular-lf-t1}{10.9090}{26.0645}{every}
\wordat{269.810}{520.879}{zpl-Regular-lf-t1}{10.9090}{28.3202}{prime}
\wordat{300.568}{520.879}{zpl-Regular-lf-t1}{10.9090}{38.3911}{counted}
\wordat{341.396}{520.879}{zpl-Regular-lf-t1}{10.9090}{21.8415}{after}
\wordat{365.675}{520.879}{zpl-Regular-lf-t1}{10.9090}{43.6296}{primitive}
\wordat{411.743}{520.879}{zpl-Regular-lf-t1}{10.9090}{66.7434}{normalization}
\wordat{480.923}{520.879}{zpl-Regular-lf-t1}{10.9090}{34.9807}{divides}
\glyphat{79.479}{506.788}{NewPXMI}{10.9091}{37} 
\glyphat{89.723}{506.788}{pxmiaX}{10.9091}{60} 
\wordat{100.054}{506.788}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{105.508}{506.788}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{112.174}{506.788}{zpl-Regular-lf-t1}{10.9090}{46.1564}{Applying}
\wordat{161.057}{506.788}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{179.079}{506.788}{zpl-Regular-lf-t1}{10.9090}{42.8073}{assumed}
\wordat{224.614}{506.788}{zpl-Regular-lf-t1}{10.9090}{40.2873}{estimate}
\wordat{267.628}{506.788}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\glyphat{292.588}{506.788}{NewPXMI_gnu}{10.9091}{19} 
\glyphat{301.632}{506.788}{pxmiaX}{10.9091}{61} 
\wordat{311.963}{506.788}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{317.417}{506.788}{pxsys}{10.9091}{157} 
\wordat{322.697}{506.788}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{330.879}{506.788}{zpl-Regular-lf-t1}{10.9090}{27.5455}{gives,}
\wordat{361.152}{506.788}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{377.614}{506.788}{zpl-Regular-lf-t1}{10.9090}{25.4400}{some}
\glyphat{405.999}{506.788}{NewPXMI}{10.9091}{24} 
\glyphat{413.930}{510.837}{pxsys}{7.9701}{48} 
\glyphat{413.733}{502.496}{NewPXMI}{7.9701}{51} 
\glyphat{421.715}{506.788}{NewPXMI_gnu}{10.9091}{55} 
\wordat{432.286}{506.788}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{437.740}{506.788}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{176.538}{481.755}{pxsys}{10.9091}{185} 
\wordat{180.313}{481.755}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\glyphat{186.094}{481.755}{NewPXMI}{10.9091}{51} 
\glyphat{194.298}{481.755}{pxsys}{10.9091}{0} 
\wordat{204.018}{481.755}{zpl-Regular-lf-t1}{10.9090}{5.4545}{3}
\glyphat{209.473}{481.755}{pxsys}{10.9091}{157} 
\wordat{214.753}{481.755}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{220.207}{481.755}{pxsys}{10.9091}{186} 
\wordat{225.803}{481.755}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{243.040}{481.755}{NewPXMI}{10.9091}{60} 
\glyphat{255.105}{481.755}{pxsys}{10.9091}{20} 
\wordat{266.080}{481.755}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{283.098}{481.755}{zpl-Regular-lf-t1}{10.9090}{16.2655}{rad}
\glyphat{301.185}{481.755}{pxsys}{10.9091}{106} 
\glyphat{304.458}{481.755}{NewPXMI}{10.9091}{37} 
\glyphat{311.669}{481.755}{pxsys}{10.9091}{106} 
\glyphat{317.254}{481.755}{pxsys}{10.9091}{184} 
}
\layer{
\glyphat{327.193}{481.755}{NewPXMI}{10.9091}{24} 
\glyphat{335.124}{486.261}{pxsys}{7.9701}{48} 
\glyphat{334.927}{477.920}{NewPXMI}{7.9701}{51} 
\wordat{341.467}{481.755}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{356.663}{481.755}{pxsys}{10.9091}{185} 
\wordat{360.438}{481.755}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{366.111}{481.755}{NewPXMI}{10.9091}{33} 
\glyphat{372.285}{481.755}{pxsys}{10.9091}{186} 
\glyphat{378.482}{481.755}{pxsys}{10.9091}{184} 
\glyphat{388.420}{481.755}{NewPXMI}{10.9091}{36} 
\glyphat{397.398}{480.119}{NewPXMI}{7.9701}{27} 
\glyphat{402.647}{481.755}{pxsys}{10.9091}{185} 
\wordat{406.422}{481.755}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{411.876}{481.755}{pxsys}{10.9091}{186} 
\glyphat{415.825}{481.755}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{455.215}{zpl-Regular-lf-t1}{10.9090}{23.9976}{Thus}
\glyphat{105.980}{455.215}{NewPXMI}{10.9091}{29} 
\wordat{115.144}{459.175}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{122.664}{455.215}{pxsys}{10.9091}{28} 
\glyphat{133.526}{453.579}{NewPXMI}{7.9701}{27} 
\glyphat{142.030}{455.215}{NewPXMI}{10.9091}{29} 
\wordat{151.193}{459.857}{zpl-Regular-lf-t1}{7.9700}{3.9850}{3}
\glyphat{155.178}{459.857}{pxsys}{7.9701}{157} 
\wordat{159.036}{459.857}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{163.021}{459.857}{pxsys}{7.9701}{184} 
\glyphat{168.512}{459.857}{NewPXMI}{7.9701}{24} 
\glyphat{174.307}{462.816}{pxsys}{6.0772}{48} 
\glyphat{174.170}{456.538}{NewPXMI}{6.0772}{51} 
\glyphat{177.809}{459.857}{NewPXMI_gnu}{7.9701}{23} 
\wordat{183.321}{455.215}{zpl-Regular-lf-t1}{10.9090}{2.7000}{.}
\wordat{189.974}{455.215}{zpl-Regular-lf-t1}{10.9090}{35.4888}{Choose}
\glyphat{228.087}{455.215}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{237.982}{455.215}{pxmiaX}{10.9091}{61} 
\wordat{248.323}{455.215}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{253.778}{455.215}{pxsys}{10.9091}{157} 
\glyphat{259.058}{455.215}{pxsys}{10.9091}{185} 
\wordat{262.832}{455.215}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{270.709}{455.215}{pxsys}{10.9091}{184} 
\wordat{280.440}{455.215}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\glyphat{286.112}{455.215}{NewPXMI}{10.9091}{24} 
\glyphat{294.041}{459.264}{pxsys}{7.9701}{48} 
\glyphat{293.844}{450.924}{NewPXMI}{7.9701}{51} 
\glyphat{298.566}{455.215}{pxsys}{10.9091}{186} 
\wordat{302.341}{455.215}{zpl-Regular-lf-t1}{10.9090}{2.7000}{.}
\wordat{308.994}{455.215}{zpl-Regular-lf-t1}{10.9090}{20.6280}{This}
\wordat{332.354}{455.215}{zpl-Regular-lf-t1}{10.9090}{52.6393}{contradicts}
\wordat{387.726}{455.215}{zpl-Regular-lf-t1}{10.9090}{15.1416}{the}
\wordat{405.600}{455.215}{zpl-Regular-lf-t1}{10.9090}{16.4808}{last}
\wordat{424.813}{455.215}{zpl-Regular-lf-t1}{10.9090}{48.3732}{inequality}
\wordat{475.919}{455.215}{zpl-Regular-lf-t1}{10.9090}{13.5972}{for}
\wordat{492.248}{455.215}{zpl-Regular-lf-t1}{10.9090}{23.6519}{large}
\glyphat{79.588}{441.124}{NewPXMI}{10.9091}{29} 
\wordat{88.752}{441.124}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{95.417}{441.124}{zpl-Regular-lf-t1}{10.9090}{27.7964}{There}
\wordat{125.941}{441.124}{zpl-Regular-lf-t1}{10.9090}{14.9891}{are}
\glyphat{143.875}{441.124}{NewPXMI}{10.9091}{36} 
\glyphat{152.849}{439.488}{NewPXMI}{7.9701}{27} 
\glyphat{158.098}{441.124}{pxsys}{10.9091}{185} 
\glyphat{162.091}{441.124}{NewPXMI}{10.9091}{33} 
\glyphat{170.687}{441.124}{pxsys}{10.9091}{184} 
\glyphat{180.625}{441.124}{NewPXMI}{10.9091}{29} 
\glyphat{189.789}{441.124}{pxsys}{10.9091}{157} 
\glyphat{195.287}{441.124}{NewPXMI}{10.9091}{33} 
\glyphat{201.462}{441.124}{pxsys}{10.9091}{186} 
\glyphat{208.269}{441.124}{pxmiaX}{10.9091}{61} 
\glyphat{218.818}{441.124}{NewPXMI}{10.9091}{36} 
\glyphat{227.791}{439.488}{NewPXMI}{7.9701}{27} 
\glyphat{233.040}{441.124}{pxsys}{10.9091}{185} 
\glyphat{237.033}{441.124}{NewPXMI}{10.9091}{29} 
\wordat{246.196}{445.084}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{250.181}{445.084}{pxsys}{7.9701}{0} 
\glyphat{255.433}{445.084}{NewPXMI_gnu}{7.9701}{23} 
\glyphat{260.945}{441.124}{pxsys}{10.9091}{186} 
\wordat{267.447}{441.124}{zpl-Regular-lf-t1}{10.9090}{54.6546}{exceptional}
\wordat{324.829}{441.124}{zpl-Regular-lf-t1}{10.9090}{46.7018}{positions.}
\wordat{92.049}{427.033}{zpl-Regular-lf-t1}{10.9090}{42.7853}{Truncate}
\wordat{137.553}{427.033}{zpl-Regular-lf-t1}{10.9090}{15.4322}{the}
\wordat{155.704}{427.033}{zpl-Regular-lf-t1}{10.9090}{21.0239}{sum}
\wordat{179.447}{427.033}{zpl-Regular-lf-t1}{10.9090}{9.6754}{of}
\glyphat{191.839}{427.033}{NewPXMI_gnu}{10.9091}{24} 
\glyphat{198.504}{427.033}{pxsys}{10.9091}{185} 
\glyphat{202.388}{427.033}{NewPXMI}{10.9091}{49} 
\glyphat{207.984}{427.033}{pxsys}{10.9091}{186} 
\wordat{214.477}{427.033}{zpl-Regular-lf-t1}{10.9090}{21.1450}{over}
\glyphat{238.444}{427.033}{NewPXMI}{10.9091}{49} 
\wordat{244.040}{430.993}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{251.553}{427.033}{pxsys}{10.9091}{106} 
\glyphat{257.968}{427.033}{NewPXMI}{10.9091}{27} 
\glyphat{264.469}{427.033}{pxsys}{10.9091}{185} 
\glyphat{268.462}{427.033}{NewPXMI}{10.9091}{61} 
\glyphat{275.073}{427.033}{pxsys}{10.9091}{186} 
\glyphat{281.880}{427.033}{pxmiaX}{10.9091}{60} 
\wordat{292.200}{427.033}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{300.376}{427.033}{zpl-Regular-lf-t1}{10.9090}{9.0920}{at}
\glyphat{312.186}{436.634}{pxsys}{10.9091}{112} 
\glyphat{320.476}{427.033}{NewPXMI}{10.9091}{29} 
\wordat{329.640}{427.033}{zpl-Regular-lf-t1}{10.9090}{2.7518}{.}
\wordat{336.321}{427.033}{zpl-Regular-lf-t1}{10.9090}{11.9649}{Its}
\wordat{351.005}{427.033}{zpl-Regular-lf-t1}{10.9090}{38.1072}{omitted}
\wordat{391.831}{427.033}{zpl-Regular-lf-t1}{10.9090}{20.0553}{part}
}
\layer{
\wordat{414.605}{427.033}{zpl-Regular-lf-t1}{10.9090}{16.5770}{has}
\wordat{433.901}{427.033}{zpl-Regular-lf-t1}{10.9090}{40.9691}{absolute}
\wordat{477.589}{427.033}{zpl-Regular-lf-t1}{10.9090}{26.5055}{value}
\wordat{506.813}{427.033}{zpl-Regular-lf-t1}{10.9090}{9.0920}{at}
\wordat{79.370}{412.942}{zpl-Regular-lf-t1}{10.9090}{23.2532}{most}
\glyphat{105.464}{412.942}{NewPXMI_gnu}{10.9091}{31} 
\glyphat{111.246}{412.942}{pxsys}{10.9091}{185} 
\glyphat{115.020}{412.942}{pxsys}{10.9091}{106} 
\glyphat{118.402}{412.942}{NewPXMI}{10.9091}{27} 
\glyphat{124.904}{412.942}{pxsys}{10.9091}{185} 
\glyphat{128.897}{412.942}{NewPXMI}{10.9091}{61} 
\glyphat{135.508}{412.942}{pxsys}{10.9091}{186} 
\glyphat{139.282}{412.942}{pxsys}{10.9091}{106} 
\glyphat{142.446}{412.942}{pxsys}{10.9091}{186} 
\glyphat{149.264}{412.942}{pxsys}{10.9091}{28} 
\glyphat{160.121}{411.305}{NewPXMI}{7.9701}{27} 
\glyphat{165.110}{411.305}{NewPXMI}{7.9701}{150} 
\glyphat{167.183}{411.305}{NewPXMI_gnu}{7.9701}{19} 
\glyphat{175.338}{412.942}{NewPXMI}{10.9091}{29} 
\glyphat{184.422}{416.902}{NewPXMI_gnu}{7.9701}{19} 
\wordat{192.054}{412.942}{zpl-Regular-lf-t1}{10.9090}{8.8757}{at}
\wordat{203.659}{412.942}{zpl-Regular-lf-t1}{10.9090}{21.5446}{each}
\wordat{227.944}{412.942}{zpl-Regular-lf-t1}{10.9090}{53.8240}{exceptional}
\wordat{284.508}{412.942}{zpl-Regular-lf-t1}{10.9090}{41.4453}{position,}
\wordat{328.683}{412.942}{zpl-Regular-lf-t1}{10.9090}{18.1921}{and}
\wordat{349.615}{412.942}{zpl-Regular-lf-t1}{10.9090}{7.6830}{is}
\wordat{360.027}{412.942}{zpl-Regular-lf-t1}{10.9090}{20.6313}{zero}
\wordat{383.398}{412.942}{zpl-Regular-lf-t1}{10.9090}{50.2995}{elsewhere.}
\wordat{437.663}{412.942}{zpl-Regular-lf-t1}{10.9090}{15.8173}{For}
\wordat{456.210}{412.942}{zpl-Regular-lf-t1}{10.9090}{49.9341}{squarefree}
\glyphat{508.986}{412.942}{NewPXMI}{10.9091}{49} 
\wordat{514.583}{412.942}{zpl-Regular-lf-t1}{10.9090}{2.6863}{,}
\wordat{79.370}{398.851}{zpl-Regular-lf-t1}{10.9090}{34.2187}{unique}
\wordat{116.321}{398.851}{zpl-Regular-lf-t1}{10.9090}{29.4118}{lifting}
\wordat{148.466}{398.851}{zpl-Regular-lf-t1}{10.9090}{35.9965}{outside}
\wordat{187.195}{398.851}{zpl-Regular-lf-t1}{10.9090}{5.4873}{a}
\wordat{195.415}{398.851}{zpl-Regular-lf-t1}{10.9090}{23.9904}{fixed}
\wordat{222.138}{398.851}{zpl-Regular-lf-t1}{10.9090}{25.0549}{finite}
\wordat{249.936}{398.851}{zpl-Regular-lf-t1}{10.9090}{13.4877}{set}
\wordat{266.157}{398.851}{zpl-Regular-lf-t1}{10.9090}{24.9671}{gives}
\glyphat{293.965}{398.851}{NewPXMI_gnu}{10.9091}{28} 
\glyphat{300.419}{397.214}{NewPXMI}{7.9701}{27} 
\glyphat{305.667}{398.851}{pxsys}{10.9091}{185} 
\glyphat{309.551}{398.851}{NewPXMI}{10.9091}{49} 
\wordat{315.147}{402.811}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{319.630}{398.851}{pxsys}{10.9091}{186} 
\glyphat{326.448}{398.851}{pxsys}{10.9091}{28} 
\glyphat{337.305}{397.214}{NewPXMI}{7.9701}{27} 
\glyphat{342.294}{397.214}{NewPXMI}{7.9701}{150} 
\glyphat{344.366}{397.214}{NewPXMI_gnu}{7.9701}{19} 
\glyphat{352.412}{398.851}{NewPXMI}{10.9091}{49} 
\glyphat{357.929}{402.811}{NewPXMI_gnu}{7.9701}{19} 
\wordat{362.826}{398.851}{zpl-Regular-lf-t1}{10.9090}{2.7437}{.}
\wordat{369.531}{398.851}{zpl-Regular-lf-t1}{10.9090}{48.4417}{Rounding}
\wordat{420.706}{398.851}{zpl-Regular-lf-t1}{10.9090}{15.3863}{the}
\wordat{438.825}{398.851}{zpl-Regular-lf-t1}{10.9090}{40.1998}{retained}
\wordat{481.757}{398.851}{zpl-Regular-lf-t1}{10.9090}{35.5136}{classes,}
\wordat{79.370}{384.760}{zpl-Regular-lf-t1}{10.9090}{39.4364}{deleting}
\wordat{121.534}{384.760}{zpl-Regular-lf-t1}{10.9090}{25.5709}{zeros}
\wordat{149.832}{384.760}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{171.028}{384.760}{zpl-Regular-lf-t1}{10.9090}{54.3164}{completing}
\wordat{228.072}{384.760}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{246.094}{384.760}{zpl-Regular-lf-t1}{10.9090}{25.9528}{Euler}
\wordat{274.774}{384.760}{zpl-Regular-lf-t1}{10.9090}{38.4655}{product}
\wordat{315.967}{384.760}{zpl-Regular-lf-t1}{10.9090}{18.8182}{cost}
\glyphat{159.367}{357.986}{pxsys}{10.9091}{28} 
\glyphat{170.228}{356.349}{NewPXMI}{7.9701}{27} 
\glyphat{175.217}{356.349}{NewPXMI}{7.9701}{150} 
\glyphat{177.290}{356.349}{NewPXMI_gnu}{7.9701}{19} 
\glyphat{188.984}{369.746}{txexs}{11.4873}{213} 
\glyphat{185.297}{342.282}{NewPXMI}{7.9701}{49} 
\glyphat{189.386}{342.282}{pxsys}{7.9701}{20} 
\glyphat{195.196}{349.297}{pxsys}{7.9701}{112} 
\glyphat{201.253}{342.282}{NewPXMI}{7.9701}{29} 
\glyphat{209.875}{357.986}{NewPXMI}{10.9091}{49} 
\glyphat{215.392}{362.491}{NewPXMI_gnu}{7.9701}{19} 
\glyphat{222.714}{357.986}{pxsys}{10.9091}{184} 
\glyphat{232.652}{357.986}{NewPXMI}{10.9091}{29} 
\glyphat{247.335}{369.746}{txexs}{11.4873}{213} 
\glyphat{243.716}{342.282}{NewPXMI}{7.9701}{49} 
\glyphat{247.972}{342.282}{NewPXMI_gnu}{7.9701}{55} 
\glyphat{253.479}{349.297}{pxsys}{7.9701}{112} 
\glyphat{259.536}{342.282}{NewPXMI}{7.9701}{29} 
\glyphat{268.158}{357.986}{NewPXMI}{10.9091}{49} 
\glyphat{273.755}{362.491}{pxsys}{7.9701}{0} 
\wordat{279.087}{362.491}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{283.072}{362.491}{pxsys}{7.9701}{184} 
\glyphat{288.324}{362.491}{NewPXMI_gnu}{7.9701}{19} 
\glyphat{296.252}{357.986}{pxsys}{10.9091}{28} 
\glyphat{307.113}{356.349}{NewPXMI}{7.9701}{27} 
\glyphat{312.102}{356.349}{NewPXMI}{7.9701}{150} 
\glyphat{314.174}{356.349}{NewPXMI_gnu}{7.9701}{19} 
\glyphat{322.321}{357.986}{NewPXMI}{10.9091}{29} 
\glyphat{331.484}{362.491}{pxsys}{7.9701}{185} 
\wordat{334.242}{362.491}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{338.227}{362.491}{pxsys}{7.9701}{184} 
\glyphat{343.479}{362.491}{NewPXMI_gnu}{7.9701}{19} 
\glyphat{347.878}{362.491}{pxsys}{7.9701}{186} 
\glyphat{350.636}{362.491}{pxsys}{7.9701}{157} 
\wordat{354.494}{362.491}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
}
\layer{
\glyphat{380.795}{357.986}{pxsys}{10.9091}{185} 
\wordat{384.570}{357.986}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{393.286}{357.986}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{403.748}{357.986}{NewPXMI_gnu}{10.9091}{19} 
\glyphat{413.020}{357.986}{NewPXMI_gnu}{10.9091}{53} 
\wordat{423.591}{357.986}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{429.046}{357.986}{pxsys}{10.9091}{186} 
\glyphat{432.995}{357.986}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{320.012}{zpl-Regular-lf-t1}{10.9090}{22.4509}{Take}
\glyphat{104.101}{320.012}{NewPXMI_gnu}{10.9091}{19} 
\glyphat{113.156}{320.012}{pxmiaX}{10.9091}{61} 
\glyphat{123.378}{320.012}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{130.239}{320.012}{pxsys}{10.9091}{157} 
\wordat{135.519}{320.012}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{143.701}{320.012}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{165.225}{320.012}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{171.219}{318.295}{NewPXMI}{7.9701}{51} 
\glyphat{178.971}{320.012}{pxmiaX}{10.9091}{61} 
\glyphat{189.193}{320.012}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{196.055}{320.012}{pxsys}{10.9091}{157} 
\wordat{201.335}{320.012}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{206.789}{320.012}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(508.600,320.012){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{289.572}{zpl-Bold-lf-t1}{11.9550}{10.9629}{B.}
\wordat{96.550}{289.572}{zpl-Bold-lf-t1}{11.9550}{78.1750}{Consequences}
\wordat{177.713}{289.572}{zpl-Bold-lf-t1}{11.9550}{11.2977}{of}
\wordat{192.000}{289.572}{zpl-Bold-lf-t1}{11.9550}{17.5024}{the}
\wordat{212.491}{289.572}{zpl-Bold-lf-t1}{11.9550}{69.3162}{higher-order}
\wordat{284.796}{289.572}{zpl-Bold-lf-t1}{11.9550}{42.4888}{spectral}
\wordat{330.274}{289.572}{zpl-Bold-lf-t1}{11.9550}{56.2612}{inequality}
\wordat{79.032}{268.507}{zpl-Regular-lf-t1}{10.9090}{21.0031}{This}
\wordat{102.762}{268.507}{zpl-Regular-lf-t1}{10.9090}{45.9758}{appendix}
\wordat{151.454}{268.507}{zpl-Regular-lf-t1}{10.9090}{41.0934}{assumes}
\wordat{195.275}{268.507}{zpl-Regular-lf-t1}{10.9090}{15.4169}{the}
\wordat{213.419}{268.507}{zpl-Regular-lf-t1}{10.9090}{40.9285}{absolute}
\wordat{257.074}{268.507}{zpl-Regular-lf-t1}{10.9090}{37.8825}{spectral}
\wordat{297.673}{268.507}{zpl-Regular-lf-t1}{10.9090}{30.9658}{height}
\wordat{331.366}{268.507}{zpl-Regular-lf-t1}{10.9090}{49.2528}{inequality}
\wordat{383.346}{268.507}{zpl-Regular-lf-t1}{10.9090}{9.6658}{of}
\wordat{395.739}{268.507}{zpl-Regular-lf-t1}{10.9090}{39.1801}{OpenAI}
\wordat{437.635}{268.507}{zpl-Regular-lf-t1}{10.9090}{3.6618}{[}
\wordat{441.300}{268.507}{zpl-Regular-lf-t1}{10.9090}{10.9091}{27}
\wordat{452.209}{268.507}{zpl-Regular-lf-t1}{10.9090}{2.7491}{,}
\wordat{457.685}{268.507}{zpl-Regular-lf-t1}{10.9090}{43.7326}{Theorem}
\wordat{504.145}{268.507}{zpl-Regular-lf-t1}{10.9090}{13.1296}{E],}
\wordat{79.370}{254.416}{zpl-Regular-lf-t1}{10.9090}{39.4011}{denoted}
\wordat{121.504}{254.416}{zpl-Regular-lf-t1}{10.9090}{21.0669}{here}
\wordat{145.303}{254.416}{zpl-Regular-lf-t1}{10.9090}{11.7474}{by}
\wordat{159.777}{254.416}{zpl-Regular-lf-t1}{10.9090}{6.6655}{E}
\wordat{166.443}{254.416}{zpl-Regular-lf-t1}{10.9090}{2.7218}{.}
\wordat{173.117}{254.416}{zpl-Regular-lf-t1}{10.9090}{15.3946}{We}
\wordat{191.233}{254.416}{zpl-Regular-lf-t1}{10.9090}{16.3963}{use}
\wordat{210.362}{254.416}{zpl-Regular-lf-t1}{10.9090}{11.3337}{its}
\wordat{224.429}{254.416}{zpl-Regular-lf-t1}{10.9090}{58.3449}{one-interval}
\wordat{285.506}{254.416}{zpl-Regular-lf-t1}{10.9090}{20.1088}{case}
\wordat{308.348}{254.416}{zpl-Regular-lf-t1}{10.9090}{9.5699}{of}
\wordat{320.650}{254.416}{zpl-Regular-lf-t1}{10.9090}{26.2492}{order}
\glyphat{350.172}{254.416}{NewPXMI}{10.9091}{58} 
\wordat{355.616}{254.416}{zpl-Regular-lf-t1}{10.9090}{2.7218}{.}
\wordat{362.290}{254.416}{zpl-Regular-lf-t1}{10.9090}{20.7947}{This}
\wordat{385.817}{254.416}{zpl-Regular-lf-t1}{10.9090}{7.7844}{is}
\wordat{396.324}{254.416}{zpl-Regular-lf-t1}{10.9090}{11.7800}{an}
\wordat{410.836}{254.416}{zpl-Regular-lf-t1}{10.9090}{49.5263}{additional}
\wordat{463.095}{254.416}{zpl-Regular-lf-t1}{10.9090}{54.7194}{hypothesis.}
\wordat{78.825}{240.325}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{98.342}{240.325}{zpl-Regular-lf-t1}{10.9090}{22.8443}{have}
\wordat{124.959}{240.325}{zpl-Regular-lf-t1}{10.9090}{35.0398}{neither}
\wordat{163.771}{240.325}{zpl-Regular-lf-t1}{10.9090}{37.6658}{verified}
\wordat{205.220}{240.325}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{224.581}{240.325}{zpl-Regular-lf-t1}{10.9090}{36.1414}{general}
\wordat{264.495}{240.325}{zpl-Regular-lf-t1}{10.9090}{26.9391}{proof}
\wordat{295.206}{240.325}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{308.763}{240.325}{zpl-Regular-lf-t1}{10.9090}{6.6655}{E}
\wordat{319.201}{240.325}{zpl-Regular-lf-t1}{10.9090}{71.7264}{independently}
\wordat{394.700}{240.325}{zpl-Regular-lf-t1}{10.9090}{16.9468}{nor}
\wordat{415.419}{240.325}{zpl-Regular-lf-t1}{10.9090}{42.7065}{deduced}
\wordat{461.897}{240.325}{zpl-Regular-lf-t1}{10.9090}{6.8655}{it}
\wordat{472.535}{240.325}{zpl-Regular-lf-t1}{10.9090}{24.0015}{from}
\wordat{500.309}{240.325}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{79.370}{226.234}{zpl-Regular-lf-t1}{10.9090}{58.3419}{two-column}
\wordat{140.439}{226.234}{zpl-Regular-lf-t1}{10.9090}{25.9964}{input}
\wordat{169.163}{226.234}{zpl-Regular-lf-t1}{10.9090}{13.6364}{2.2}
\wordat{182.799}{226.234}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{189.465}{226.234}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{210.454}{226.234}{zpl-Regular-lf-t1}{10.9090}{32.0946}{results}
\wordat{245.276}{226.234}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{257.526}{226.234}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{275.548}{226.234}{zpl-Regular-lf-t1}{10.9090}{24.6109}{main}
\wordat{302.887}{226.234}{zpl-Regular-lf-t1}{10.9090}{17.9673}{text}
\wordat{323.581}{226.234}{zpl-Regular-lf-t1}{10.9090}{12.6218}{do}
\wordat{338.930}{226.234}{zpl-Regular-lf-t1}{10.9090}{15.6982}{not}
\wordat{357.356}{226.234}{zpl-Regular-lf-t1}{10.9090}{36.6873}{depend}
\wordat{396.770}{226.234}{zpl-Regular-lf-t1}{10.9090}{12.3055}{on}
\wordat{411.803}{226.234}{zpl-Regular-lf-t1}{10.9090}{17.8691}{this}
\wordat{432.399}{226.234}{zpl-Regular-lf-t1}{10.9090}{48.3382}{appendix.}
\wordat{79.010}{204.178}{zpl-Bold-lf-t1}{10.9090}{44.3199}{Theorem}
\wordat{126.068}{204.178}{zpl-Bold-lf-t1}{10.9090}{15.2727}{B.1}
\wordat{144.078}{204.178}{zpl-Regular-lf-t1}{10.9090}{52.5329}{(Assuming}
\wordat{199.349}{204.178}{zpl-Regular-lf-t1}{10.9090}{6.6655}{E}
\wordat{206.014}{204.178}{zpl-Regular-lf-t1}{10.9090}{3.5891}{)}
}
\layer{
\wordat{209.603}{204.178}{zpl-Bold-lf-t1}{10.9090}{2.6945}{.}
\wordat{217.202}{204.178}{zpl-Italic-lf-t1}{10.9090}{16.7709}{Use}
\wordat{236.721}{204.178}{zpl-Italic-lf-t1}{10.9090}{12.8907}{the}
\wordat{252.349}{204.178}{zpl-Italic-lf-t1}{10.9090}{36.1932}{notation}
\wordat{291.280}{204.178}{zpl-Italic-lf-t1}{10.9090}{7.7819}{of}
\wordat{301.800}{204.178}{zpl-Italic-lf-t1}{10.9090}{37.4543}{Theorem}
\wordat{341.992}{204.178}{zpl-Italic-lf-t1}{10.9090}{13.4727}{3.1}
\wordat{358.202}{204.178}{zpl-Italic-lf-t1}{10.9090}{16.1673}{and}
\wordat{377.107}{204.178}{zpl-Italic-lf-t1}{10.9090}{34.1346}{suppose}
\glyphat{414.194}{204.178}{NewPXMI}{10.9091}{27} 
\wordat{423.433}{204.178}{zpl-Italic-lf-t1}{10.9090}{7.1891}{is}
\wordat{433.360}{204.178}{zpl-Italic-lf-t1}{10.9090}{42.6601}{primitive.}
\wordat{479.986}{204.178}{zpl-Italic-lf-t1}{10.9090}{14.6476}{For}
\wordat{497.371}{204.178}{zpl-Italic-lf-t1}{10.9090}{18.5385}{each}
\wordat{79.370}{190.087}{zpl-Italic-lf-t1}{10.9090}{20.9127}{fixed}
\wordat{103.010}{190.087}{zpl-Italic-lf-t1}{10.9090}{30.4255}{integer}
\glyphat{136.708}{190.087}{NewPXMI}{10.9091}{58} 
\glyphat{145.185}{190.087}{pxsys}{10.9091}{21} 
\wordat{156.170}{190.087}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{161.625}{190.087}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{198.829}{174.429}{txexs}{11.4873}{213} 
\glyphat{214.025}{171.352}{pxsys}{7.9701}{48} 
\wordat{193.591}{149.317}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{197.576}{149.317}{pxsys}{7.9701}{20} 
\glyphat{203.466}{149.317}{NewPXMI}{7.9701}{67} 
\glyphat{206.598}{149.317}{pxsys}{7.9701}{20} 
\glyphat{212.568}{149.317}{NewPXMI}{7.9701}{29} 
\glyphat{241.792}{174.429}{txexs}{11.4873}{213} 
\glyphat{224.048}{147.622}{NewPXMI}{7.9701}{63} 
\glyphat{228.432}{147.622}{pxmiaX}{7.9701}{56} 
\glyphat{232.847}{147.622}{pxmiaX}{7.9701}{6} 
\glyphat{238.307}{147.622}{pxsys}{7.9701}{185} 
\glyphat{241.224}{147.622}{NewPXMI}{7.9701}{27} 
\glyphat{245.974}{147.622}{pxsys}{7.9701}{186} 
\glyphat{248.971}{147.622}{NewPXMI}{7.9701}{150} 
\glyphat{254.087}{147.622}{NewPXMI}{7.9701}{63} 
\glyphat{258.776}{150.515}{NewPXMI}{6.0772}{58} 
\glyphat{262.306}{147.622}{pxsys}{7.9701}{21} 
\glyphat{268.276}{147.622}{NewPXMI}{7.9701}{29} 
\glyphat{237.426}{136.686}{NewPXMI}{7.9701}{63} 
\glyphat{242.114}{139.579}{NewPXMI}{6.0772}{58} 
\glyphat{245.644}{136.686}{pxsys}{7.9701}{106} 
\glyphat{248.115}{136.686}{NewPXMI}{7.9701}{27} 
\glyphat{252.865}{136.686}{pxsys}{7.9701}{185} 
\glyphat{255.702}{136.686}{NewPXMI}{7.9701}{67} 
\glyphat{258.835}{136.686}{pxsys}{7.9701}{186} 
\wordat{276.789}{162.669}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{294.134}{162.669}{NewPXMI}{10.9091}{63} 
\glyphat{303.156}{162.669}{pxsys}{10.9091}{28} 
\glyphat{314.102}{160.952}{NewPXMI}{7.9701}{51} 
\glyphat{318.565}{160.952}{NewPXMI}{7.9701}{150} 
\glyphat{321.116}{160.952}{NewPXMI}{7.9701}{58} 
\glyphat{328.839}{162.669}{NewPXMI}{10.9091}{29} 
\wordat{338.003}{167.174}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{341.988}{167.174}{pxsys}{7.9701}{157} 
\glyphat{346.244}{167.174}{NewPXMI}{7.9701}{58} 
\wordat{352.537}{162.669}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{367.733}{162.669}{pxsys}{10.9091}{185} 
\wordat{371.508}{162.669}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{377.181}{162.669}{NewPXMI}{10.9091}{23} 
\glyphat{384.282}{162.669}{NewPXMI}{10.9091}{29} 
\glyphat{393.446}{162.669}{pxsys}{10.9091}{186} 
\glyphat{397.548}{162.669}{NewPXMI}{10.9091}{150} 
\wordat{494.879}{162.669}{zpl-Regular-lf-t1}{10.9090}{22.1127}{(B.1)}
\glyphat{216.397}{123.518}{txexs}{11.4873}{213} 
\glyphat{231.594}{120.442}{pxsys}{7.9701}{48} 
\wordat{211.160}{98.407}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{215.145}{98.407}{pxsys}{7.9701}{20} 
\glyphat{221.035}{98.407}{NewPXMI}{7.9701}{67} 
\glyphat{224.167}{98.407}{pxsys}{7.9701}{20} 
\glyphat{230.137}{98.407}{NewPXMI}{7.9701}{29} 
\glyphat{259.519}{123.518}{txexs}{11.4873}{213} 
\glyphat{241.616}{96.712}{NewPXMI}{7.9701}{63} 
\glyphat{246.000}{96.712}{pxsys}{7.9701}{50} 
\glyphat{250.734}{96.712}{pxmiaX}{7.9701}{6} 
\glyphat{256.193}{96.712}{pxsys}{7.9701}{185} 
\glyphat{259.110}{96.712}{NewPXMI}{7.9701}{27} 
\glyphat{263.861}{96.712}{pxsys}{7.9701}{186} 
\glyphat{266.857}{96.712}{NewPXMI}{7.9701}{150} 
\glyphat{271.974}{96.712}{NewPXMI}{7.9701}{63} 
\glyphat{276.663}{99.605}{NewPXMI}{6.0772}{58} 
\glyphat{280.194}{96.712}{pxsys}{7.9701}{21} 
\glyphat{286.164}{96.712}{NewPXMI}{7.9701}{29} 
\glyphat{255.154}{85.776}{NewPXMI}{7.9701}{63} 
\glyphat{259.841}{88.669}{NewPXMI}{6.0772}{58} 
\glyphat{263.372}{85.776}{pxsys}{7.9701}{106} 
\glyphat{265.843}{85.776}{NewPXMI}{7.9701}{27} 
\glyphat{270.593}{85.776}{pxsys}{7.9701}{185} 
\glyphat{273.430}{85.776}{NewPXMI}{7.9701}{67} 
\glyphat{276.563}{85.776}{pxsys}{7.9701}{186} 
\wordat{294.676}{111.758}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{303.163}{111.758}{pxsys}{10.9091}{28} 
\glyphat{314.102}{110.041}{NewPXMI}{7.9701}{51} 
\glyphat{322.400}{111.758}{NewPXMI}{10.9091}{58} 
\glyphat{328.062}{111.758}{NewPXMI}{10.9091}{29} 
\wordat{337.225}{116.264}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{341.210}{116.264}{pxsys}{7.9701}{0} 
\wordat{346.542}{116.264}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{350.527}{116.264}{pxsys}{7.9701}{157} 
\glyphat{354.783}{116.264}{NewPXMI}{7.9701}{58} 
}
\layer{
\wordat{360.454}{120.044}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{375.650}{120.044}{pxsys}{10.9091}{185} 
\wordat{379.425}{120.044}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{385.098}{120.044}{NewPXMI}{10.9091}{23} 
\glyphat{391.981}{120.044}{pxsys}{10.9091}{186} 
\wordat{364.907}{104.275}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{382.143}{104.275}{NewPXMI}{10.9091}{29} 
\glyphat{397.126}{111.758}{NewPXMI}{10.9091}{149} 
\wordat{494.882}{111.758}{zpl-Regular-lf-t1}{10.9090}{22.1127}{(B.2)}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(409.864,703.951){\rule{9.382bp}{0.638bp}}
\put(320.258,436.634){\rule{9.382bp}{0.638bp}}
\put(201.094,349.297){\rule{6.854bp}{0.466bp}}
\put(259.377,349.297){\rule{6.854bp}{0.466bp}}
\put(360.454,114.393){\rule{35.302bp}{0.644bp}}
}

\pdfbookmark[1]{B Consequences of the higher-order spectral inequality}{heading18}
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(383.789,750.434){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.765bp}}}}
\put(440.304,267.456){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.422bp}}}}
\put(168.166,222.161){\hyperlink{sheet6}{\linkarea{\rule{15.629bp}{13.043bp}}}}
\put(340.991,200.106){\hyperlink{sheet8}{\linkarea{\rule{15.465bp}{13.043bp}}}}
}}
\finishsheet
\startsheet{43}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{43}
\wordat{92.387}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.0792}{The}
\wordat{113.199}{751.561}{zpl-Regular-lf-t1}{10.9090}{31.2660}{bound}
\wordat{147.197}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{150.830}{751.561}{zpl-Regular-lf-t1}{10.9090}{14.8473}{B.2}
\wordat{165.677}{751.561}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{172.042}{751.561}{zpl-Regular-lf-t1}{10.9090}{7.7220}{is}
\wordat{182.496}{751.561}{zpl-Regular-lf-t1}{10.9090}{55.5552}{elementary.}
\wordat{242.004}{751.561}{zpl-Regular-lf-t1}{10.9090}{23.0796}{Each}
\wordat{267.816}{751.561}{zpl-Regular-lf-t1}{10.9090}{17.9712}{bad}
\wordat{288.520}{751.561}{zpl-Regular-lf-t1}{10.9090}{28.6092}{prime}
\glyphat{320.192}{751.561}{NewPXMI}{10.9091}{63} 
\glyphat{329.225}{751.561}{pxsys}{10.9091}{21} 
\glyphat{340.439}{751.561}{NewPXMI}{10.9091}{29} 
\wordat{349.602}{755.521}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{353.587}{755.521}{pxsys}{7.9701}{157} 
\glyphat{357.843}{755.521}{NewPXMI}{7.9701}{58} 
\wordat{365.051}{751.561}{zpl-Regular-lf-t1}{10.9090}{41.7852}{accounts}
\wordat{409.569}{751.561}{zpl-Regular-lf-t1}{10.9090}{13.5972}{for}
\wordat{425.898}{751.561}{zpl-Regular-lf-t1}{10.9090}{8.9208}{at}
\wordat{437.551}{751.561}{zpl-Regular-lf-t1}{10.9090}{23.3712}{most}
\glyphat{463.979}{751.561}{NewPXMI}{10.9091}{51} 
\glyphat{469.761}{751.561}{pxsys}{10.9091}{185} 
\glyphat{473.754}{751.561}{NewPXMI}{10.9091}{29} 
\glyphat{482.917}{751.561}{pxsys}{10.9091}{157} 
\glyphat{488.524}{751.561}{NewPXMI}{10.9091}{63} 
\glyphat{496.946}{751.561}{pxsys}{10.9091}{184} 
\wordat{506.677}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{512.132}{751.561}{pxsys}{10.9091}{186} 
\wordat{79.370}{737.470}{zpl-Regular-lf-t1}{10.9090}{33.3771}{indices}
\wordat{114.864}{737.470}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{135.084}{745.515}{txexs}{11.4873}{205} 
\glyphat{144.607}{734.938}{NewPXMI}{7.9701}{63} 
\glyphat{148.991}{734.938}{pxsys}{7.9701}{50} 
\glyphat{153.725}{734.938}{pxmiaX}{7.9701}{6} 
\glyphat{159.184}{734.938}{pxsys}{7.9701}{185} 
\glyphat{162.101}{734.938}{NewPXMI}{7.9701}{27} 
\glyphat{166.852}{734.938}{pxsys}{7.9701}{186} 
\wordat{171.926}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{189.271}{737.470}{NewPXMI}{10.9091}{63} 
\glyphat{198.293}{737.470}{pxsys}{10.9091}{28} 
\glyphat{209.239}{735.753}{NewPXMI}{7.9701}{51} 
\wordat{216.991}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{232.187}{737.470}{pxsys}{10.9091}{185} 
\wordat{235.962}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{241.635}{737.470}{NewPXMI}{10.9091}{23} 
\glyphat{248.518}{737.470}{pxsys}{10.9091}{186} 
\wordat{254.412}{737.470}{zpl-Regular-lf-t1}{10.9090}{11.5248}{by}
\wordat{268.059}{737.470}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{271.692}{737.470}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.5}
\wordat{285.328}{737.470}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{288.961}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{295.365}{737.470}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{315.389}{737.470}{zpl-Regular-lf-t1}{10.9090}{40.3047}{different}
\wordat{357.810}{737.470}{zpl-Regular-lf-t1}{10.9090}{48.4833}{exponents}
\wordat{408.421}{737.470}{zpl-Regular-lf-t1}{10.9090}{14.6893}{are}
\wordat{425.227}{737.470}{zpl-Regular-lf-t1}{10.9090}{45.9496}{necessary}
\wordat{473.294}{737.470}{zpl-Regular-lf-t1}{10.9090}{23.3596}{here.}
\wordat{500.395}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\glyphat{79.916}{721.980}{NewPXMI}{10.9091}{58} 
\glyphat{88.392}{721.980}{pxsys}{10.9091}{21} 
\wordat{99.378}{721.980}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\wordat{104.827}{721.980}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{110.108}{721.980}{zpl-Regular-lf-t1}{10.9090}{19.7889}{take}
\glyphat{132.696}{721.980}{NewPXMI}{10.9091}{27} 
\glyphat{139.198}{721.980}{pxsys}{10.9091}{185} 
\glyphat{143.081}{721.980}{NewPXMI}{10.9091}{67} 
\glyphat{147.369}{721.980}{pxsys}{10.9091}{186} 
\glyphat{154.176}{721.980}{pxmiaX}{10.9091}{61} 
\glyphat{164.616}{721.980}{NewPXMI}{10.9091}{67} 
\glyphat{169.296}{725.940}{NewPXMI}{7.9701}{58} 
\glyphat{175.871}{721.980}{pxsys}{10.9091}{184} 
\glyphat{185.591}{721.980}{NewPXMI}{10.9091}{63} 
\glyphat{191.994}{725.940}{NewPXMI}{7.9701}{58} 
\wordat{196.469}{721.980}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\glyphat{201.970}{721.980}{NewPXMI}{10.9091}{29} 
\glyphat{214.166}{721.980}{pxmiaX}{10.9091}{61} 
\glyphat{224.825}{721.980}{NewPXMI}{10.9091}{63} 
\glyphat{231.218}{725.940}{NewPXMI}{7.9701}{58} 
\glyphat{237.793}{721.980}{pxsys}{10.9091}{0} 
\wordat{247.186}{721.980}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{255.226}{721.980}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{276.124}{721.980}{NewPXMI}{10.9091}{23} 
\glyphat{286.040}{721.980}{pxmiaX}{10.9091}{61} 
\glyphat{296.699}{721.980}{NewPXMI}{10.9091}{63} 
\glyphat{303.092}{725.940}{NewPXMI}{7.9701}{58} 
\wordat{307.568}{721.980}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{314.132}{721.980}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{334.605}{721.980}{zpl-Regular-lf-t1}{10.9090}{17.7897}{bad}
\wordat{354.982}{721.980}{zpl-Regular-lf-t1}{10.9090}{28.3202}{prime}
\glyphat{386.206}{721.980}{NewPXMI}{10.9091}{63} 
\wordat{394.787}{721.980}{zpl-Regular-lf-t1}{10.9090}{25.6368}{alone}
\wordat{423.000}{721.980}{zpl-Regular-lf-t1}{10.9090}{53.1231}{contributes}
\glyphat{479.036}{721.980}{NewPXMI}{10.9091}{63} 
}
\layer{
\glyphat{485.435}{725.940}{NewPXMI}{7.9701}{58} 
\glyphat{489.412}{725.940}{pxsys}{7.9701}{0} 
\wordat{494.744}{725.940}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{501.326}{721.980}{pxsys}{10.9091}{0} 
\wordat{510.719}{721.980}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{79.043}{707.889}{zpl-Regular-lf-t1}{10.9090}{26.8473}{pairs,}
\wordat{108.618}{707.889}{zpl-Regular-lf-t1}{10.9090}{17.5309}{one}
\wordat{128.876}{707.889}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{145.338}{707.889}{zpl-Regular-lf-t1}{10.9090}{21.8727}{each}
\wordat{169.938}{707.889}{zpl-Regular-lf-t1}{10.9090}{41.0728}{multiple}
\wordat{213.738}{707.889}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{226.381}{707.889}{NewPXMI}{10.9091}{63} 
\wordat{235.109}{707.889}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\glyphat{247.360}{707.889}{pxsys}{10.9091}{187} 
\wordat{251.178}{707.889}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{256.960}{707.889}{NewPXMI}{10.9091}{150} 
\glyphat{261.945}{707.889}{NewPXMI}{10.9091}{29} 
\glyphat{271.109}{707.889}{pxsys}{10.9091}{188} 
\wordat{274.927}{707.889}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{281.592}{707.889}{zpl-Regular-lf-t1}{10.9090}{15.4254}{We}
\wordat{299.745}{707.889}{zpl-Regular-lf-t1}{10.9090}{27.5018}{prove}
\wordat{329.974}{707.889}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{333.607}{707.889}{zpl-Regular-lf-t1}{10.9090}{14.8473}{B.1}
\wordat{348.454}{707.889}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{354.814}{707.889}{zpl-Regular-lf-t1}{10.9090}{9.5237}{in}
\wordat{367.065}{707.889}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{385.087}{707.889}{zpl-Regular-lf-t1}{10.9090}{20.7600}{next}
\wordat{408.574}{707.889}{zpl-Regular-lf-t1}{10.9090}{24.8291}{three}
\wordat{436.130}{707.889}{zpl-Regular-lf-t1}{10.9090}{58.3200}{subsections.}
\wordat{79.370}{683.703}{zpl-Bold-lf-t1}{10.9090}{18.1855}{B.1.}
\wordat{103.010}{683.703}{zpl-Bold-lf-t1}{10.9090}{19.3964}{The}
\wordat{125.134}{683.703}{zpl-Bold-lf-t1}{10.9090}{60.7637}{one-interval}
\wordat{188.625}{683.703}{zpl-Bold-lf-t1}{10.9090}{58.1237}{comparison}
\wordat{79.032}{665.627}{zpl-Regular-lf-t1}{10.9090}{22.9222}{Take}
\glyphat{105.220}{665.627}{NewPXMI}{10.9091}{32} 
\wordat{116.048}{665.627}{zpl-Regular-lf-t1}{10.9090}{10.2816}{as}
\wordat{129.378}{665.627}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{142.141}{665.627}{zpl-Regular-lf-t1}{10.9090}{35.5294}{Section}
\wordat{180.720}{665.627}{zpl-Regular-lf-t1}{10.9090}{5.5636}{3}
\wordat{186.283}{665.627}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{193.972}{665.627}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\wordat{213.412}{665.627}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{238.771}{665.627}{zpl-Regular-lf-t1}{10.9090}{20.0069}{root}
\glyphat{262.158}{665.627}{NewPXMI_gnu}{10.9091}{18} 
\glyphat{271.474}{665.627}{pxmiaX}{10.9091}{61} 
\glyphat{282.362}{665.627}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{288.894}{663.991}{NewPXMI}{7.9701}{57} 
\wordat{295.057}{665.627}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{308.106}{665.627}{NewPXMI}{10.9091}{27} 
\wordat{317.658}{665.627}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{330.421}{665.627}{zpl-Regular-lf-t1}{10.9090}{24.1573}{turn,}
\wordat{357.705}{665.627}{zpl-Regular-lf-t1}{10.9090}{16.7577}{use}
\wordat{377.512}{665.627}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{396.161}{665.627}{zpl-Regular-lf-t1}{10.9090}{25.6483}{mark}
\glyphat{424.965}{665.627}{NewPXMI}{10.9091}{37} 
\glyphat{435.656}{665.627}{pxmiaX}{10.9091}{61} 
\glyphat{446.434}{665.627}{pxsys}{10.9091}{187} 
\wordat{450.252}{665.627}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{459.187}{665.627}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{465.710}{665.627}{NewPXMI_gnu}{10.9091}{18} 
\glyphat{471.547}{665.627}{pxsys}{10.9091}{188} 
\wordat{478.420}{665.627}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{500.307}{665.627}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{79.370}{651.536}{zpl-Regular-lf-t1}{10.9090}{26.3018}{order}
\wordat{108.399}{651.536}{zpl-Regular-lf-t1}{10.9090}{40.4400}{function}
\wordat{151.566}{651.536}{zpl-Regular-lf-t1}{10.9090}{26.5418}{equal}
\wordat{180.836}{651.536}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\glyphat{193.512}{651.536}{NewPXMI}{10.9091}{58} 
\wordat{201.683}{651.536}{zpl-Regular-lf-t1}{10.9090}{12.3055}{on}
\glyphat{216.934}{651.536}{NewPXMI}{10.9091}{30} 
\glyphat{224.265}{651.536}{pxmiaX}{10.9091}{61} 
\glyphat{234.596}{651.536}{pxsys}{10.9091}{187} 
\wordat{238.414}{651.536}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{243.868}{651.536}{pxsys}{10.9091}{157} 
\glyphat{248.930}{651.536}{NewPXMI}{10.9091}{41} 
\glyphat{256.621}{651.536}{NewPXMI}{10.9091}{150} 
\wordat{261.377}{651.536}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{266.832}{651.536}{pxsys}{10.9091}{188} 
\wordat{273.377}{651.536}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{294.574}{651.536}{zpl-Regular-lf-t1}{10.9090}{20.9455}{zero}
\wordat{318.247}{651.536}{zpl-Regular-lf-t1}{10.9090}{51.0764}{elsewhere,}
\wordat{372.050}{651.536}{zpl-Regular-lf-t1}{10.9090}{30.2073}{where}
\glyphat{159.297}{630.259}{NewPXMI}{10.9091}{41} 
\glyphat{169.693}{630.259}{pxmiaX}{10.9091}{61} 
\glyphat{180.024}{630.259}{pxsys}{10.9091}{185} 
\wordat{183.799}{630.259}{zpl-Regular-lf-t1}{10.9090}{5.4545}{8}
\glyphat{189.472}{630.259}{NewPXMI}{10.9091}{29} 
\glyphat{198.635}{630.259}{pxsys}{10.9091}{186} 
\wordat{202.405}{634.765}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{206.390}{634.765}{pxsys}{7.9701}{157} 
\glyphat{210.646}{634.765}{NewPXMI}{7.9701}{58} 
\glyphat{215.448}{630.259}{NewPXMI}{10.9091}{150} 
\glyphat{242.252}{630.259}{NewPXMI}{10.9091}{39} 
\glyphat{250.251}{628.543}{NewPXMI}{7.9701}{58} 
\glyphat{257.756}{630.259}{pxmiaX}{10.9091}{61} 
\glyphat{268.632}{630.259}{NewPXMI}{10.9091}{58} 
\glyphat{274.076}{630.259}{pxsys}{10.9091}{185} 
\glyphat{277.632}{630.259}{NewPXMI}{10.9091}{41} 
\glyphat{287.418}{630.259}{pxsys}{10.9091}{0} 
\wordat{297.138}{630.259}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
}
\layer{
\glyphat{302.592}{630.259}{pxsys}{10.9091}{186} 
\glyphat{306.694}{630.259}{NewPXMI}{10.9091}{150} 
\glyphat{333.498}{630.259}{NewPXMI}{10.9091}{33} 
\glyphat{342.705}{630.259}{pxmiaX}{10.9091}{61} 
\wordat{353.025}{630.259}{zpl-Regular-lf-t1}{10.9090}{21.3600}{diag}
\glyphat{374.385}{630.259}{pxsys}{10.9091}{185} 
\glyphat{378.164}{640.413}{pxsys}{10.9091}{112} 
\glyphat{386.455}{630.259}{NewPXMI}{10.9091}{29} 
\glyphat{395.946}{630.259}{NewPXMI}{10.9091}{150} 
\wordat{400.713}{630.259}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{406.168}{630.259}{pxsys}{10.9091}{157} 
\glyphat{411.444}{640.413}{pxsys}{10.9091}{112} 
\glyphat{419.735}{630.259}{NewPXMI}{10.9091}{29} 
\glyphat{428.899}{630.259}{pxsys}{10.9091}{186} 
\glyphat{432.848}{630.259}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{610.394}{zpl-Regular-lf-t1}{10.9090}{50.8962}{Endpoints}
\wordat{133.471}{610.394}{zpl-Regular-lf-t1}{10.9090}{22.8443}{have}
\wordat{159.520}{610.394}{zpl-Regular-lf-t1}{10.9090}{41.8720}{measure}
\wordat{204.596}{610.394}{zpl-Regular-lf-t1}{10.9090}{24.1462}{zero.}
\wordat{234.117}{610.394}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{253.078}{610.394}{zpl-Regular-lf-t1}{10.9090}{22.8332}{have}
\glyphat{278.899}{610.394}{NewPXMI}{10.9091}{41} 
\glyphat{290.190}{610.394}{NewPXMI_gnu}{10.9091}{55} 
\wordat{301.426}{610.394}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{306.876}{610.394}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{315.032}{610.394}{zpl-Regular-lf-t1}{10.9090}{7.4553}{If}
\glyphat{325.477}{610.394}{NewPXMI}{10.9091}{41} 
\glyphat{336.768}{610.394}{NewPXMI_gnu}{10.9091}{53} 
\wordat{348.004}{610.394}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{356.661}{610.394}{zpl-Regular-lf-t1}{10.9090}{22.0765}{then}
\glyphat{382.159}{610.394}{NewPXMI}{10.9091}{29} 
\glyphat{395.250}{610.394}{NewPXMI_gnu}{10.9091}{53} 
\wordat{406.486}{610.394}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{412.335}{614.354}{NewPXMI}{7.9701}{58} 
\wordat{420.016}{610.394}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{442.059}{610.394}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{460.864}{610.394}{zpl-Regular-lf-t1}{10.9090}{55.4694}{elementary}
\wordat{79.370}{596.303}{zpl-Regular-lf-t1}{10.9090}{30.9502}{bound}
\glyphat{112.726}{604.349}{txexs}{11.4873}{205} 
\glyphat{122.249}{593.652}{NewPXMI}{7.9701}{63} 
\glyphat{126.936}{595.956}{NewPXMI}{6.0772}{58} 
\glyphat{130.467}{593.652}{pxsys}{7.9701}{106} 
\glyphat{132.938}{593.652}{NewPXMI}{7.9701}{27} 
\glyphat{137.688}{593.652}{pxsys}{7.9701}{185} 
\glyphat{140.525}{593.652}{NewPXMI}{7.9701}{67} 
\glyphat{143.658}{593.652}{pxsys}{7.9701}{186} 
\wordat{148.731}{596.303}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{166.076}{596.303}{NewPXMI}{10.9091}{63} 
\glyphat{175.098}{596.303}{pxsys}{10.9091}{20} 
\glyphat{186.629}{596.303}{NewPXMI}{10.9091}{58} 
\glyphat{192.075}{600.263}{pxsys}{7.9701}{0} 
\wordat{197.407}{600.263}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{203.709}{596.303}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{220.727}{596.303}{pxsys}{10.9091}{106} 
\glyphat{224.109}{596.303}{NewPXMI}{10.9091}{27} 
\glyphat{230.611}{596.303}{pxsys}{10.9091}{185} 
\glyphat{234.494}{596.303}{NewPXMI}{10.9091}{67} 
\glyphat{238.782}{596.303}{pxsys}{10.9091}{186} 
\glyphat{242.556}{596.303}{pxsys}{10.9091}{106} 
\wordat{248.122}{596.303}{zpl-Regular-lf-t1}{10.9090}{13.4599}{for}
\glyphat{264.203}{596.303}{NewPXMI}{10.9091}{27} 
\glyphat{270.705}{596.303}{pxsys}{10.9091}{185} 
\glyphat{274.588}{596.303}{NewPXMI}{10.9091}{67} 
\glyphat{278.876}{596.303}{pxsys}{10.9091}{186} 
\glyphat{285.683}{596.303}{pxmiaX}{10.9091}{60} 
\wordat{296.014}{596.303}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{303.869}{596.303}{zpl-Regular-lf-t1}{10.9090}{35.6221}{already}
\wordat{341.897}{596.303}{zpl-Regular-lf-t1}{10.9090}{24.3112}{gives}
\wordat{368.616}{596.303}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{372.249}{596.303}{zpl-Regular-lf-t1}{10.9090}{14.8473}{B.1}
\wordat{387.096}{596.303}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{390.729}{596.303}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{397.229}{596.303}{zpl-Regular-lf-t1}{10.9090}{33.9009}{Denote}
\wordat{433.535}{596.303}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{450.930}{596.303}{zpl-Regular-lf-t1}{10.9090}{17.8111}{two}
\wordat{471.146}{596.303}{zpl-Regular-lf-t1}{10.9090}{44.7629}{measures}
\wordat{79.370}{580.981}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{91.621}{580.981}{zpl-Regular-lf-t1}{10.9090}{3.6327}{[}
\wordat{95.254}{580.981}{zpl-Regular-lf-t1}{10.9090}{10.9091}{27}
\wordat{106.163}{580.981}{zpl-Regular-lf-t1}{10.9090}{3.6327}{]}
\wordat{112.523}{580.981}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\glyphat{127.348}{580.981}{NewPXMI}{10.9091}{51} 
\glyphat{133.130}{580.981}{pxsys}{10.9091}{66} 
\glyphat{142.097}{580.981}{pxsys}{10.9091}{185} 
\glyphat{146.199}{580.981}{NewPXMI}{10.9091}{73} 
\glyphat{151.588}{580.981}{pxsys}{10.9091}{186} 
\glyphat{158.396}{580.981}{pxmiaX}{10.9091}{61} 
\glyphat{169.054}{580.981}{NewPXMI}{10.9091}{51} 
\glyphat{175.163}{580.981}{NewPXMI}{10.9091}{73} 
\glyphat{180.552}{580.981}{pxsys}{10.9091}{157} 
\glyphat{186.159}{580.981}{NewPXMI}{10.9091}{73} 
\wordat{194.276}{580.981}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{215.799}{580.981}{NewPXMI}{10.9091}{51} 
\glyphat{221.581}{580.981}{pxsys}{10.9091}{82} 
\glyphat{230.145}{580.981}{pxsys}{10.9091}{185} 
\glyphat{234.246}{580.981}{NewPXMI}{10.9091}{73} 
\glyphat{239.636}{580.981}{pxsys}{10.9091}{186} 
\glyphat{246.432}{580.981}{pxmiaX}{10.9091}{61} 
\glyphat{257.090}{580.981}{NewPXMI}{10.9091}{51} 
\glyphat{263.199}{580.981}{NewPXMI}{10.9091}{73} 
}
\layer{
\glyphat{268.588}{580.981}{pxsys}{10.9091}{157} 
\glyphat{274.196}{580.981}{NewPXMI}{10.9091}{73} 
\wordat{279.585}{584.941}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{284.068}{580.981}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{290.733}{580.981}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{309.519}{580.981}{zpl-Regular-lf-t1}{10.9090}{5.4546}{a}
\wordat{317.701}{580.981}{zpl-Regular-lf-t1}{10.9090}{39.6000}{nonzero}
\wordat{360.028}{580.981}{zpl-Regular-lf-t1}{10.9090}{19.0909}{row}
\glyphat{382.173}{580.981}{NewPXMI}{10.9091}{71} 
\glyphat{391.206}{580.981}{pxsys}{10.9091}{50} 
\glyphat{401.046}{580.981}{NewPXMI}{10.9091}{32} 
\wordat{408.819}{584.941}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{416.030}{580.981}{zpl-Regular-lf-t1}{10.9090}{16.6909}{put}
\glyphat{143.335}{559.374}{NewPXMI}{10.9091}{17} 
\glyphat{149.276}{557.738}{NewPXMI}{7.9701}{33} 
\glyphat{154.285}{559.374}{pxsys}{10.9091}{185} 
\glyphat{158.387}{559.374}{NewPXMI}{10.9091}{71} 
\glyphat{164.387}{559.374}{pxsys}{10.9091}{186} 
\glyphat{171.194}{559.374}{pxmiaX}{10.9091}{61} 
\wordat{181.525}{559.374}{zpl-Regular-lf-t1}{10.9090}{13.7236}{Av}
\glyphat{195.483}{557.738}{NewPXMI_gnu}{7.9701}{30} 
\wordat{202.446}{559.374}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{219.464}{559.374}{pxsys}{10.9091}{107} 
\glyphat{225.475}{559.374}{NewPXMI_gnu}{10.9091}{30} 
\glyphat{231.835}{559.374}{pxsys}{10.9091}{185} 
\glyphat{235.937}{559.374}{NewPXMI}{10.9091}{71} 
\glyphat{241.937}{559.374}{pxsys}{10.9091}{186} 
\glyphat{245.930}{559.374}{NewPXMI}{10.9091}{33} 
\glyphat{252.104}{559.374}{pxsys}{10.9091}{107} 
\wordat{257.784}{557.738}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{264.691}{559.374}{pxsys}{10.9091}{0} 
\glyphat{274.414}{571.134}{txexs}{11.4873}{213} 
\glyphat{279.860}{546.633}{NewPXMI}{7.9701}{69} 
\glyphat{291.646}{559.374}{NewPXMI}{10.9091}{61} 
\glyphat{298.010}{557.738}{NewPXMI}{7.9701}{69} 
\wordat{304.709}{559.374}{zpl-Regular-lf-t1}{10.9090}{19.1564}{min}
\glyphat{313.100}{551.827}{NewPXMI}{7.9701}{56} 
\glyphat{325.902}{559.374}{NewPXMI_gnu}{10.9091}{25} 
\glyphat{331.469}{557.738}{NewPXMI}{7.9701}{69} 
\glyphat{336.351}{559.374}{pxsys}{10.9091}{185} 
\glyphat{340.453}{559.374}{NewPXMI}{10.9091}{71} 
\glyphat{346.473}{557.738}{NewPXMI}{7.9701}{56} 
\glyphat{349.586}{559.374}{pxsys}{10.9091}{186} 
\glyphat{353.688}{559.374}{NewPXMI}{10.9091}{150} 
\glyphat{380.491}{559.374}{NewPXMI_gnu}{10.9091}{25} 
\glyphat{386.054}{557.738}{NewPXMI}{7.9701}{69} 
\glyphat{393.966}{559.374}{pxmiaX}{10.9091}{61} 
\glyphat{404.297}{559.374}{pxsys}{10.9091}{0} 
\wordat{413.406}{559.374}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{430.424}{559.374}{pxsys}{10.9091}{106} 
\glyphat{436.010}{559.374}{pxsys}{10.9091}{1} 
\glyphat{441.388}{559.374}{pxsys}{10.9091}{106} 
\glyphat{444.626}{557.738}{NewPXMI}{7.9701}{69} 
\glyphat{449.683}{559.374}{NewPXMI}{10.9091}{149} 
\wordat{78.945}{529.202}{zpl-Regular-lf-t1}{10.9090}{11.8506}{At}
\wordat{94.523}{529.202}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\glyphat{120.667}{529.202}{NewPXMI}{10.9091}{69} 
\wordat{130.394}{529.202}{zpl-Regular-lf-t1}{10.9090}{20.5966}{take}
\wordat{154.718}{529.202}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{164.010}{529.202}{zpl-Regular-lf-t1}{10.9090}{19.4839}{row}
\wordat{187.221}{529.202}{zpl-Regular-lf-t1}{10.9090}{24.3910}{basis}
\glyphat{215.663}{529.202}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{222.561}{527.565}{NewPXMI}{7.9701}{69} 
\glyphat{227.770}{529.202}{NewPXMI}{10.9091}{150} 
\glyphat{232.646}{529.202}{NewPXMI_gnu}{10.9091}{14} 
\glyphat{238.646}{527.565}{NewPXMI}{7.9701}{69} 
\wordat{247.255}{529.202}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{260.763}{529.202}{txmiaSTbb}{11.4873}{90} 
\wordat{267.778}{533.162}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{275.988}{529.202}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{298.554}{529.202}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{307.845}{529.202}{zpl-Regular-lf-t1}{10.9090}{33.7045}{weight}
\glyphat{345.384}{529.202}{NewPXMI}{10.9091}{70} 
\glyphat{353.667}{527.565}{NewPXMI}{7.9701}{69} 
\glyphat{362.968}{529.202}{pxsys}{10.9091}{21} 
\wordat{375.339}{529.202}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{384.522}{529.202}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{411.038}{529.202}{zpl-Regular-lf-t1}{10.9090}{25.4036}{finite}
\wordat{440.169}{529.202}{zpl-Regular-lf-t1}{10.9090}{41.6828}{support.}
\wordat{488.785}{529.202}{zpl-Regular-lf-t1}{10.9090}{27.1172}{Write}
\glyphat{79.152}{515.111}{NewPXMI}{10.9091}{44} 
\glyphat{94.076}{515.111}{pxmiaX}{10.9091}{61} 
\glyphat{104.961}{523.156}{txexs}{11.4873}{205} 
\glyphat{114.324}{512.579}{NewPXMI}{7.9701}{69} 
\glyphat{121.242}{515.111}{NewPXMI}{10.9091}{61} 
\glyphat{127.605}{513.474}{NewPXMI}{7.9701}{69} 
\glyphat{132.596}{515.111}{NewPXMI}{10.9091}{70} 
\glyphat{140.879}{513.474}{NewPXMI}{7.9701}{69} 
\wordat{145.761}{515.111}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{153.672}{515.111}{zpl-Regular-lf-t1}{10.9090}{33.9939}{Assign}
\wordat{190.793}{515.111}{zpl-Regular-lf-t1}{10.9090}{24.8250}{mass}
\glyphat{218.961}{515.111}{NewPXMI}{10.9091}{61} 
\glyphat{225.324}{513.474}{NewPXMI}{7.9701}{69} 
\glyphat{230.315}{515.111}{NewPXMI}{10.9091}{70} 
\glyphat{238.598}{513.474}{NewPXMI}{7.9701}{69} 
\wordat{246.605}{515.111}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\glyphat{259.323}{515.111}{pxsys}{10.9091}{187} 
\glyphat{263.468}{515.111}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{270.367}{513.474}{NewPXMI}{7.9701}{69} 
\glyphat{275.248}{515.111}{pxsys}{10.9091}{188} 
}
\layer{
\wordat{282.191}{515.111}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{304.156}{515.111}{zpl-Regular-lf-t1}{10.9090}{47.6693}{distribute}
\wordat{354.952}{515.111}{zpl-Regular-lf-t1}{10.9090}{21.8540}{total}
\wordat{379.933}{515.111}{zpl-Regular-lf-t1}{10.9090}{24.8249}{mass}
\glyphat{408.104}{515.111}{NewPXMI}{10.9091}{39} 
\glyphat{416.106}{513.394}{NewPXMI}{7.9701}{58} 
\wordat{423.707}{515.111}{zpl-Regular-lf-t1}{10.9090}{36.2193}{equally}
\wordat{463.053}{515.111}{zpl-Regular-lf-t1}{10.9090}{34.1273}{among}
\wordat{500.307}{515.111}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{79.370}{501.020}{zpl-Regular-lf-t1}{10.9090}{31.3233}{Galois}
\wordat{113.753}{501.020}{zpl-Regular-lf-t1}{10.9090}{52.0757}{conjugates}
\wordat{168.889}{501.020}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{181.838}{501.020}{NewPXMI}{10.9091}{37} 
\wordat{189.049}{501.020}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{196.771}{501.020}{zpl-Regular-lf-t1}{10.9090}{40.5033}{Stability}
\wordat{240.335}{501.020}{zpl-Regular-lf-t1}{10.9090}{31.9130}{means}
\wordat{275.308}{501.020}{zpl-Regular-lf-t1}{10.9090}{19.4616}{that}
\wordat{297.829}{501.020}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{316.490}{501.020}{zpl-Regular-lf-t1}{10.9090}{63.2474}{accumulated}
\wordat{382.797}{501.020}{zpl-Regular-lf-t1}{10.9090}{24.8249}{mass}
\wordat{410.682}{501.020}{zpl-Regular-lf-t1}{10.9090}{12.5516}{on}
\wordat{426.305}{501.020}{zpl-Regular-lf-t1}{10.9090}{17.8370}{any}
\wordat{447.202}{501.020}{zpl-Regular-lf-t1}{10.9090}{18.2821}{line}
\wordat{468.555}{501.020}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{479.571}{501.020}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{491.822}{501.020}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{79.370}{486.928}{pxsys}{10.9091}{185} 
\glyphat{82.926}{486.928}{NewPXMI}{10.9091}{44} 
\glyphat{96.694}{486.928}{pxsys}{10.9091}{184} 
\glyphat{106.632}{486.928}{NewPXMI}{10.9091}{39} 
\glyphat{114.639}{485.212}{NewPXMI}{7.9701}{58} 
\glyphat{119.114}{486.928}{pxsys}{10.9091}{186} 
\glyphat{122.889}{486.928}{pxsys}{10.9091}{157} 
\wordat{128.169}{486.928}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{133.623}{486.928}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{140.289}{486.928}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{159.074}{486.928}{zpl-Regular-lf-t1}{10.9090}{27.9055}{stable}
\wordat{189.707}{486.928}{zpl-Regular-lf-t1}{10.9090}{21.1309}{data}
\wordat{213.565}{486.928}{zpl-Regular-lf-t1}{10.9090}{6.6655}{E}
\wordat{222.958}{486.928}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\glyphat{161.615}{477.082}{txexs}{11.4873}{213} 
\glyphat{167.062}{452.580}{NewPXMI}{7.9701}{69} 
\glyphat{178.848}{465.322}{NewPXMI}{10.9091}{61} 
\glyphat{185.211}{463.685}{NewPXMI}{7.9701}{69} 
\glyphat{191.012}{474.082}{txexs}{11.4873}{0} 
\glyphat{194.828}{465.322}{NewPXMI}{10.9091}{25} 
\wordat{203.860}{469.827}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{203.395}{462.627}{NewPXMI}{7.9701}{69} 
\glyphat{210.768}{465.322}{pxsys}{10.9091}{0} 
\wordat{221.686}{469.620}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{221.686}{461.558}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{227.084}{465.322}{NewPXMI}{10.9091}{24} 
\wordat{235.015}{469.827}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{234.818}{461.044}{NewPXMI}{7.9701}{63} 
\glyphat{239.202}{461.044}{pxsys}{7.9701}{185} 
\glyphat{242.039}{461.044}{NewPXMI}{7.9701}{69} 
\glyphat{246.422}{461.044}{pxsys}{7.9701}{186} 
\glyphat{252.102}{465.322}{pxsys}{10.9091}{0} 
\glyphat{261.931}{465.322}{NewPXMI}{10.9091}{70} 
\glyphat{270.217}{463.685}{NewPXMI}{7.9701}{69} 
\glyphat{275.753}{465.322}{NewPXMI}{10.9091}{17} 
\glyphat{281.695}{463.685}{NewPXMI}{7.9701}{33} 
\glyphat{286.704}{465.322}{pxsys}{10.9091}{185} 
\glyphat{290.806}{465.322}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{297.704}{463.685}{NewPXMI}{7.9701}{69} 
\glyphat{302.585}{465.322}{pxsys}{10.9091}{186} 
\glyphat{306.590}{474.082}{txexs}{11.4873}{1} 
\glyphat{313.906}{465.322}{pxsys}{10.9091}{20} 
\glyphat{325.110}{465.322}{NewPXMI}{10.9091}{39} 
\glyphat{333.110}{463.605}{NewPXMI}{7.9701}{58} 
\glyphat{338.239}{465.322}{NewPXMI}{10.9091}{17} 
\glyphat{344.181}{463.685}{NewPXMI}{7.9701}{33} 
\glyphat{349.190}{465.322}{pxsys}{10.9091}{185} 
\glyphat{353.074}{465.322}{NewPXMI}{10.9091}{37} 
\glyphat{360.285}{465.322}{pxsys}{10.9091}{186} 
\glyphat{366.481}{465.322}{pxsys}{10.9091}{184} 
\wordat{377.401}{469.620}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{377.401}{461.558}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{382.582}{465.322}{pxsys}{10.9091}{185} 
\glyphat{386.575}{465.322}{NewPXMI}{10.9091}{24} 
\glyphat{394.148}{463.685}{NewPXMI}{7.9701}{37} 
\glyphat{402.339}{465.322}{pxsys}{10.9091}{184} 
\glyphat{412.277}{465.322}{NewPXMI}{10.9091}{25} 
\glyphat{420.847}{463.685}{NewPXMI}{7.9701}{37} 
\glyphat{426.613}{465.322}{pxsys}{10.9091}{186} 
\glyphat{430.715}{465.322}{NewPXMI}{10.9091}{150} 
\wordat{494.882}{465.322}{zpl-Regular-lf-t1}{10.9090}{22.1127}{(B.3)}
\wordat{78.912}{436.308}{zpl-Regular-lf-t1}{10.9090}{30.8114}{where}
\glyphat{113.761}{436.308}{NewPXMI}{10.9091}{63} 
\glyphat{119.761}{436.308}{pxsys}{10.9091}{185} 
\glyphat{123.645}{436.308}{NewPXMI}{10.9091}{69} 
\glyphat{129.645}{436.308}{pxsys}{10.9091}{186} 
\wordat{137.130}{436.308}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{148.791}{436.308}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{168.108}{436.308}{zpl-Regular-lf-t1}{10.9090}{29.4762}{prime}
\wordat{201.290}{436.308}{zpl-Regular-lf-t1}{10.9090}{29.8100}{below}
\glyphat{234.915}{436.308}{NewPXMI}{10.9091}{69} 
\wordat{240.915}{436.308}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{250.585}{436.308}{zpl-Regular-lf-t1}{10.9090}{15.7451}{We}
\wordat{270.046}{436.308}{zpl-Regular-lf-t1}{10.9090}{34.8061}{specify}
}
\layer{
\wordat{308.558}{436.308}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{327.864}{436.308}{zpl-Regular-lf-t1}{10.9090}{28.0073}{terms}
\wordat{359.587}{436.308}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{373.074}{436.308}{zpl-Regular-lf-t1}{10.9090}{18.2265}{this}
\wordat{395.005}{436.308}{zpl-Regular-lf-t1}{10.9090}{57.7839}{comparison}
\wordat{456.495}{436.308}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{469.803}{436.308}{zpl-Regular-lf-t1}{10.9090}{26.7945}{make}
\wordat{500.314}{436.308}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{79.370}{422.217}{zpl-Regular-lf-t1}{10.9090}{68.1055}{normalization}
\wordat{150.203}{422.217}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{162.519}{422.217}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{180.541}{422.217}{zpl-Regular-lf-t1}{10.9090}{22.6037}{local}
\wordat{205.872}{422.217}{zpl-Regular-lf-t1}{10.9090}{52.5600}{calculation}
\wordat{261.159}{422.217}{zpl-Regular-lf-t1}{10.9090}{38.0619}{explicit.}
\wordat{79.065}{406.002}{zpl-Italic-lf-t1}{10.9090}{23.6900}{Local}
\wordat{107.072}{406.002}{zpl-Italic-lf-t1}{10.9090}{21.7650}{data.}
\wordat{134.290}{406.002}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\glyphat{155.104}{406.002}{NewPXMI}{10.9091}{69} 
\glyphat{166.340}{406.002}{pxsys}{10.9091}{106} 
\glyphat{175.068}{406.002}{NewPXMI}{10.9091}{63} 
\wordat{185.387}{406.002}{zpl-Regular-lf-t1}{10.9090}{14.1762}{we}
\wordat{203.881}{406.002}{zpl-Regular-lf-t1}{10.9090}{31.1675}{follow}
\wordat{239.365}{406.002}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{243.075}{406.002}{zpl-Regular-lf-t1}{10.9090}{10.9091}{27}
\wordat{253.984}{406.002}{zpl-Regular-lf-t1}{10.9090}{3.7054}{]}
\wordat{262.007}{406.002}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{285.163}{406.002}{zpl-Regular-lf-t1}{10.9090}{16.7577}{use}
\wordat{306.238}{406.002}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{326.144}{406.002}{zpl-Regular-lf-t1}{10.9090}{21.3533}{Witt}
\wordat{351.815}{406.002}{zpl-Regular-lf-t1}{10.9090}{20.2961}{ring}
\glyphat{376.644}{406.002}{NewPXMI}{10.9091}{22} 
\glyphat{389.866}{406.002}{pxmiaX}{10.9091}{61} 
\glyphat{402.182}{406.002}{NewPXMI}{10.9091}{44} 
\glyphat{413.528}{406.002}{pxsys}{10.9091}{185} 
\glyphat{417.302}{406.002}{pxsys}{10.9091}{79} 
\glyphat{425.541}{402.358}{txmiaSTbb}{8.3925}{67} 
\glyphat{431.318}{405.435}{NewPXMI_gnu}{6.0772}{57} 
\glyphat{431.318}{400.540}{NewPXMI}{6.0772}{63} 
\glyphat{435.657}{406.002}{pxsys}{10.9091}{186} 
\wordat{439.432}{406.002}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{446.932}{406.002}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{466.839}{406.002}{zpl-Regular-lf-t1}{10.9090}{49.0713}{Frobenius}
\wordat{79.370}{389.559}{zpl-Regular-lf-t1}{10.9090}{70.3997}{automorphism}
\glyphat{152.683}{389.559}{NewPXMI_gnu}{10.9091}{33} 
\wordat{163.035}{389.559}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{183.722}{389.559}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{201.298}{389.559}{zpl-Regular-lf-t1}{10.9090}{46.4948}{surjection}
\glyphat{250.491}{389.559}{NewPXMI_gnu}{10.9091}{20} 
\wordat{260.549}{389.559}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{266.527}{389.559}{NewPXMI}{10.9091}{22} 
\glyphat{277.535}{389.559}{pxsys}{10.9091}{33} 
\glyphat{292.316}{389.559}{pxsys}{10.9091}{79} 
\glyphat{300.554}{387.830}{txmiaSTbb}{8.3925}{67} 
\glyphat{306.331}{386.635}{NewPXMI}{6.0772}{63} 
\wordat{310.670}{389.559}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{317.234}{389.559}{zpl-Regular-lf-t1}{10.9090}{14.2189}{Set}
\glyphat{334.146}{389.559}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{343.375}{389.559}{pxmiaX}{10.9091}{61} 
\glyphat{354.033}{389.559}{NewPXMI}{10.9091}{63} 
\glyphat{362.139}{389.559}{pxsys}{10.9091}{0} 
\glyphat{371.542}{389.559}{pxsys}{10.9091}{104} 
\glyphat{376.473}{389.559}{NewPXMI}{10.9091}{63} 
\glyphat{382.473}{389.559}{pxsys}{10.9091}{105} 
\wordat{387.077}{389.559}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{392.358}{389.559}{zpl-Regular-lf-t1}{10.9090}{29.6031}{where}
\wordat{424.549}{389.559}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{442.124}{389.559}{zpl-Regular-lf-t1}{10.9090}{39.0432}{brackets}
\wordat{483.755}{389.559}{zpl-Regular-lf-t1}{10.9090}{32.1476}{denote}
\wordat{79.370}{375.468}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{97.392}{375.468}{zpl-Regular-lf-t1}{10.9090}{57.3382}{Teichm\char252{}ller}
\wordat{157.457}{375.468}{zpl-Regular-lf-t1}{10.9090}{13.6473}{lift}
\wordat{173.832}{375.468}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{186.148}{375.468}{zpl-Regular-lf-t1}{10.9090}{5.4545}{a}
\wordat{194.330}{375.468}{zpl-Regular-lf-t1}{10.9090}{53.3891}{compatible}
\wordat{250.447}{375.468}{zpl-Regular-lf-t1}{10.9090}{33.5673}{system}
\wordat{286.741}{375.468}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{299.385}{375.468}{NewPXMI}{10.9091}{63} 
\wordat{305.385}{375.468}{zpl-Regular-lf-t1}{10.9090}{34.0691}{-power}
\wordat{342.181}{375.468}{zpl-Regular-lf-t1}{10.9090}{26.9673}{roots.}
\wordat{373.086}{375.468}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\glyphat{392.199}{375.468}{NewPXMI}{10.9091}{66} 
\glyphat{400.130}{375.468}{pxsys}{10.9091}{50} 
\glyphat{409.752}{375.468}{txmiaSTbb}{11.4873}{90} 
\wordat{419.487}{375.468}{zpl-Regular-lf-t1}{10.9090}{13.4073}{set}
\glyphat{145.767}{355.603}{NewPXMI_gnu}{10.9091}{20} 
\glyphat{152.541}{353.967}{NewPXMI}{7.9701}{66} 
\glyphat{159.648}{355.603}{pxmiaX}{10.9091}{61} 
\glyphat{170.088}{355.603}{NewPXMI_gnu}{10.9091}{20} 
\glyphat{177.441}{355.603}{NewPXMI_gnu}{10.9091}{33} 
\glyphat{185.445}{360.109}{NewPXMI}{7.9701}{66} 
\glyphat{189.849}{355.603}{NewPXMI}{10.9091}{150} 
\glyphat{205.634}{355.603}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{211.848}{353.967}{NewPXMI}{7.9701}{66} 
\glyphat{218.955}{355.603}{pxmiaX}{10.9091}{61} 
\glyphat{229.613}{355.603}{NewPXMI_gnu}{10.9091}{33} 
\glyphat{237.378}{360.109}{pxsys}{7.9701}{0} 
\glyphat{242.949}{360.109}{NewPXMI}{7.9701}{66} 
\glyphat{247.134}{355.603}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{253.658}{355.603}{NewPXMI}{10.9091}{150} 
\wordat{269.334}{355.603}{zpl-Regular-lf-t1}{10.9090}{15.4909}{ker}
}
\layer{
\glyphat{286.745}{355.603}{NewPXMI_gnu}{10.9091}{20} 
\glyphat{293.522}{353.967}{NewPXMI}{7.9701}{66} 
\glyphat{300.629}{355.603}{pxmiaX}{10.9091}{61} 
\glyphat{311.069}{355.603}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{317.284}{353.967}{NewPXMI}{7.9701}{66} 
\glyphat{321.579}{355.603}{NewPXMI}{10.9091}{22} 
\glyphat{329.892}{355.603}{NewPXMI}{10.9091}{150} 
\glyphat{356.695}{355.603}{NewPXMI}{10.9091}{29} 
\glyphat{365.418}{353.886}{NewPXMI}{7.9701}{66} 
\glyphat{369.236}{353.886}{NewPXMI}{7.9701}{150} 
\glyphat{371.786}{353.886}{NewPXMI}{7.9701}{58} 
\glyphat{379.292}{355.603}{pxmiaX}{10.9091}{61} 
\glyphat{389.841}{355.603}{NewPXMI}{10.9091}{22} 
\glyphat{397.827}{355.603}{pxsys}{10.9091}{187} 
\wordat{401.645}{355.603}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{407.099}{355.603}{pxsys}{10.9091}{157} 
\glyphat{412.707}{355.603}{NewPXMI}{10.9091}{63} 
\glyphat{418.707}{355.603}{pxsys}{10.9091}{188} 
\glyphat{422.525}{355.603}{pxsys}{10.9091}{157} 
\glyphat{427.805}{355.603}{pxsys}{10.9091}{185} 
\glyphat{431.688}{355.603}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{438.280}{360.109}{NewPXMI}{7.9701}{58} 
\glyphat{437.903}{352.909}{NewPXMI}{7.9701}{66} 
\glyphat{442.755}{355.603}{pxsys}{10.9091}{186} 
\glyphat{446.704}{355.603}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{335.738}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{100.430}{335.738}{zpl-Regular-lf-t1}{10.9090}{20.2962}{ring}
\glyphat{123.709}{335.738}{NewPXMI}{10.9091}{22} 
\wordat{134.462}{335.738}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{145.189}{335.738}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{153.512}{335.738}{zpl-Regular-lf-t1}{10.9090}{40.7592}{domain.}
\wordat{198.333}{335.738}{zpl-Regular-lf-t1}{10.9090}{27.1172}{Write}
\glyphat{228.003}{335.738}{NewPXMI}{10.9091}{41} 
\glyphat{233.439}{334.021}{NewPXMI}{7.9701}{49} 
\wordat{240.793}{335.738}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{257.573}{335.738}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{265.907}{335.738}{zpl-Regular-lf-t1}{10.9090}{35.9189}{bracket}
\wordat{304.597}{335.738}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{317.148}{335.738}{zpl-Regular-lf-t1}{10.9090}{46.4453}{valuation}
\glyphat{366.474}{335.738}{NewPXMI}{10.9091}{49} 
\glyphat{375.158}{335.738}{pxsys}{10.9091}{50} 
\glyphat{384.834}{335.738}{pxsys}{10.9091}{185} 
\wordat{388.609}{335.738}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{405.943}{335.738}{NewPXMI}{10.9091}{63} 
\glyphat{411.943}{335.738}{pxsys}{10.9091}{186} 
\glyphat{415.718}{335.738}{txmiaSTbb}{11.4873}{81} 
\wordat{424.014}{335.738}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{429.578}{335.738}{zpl-Regular-lf-t1}{10.9090}{27.3286}{using}
\wordat{459.666}{335.738}{zpl-Regular-lf-t1}{10.9090}{39.6798}{inverses}
\wordat{502.116}{335.738}{zpl-Regular-lf-t1}{10.9090}{14.0093}{for}
\wordat{79.370}{321.647}{zpl-Regular-lf-t1}{10.9090}{39.7916}{negative}
\wordat{121.278}{321.647}{zpl-Regular-lf-t1}{10.9090}{51.8189}{valuations.}
\wordat{176.828}{321.647}{zpl-Regular-lf-t1}{10.9090}{37.1509}{Choices}
\wordat{216.096}{321.647}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{227.610}{321.647}{zpl-Regular-lf-t1}{10.9090}{26.0110}{equal}
\wordat{255.738}{321.647}{zpl-Regular-lf-t1}{10.9090}{44.6132}{valuation}
\wordat{302.468}{321.647}{zpl-Regular-lf-t1}{10.9090}{25.4871}{differ}
\wordat{330.072}{321.647}{zpl-Regular-lf-t1}{10.9090}{11.5248}{by}
\wordat{343.714}{321.647}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{351.176}{321.647}{zpl-Regular-lf-t1}{10.9090}{19.2650}{unit}
\wordat{372.558}{321.647}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\glyphat{384.283}{321.647}{NewPXMI}{10.9091}{22} 
\wordat{392.269}{321.647}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{397.176}{321.647}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{417.612}{321.647}{NewPXMI_gnu}{10.9091}{25} 
\glyphat{423.372}{321.647}{pxsys}{10.9091}{185} 
\glyphat{427.256}{321.647}{NewPXMI_gnu}{10.9091}{20} 
\glyphat{434.029}{320.011}{NewPXMI}{7.9701}{66} 
\glyphat{437.888}{321.647}{NewPXMI}{10.9091}{41} 
\glyphat{443.324}{319.930}{NewPXMI}{7.9701}{49} 
\glyphat{447.911}{321.647}{pxsys}{10.9091}{186} 
\glyphat{454.718}{321.647}{pxmiaX}{10.9091}{61} 
\glyphat{465.366}{321.647}{NewPXMI}{10.9091}{63} 
\glyphat{471.610}{325.607}{NewPXMI}{7.9701}{66} 
\glyphat{475.796}{321.647}{NewPXMI}{10.9091}{49} 
\wordat{481.392}{321.647}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{486.299}{321.647}{zpl-Regular-lf-t1}{10.9090}{29.6031}{where}
\glyphat{79.588}{307.556}{NewPXMI_gnu}{10.9091}{25} 
\glyphat{88.392}{307.556}{pxmiaX}{10.9091}{61} 
\glyphat{98.723}{307.556}{pxsys}{10.9091}{0} 
\wordat{107.843}{307.556}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{124.861}{307.556}{pxsys}{10.9091}{106} 
\glyphat{130.446}{307.556}{pxsys}{10.9091}{1} 
\glyphat{135.824}{307.556}{pxsys}{10.9091}{106} 
\glyphat{139.227}{305.919}{NewPXMI}{7.9701}{63} 
\wordat{144.108}{307.556}{zpl-Regular-lf-t1}{10.9090}{2.6782}{.}
\wordat{150.750}{307.556}{zpl-Regular-lf-t1}{10.9090}{41.2226}{Nonzero}
\wordat{194.704}{307.556}{zpl-Regular-lf-t1}{10.9090}{39.1229}{brackets}
\wordat{236.559}{307.556}{zpl-Regular-lf-t1}{10.9090}{14.7193}{are}
\wordat{254.010}{307.556}{zpl-Regular-lf-t1}{10.9090}{44.7364}{invertible}
\wordat{301.478}{307.556}{zpl-Regular-lf-t1}{10.9090}{9.3522}{in}
\glyphat{313.787}{307.556}{NewPXMI}{10.9091}{29} 
\glyphat{322.514}{305.839}{NewPXMI}{7.9701}{66} 
\glyphat{326.332}{305.839}{NewPXMI}{7.9701}{150} 
\glyphat{328.882}{305.839}{NewPXMI}{7.9701}{58} 
\wordat{336.092}{307.556}{zpl-Regular-lf-t1}{10.9090}{23.7823}{since}
\wordat{362.606}{307.556}{zpl-Regular-lf-t1}{10.9090}{22.3682}{their}
\wordat{387.717}{307.556}{zpl-Regular-lf-t1}{10.9090}{50.3606}{reductions}
\wordat{440.809}{307.556}{zpl-Regular-lf-t1}{10.9090}{9.3522}{in}
\glyphat{453.114}{307.556}{NewPXMI}{10.9091}{29} 
}
\layer{
\glyphat{461.841}{305.919}{NewPXMI}{7.9701}{66} 
\glyphat{465.659}{305.919}{NewPXMI}{7.9701}{150} 
\wordat{467.811}{305.919}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{475.334}{307.556}{pxmiaX}{10.9091}{61} 
\glyphat{485.676}{307.556}{txmiaSTbb}{11.4873}{67} 
\glyphat{493.570}{305.919}{NewPXMI}{7.9701}{63} 
\wordat{501.186}{307.556}{zpl-Regular-lf-t1}{10.9090}{14.7193}{are}
\wordat{79.370}{293.465}{zpl-Regular-lf-t1}{10.9090}{42.3273}{nonzero.}
\wordat{92.387}{279.374}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{112.018}{279.374}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{121.225}{279.374}{pxsys}{10.9091}{20} 
\glyphat{133.040}{279.374}{NewPXMI}{10.9091}{68} 
\glyphat{143.633}{279.374}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{155.251}{279.374}{NewPXMI}{10.9091}{63} 
\wordat{164.496}{279.374}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{183.334}{279.374}{zpl-Regular-lf-t1}{10.9090}{22.2212}{slots}
\wordat{208.805}{279.374}{zpl-Regular-lf-t1}{10.9090}{15.2889}{are}
\wordat{227.332}{279.374}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{246.181}{279.374}{zpl-Regular-lf-t1}{10.9090}{39.0790}{integers}
\glyphat{288.838}{279.374}{NewPXMI}{10.9091}{66} 
\wordat{296.983}{279.374}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{323.343}{279.374}{NewPXMI}{10.9091}{63} 
\glyphat{329.582}{283.334}{NewPXMI}{7.9701}{66} 
\glyphat{333.767}{279.374}{NewPXMI}{10.9091}{68} 
\glyphat{344.131}{279.374}{pxsys}{10.9091}{50} 
\glyphat{354.691}{279.374}{NewPXMI}{10.9091}{30} 
\wordat{358.988}{279.374}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{367.267}{279.374}{zpl-Regular-lf-t1}{10.9090}{15.1331}{All}
\wordat{385.649}{279.374}{zpl-Regular-lf-t1}{10.9090}{22.2101}{slots}
\wordat{411.108}{279.374}{zpl-Regular-lf-t1}{10.9090}{16.7577}{use}
\wordat{431.115}{279.374}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{449.954}{279.374}{zpl-Regular-lf-t1}{10.9090}{25.4369}{same}
\wordat{478.640}{279.374}{zpl-Regular-lf-t1}{10.9090}{37.2653}{column}
\glyphat{79.152}{265.283}{NewPXMI}{10.9091}{46} 
\glyphat{89.985}{265.283}{pxsys}{10.9091}{50} 
\wordat{99.607}{265.283}{zpl-Regular-lf-t1}{10.9090}{20.2909}{Frac}
\glyphat{119.897}{265.283}{pxsys}{10.9091}{185} 
\glyphat{123.890}{265.283}{NewPXMI}{10.9091}{22} 
\glyphat{131.876}{265.283}{pxsys}{10.9091}{186} 
\wordat{135.645}{269.243}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{140.128}{265.283}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{145.583}{265.283}{zpl-Regular-lf-t1}{10.9090}{33.4146}{subject}
\wordat{181.724}{265.283}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\glyphat{211.952}{245.417}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{218.850}{243.781}{NewPXMI}{7.9701}{69} 
\glyphat{223.514}{245.417}{NewPXMI}{10.9091}{46} 
\glyphat{234.347}{245.417}{pxsys}{10.9091}{50} 
\glyphat{243.750}{245.417}{NewPXMI}{10.9091}{41} 
\glyphat{249.181}{243.418}{NewPXMI}{7.9701}{68} 
\glyphat{254.091}{243.418}{NewPXMI}{7.9701}{70} 
\glyphat{260.145}{242.222}{NewPXMI}{6.0772}{69} 
\glyphat{263.986}{243.418}{pxsys}{7.9701}{157} 
\wordat{267.844}{243.418}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{272.545}{245.417}{NewPXMI}{10.9091}{22} 
\glyphat{280.858}{245.417}{NewPXMI}{10.9091}{150} 
\glyphat{307.552}{245.417}{NewPXMI_gnu}{10.9091}{14} 
\glyphat{313.551}{243.781}{NewPXMI}{7.9701}{69} 
\glyphat{318.215}{245.417}{NewPXMI}{10.9091}{46} 
\glyphat{329.048}{245.417}{pxsys}{10.9091}{50} 
\glyphat{338.451}{245.417}{NewPXMI}{10.9091}{41} 
\glyphat{343.803}{243.418}{pxsys}{7.9701}{0} 
\glyphat{349.215}{243.418}{NewPXMI}{7.9701}{68} 
\glyphat{354.124}{243.418}{NewPXMI}{7.9701}{70} 
\glyphat{360.178}{242.222}{NewPXMI}{6.0772}{69} 
\glyphat{364.019}{243.418}{pxsys}{7.9701}{157} 
\wordat{367.877}{243.418}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{372.578}{245.417}{NewPXMI}{10.9091}{22} 
\glyphat{380.738}{245.417}{NewPXMI}{10.9091}{149} 
\wordat{78.945}{225.552}{zpl-Regular-lf-t1}{10.9090}{11.8506}{At}
\wordat{93.811}{225.552}{zpl-Regular-lf-t1}{10.9090}{17.4921}{slot}
\glyphat{114.647}{225.552}{NewPXMI}{10.9091}{66} 
\wordat{122.561}{225.552}{zpl-Regular-lf-t1}{10.9090}{20.5966}{take}
\wordat{146.173}{225.552}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{154.752}{225.552}{zpl-Regular-lf-t1}{10.9090}{69.9016}{representative}
\wordat{227.669}{225.552}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{240.576}{225.552}{NewPXMI}{10.9091}{37} 
\wordat{250.803}{225.552}{zpl-Regular-lf-t1}{10.9090}{45.4327}{primitive}
\wordat{299.251}{225.552}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\glyphat{311.565}{225.552}{NewPXMI}{10.9091}{69} 
\wordat{320.581}{225.552}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{342.435}{225.552}{zpl-Regular-lf-t1}{10.9090}{25.8709}{write}
\glyphat{371.212}{225.552}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{378.313}{223.916}{NewPXMI}{7.9701}{66} 
\wordat{385.406}{225.552}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{402.431}{225.552}{zpl-Regular-lf-t1}{10.9090}{11.5835}{its}
\wordat{417.030}{225.552}{zpl-Regular-lf-t1}{10.9090}{34.6948}{unique}
\wordat{454.740}{225.552}{zpl-Regular-lf-t1}{10.9090}{44.2309}{algebraic}
\wordat{501.986}{225.552}{zpl-Regular-lf-t1}{10.9090}{13.9203}{lift}
\wordat{79.370}{211.461}{zpl-Regular-lf-t1}{10.9090}{21.2288}{over}
\glyphat{103.315}{211.461}{txmiaSTbb}{11.4873}{81} 
\glyphat{111.845}{209.825}{NewPXMI}{7.9701}{63} 
\wordat{119.445}{211.461}{zpl-Regular-lf-t1}{10.9090}{9.5259}{to}
\glyphat{131.908}{211.461}{NewPXMI}{10.9091}{29} 
\glyphat{140.634}{209.744}{NewPXMI}{7.9701}{66} 
\glyphat{144.452}{209.744}{NewPXMI}{7.9701}{150} 
\glyphat{147.002}{209.744}{NewPXMI}{7.9701}{58} 
\wordat{154.196}{211.461}{zpl-Regular-lf-t1}{10.9090}{22.6323}{with}
\wordat{179.547}{211.461}{zpl-Regular-lf-t1}{10.9090}{15.4934}{the}
\wordat{197.748}{211.461}{zpl-Regular-lf-t1}{10.9090}{51.6299}{prescribed}
\wordat{252.096}{211.461}{zpl-Regular-lf-t1}{10.9090}{54.0832}{evaluation.}
}
\layer{
\wordat{310.113}{211.461}{zpl-Regular-lf-t1}{10.9090}{24.7320}{Read}
\wordat{337.564}{211.461}{zpl-Regular-lf-t1}{10.9090}{15.4934}{the}
\wordat{355.776}{211.461}{zpl-Regular-lf-t1}{10.9090}{28.4119}{layers}
\glyphat{387.668}{211.461}{NewPXMI}{10.9091}{57} 
\glyphat{394.279}{211.461}{pxmiaX}{10.9091}{61} 
\wordat{404.610}{211.461}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{410.392}{211.461}{NewPXMI}{10.9091}{150} 
\glyphat{415.323}{211.461}{NewPXMI}{10.9091}{149} 
\glyphat{420.232}{211.461}{NewPXMI}{10.9091}{149} 
\glyphat{425.141}{211.461}{NewPXMI}{10.9091}{149} 
\glyphat{430.192}{211.461}{NewPXMI}{10.9091}{150} 
\glyphat{435.504}{211.461}{NewPXMI}{10.9091}{58} 
\glyphat{443.348}{211.461}{pxsys}{10.9091}{0} 
\wordat{453.057}{211.461}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{461.225}{211.461}{zpl-Regular-lf-t1}{10.9090}{9.7138}{of}
\wordat{473.657}{211.461}{zpl-Regular-lf-t1}{10.9090}{22.1571}{each}
\wordat{498.533}{211.461}{zpl-Regular-lf-t1}{10.9090}{17.3720}{slot}
\wordat{79.370}{197.370}{zpl-Regular-lf-t1}{10.9090}{9.5808}{in}
\wordat{91.662}{197.370}{zpl-Regular-lf-t1}{10.9090}{28.4351}{order,}
\wordat{122.818}{197.370}{zpl-Regular-lf-t1}{10.9090}{57.8578}{interleaving}
\wordat{183.387}{197.370}{zpl-Regular-lf-t1}{10.9090}{21.9052}{slots}
\wordat{208.003}{197.370}{zpl-Regular-lf-t1}{10.9090}{50.6366}{arbitrarily.}
\wordat{262.568}{197.370}{zpl-Regular-lf-t1}{10.9090}{15.0132}{On}
\wordat{280.292}{197.370}{zpl-Regular-lf-t1}{10.9090}{15.3863}{the}
\wordat{298.389}{197.370}{zpl-Regular-lf-t1}{10.9090}{30.5861}{kernel}
\wordat{331.686}{197.370}{zpl-Regular-lf-t1}{10.9090}{9.6466}{of}
\wordat{344.043}{197.370}{zpl-Regular-lf-t1}{10.9090}{11.8745}{all}
\wordat{358.628}{197.370}{zpl-Regular-lf-t1}{10.9090}{48.7051}{preceding}
\wordat{410.044}{197.370}{zpl-Regular-lf-t1}{10.9090}{44.8640}{readings,}
\wordat{457.619}{197.370}{zpl-Regular-lf-t1}{10.9090}{23.5514}{layer}
\glyphat{484.648}{197.370}{NewPXMI}{10.9091}{57} 
\wordat{490.936}{197.370}{zpl-Regular-lf-t1}{10.9090}{24.9671}{gives}
\glyphat{79.479}{181.417}{NewPXMI_gnu}{10.9091}{20} 
\glyphat{86.253}{179.781}{NewPXMI}{7.9701}{66} 
\glyphat{90.330}{181.417}{pxsys}{10.9091}{185} 
\glyphat{93.995}{181.417}{NewPXMI_gnu}{10.9091}{23} 
\glyphat{101.096}{179.781}{NewPXMI}{7.9701}{66} 
\glyphat{104.954}{181.417}{NewPXMI}{10.9091}{46} 
\glyphat{112.754}{181.417}{pxsys}{10.9091}{157} 
\glyphat{118.143}{181.417}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{124.898}{187.702}{NewPXMI}{7.9701}{57} 
\glyphat{124.361}{179.095}{NewPXMI}{7.9701}{66} 
\glyphat{128.437}{181.417}{pxsys}{10.9091}{186} 
\wordat{132.212}{181.417}{zpl-Regular-lf-t1}{10.9090}{2.7027}{.}
\wordat{138.850}{181.417}{zpl-Regular-lf-t1}{10.9090}{18.0975}{The}
\wordat{159.672}{181.417}{zpl-Regular-lf-t1}{10.9090}{24.5840}{pivot}
\glyphat{187.200}{181.417}{NewPXMI}{10.9091}{60} 
\glyphat{196.036}{179.781}{NewPXMI}{7.9701}{66} 
\glyphat{199.854}{179.781}{NewPXMI}{7.9701}{150} 
\glyphat{202.564}{179.781}{NewPXMI}{7.9701}{57} 
\glyphat{205.675}{181.417}{pxsys}{10.9091}{185} 
\glyphat{209.559}{181.417}{NewPXMI}{10.9091}{68} 
\glyphat{216.170}{181.417}{pxsys}{10.9091}{186} 
\wordat{222.671}{181.417}{zpl-Regular-lf-t1}{10.9090}{7.7298}{is}
\wordat{233.125}{181.417}{zpl-Regular-lf-t1}{10.9090}{15.1569}{the}
\wordat{251.017}{181.417}{zpl-Regular-lf-t1}{10.9090}{47.7410}{minimum}
\wordat{301.483}{181.417}{zpl-Regular-lf-t1}{10.9090}{45.1247}{valuation}
\wordat{349.332}{181.417}{zpl-Regular-lf-t1}{10.9090}{9.5028}{of}
\wordat{361.559}{181.417}{zpl-Regular-lf-t1}{10.9090}{5.4055}{a}
\wordat{369.689}{181.417}{zpl-Regular-lf-t1}{10.9090}{39.2437}{nonzero}
\wordat{411.657}{181.417}{zpl-Regular-lf-t1}{10.9090}{35.1895}{output.}
\wordat{450.792}{181.417}{zpl-Regular-lf-t1}{10.9090}{26.9300}{Shifts}
\wordat{480.447}{181.417}{zpl-Regular-lf-t1}{10.9090}{35.4598}{outside}
\wordat{79.370}{167.326}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{97.392}{167.326}{zpl-Regular-lf-t1}{10.9090}{26.2691}{value}
\wordat{126.388}{167.326}{zpl-Regular-lf-t1}{10.9090}{29.6291}{group}
\wordat{158.745}{167.326}{zpl-Regular-lf-t1}{10.9090}{14.9891}{are}
\wordat{176.461}{167.326}{zpl-Regular-lf-t1}{10.9090}{39.8837}{handled}
\wordat{219.072}{167.326}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\wordat{233.570}{167.326}{zpl-Regular-lf-t1}{10.9090}{53.9673}{continuous}
\wordat{290.265}{167.326}{zpl-Regular-lf-t1}{10.9090}{46.0909}{extension}
\wordat{339.083}{167.326}{zpl-Regular-lf-t1}{10.9090}{10.0800}{as}
\wordat{351.890}{167.326}{zpl-Regular-lf-t1}{10.9090}{9.5237}{in}
\wordat{364.141}{167.326}{zpl-Regular-lf-t1}{10.9090}{3.6327}{[}
\wordat{367.774}{167.326}{zpl-Regular-lf-t1}{10.9090}{10.9091}{27}
\wordat{378.683}{167.326}{zpl-Regular-lf-t1}{10.9090}{6.3600}{].}
\wordat{388.981}{167.326}{zpl-Regular-lf-t1}{10.9090}{24.6109}{Then}
\glyphat{221.681}{136.506}{NewPXMI}{10.9091}{25} 
\wordat{230.714}{141.011}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{230.248}{133.812}{NewPXMI}{7.9701}{69} 
\glyphat{238.228}{136.506}{pxmiaX}{10.9091}{61} 
\glyphat{248.556}{152.139}{txexs}{11.4873}{185} 
\glyphat{262.344}{149.062}{NewPXMI}{7.9701}{63} 
\wordat{255.101}{126.388}{zpl-Regular-lf-t1}{7.9700}{3.9851}{1}
\glyphat{269.044}{148.266}{txexs}{11.4873}{213} 
\glyphat{274.972}{123.764}{NewPXMI}{7.9701}{66} 
\glyphat{286.386}{136.506}{NewPXMI}{10.9091}{63} 
\glyphat{292.386}{141.011}{pxsys}{7.9701}{0} 
\glyphat{297.957}{141.011}{NewPXMI}{7.9701}{66} 
\glyphat{305.002}{150.568}{NewPXMI}{7.9701}{58} 
\glyphat{308.979}{150.568}{pxsys}{7.9701}{0} 
\wordat{314.311}{150.568}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{303.852}{148.266}{txexs}{11.4873}{213} 
\glyphat{305.763}{123.155}{NewPXMI}{7.9701}{57} 
\glyphat{308.377}{123.155}{pxmiaX}{7.9701}{61} 
\wordat{313.709}{123.155}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{321.084}{136.506}{NewPXMI}{10.9091}{60} 
\glyphat{329.920}{134.870}{NewPXMI}{7.9701}{66} 
\glyphat{333.738}{134.870}{NewPXMI}{7.9701}{150} 
\glyphat{336.448}{134.870}{NewPXMI}{7.9701}{57} 
}
\layer{
\glyphat{339.560}{136.506}{pxsys}{10.9091}{185} 
\glyphat{343.444}{136.506}{NewPXMI}{10.9091}{68} 
\glyphat{350.055}{136.506}{pxsys}{10.9091}{186} 
\glyphat{357.170}{143.891}{NewPXMI}{10.9091}{51} 
\glyphat{362.734}{143.891}{NewPXMI}{10.9091}{68} 
\glyphat{357.601}{128.578}{NewPXMI}{10.9091}{68} 
\wordat{364.212}{131.730}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{370.867}{136.506}{NewPXMI}{10.9091}{150} 
\glyphat{222.582}{103.032}{NewPXMI}{10.9091}{24} 
\wordat{230.513}{107.538}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{230.316}{100.338}{NewPXMI}{7.9701}{63} 
\glyphat{238.228}{103.032}{pxmiaX}{10.9091}{61} 
\glyphat{249.104}{103.032}{NewPXMI}{10.9091}{58} 
\wordat{254.545}{107.538}{zpl-Regular-lf-t1}{7.9700}{3.9851}{2}
\glyphat{259.028}{103.032}{pxsys}{10.9091}{185} 
\wordat{262.803}{103.032}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{280.148}{103.032}{NewPXMI}{10.9091}{63} 
\glyphat{286.148}{103.032}{pxsys}{10.9091}{186} 
\glyphat{291.737}{114.792}{txexs}{11.4873}{213} 
\glyphat{292.433}{89.510}{NewPXMI}{7.9701}{49} 
\glyphat{296.522}{89.510}{pxsys}{7.9701}{21} 
\wordat{302.332}{89.510}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{308.752}{103.032}{pxsys}{10.9091}{82} 
\glyphat{317.316}{103.032}{pxsys}{10.9091}{185} 
\glyphat{321.308}{103.032}{NewPXMI}{10.9091}{30} 
\glyphat{328.028}{103.032}{pxsys}{10.9091}{92} 
\glyphat{338.283}{103.032}{NewPXMI}{10.9091}{63} 
\glyphat{344.367}{107.538}{NewPXMI}{7.9701}{49} 
\glyphat{349.172}{103.032}{NewPXMI}{10.9091}{30} 
\glyphat{353.470}{103.032}{pxsys}{10.9091}{186} 
\glyphat{357.419}{103.032}{NewPXMI}{10.9091}{149} 
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(386.237,640.413){\rule{9.382bp}{0.638bp}}
\put(419.517,640.413){\rule{9.382bp}{0.638bp}}
\put(221.686,467.956){\rule{3.985bp}{0.644bp}}
\put(377.401,467.956){\rule{3.985bp}{0.644bp}}
\put(356.842,139.140){\rule{12.502bp}{0.644bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(149.833,748.197){\hyperlink{sheet42}{\linkarea{\rule{16.840bp}{12.335bp}}}}
\put(270.696,734.106){\hyperlink{sheet8}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(332.606,704.526){\hyperlink{sheet42}{\linkarea{\rule{16.840bp}{12.334bp}}}}
\put(179.727,660.759){\hyperlink{sheet7}{\linkarea{\rule{7.556bp}{14.144bp}}}}
\put(371.253,592.940){\hyperlink{sheet42}{\linkarea{\rule{16.840bp}{12.334bp}}}}
\put(94.257,579.930){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.422bp}}}}
\put(242.079,404.951){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.421bp}}}}
\put(366.777,166.276){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.421bp}}}}
}}
\finishsheet
\startsheet{44}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{44}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.370}{751.561}{zpl-Regular-lf-t1}{10.9090}{25.3200}{Since}
\glyphat{107.417}{751.561}{pxsys}{10.9091}{82} 
\glyphat{115.981}{751.561}{pxsys}{10.9091}{185} 
\glyphat{119.974}{751.561}{NewPXMI}{10.9091}{30} 
\glyphat{126.694}{751.561}{pxsys}{10.9091}{92} 
\glyphat{136.948}{751.561}{NewPXMI}{10.9091}{63} 
\glyphat{143.033}{755.521}{NewPXMI}{7.9701}{49} 
\glyphat{147.838}{751.561}{NewPXMI}{10.9091}{30} 
\glyphat{152.136}{751.561}{pxsys}{10.9091}{186} 
\glyphat{158.943}{751.561}{pxmiaX}{10.9091}{61} 
\glyphat{169.274}{751.561}{pxsys}{10.9091}{185} 
\glyphat{172.831}{751.561}{NewPXMI}{10.9091}{41} 
\glyphat{180.194}{751.561}{pxsys}{10.9091}{157} 
\glyphat{185.802}{751.561}{NewPXMI}{10.9091}{63} 
\glyphat{191.876}{755.521}{NewPXMI}{7.9701}{49} 
\glyphat{198.887}{751.561}{pxsys}{10.9091}{0} 
\wordat{208.607}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{214.062}{751.561}{pxsys}{10.9091}{186} 
\glyphat{217.838}{749.924}{pxsys}{7.9701}{184} 
\wordat{223.668}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{229.123}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{247.144}{751.561}{zpl-Regular-lf-t1}{10.9090}{21.4255}{total}
\wordat{271.297}{751.561}{zpl-Regular-lf-t1}{10.9090}{34.5600}{contact}
\wordat{308.584}{751.561}{zpl-Regular-lf-t1}{10.9090}{22.8327}{term}
\wordat{334.144}{751.561}{zpl-Regular-lf-t1}{10.9090}{37.8873}{satisfies}
\glyphat{187.346}{740.954}{txexs}{11.4873}{213} 
\glyphat{192.872}{716.452}{NewPXMI}{7.9701}{63} 
\glyphat{204.579}{729.194}{NewPXMI}{10.9091}{24} 
\wordat{212.510}{733.699}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{212.312}{726.499}{NewPXMI}{7.9701}{63} 
\glyphat{220.224}{729.194}{pxmiaX}{10.9091}{61} 
\glyphat{231.100}{729.194}{NewPXMI}{10.9091}{58} 
\wordat{236.542}{733.699}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{243.522}{740.954}{txexs}{11.4873}{213} 
\glyphat{243.003}{715.958}{NewPXMI}{7.9701}{60} 
\glyphat{249.602}{715.958}{pxsys}{7.9701}{21} 
\wordat{255.412}{715.958}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{261.215}{729.194}{pxmiaX}{10.9091}{3} 
\glyphat{269.440}{729.194}{pxsys}{10.9091}{185} 
\glyphat{273.433}{729.194}{NewPXMI}{10.9091}{60} 
\glyphat{282.466}{729.194}{pxsys}{10.9091}{186} 
\glyphat{286.240}{729.194}{pxsys}{10.9091}{185} 
\glyphat{289.797}{729.194}{NewPXMI}{10.9091}{41} 
\glyphat{297.160}{729.194}{pxsys}{10.9091}{157} 
\glyphat{302.659}{729.194}{NewPXMI}{10.9091}{60} 
\glyphat{314.113}{729.194}{pxsys}{10.9091}{0} 
\wordat{323.833}{729.194}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{329.288}{729.194}{pxsys}{10.9091}{186} 
\glyphat{333.067}{727.557}{pxsys}{7.9701}{184} 
\glyphat{341.927}{729.194}{pxsys}{10.9091}{28} 
\glyphat{353.028}{727.477}{NewPXMI}{7.9701}{58} 
\glyphat{360.315}{729.194}{NewPXMI}{10.9091}{41} 
\wordat{369.500}{729.194}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{384.697}{729.194}{pxsys}{10.9091}{185} 
\wordat{388.471}{729.194}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{393.708}{729.194}{NewPXMI}{10.9091}{41} 
\glyphat{401.071}{729.194}{pxsys}{10.9091}{186} 
\glyphat{405.021}{729.194}{NewPXMI}{10.9091}{149} 
\wordat{494.879}{729.194}{zpl-Regular-lf-t1}{10.9090}{22.1128}{(B.4)}
\wordat{79.370}{697.244}{zpl-Regular-lf-t1}{10.9090}{23.3597}{Here}
\glyphat{105.072}{697.244}{pxmiaX}{10.9091}{3} 
\glyphat{113.297}{697.244}{pxsys}{10.9091}{185} 
\glyphat{117.290}{697.244}{NewPXMI}{10.9091}{60} 
\glyphat{126.323}{697.244}{pxsys}{10.9091}{186} 
\wordat{132.439}{697.244}{zpl-Regular-lf-t1}{10.9090}{36.6912}{denotes}
\wordat{171.472}{697.244}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{188.802}{697.244}{zpl-Regular-lf-t1}{10.9090}{17.6614}{von}
\wordat{208.804}{697.244}{zpl-Regular-lf-t1}{10.9090}{46.5910}{Mangoldt}
\wordat{257.737}{697.244}{zpl-Regular-lf-t1}{10.9090}{42.3040}{function.}
\wordat{303.857}{697.244}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{324.095}{697.244}{zpl-Regular-lf-t1}{10.9090}{16.3143}{last}
\wordat{342.751}{697.244}{zpl-Regular-lf-t1}{10.9090}{39.4709}{estimate}
\wordat{384.563}{697.244}{zpl-Regular-lf-t1}{10.9090}{34.3072}{follows}
\wordat{421.211}{697.244}{zpl-Regular-lf-t1}{10.9090}{23.0603}{from}
\wordat{446.613}{697.244}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{463.954}{697.244}{zpl-Regular-lf-t1}{10.9090}{52.2572}{Chebyshev}
\wordat{79.370}{683.153}{zpl-Regular-lf-t1}{10.9090}{31.5818}{bound}
\wordat{113.679}{683.153}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\wordat{128.177}{683.153}{zpl-Regular-lf-t1}{10.9090}{31.6800}{partial}
\wordat{162.585}{683.153}{zpl-Regular-lf-t1}{10.9090}{57.6873}{summation.}
\wordat{78.977}{666.807}{zpl-Italic-lf-t1}{10.9090}{58.4873}{Archimedean}
\wordat{140.178}{666.807}{zpl-Italic-lf-t1}{10.9090}{27.6610}{terms.}
\wordat{173.298}{666.807}{zpl-Regular-lf-t1}{10.9090}{24.1427}{With}
\glyphat{200.157}{666.807}{pxmiaX}{10.9091}{0} 
\wordat{206.223}{665.171}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{213.736}{666.807}{pxmiaX}{10.9091}{61} 
\glyphat{224.394}{666.807}{NewPXMI_gnu}{10.9091}{15} 
\glyphat{233.471}{666.807}{pxsys}{10.9091}{184} 
\wordat{243.169}{666.807}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{258.365}{666.807}{pxsys}{10.9091}{185} 
\wordat{262.140}{666.807}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{267.594}{666.807}{NewPXMI_gnu}{10.9091}{27} 
\glyphat{274.838}{666.807}{pxsys}{10.9091}{186} 
}
\layer{
\wordat{278.617}{666.807}{zpl-Regular-lf-t1}{10.9090}{2.7573}{,}
\wordat{284.098}{666.807}{zpl-Regular-lf-t1}{10.9090}{30.5396}{where}
\glyphat{317.679}{666.807}{NewPXMI_gnu}{10.9091}{15} 
\wordat{327.074}{666.807}{zpl-Regular-lf-t1}{10.9090}{7.8858}{is}
\wordat{337.673}{666.807}{zpl-Regular-lf-t1}{10.9090}{33.7159}{Euler\char39{}s}
\wordat{374.102}{666.807}{zpl-Regular-lf-t1}{10.9090}{43.7304}{constant,}
\wordat{420.557}{666.807}{zpl-Regular-lf-t1}{10.9090}{15.4628}{the}
\wordat{438.733}{666.807}{zpl-Regular-lf-t1}{10.9090}{43.7856}{formulas}
\wordat{485.242}{666.807}{zpl-Regular-lf-t1}{10.9090}{9.6946}{of}
\wordat{497.650}{666.807}{zpl-Regular-lf-t1}{10.9090}{3.6727}{[}
\wordat{501.324}{666.807}{zpl-Regular-lf-t1}{10.9090}{10.9091}{27}
\wordat{512.233}{666.807}{zpl-Regular-lf-t1}{10.9090}{3.6727}{]}
\wordat{79.370}{652.716}{zpl-Regular-lf-t1}{10.9090}{12.3055}{on}
\wordat{94.403}{652.716}{zpl-Regular-lf-t1}{10.9090}{17.5309}{one}
\wordat{114.661}{652.716}{zpl-Regular-lf-t1}{10.9090}{37.2982}{interval}
\wordat{154.686}{652.716}{zpl-Regular-lf-t1}{10.9090}{20.1927}{give}
\glyphat{185.078}{630.723}{NewPXMI}{10.9091}{24} 
\glyphat{192.652}{629.087}{NewPXMI}{7.9701}{37} 
\glyphat{201.449}{630.723}{pxmiaX}{10.9091}{61} 
\glyphat{213.371}{635.022}{NewPXMI}{7.9701}{58} 
\wordat{217.348}{637.915}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\wordat{214.936}{626.960}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{222.080}{630.723}{pxsys}{10.9091}{102} 
\glyphat{227.120}{630.723}{NewPXMI}{10.9091}{41} 
\wordat{236.305}{630.723}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{253.095}{630.723}{NewPXMI}{10.9091}{41} 
\glyphat{262.891}{630.723}{pxsys}{10.9091}{0} 
\glyphat{272.611}{630.723}{pxsys}{10.9091}{185} 
\glyphat{276.167}{630.723}{NewPXMI}{10.9091}{41} 
\glyphat{285.953}{630.723}{pxsys}{10.9091}{0} 
\wordat{295.673}{630.723}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{301.127}{630.723}{pxsys}{10.9091}{186} 
\wordat{306.724}{630.723}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{321.920}{630.723}{pxsys}{10.9091}{185} 
\glyphat{325.476}{630.723}{NewPXMI}{10.9091}{41} 
\glyphat{335.262}{630.723}{pxsys}{10.9091}{0} 
\wordat{344.982}{630.723}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{350.436}{630.723}{pxsys}{10.9091}{186} 
\glyphat{356.644}{630.723}{pxsys}{10.9091}{0} 
\glyphat{366.364}{630.723}{pxsys}{10.9091}{185} 
\glyphat{369.920}{630.723}{NewPXMI}{10.9091}{41} 
\glyphat{379.706}{630.723}{pxsys}{10.9091}{0} 
\wordat{389.426}{630.723}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{394.880}{630.723}{pxsys}{10.9091}{186} 
\glyphat{398.655}{630.723}{pxmiaX}{10.9091}{0} 
\wordat{404.722}{629.087}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{409.205}{630.723}{pxsys}{10.9091}{103} 
\glyphat{414.790}{630.723}{NewPXMI}{10.9091}{150} 
\glyphat{177.540}{605.729}{pxsys}{10.9091}{106} 
\glyphat{180.922}{605.729}{NewPXMI}{10.9091}{25} 
\glyphat{189.488}{604.093}{NewPXMI}{7.9701}{37} 
\glyphat{195.255}{605.729}{pxsys}{10.9091}{106} 
\glyphat{201.451}{605.729}{pxsys}{10.9091}{20} 
\glyphat{214.026}{610.028}{NewPXMI}{7.9701}{58} 
\wordat{218.003}{612.921}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\wordat{215.591}{601.966}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{224.553}{621.362}{txexs}{11.4873}{186} 
\glyphat{235.851}{595.611}{NewPXMI}{7.9701}{30} 
\wordat{238.991}{597.914}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{246.367}{613.235}{NewPXMI}{10.9091}{51} 
\glyphat{252.149}{613.235}{pxsys}{10.9091}{66} 
\glyphat{261.116}{613.235}{pxsys}{10.9091}{185} 
\glyphat{265.218}{613.235}{NewPXMI}{10.9091}{73} 
\glyphat{270.607}{613.235}{pxsys}{10.9091}{186} 
\glyphat{274.709}{613.235}{NewPXMI}{10.9091}{51} 
\glyphat{280.491}{613.235}{pxsys}{10.9091}{66} 
\glyphat{289.458}{613.235}{pxsys}{10.9091}{185} 
\glyphat{293.560}{613.235}{NewPXMI}{10.9091}{73} 
\glyphat{298.948}{617.195}{pxsys}{7.9701}{48} 
\glyphat{301.957}{613.235}{pxsys}{10.9091}{186} 
\glyphat{262.919}{598.246}{NewPXMI}{10.9091}{73} 
\glyphat{270.730}{598.246}{pxsys}{10.9091}{184} 
\glyphat{280.777}{598.246}{NewPXMI}{10.9091}{73} 
\glyphat{286.171}{601.399}{pxsys}{7.9701}{48} 
\glyphat{307.102}{605.729}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{575.387}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{99.388}{575.387}{zpl-Regular-lf-t1}{10.9090}{18.5487}{first}
\wordat{120.395}{575.387}{zpl-Regular-lf-t1}{10.9090}{22.3761}{term}
\wordat{145.241}{575.387}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\glyphat{155.562}{575.387}{NewPXMI}{10.9091}{36} 
\glyphat{164.775}{573.670}{NewPXMI}{7.9701}{58} 
\glyphat{169.250}{575.387}{pxsys}{10.9091}{185} 
\glyphat{172.806}{575.387}{NewPXMI}{10.9091}{41} 
\glyphat{180.170}{575.387}{pxsys}{10.9091}{186} 
\wordat{183.945}{575.387}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{190.466}{575.387}{zpl-Regular-lf-t1}{10.9090}{9.8250}{In}
\wordat{202.750}{575.387}{zpl-Regular-lf-t1}{10.9090}{14.9994}{the}
\wordat{220.209}{575.387}{zpl-Regular-lf-t1}{10.9090}{35.6649}{second,}
\wordat{258.386}{575.387}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{275.844}{575.387}{zpl-Regular-lf-t1}{10.9090}{46.8903}{reciprocal}
\wordat{325.193}{575.387}{zpl-Regular-lf-t1}{10.9090}{56.4480}{substitution}
\wordat{384.100}{575.387}{zpl-Regular-lf-t1}{10.9090}{24.3112}{gives}
\glyphat{410.875}{585.469}{txexs}{11.4873}{175} 
\glyphat{419.072}{582.393}{NewPXMI}{7.9701}{41} 
\wordat{415.446}{570.818}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{426.768}{585.469}{txexs}{11.4873}{175} 
\glyphat{434.965}{582.393}{NewPXMI}{7.9701}{41} 
\wordat{431.339}{570.818}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{440.843}{575.387}{pxsys}{10.9091}{185} 
\glyphat{444.945}{575.387}{NewPXMI}{10.9091}{51} 
}
\layer{
\glyphat{450.836}{575.387}{NewPXMI}{10.9091}{66} 
\glyphat{457.883}{575.387}{NewPXMI}{10.9091}{51} 
\glyphat{463.447}{575.387}{NewPXMI}{10.9091}{67} 
\glyphat{467.734}{575.387}{pxsys}{10.9091}{186} 
\glyphat{471.508}{575.387}{pxsys}{10.9091}{157} 
\glyphat{476.788}{575.387}{pxsys}{10.9091}{185} 
\glyphat{480.890}{575.387}{NewPXMI}{10.9091}{66} 
\glyphat{487.621}{575.387}{pxsys}{10.9091}{184} 
\glyphat{496.861}{575.387}{NewPXMI}{10.9091}{67} 
\glyphat{501.148}{575.387}{pxsys}{10.9091}{186} 
\glyphat{507.956}{575.387}{pxsys}{10.9091}{20} 
\wordat{79.370}{561.296}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{84.606}{561.296}{NewPXMI}{10.9091}{41} 
\wordat{91.970}{561.296}{zpl-Regular-lf-t1}{10.9090}{2.7518}{,}
\wordat{97.452}{561.296}{zpl-Regular-lf-t1}{10.9090}{11.8879}{by}
\wordat{112.069}{561.296}{zpl-Regular-lf-t1}{10.9090}{40.5949}{splitting}
\wordat{155.394}{561.296}{zpl-Regular-lf-t1}{10.9090}{9.0920}{at}
\glyphat{167.549}{561.296}{NewPXMI}{10.9091}{66} 
\glyphat{175.491}{561.296}{pxmiaX}{10.9091}{61} 
\glyphat{185.931}{561.296}{NewPXMI}{10.9091}{67} 
\wordat{190.218}{561.296}{zpl-Regular-lf-t1}{10.9090}{2.7518}{.}
\wordat{196.921}{561.296}{zpl-Regular-lf-t1}{10.9090}{18.4262}{The}
\wordat{218.088}{561.296}{zpl-Regular-lf-t1}{10.9090}{37.6449}{integral}
\wordat{258.463}{561.296}{zpl-Regular-lf-t1}{10.9090}{69.1368}{representative}
\glyphat{330.336}{561.296}{pxsys}{10.9091}{185} 
\glyphat{334.547}{561.296}{NewPXMI}{10.9091}{48} 
\glyphat{340.263}{561.296}{NewPXMI}{10.9091}{150} 
\glyphat{345.467}{561.296}{NewPXMI}{10.9091}{48} 
\glyphat{351.183}{561.296}{NewPXMI_gnu}{10.9091}{18} 
\glyphat{357.020}{561.296}{pxsys}{10.9091}{186} 
\wordat{363.524}{561.296}{zpl-Regular-lf-t1}{10.9090}{18.6353}{and}
\wordat{384.889}{561.296}{zpl-Regular-lf-t1}{10.9090}{15.4322}{the}
\wordat{403.051}{561.296}{zpl-Regular-lf-t1}{10.9090}{19.8021}{root}
\wordat{425.583}{561.296}{zpl-Regular-lf-t1}{10.9090}{31.8661}{bound}
\wordat{460.179}{561.296}{zpl-Regular-lf-t1}{10.9090}{9.6094}{in}
\wordat{472.518}{561.296}{zpl-Regular-lf-t1}{10.9090}{35.1463}{Section}
\wordat{510.405}{561.296}{zpl-Regular-lf-t1}{10.9090}{5.5037}{3}
\wordat{79.370}{547.205}{zpl-Regular-lf-t1}{10.9090}{20.1927}{give}
\glyphat{102.945}{547.205}{NewPXMI}{10.9091}{17} 
\glyphat{108.886}{545.568}{NewPXMI}{7.9701}{33} 
\glyphat{113.895}{547.205}{pxsys}{10.9091}{185} 
\glyphat{117.779}{547.205}{NewPXMI}{10.9091}{37} 
\glyphat{124.990}{547.205}{pxsys}{10.9091}{186} 
\glyphat{131.797}{547.205}{pxsys}{10.9091}{28} 
\glyphat{142.735}{545.488}{NewPXMI}{7.9701}{51} 
\wordat{150.488}{547.205}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{165.684}{547.205}{pxsys}{10.9091}{185} 
\wordat{169.459}{547.205}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{175.132}{547.205}{NewPXMI}{10.9091}{23} 
\glyphat{182.234}{547.205}{NewPXMI}{10.9091}{29} 
\glyphat{191.397}{547.205}{pxsys}{10.9091}{186} 
\wordat{195.172}{547.205}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{522.889}{zpl-Bold-lf-t1}{10.9090}{18.1855}{B.2.}
\wordat{103.010}{522.889}{zpl-Bold-lf-t1}{10.9090}{58.1783}{Controlling}
\wordat{163.916}{522.889}{zpl-Bold-lf-t1}{10.9090}{15.9709}{the}
\wordat{182.614}{522.889}{zpl-Bold-lf-t1}{10.9090}{20.1491}{lifts}
\wordat{205.490}{522.889}{zpl-Bold-lf-t1}{10.9090}{9.0873}{at}
\wordat{217.305}{522.889}{zpl-Bold-lf-t1}{10.9090}{53.3128}{unselected}
\wordat{273.345}{522.889}{zpl-Bold-lf-t1}{10.9090}{30.8946}{places}
\wordat{78.825}{504.813}{zpl-Regular-lf-t1}{10.9090}{15.4255}{We}
\wordat{96.978}{504.813}{zpl-Regular-lf-t1}{10.9090}{18.6218}{will}
\wordat{118.327}{504.813}{zpl-Regular-lf-t1}{10.9090}{16.4291}{use}
\wordat{137.483}{504.813}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{155.505}{504.813}{zpl-Regular-lf-t1}{10.9090}{48.8509}{saturation}
\wordat{207.083}{504.813}{zpl-Regular-lf-t1}{10.9090}{37.7673}{identity}
\glyphat{221.810}{482.310}{NewPXMI}{10.9091}{22} 
\glyphat{232.217}{482.310}{pxsys}{10.9091}{92} 
\glyphat{242.254}{482.310}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{249.013}{488.595}{NewPXMI}{7.9701}{57} 
\glyphat{248.476}{479.987}{NewPXMI}{7.9701}{66} 
\glyphat{252.771}{482.310}{NewPXMI}{10.9091}{22} 
\glyphat{260.756}{482.310}{pxsys}{10.9091}{187} 
\wordat{264.575}{482.310}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{270.029}{482.310}{pxsys}{10.9091}{157} 
\glyphat{275.636}{482.310}{NewPXMI}{10.9091}{63} 
\glyphat{281.636}{482.310}{pxsys}{10.9091}{188} 
\glyphat{288.487}{482.310}{pxmiaX}{10.9091}{61} 
\glyphat{298.927}{482.310}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{305.676}{488.595}{NewPXMI}{7.9701}{57} 
\glyphat{305.139}{479.987}{NewPXMI}{7.9701}{66} 
\glyphat{309.434}{482.310}{NewPXMI}{10.9091}{22} 
\glyphat{339.238}{482.310}{pxsys}{10.9091}{185} 
\glyphat{343.776}{482.310}{NewPXMI}{10.9091}{57} 
\glyphat{350.387}{482.310}{pxsys}{10.9091}{21} 
\wordat{361.372}{482.310}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{366.827}{482.310}{pxsys}{10.9091}{186} 
\glyphat{370.776}{482.310}{NewPXMI}{10.9091}{149} 
\wordat{494.889}{482.310}{zpl-Regular-lf-t1}{10.9090}{22.1128}{(B.5)}
\wordat{79.370}{461.668}{zpl-Regular-lf-t1}{10.9090}{37.2653}{Indeed,}
\wordat{119.684}{461.668}{zpl-Regular-lf-t1}{10.9090}{6.9434}{if}
\glyphat{129.723}{461.668}{NewPXMI}{10.9091}{49} 
\glyphat{138.712}{461.668}{pxsys}{10.9091}{50} 
\glyphat{148.901}{461.668}{NewPXMI}{10.9091}{22} 
\wordat{159.876}{461.668}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{182.027}{461.668}{NewPXMI}{10.9091}{63} 
\glyphat{188.187}{465.628}{NewPXMI}{7.9701}{61} 
\glyphat{193.624}{461.668}{NewPXMI}{10.9091}{49} 
\glyphat{202.613}{461.668}{pxsys}{10.9091}{50} 
\glyphat{212.693}{461.668}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{218.914}{460.031}{NewPXMI}{7.9701}{66} 
}
\layer{
\glyphat{223.209}{461.668}{NewPXMI}{10.9091}{22} 
\wordat{231.194}{461.668}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{237.025}{461.668}{zpl-Regular-lf-t1}{10.9090}{22.0765}{then}
\glyphat{262.412}{461.668}{NewPXMI}{10.9091}{63} 
\glyphat{268.571}{465.628}{NewPXMI}{7.9701}{61} 
\glyphat{274.009}{461.668}{NewPXMI_gnu}{10.9091}{20} 
\glyphat{280.782}{460.031}{NewPXMI}{7.9701}{66} 
\glyphat{284.859}{461.668}{pxsys}{10.9091}{185} 
\glyphat{288.743}{461.668}{NewPXMI}{10.9091}{49} 
\glyphat{294.339}{461.668}{pxsys}{10.9091}{186} 
\glyphat{301.506}{461.668}{pxmiaX}{10.9091}{61} 
\wordat{312.186}{461.668}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{317.644}{461.668}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{325.144}{461.668}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{346.753}{461.668}{zpl-Regular-lf-t1}{10.9090}{46.4453}{valuation}
\wordat{396.191}{461.668}{zpl-Regular-lf-t1}{10.9090}{20.2961}{ring}
\wordat{419.470}{461.668}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{439.209}{461.668}{zpl-Regular-lf-t1}{10.9090}{12.5516}{no}
\glyphat{455.078}{461.668}{NewPXMI}{10.9091}{63} 
\wordat{461.078}{461.668}{zpl-Regular-lf-t1}{10.9090}{40.9818}{-torsion,}
\wordat{505.109}{461.668}{zpl-Regular-lf-t1}{10.9090}{10.7934}{so}
\glyphat{79.479}{447.577}{NewPXMI}{10.9091}{49} 
\glyphat{88.108}{447.577}{pxsys}{10.9091}{50} 
\glyphat{97.839}{447.577}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{104.051}{445.940}{NewPXMI}{7.9701}{66} 
\glyphat{108.346}{447.577}{NewPXMI}{10.9091}{22} 
\wordat{116.331}{447.577}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{122.997}{447.577}{zpl-Regular-lf-t1}{10.9090}{50.5964}{Successive}
\wordat{176.321}{447.577}{zpl-Regular-lf-t1}{10.9090}{57.5564}{cancellation}
\wordat{236.604}{447.577}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{249.030}{447.577}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{255.247}{445.940}{NewPXMI}{7.9701}{66} 
\wordat{262.051}{447.577}{zpl-Regular-lf-t1}{10.9090}{32.1273}{proves}
\wordat{296.906}{447.577}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{300.538}{447.577}{zpl-Regular-lf-t1}{10.9090}{14.8473}{B.5}
\wordat{315.386}{447.577}{zpl-Regular-lf-t1}{10.9090}{6.3600}{).}
\wordat{92.387}{433.486}{zpl-Regular-lf-t1}{10.9090}{18.7050}{Use}
\wordat{114.274}{433.486}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{133.057}{433.486}{zpl-Regular-lf-t1}{10.9090}{23.0557}{local}
\wordat{159.295}{433.486}{zpl-Regular-lf-t1}{10.9090}{19.4727}{row}
\glyphat{181.955}{433.486}{pxsys}{10.9091}{185} 
\wordat{185.730}{433.486}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{191.511}{433.486}{NewPXMI}{10.9091}{150} 
\glyphat{196.606}{433.486}{NewPXMI_gnu}{10.9091}{18} 
\glyphat{202.442}{433.486}{pxsys}{10.9091}{186} 
\wordat{209.397}{433.486}{zpl-Regular-lf-t1}{10.9090}{27.5623}{when}
\glyphat{240.469}{433.486}{NewPXMI_gnu}{10.9091}{18} 
\wordat{249.489}{433.486}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{260.627}{433.486}{zpl-Regular-lf-t1}{10.9090}{38.0553}{integral}
\wordat{301.865}{433.486}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\glyphat{314.350}{433.486}{NewPXMI}{10.9091}{69} 
\wordat{320.350}{433.486}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{326.426}{433.486}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{348.450}{433.486}{pxsys}{10.9091}{185} 
\glyphat{352.552}{433.486}{NewPXMI_gnu}{10.9091}{18} 
\glyphat{358.388}{437.446}{pxsys}{7.9701}{0} 
\wordat{363.720}{437.446}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{368.531}{433.486}{NewPXMI}{10.9091}{150} 
\wordat{373.298}{433.486}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{378.753}{433.486}{pxsys}{10.9091}{186} 
\wordat{385.707}{433.486}{zpl-Regular-lf-t1}{10.9090}{51.4748}{otherwise.}
\wordat{442.478}{433.486}{zpl-Regular-lf-t1}{10.9090}{27.1172}{Write}
\glyphat{473.111}{433.486}{NewPXMI_gnu}{10.9091}{13} 
\wordat{483.113}{433.486}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{500.305}{433.486}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{79.370}{419.395}{zpl-Regular-lf-t1}{10.9090}{52.3539}{coordinate}
\wordat{134.973}{419.395}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{147.814}{419.395}{zpl-Regular-lf-t1}{10.9090}{11.4834}{be}
\wordat{162.535}{419.395}{zpl-Regular-lf-t1}{10.9090}{28.8308}{lifted.}
\wordat{196.852}{419.395}{zpl-Regular-lf-t1}{10.9090}{22.9222}{Take}
\glyphat{223.234}{419.395}{NewPXMI}{10.9091}{28} 
\wordat{231.329}{417.758}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{235.812}{419.395}{pxsys}{10.9091}{185} 
\glyphat{239.805}{419.395}{NewPXMI}{10.9091}{47} 
\glyphat{247.517}{419.395}{pxsys}{10.9091}{186} 
\wordat{254.536}{419.395}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{267.377}{419.395}{zpl-Regular-lf-t1}{10.9090}{11.4833}{be}
\glyphat{282.319}{419.395}{NewPXMI}{10.9091}{27} 
\glyphat{288.821}{419.395}{pxsys}{10.9091}{185} 
\glyphat{292.814}{419.395}{NewPXMI}{10.9091}{47} 
\glyphat{300.526}{419.395}{pxsys}{10.9091}{186} 
\wordat{307.544}{419.395}{zpl-Regular-lf-t1}{10.9090}{10.4708}{or}
\glyphat{321.477}{419.395}{NewPXMI}{10.9091}{47} 
\glyphat{329.429}{423.355}{NewPXMI}{7.9701}{51} 
\glyphat{334.369}{419.395}{NewPXMI}{10.9091}{27} 
\glyphat{340.871}{419.395}{pxsys}{10.9091}{185} 
\wordat{344.645}{419.395}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{350.100}{419.395}{pxsys}{10.9091}{157} 
\glyphat{355.598}{419.395}{NewPXMI}{10.9091}{47} 
\glyphat{363.311}{419.395}{pxsys}{10.9091}{186} 
\wordat{367.086}{419.395}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{373.239}{419.395}{zpl-Regular-lf-t1}{10.9090}{58.5963}{respectively}
\wordat{430.690}{419.395}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{436.854}{419.395}{zpl-Regular-lf-t1}{10.9090}{27.3286}{using}
\wordat{467.421}{419.395}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{486.259}{419.395}{zpl-Regular-lf-t1}{10.9090}{29.6431}{actual}
\wordat{79.370}{405.303}{zpl-Regular-lf-t1}{10.9090}{32.7156}{degree}
\wordat{114.821}{405.303}{zpl-Regular-lf-t1}{10.9090}{9.4760}{in}
\wordat{127.032}{405.303}{zpl-Regular-lf-t1}{10.9090}{15.2181}{the}
\wordat{144.986}{405.303}{zpl-Regular-lf-t1}{10.9090}{33.4971}{second}
}
\layer{
\wordat{181.218}{405.303}{zpl-Regular-lf-t1}{10.9090}{22.7620}{case.}
\wordat{207.942}{405.303}{zpl-Regular-lf-t1}{10.9090}{7.2726}{If}
\wordat{217.945}{405.303}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{226.134}{405.303}{zpl-Regular-lf-t1}{10.9090}{7.7610}{is}
\wordat{236.630}{405.303}{zpl-Regular-lf-t1}{10.9090}{5.4273}{a}
\wordat{244.793}{405.303}{zpl-Regular-lf-t1}{10.9090}{19.5165}{root}
\wordat{267.045}{405.303}{zpl-Regular-lf-t1}{10.9090}{15.2181}{the}
\wordat{284.998}{405.303}{zpl-Regular-lf-t1}{10.9090}{32.7156}{degree}
\wordat{320.449}{405.303}{zpl-Regular-lf-t1}{10.9090}{27.9722}{drops}
\wordat{351.157}{405.303}{zpl-Regular-lf-t1}{10.9090}{11.7012}{by}
\wordat{365.593}{405.303}{zpl-Regular-lf-t1}{10.9090}{20.1569}{one.}
\wordat{389.712}{405.303}{zpl-Regular-lf-t1}{10.9090}{18.1705}{The}
\wordat{410.618}{405.303}{zpl-Regular-lf-t1}{10.9090}{47.6080}{reciprocal}
\wordat{460.961}{405.303}{zpl-Regular-lf-t1}{10.9090}{54.9457}{polynomial}
\wordat{79.370}{391.212}{zpl-Regular-lf-t1}{10.9090}{7.8390}{is}
\wordat{89.917}{391.212}{zpl-Regular-lf-t1}{10.9090}{23.2100}{used}
\wordat{115.846}{391.212}{zpl-Regular-lf-t1}{10.9090}{21.3791}{only}
\wordat{139.933}{391.212}{zpl-Regular-lf-t1}{10.9090}{13.8142}{for}
\wordat{156.455}{391.212}{zpl-Regular-lf-t1}{10.9090}{5.4818}{a}
\wordat{164.645}{391.212}{zpl-Regular-lf-t1}{10.9090}{39.7980}{nonzero}
\wordat{207.162}{391.212}{zpl-Regular-lf-t1}{10.9090}{22.4535}{root,}
\wordat{232.335}{391.212}{zpl-Regular-lf-t1}{10.9090}{10.6347}{so}
\wordat{245.678}{391.212}{zpl-Regular-lf-t1}{10.9090}{21.9821}{each}
\wordat{270.368}{391.212}{zpl-Regular-lf-t1}{10.9090}{55.5089}{polynomial}
\wordat{328.585}{391.212}{zpl-Regular-lf-t1}{10.9090}{23.2101}{used}
\wordat{354.503}{391.212}{zpl-Regular-lf-t1}{10.9090}{7.8390}{is}
\wordat{365.061}{391.212}{zpl-Regular-lf-t1}{10.9090}{46.1240}{separable}
\wordat{413.893}{391.212}{zpl-Regular-lf-t1}{10.9090}{18.5614}{and}
\wordat{435.173}{391.212}{zpl-Regular-lf-t1}{10.9090}{62.2186}{nonconstant.}
\wordat{501.328}{391.212}{zpl-Regular-lf-t1}{10.9090}{14.5816}{Set}
\glyphat{79.370}{377.121}{pxmiaX}{10.9091}{1} 
\wordat{86.886}{375.485}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{95.351}{377.121}{pxmiaX}{10.9091}{61} 
\glyphat{106.631}{377.121}{pxsys}{10.9091}{106} 
\wordat{111.616}{377.121}{zpl-Regular-lf-t1}{10.9090}{16.9200}{Res}
\glyphat{128.536}{377.121}{pxsys}{10.9091}{185} 
\glyphat{132.529}{377.121}{NewPXMI}{10.9091}{28} 
\wordat{140.620}{375.485}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{145.431}{377.121}{NewPXMI}{10.9091}{150} 
\glyphat{150.416}{377.121}{NewPXMI}{10.9091}{28} 
\glyphat{158.616}{381.171}{pxsys}{7.9701}{48} 
\wordat{158.507}{373.117}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{162.990}{377.121}{pxsys}{10.9091}{186} 
\glyphat{166.765}{377.121}{pxsys}{10.9091}{106} 
\wordat{173.341}{377.121}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{195.919}{377.121}{NewPXMI}{10.9091}{50} 
\glyphat{204.886}{377.121}{pxmiaX}{10.9091}{61} 
\glyphat{216.275}{377.121}{NewPXMI}{10.9091}{69} 
\glyphat{222.296}{375.485}{NewPXMI}{7.9701}{63} 
\glyphat{227.178}{377.121}{pxsys}{10.9091}{185} 
\glyphat{230.953}{377.121}{pxmiaX}{10.9091}{1} 
\wordat{238.469}{375.485}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{242.952}{377.121}{pxsys}{10.9091}{186} 
\wordat{246.726}{377.121}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{255.505}{377.121}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{277.537}{377.121}{zpl-Regular-lf-t1}{10.9090}{43.6857}{resultant}
\wordat{324.639}{377.121}{zpl-Regular-lf-t1}{10.9090}{38.5226}{identity}
\wordat{366.578}{377.121}{zpl-Regular-lf-t1}{10.9090}{25.3145}{gives}
\glyphat{395.637}{377.121}{NewPXMI}{10.9091}{63} 
\glyphat{401.876}{381.081}{NewPXMI}{7.9701}{50} 
\glyphat{406.017}{377.121}{pxsys}{10.9091}{157} 
\glyphat{411.515}{377.121}{NewPXMI}{10.9091}{28} 
\glyphat{419.718}{381.171}{pxsys}{7.9701}{48} 
\wordat{419.609}{373.117}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{424.092}{377.121}{pxsys}{10.9091}{185} 
\glyphat{428.194}{377.121}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{435.012}{377.121}{pxsys}{10.9091}{186} 
\glyphat{442.768}{377.121}{pxsys}{10.9091}{50} 
\glyphat{453.339}{377.121}{pxsys}{10.9091}{79} 
\glyphat{461.576}{375.392}{txmiaSTbb}{8.3925}{67} 
\glyphat{467.353}{374.197}{NewPXMI}{6.0772}{63} 
\wordat{471.692}{377.121}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{478.057}{377.121}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{500.311}{377.121}{zpl-Regular-lf-t1}{10.9090}{15.5894}{the}
\wordat{79.370}{363.030}{zpl-Regular-lf-t1}{10.9090}{42.9818}{Sylvester}
\wordat{125.079}{363.030}{zpl-Regular-lf-t1}{10.9090}{59.6073}{determinant}
\wordat{187.414}{363.030}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\wordat{214.959}{363.030}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{231.977}{363.030}{pxmiaX}{10.9091}{1} 
\wordat{239.490}{361.394}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{247.003}{363.030}{pxsys}{10.9091}{28} 
\glyphat{257.944}{361.313}{NewPXMI}{7.9701}{51} 
\wordat{265.697}{363.030}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{280.893}{363.030}{pxsys}{10.9091}{185} 
\wordat{284.668}{363.030}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{290.341}{363.030}{NewPXMI}{10.9091}{23} 
\glyphat{297.224}{363.030}{pxsys}{10.9091}{186} 
\wordat{300.999}{363.030}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{348.939}{zpl-Regular-lf-t1}{10.9090}{11.6073}{At}
\glyphat{107.049}{348.939}{NewPXMI}{10.9091}{66} 
\glyphat{114.980}{348.939}{pxmiaX}{10.9091}{61} 
\wordat{125.311}{348.939}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{130.765}{348.939}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{136.220}{348.939}{zpl-Regular-lf-t1}{10.9090}{32.9564}{choose}
\glyphat{172.013}{348.939}{NewPXMI}{10.9091}{68} 
\wordat{178.072}{347.303}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{182.883}{348.939}{NewPXMI}{10.9091}{150} 
\glyphat{187.759}{348.939}{NewPXMI}{10.9091}{49} 
\wordat{193.134}{347.303}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{200.647}{348.939}{pxsys}{10.9091}{50} 
}
\layer{
\glyphat{210.487}{348.939}{NewPXMI}{10.9091}{22} 
\wordat{221.200}{348.939}{zpl-Regular-lf-t1}{10.9090}{29.2364}{lifting}
\glyphat{253.491}{348.939}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{260.636}{348.939}{NewPXMI}{10.9091}{150} 
\glyphat{265.720}{348.939}{NewPXMI}{10.9091}{63} 
\glyphat{271.964}{352.899}{NewPXMI}{7.9701}{50} 
\glyphat{276.104}{348.939}{pxsys}{10.9091}{157} 
\glyphat{281.602}{348.939}{NewPXMI}{10.9091}{28} 
\glyphat{289.806}{352.989}{pxsys}{7.9701}{48} 
\wordat{289.697}{344.935}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{294.180}{348.939}{pxsys}{10.9091}{185} 
\glyphat{298.282}{348.939}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{305.100}{348.939}{pxsys}{10.9091}{186} 
\wordat{311.602}{348.939}{zpl-Regular-lf-t1}{10.9090}{29.1273}{under}
\glyphat{343.565}{348.939}{NewPXMI_gnu}{10.9091}{20} 
\wordat{350.591}{348.939}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{357.256}{348.939}{zpl-Regular-lf-t1}{10.9090}{10.0255}{In}
\glyphat{370.227}{348.939}{NewPXMI}{10.9091}{22} 
\glyphat{378.213}{348.939}{pxsys}{10.9091}{187} 
\wordat{382.031}{348.939}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{387.485}{348.939}{pxsys}{10.9091}{157} 
\glyphat{393.093}{348.939}{NewPXMI}{10.9091}{63} 
\glyphat{399.093}{348.939}{pxsys}{10.9091}{188} 
\wordat{405.638}{348.939}{zpl-Regular-lf-t1}{10.9090}{16.6909}{put}
\glyphat{142.743}{328.297}{NewPXMI}{10.9091}{71} 
\wordat{148.525}{326.661}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{156.038}{328.297}{pxmiaX}{10.9091}{61} 
\glyphat{166.478}{328.297}{NewPXMI}{10.9091}{68} 
\wordat{172.541}{326.661}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{177.352}{328.297}{NewPXMI}{10.9091}{150} 
\glyphat{193.356}{328.297}{NewPXMI}{10.9091}{71} 
\glyphat{199.691}{326.661}{NewPXMI}{7.9701}{57} 
\glyphat{202.305}{326.661}{pxsys}{7.9701}{184} 
\wordat{207.637}{326.661}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{215.151}{328.297}{pxmiaX}{10.9091}{61} 
\glyphat{225.809}{328.297}{NewPXMI}{10.9091}{71} 
\glyphat{232.146}{326.661}{NewPXMI}{7.9701}{57} 
\glyphat{237.683}{328.297}{pxsys}{10.9091}{0} 
\glyphat{247.730}{328.297}{NewPXMI}{10.9091}{63} 
\glyphat{253.733}{332.803}{pxsys}{7.9701}{0} 
\glyphat{259.304}{332.803}{NewPXMI}{7.9701}{50} 
\glyphat{263.553}{328.297}{NewPXMI}{10.9091}{49} 
\wordat{268.931}{326.661}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{273.633}{328.297}{NewPXMI}{10.9091}{28} 
\wordat{281.727}{326.661}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{286.211}{328.297}{pxsys}{10.9091}{185} 
\glyphat{290.313}{328.297}{NewPXMI}{10.9091}{71} 
\glyphat{296.652}{326.661}{NewPXMI}{7.9701}{57} 
\glyphat{299.764}{328.297}{pxsys}{10.9091}{186} 
\glyphat{303.866}{328.297}{NewPXMI}{10.9091}{150} 
\glyphat{330.669}{328.297}{NewPXMI}{10.9091}{60} 
\wordat{339.262}{326.661}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{346.776}{328.297}{pxmiaX}{10.9091}{61} 
\wordat{357.107}{328.297}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{362.889}{328.297}{NewPXMI}{10.9091}{150} 
\glyphat{378.772}{328.297}{NewPXMI}{10.9091}{60} 
\glyphat{387.931}{326.661}{NewPXMI}{7.9701}{57} 
\glyphat{390.545}{326.661}{pxsys}{7.9701}{184} 
\wordat{395.877}{326.661}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{403.391}{328.297}{pxmiaX}{10.9091}{61} 
\glyphat{414.049}{328.297}{NewPXMI}{10.9091}{51} 
\glyphat{420.049}{328.297}{NewPXMI}{10.9091}{60} 
\glyphat{429.201}{326.661}{NewPXMI}{7.9701}{57} 
\glyphat{434.737}{328.297}{pxsys}{10.9091}{184} 
\glyphat{444.784}{328.297}{NewPXMI}{10.9091}{50} 
\glyphat{449.944}{328.297}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{307.655}{zpl-Regular-lf-t1}{10.9090}{54.7637}{Inductively}
\wordat{132.988}{307.655}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{138.552}{307.655}{NewPXMI_gnu}{10.9091}{20} 
\glyphat{145.577}{307.655}{pxsys}{10.9091}{185} 
\glyphat{149.679}{307.655}{NewPXMI}{10.9091}{71} 
\glyphat{156.019}{306.019}{NewPXMI}{7.9701}{57} 
\glyphat{159.131}{307.655}{pxsys}{10.9091}{186} 
\glyphat{165.938}{307.655}{pxmiaX}{10.9091}{61} 
\glyphat{176.596}{307.655}{NewPXMI_gnu}{10.9091}{13} 
\wordat{183.415}{307.655}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\glyphat{189.087}{307.655}{NewPXMI}{10.9091}{28} 
\wordat{197.177}{306.019}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{201.660}{307.655}{pxsys}{10.9091}{185} 
\glyphat{205.762}{307.655}{NewPXMI}{10.9091}{71} 
\glyphat{212.102}{306.019}{NewPXMI}{7.9701}{57} 
\glyphat{215.214}{307.655}{pxsys}{10.9091}{186} 
\glyphat{222.021}{307.655}{pxsys}{10.9091}{50} 
\glyphat{231.752}{307.655}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{238.501}{311.615}{NewPXMI}{7.9701}{57} 
\glyphat{241.832}{307.655}{NewPXMI}{10.9091}{22} 
\glyphat{249.817}{307.655}{pxsys}{10.9091}{187} 
\wordat{253.636}{307.655}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{259.090}{307.655}{pxsys}{10.9091}{157} 
\glyphat{264.698}{307.655}{NewPXMI}{10.9091}{63} 
\glyphat{270.698}{307.655}{pxsys}{10.9091}{188} 
\wordat{277.243}{307.655}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{298.767}{307.655}{NewPXMI}{10.9091}{63} 
\glyphat{304.926}{311.933}{NewPXMI}{7.9701}{60} 
\glyphat{311.632}{310.625}{NewPXMI}{6.0772}{57} 
\glyphat{314.948}{307.655}{NewPXMI}{10.9091}{71} 
\glyphat{321.288}{306.019}{NewPXMI}{7.9701}{57} 
\glyphat{327.431}{307.655}{pxsys}{10.9091}{50} 
\glyphat{337.271}{307.655}{NewPXMI}{10.9091}{22} 
\wordat{345.257}{307.655}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
}
\layer{
\wordat{351.922}{307.655}{zpl-Regular-lf-t1}{10.9090}{16.0582}{For}
\wordat{370.707}{307.655}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{388.729}{307.655}{zpl-Regular-lf-t1}{10.9090}{33.6655}{second}
\wordat{425.122}{307.655}{zpl-Regular-lf-t1}{10.9090}{43.2764}{assertion}
\wordat{471.126}{307.655}{zpl-Regular-lf-t1}{10.9090}{16.4291}{use}
\glyphat{168.510}{287.013}{NewPXMI}{10.9091}{28} 
\wordat{176.605}{285.377}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{181.088}{287.013}{pxsys}{10.9091}{185} 
\glyphat{185.190}{287.013}{NewPXMI}{10.9091}{71} 
\glyphat{191.529}{285.377}{NewPXMI}{7.9701}{57} 
\glyphat{194.143}{285.377}{pxsys}{7.9701}{184} 
\wordat{199.475}{285.377}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{203.959}{287.013}{pxsys}{10.9091}{186} 
\glyphat{210.766}{287.013}{pxsys}{10.9091}{17} 
\glyphat{221.315}{287.013}{NewPXMI}{10.9091}{28} 
\wordat{229.405}{285.377}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{233.888}{287.013}{pxsys}{10.9091}{185} 
\glyphat{237.990}{287.013}{NewPXMI}{10.9091}{71} 
\glyphat{244.329}{285.377}{NewPXMI}{7.9701}{57} 
\glyphat{247.442}{287.013}{pxsys}{10.9091}{186} 
\glyphat{251.217}{287.013}{pxsys}{10.9091}{185} 
\wordat{254.991}{287.013}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{262.867}{287.013}{pxsys}{10.9091}{0} 
\glyphat{272.915}{287.013}{NewPXMI}{10.9091}{63} 
\glyphat{278.919}{291.519}{pxsys}{7.9701}{0} 
\glyphat{284.490}{291.519}{NewPXMI}{7.9701}{50} 
\glyphat{288.740}{287.013}{NewPXMI}{10.9091}{49} 
\wordat{294.118}{285.377}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{298.819}{287.013}{NewPXMI}{10.9091}{28} 
\glyphat{307.023}{291.519}{pxsys}{7.9701}{48} 
\wordat{306.914}{283.465}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{311.397}{287.013}{pxsys}{10.9091}{185} 
\glyphat{315.499}{287.013}{NewPXMI}{10.9091}{71} 
\glyphat{321.838}{285.377}{NewPXMI}{7.9701}{57} 
\glyphat{324.951}{287.013}{pxsys}{10.9091}{186} 
\glyphat{328.726}{287.013}{pxsys}{10.9091}{186} 
\glyphat{343.409}{287.013}{pxsys}{10.9091}{185} 
\wordat{347.184}{287.013}{zpl-Regular-lf-t1}{10.9090}{22.2545}{mod}
\glyphat{373.180}{287.013}{NewPXMI_gnu}{10.9091}{26} 
\wordat{379.379}{291.519}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{383.922}{291.519}{NewPXMI}{7.9701}{57} 
\glyphat{387.253}{287.013}{NewPXMI}{10.9091}{22} 
\glyphat{395.238}{287.013}{pxsys}{10.9091}{187} 
\wordat{399.057}{287.013}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{404.511}{287.013}{pxsys}{10.9091}{157} 
\glyphat{410.118}{287.013}{NewPXMI}{10.9091}{63} 
\glyphat{416.118}{287.013}{pxsys}{10.9091}{188} 
\glyphat{419.937}{287.013}{pxsys}{10.9091}{186} 
\glyphat{424.038}{287.013}{NewPXMI}{10.9091}{150} 
\wordat{78.912}{266.371}{zpl-Regular-lf-t1}{10.9090}{29.6032}{where}
\wordat{111.220}{266.371}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{128.924}{266.371}{zpl-Regular-lf-t1}{10.9090}{54.5023}{parenthesis}
\wordat{186.131}{266.371}{zpl-Regular-lf-t1}{10.9090}{40.8072}{vanishes}
\wordat{229.643}{266.371}{zpl-Regular-lf-t1}{10.9090}{28.5447}{under}
\glyphat{261.001}{266.371}{NewPXMI_gnu}{10.9091}{20} 
\wordat{268.026}{266.371}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{274.633}{266.371}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\wordat{293.064}{266.371}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{310.768}{266.371}{zpl-Regular-lf-t1}{10.9090}{26.2462}{third,}
\wordat{339.719}{266.371}{zpl-Regular-lf-t1}{10.9090}{22.5471}{clear}
\wordat{364.982}{266.371}{zpl-Regular-lf-t1}{10.9090}{65.7919}{denominators}
\wordat{433.489}{266.371}{zpl-Regular-lf-t1}{10.9090}{26.2569}{using}
\wordat{462.449}{266.371}{zpl-Regular-lf-t1}{10.9090}{17.9564}{deg}
\glyphat{482.445}{266.371}{NewPXMI}{10.9091}{28} 
\wordat{490.536}{264.735}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{498.050}{266.371}{pxsys}{10.9091}{20} 
\glyphat{509.363}{266.371}{NewPXMI}{10.9091}{51} 
\wordat{515.142}{266.371}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{79.370}{252.280}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\glyphat{94.259}{252.280}{NewPXMI}{10.9091}{29} 
\wordat{102.746}{250.563}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{106.970}{250.563}{NewPXMI}{7.9701}{150} 
\glyphat{109.521}{250.563}{NewPXMI}{7.9701}{58} 
\wordat{118.440}{252.280}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{138.480}{252.280}{zpl-Regular-lf-t1}{10.9090}{20.0069}{root}
\wordat{162.938}{252.280}{zpl-Regular-lf-t1}{10.9090}{28.6973}{above}
\glyphat{196.408}{252.280}{NewPXMI_gnu}{10.9091}{13} 
\wordat{207.670}{252.280}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{220.066}{252.280}{zpl-Regular-lf-t1}{10.9090}{34.6949}{unique}
\wordat{259.212}{252.280}{zpl-Regular-lf-t1}{10.9090}{24.7025}{since}
\wordat{288.354}{252.280}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{308.394}{252.280}{zpl-Regular-lf-t1}{10.9090}{38.4893}{divided}
\wordat{351.334}{252.280}{zpl-Regular-lf-t1}{10.9090}{48.6039}{difference}
\wordat{404.389}{252.280}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{418.610}{252.280}{zpl-Regular-lf-t1}{10.9090}{17.8481}{any}
\wordat{440.898}{252.280}{zpl-Regular-lf-t1}{10.9090}{18.5492}{two}
\wordat{463.887}{252.280}{zpl-Regular-lf-t1}{10.9090}{22.8443}{such}
\wordat{491.182}{252.280}{zpl-Regular-lf-t1}{10.9090}{24.7249}{roots}
\wordat{79.370}{238.189}{zpl-Regular-lf-t1}{10.9090}{38.2222}{reduces}
\wordat{121.342}{238.189}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\glyphat{134.896}{238.189}{NewPXMI}{10.9091}{28} 
\glyphat{143.099}{242.239}{pxsys}{7.9701}{48} 
\wordat{142.990}{234.185}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{147.473}{238.189}{pxsys}{10.9091}{185} 
\glyphat{151.575}{238.189}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{158.393}{238.189}{pxsys}{10.9091}{186} 
\glyphat{166.608}{238.189}{pxmiaX}{10.9091}{60} 
\wordat{178.357}{238.189}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{187.556}{238.189}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{210.144}{238.189}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
}
\layer{
\wordat{221.839}{238.189}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{231.153}{238.189}{zpl-Regular-lf-t1}{10.9090}{22.8332}{unit.}
\wordat{260.974}{238.189}{zpl-Regular-lf-t1}{10.9090}{24.7248}{Thus}
\glyphat{289.776}{238.189}{NewPXMI}{10.9091}{71} 
\glyphat{295.956}{236.472}{NewPXMI}{7.9701}{58} 
\wordat{304.177}{238.189}{zpl-Regular-lf-t1}{10.9090}{51.0074}{represents}
\wordat{358.934}{238.189}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{378.274}{238.189}{zpl-Regular-lf-t1}{10.9090}{42.4283}{required}
\wordat{424.452}{238.189}{zpl-Regular-lf-t1}{10.9090}{44.2198}{algebraic}
\wordat{472.421}{238.189}{zpl-Regular-lf-t1}{10.9090}{16.7021}{lift,}
\wordat{493.118}{238.189}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\glyphat{79.588}{224.098}{NewPXMI}{10.9091}{60} 
\glyphat{88.583}{222.381}{NewPXMI}{7.9701}{58} 
\glyphat{96.089}{224.098}{pxsys}{10.9091}{20} 
\glyphat{107.074}{224.098}{pxsys}{10.9091}{185} 
\wordat{110.849}{224.098}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{118.725}{224.098}{pxsys}{10.9091}{184} 
\glyphat{128.773}{224.098}{NewPXMI}{10.9091}{51} 
\glyphat{136.976}{224.098}{pxsys}{10.9091}{184} 
\glyphat{146.707}{224.098}{pxsys}{10.9091}{1} 
\glyphat{151.464}{224.098}{pxsys}{10.9091}{1} 
\glyphat{156.231}{224.098}{pxsys}{10.9091}{1} 
\glyphat{161.598}{224.098}{pxsys}{10.9091}{184} 
\glyphat{171.645}{224.098}{NewPXMI}{10.9091}{51} 
\glyphat{177.830}{228.058}{NewPXMI}{7.9701}{58} 
\glyphat{181.807}{228.058}{pxsys}{7.9701}{0} 
\wordat{187.139}{228.058}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{191.622}{224.098}{pxsys}{10.9091}{186} 
\glyphat{195.724}{224.098}{NewPXMI}{10.9091}{50} 
\wordat{200.709}{224.098}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{207.375}{224.098}{zpl-Regular-lf-t1}{10.9090}{46.1564}{Applying}
\glyphat{256.586}{224.098}{NewPXMI_gnu}{10.9091}{33} 
\glyphat{264.353}{228.058}{pxsys}{7.9701}{0} 
\glyphat{269.924}{228.058}{NewPXMI}{7.9701}{66} 
\wordat{276.728}{224.098}{zpl-Regular-lf-t1}{10.9090}{41.7600}{transfers}
\wordat{321.215}{224.098}{zpl-Regular-lf-t1}{10.9090}{17.8691}{this}
\wordat{341.812}{224.098}{zpl-Regular-lf-t1}{10.9090}{60.0436}{construction}
\wordat{404.583}{224.098}{zpl-Regular-lf-t1}{10.9090}{9.4036}{to}
\wordat{416.713}{224.098}{zpl-Regular-lf-t1}{10.9090}{17.1491}{slot}
\glyphat{436.917}{224.098}{NewPXMI}{10.9091}{66} 
\wordat{441.815}{224.098}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{210.007}{zpl-Regular-lf-t1}{10.9090}{11.7117}{At}
\wordat{106.829}{210.007}{zpl-Regular-lf-t1}{10.9090}{51.9324}{unselected}
\wordat{161.502}{210.007}{zpl-Regular-lf-t1}{10.9090}{30.1490}{places}
\wordat{194.381}{210.007}{zpl-Regular-lf-t1}{10.9090}{14.0123}{we}
\wordat{211.123}{210.007}{zpl-Regular-lf-t1}{10.9090}{16.5770}{use}
\glyphat{230.543}{210.007}{NewPXMI}{10.9091}{70} 
\glyphat{238.826}{208.371}{NewPXMI}{7.9701}{69} 
\glyphat{246.744}{210.007}{pxmiaX}{10.9091}{61} 
\wordat{257.075}{210.007}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{265.264}{210.007}{zpl-Regular-lf-t1}{10.9090}{18.6353}{and}
\wordat{286.629}{210.007}{zpl-Regular-lf-t1}{10.9090}{15.4322}{the}
\wordat{304.791}{210.007}{zpl-Regular-lf-t1}{10.9090}{43.1375}{standard}
\wordat{350.670}{210.007}{zpl-Regular-lf-t1}{10.9090}{26.8798}{basis.}
\wordat{381.501}{210.007}{zpl-Regular-lf-t1}{10.9090}{24.8325}{Then}
\wordat{409.063}{210.007}{zpl-Regular-lf-t1}{10.9090}{15.4322}{the}
\wordat{427.225}{210.007}{zpl-Regular-lf-t1}{10.9090}{36.8634}{column}
\wordat{466.818}{210.007}{zpl-Regular-lf-t1}{10.9090}{7.8702}{is}
\wordat{477.418}{210.007}{zpl-Regular-lf-t1}{10.9090}{40.3967}{integral.}
\wordat{79.370}{195.916}{zpl-Regular-lf-t1}{10.9090}{58.2060}{Multiplying}
\wordat{140.295}{195.916}{zpl-Regular-lf-t1}{10.9090}{15.3710}{the}
\wordat{158.396}{195.916}{zpl-Regular-lf-t1}{10.9090}{19.1864}{row}
\wordat{180.301}{195.916}{zpl-Regular-lf-t1}{10.9090}{32.9458}{output}
\wordat{215.966}{195.916}{zpl-Regular-lf-t1}{10.9090}{11.8298}{by}
\glyphat{230.849}{195.916}{NewPXMI}{10.9091}{63} 
\glyphat{237.008}{199.876}{NewPXMI}{7.9701}{60} 
\glyphat{243.593}{198.438}{NewPXMI}{6.0772}{58} 
\wordat{250.343}{195.916}{zpl-Regular-lf-t1}{10.9090}{24.9423}{gives}
\wordat{278.015}{195.916}{zpl-Regular-lf-t1}{10.9090}{11.8626}{an}
\wordat{292.597}{195.916}{zpl-Regular-lf-t1}{10.9090}{38.5811}{element}
\wordat{333.897}{195.916}{zpl-Regular-lf-t1}{10.9090}{57.5591}{represented}
\wordat{394.175}{195.916}{zpl-Regular-lf-t1}{10.9090}{11.8298}{by}
\wordat{408.735}{195.916}{zpl-Regular-lf-t1}{10.9090}{5.4818}{a}
\wordat{416.936}{195.916}{zpl-Regular-lf-t1}{10.9090}{40.2585}{member}
\wordat{459.913}{195.916}{zpl-Regular-lf-t1}{10.9090}{9.6370}{of}
\glyphat{472.493}{195.916}{NewPXMI}{10.9091}{22} 
\wordat{480.478}{195.916}{zpl-Regular-lf-t1}{10.9090}{2.7409}{,}
\wordat{485.938}{195.916}{zpl-Regular-lf-t1}{10.9090}{29.9637}{which}
\wordat{79.370}{179.963}{zpl-Regular-lf-t1}{10.9090}{38.1777}{belongs}
\wordat{121.431}{179.963}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\glyphat{135.022}{179.963}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{141.776}{186.248}{NewPXMI}{7.9701}{57} 
\glyphat{141.239}{177.641}{NewPXMI}{7.9701}{66} 
\glyphat{145.534}{179.963}{NewPXMI}{10.9091}{22} 
\wordat{157.405}{179.963}{zpl-Regular-lf-t1}{10.9090}{27.5623}{when}
\wordat{188.851}{179.963}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{208.335}{179.963}{zpl-Regular-lf-t1}{10.9090}{19.3058}{first}
\glyphat{232.294}{179.963}{NewPXMI}{10.9091}{57} 
\wordat{239.758}{179.963}{zpl-Regular-lf-t1}{10.9090}{28.6082}{layers}
\wordat{272.261}{179.963}{zpl-Regular-lf-t1}{10.9090}{35.2067}{vanish,}
\wordat{311.651}{179.963}{zpl-Regular-lf-t1}{10.9090}{12.0063}{by}
\wordat{327.544}{179.963}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{331.177}{179.963}{zpl-Regular-lf-t1}{10.9090}{14.8473}{B.5}
\wordat{346.024}{179.963}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{349.657}{179.963}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{359.850}{179.963}{zpl-Regular-lf-t1}{10.9090}{15.1331}{All}
\wordat{378.866}{179.963}{zpl-Regular-lf-t1}{10.9090}{30.0437}{pivots}
\wordat{412.793}{179.963}{zpl-Regular-lf-t1}{10.9090}{15.2888}{are}
\wordat{431.965}{179.963}{zpl-Regular-lf-t1}{10.9090}{44.6649}{therefore}
\wordat{480.514}{179.963}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
}
\layer{
\wordat{493.588}{179.963}{zpl-Regular-lf-t1}{10.9090}{22.3214}{least}
\glyphat{79.370}{165.872}{pxsys}{10.9091}{0} 
\glyphat{86.886}{165.872}{NewPXMI}{10.9091}{60} 
\glyphat{95.881}{164.155}{NewPXMI}{7.9701}{58} 
\wordat{102.175}{165.872}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{119.520}{165.872}{NewPXMI}{10.9091}{63} 
\wordat{125.516}{165.872}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{133.160}{165.872}{zpl-Regular-lf-t1}{10.9090}{22.8777}{even}
\wordat{160.478}{165.872}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{187.706}{165.872}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{207.735}{165.872}{zpl-Regular-lf-t1}{10.9090}{50.6180}{additional}
\wordat{262.793}{165.872}{zpl-Regular-lf-t1}{10.9090}{54.6127}{restrictions}
\wordat{321.846}{165.872}{zpl-Regular-lf-t1}{10.9090}{24.0015}{from}
\wordat{350.287}{165.872}{zpl-Regular-lf-t1}{10.9090}{25.9043}{other}
\wordat{380.631}{165.872}{zpl-Regular-lf-t1}{10.9090}{24.9919}{slots.}
\wordat{414.692}{165.872}{zpl-Regular-lf-t1}{10.9090}{25.8264}{Since}
\glyphat{445.283}{165.872}{NewPXMI}{10.9091}{73} 
\glyphat{456.072}{165.872}{pxmiaX}{10.9091}{61} 
\glyphat{469.108}{165.872}{NewPXMI}{10.9091}{63} 
\glyphat{475.348}{169.832}{NewPXMI}{7.9701}{66} 
\glyphat{479.534}{165.872}{NewPXMI}{10.9091}{68} 
\wordat{490.582}{165.872}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\glyphat{79.697}{151.781}{NewPXMI}{10.9091}{63} 
\glyphat{85.697}{155.741}{pxsys}{7.9701}{0} 
\glyphat{91.268}{155.741}{NewPXMI}{7.9701}{66} 
\glyphat{95.672}{151.781}{NewPXMI}{10.9091}{51} 
\glyphat{101.454}{151.781}{pxsys}{10.9091}{82} 
\glyphat{110.017}{151.781}{pxsys}{10.9091}{185} 
\glyphat{113.901}{151.781}{NewPXMI}{10.9091}{68} 
\glyphat{120.512}{151.781}{pxsys}{10.9091}{186} 
\glyphat{127.319}{151.781}{pxmiaX}{10.9091}{61} 
\glyphat{137.977}{151.781}{NewPXMI}{10.9091}{51} 
\glyphat{143.759}{151.781}{pxsys}{10.9091}{82} 
\glyphat{152.323}{151.781}{pxsys}{10.9091}{185} 
\glyphat{156.425}{151.781}{NewPXMI}{10.9091}{73} 
\glyphat{161.814}{151.781}{pxsys}{10.9091}{186} 
\wordat{168.316}{151.781}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\glyphat{189.507}{159.827}{txexs}{11.4873}{205} 
\glyphat{198.870}{149.250}{NewPXMI}{7.9701}{69} 
\glyphat{203.254}{149.250}{pxsys}{7.9701}{106} 
\glyphat{205.804}{149.250}{NewPXMI}{7.9701}{63} 
\glyphat{212.722}{151.781}{NewPXMI}{10.9091}{61} 
\glyphat{219.086}{150.145}{NewPXMI}{7.9701}{69} 
\glyphat{226.998}{151.781}{pxmiaX}{10.9091}{61} 
\wordat{237.329}{151.781}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{242.783}{151.781}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{248.238}{151.781}{zpl-Regular-lf-t1}{10.9090}{13.8873}{we}
\wordat{264.853}{151.781}{zpl-Regular-lf-t1}{10.9090}{30.5237}{obtain}
\glyphat{170.298}{130.994}{txexs}{11.4873}{213} 
\glyphat{155.579}{105.651}{NewPXMI}{7.9701}{69} 
\wordat{162.688}{105.651}{zpl-Regular-lf-t1}{7.9700}{37.6029}{unselected}
\glyphat{202.329}{119.234}{NewPXMI}{10.9091}{61} 
\glyphat{208.692}{117.597}{NewPXMI}{7.9701}{69} 
\glyphat{213.792}{119.234}{NewPXMI}{10.9091}{25} 
\wordat{222.825}{123.739}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{222.359}{116.539}{NewPXMI}{7.9701}{69} 
\glyphat{230.338}{119.234}{pxsys}{10.9091}{21} 
\glyphat{241.323}{119.234}{pxsys}{10.9091}{0} 
\glyphat{248.840}{119.234}{NewPXMI}{10.9091}{36} 
\glyphat{257.891}{117.517}{NewPXMI}{7.9701}{51} 
\glyphat{262.354}{117.517}{NewPXMI}{7.9701}{150} 
\glyphat{264.905}{117.517}{NewPXMI}{7.9701}{58} 
\glyphat{272.117}{138.824}{txexs}{11.4873}{32} 
\glyphat{276.948}{119.234}{NewPXMI}{10.9091}{39} 
\glyphat{284.950}{117.517}{NewPXMI}{7.9701}{58} 
\glyphat{291.243}{130.994}{txexs}{11.4873}{213} 
\glyphat{294.196}{105.882}{NewPXMI}{7.9701}{28} 
\wordat{300.109}{104.663}{zpl-Regular-lf-t1}{6.0800}{3.0386}{0}
\wordat{308.258}{119.234}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{325.276}{119.234}{pxmiaX}{10.9091}{1} 
\wordat{332.788}{117.597}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{337.501}{138.824}{txexs}{11.4873}{33} 
\glyphat{345.833}{119.234}{pxsys}{10.9091}{21} 
\glyphat{356.819}{119.234}{pxsys}{10.9091}{0} 
\glyphat{364.335}{119.234}{NewPXMI}{10.9091}{36} 
\glyphat{373.386}{117.517}{NewPXMI}{7.9701}{51} 
\glyphat{377.849}{117.517}{NewPXMI}{7.9701}{150} 
\glyphat{380.400}{117.517}{NewPXMI}{7.9701}{58} 
\glyphat{384.875}{119.234}{pxsys}{10.9091}{185} 
\glyphat{388.431}{119.234}{NewPXMI}{10.9091}{41} 
\wordat{397.617}{119.234}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{412.813}{119.234}{pxsys}{10.9091}{185} 
\wordat{416.588}{119.234}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{422.261}{119.234}{NewPXMI}{10.9091}{23} 
\glyphat{429.144}{119.234}{pxsys}{10.9091}{186} 
\glyphat{432.919}{119.234}{pxsys}{10.9091}{186} 
\glyphat{436.868}{119.234}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{87.874}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{100.021}{87.874}{zpl-Regular-lf-t1}{10.9090}{20.8364}{sum}
\wordat{123.585}{87.874}{zpl-Regular-lf-t1}{10.9090}{20.9455}{over}
\glyphat{147.476}{87.874}{NewPXMI}{10.9091}{28} 
\wordat{155.570}{86.238}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\wordat{162.780}{87.874}{zpl-Regular-lf-t1}{10.9090}{21.0546}{uses}
\wordat{186.562}{87.874}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{198.300}{87.874}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\wordat{224.635}{87.874}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{242.657}{87.874}{zpl-Regular-lf-t1}{10.9090}{18.1746}{two}
\wordat{263.558}{87.874}{zpl-Regular-lf-t1}{10.9090}{59.8473}{polynomials}
\wordat{326.133}{87.874}{zpl-Regular-lf-t1}{10.9090}{17.1491}{just}
\wordat{346.009}{87.874}{zpl-Regular-lf-t1}{10.9090}{49.4946}{described.}
}
\layer{
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(212.973,633.358){\rule{7.912bp}{0.644bp}}
\put(213.627,608.364){\rule{7.912bp}{0.644bp}}
\put(246.039,608.364){\rule{59.692bp}{0.644bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(500.327,665.757){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.421bp}}}}
\put(509.406,557.223){\hyperlink{sheet7}{\linkarea{\rule{7.496bp}{13.349bp}}}}
\put(299.542,444.213){\hyperlink{sheet44}{\linkarea{\rule{16.840bp}{12.334bp}}}}
\put(330.181,176.600){\hyperlink{sheet44}{\linkarea{\rule{16.840bp}{12.334bp}}}}
}}
\finishsheet
\startsheet{45}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{45}
\wordat{79.370}{751.561}{zpl-Bold-lf-t1}{10.9090}{18.1855}{B.3.}
\wordat{103.010}{751.561}{zpl-Bold-lf-t1}{10.9090}{19.3964}{The}
\wordat{125.134}{751.561}{zpl-Bold-lf-t1}{10.9090}{52.1019}{single-slot}
\wordat{179.963}{751.561}{zpl-Bold-lf-t1}{10.9090}{54.5237}{calculation}
\wordat{79.370}{733.485}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\wordat{97.609}{733.485}{zpl-Regular-lf-t1}{10.9090}{14.9994}{the}
\wordat{115.110}{733.485}{zpl-Regular-lf-t1}{10.9090}{23.3704}{fixed}
\wordat{140.992}{733.485}{zpl-Regular-lf-t1}{10.9090}{19.2116}{root}
\glyphat{163.044}{733.485}{NewPXMI_gnu}{10.9091}{18} 
\wordat{168.880}{733.485}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{174.108}{733.485}{zpl-Regular-lf-t1}{10.9090}{26.1179}{select}
\wordat{202.738}{733.485}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{210.585}{733.485}{zpl-Regular-lf-t1}{10.9090}{24.7495}{place}
\glyphat{237.958}{733.485}{NewPXMI}{10.9091}{69} 
\glyphat{246.991}{733.485}{pxsys}{10.9091}{106} 
\glyphat{253.514}{733.485}{NewPXMI}{10.9091}{63} 
\wordat{262.019}{733.485}{zpl-Regular-lf-t1}{10.9090}{6.6711}{if}
\glyphat{271.527}{733.485}{NewPXMI}{10.9091}{63} 
\glyphat{280.789}{733.485}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{291.142}{733.485}{NewPXMI}{10.9091}{41} 
\wordat{301.010}{733.485}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{311.166}{733.485}{zpl-Regular-lf-t1}{10.9090}{24.1508}{good}
\wordat{337.830}{733.485}{zpl-Regular-lf-t1}{10.9090}{13.4492}{for}
\glyphat{354.010}{733.485}{NewPXMI}{10.9091}{27} 
\wordat{363.021}{733.485}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{383.633}{733.485}{zpl-Regular-lf-t1}{10.9090}{24.3325}{there}
\wordat{410.478}{733.485}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{420.634}{733.485}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\glyphat{428.595}{733.485}{NewPXMI}{10.9091}{67} 
\glyphat{435.915}{733.485}{pxsys}{10.9091}{50} 
\glyphat{445.537}{733.485}{pxsys}{10.9091}{187} 
\wordat{449.355}{733.485}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{455.137}{733.485}{NewPXMI}{10.9091}{150} 
\glyphat{460.111}{733.485}{NewPXMI}{10.9091}{29} 
\glyphat{469.275}{733.485}{pxsys}{10.9091}{188} 
\glyphat{475.035}{733.485}{pxsys}{10.9091}{92} 
\glyphat{484.482}{733.485}{txmiaSTbb}{11.4873}{90} 
\wordat{494.007}{733.485}{zpl-Regular-lf-t1}{10.9090}{21.8950}{with}
\glyphat{79.588}{719.394}{NewPXMI}{10.9091}{27} 
\glyphat{86.090}{719.394}{pxsys}{10.9091}{185} 
\glyphat{89.973}{719.394}{NewPXMI}{10.9091}{67} 
\glyphat{94.261}{719.394}{pxsys}{10.9091}{186} 
\glyphat{101.243}{719.394}{pxmiaX}{10.9091}{60} 
\wordat{111.748}{719.394}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{117.204}{719.394}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{123.200}{719.394}{NewPXMI}{10.9091}{63} 
\glyphat{129.599}{723.354}{NewPXMI}{7.9701}{58} 
\glyphat{137.282}{719.394}{pxsys}{10.9091}{106} 
\glyphat{143.871}{719.394}{NewPXMI}{10.9091}{27} 
\glyphat{150.373}{719.394}{pxsys}{10.9091}{185} 
\glyphat{154.257}{719.394}{NewPXMI}{10.9091}{67} 
\glyphat{158.544}{719.394}{pxsys}{10.9091}{186} 
\wordat{165.174}{719.394}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{187.086}{719.394}{NewPXMI_gnu}{10.9091}{25} 
\glyphat{192.652}{717.757}{NewPXMI}{7.9701}{69} 
\glyphat{197.534}{719.394}{pxsys}{10.9091}{185} 
\glyphat{201.636}{719.394}{NewPXMI_gnu}{10.9091}{18} 
\glyphat{209.970}{719.394}{pxsys}{10.9091}{0} 
\glyphat{219.865}{719.394}{NewPXMI}{10.9091}{67} 
\glyphat{224.152}{719.394}{pxsys}{10.9091}{186} 
\glyphat{231.145}{719.394}{pxsys}{10.9091}{21} 
\glyphat{242.850}{719.394}{NewPXMI}{10.9091}{58} 
\wordat{250.105}{719.394}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{267.450}{719.394}{NewPXMI}{10.9091}{63} 
\wordat{273.449}{719.394}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{280.548}{719.394}{zpl-Regular-lf-t1}{10.9090}{17.0581}{Put}
\glyphat{300.793}{719.394}{NewPXMI_gnu}{10.9091}{13} 
\glyphat{307.691}{717.757}{NewPXMI}{7.9701}{69} 
\glyphat{315.781}{719.394}{pxmiaX}{10.9091}{61} 
\glyphat{326.286}{719.394}{pxsys}{10.9091}{185} 
\wordat{330.061}{719.394}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{335.843}{719.394}{NewPXMI}{10.9091}{150} 
\glyphat{340.719}{719.394}{NewPXMI}{10.9091}{67} 
\glyphat{345.006}{719.394}{pxsys}{10.9091}{186} 
\wordat{348.778}{719.394}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\glyphat{354.556}{719.394}{NewPXMI_gnu}{10.9091}{14} 
\glyphat{360.559}{717.757}{NewPXMI}{7.9701}{69} 
\glyphat{368.649}{719.394}{pxmiaX}{10.9091}{61} 
\glyphat{379.154}{719.394}{pxsys}{10.9091}{185} 
\wordat{382.929}{719.394}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{388.711}{719.394}{NewPXMI}{10.9091}{150} 
\wordat{393.478}{719.394}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{398.933}{719.394}{pxsys}{10.9091}{186} 
\wordat{405.559}{719.394}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{427.362}{719.394}{NewPXMI}{10.9091}{70} 
\glyphat{435.645}{717.757}{NewPXMI}{7.9701}{69} 
\glyphat{443.734}{719.394}{pxmiaX}{10.9091}{61} 
\wordat{454.239}{719.394}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{471.585}{719.394}{NewPXMI}{10.9091}{63} 
\wordat{477.582}{719.394}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{484.681}{719.394}{zpl-Regular-lf-t1}{10.9090}{23.9682}{Such}
\glyphat{511.618}{719.394}{NewPXMI}{10.9091}{67} 
\wordat{79.370}{705.303}{zpl-Regular-lf-t1}{10.9090}{7.7532}{is}
}
\layer{
\wordat{89.856}{705.303}{zpl-Regular-lf-t1}{10.9090}{33.8105}{unique}
\wordat{126.399}{705.303}{zpl-Regular-lf-t1}{10.9090}{24.0729}{since}
\glyphat{153.525}{705.303}{NewPXMI}{10.9091}{63} 
\glyphat{159.923}{709.263}{NewPXMI}{7.9701}{58} 
\glyphat{167.662}{705.303}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{178.451}{705.303}{NewPXMI}{10.9091}{29} 
\wordat{187.616}{705.303}{zpl-Regular-lf-t1}{10.9090}{2.7109}{.}
\wordat{194.274}{705.303}{zpl-Regular-lf-t1}{10.9090}{23.7476}{Only}
\wordat{220.754}{705.303}{zpl-Regular-lf-t1}{10.9090}{33.6695}{finitely}
\wordat{257.145}{705.303}{zpl-Regular-lf-t1}{10.9090}{26.9573}{many}
\wordat{286.835}{705.303}{zpl-Regular-lf-t1}{10.9090}{29.7007}{places}
\wordat{319.269}{705.303}{zpl-Regular-lf-t1}{10.9090}{14.8991}{are}
\wordat{336.890}{705.303}{zpl-Regular-lf-t1}{10.9090}{41.0215}{selected.}
\wordat{381.858}{705.303}{zpl-Regular-lf-t1}{10.9090}{18.1523}{The}
\wordat{402.743}{705.303}{zpl-Regular-lf-t1}{10.9090}{24.1922}{mass}
\wordat{429.668}{705.303}{zpl-Regular-lf-t1}{10.9090}{12.2316}{on}
\wordat{444.632}{705.303}{zpl-Regular-lf-t1}{10.9090}{5.4218}{a}
\wordat{452.786}{705.303}{zpl-Regular-lf-t1}{10.9090}{18.0438}{flag}
\wordat{473.552}{705.303}{zpl-Regular-lf-t1}{10.9090}{17.8161}{line}
\wordat{494.101}{705.303}{zpl-Regular-lf-t1}{10.9090}{13.6521}{for}
\wordat{510.485}{705.303}{zpl-Regular-lf-t1}{10.9090}{5.4218}{a}
\wordat{79.370}{691.211}{zpl-Regular-lf-t1}{10.9090}{27.0838}{given}
\glyphat{109.509}{691.211}{NewPXMI}{10.9091}{67} 
\wordat{116.745}{691.211}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{127.650}{691.211}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{139.790}{691.211}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\wordat{166.819}{691.211}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{183.837}{691.211}{pxsys}{10.9091}{106} 
\glyphat{187.219}{691.211}{NewPXMI}{10.9091}{27} 
\glyphat{193.721}{691.211}{pxsys}{10.9091}{185} 
\glyphat{197.604}{691.211}{NewPXMI}{10.9091}{67} 
\glyphat{201.892}{691.211}{pxsys}{10.9091}{186} 
\glyphat{205.666}{691.211}{pxsys}{10.9091}{106} 
\glyphat{212.168}{691.211}{pxsys}{10.9091}{20} 
\glyphat{223.241}{691.211}{NewPXMI}{10.9091}{42} 
\wordat{231.832}{689.575}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{239.653}{691.211}{pxmiaX}{10.9091}{61} 
\wordat{250.289}{691.211}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{265.486}{691.211}{pxsys}{10.9091}{185} 
\glyphat{269.260}{691.211}{pxsys}{10.9091}{185} 
\glyphat{273.362}{691.211}{NewPXMI}{10.9091}{51} 
\glyphat{281.686}{691.211}{pxsys}{10.9091}{184} 
\wordat{291.537}{691.211}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{296.991}{691.211}{pxsys}{10.9091}{186} 
\glyphat{300.984}{691.211}{NewPXMI}{10.9091}{23} 
\glyphat{308.086}{691.211}{NewPXMI}{10.9091}{29} 
\glyphat{317.487}{695.171}{NewPXMI}{7.9701}{51} 
\glyphat{322.209}{691.211}{pxsys}{10.9091}{186} 
\wordat{325.983}{691.211}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{333.372}{691.211}{zpl-Regular-lf-t1}{10.9090}{14.9884}{No}
\wordat{351.309}{691.211}{zpl-Regular-lf-t1}{10.9090}{47.3466}{conjugate}
\wordat{401.604}{691.211}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{414.334}{691.211}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{432.883}{691.211}{zpl-Regular-lf-t1}{10.9090}{25.6483}{mark}
\wordat{461.480}{691.211}{zpl-Regular-lf-t1}{10.9090}{16.5240}{lies}
\wordat{480.953}{691.211}{zpl-Regular-lf-t1}{10.9090}{12.5516}{on}
\wordat{496.453}{691.211}{zpl-Regular-lf-t1}{10.9090}{19.4505}{that}
\wordat{79.370}{677.120}{zpl-Regular-lf-t1}{10.9090}{21.0639}{line,}
\wordat{103.527}{677.120}{zpl-Regular-lf-t1}{10.9090}{10.2816}{as}
\glyphat{117.050}{677.120}{NewPXMI}{10.9091}{27} 
\glyphat{123.552}{677.120}{pxsys}{10.9091}{185} 
\glyphat{127.435}{677.120}{NewPXMI}{10.9091}{67} 
\glyphat{131.723}{677.120}{pxsys}{10.9091}{186} 
\glyphat{138.934}{677.120}{pxmiaX}{10.9091}{60} 
\wordat{149.668}{677.120}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{155.127}{677.120}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{162.727}{677.120}{zpl-Regular-lf-t1}{10.9090}{23.7790}{Each}
\wordat{189.533}{677.120}{zpl-Regular-lf-t1}{10.9090}{37.6547}{marked}
\wordat{230.214}{677.120}{zpl-Regular-lf-t1}{10.9090}{18.2821}{line}
\wordat{251.523}{677.120}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{271.296}{677.120}{zpl-Regular-lf-t1}{10.9090}{24.8249}{mass}
\wordat{299.147}{677.120}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{311.354}{677.120}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{338.677}{677.120}{NewPXMI}{10.9091}{39} 
\glyphat{346.679}{675.403}{NewPXMI}{7.9701}{58} 
\wordat{351.154}{677.120}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{358.754}{677.120}{zpl-Regular-lf-t1}{10.9090}{24.7248}{Thus}
\glyphat{386.284}{677.120}{NewPXMI}{10.9091}{44} 
\glyphat{401.066}{677.120}{pxsys}{10.9091}{21} 
\wordat{412.455}{677.120}{zpl-Regular-lf-t1}{10.9090}{20.7164}{max}
\glyphat{433.171}{677.120}{pxsys}{10.9091}{185} 
\glyphat{437.164}{677.120}{NewPXMI}{10.9091}{39} 
\glyphat{445.171}{675.403}{NewPXMI}{7.9701}{58} 
\glyphat{449.973}{677.120}{NewPXMI}{10.9091}{150} 
\wordat{454.740}{677.120}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{459.977}{677.120}{NewPXMI}{10.9091}{42} 
\wordat{468.570}{675.484}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{473.053}{677.120}{pxsys}{10.9091}{186} 
\wordat{479.849}{677.120}{zpl-Regular-lf-t1}{10.9090}{36.0524}{implies}
\wordat{79.370}{663.029}{zpl-Regular-lf-t1}{10.9090}{40.3964}{stability.}
\wordat{123.705}{663.029}{zpl-Regular-lf-t1}{10.9090}{10.0255}{In}
\wordat{136.457}{663.029}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{154.479}{663.029}{zpl-Regular-lf-t1}{10.9090}{25.3964}{other}
\wordat{182.603}{663.029}{zpl-Regular-lf-t1}{10.9090}{20.1491}{case}
\wordat{205.479}{663.029}{zpl-Regular-lf-t1}{10.9090}{13.8873}{we}
\wordat{222.094}{663.029}{zpl-Regular-lf-t1}{10.9090}{36.3491}{already}
\wordat{261.170}{663.029}{zpl-Regular-lf-t1}{10.9090}{22.3746}{have}
\glyphat{286.054}{663.029}{NewPXMI}{10.9091}{44} 
\glyphat{300.432}{663.029}{pxsys}{10.9091}{28} 
\glyphat{311.370}{661.312}{NewPXMI}{7.9701}{51} 
}
\layer{
\glyphat{315.833}{661.312}{NewPXMI}{7.9701}{150} 
\glyphat{318.384}{661.312}{NewPXMI}{7.9701}{58} 
\glyphat{325.671}{663.029}{NewPXMI}{10.9091}{41} 
\wordat{334.856}{663.029}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{350.053}{663.029}{pxsys}{10.9091}{185} 
\wordat{353.827}{663.029}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{359.500}{663.029}{NewPXMI}{10.9091}{23} 
\glyphat{366.602}{663.029}{NewPXMI}{10.9091}{29} 
\glyphat{375.766}{663.029}{pxsys}{10.9091}{186} 
\wordat{379.540}{663.029}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{648.938}{zpl-Regular-lf-t1}{10.9090}{11.5957}{At}
\wordat{106.707}{648.938}{zpl-Regular-lf-t1}{10.9090}{5.4491}{a}
\wordat{114.881}{648.938}{zpl-Regular-lf-t1}{10.9090}{38.5033}{selected}
\wordat{156.109}{648.938}{zpl-Regular-lf-t1}{10.9090}{25.2293}{place}
\glyphat{184.385}{648.938}{NewPXMI}{10.9091}{63} 
\glyphat{193.647}{648.938}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{204.000}{648.938}{NewPXMI}{10.9091}{41} 
\wordat{211.358}{648.938}{zpl-Regular-lf-t1}{10.9090}{2.7245}{,}
\wordat{216.807}{648.938}{zpl-Regular-lf-t1}{10.9090}{10.5712}{so}
\wordat{230.103}{648.938}{zpl-Regular-lf-t1}{10.9090}{21.8509}{each}
\wordat{254.678}{648.938}{zpl-Regular-lf-t1}{10.9090}{23.0061}{orbit}
\wordat{280.409}{648.938}{zpl-Regular-lf-t1}{10.9090}{16.4127}{has}
\wordat{299.546}{648.938}{zpl-Regular-lf-t1}{10.9090}{9.0019}{at}
\wordat{311.273}{648.938}{zpl-Regular-lf-t1}{10.9090}{23.5836}{most}
\wordat{337.570}{648.938}{zpl-Regular-lf-t1}{10.9090}{17.5134}{one}
\wordat{357.808}{648.938}{zpl-Regular-lf-t1}{10.9090}{19.8565}{slot.}
\wordat{381.609}{648.938}{zpl-Regular-lf-t1}{10.9090}{11.5957}{At}
\wordat{395.919}{648.938}{zpl-Regular-lf-t1}{10.9090}{48.2899}{frequency}
\glyphat{447.265}{648.938}{NewPXMI}{10.9091}{73} 
\glyphat{455.687}{648.938}{pxmiaX}{10.9091}{61} 
\glyphat{466.345}{648.938}{NewPXMI}{10.9091}{63} 
\glyphat{472.579}{652.898}{NewPXMI}{7.9701}{66} 
\glyphat{476.765}{648.938}{NewPXMI}{10.9091}{68} 
\wordat{483.375}{648.938}{zpl-Regular-lf-t1}{10.9090}{2.7245}{,}
\wordat{488.824}{648.938}{zpl-Regular-lf-t1}{10.9090}{27.5070}{apply}
\glyphat{79.697}{634.847}{NewPXMI_gnu}{10.9091}{33} 
\glyphat{87.704}{638.807}{NewPXMI}{7.9701}{66} 
\wordat{94.594}{634.847}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{107.001}{634.847}{zpl-Regular-lf-t1}{10.9090}{37.8884}{transfer}
\wordat{147.705}{634.847}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{166.109}{634.847}{zpl-Regular-lf-t1}{10.9090}{17.4921}{slot}
\wordat{186.416}{634.847}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\glyphat{199.154}{634.847}{NewPXMI}{10.9091}{66} 
\glyphat{207.205}{634.847}{pxmiaX}{10.9091}{61} 
\wordat{217.656}{634.847}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{223.105}{634.847}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{230.082}{634.847}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{251.524}{634.847}{zpl-Regular-lf-t1}{10.9090}{48.6039}{difference}
\wordat{302.943}{634.847}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{315.539}{634.847}{zpl-Regular-lf-t1}{10.9090}{26.5942}{shifts}
\wordat{344.949}{634.847}{zpl-Regular-lf-t1}{10.9090}{42.3727}{becomes}
\glyphat{390.460}{634.847}{NewPXMI}{10.9091}{71} 
\glyphat{399.613}{634.847}{pxmiaX}{10.9091}{61} 
\glyphat{410.391}{634.847}{NewPXMI}{10.9091}{73} 
\wordat{417.591}{634.847}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{434.936}{634.847}{NewPXMI}{10.9091}{63} 
\wordat{440.935}{634.847}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{447.912}{634.847}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{469.354}{634.847}{zpl-Regular-lf-t1}{10.9090}{19.4839}{row}
\glyphat{491.647}{634.847}{pxsys}{10.9091}{185} 
\wordat{495.422}{634.847}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{501.203}{634.847}{NewPXMI}{10.9091}{150} 
\glyphat{506.298}{634.847}{NewPXMI_gnu}{10.9091}{18} 
\glyphat{512.134}{634.847}{pxsys}{10.9091}{186} 
\wordat{79.370}{620.756}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{99.911}{620.756}{zpl-Regular-lf-t1}{10.9090}{57.0718}{coordinates}
\glyphat{160.759}{620.756}{pxsys}{10.9091}{185} 
\wordat{164.534}{620.756}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{170.315}{620.756}{NewPXMI}{10.9091}{150} 
\glyphat{175.410}{620.756}{NewPXMI_gnu}{10.9091}{18} 
\glyphat{184.246}{620.756}{pxsys}{10.9091}{0} 
\glyphat{194.664}{620.756}{NewPXMI}{10.9091}{67} 
\glyphat{198.952}{620.756}{pxsys}{10.9091}{186} 
\wordat{206.505}{620.756}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{220.002}{620.756}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{239.375}{620.756}{zpl-Regular-lf-t1}{10.9090}{18.5158}{flag}
\wordat{261.663}{620.756}{zpl-Regular-lf-t1}{10.9090}{27.1728}{basis.}
\wordat{295.935}{620.756}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{318.334}{620.756}{zpl-Regular-lf-t1}{10.9090}{39.1569}{element}
\glyphat{361.270}{620.756}{pxsys}{10.9091}{185} 
\glyphat{365.372}{620.756}{NewPXMI_gnu}{10.9091}{18} 
\glyphat{374.219}{620.756}{pxsys}{10.9091}{0} 
\glyphat{384.626}{620.756}{NewPXMI}{10.9091}{67} 
\glyphat{388.914}{620.756}{pxsys}{10.9091}{186} 
\glyphat{392.688}{620.756}{pxsys}{10.9091}{157} 
\glyphat{398.295}{620.756}{NewPXMI}{10.9091}{63} 
\glyphat{404.698}{624.716}{NewPXMI}{7.9701}{58} 
\wordat{412.952}{620.756}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{424.680}{620.756}{zpl-Regular-lf-t1}{10.9090}{12.0397}{an}
\wordat{440.503}{620.756}{zpl-Regular-lf-t1}{10.9090}{38.0553}{integral}
\wordat{482.342}{620.756}{zpl-Regular-lf-t1}{10.9090}{20.0069}{root}
\wordat{506.121}{620.756}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{79.588}{606.665}{NewPXMI}{10.9091}{27} 
\glyphat{86.090}{606.665}{pxsys}{10.9091}{185} 
\glyphat{89.973}{606.665}{NewPXMI}{10.9091}{67} 
\glyphat{96.672}{606.665}{pxsys}{10.9091}{184} 
\glyphat{106.708}{606.665}{NewPXMI}{10.9091}{63} 
\glyphat{113.111}{610.625}{NewPXMI}{7.9701}{58} 
\glyphat{117.805}{606.665}{NewPXMI}{10.9091}{47} 
\glyphat{125.518}{606.665}{pxsys}{10.9091}{186} 
}
\layer{
\glyphat{129.292}{606.665}{pxsys}{10.9091}{157} 
\glyphat{134.900}{606.665}{NewPXMI}{10.9091}{63} 
\glyphat{141.298}{610.625}{NewPXMI}{7.9701}{58} 
\glyphat{148.803}{606.665}{pxsys}{10.9091}{50} 
\glyphat{158.425}{606.665}{txmiaSTbb}{11.4873}{90} 
\glyphat{165.433}{606.665}{pxsys}{10.9091}{187} 
\glyphat{169.469}{606.665}{NewPXMI}{10.9091}{47} 
\glyphat{177.182}{606.665}{pxsys}{10.9091}{188} 
\wordat{183.727}{606.665}{zpl-Regular-lf-t1}{10.9090}{31.4108}{whose}
\wordat{217.857}{606.665}{zpl-Regular-lf-t1}{10.9090}{48.6019}{derivative}
\wordat{269.178}{606.665}{zpl-Regular-lf-t1}{10.9090}{7.8390}{is}
\wordat{279.736}{606.665}{zpl-Regular-lf-t1}{10.9090}{5.4818}{a}
\wordat{287.947}{606.665}{zpl-Regular-lf-t1}{10.9090}{19.7565}{unit}
\wordat{310.423}{606.665}{zpl-Regular-lf-t1}{10.9090}{9.0560}{at}
\wordat{322.198}{606.665}{zpl-Regular-lf-t1}{10.9090}{17.9585}{this}
\wordat{342.875}{606.665}{zpl-Regular-lf-t1}{10.9090}{22.4535}{root,}
\wordat{368.059}{606.665}{zpl-Regular-lf-t1}{10.9090}{24.3393}{since}
\glyphat{395.446}{606.665}{NewPXMI}{10.9091}{63} 
\wordat{404.168}{606.665}{zpl-Regular-lf-t1}{10.9090}{7.8390}{is}
\wordat{414.726}{606.665}{zpl-Regular-lf-t1}{10.9090}{27.5078}{good.}
\wordat{446.170}{606.665}{zpl-Regular-lf-t1}{10.9090}{18.3531}{The}
\wordat{467.253}{606.665}{zpl-Regular-lf-t1}{10.9090}{48.6566}{preceding}
\wordat{79.370}{592.574}{zpl-Regular-lf-t1}{10.9090}{45.7339}{recursion}
\wordat{127.820}{592.574}{zpl-Regular-lf-t1}{10.9090}{35.0455}{applies}
\wordat{165.582}{592.574}{zpl-Regular-lf-t1}{10.9090}{22.5206}{with}
\glyphat{191.148}{592.574}{NewPXMI}{10.9091}{50} 
\glyphat{199.166}{592.574}{pxmiaX}{10.9091}{61} 
\wordat{209.497}{592.574}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\wordat{217.664}{592.574}{zpl-Regular-lf-t1}{10.9090}{38.2894}{because}
\wordat{258.669}{592.574}{zpl-Regular-lf-t1}{10.9090}{15.4169}{the}
\wordat{276.802}{592.574}{zpl-Regular-lf-t1}{10.9090}{34.5396}{inverse}
\wordat{314.058}{592.574}{zpl-Regular-lf-t1}{10.9090}{48.7360}{derivative}
\wordat{365.510}{592.574}{zpl-Regular-lf-t1}{10.9090}{7.8624}{is}
\wordat{376.100}{592.574}{zpl-Regular-lf-t1}{10.9090}{40.3567}{integral.}
\wordat{420.382}{592.574}{zpl-Regular-lf-t1}{10.9090}{30.9658}{Hence}
\wordat{454.075}{592.574}{zpl-Regular-lf-t1}{10.9090}{15.4059}{the}
\wordat{472.208}{592.574}{zpl-Regular-lf-t1}{10.9090}{43.6996}{algebraic}
\wordat{79.370}{578.483}{zpl-Regular-lf-t1}{10.9090}{13.6473}{lift}
\wordat{95.745}{578.483}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{108.388}{578.483}{NewPXMI_gnu}{10.9091}{18} 
\glyphat{116.646}{578.483}{pxsys}{10.9091}{0} 
\glyphat{126.475}{578.483}{NewPXMI}{10.9091}{67} 
\wordat{133.490}{578.483}{zpl-Regular-lf-t1}{10.9090}{37.4291}{belongs}
\wordat{173.646}{578.483}{zpl-Regular-lf-t1}{10.9090}{9.4037}{to}
\wordat{185.777}{578.483}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{203.799}{578.483}{zpl-Regular-lf-t1}{10.9090}{29.3346}{image}
\wordat{235.861}{578.483}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\glyphat{248.505}{578.483}{NewPXMI}{10.9091}{63} 
\glyphat{254.907}{582.443}{NewPXMI}{7.9701}{58} 
\glyphat{259.601}{578.483}{NewPXMI}{10.9091}{22} 
\wordat{270.314}{578.483}{zpl-Regular-lf-t1}{10.9090}{9.5237}{in}
\glyphat{282.783}{578.483}{NewPXMI}{10.9091}{29} 
\wordat{291.270}{576.766}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{295.494}{576.766}{NewPXMI}{7.9701}{150} 
\glyphat{298.045}{576.766}{NewPXMI}{7.9701}{58} 
\wordat{302.520}{578.483}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{564.392}{zpl-Regular-lf-t1}{10.9090}{21.3491}{First}
\wordat{116.463}{564.392}{zpl-Regular-lf-t1}{10.9090}{20.1928}{take}
\glyphat{139.711}{564.392}{NewPXMI}{10.9091}{71} 
\glyphat{148.743}{564.392}{pxsys}{10.9091}{50} 
\glyphat{158.365}{564.392}{pxsys}{10.9091}{185} 
\wordat{162.140}{564.392}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{179.474}{564.392}{NewPXMI}{10.9091}{63} 
\glyphat{185.474}{564.392}{pxsys}{10.9091}{186} 
\glyphat{189.249}{564.392}{txmiaSTbb}{11.4873}{81} 
\wordat{200.270}{564.392}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\wordat{225.339}{564.392}{zpl-Regular-lf-t1}{10.9090}{5.4545}{0}
\glyphat{234.056}{564.392}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{244.943}{564.392}{NewPXMI}{10.9091}{71} 
\glyphat{253.976}{564.392}{pxsys}{10.9091}{20} 
\wordat{264.961}{564.392}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{282.306}{564.392}{NewPXMI}{10.9091}{63} 
\wordat{288.306}{564.392}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{294.972}{564.392}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{315.961}{564.392}{zpl-Regular-lf-t1}{10.9090}{37.2000}{relation}
\glyphat{231.160}{539.342}{NewPXMI}{10.9091}{63} 
\glyphat{237.558}{543.847}{NewPXMI}{7.9701}{58} 
\glyphat{245.064}{539.342}{pxmiaX}{10.9091}{61} 
\glyphat{255.395}{539.342}{pxsys}{10.9091}{185} 
\glyphat{259.279}{539.342}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{267.897}{539.342}{pxsys}{10.9091}{184} 
\glyphat{277.617}{539.342}{pxsys}{10.9091}{104} 
\glyphat{282.548}{539.342}{NewPXMI}{10.9091}{63} 
\glyphat{288.548}{539.342}{pxsys}{10.9091}{105} 
\glyphat{293.151}{539.342}{pxsys}{10.9091}{186} 
\glyphat{297.326}{543.847}{NewPXMI}{7.9701}{58} 
\glyphat{304.832}{539.342}{pxsys}{10.9091}{50} 
\glyphat{314.236}{539.342}{NewPXMI}{10.9091}{41} 
\glyphat{319.828}{537.706}{NewPXMI}{7.9701}{71} 
\glyphat{324.928}{539.342}{NewPXMI}{10.9091}{22} 
\glyphat{335.335}{539.342}{pxsys}{10.9091}{184} 
\glyphat{345.164}{539.342}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{351.764}{543.847}{NewPXMI}{7.9701}{58} 
\glyphat{356.458}{539.342}{NewPXMI}{10.9091}{22} 
\wordat{79.370}{514.292}{zpl-Regular-lf-t1}{10.9090}{35.7297}{follows}
\wordat{117.904}{514.292}{zpl-Regular-lf-t1}{10.9090}{12.0063}{by}
\wordat{132.714}{514.292}{zpl-Regular-lf-t1}{10.9090}{53.0883}{expansion,}
\wordat{188.629}{514.292}{zpl-Regular-lf-t1}{10.9090}{24.7026}{since}
\wordat{216.124}{514.292}{zpl-Regular-lf-t1}{10.9090}{27.1506}{every}
\wordat{246.079}{514.292}{zpl-Regular-lf-t1}{10.9090}{23.2894}{term}
}
\layer{
\wordat{272.161}{514.292}{zpl-Regular-lf-t1}{10.9090}{25.9043}{other}
\wordat{300.870}{514.292}{zpl-Regular-lf-t1}{10.9090}{22.3102}{than}
\glyphat{326.086}{514.292}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{332.681}{518.252}{NewPXMI}{7.9701}{58} 
\wordat{339.958}{514.292}{zpl-Regular-lf-t1}{10.9090}{41.1153}{contains}
\glyphat{383.874}{514.292}{pxsys}{10.9091}{104} 
\glyphat{388.805}{514.292}{NewPXMI}{10.9091}{63} 
\glyphat{394.805}{514.292}{pxsys}{10.9091}{105} 
\wordat{402.210}{514.292}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{423.849}{514.292}{pxsys}{10.9091}{104} 
\glyphat{428.780}{514.292}{NewPXMI}{10.9091}{63} 
\glyphat{434.780}{514.292}{pxsys}{10.9091}{105} 
\glyphat{439.384}{514.292}{pxsys}{10.9091}{157} 
\glyphat{444.445}{514.292}{NewPXMI}{10.9091}{41} 
\glyphat{450.041}{512.656}{NewPXMI}{7.9701}{71} 
\glyphat{458.056}{514.292}{pxsys}{10.9091}{50} 
\glyphat{467.994}{514.292}{NewPXMI}{10.9091}{22} 
\wordat{475.981}{514.292}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{482.924}{514.292}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\glyphat{496.168}{514.292}{NewPXMI}{10.9091}{29} 
\wordat{504.656}{512.575}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{508.880}{512.575}{NewPXMI}{7.9701}{150} 
\glyphat{511.431}{512.575}{NewPXMI}{7.9701}{58} 
\wordat{79.370}{500.201}{zpl-Regular-lf-t1}{10.9090}{15.0804}{the}
\wordat{97.183}{500.201}{zpl-Regular-lf-t1}{10.9090}{28.9239}{image}
\wordat{128.839}{500.201}{zpl-Regular-lf-t1}{10.9090}{9.4549}{of}
\glyphat{141.356}{500.201}{NewPXMI}{10.9091}{63} 
\glyphat{147.755}{504.161}{NewPXMI}{7.9701}{58} 
\glyphat{152.012}{500.201}{NewPXMI}{10.9091}{41} 
\glyphat{157.368}{498.201}{pxsys}{7.9701}{0} 
\glyphat{162.939}{498.201}{NewPXMI}{7.9701}{71} 
\glyphat{167.323}{498.201}{pxsys}{7.9701}{157} 
\wordat{171.180}{498.201}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{175.881}{500.201}{NewPXMI}{10.9091}{22} 
\wordat{186.600}{500.201}{zpl-Regular-lf-t1}{10.9090}{43.1761}{therefore}
\wordat{232.508}{500.201}{zpl-Regular-lf-t1}{10.9090}{15.9732}{lies}
\wordat{251.214}{500.201}{zpl-Regular-lf-t1}{10.9090}{9.3903}{in}
\wordat{263.336}{500.201}{zpl-Regular-lf-t1}{10.9090}{18.8237}{that}
\wordat{284.892}{500.201}{zpl-Regular-lf-t1}{10.9090}{9.4549}{of}
\glyphat{296.859}{500.201}{NewPXMI}{10.9091}{41} 
\glyphat{302.454}{498.201}{NewPXMI}{7.9701}{71} 
\glyphat{306.838}{498.201}{pxsys}{7.9701}{157} 
\wordat{310.695}{498.201}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{315.397}{500.201}{NewPXMI}{10.9091}{22} 
\wordat{323.382}{500.201}{zpl-Regular-lf-t1}{10.9090}{2.6891}{.}
\wordat{330.029}{500.201}{zpl-Regular-lf-t1}{10.9090}{18.0062}{The}
\wordat{350.768}{500.201}{zpl-Regular-lf-t1}{10.9090}{18.6623}{first}
\wordat{372.162}{500.201}{zpl-Regular-lf-t1}{10.9090}{17.8986}{flag}
\wordat{392.793}{500.201}{zpl-Regular-lf-t1}{10.9090}{50.6088}{coordinate}
\wordat{446.134}{500.201}{zpl-Regular-lf-t1}{10.9090}{35.8402}{already}
\wordat{484.706}{500.201}{zpl-Regular-lf-t1}{10.9090}{31.2043}{ranges}
\wordat{79.370}{486.110}{zpl-Regular-lf-t1}{10.9090}{21.3755}{over}
\glyphat{103.665}{486.110}{NewPXMI}{10.9091}{41} 
\glyphat{109.261}{484.110}{NewPXMI}{7.9701}{71} 
\glyphat{113.645}{484.110}{pxsys}{7.9701}{157} 
\wordat{117.502}{484.110}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{122.203}{486.110}{NewPXMI}{10.9091}{22} 
\wordat{130.189}{486.110}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{136.209}{486.110}{zpl-Regular-lf-t1}{10.9090}{71.7153}{independently}
\wordat{211.062}{486.110}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{223.981}{486.110}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{242.708}{486.110}{zpl-Regular-lf-t1}{10.9090}{37.1206}{second.}
\wordat{284.992}{486.110}{zpl-Regular-lf-t1}{10.9090}{31.3344}{Hence}
\wordat{319.464}{486.110}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{338.191}{486.110}{zpl-Regular-lf-t1}{10.9090}{29.9323}{image}
\wordat{371.250}{486.110}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{384.169}{486.110}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{402.896}{486.110}{zpl-Regular-lf-t1}{10.9090}{19.4839}{row}
\wordat{425.518}{486.110}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{436.601}{486.110}{zpl-Regular-lf-t1}{10.9090}{43.7969}{precisely}
\wordat{483.536}{486.110}{zpl-Regular-lf-t1}{10.9090}{19.4505}{that}
\wordat{506.124}{486.110}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{79.152}{472.019}{NewPXMI}{10.9091}{41} 
\glyphat{84.747}{470.019}{NewPXMI}{7.9701}{71} 
\glyphat{89.131}{470.019}{pxsys}{7.9701}{157} 
\wordat{92.988}{470.019}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{97.690}{472.019}{NewPXMI}{10.9091}{22} 
\wordat{105.675}{472.019}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{112.314}{472.019}{zpl-Regular-lf-t1}{10.9090}{12.8505}{As}
\glyphat{127.683}{472.019}{NewPXMI}{10.9091}{41} 
\glyphat{133.278}{470.019}{NewPXMI}{7.9701}{71} 
\glyphat{137.662}{470.019}{pxsys}{7.9701}{157} 
\wordat{141.519}{470.019}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{148.739}{472.019}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{159.120}{472.019}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{167.202}{472.019}{zpl-Regular-lf-t1}{10.9090}{19.2650}{unit}
\wordat{189.204}{472.019}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{201.274}{472.019}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{219.000}{472.019}{zpl-Regular-lf-t1}{10.9090}{42.2077}{quotient,}
\wordat{263.944}{472.019}{zpl-Regular-lf-t1}{10.9090}{46.4200}{vanishing}
\wordat{313.101}{472.019}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{325.235}{472.019}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{342.972}{472.019}{zpl-Regular-lf-t1}{10.9090}{18.5381}{first}
\glyphat{365.012}{472.019}{NewPXMI}{10.9091}{57} 
\wordat{371.327}{472.019}{zpl-Regular-lf-t1}{10.9090}{27.4543}{layers}
\wordat{401.518}{472.019}{zpl-Regular-lf-t1}{10.9090}{27.8605}{forces}
\wordat{432.116}{472.019}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{449.841}{472.019}{zpl-Regular-lf-t1}{10.9090}{36.5629}{integral}
\wordat{489.141}{472.019}{zpl-Regular-lf-t1}{10.9090}{26.9839}{factor}
\wordat{79.370}{457.928}{zpl-Regular-lf-t1}{10.9090}{9.4189}{in}
}
\layer{
\glyphat{91.303}{457.928}{NewPXMI}{10.9091}{41} 
\glyphat{96.898}{455.928}{NewPXMI}{7.9701}{71} 
\glyphat{101.282}{455.928}{pxsys}{7.9701}{157} 
\wordat{105.139}{455.928}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{109.840}{457.928}{NewPXMI}{10.9091}{22} 
\wordat{120.558}{457.928}{zpl-Regular-lf-t1}{10.9090}{9.3002}{to}
\wordat{132.588}{457.928}{zpl-Regular-lf-t1}{10.9090}{32.4428}{belong}
\wordat{167.760}{457.928}{zpl-Regular-lf-t1}{10.9090}{9.3002}{to}
\glyphat{179.903}{457.928}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{186.657}{461.888}{NewPXMI}{7.9701}{57} 
\glyphat{189.987}{457.928}{NewPXMI}{10.9091}{22} 
\wordat{200.705}{457.928}{zpl-Regular-lf-t1}{10.9090}{11.6414}{by}
\wordat{215.074}{457.928}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{218.707}{457.928}{zpl-Regular-lf-t1}{10.9090}{14.8473}{B.5}
\wordat{233.554}{457.928}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{237.187}{457.928}{zpl-Regular-lf-t1}{10.9090}{2.6973}{.}
\wordat{243.833}{457.928}{zpl-Regular-lf-t1}{10.9090}{32.5507}{Taking}
\wordat{279.124}{457.928}{zpl-Regular-lf-t1}{10.9090}{17.6725}{this}
\wordat{299.526}{457.928}{zpl-Regular-lf-t1}{10.9090}{27.2317}{factor}
\wordat{329.488}{457.928}{zpl-Regular-lf-t1}{10.9090}{9.3002}{to}
\wordat{341.518}{457.928}{zpl-Regular-lf-t1}{10.9090}{11.1343}{be}
\glyphat{355.492}{457.928}{NewPXMI_gnu}{10.9091}{26} 
\glyphat{362.247}{461.888}{NewPXMI}{7.9701}{57} 
\wordat{368.091}{457.928}{zpl-Regular-lf-t1}{10.9090}{31.8171}{attains}
\wordat{402.638}{457.928}{zpl-Regular-lf-t1}{10.9090}{15.1263}{the}
\wordat{420.504}{457.928}{zpl-Regular-lf-t1}{10.9090}{47.6446}{minimum}
\wordat{470.879}{457.928}{zpl-Regular-lf-t1}{10.9090}{45.0229}{valuation}
\glyphat{79.697}{443.837}{NewPXMI}{10.9091}{71} 
\glyphat{85.697}{443.837}{pxsys}{10.9091}{157} 
\wordat{90.977}{443.837}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{99.159}{443.837}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{110.897}{443.837}{zpl-Regular-lf-t1}{10.9090}{23.4109}{layer}
\glyphat{137.799}{443.837}{NewPXMI}{10.9091}{57} 
\wordat{141.377}{443.837}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{148.043}{443.837}{zpl-Regular-lf-t1}{10.9090}{52.4946}{Continuity}
\wordat{203.264}{443.837}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\wordat{230.810}{443.837}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{248.832}{443.837}{zpl-Regular-lf-t1}{10.9090}{24.9382}{same}
\wordat{276.497}{443.837}{zpl-Regular-lf-t1}{10.9090}{24.8073}{pivot}
\wordat{304.032}{443.837}{zpl-Regular-lf-t1}{10.9090}{13.7345}{for}
\wordat{320.493}{443.837}{zpl-Regular-lf-t1}{10.9090}{18.1637}{real}
\wordat{341.384}{443.837}{zpl-Regular-lf-t1}{10.9090}{28.8000}{shifts.}
\wordat{374.123}{443.837}{zpl-Regular-lf-t1}{10.9090}{66.6764}{Consequently}
\glyphat{202.920}{410.694}{NewPXMI}{10.9091}{25} 
\wordat{211.953}{415.199}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{211.487}{407.999}{NewPXMI}{7.9701}{69} 
\glyphat{219.466}{410.694}{pxmiaX}{10.9091}{61} 
\glyphat{229.795}{426.326}{txexs}{11.4873}{185} 
\wordat{243.344}{423.250}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{236.340}{400.575}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{240.325}{400.575}{pxsys}{7.9701}{157} 
\glyphat{244.023}{400.575}{NewPXMI}{7.9701}{41} 
\glyphat{253.460}{418.979}{NewPXMI}{10.9091}{58} 
\glyphat{259.231}{418.979}{NewPXMI}{10.9091}{73} 
\wordat{266.442}{418.979}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{283.776}{418.979}{NewPXMI}{10.9091}{63} 
\wordat{268.620}{403.210}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{292.498}{418.079}{NewPXMI}{10.9091}{51} 
\glyphat{298.607}{418.079}{NewPXMI}{10.9091}{73} 
\glyphat{293.311}{402.765}{NewPXMI}{10.9091}{73} 
\wordat{298.700}{405.918}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{308.222}{410.694}{pxmiaX}{10.9091}{61} 
\wordat{319.746}{414.992}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\wordat{319.746}{406.930}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{326.745}{410.694}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{341.941}{410.694}{pxsys}{10.9091}{185} 
\wordat{345.716}{410.694}{zpl-Regular-lf-t1}{10.9090}{5.4546}{8}
\glyphat{351.389}{410.694}{NewPXMI}{10.9091}{29} 
\glyphat{360.552}{410.694}{pxsys}{10.9091}{186} 
\wordat{366.149}{410.694}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{383.483}{410.694}{NewPXMI}{10.9091}{63} 
\glyphat{389.658}{410.694}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{377.382}{zpl-Regular-lf-t1}{10.9090}{25.3200}{Since}
\glyphat{107.417}{377.382}{pxsys}{10.9091}{107} 
\glyphat{113.101}{377.382}{pxsys}{10.9091}{185} 
\wordat{116.875}{377.382}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{122.657}{377.382}{NewPXMI}{10.9091}{150} 
\glyphat{127.534}{377.382}{NewPXMI}{10.9091}{67} 
\glyphat{131.821}{377.382}{pxsys}{10.9091}{186} 
\glyphat{135.814}{377.382}{NewPXMI}{10.9091}{33} 
\glyphat{141.988}{377.382}{pxsys}{10.9091}{107} 
\wordat{147.668}{381.463}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\wordat{147.668}{373.377}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{155.181}{377.382}{pxmiaX}{10.9091}{61} 
\glyphat{165.730}{377.382}{NewPXMI}{10.9091}{29} 
\glyphat{177.316}{377.382}{pxsys}{10.9091}{184} 
\glyphat{187.145}{377.382}{NewPXMI}{10.9091}{67} 
\wordat{191.435}{381.342}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{195.918}{377.382}{pxsys}{10.9091}{157} 
\glyphat{201.416}{377.382}{NewPXMI}{10.9091}{29} 
\glyphat{213.613}{377.382}{pxsys}{10.9091}{20} 
\wordat{224.598}{377.382}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{230.271}{377.382}{NewPXMI}{10.9091}{29} 
\wordat{239.434}{377.382}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{244.889}{377.382}{zpl-Regular-lf-t1}{10.9090}{54.3819}{subtracting}
\glyphat{302.107}{377.382}{NewPXMI}{10.9091}{70} 
\glyphat{310.385}{375.745}{NewPXMI}{7.9701}{69} 
\glyphat{315.921}{377.382}{NewPXMI}{10.9091}{17} 
\glyphat{321.863}{375.745}{NewPXMI}{7.9701}{33} 
\glyphat{326.872}{377.382}{pxsys}{10.9091}{185} 
}
\layer{
\wordat{330.647}{377.382}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{336.428}{377.382}{NewPXMI}{10.9091}{150} 
\glyphat{341.305}{377.382}{NewPXMI}{10.9091}{67} 
\glyphat{345.592}{377.382}{pxsys}{10.9091}{186} 
\wordat{352.094}{377.382}{zpl-Regular-lf-t1}{10.9090}{29.0510}{leaves}
\wordat{383.872}{377.382}{zpl-Regular-lf-t1}{10.9090}{9.0109}{at}
\wordat{395.610}{377.382}{zpl-Regular-lf-t1}{10.9090}{21.8728}{least}
\glyphat{420.210}{377.382}{pxsys}{10.9091}{185} 
\wordat{423.985}{377.382}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{440.992}{377.382}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{446.447}{377.382}{pxsys}{10.9091}{186} 
\wordat{452.043}{377.382}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{469.388}{377.382}{NewPXMI}{10.9091}{63} 
\wordat{475.388}{377.382}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{92.387}{363.290}{zpl-Regular-lf-t1}{10.9090}{28.2967}{Insert}
\wordat{124.111}{363.290}{zpl-Regular-lf-t1}{10.9090}{25.6484}{these}
\wordat{153.186}{363.290}{zpl-Regular-lf-t1}{10.9090}{36.9314}{bounds}
\wordat{193.545}{363.290}{zpl-Regular-lf-t1}{10.9090}{19.3058}{into}
\wordat{216.279}{363.290}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{219.912}{363.290}{zpl-Regular-lf-t1}{10.9090}{14.8473}{B.3}
\wordat{234.759}{363.290}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{241.819}{363.290}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{264.085}{363.290}{zpl-Regular-lf-t1}{10.9090}{16.7577}{use}
\wordat{284.271}{363.290}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{287.904}{363.290}{zpl-Regular-lf-t1}{10.9090}{14.8473}{B.4}
\wordat{302.751}{363.290}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{309.811}{363.290}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{322.830}{363.290}{zpl-Regular-lf-t1}{10.9090}{14.9328}{get}
\glyphat{340.968}{363.290}{NewPXMI}{10.9091}{44} 
\glyphat{356.317}{363.290}{pxsys}{10.9091}{28} 
\glyphat{367.258}{361.574}{NewPXMI}{7.9701}{51} 
\glyphat{371.721}{361.574}{NewPXMI}{7.9701}{150} 
\glyphat{374.272}{361.574}{NewPXMI}{7.9701}{58} 
\glyphat{382.532}{363.290}{NewPXMI}{10.9091}{41} 
\wordat{391.717}{363.290}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{406.914}{363.290}{pxsys}{10.9091}{185} 
\wordat{410.688}{363.290}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{416.361}{363.290}{NewPXMI}{10.9091}{23} 
\glyphat{423.463}{363.290}{NewPXMI}{10.9091}{29} 
\glyphat{432.627}{363.290}{pxsys}{10.9091}{186} 
\wordat{436.397}{363.290}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{445.221}{363.290}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{465.028}{363.290}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{490.765}{363.290}{zpl-Regular-lf-t1}{10.9090}{25.1366}{good}
\wordat{79.043}{349.199}{zpl-Regular-lf-t1}{10.9090}{28.3202}{prime}
\wordat{109.940}{349.199}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{121.849}{349.199}{zpl-Regular-lf-t1}{10.9090}{17.5117}{this}
\wordat{141.938}{349.199}{zpl-Regular-lf-t1}{10.9090}{26.4814}{range}
\wordat{170.996}{349.199}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{188.561}{349.199}{zpl-Regular-lf-t1}{10.9090}{19.2223}{root}
\wordat{210.360}{349.199}{zpl-Regular-lf-t1}{10.9090}{51.2202}{differences}
\wordat{264.156}{349.199}{zpl-Regular-lf-t1}{10.9090}{14.6893}{are}
\wordat{281.422}{349.199}{zpl-Regular-lf-t1}{10.9090}{23.7980}{units}
\wordat{307.797}{349.199}{zpl-Regular-lf-t1}{10.9090}{8.8307}{at}
\glyphat{319.314}{349.199}{NewPXMI}{10.9091}{69} 
\glyphat{328.347}{349.199}{pxsys}{10.9091}{106} 
\glyphat{334.870}{349.199}{NewPXMI}{10.9091}{63} 
\wordat{343.442}{349.199}{zpl-Regular-lf-t1}{10.9090}{11.5248}{by}
\wordat{357.547}{349.199}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{361.180}{349.199}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.5}
\wordat{374.816}{349.199}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{378.449}{349.199}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{385.013}{349.199}{zpl-Regular-lf-t1}{10.9090}{23.7552}{Thus}
\wordat{411.345}{349.199}{zpl-Regular-lf-t1}{10.9090}{21.4353}{each}
\wordat{435.357}{349.199}{zpl-Regular-lf-t1}{10.9090}{19.1046}{pair}
\glyphat{457.034}{349.199}{pxsys}{10.9091}{185} 
\glyphat{460.918}{349.199}{NewPXMI}{10.9091}{67} 
\glyphat{465.532}{349.199}{NewPXMI}{10.9091}{150} 
\glyphat{470.627}{349.199}{NewPXMI}{10.9091}{63} 
\glyphat{476.627}{349.199}{pxsys}{10.9091}{186} 
\wordat{482.974}{349.199}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{494.884}{349.199}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{498.517}{349.199}{zpl-Regular-lf-t1}{10.9090}{14.8473}{B.1}
\wordat{513.364}{349.199}{zpl-Regular-lf-t1}{10.9090}{3.6328}{)}
\wordat{78.912}{335.108}{zpl-Regular-lf-t1}{10.9090}{21.9173}{with}
\glyphat{103.892}{335.108}{NewPXMI}{10.9091}{63} 
\glyphat{113.154}{335.108}{NewPXMI_gnu}{10.9091}{55} 
\glyphat{123.517}{335.108}{NewPXMI}{10.9091}{41} 
\wordat{133.610}{335.108}{zpl-Regular-lf-t1}{10.9090}{7.6518}{is}
\wordat{143.991}{335.108}{zpl-Regular-lf-t1}{10.9090}{41.3840}{assigned}
\wordat{188.114}{335.108}{zpl-Regular-lf-t1}{10.9090}{9.2143}{to}
\wordat{200.068}{335.108}{zpl-Regular-lf-t1}{10.9090}{33.0258}{exactly}
\wordat{235.823}{335.108}{zpl-Regular-lf-t1}{10.9090}{17.1978}{one}
\wordat{255.761}{335.108}{zpl-Regular-lf-t1}{10.9090}{19.2312}{root}
\wordat{277.732}{335.108}{zpl-Regular-lf-t1}{10.9090}{8.8397}{at}
\wordat{289.300}{335.108}{zpl-Regular-lf-t1}{10.9090}{21.4572}{each}
\glyphat{313.599}{335.108}{NewPXMI}{10.9091}{69} 
\glyphat{322.632}{335.108}{pxsys}{10.9091}{106} 
\glyphat{329.166}{335.108}{NewPXMI}{10.9091}{63} 
\wordat{335.163}{335.108}{zpl-Regular-lf-t1}{10.9090}{2.6754}{,}
\wordat{340.567}{335.108}{zpl-Regular-lf-t1}{10.9090}{9.8885}{as}
\wordat{353.196}{335.108}{zpl-Regular-lf-t1}{10.9090}{9.3427}{in}
\wordat{365.267}{335.108}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{368.900}{335.108}{zpl-Regular-lf-t1}{10.9090}{13.6364}{3.7}
\wordat{382.536}{335.108}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{386.169}{335.108}{zpl-Regular-lf-t1}{10.9090}{2.6754}{.}
\wordat{392.793}{335.108}{zpl-Regular-lf-t1}{10.9090}{46.2640}{Summing}
\wordat{441.797}{335.108}{zpl-Regular-lf-t1}{10.9090}{20.5261}{over}
\wordat{465.063}{335.108}{zpl-Regular-lf-t1}{10.9090}{23.7688}{roots}
\wordat{491.571}{335.108}{zpl-Regular-lf-t1}{10.9090}{24.3360}{gives}
}
\layer{
\wordat{79.043}{321.017}{zpl-Regular-lf-t1}{10.9090}{42.0581}{precisely}
\wordat{123.522}{321.017}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{140.867}{321.017}{NewPXMI}{10.9091}{63} 
\wordat{149.280}{321.017}{zpl-Regular-lf-t1}{10.9090}{13.4599}{for}
\wordat{165.156}{321.017}{zpl-Regular-lf-t1}{10.9090}{17.5117}{this}
\wordat{185.084}{321.017}{zpl-Regular-lf-t1}{10.9090}{21.1253}{pair.}
\wordat{210.036}{321.017}{zpl-Regular-lf-t1}{10.9090}{15.7370}{For}
\wordat{228.190}{321.017}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{245.595}{321.017}{zpl-Regular-lf-t1}{10.9090}{48.7399}{remaining}
\wordat{296.751}{321.017}{zpl-Regular-lf-t1}{10.9090}{24.1508}{good}
\wordat{323.318}{321.017}{zpl-Regular-lf-t1}{10.9090}{32.8532}{primes}
\wordat{358.587}{321.017}{zpl-Regular-lf-t1}{10.9090}{21.9057}{with}
\glyphat{383.123}{321.017}{NewPXMI}{10.9091}{29} 
\glyphat{395.319}{321.017}{pxsys}{10.9091}{20} 
\glyphat{406.632}{321.017}{NewPXMI}{10.9091}{63} 
\glyphat{413.025}{324.977}{NewPXMI}{7.9701}{58} 
\glyphat{420.531}{321.017}{pxsys}{10.9091}{20} 
\wordat{431.516}{321.017}{zpl-Regular-lf-t1}{10.9090}{5.4546}{8}
\glyphat{437.189}{321.017}{NewPXMI}{10.9091}{29} 
\wordat{446.350}{321.017}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{451.503}{321.017}{zpl-Regular-lf-t1}{10.9090}{33.3343}{unique}
\wordat{487.253}{321.017}{zpl-Regular-lf-t1}{10.9090}{28.6516}{lifting}
\wordat{79.370}{306.926}{zpl-Regular-lf-t1}{10.9090}{9.3942}{to}
\wordat{91.500}{306.926}{zpl-Regular-lf-t1}{10.9090}{43.1677}{modulus}
\glyphat{137.729}{306.926}{NewPXMI}{10.9091}{63} 
\glyphat{144.127}{310.886}{NewPXMI}{7.9701}{58} 
\wordat{151.338}{306.926}{zpl-Regular-lf-t1}{10.9090}{24.7934}{gives}
\wordat{178.867}{306.926}{zpl-Regular-lf-t1}{10.9090}{9.0019}{at}
\wordat{190.604}{306.926}{zpl-Regular-lf-t1}{10.9090}{23.5837}{most}
\glyphat{217.248}{306.926}{NewPXMI}{10.9091}{51} 
\wordat{225.765}{306.926}{zpl-Regular-lf-t1}{10.9090}{34.0241}{indices}
\wordat{262.525}{306.926}{zpl-Regular-lf-t1}{10.9090}{16.0748}{per}
\wordat{281.335}{306.926}{zpl-Regular-lf-t1}{10.9090}{31.5939}{prime.}
\wordat{316.885}{306.926}{zpl-Regular-lf-t1}{10.9090}{25.7198}{Their}
\wordat{345.340}{306.926}{zpl-Regular-lf-t1}{10.9090}{59.7766}{contribution}
\wordat{407.852}{306.926}{zpl-Regular-lf-t1}{10.9090}{7.7922}{is}
\wordat{418.380}{306.926}{zpl-Regular-lf-t1}{10.9090}{9.0019}{at}
\wordat{430.117}{306.926}{zpl-Regular-lf-t1}{10.9090}{23.5836}{most}
\glyphat{456.765}{306.926}{NewPXMI}{10.9091}{51} 
\glyphat{462.656}{306.926}{NewPXMI_gnu}{10.9091}{39} 
\glyphat{469.649}{306.926}{pxsys}{10.9091}{185} 
\glyphat{473.205}{306.926}{NewPXMI}{10.9091}{41} 
\glyphat{480.569}{306.926}{pxsys}{10.9091}{186} 
\glyphat{487.387}{306.926}{pxsys}{10.9091}{28} 
\glyphat{501.612}{306.926}{NewPXMI}{10.9091}{51} 
\glyphat{507.176}{306.926}{NewPXMI}{10.9091}{41} 
\wordat{514.545}{306.926}{zpl-Regular-lf-t1}{10.9090}{2.7245}{,}
\wordat{79.043}{292.835}{zpl-Regular-lf-t1}{10.9090}{38.3018}{proving}
\wordat{120.072}{292.835}{zpl-Regular-lf-t1}{10.9090}{43.3855}{Theorem}
\wordat{166.185}{292.835}{zpl-Regular-lf-t1}{10.9090}{14.8473}{B.1}
\wordat{181.032}{292.835}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(508.597,292.835){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{267.785}{zpl-Bold-lf-t1}{10.9090}{18.1855}{B.4.}
\wordat{103.010}{267.785}{zpl-Bold-lf-t1}{10.9090}{64.2219}{Applications}
\wordat{169.959}{267.785}{zpl-Bold-lf-t1}{10.9090}{9.6982}{to}
\wordat{182.385}{267.785}{zpl-Bold-lf-t1}{10.9090}{66.5237}{progressions,}
\wordat{251.636}{267.785}{zpl-Bold-lf-t1}{10.9090}{53.9237}{repetitions}
\wordat{308.287}{267.785}{zpl-Bold-lf-t1}{10.9090}{18.7855}{and}
\wordat{329.799}{267.785}{zpl-Bold-lf-t1}{10.9090}{35.1491}{divisor}
\wordat{367.676}{267.785}{zpl-Bold-lf-t1}{10.9090}{32.7164}{counts}
\wordat{79.370}{249.709}{zpl-Bold-lf-t1}{10.9090}{47.6619}{Corollary}
\wordat{129.759}{249.709}{zpl-Bold-lf-t1}{10.9090}{15.4582}{B.2}
\wordat{147.945}{249.709}{zpl-Regular-lf-t1}{10.9090}{53.1709}{(Assuming}
\wordat{203.843}{249.709}{zpl-Regular-lf-t1}{10.9090}{6.6655}{E}
\wordat{210.508}{249.709}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{214.141}{249.709}{zpl-Bold-lf-t1}{10.9090}{2.7273}{.}
\wordat{221.777}{249.709}{zpl-Italic-lf-t1}{10.9090}{28.2218}{Under}
\wordat{252.727}{249.709}{zpl-Italic-lf-t1}{10.9090}{41.4109}{condition}
\wordat{296.865}{249.709}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{300.497}{249.709}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.1}
\wordat{319.588}{249.709}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{325.948}{249.709}{zpl-Italic-lf-t1}{10.9090}{7.8763}{of}
\wordat{336.552}{249.709}{zpl-Italic-lf-t1}{10.9090}{32.3236}{Section}
\wordat{371.603}{249.709}{zpl-Italic-lf-t1}{10.9090}{10.9091}{14}
\wordat{382.512}{249.709}{zpl-Italic-lf-t1}{10.9090}{2.7273}{,}
\glyphat{193.158}{234.678}{txexs}{11.4873}{213} 
\wordat{187.988}{209.566}{zpl-Regular-lf-t1}{7.9700}{3.9850}{0}
\glyphat{191.973}{209.566}{pxsys}{7.9701}{20} 
\glyphat{197.863}{209.566}{NewPXMI}{7.9701}{67} 
\glyphat{201.163}{209.566}{NewPXMI_gnu}{7.9701}{53} 
\glyphat{206.829}{209.566}{NewPXMI}{7.9701}{29} 
\glyphat{216.979}{222.918}{NewPXMI}{10.9091}{53} 
\glyphat{220.410}{221.201}{NewPXMI}{7.9701}{58} 
\glyphat{224.885}{222.918}{pxsys}{10.9091}{185} 
\glyphat{229.096}{222.918}{NewPXMI}{10.9091}{48} 
\glyphat{236.907}{222.918}{pxsys}{10.9091}{184} 
\glyphat{247.063}{222.918}{NewPXMI}{10.9091}{64} 
\glyphat{252.769}{222.918}{NewPXMI}{10.9091}{67} 
\glyphat{257.056}{222.918}{pxsys}{10.9091}{186} 
\glyphat{263.863}{222.918}{pxmiaX}{10.9091}{61} 
\glyphat{274.412}{222.918}{NewPXMI}{10.9091}{29} 
\glyphat{283.903}{222.918}{NewPXMI_gnu}{10.9091}{16} 
\glyphat{290.062}{221.201}{NewPXMI}{7.9701}{58} 
\glyphat{294.537}{222.918}{pxsys}{10.9091}{185} 
\glyphat{298.748}{222.918}{NewPXMI}{10.9091}{64} 
\glyphat{304.344}{222.918}{pxsys}{10.9091}{186} 
\glyphat{310.541}{222.918}{pxsys}{10.9091}{184} 
\glyphat{320.479}{222.918}{NewPXMI}{10.9091}{36} 
\glyphat{329.696}{221.201}{NewPXMI}{7.9701}{58} 
\glyphat{335.090}{231.678}{txexs}{11.4873}{0} 
}
\layer{
\glyphat{338.906}{222.918}{NewPXMI}{10.9091}{29} 
\wordat{348.070}{227.423}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{352.055}{227.423}{pxsys}{7.9701}{157} 
\glyphat{356.311}{227.423}{NewPXMI}{7.9701}{58} 
\wordat{362.604}{222.918}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{377.800}{222.918}{pxsys}{10.9091}{185} 
\wordat{381.575}{222.918}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{387.248}{222.918}{NewPXMI}{10.9091}{45} 
\glyphat{395.910}{222.918}{pxsys}{10.9091}{186} 
\glyphat{399.914}{231.678}{txexs}{11.4873}{1} 
\glyphat{404.375}{222.918}{NewPXMI}{10.9091}{149} 
\wordat{79.370}{185.966}{zpl-Italic-lf-t1}{10.9090}{9.8340}{In}
\wordat{91.934}{185.966}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{95.567}{185.966}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.5}
\wordat{114.658}{185.966}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{121.020}{185.966}{zpl-Italic-lf-t1}{10.9090}{15.3649}{one}
\wordat{139.117}{185.966}{zpl-Italic-lf-t1}{10.9090}{15.5640}{can}
\wordat{157.413}{185.966}{zpl-Italic-lf-t1}{10.9090}{30.6523}{replace}
\wordat{190.798}{185.966}{zpl-Italic-lf-t1}{10.9090}{13.2410}{the}
\wordat{206.771}{185.966}{zpl-Italic-lf-t1}{10.9090}{29.7010}{second}
\wordat{239.205}{185.966}{zpl-Italic-lf-t1}{10.9090}{20.6746}{term}
\wordat{262.611}{185.966}{zpl-Italic-lf-t1}{10.9090}{10.6525}{by}
\wordat{275.991}{185.966}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{291.187}{185.966}{pxsys}{10.9091}{185} 
\wordat{294.962}{185.966}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{300.635}{185.966}{NewPXMI}{10.9091}{45} 
\glyphat{309.296}{185.966}{pxsys}{10.9091}{186} 
\glyphat{313.071}{185.966}{pxsys}{10.9091}{157} 
\glyphat{318.351}{185.966}{pxsys}{10.9091}{185} 
\glyphat{322.344}{185.966}{NewPXMI}{10.9091}{29} 
\wordat{331.507}{189.926}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{335.492}{189.926}{pxsys}{7.9701}{0} 
\wordat{340.824}{189.926}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{344.809}{189.926}{pxsys}{7.9701}{157} 
\glyphat{349.065}{189.926}{NewPXMI}{7.9701}{58} 
\wordat{355.359}{185.966}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{372.595}{185.966}{NewPXMI}{10.9091}{29} 
\glyphat{381.759}{185.966}{pxsys}{10.9091}{186} 
\wordat{385.530}{185.966}{zpl-Italic-lf-t1}{10.9090}{2.7654}{.}
\wordat{392.245}{185.966}{zpl-Italic-lf-t1}{10.9090}{16.5927}{The}
\wordat{411.570}{185.966}{zpl-Italic-lf-t1}{10.9090}{40.4531}{exponent}
\wordat{454.744}{185.966}{zpl-Italic-lf-t1}{10.9090}{7.9866}{of}
\glyphat{465.684}{185.966}{NewPXMI}{10.9091}{32} 
\wordat{476.192}{185.966}{zpl-Italic-lf-t1}{10.9090}{9.2256}{in}
\wordat{488.147}{185.966}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{491.780}{185.966}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.6}
\wordat{510.871}{185.966}{zpl-Regular-lf-t1}{10.9090}{3.6328}{)}
\wordat{514.504}{185.966}{zpl-Italic-lf-t1}{10.9090}{2.7654}{,}
\wordat{79.010}{171.875}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{82.643}{171.875}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.7}
\wordat{101.734}{171.875}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{108.102}{171.875}{zpl-Italic-lf-t1}{10.9090}{16.1673}{and}
\wordat{127.004}{171.875}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{130.637}{171.875}{zpl-Regular-lf-t1}{10.9090}{19.0909}{15.4}
\wordat{149.728}{171.875}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{156.095}{171.875}{zpl-Italic-lf-t1}{10.9090}{15.1649}{can}
\wordat{173.998}{171.875}{zpl-Italic-lf-t1}{10.9090}{9.1830}{be}
\wordat{185.918}{171.875}{zpl-Italic-lf-t1}{10.9090}{35.2447}{replaced}
\wordat{223.901}{171.875}{zpl-Italic-lf-t1}{10.9090}{10.3794}{by}
\glyphat{237.561}{171.875}{NewPXMI}{10.9091}{58} 
\glyphat{243.005}{171.875}{pxsys}{10.9091}{157} 
\glyphat{248.285}{171.875}{pxsys}{10.9091}{185} 
\glyphat{252.605}{171.875}{NewPXMI}{10.9091}{58} 
\glyphat{260.481}{171.875}{pxsys}{10.9091}{0} 
\wordat{270.201}{171.875}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{275.656}{171.875}{pxsys}{10.9091}{186} 
\wordat{279.432}{171.875}{zpl-Italic-lf-t1}{10.9090}{2.6945}{,}
\wordat{284.864}{171.875}{zpl-Italic-lf-t1}{10.9090}{16.1673}{and}
\wordat{303.769}{171.875}{zpl-Italic-lf-t1}{10.9090}{12.8907}{the}
\wordat{319.398}{171.875}{zpl-Italic-lf-t1}{10.9090}{39.4159}{exponent}
\wordat{361.549}{171.875}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{367.004}{171.875}{pxsys}{10.9091}{157} 
\glyphat{372.829}{171.875}{NewPXMI}{10.9091}{58} 
\wordat{381.008}{171.875}{zpl-Italic-lf-t1}{10.9090}{8.9890}{in}
\wordat{392.735}{171.875}{zpl-Italic-lf-t1}{10.9090}{12.8907}{the}
\wordat{408.363}{171.875}{zpl-Italic-lf-t1}{10.9090}{54.8718}{denominator}
\wordat{465.973}{171.875}{zpl-Italic-lf-t1}{10.9090}{7.7819}{of}
\wordat{476.492}{171.875}{zpl-Italic-lf-t1}{10.9090}{12.8907}{the}
\wordat{492.120}{171.875}{zpl-Italic-lf-t1}{10.9090}{23.7874}{lower}
\wordat{79.370}{157.784}{zpl-Italic-lf-t1}{10.9090}{27.4800}{bound}
\wordat{109.577}{157.784}{zpl-Italic-lf-t1}{10.9090}{9.0982}{in}
\wordat{121.403}{157.784}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{125.035}{157.784}{zpl-Regular-lf-t1}{10.9090}{19.0909}{15.2}
\wordat{144.126}{157.784}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{150.486}{157.784}{zpl-Italic-lf-t1}{10.9090}{10.5055}{by}
\wordat{163.719}{157.784}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{169.174}{157.784}{pxsys}{10.9091}{157} 
\glyphat{174.454}{157.784}{pxsys}{10.9091}{185} 
\glyphat{178.774}{157.784}{NewPXMI}{10.9091}{58} 
\glyphat{186.639}{157.784}{pxsys}{10.9091}{0} 
\wordat{196.359}{157.784}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{201.814}{157.784}{pxsys}{10.9091}{186} 
\wordat{205.588}{157.784}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\wordat{79.370}{128.749}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.963}{128.749}{zpl-Regular-lf-t1}{10.9090}{44.5245}{Consider}
\glyphat{158.418}{128.749}{NewPXMI}{10.9091}{22} 
\glyphat{166.802}{127.032}{NewPXMI}{7.9701}{58} 
\glyphat{171.277}{128.749}{pxsys}{10.9091}{185} 
\glyphat{174.833}{128.749}{NewPXMI}{10.9091}{46} 
\wordat{182.633}{128.749}{zpl-Regular-lf-t1}{10.9090}{2.7273}{;}
}
\layer{
\glyphat{187.401}{128.749}{NewPXMI}{10.9091}{45} 
\glyphat{196.062}{128.749}{pxsys}{10.9091}{186} 
\wordat{202.547}{128.749}{zpl-Regular-lf-t1}{10.9090}{38.8555}{without}
\wordat{244.116}{128.749}{zpl-Regular-lf-t1}{10.9090}{17.6797}{any}
\wordat{264.509}{128.749}{zpl-Regular-lf-t1}{10.9090}{56.5131}{coprimality}
\wordat{323.735}{128.749}{zpl-Regular-lf-t1}{10.9090}{59.4579}{assumption.}
\wordat{387.119}{128.749}{zpl-Regular-lf-t1}{10.9090}{16.2348}{For}
\glyphat{405.853}{128.749}{NewPXMI}{10.9091}{46} 
\glyphat{416.686}{128.749}{pxsys}{10.9091}{21} 
\wordat{427.671}{128.749}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{435.834}{128.749}{zpl-Regular-lf-t1}{10.9090}{31.4109}{divide}
\wordat{469.958}{128.749}{zpl-Regular-lf-t1}{10.9090}{15.4628}{the}
\wordat{488.134}{128.749}{zpl-Regular-lf-t1}{10.9090}{27.9919}{linear}
\wordat{79.043}{114.658}{zpl-Regular-lf-t1}{10.9090}{54.1067}{polynomial}
\glyphat{135.996}{114.658}{NewPXMI}{10.9091}{48} 
\glyphat{141.385}{118.618}{pxsys}{7.9701}{48} 
\glyphat{146.103}{114.658}{pxsys}{10.9091}{184} 
\glyphat{155.550}{114.658}{NewPXMI}{10.9091}{64} 
\glyphat{161.143}{118.618}{pxsys}{7.9701}{48} 
\glyphat{164.151}{114.658}{pxsys}{10.9091}{185} 
\glyphat{168.035}{114.658}{NewPXMI}{10.9091}{67} 
\glyphat{174.035}{114.658}{pxsys}{10.9091}{0} 
\wordat{183.035}{114.658}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{188.489}{114.658}{pxsys}{10.9091}{186} 
\wordat{194.672}{114.658}{zpl-Regular-lf-t1}{10.9090}{11.5248}{by}
\glyphat{208.607}{114.658}{pxsys}{10.9091}{185} 
\glyphat{212.818}{114.658}{NewPXMI}{10.9091}{48} 
\glyphat{218.207}{118.618}{pxsys}{7.9701}{48} 
\glyphat{221.543}{114.658}{NewPXMI}{10.9091}{150} 
\glyphat{226.747}{114.658}{NewPXMI}{10.9091}{64} 
\glyphat{232.339}{118.618}{pxsys}{7.9701}{48} 
\glyphat{235.348}{114.658}{pxsys}{10.9091}{186} 
\wordat{241.527}{114.658}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{262.032}{114.658}{zpl-Regular-lf-t1}{10.9090}{26.9839}{apply}
\wordat{291.411}{114.658}{zpl-Regular-lf-t1}{10.9090}{42.5178}{Theorem}
\wordat{336.334}{114.658}{zpl-Regular-lf-t1}{10.9090}{14.5504}{B.1}
\wordat{350.884}{114.658}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{357.395}{114.658}{zpl-Regular-lf-t1}{10.9090}{8.3175}{A}
\wordat{368.118}{114.658}{zpl-Regular-lf-t1}{10.9090}{28.3202}{prime}
\glyphat{399.168}{114.658}{NewPXMI}{10.9091}{63} 
\put(408.195,114.658){\scalebox{0.9998}{$\nmid$}}
\glyphat{416.443}{114.658}{NewPXMI}{10.9091}{64} 
\glyphat{422.039}{118.618}{pxsys}{7.9701}{48} 
\wordat{427.453}{114.658}{zpl-Regular-lf-t1}{10.9090}{34.9807}{divides}
\wordat{464.839}{114.658}{zpl-Regular-lf-t1}{10.9090}{33.6656}{neither}
\wordat{500.910}{114.658}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{79.370}{100.567}{zpl-Regular-lf-t1}{10.9090}{35.1197}{content}
\wordat{116.842}{100.567}{zpl-Regular-lf-t1}{10.9090}{16.2823}{nor}
\wordat{135.465}{100.567}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{152.806}{100.567}{zpl-Regular-lf-t1}{10.9090}{20.1524}{new}
\wordat{175.300}{100.567}{zpl-Regular-lf-t1}{10.9090}{35.3869}{leading}
\wordat{213.039}{100.567}{zpl-Regular-lf-t1}{10.9090}{50.6535}{coefficient,}
\wordat{266.119}{100.567}{zpl-Regular-lf-t1}{10.9090}{27.4329}{hence}
\wordat{295.893}{100.567}{zpl-Regular-lf-t1}{10.9090}{6.5963}{it}
\wordat{304.841}{100.567}{zpl-Regular-lf-t1}{10.9090}{37.9955}{remains}
\wordat{345.178}{100.567}{zpl-Regular-lf-t1}{10.9090}{24.1508}{good}
\wordat{371.681}{100.567}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{392.122}{100.567}{zpl-Regular-lf-t1}{10.9090}{11.1292}{its}
\wordat{405.603}{100.567}{zpl-Regular-lf-t1}{10.9090}{44.6132}{valuation}
\wordat{452.569}{100.567}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{462.554}{100.567}{zpl-Regular-lf-t1}{10.9090}{55.2614}{unchanged.}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(252.915,413.328){\rule{36.865bp}{0.644bp}}
\put(292.171,413.328){\rule{11.825bp}{0.644bp}}
\put(319.746,413.328){\rule{3.985bp}{0.644bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(217.711,454.564){\hyperlink{sheet44}{\linkarea{\rule{16.839bp}{12.334bp}}}}
\put(218.915,359.927){\hyperlink{sheet43}{\linkarea{\rule{16.840bp}{12.334bp}}}}
\put(286.907,359.927){\hyperlink{sheet44}{\linkarea{\rule{16.840bp}{12.334bp}}}}
\put(360.184,345.836){\hyperlink{sheet8}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(497.520,345.836){\hyperlink{sheet42}{\linkarea{\rule{16.840bp}{12.334bp}}}}
\put(367.904,331.745){\hyperlink{sheet9}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(165.188,288.763){\hyperlink{sheet42}{\linkarea{\rule{16.840bp}{13.043bp}}}}
\put(299.501,246.346){\hyperlink{sheet35}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(370.606,245.636){\hyperlink{sheet35}{\linkarea{\rule{12.901bp}{13.044bp}}}}
\put(94.571,182.603){\hyperlink{sheet37}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(490.784,182.603){\hyperlink{sheet37}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(81.647,168.512){\hyperlink{sheet37}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(129.640,168.512){\hyperlink{sheet39}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(124.039,154.420){\hyperlink{sheet38}{\linkarea{\rule{21.084bp}{12.335bp}}}}
\put(335.343,110.585){\hyperlink{sheet42}{\linkarea{\rule{16.543bp}{13.349bp}}}}
}}
\finishsheet
\startsheet{46}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{46}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{79.032}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{100.385}{751.561}{zpl-Regular-lf-t1}{10.9090}{54.6572}{coefficients}
\wordat{157.769}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.2889}{are}
\wordat{175.784}{751.561}{zpl-Regular-lf-t1}{10.9090}{44.3422}{bounded}
\wordat{222.852}{751.561}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\glyphat{237.809}{751.561}{NewPXMI}{10.9091}{45} 
\wordat{249.197}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{270.544}{751.561}{NewPXMI}{10.9091}{46} 
\glyphat{281.377}{751.561}{pxsys}{10.9091}{20} 
\glyphat{292.580}{751.561}{NewPXMI}{10.9091}{45} 
\wordat{301.237}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{306.745}{751.561}{zpl-Regular-lf-t1}{10.9090}{10.7935}{so}
\glyphat{320.483}{751.561}{NewPXMI}{10.9091}{22} 
\glyphat{328.867}{749.844}{NewPXMI}{7.9701}{58} 
\glyphat{333.342}{751.561}{pxsys}{10.9091}{185} 
\glyphat{336.898}{751.561}{NewPXMI}{10.9091}{46} 
\wordat{344.698}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7273}{;}
\glyphat{349.466}{751.561}{NewPXMI}{10.9091}{45} 
\glyphat{358.128}{751.561}{pxsys}{10.9091}{186} 
\glyphat{364.924}{751.561}{pxsys}{10.9091}{28} 
\glyphat{376.029}{749.844}{NewPXMI}{7.9701}{58} 
\glyphat{383.316}{751.561}{NewPXMI}{10.9091}{46} 
\wordat{391.116}{755.521}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{395.101}{755.521}{pxsys}{7.9701}{157} 
\glyphat{399.357}{755.521}{NewPXMI}{7.9701}{58} 
\wordat{405.651}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{420.847}{751.561}{pxsys}{10.9091}{185} 
\wordat{424.622}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{430.295}{751.561}{NewPXMI}{10.9091}{45} 
\glyphat{438.956}{751.561}{pxsys}{10.9091}{186} 
\wordat{442.731}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{449.452}{751.561}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\glyphat{468.343}{751.561}{NewPXMI}{10.9091}{46} 
\glyphat{479.176}{751.561}{pxmiaX}{10.9091}{61} 
\wordat{489.507}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{497.682}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.2265}{this}
\wordat{79.370}{737.470}{zpl-Regular-lf-t1}{10.9090}{35.0182}{follows}
\wordat{117.115}{737.470}{zpl-Regular-lf-t1}{10.9090}{23.5309}{from}
\wordat{143.374}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{161.396}{737.470}{zpl-Regular-lf-t1}{10.9090}{38.4655}{product}
\wordat{202.588}{737.470}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{214.905}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{232.927}{737.470}{zpl-Regular-lf-t1}{10.9090}{28.8982}{prime}
\wordat{264.552}{737.470}{zpl-Regular-lf-t1}{10.9090}{34.8872}{factors.}
\wordat{303.377}{737.470}{zpl-Regular-lf-t1}{10.9090}{24.2400}{Thus}
\wordat{330.345}{737.470}{zpl-Regular-lf-t1}{10.9090}{9.5237}{in}
\wordat{342.596}{737.470}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{346.228}{737.470}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.4}
\wordat{365.319}{737.470}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{371.679}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{389.701}{737.470}{zpl-Regular-lf-t1}{10.9090}{22.8327}{term}
\wordat{415.261}{737.470}{zpl-Regular-lf-t1}{10.9090}{22.2873}{after}
\wordat{440.276}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{445.948}{737.470}{NewPXMI}{10.9091}{47} 
\wordat{456.388}{737.470}{zpl-Regular-lf-t1}{10.9090}{37.8873}{satisfies}
\wordat{120.095}{713.313}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{110.349}{698.444}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{127.585}{698.444}{NewPXMI}{10.9091}{47} 
\glyphat{143.610}{717.688}{txexs}{11.4873}{213} 
\glyphat{143.401}{692.405}{NewPXMI}{7.9701}{49} 
\glyphat{147.490}{692.405}{pxsys}{7.9701}{20} 
\glyphat{153.459}{692.405}{NewPXMI}{7.9701}{47} 
\glyphat{138.308}{684.455}{pxsys}{7.9701}{185} 
\glyphat{141.145}{684.455}{NewPXMI}{7.9701}{49} 
\glyphat{145.473}{684.455}{NewPXMI}{7.9701}{150} 
\glyphat{147.944}{684.455}{NewPXMI}{7.9701}{64} 
\glyphat{152.033}{684.455}{pxsys}{7.9701}{186} 
\glyphat{154.790}{684.455}{pxmiaX}{7.9701}{61} 
\wordat{160.122}{684.455}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{166.144}{705.928}{NewPXMI}{10.9091}{22} 
\glyphat{174.528}{704.211}{NewPXMI}{7.9701}{58} 
\glyphat{179.003}{705.928}{pxsys}{10.9091}{185} 
\glyphat{182.996}{705.928}{NewPXMI}{10.9091}{29} 
\glyphat{191.563}{704.211}{NewPXMI}{7.9701}{49} 
\wordat{196.150}{705.928}{zpl-Regular-lf-t1}{10.9090}{2.7273}{;}
\glyphat{200.917}{705.928}{NewPXMI}{10.9091}{45} 
\glyphat{209.579}{705.928}{pxsys}{10.9091}{186} 
\glyphat{216.376}{705.928}{pxsys}{10.9091}{28} 
\glyphat{227.480}{704.211}{NewPXMI}{7.9701}{58} 
\glyphat{235.204}{705.928}{NewPXMI}{10.9091}{29} 
\wordat{244.367}{710.433}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{248.352}{710.433}{pxsys}{7.9701}{157} 
\glyphat{252.608}{710.433}{NewPXMI}{7.9701}{58} 
\wordat{258.902}{705.928}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{274.098}{705.928}{pxsys}{10.9091}{185} 
\wordat{277.873}{705.928}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{283.546}{705.928}{NewPXMI}{10.9091}{45} 
\glyphat{292.207}{705.928}{pxsys}{10.9091}{186} 
\glyphat{297.177}{722.204}{txexs}{11.4873}{205} 
\glyphat{306.541}{711.627}{NewPXMI}{7.9701}{49} 
\glyphat{310.630}{711.627}{pxsys}{7.9701}{20} 
\glyphat{316.599}{711.627}{NewPXMI}{7.9701}{47} 
\wordat{324.550}{714.158}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
}
\layer{
\glyphat{330.005}{714.158}{pxsys}{10.9091}{157} 
\glyphat{335.394}{714.158}{NewPXMI}{10.9091}{49} 
\wordat{306.611}{698.444}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{323.847}{698.444}{NewPXMI}{10.9091}{47} 
\glyphat{345.216}{705.928}{pxsys}{10.9091}{28} 
\glyphat{356.316}{704.211}{NewPXMI}{7.9701}{58} 
\glyphat{364.040}{705.928}{NewPXMI}{10.9091}{29} 
\wordat{373.203}{710.433}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{377.188}{710.433}{pxsys}{7.9701}{157} 
\glyphat{381.444}{710.433}{NewPXMI}{7.9701}{58} 
\wordat{387.738}{705.928}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{402.934}{705.928}{pxsys}{10.9091}{185} 
\wordat{406.709}{705.928}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{412.382}{705.928}{NewPXMI}{10.9091}{45} 
\glyphat{421.043}{705.928}{pxsys}{10.9091}{186} 
\glyphat{446.636}{705.928}{pxsys}{10.9091}{185} 
\glyphat{450.629}{705.928}{NewPXMI}{10.9091}{29} 
\glyphat{462.825}{705.928}{pxsys}{10.9091}{21} 
\wordat{473.811}{705.928}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{479.265}{705.928}{pxsys}{10.9091}{186} 
\glyphat{483.214}{705.928}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{661.144}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{101.042}{661.144}{zpl-Regular-lf-t1}{10.9090}{20.5521}{case}
\glyphat{125.206}{661.144}{NewPXMI}{10.9091}{29} 
\glyphat{138.319}{661.144}{pxmiaX}{10.9091}{61} 
\wordat{149.566}{661.144}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{158.407}{661.144}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{169.746}{661.144}{zpl-Regular-lf-t1}{10.9090}{55.5585}{immediate.}
\wordat{231.235}{661.144}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{244.844}{661.144}{zpl-Regular-lf-t1}{10.9090}{35.5294}{Section}
\wordat{283.767}{661.144}{zpl-Regular-lf-t1}{10.9090}{19.4727}{14.1}
\wordat{303.240}{661.144}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{309.571}{661.144}{zpl-Regular-lf-t1}{10.9090}{16.7577}{use}
\wordat{329.711}{661.144}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{348.706}{661.144}{zpl-Regular-lf-t1}{10.9090}{20.9749}{new}
\wordat{373.063}{661.144}{zpl-Regular-lf-t1}{10.9090}{41.1041}{estimate}
\wordat{417.550}{661.144}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{434.953}{661.144}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{453.936}{661.144}{zpl-Regular-lf-t1}{10.9090}{24.3910}{large}
\wordat{481.710}{661.144}{zpl-Regular-lf-t1}{10.9090}{34.1941}{primes}
\wordat{79.370}{647.053}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{101.068}{647.053}{zpl-Regular-lf-t1}{10.9090}{31.6905}{divide}
\wordat{135.618}{647.053}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\glyphat{150.497}{647.053}{pxsys}{10.9091}{185} 
\wordat{154.272}{647.053}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{171.508}{647.053}{NewPXMI}{10.9091}{29} 
\glyphat{180.672}{647.053}{pxsys}{10.9091}{186} 
\glyphat{184.446}{647.053}{pxsys}{10.9091}{157} 
\glyphat{190.272}{647.053}{NewPXMI}{10.9091}{58} 
\wordat{195.711}{647.053}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{202.832}{647.053}{zpl-Regular-lf-t1}{10.9090}{7.4553}{If}
\wordat{213.147}{647.053}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{221.571}{647.053}{zpl-Regular-lf-t1}{10.9090}{29.1869}{single}
\wordat{253.628}{647.053}{zpl-Regular-lf-t1}{10.9090}{58.4516}{progression}
\wordat{314.951}{647.053}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\wordat{334.568}{647.053}{zpl-Regular-lf-t1}{10.9090}{12.5516}{no}
\glyphat{350.523}{647.053}{NewPXMI}{10.9091}{58} 
\wordat{355.967}{647.053}{zpl-Regular-lf-t1}{10.9090}{22.4659}{-free}
\wordat{381.293}{647.053}{zpl-Regular-lf-t1}{10.9090}{23.2894}{term}
\wordat{407.442}{647.053}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\glyphat{429.361}{647.053}{NewPXMI}{10.9091}{29} 
\glyphat{441.743}{647.053}{pxsys}{10.9091}{21} 
\wordat{452.914}{647.053}{zpl-Regular-lf-t1}{10.9090}{10.9091}{64}
\wordat{463.821}{647.053}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{469.496}{647.053}{zpl-Regular-lf-t1}{10.9090}{18.2265}{this}
\wordat{490.582}{647.053}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\glyphat{79.588}{632.962}{NewPXMI}{10.9091}{29} 
\wordat{88.752}{636.922}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{92.737}{636.922}{pxsys}{7.9701}{0} 
\wordat{98.069}{636.922}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{102.054}{636.922}{pxsys}{7.9701}{157} 
\glyphat{106.310}{636.922}{NewPXMI}{7.9701}{58} 
\wordat{112.603}{632.962}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{129.839}{632.962}{NewPXMI}{10.9091}{29} 
\glyphat{142.036}{632.962}{pxsys}{10.9091}{28} 
\glyphat{153.138}{631.245}{NewPXMI}{7.9701}{58} 
\wordat{160.651}{632.962}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{175.847}{632.962}{pxsys}{10.9091}{185} 
\wordat{179.622}{632.962}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{185.295}{632.962}{NewPXMI}{10.9091}{45} 
\glyphat{193.956}{632.962}{pxsys}{10.9091}{186} 
\wordat{200.463}{632.962}{zpl-Regular-lf-t1}{10.9090}{11.7591}{by}
\wordat{214.958}{632.962}{zpl-Regular-lf-t1}{10.9090}{15.2793}{the}
\wordat{232.961}{632.962}{zpl-Regular-lf-t1}{10.9090}{42.8299}{counting}
\wordat{278.527}{632.962}{zpl-Regular-lf-t1}{10.9090}{47.0148}{argument}
\wordat{328.277}{632.962}{zpl-Regular-lf-t1}{10.9090}{13.7208}{for}
\wordat{344.729}{632.962}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{348.362}{632.962}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.6}
\wordat{367.453}{632.962}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{371.085}{632.962}{zpl-Regular-lf-t1}{10.9090}{2.7245}{.}
\wordat{377.766}{632.962}{zpl-Regular-lf-t1}{10.9090}{16.0421}{For}
\glyphat{396.757}{632.962}{NewPXMI}{10.9091}{29} 
\glyphat{408.953}{632.962}{pxsys}{10.9091}{20} 
\wordat{419.950}{632.962}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{435.146}{632.962}{pxsys}{10.9091}{185} 
\wordat{438.921}{632.962}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{444.593}{632.962}{NewPXMI}{10.9091}{45} 
\glyphat{453.255}{632.962}{pxsys}{10.9091}{186} 
\wordat{459.761}{632.962}{zpl-Regular-lf-t1}{10.9090}{15.2793}{the}
\wordat{477.776}{632.962}{zpl-Regular-lf-t1}{10.9090}{38.1328}{claimed}
}
\layer{
\wordat{79.370}{618.871}{zpl-Regular-lf-t1}{10.9090}{18.2531}{gap}
\wordat{100.347}{618.871}{zpl-Regular-lf-t1}{10.9090}{32.1819}{bound}
\wordat{135.252}{618.871}{zpl-Regular-lf-t1}{10.9090}{35.6947}{follows}
\wordat{173.659}{618.871}{zpl-Regular-lf-t1}{10.9090}{37.4510}{directly}
\wordat{209.965}{618.871}{zpl-Regular-lf-t1}{10.9090}{2.7791}{,}
\wordat{215.457}{618.871}{zpl-Regular-lf-t1}{10.9090}{18.8200}{and}
\wordat{237.000}{618.871}{zpl-Regular-lf-t1}{10.9090}{48.6452}{otherwise}
\wordat{288.362}{618.871}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{305.598}{618.871}{NewPXMI}{10.9091}{29} 
\glyphat{318.013}{618.871}{NewPXMI_gnu}{10.9091}{55} 
\wordat{328.584}{618.871}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{345.602}{618.871}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{360.798}{618.871}{pxsys}{10.9091}{185} 
\wordat{364.573}{618.871}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{370.246}{618.871}{NewPXMI}{10.9091}{45} 
\glyphat{378.908}{618.871}{pxsys}{10.9091}{186} 
\wordat{382.680}{618.871}{zpl-Regular-lf-t1}{10.9090}{2.7791}{.}
\wordat{389.394}{618.871}{zpl-Regular-lf-t1}{10.9090}{33.5714}{Taking}
\glyphat{425.899}{618.871}{NewPXMI}{10.9091}{29} 
\glyphat{438.095}{618.871}{pxmiaX}{10.9091}{61} 
\glyphat{448.426}{618.871}{pxsys}{10.9091}{100} 
\glyphat{453.554}{618.871}{NewPXMI}{10.9091}{24} 
\glyphat{461.703}{618.871}{NewPXMI}{10.9091}{32} 
\glyphat{469.481}{618.871}{pxsys}{10.9091}{185} 
\glyphat{473.692}{618.871}{NewPXMI}{10.9091}{64} 
\glyphat{479.288}{618.871}{pxsys}{10.9091}{186} 
\glyphat{483.456}{622.831}{NewPXMI}{7.9701}{58} 
\glyphat{487.433}{622.831}{pxsys}{7.9701}{157} 
\glyphat{491.291}{622.831}{pxsys}{7.9701}{185} 
\glyphat{494.447}{622.831}{NewPXMI}{7.9701}{58} 
\glyphat{498.424}{622.831}{pxsys}{7.9701}{0} 
\wordat{503.756}{622.831}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{507.741}{622.831}{pxsys}{7.9701}{186} 
\glyphat{510.996}{618.871}{pxsys}{10.9091}{101} 
\wordat{79.370}{604.780}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{91.077}{604.780}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{108.439}{604.780}{zpl-Regular-lf-t1}{10.9090}{25.8827}{proof}
\wordat{136.684}{604.780}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{148.543}{604.780}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{152.176}{604.780}{zpl-Regular-lf-t1}{10.9090}{19.0909}{14.7}
\wordat{171.267}{604.780}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{177.269}{604.780}{zpl-Regular-lf-t1}{10.9090}{24.3112}{gives}
\wordat{203.954}{604.780}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{221.316}{604.780}{zpl-Regular-lf-t1}{10.9090}{30.9502}{bound}
\wordat{254.639}{604.780}{zpl-Regular-lf-t1}{10.9090}{13.4492}{for}
\wordat{270.462}{604.780}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{287.824}{604.780}{zpl-Regular-lf-t1}{10.9090}{21.4353}{least}
\wordat{311.622}{604.780}{zpl-Regular-lf-t1}{10.9090}{69.8116}{representative.}
\wordat{385.261}{604.780}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\wordat{403.360}{604.780}{zpl-Regular-lf-t1}{10.9090}{53.3476}{repetitions,}
\wordat{459.146}{604.780}{zpl-Regular-lf-t1}{10.9090}{26.0645}{every}
\wordat{487.583}{604.780}{zpl-Regular-lf-t1}{10.9090}{28.3203}{prime}
\glyphat{79.697}{590.689}{NewPXMI}{10.9091}{63} 
\wordat{88.427}{590.689}{zpl-Regular-lf-t1}{10.9090}{22.0067}{with}
\glyphat{113.494}{590.689}{NewPXMI}{10.9091}{63} 
\glyphat{119.892}{594.649}{NewPXMI}{7.9701}{58} 
\put(127.402,590.689){\scalebox{0.9998}{$\nmid$}}
\glyphat{135.541}{590.689}{NewPXMI}{10.9091}{51} 
\wordat{144.053}{590.689}{zpl-Regular-lf-t1}{10.9090}{20.8140}{now}
\wordat{167.596}{590.689}{zpl-Regular-lf-t1}{10.9090}{24.4352}{gives}
\glyphat{194.981}{590.689}{NewPXMI}{10.9091}{33} 
\glyphat{204.188}{590.689}{pxsys}{10.9091}{28} 
\glyphat{215.290}{588.972}{NewPXMI}{7.9701}{58} 
\glyphat{223.126}{590.689}{NewPXMI}{10.9091}{63} 
\glyphat{229.525}{594.649}{NewPXMI}{7.9701}{58} 
\glyphat{234.218}{590.689}{NewPXMI}{10.9091}{32} 
\glyphat{241.996}{590.689}{pxsys}{10.9091}{185} 
\glyphat{245.989}{590.689}{NewPXMI}{10.9091}{45} 
\glyphat{254.651}{590.689}{pxsys}{10.9091}{186} 
\glyphat{258.824}{594.649}{NewPXMI}{7.9701}{58} 
\glyphat{262.801}{594.649}{pxsys}{7.9701}{157} 
\glyphat{266.659}{594.649}{pxsys}{7.9701}{185} 
\glyphat{269.815}{594.649}{NewPXMI}{7.9701}{58} 
\glyphat{273.792}{594.649}{pxsys}{7.9701}{0} 
\wordat{279.124}{594.649}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{283.109}{594.649}{pxsys}{7.9701}{186} 
\wordat{286.365}{590.689}{zpl-Regular-lf-t1}{10.9090}{2.6864}{.}
\wordat{292.995}{590.689}{zpl-Regular-lf-t1}{10.9090}{45.5178}{Choosing}
\glyphat{341.573}{590.689}{NewPXMI}{10.9091}{63} 
\glyphat{350.606}{590.689}{pxsys}{10.9091}{28} 
\wordat{364.504}{590.689}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{379.700}{590.689}{pxsys}{10.9091}{185} 
\wordat{383.475}{590.689}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{389.257}{590.689}{NewPXMI}{10.9091}{51} 
\glyphat{395.039}{590.689}{pxsys}{10.9091}{186} 
\wordat{401.546}{590.689}{zpl-Regular-lf-t1}{10.9090}{22.0067}{with}
\glyphat{426.612}{590.689}{NewPXMI}{10.9091}{63} 
\put(435.651,590.689){\scalebox{0.9998}{$\nmid$}}
\glyphat{443.789}{590.689}{NewPXMI}{10.9091}{51} 
\wordat{452.298}{590.689}{zpl-Regular-lf-t1}{10.9090}{24.4352}{gives}
\wordat{479.463}{590.689}{zpl-Regular-lf-t1}{10.9090}{15.0759}{the}
\wordat{497.268}{590.689}{zpl-Regular-lf-t1}{10.9090}{18.6326}{first}
\wordat{79.370}{576.598}{zpl-Regular-lf-t1}{10.9090}{68.8095}{improvement.}
\wordat{152.133}{576.598}{zpl-Regular-lf-t1}{10.9090}{16.3472}{For}
\wordat{171.212}{576.598}{zpl-Regular-lf-t1}{10.9090}{5.5527}{a}
\wordat{179.497}{576.598}{zpl-Regular-lf-t1}{10.9090}{31.0287}{return}
\wordat{213.257}{576.598}{zpl-Regular-lf-t1}{10.9090}{9.7617}{of}
\wordat{225.751}{576.598}{zpl-Regular-lf-t1}{10.9090}{15.5699}{the}
\wordat{244.042}{576.598}{zpl-Regular-lf-t1}{10.9090}{28.5633}{initial}
\wordat{275.337}{576.598}{zpl-Regular-lf-t1}{10.9090}{44.1887}{segment,}
}
\layer{
\wordat{322.258}{576.598}{zpl-Regular-lf-t1}{10.9090}{27.0863}{every}
\glyphat{352.405}{576.598}{NewPXMI}{10.9091}{63} 
\glyphat{361.438}{576.598}{pxsys}{10.9091}{20} 
\glyphat{372.750}{576.598}{NewPXMI}{10.9091}{50} 
\glyphat{377.916}{574.881}{NewPXMI}{7.9701}{58} 
\glyphat{382.719}{576.598}{NewPXMI}{10.9091}{35} 
\wordat{392.144}{580.558}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{396.129}{580.558}{pxsys}{7.9701}{157} 
\glyphat{400.385}{580.558}{NewPXMI}{7.9701}{58} 
\glyphat{404.860}{576.598}{pxsys}{10.9091}{157} 
\glyphat{410.358}{576.598}{NewPXMI}{10.9091}{32} 
\glyphat{418.136}{576.598}{pxsys}{10.9091}{185} 
\glyphat{422.238}{576.598}{NewPXMI}{10.9091}{35} 
\glyphat{431.664}{576.598}{pxsys}{10.9091}{186} 
\wordat{435.438}{580.558}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{439.423}{580.558}{pxsys}{7.9701}{157} 
\glyphat{443.281}{580.558}{pxsys}{7.9701}{185} 
\glyphat{446.437}{580.558}{NewPXMI}{7.9701}{58} 
\glyphat{450.414}{580.558}{pxsys}{7.9701}{0} 
\wordat{455.746}{580.558}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{459.731}{580.558}{pxsys}{7.9701}{186} 
\wordat{465.716}{576.598}{zpl-Regular-lf-t1}{10.9090}{24.6652}{must}
\wordat{493.113}{576.598}{zpl-Regular-lf-t1}{10.9090}{22.7884}{have}
\glyphat{79.697}{562.507}{NewPXMI}{10.9091}{63} 
\glyphat{86.096}{566.467}{NewPXMI}{7.9701}{58} 
\wordat{93.298}{562.507}{zpl-Regular-lf-t1}{10.9090}{41.4328}{dividing}
\wordat{137.458}{562.507}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{155.480}{562.507}{zpl-Regular-lf-t1}{10.9090}{21.4473}{shift}
\wordat{179.654}{562.507}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{196.116}{562.507}{zpl-Regular-lf-t1}{10.9090}{26.0618}{small}
\wordat{224.905}{562.507}{zpl-Regular-lf-t1}{10.9090}{36.5237}{enough}
\glyphat{264.484}{562.507}{NewPXMI}{10.9091}{50} 
\glyphat{269.649}{560.790}{NewPXMI}{7.9701}{58} 
\glyphat{277.384}{562.507}{NewPXMI_gnu}{10.9091}{55} 
\wordat{287.955}{562.507}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{293.409}{562.507}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{300.075}{562.507}{zpl-Regular-lf-t1}{10.9090}{32.9237}{Taking}
\wordat{335.726}{562.507}{zpl-Regular-lf-t1}{10.9090}{52.2982}{logarithms}
\wordat{390.751}{562.507}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\wordat{418.297}{562.507}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{436.319}{562.507}{zpl-Regular-lf-t1}{10.9090}{36.3927}{second.}
\put(508.598,562.507){\scalebox{0.9998}{$\square$}}
\wordat{79.010}{531.479}{zpl-Bold-lf-t1}{10.9090}{44.7236}{Theorem}
\wordat{126.464}{531.479}{zpl-Bold-lf-t1}{10.9090}{15.4118}{B.3}
\wordat{144.605}{531.479}{zpl-Regular-lf-t1}{10.9090}{53.0114}{(Assuming}
\wordat{200.347}{531.479}{zpl-Regular-lf-t1}{10.9090}{15.2487}{the}
\wordat{218.325}{531.479}{zpl-Regular-lf-t1}{10.9090}{49.7702}{order-four}
\wordat{270.826}{531.479}{zpl-Regular-lf-t1}{10.9090}{20.0886}{case}
\wordat{293.644}{531.479}{zpl-Regular-lf-t1}{10.9090}{9.5603}{of}
\wordat{305.929}{531.479}{zpl-Regular-lf-t1}{10.9090}{6.6655}{E}
\wordat{312.594}{531.479}{zpl-Regular-lf-t1}{10.9090}{3.6218}{)}
\wordat{316.216}{531.479}{zpl-Bold-lf-t1}{10.9090}{2.7191}{.}
\wordat{323.840}{531.479}{zpl-Italic-lf-t1}{10.9090}{21.6983}{With}
\wordat{348.268}{531.479}{zpl-Italic-lf-t1}{10.9090}{13.0190}{the}
\wordat{364.017}{531.479}{zpl-Italic-lf-t1}{10.9090}{36.5228}{notation}
\wordat{403.270}{531.479}{zpl-Italic-lf-t1}{10.9090}{7.8527}{of}
\wordat{413.853}{531.479}{zpl-Italic-lf-t1}{10.9090}{37.7953}{Theorem}
\wordat{454.378}{531.479}{zpl-Italic-lf-t1}{10.9090}{19.0336}{16.1}
\wordat{473.412}{531.479}{zpl-Italic-lf-t1}{10.9090}{2.7191}{,}
\glyphat{479.076}{531.479}{NewPXMI}{10.9091}{27} 
\glyphat{485.578}{531.479}{pxsys}{10.9091}{185} 
\glyphat{489.571}{531.479}{NewPXMI}{10.9091}{45} 
\glyphat{498.232}{531.479}{pxsys}{10.9091}{186} 
\glyphat{505.040}{531.479}{pxsys}{10.9091}{28} 
\glyphat{79.588}{517.388}{NewPXMI}{10.9091}{32} 
\glyphat{87.366}{517.388}{pxsys}{10.9091}{185} 
\glyphat{91.359}{517.388}{NewPXMI}{10.9091}{45} 
\glyphat{100.021}{517.388}{pxsys}{10.9091}{186} 
\wordat{103.795}{521.348}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{107.780}{521.348}{pxsys}{7.9701}{157} 
\wordat{111.638}{521.348}{zpl-Regular-lf-t1}{7.9700}{3.9850}{3}
\wordat{116.121}{517.388}{zpl-Italic-lf-t1}{10.9090}{2.7436}{.}
\wordat{122.815}{517.388}{zpl-Italic-lf-t1}{10.9090}{23.4965}{More}
\wordat{149.045}{517.388}{zpl-Italic-lf-t1}{10.9090}{40.2218}{precisely,}
\wordat{191.999}{517.388}{zpl-Italic-lf-t1}{10.9090}{23.7819}{every}
\wordat{218.514}{517.388}{zpl-Italic-lf-t1}{10.9090}{34.3723}{interval}
\wordat{255.619}{517.388}{zpl-Italic-lf-t1}{10.9090}{7.9236}{of}
\wordat{266.275}{517.388}{zpl-Italic-lf-t1}{10.9090}{8.5273}{at}
\wordat{277.524}{517.388}{zpl-Italic-lf-t1}{10.9090}{19.9079}{least}
\glyphat{300.377}{517.388}{NewPXMI}{10.9091}{24} 
\glyphat{308.526}{517.388}{NewPXMI}{10.9091}{32} 
\glyphat{316.304}{517.388}{pxsys}{10.9091}{185} 
\glyphat{320.297}{517.388}{NewPXMI}{10.9091}{45} 
\glyphat{328.959}{517.388}{pxsys}{10.9091}{186} 
\wordat{332.733}{521.348}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{336.718}{521.348}{pxsys}{7.9701}{157} 
\wordat{340.576}{521.348}{zpl-Regular-lf-t1}{7.9700}{3.9850}{3}
\wordat{347.790}{517.388}{zpl-Italic-lf-t1}{10.9090}{50.8452}{consecutive}
\wordat{401.368}{517.388}{zpl-Italic-lf-t1}{10.9090}{33.9773}{positive}
\wordat{438.078}{517.388}{zpl-Italic-lf-t1}{10.9090}{34.7675}{integers}
\wordat{475.578}{517.388}{zpl-Italic-lf-t1}{10.9090}{9.1528}{in}
\glyphat{487.464}{517.388}{pxsys}{10.9091}{187} 
\wordat{491.282}{517.388}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{497.064}{517.388}{NewPXMI}{10.9091}{150} 
\glyphat{502.049}{517.388}{NewPXMI}{10.9091}{45} 
\glyphat{510.711}{517.388}{pxsys}{10.9091}{188} 
\wordat{514.526}{517.388}{zpl-Italic-lf-t1}{10.9090}{2.7437}{,}
\wordat{79.370}{503.297}{zpl-Italic-lf-t1}{10.9090}{11.8966}{for}
\wordat{94.002}{503.297}{zpl-Italic-lf-t1}{10.9090}{10.8546}{an}
\wordat{107.603}{503.297}{zpl-Italic-lf-t1}{10.9090}{35.5487}{absolute}
}
\layer{
\wordat{145.898}{503.297}{zpl-Italic-lf-t1}{10.9090}{37.1986}{constant}
\glyphat{186.049}{503.297}{NewPXMI}{10.9091}{24} 
\wordat{193.980}{503.297}{zpl-Italic-lf-t1}{10.9090}{2.7136}{,}
\wordat{199.440}{503.297}{zpl-Italic-lf-t1}{10.9090}{36.8186}{contains}
\wordat{238.994}{503.297}{zpl-Italic-lf-t1}{10.9090}{16.1624}{two}
\wordat{257.892}{503.297}{zpl-Italic-lf-t1}{10.9090}{33.1498}{distinct}
\wordat{293.777}{503.297}{zpl-Italic-lf-t1}{10.9090}{75.1678}{fourth-power-free}
\wordat{371.680}{503.297}{zpl-Italic-lf-t1}{10.9090}{34.3872}{integers}
\wordat{408.802}{503.297}{zpl-Italic-lf-t1}{10.9090}{19.6250}{with}
\wordat{431.163}{503.297}{zpl-Italic-lf-t1}{10.9090}{12.9929}{the}
\wordat{446.891}{503.297}{zpl-Italic-lf-t1}{10.9090}{21.7091}{same}
\wordat{471.346}{503.297}{zpl-Italic-lf-t1}{10.9090}{33.9856}{number}
\wordat{508.067}{503.297}{zpl-Italic-lf-t1}{10.9090}{7.8370}{of}
\wordat{79.370}{489.206}{zpl-Italic-lf-t1}{10.9090}{37.1673}{divisors.}
\wordat{79.370}{460.171}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.963}{460.171}{zpl-Regular-lf-t1}{10.9090}{16.3892}{Put}
\glyphat{130.060}{460.171}{NewPXMI}{10.9091}{32} 
\glyphat{140.871}{460.171}{pxmiaX}{10.9091}{61} 
\glyphat{151.420}{460.171}{NewPXMI}{10.9091}{32} 
\glyphat{159.198}{460.171}{pxsys}{10.9091}{185} 
\glyphat{163.191}{460.171}{NewPXMI}{10.9091}{45} 
\glyphat{171.853}{460.171}{pxsys}{10.9091}{186} 
\wordat{178.111}{460.171}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{198.702}{460.171}{zpl-Regular-lf-t1}{10.9090}{11.7173}{let}
\glyphat{213.125}{460.171}{NewPXMI}{10.9091}{29} 
\glyphat{225.321}{460.171}{pxsys}{10.9091}{21} 
\glyphat{236.525}{460.171}{NewPXMI}{10.9091}{24} 
\glyphat{244.674}{460.171}{NewPXMI}{10.9091}{32} 
\wordat{252.447}{464.131}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{256.432}{464.131}{pxsys}{7.9701}{157} 
\wordat{260.290}{464.131}{zpl-Regular-lf-t1}{7.9700}{3.9850}{3}
\wordat{267.263}{460.171}{zpl-Regular-lf-t1}{10.9090}{11.0330}{be}
\wordat{280.787}{460.171}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{298.267}{460.171}{zpl-Regular-lf-t1}{10.9090}{30.2660}{length}
\wordat{331.024}{460.171}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{342.912}{460.171}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{360.392}{460.171}{zpl-Regular-lf-t1}{10.9090}{39.2249}{interval.}
\wordat{403.476}{460.171}{zpl-Regular-lf-t1}{10.9090}{15.7263}{For}
\glyphat{421.914}{460.171}{NewPXMI}{10.9091}{24} 
\wordat{432.335}{460.171}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{453.142}{460.171}{NewPXMI}{10.9091}{45} 
\wordat{464.293}{460.171}{zpl-Regular-lf-t1}{10.9090}{52.0434}{sufficiently}
\wordat{79.370}{446.080}{zpl-Regular-lf-t1}{10.9090}{26.6291}{large,}
\wordat{108.726}{446.080}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{125.963}{446.080}{NewPXMI}{10.9091}{29} 
\glyphat{138.148}{446.080}{pxsys}{10.9091}{29} 
\wordat{152.046}{446.080}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\wordat{169.065}{446.080}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{184.261}{446.080}{pxsys}{10.9091}{185} 
\wordat{188.036}{446.080}{zpl-Regular-lf-t1}{10.9090}{5.4545}{3}
\glyphat{193.708}{446.080}{NewPXMI}{10.9091}{45} 
\glyphat{202.370}{446.080}{pxsys}{10.9091}{186} 
\wordat{206.145}{446.080}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{212.810}{446.080}{zpl-Regular-lf-t1}{10.9090}{11.6073}{At}
\wordat{227.145}{446.080}{zpl-Regular-lf-t1}{10.9090}{23.6073}{most}
\glyphat{229.120}{419.288}{NewPXMI}{10.9091}{29} 
\glyphat{240.102}{431.048}{txexs}{11.4873}{213} 
\glyphat{240.467}{406.053}{NewPXMI}{7.9701}{61} 
\glyphat{245.297}{406.053}{pxsys}{7.9701}{21} 
\wordat{251.107}{406.053}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{257.334}{419.288}{NewPXMI}{10.9091}{61} 
\glyphat{263.945}{423.794}{pxsys}{7.9701}{0} 
\wordat{269.277}{423.794}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{276.185}{419.288}{pxsys}{10.9091}{184} 
\glyphat{286.123}{419.288}{NewPXMI}{10.9091}{29} 
\wordat{295.289}{423.794}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{299.274}{423.794}{pxsys}{7.9701}{157} 
\wordat{303.132}{423.794}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{310.039}{419.288}{pxsys}{10.9091}{184} 
\glyphat{319.977}{419.288}{NewPXMI}{10.9091}{36} 
\glyphat{329.119}{419.288}{pxsys}{10.9091}{185} 
\glyphat{333.112}{419.288}{NewPXMI}{10.9091}{29} 
\wordat{342.277}{423.794}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{346.262}{423.794}{pxsys}{7.9701}{157} 
\wordat{350.120}{423.794}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{354.821}{419.288}{NewPXMI}{10.9091}{32} 
\glyphat{362.599}{419.288}{pxsys}{10.9091}{186} 
\wordat{79.370}{384.487}{zpl-Regular-lf-t1}{10.9090}{28.0074}{terms}
\wordat{110.871}{384.487}{zpl-Regular-lf-t1}{10.9090}{15.2889}{are}
\wordat{129.665}{384.487}{zpl-Regular-lf-t1}{10.9090}{42.2392}{divisible}
\wordat{175.398}{384.487}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{190.910}{384.487}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{199.979}{384.487}{zpl-Regular-lf-t1}{10.9090}{30.9895}{fourth}
\wordat{234.473}{384.487}{zpl-Regular-lf-t1}{10.9090}{31.0562}{power}
\wordat{269.023}{384.487}{zpl-Regular-lf-t1}{10.9090}{34.9952}{greater}
\wordat{307.524}{384.487}{zpl-Regular-lf-t1}{10.9090}{22.2991}{than}
\wordat{333.328}{384.487}{zpl-Regular-lf-t1}{10.9090}{20.6634}{one.}
\wordat{360.245}{384.487}{zpl-Regular-lf-t1}{10.9090}{37.2653}{Indeed,}
\wordat{401.204}{384.487}{zpl-Regular-lf-t1}{10.9090}{27.8293}{count}
\wordat{432.528}{384.487}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{451.633}{384.487}{zpl-Regular-lf-t1}{10.9090}{26.5830}{small}
\wordat{481.710}{384.487}{zpl-Regular-lf-t1}{10.9090}{34.1941}{primes}
\wordat{79.370}{370.396}{zpl-Regular-lf-t1}{10.9090}{37.4767}{directly}
\wordat{120.274}{370.396}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{142.528}{370.396}{zpl-Regular-lf-t1}{10.9090}{16.7577}{use}
\wordat{162.702}{370.396}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{181.719}{370.396}{zpl-Regular-lf-t1}{10.9090}{47.7138}{improved}
\glyphat{233.071}{370.396}{NewPXMI}{10.9091}{22} 
\wordat{241.057}{368.760}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\wordat{248.959}{370.396}{zpl-Regular-lf-t1}{10.9090}{32.2135}{bound}
}
\layer{
\wordat{284.589}{370.396}{zpl-Regular-lf-t1}{10.9090}{38.4893}{divided}
\wordat{326.505}{370.396}{zpl-Regular-lf-t1}{10.9090}{12.0063}{by}
\glyphat{341.934}{370.396}{pxsys}{10.9091}{185} 
\wordat{345.709}{370.396}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{362.945}{370.396}{NewPXMI}{10.9091}{29} 
\glyphat{372.109}{370.396}{pxsys}{10.9091}{186} 
\glyphat{375.883}{370.396}{pxsys}{10.9091}{157} 
\wordat{381.163}{370.396}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\wordat{390.033}{370.396}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{407.469}{370.396}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{426.486}{370.396}{zpl-Regular-lf-t1}{10.9090}{24.3799}{large}
\wordat{454.293}{370.396}{zpl-Regular-lf-t1}{10.9090}{36.9759}{primes.}
\wordat{497.278}{370.396}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{79.370}{356.305}{zpl-Regular-lf-t1}{10.9090}{49.9392}{coefficient}
\wordat{132.614}{356.305}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{145.910}{356.305}{NewPXMI}{10.9091}{29} 
\wordat{158.374}{356.305}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{169.635}{356.305}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{182.120}{356.305}{zpl-Regular-lf-t1}{10.9090}{24.0906}{most}
\wordat{209.506}{356.305}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{214.961}{356.305}{pxsys}{10.9091}{157} 
\wordat{220.241}{356.305}{zpl-Regular-lf-t1}{10.9090}{10.9091}{16}
\glyphat{233.888}{356.305}{pxsys}{10.9091}{184} 
\glyphat{243.933}{366.388}{txexs}{11.4873}{175} 
\glyphat{252.289}{363.311}{pxsys}{7.9701}{49} 
\wordat{248.504}{351.737}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{261.872}{356.305}{NewPXMI}{10.9091}{67} 
\glyphat{266.159}{360.265}{pxsys}{7.9701}{0} 
\wordat{271.491}{360.265}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{278.120}{356.305}{NewPXMI}{10.9091}{51} 
\glyphat{283.684}{356.305}{NewPXMI}{10.9091}{67} 
\glyphat{292.029}{356.305}{NewPXMI_gnu}{10.9091}{53} 
\wordat{303.396}{356.305}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{308.851}{356.305}{pxsys}{10.9091}{157} 
\wordat{314.131}{356.305}{zpl-Regular-lf-t1}{10.9090}{5.4546}{8}
\wordat{319.580}{356.305}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{328.026}{356.305}{zpl-Regular-lf-t1}{10.9090}{25.8264}{Since}
\glyphat{357.366}{356.305}{NewPXMI}{10.9091}{32} 
\glyphat{365.362}{356.305}{NewPXMI}{10.9091}{29} 
\glyphat{374.526}{360.265}{pxsys}{7.9701}{0} 
\wordat{379.858}{360.265}{zpl-Regular-lf-t1}{7.9700}{3.9850}{3}
\glyphat{383.843}{360.265}{pxsys}{7.9701}{157} 
\wordat{387.701}{360.265}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\glyphat{396.010}{356.305}{pxsys}{10.9091}{20} 
\glyphat{408.010}{356.305}{NewPXMI}{10.9091}{24} 
\glyphat{415.939}{360.265}{pxsys}{7.9701}{0} 
\wordat{421.271}{360.265}{zpl-Regular-lf-t1}{7.9700}{3.9850}{3}
\glyphat{425.256}{360.265}{pxsys}{7.9701}{157} 
\wordat{429.114}{360.265}{zpl-Regular-lf-t1}{7.9700}{3.9850}{4}
\wordat{433.596}{356.305}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{439.827}{356.305}{zpl-Regular-lf-t1}{10.9090}{27.3286}{fewer}
\wordat{470.450}{356.305}{zpl-Regular-lf-t1}{10.9090}{22.3102}{than}
\glyphat{496.280}{356.305}{NewPXMI}{10.9091}{29} 
\glyphat{505.444}{356.305}{pxsys}{10.9091}{157} 
\wordat{510.724}{356.305}{zpl-Regular-lf-t1}{10.9090}{5.4545}{4}
\wordat{79.370}{342.214}{zpl-Regular-lf-t1}{10.9090}{27.4582}{terms}
\wordat{109.555}{342.214}{zpl-Regular-lf-t1}{10.9090}{14.9891}{are}
\wordat{127.272}{342.214}{zpl-Regular-lf-t1}{10.9090}{46.4619}{excluded.}
\wordat{91.841}{328.123}{zpl-Regular-lf-t1}{10.9090}{26.6277}{Write}
\glyphat{121.519}{328.123}{NewPXMI}{10.9091}{66} 
\glyphat{126.417}{328.123}{pxsys}{10.9091}{185} 
\glyphat{130.410}{328.123}{NewPXMI}{10.9091}{60} 
\glyphat{139.443}{328.123}{pxsys}{10.9091}{186} 
\glyphat{146.250}{328.123}{pxmiaX}{10.9091}{61} 
\wordat{156.581}{328.123}{zpl-Regular-lf-t1}{10.9090}{5.4545}{\char35{}}
\glyphat{162.035}{328.123}{pxsys}{10.9091}{102} 
\glyphat{167.621}{328.123}{NewPXMI}{10.9091}{63} 
\wordat{176.643}{328.123}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{182.730}{328.123}{NewPXMI}{10.9091}{63} 
\wordat{188.730}{332.083}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{196.244}{328.123}{pxsys}{10.9091}{106} 
\glyphat{202.659}{328.123}{NewPXMI}{10.9091}{60} 
\glyphat{211.691}{328.123}{pxsys}{10.9091}{103} 
\wordat{216.947}{328.123}{zpl-Regular-lf-t1}{10.9090}{2.7327}{.}
\wordat{223.615}{328.123}{zpl-Regular-lf-t1}{10.9090}{45.8552}{Counting}
\wordat{272.192}{328.123}{zpl-Regular-lf-t1}{10.9090}{26.1140}{small}
\wordat{301.028}{328.123}{zpl-Regular-lf-t1}{10.9090}{33.5907}{primes}
\wordat{337.340}{328.123}{zpl-Regular-lf-t1}{10.9090}{36.8153}{directly}
\wordat{376.877}{328.123}{zpl-Regular-lf-t1}{10.9090}{18.5060}{and}
\wordat{398.105}{328.123}{zpl-Regular-lf-t1}{10.9090}{26.8463}{using}
\wordat{427.671}{328.123}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{431.304}{328.123}{zpl-Regular-lf-t1}{10.9090}{13.6364}{4.3}
\wordat{444.940}{328.123}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{451.294}{328.123}{zpl-Regular-lf-t1}{10.9090}{13.7620}{for}
\wordat{467.778}{328.123}{zpl-Regular-lf-t1}{10.9090}{15.3251}{the}
\wordat{485.825}{328.123}{zpl-Regular-lf-t1}{10.9090}{30.0819}{others}
\wordat{79.370}{314.032}{zpl-Regular-lf-t1}{10.9090}{25.3257}{gives}
\glyphat{107.412}{322.077}{txexs}{11.4873}{205} 
\glyphat{116.855}{311.501}{NewPXMI}{7.9701}{60} 
\glyphat{126.098}{314.032}{NewPXMI}{10.9091}{66} 
\glyphat{130.996}{314.032}{pxsys}{10.9091}{185} 
\glyphat{134.989}{314.032}{NewPXMI}{10.9091}{60} 
\glyphat{144.022}{314.032}{pxsys}{10.9091}{186} 
\glyphat{150.829}{314.032}{pxsys}{10.9091}{28} 
\glyphat{164.945}{314.032}{NewPXMI}{10.9091}{29} 
\glyphat{176.509}{314.032}{pxsys}{10.9091}{184} 
\glyphat{186.212}{323.633}{pxsys}{10.9091}{112} 
\glyphat{194.503}{314.032}{NewPXMI}{10.9091}{29} 
\glyphat{203.885}{314.032}{NewPXMI}{10.9091}{32} 
\wordat{214.382}{314.032}{zpl-Regular-lf-t1}{10.9090}{12.5516}{on}
}
\layer{
\wordat{229.649}{314.032}{zpl-Regular-lf-t1}{10.9090}{18.2265}{this}
\wordat{250.590}{314.032}{zpl-Regular-lf-t1}{10.9090}{40.8371}{interval.}
\wordat{295.355}{314.032}{zpl-Regular-lf-t1}{10.9090}{50.3621}{Removing}
\wordat{348.432}{314.032}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{360.350}{314.032}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{387.366}{314.032}{NewPXMI}{10.9091}{29} 
\glyphat{396.530}{314.032}{pxsys}{10.9091}{157} 
\wordat{401.810}{314.032}{zpl-Regular-lf-t1}{10.9090}{5.4546}{4}
\wordat{409.983}{314.032}{zpl-Regular-lf-t1}{10.9090}{34.8061}{further}
\wordat{447.504}{314.032}{zpl-Regular-lf-t1}{10.9090}{28.0073}{terms}
\wordat{478.227}{314.032}{zpl-Regular-lf-t1}{10.9090}{37.6769}{ensures}
\glyphat{79.697}{299.941}{NewPXMI}{10.9091}{66} 
\glyphat{84.595}{299.941}{pxsys}{10.9091}{185} 
\glyphat{88.588}{299.941}{NewPXMI}{10.9091}{60} 
\glyphat{97.621}{299.941}{pxsys}{10.9091}{186} 
\glyphat{104.428}{299.941}{pxsys}{10.9091}{28} 
\wordat{118.337}{299.941}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{126.213}{299.941}{pxsys}{10.9091}{184} 
\glyphat{136.163}{299.941}{NewPXMI}{10.9091}{32} 
\glyphat{143.941}{299.941}{pxsys}{10.9091}{157} 
\glyphat{149.215}{309.542}{pxsys}{10.9091}{112} 
\glyphat{157.506}{299.941}{NewPXMI}{10.9091}{29} 
\wordat{169.401}{299.941}{zpl-Regular-lf-t1}{10.9090}{13.7208}{for}
\wordat{185.857}{299.941}{zpl-Regular-lf-t1}{10.9090}{26.5807}{every}
\wordat{215.162}{299.941}{zpl-Regular-lf-t1}{10.9090}{49.6848}{remaining}
\glyphat{267.799}{299.941}{NewPXMI}{10.9091}{60} 
\wordat{276.832}{299.941}{zpl-Regular-lf-t1}{10.9090}{2.7245}{.}
\wordat{283.513}{299.941}{zpl-Regular-lf-t1}{10.9090}{11.5847}{At}
\wordat{297.833}{299.941}{zpl-Regular-lf-t1}{10.9090}{21.8509}{least}
\glyphat{322.634}{299.941}{NewPXMI}{10.9091}{29} 
\glyphat{331.798}{299.941}{pxsys}{10.9091}{157} 
\wordat{337.078}{299.941}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{345.264}{299.941}{zpl-Regular-lf-t1}{10.9090}{86.0630}{fourth-power-free}
\wordat{434.062}{299.941}{zpl-Regular-lf-t1}{10.9090}{27.4307}{terms}
\wordat{464.218}{299.941}{zpl-Regular-lf-t1}{10.9090}{31.1034}{satisfy}
\wordat{498.057}{299.941}{zpl-Regular-lf-t1}{10.9090}{17.8512}{this}
\wordat{79.370}{285.850}{zpl-Regular-lf-t1}{10.9090}{34.3091}{bound.}
\wordat{117.617}{285.850}{zpl-Regular-lf-t1}{10.9090}{23.8800}{With}
\glyphat{144.334}{285.850}{NewPXMI}{10.9091}{68} 
\glyphat{150.957}{284.213}{NewPXMI}{7.9701}{57} 
\glyphat{157.100}{285.850}{pxmiaX}{10.9091}{61} 
\wordat{167.431}{285.850}{zpl-Regular-lf-t1}{10.9090}{5.4545}{\char35{}}
\glyphat{172.885}{285.850}{pxsys}{10.9091}{102} 
\glyphat{178.471}{285.850}{NewPXMI}{10.9091}{63} 
\wordat{187.493}{285.850}{zpl-Regular-lf-t1}{10.9090}{2.7273}{:}
\glyphat{193.362}{285.850}{NewPXMI}{10.9091}{69} 
\glyphat{199.386}{284.213}{NewPXMI}{7.9701}{63} 
\glyphat{204.267}{285.850}{pxsys}{10.9091}{185} 
\glyphat{208.260}{285.850}{NewPXMI}{10.9091}{60} 
\glyphat{217.292}{285.850}{pxsys}{10.9091}{186} 
\glyphat{224.100}{285.850}{pxmiaX}{10.9091}{61} 
\glyphat{235.194}{285.850}{NewPXMI}{10.9091}{57} 
\glyphat{238.772}{285.850}{pxsys}{10.9091}{103} 
\wordat{246.758}{285.850}{zpl-Regular-lf-t1}{10.9090}{17.5309}{one}
\wordat{267.016}{285.850}{zpl-Regular-lf-t1}{10.9090}{16.4291}{has}
\glyphat{150.952}{260.800}{NewPXMI_gnu}{10.9091}{31} 
\glyphat{156.734}{260.800}{pxsys}{10.9091}{185} 
\glyphat{160.727}{260.800}{NewPXMI}{10.9091}{60} 
\glyphat{169.759}{260.800}{pxsys}{10.9091}{186} 
\glyphat{176.567}{260.800}{pxmiaX}{10.9091}{61} 
\wordat{186.897}{260.800}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{192.427}{265.305}{NewPXMI}{7.9701}{68} 
\wordat{196.858}{264.028}{zpl-Regular-lf-t1}{6.0800}{3.0386}{1}
\glyphat{200.395}{265.305}{pxsys}{7.9701}{184} 
\wordat{205.727}{265.305}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{209.792}{265.305}{NewPXMI}{7.9701}{68} 
\wordat{214.223}{264.086}{zpl-Regular-lf-t1}{6.0800}{3.0386}{3}
\wordat{218.258}{260.800}{zpl-Regular-lf-t1}{10.9090}{5.4545}{3}
\glyphat{223.792}{265.305}{NewPXMI}{7.9701}{68} 
\wordat{228.224}{264.086}{zpl-Regular-lf-t1}{6.0800}{3.0386}{2}
\glyphat{232.586}{260.800}{NewPXMI}{10.9091}{150} 
\glyphat{259.281}{260.800}{NewPXMI}{10.9091}{68} 
\wordat{265.342}{259.163}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{272.250}{260.800}{pxsys}{10.9091}{184} 
\wordat{281.970}{260.800}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{287.534}{260.800}{NewPXMI}{10.9091}{68} 
\wordat{293.601}{259.163}{zpl-Regular-lf-t1}{7.9700}{3.9850}{3}
\glyphat{301.114}{260.800}{pxsys}{10.9091}{20} 
\wordat{312.099}{260.800}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{317.881}{260.800}{NewPXMI_gnu}{10.9091}{36} 
\glyphat{326.020}{260.800}{pxsys}{10.9091}{185} 
\glyphat{330.012}{260.800}{NewPXMI}{10.9091}{60} 
\glyphat{339.045}{260.800}{pxsys}{10.9091}{186} 
\glyphat{345.852}{260.800}{pxsys}{10.9091}{28} 
\glyphat{359.958}{260.800}{NewPXMI}{10.9091}{32} 
\glyphat{368.063}{260.800}{NewPXMI}{10.9091}{150} 
\glyphat{394.758}{260.800}{NewPXMI}{10.9091}{68} 
\wordat{400.823}{259.163}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{408.337}{260.800}{pxsys}{10.9091}{20} 
\glyphat{419.650}{260.800}{NewPXMI}{10.9091}{66} 
\glyphat{424.548}{260.800}{pxsys}{10.9091}{185} 
\glyphat{428.541}{260.800}{NewPXMI}{10.9091}{60} 
\glyphat{437.573}{260.800}{pxsys}{10.9091}{186} 
\glyphat{441.522}{260.800}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{235.750}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{98.971}{235.750}{zpl-Regular-lf-t1}{10.9090}{37.3648}{number}
\wordat{138.367}{235.750}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\wordat{149.806}{235.750}{zpl-Regular-lf-t1}{10.9090}{38.5835}{possible}
\wordat{190.421}{235.750}{zpl-Regular-lf-t1}{10.9090}{33.3877}{divisor}
\wordat{225.850}{235.750}{zpl-Regular-lf-t1}{10.9090}{31.2709}{counts}
}
\layer{
\wordat{259.153}{235.750}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\glyphat{269.057}{235.750}{NewPXMI}{10.9091}{36} 
\glyphat{278.199}{235.750}{pxsys}{10.9091}{185} 
\glyphat{282.192}{235.750}{NewPXMI}{10.9091}{32} 
\glyphat{290.864}{235.750}{pxsys}{10.9091}{184} 
\glyphat{299.264}{235.750}{NewPXMI}{10.9091}{32} 
\wordat{307.048}{239.710}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{311.531}{235.750}{pxsys}{10.9091}{157} 
\glyphat{316.811}{245.351}{pxsys}{10.9091}{112} 
\glyphat{325.102}{235.750}{NewPXMI}{10.9091}{29} 
\glyphat{334.266}{235.750}{pxsys}{10.9091}{186} 
\wordat{338.040}{235.750}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{344.422}{235.750}{zpl-Regular-lf-t1}{10.9090}{42.3467}{Dividing}
\wordat{388.801}{235.750}{zpl-Regular-lf-t1}{10.9090}{11.5355}{by}
\glyphat{402.589}{235.750}{NewPXMI}{10.9091}{29} 
\wordat{413.791}{235.750}{zpl-Regular-lf-t1}{10.9090}{24.3112}{gives}
\glyphat{440.359}{235.750}{NewPXMI}{10.9091}{36} 
\glyphat{449.501}{235.750}{pxsys}{10.9091}{185} 
\glyphat{453.494}{235.750}{NewPXMI}{10.9091}{32} 
\glyphat{461.272}{235.750}{pxsys}{10.9091}{157} 
\glyphat{466.770}{235.750}{NewPXMI}{10.9091}{29} 
\glyphat{476.828}{235.750}{pxsys}{10.9091}{184} 
\glyphat{485.228}{235.750}{NewPXMI}{10.9091}{24} 
\glyphat{493.164}{239.710}{pxsys}{7.9701}{0} 
\wordat{498.496}{239.710}{zpl-Regular-lf-t1}{7.9700}{3.9850}{3}
\glyphat{502.481}{239.710}{pxsys}{7.9701}{157} 
\wordat{506.339}{239.710}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{510.822}{235.750}{pxsys}{10.9091}{186} 
\wordat{514.596}{235.750}{zpl-Regular-lf-t1}{10.9090}{2.6727}{,}
\wordat{79.370}{221.659}{zpl-Regular-lf-t1}{10.9090}{17.2979}{less}
\wordat{99.383}{221.659}{zpl-Regular-lf-t1}{10.9090}{21.4353}{than}
\wordat{123.528}{221.659}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{128.983}{221.659}{pxsys}{10.9091}{157} 
\wordat{134.263}{221.659}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{142.428}{221.659}{zpl-Regular-lf-t1}{10.9090}{12.0593}{on}
\wordat{157.203}{221.659}{zpl-Regular-lf-t1}{10.9090}{30.0522}{taking}
\wordat{189.960}{221.659}{zpl-Regular-lf-t1}{10.9090}{18.5487}{first}
\glyphat{211.436}{221.659}{NewPXMI}{10.9091}{24} 
\wordat{222.078}{221.659}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{242.893}{221.659}{zpl-Regular-lf-t1}{10.9090}{21.2108}{then}
\glyphat{267.032}{221.659}{NewPXMI}{10.9091}{45} 
\wordat{278.404}{221.659}{zpl-Regular-lf-t1}{10.9090}{52.0434}{sufficiently}
\wordat{333.152}{221.659}{zpl-Regular-lf-t1}{10.9090}{26.0858}{large.}
\wordat{363.172}{221.659}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{383.784}{221.659}{zpl-Regular-lf-t1}{10.9090}{52.7276}{pigeonhole}
\wordat{439.227}{221.659}{zpl-Regular-lf-t1}{10.9090}{42.4963}{principle}
\wordat{484.439}{221.659}{zpl-Regular-lf-t1}{10.9090}{31.4633}{proves}
\wordat{79.370}{207.568}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{97.392}{207.568}{zpl-Regular-lf-t1}{10.9090}{29.0073}{claim.}
\wordat{130.337}{207.568}{zpl-Regular-lf-t1}{10.9090}{47.4982}{Enlarging}
\glyphat{180.781}{207.568}{NewPXMI}{10.9091}{24} 
\wordat{191.439}{207.568}{zpl-Regular-lf-t1}{10.9090}{30.4146}{covers}
\wordat{224.581}{207.568}{zpl-Regular-lf-t1}{10.9090}{43.4728}{bounded}
\glyphat{270.999}{207.568}{NewPXMI}{10.9091}{45} 
\wordat{279.661}{207.568}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(508.596,207.568){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{182.518}{zpl-Bold-lf-t1}{10.9090}{18.1855}{B.5.}
\wordat{103.010}{182.518}{zpl-Bold-lf-t1}{10.9090}{69.1855}{Simultaneous}
\wordat{174.923}{182.518}{zpl-Bold-lf-t1}{10.9090}{36.3600}{sieving}
\wordat{214.010}{182.518}{zpl-Bold-lf-t1}{10.9090}{9.0873}{at}
\wordat{225.825}{182.518}{zpl-Bold-lf-t1}{10.9090}{32.7273}{higher}
\wordat{261.279}{182.518}{zpl-Bold-lf-t1}{10.9090}{31.6801}{orders}
\wordat{79.370}{164.442}{zpl-Bold-lf-t1}{10.9090}{48.6040}{Corollary}
\wordat{130.689}{164.442}{zpl-Bold-lf-t1}{10.9090}{15.7673}{B.4}
\wordat{149.171}{164.442}{zpl-Regular-lf-t1}{10.9090}{54.2344}{(Assuming}
\wordat{206.132}{164.442}{zpl-Regular-lf-t1}{10.9090}{26.8279}{order}
\glyphat{236.220}{164.442}{NewPXMI}{10.9091}{58} 
\wordat{244.380}{164.442}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{256.877}{164.442}{zpl-Regular-lf-t1}{10.9090}{6.6655}{E}
\wordat{263.542}{164.442}{zpl-Regular-lf-t1}{10.9090}{3.7054}{)}
\wordat{267.247}{164.442}{zpl-Bold-lf-t1}{10.9090}{2.7818}{.}
\wordat{274.936}{164.442}{zpl-Italic-lf-t1}{10.9090}{14.4098}{Fix}
\wordat{292.061}{164.442}{zpl-Italic-lf-t1}{10.9090}{11.1273}{an}
\wordat{305.904}{164.442}{zpl-Italic-lf-t1}{10.9090}{31.0451}{integer}
\glyphat{340.210}{164.442}{NewPXMI}{10.9091}{58} 
\glyphat{348.686}{164.442}{pxsys}{10.9091}{21} 
\wordat{359.672}{164.442}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{365.122}{164.442}{zpl-Italic-lf-t1}{10.9090}{2.7818}{.}
\wordat{371.843}{164.442}{zpl-Italic-lf-t1}{10.9090}{6.7988}{If}
\wordat{381.357}{164.442}{zpl-Italic-lf-t1}{10.9090}{11.1273}{all}
\wordat{395.199}{164.442}{zpl-Italic-lf-t1}{10.9090}{13.3194}{the}
\wordat{411.233}{164.442}{zpl-Italic-lf-t1}{10.9090}{22.9778}{finite}
\glyphat{437.470}{164.442}{NewPXMI}{10.9091}{58} 
\glyphat{442.880}{162.805}{NewPXMI}{7.9701}{56} 
\glyphat{445.733}{162.805}{NewPXMI}{7.9701}{150} 
\glyphat{448.124}{162.805}{NewPXMI}{7.9701}{63} 
\wordat{455.722}{164.442}{zpl-Italic-lf-t1}{10.9090}{9.2802}{in}
\wordat{467.717}{164.442}{zpl-Italic-lf-t1}{10.9090}{38.6784}{Theorem}
\wordat{509.111}{164.442}{zpl-Italic-lf-t1}{10.9090}{6.7988}{B}
\wordat{79.370}{150.351}{zpl-Italic-lf-t1}{10.9090}{12.9407}{are}
\wordat{95.035}{150.351}{zpl-Italic-lf-t1}{10.9090}{8.4001}{at}
\wordat{106.159}{150.351}{zpl-Italic-lf-t1}{10.9090}{19.6002}{least}
\glyphat{129.030}{150.351}{NewPXMI}{10.9091}{58} 
\wordat{134.474}{150.351}{zpl-Italic-lf-t1}{10.9090}{2.7027}{,}
\wordat{139.901}{150.351}{zpl-Italic-lf-t1}{10.9090}{12.9407}{the}
\wordat{155.566}{150.351}{zpl-Italic-lf-t1}{10.9090}{35.4165}{absolute}
\wordat{193.707}{150.351}{zpl-Italic-lf-t1}{10.9090}{21.4056}{error}
\wordat{217.837}{150.351}{zpl-Italic-lf-t1}{10.9090}{7.2109}{is}
\glyphat{227.993}{150.351}{NewPXMI}{10.9091}{36} 
\glyphat{236.967}{148.634}{NewPXMI}{7.9701}{25} 
}
\layer{
\glyphat{243.805}{148.634}{NewPXMI}{7.9701}{150} 
\glyphat{246.117}{148.634}{NewPXMI}{7.9701}{22} 
\glyphat{252.190}{148.634}{NewPXMI}{7.9701}{150} 
\glyphat{254.740}{148.634}{NewPXMI}{7.9701}{58} 
\glyphat{258.956}{148.634}{NewPXMI}{7.9701}{150} 
\glyphat{261.348}{148.634}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{265.863}{150.351}{pxsys}{10.9091}{185} 
\glyphat{269.856}{150.351}{NewPXMI}{10.9091}{29} 
\wordat{279.019}{154.311}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{283.004}{154.311}{pxsys}{7.9701}{157} 
\glyphat{287.260}{154.311}{NewPXMI}{7.9701}{58} 
\glyphat{291.237}{154.311}{pxsys}{7.9701}{184} 
\glyphat{296.808}{154.311}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{301.323}{150.351}{pxsys}{10.9091}{186} 
\wordat{305.098}{150.351}{zpl-Italic-lf-t1}{10.9090}{2.7027}{.}
\wordat{311.736}{150.351}{zpl-Italic-lf-t1}{10.9090}{9.6109}{In}
\wordat{324.071}{150.351}{zpl-Italic-lf-t1}{10.9090}{12.9407}{the}
\wordat{339.736}{150.351}{zpl-Italic-lf-t1}{10.9090}{32.8328}{absence}
\wordat{375.293}{150.351}{zpl-Italic-lf-t1}{10.9090}{7.8055}{of}
\wordat{385.834}{150.351}{zpl-Italic-lf-t1}{10.9090}{4.8000}{a}
\wordat{393.358}{150.351}{zpl-Italic-lf-t1}{10.9090}{20.0110}{local}
\wordat{416.094}{150.351}{zpl-Italic-lf-t1}{10.9090}{49.4275}{obstruction}
\wordat{468.246}{150.351}{zpl-Italic-lf-t1}{10.9090}{12.9407}{the}
\wordat{483.911}{150.351}{zpl-Italic-lf-t1}{10.9090}{32.0003}{relative}
\wordat{79.370}{136.260}{zpl-Italic-lf-t1}{10.9090}{21.6000}{error}
\wordat{103.697}{136.260}{zpl-Italic-lf-t1}{10.9090}{7.2764}{is}
\glyphat{113.919}{136.260}{NewPXMI}{10.9091}{36} 
\glyphat{122.893}{134.543}{NewPXMI}{7.9701}{25} 
\glyphat{129.731}{134.543}{NewPXMI}{7.9701}{150} 
\glyphat{132.043}{134.543}{NewPXMI}{7.9701}{22} 
\glyphat{138.116}{134.543}{NewPXMI}{7.9701}{150} 
\glyphat{140.666}{134.543}{NewPXMI}{7.9701}{58} 
\glyphat{144.883}{134.543}{NewPXMI}{7.9701}{150} 
\glyphat{147.274}{134.543}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{151.789}{136.260}{pxsys}{10.9091}{185} 
\glyphat{155.782}{136.260}{NewPXMI}{10.9091}{29} 
\wordat{164.945}{140.220}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{168.930}{140.220}{pxsys}{7.9701}{157} 
\glyphat{173.186}{140.220}{NewPXMI}{7.9701}{58} 
\glyphat{177.163}{140.220}{pxsys}{7.9701}{0} 
\wordat{182.495}{140.220}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{186.480}{140.220}{pxsys}{7.9701}{184} 
\glyphat{192.051}{140.220}{NewPXMI_gnu}{7.9701}{17} 
\glyphat{196.566}{136.260}{pxsys}{10.9091}{186} 
\wordat{200.341}{136.260}{zpl-Italic-lf-t1}{10.9090}{2.7273}{.}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(110.349,708.562){\rule{24.945bp}{0.644bp}}
\put(297.177,708.562){\rule{43.813bp}{0.644bp}}
\put(194.285,323.633){\rule{9.382bp}{0.638bp}}
\put(157.288,309.542){\rule{9.382bp}{0.638bp}}
\put(324.883,245.351){\rule{9.382bp}{0.638bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(345.231,734.106){\hyperlink{sheet36}{\linkarea{\rule{21.084bp}{12.335bp}}}}
\put(282.766,657.072){\hyperlink{sheet36}{\linkarea{\rule{21.465bp}{13.043bp}}}}
\put(347.366,629.598){\hyperlink{sheet37}{\linkarea{\rule{21.083bp}{12.335bp}}}}
\put(151.179,601.416){\hyperlink{sheet37}{\linkarea{\rule{21.083bp}{12.335bp}}}}
\put(453.379,527.407){\hyperlink{sheet41}{\linkarea{\rule{21.026bp}{13.348bp}}}}
\put(430.307,324.759){\hyperlink{sheet11}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(508.111,159.573){\hyperlink{sheet2}{\linkarea{\rule{8.791bp}{13.839bp}}}}
}}
\finishsheet
\startsheet{47}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{47}
\wordat{79.370}{751.561}{zpl-Italic-lf-t1}{10.9090}{26.1382}{Proof.}
\wordat{110.963}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.1915}{Use}
\wordat{131.892}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.1722}{the}
\wordat{149.803}{751.561}{zpl-Regular-lf-t1}{10.9090}{39.8676}{notation}
\wordat{192.408}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.5124}{of}
\wordat{204.658}{751.561}{zpl-Regular-lf-t1}{10.9090}{34.5541}{Section}
\wordat{241.940}{751.561}{zpl-Regular-lf-t1}{10.9090}{5.4109}{6}
\wordat{247.350}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7055}{.}
\wordat{254.028}{751.561}{zpl-Regular-lf-t1}{10.9090}{38.0928}{Outside}
\glyphat{294.967}{751.561}{NewPXMI}{10.9091}{40} 
\wordat{301.359}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7054}{,}
\wordat{306.802}{751.561}{zpl-Regular-lf-t1}{10.9090}{11.7092}{all}
\wordat{321.249}{751.561}{zpl-Regular-lf-t1}{10.9090}{38.2335}{selected}
\wordat{362.221}{751.561}{zpl-Regular-lf-t1}{10.9090}{32.3139}{classes}
\wordat{397.273}{751.561}{zpl-Regular-lf-t1}{10.9090}{22.1848}{have}
\wordat{422.195}{751.561}{zpl-Regular-lf-t1}{10.9090}{42.8652}{modulus}
\wordat{467.799}{751.561}{zpl-Regular-lf-t1}{10.9090}{8.9388}{at}
\wordat{479.475}{751.561}{zpl-Regular-lf-t1}{10.9090}{21.6978}{least}
\glyphat{504.235}{751.561}{NewPXMI}{10.9091}{63} 
\glyphat{510.634}{755.521}{NewPXMI}{7.9701}{58} 
\wordat{515.109}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7054}{.}
\wordat{79.370}{737.470}{zpl-Regular-lf-t1}{10.9090}{10.1057}{In}
\wordat{92.204}{737.470}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{95.837}{737.470}{zpl-Regular-lf-t1}{10.9090}{13.6364}{6.2}
\wordat{109.473}{737.470}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{115.835}{737.470}{zpl-Regular-lf-t1}{10.9090}{33.7039}{restrict}
\glyphat{152.269}{737.470}{pxsys}{10.9091}{77} 
\wordat{168.056}{737.470}{zpl-Regular-lf-t1}{10.9090}{11.8651}{by}
\wordat{182.648}{737.470}{zpl-Regular-lf-t1}{10.9090}{45.6570}{requiring}
\glyphat{231.147}{737.470}{NewPXMI}{10.9091}{69} 
\glyphat{237.168}{735.833}{NewPXMI}{7.9701}{63} 
\glyphat{242.049}{737.470}{pxsys}{10.9091}{185} 
\glyphat{246.478}{737.470}{NewPXMI}{10.9091}{17} 
\glyphat{252.478}{737.470}{pxsys}{10.9091}{186} 
\glyphat{259.285}{737.470}{pxmiaX}{10.9091}{61} 
\wordat{269.616}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\wordat{277.799}{737.470}{zpl-Regular-lf-t1}{10.9090}{10.3476}{or}
\glyphat{290.984}{737.470}{NewPXMI}{10.9091}{69} 
\glyphat{297.005}{735.833}{NewPXMI}{7.9701}{63} 
\glyphat{301.887}{737.470}{pxsys}{10.9091}{185} 
\glyphat{306.316}{737.470}{NewPXMI}{10.9091}{17} 
\glyphat{312.316}{737.470}{pxsys}{10.9091}{186} 
\glyphat{319.123}{737.470}{pxsys}{10.9091}{21} 
\glyphat{330.654}{737.470}{NewPXMI}{10.9091}{58} 
\wordat{338.826}{737.470}{zpl-Regular-lf-t1}{10.9090}{13.8445}{for}
\wordat{355.398}{737.470}{zpl-Regular-lf-t1}{10.9090}{26.8312}{every}
\glyphat{385.279}{737.470}{NewPXMI}{10.9091}{63} 
\glyphat{394.312}{737.470}{pxmiaX}{10.9091}{56} 
\glyphat{403.606}{737.470}{NewPXMI}{10.9091}{40} 
\wordat{409.999}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.7491}{.}
\wordat{416.685}{737.470}{zpl-Regular-lf-t1}{10.9090}{22.6416}{Take}
\glyphat{442.385}{737.470}{NewPXMI_gnu}{10.9091}{30} 
\glyphat{451.778}{737.470}{pxmiaX}{10.9091}{61} 
\wordat{462.109}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{467.563}{737.470}{pxsys}{10.9091}{157} 
\glyphat{473.389}{737.470}{NewPXMI}{10.9091}{58} 
\glyphat{481.254}{737.470}{pxsys}{10.9091}{184} 
\glyphat{490.865}{737.470}{NewPXMI_gnu}{10.9091}{19} 
\glyphat{500.149}{737.470}{NewPXMI_gnu}{10.9091}{53} 
\wordat{510.720}{737.470}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{78.912}{723.379}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{105.386}{723.379}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{115.433}{723.379}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{127.226}{723.379}{NewPXMI_gnu}{10.9091}{19} 
\glyphat{137.851}{723.379}{NewPXMI_gnu}{10.9091}{53} 
\glyphat{150.081}{723.379}{NewPXMI_gnu}{10.9091}{17} 
\wordat{155.576}{723.379}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{165.179}{723.379}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{187.500}{723.379}{zpl-Regular-lf-t1}{10.9090}{19.3058}{first}
\wordat{210.489}{723.379}{zpl-Regular-lf-t1}{10.9090}{26.4718}{Euler}
\wordat{240.655}{723.379}{zpl-Regular-lf-t1}{10.9090}{39.2348}{product}
\wordat{283.573}{723.379}{zpl-Regular-lf-t1}{10.9090}{21.5647}{now}
\wordat{308.821}{723.379}{zpl-Regular-lf-t1}{10.9090}{16.7577}{has}
\glyphat{329.817}{723.379}{NewPXMI}{10.9091}{58} 
\glyphat{335.588}{723.379}{NewPXMI_gnu}{10.9091}{30} 
\glyphat{346.541}{723.379}{NewPXMI_gnu}{10.9091}{55} 
\wordat{358.442}{723.379}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\wordat{367.590}{723.379}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{380.998}{723.379}{zpl-Regular-lf-t1}{10.9090}{25.7596}{place}
\wordat{410.441}{723.379}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{423.911}{723.379}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{429.693}{723.379}{NewPXMI_gnu}{10.9091}{30} 
\wordat{436.053}{723.379}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{442.763}{723.379}{zpl-Regular-lf-t1}{10.9090}{10.7935}{so}
\wordat{457.250}{723.379}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{476.534}{723.379}{zpl-Regular-lf-t1}{10.9090}{27.7291}{series}
\wordat{507.946}{723.379}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{79.370}{709.288}{zpl-Regular-lf-t1}{10.9090}{17.8927}{still}
\glyphat{100.927}{709.288}{NewPXMI}{10.9091}{29} 
\glyphat{110.329}{713.248}{NewPXMI}{7.9701}{62} 
\glyphat{114.266}{713.248}{pxsys}{7.9701}{185} 
\wordat{117.024}{713.248}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{121.009}{713.248}{pxsys}{7.9701}{186} 
}
\layer{
\wordat{124.265}{709.288}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{133.133}{709.288}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{152.962}{709.288}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{178.711}{709.288}{zpl-Regular-lf-t1}{10.9090}{40.7592}{retained}
\wordat{222.908}{709.288}{zpl-Regular-lf-t1}{10.9090}{23.1781}{class}
\wordat{249.536}{709.288}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{262.690}{709.288}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{266.323}{709.288}{zpl-Regular-lf-t1}{10.9090}{13.6364}{6.3}
\wordat{279.959}{709.288}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{287.034}{709.288}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{306.073}{709.288}{zpl-Regular-lf-t1}{10.9090}{61.0331}{contribution}
\wordat{370.544}{709.288}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\glyphat{384.100}{709.288}{NewPXMI}{10.9091}{63} 
\glyphat{394.125}{709.288}{pxsys}{10.9091}{50} 
\glyphat{404.849}{709.288}{NewPXMI}{10.9091}{40} 
\wordat{414.681}{709.288}{zpl-Regular-lf-t1}{10.9090}{10.4708}{or}
\glyphat{428.922}{709.288}{NewPXMI}{10.9091}{63} 
\glyphat{435.320}{713.248}{NewPXMI}{7.9701}{58} 
\glyphat{443.819}{709.288}{pxsys}{10.9091}{20} 
\glyphat{455.579}{709.288}{NewPXMI}{10.9091}{43} 
\wordat{467.791}{709.288}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{479.185}{709.288}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{491.826}{709.288}{zpl-Regular-lf-t1}{10.9090}{24.0794}{most}
\glyphat{79.588}{695.197}{NewPXMI}{10.9091}{25} 
\glyphat{88.621}{695.197}{pxsys}{10.9091}{185} 
\glyphat{92.395}{695.197}{pxsys}{10.9091}{106} 
\glyphat{95.668}{695.197}{NewPXMI}{10.9091}{40} 
\glyphat{102.061}{695.197}{pxsys}{10.9091}{106} 
\glyphat{108.050}{695.197}{pxsys}{10.9091}{184} 
\glyphat{117.955}{695.197}{NewPXMI}{10.9091}{43} 
\wordat{126.731}{699.157}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{130.716}{699.157}{pxsys}{7.9701}{157} 
\glyphat{134.972}{699.157}{NewPXMI}{7.9701}{58} 
\glyphat{139.447}{695.197}{pxsys}{10.9091}{186} 
\wordat{143.222}{695.197}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{152.124}{695.197}{zpl-Regular-lf-t1}{10.9090}{16.3794}{For}
\wordat{171.964}{695.197}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{191.014}{695.197}{zpl-Regular-lf-t1}{10.9090}{25.9043}{other}
\wordat{220.367}{695.197}{zpl-Regular-lf-t1}{10.9090}{34.1942}{primes}
\wordat{258.022}{695.197}{zpl-Regular-lf-t1}{10.9090}{14.1650}{we}
\wordat{275.648}{695.197}{zpl-Regular-lf-t1}{10.9090}{22.8332}{have}
\glyphat{302.265}{695.197}{NewPXMI}{10.9091}{63} 
\glyphat{308.663}{699.157}{NewPXMI}{7.9701}{58} 
\glyphat{317.178}{695.197}{pxsys}{10.9091}{21} 
\glyphat{329.494}{695.197}{NewPXMI}{10.9091}{31} 
\wordat{337.293}{695.197}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{359.581}{695.197}{zpl-Regular-lf-t1}{10.9090}{5.5636}{a}
\wordat{368.605}{695.197}{zpl-Regular-lf-t1}{10.9090}{13.3416}{hit}
\wordat{385.396}{695.197}{zpl-Regular-lf-t1}{10.9090}{40.3475}{requires}
\glyphat{429.527}{695.197}{NewPXMI}{10.9091}{63} 
\glyphat{435.925}{699.157}{NewPXMI}{7.9701}{58} 
\glyphat{444.440}{695.197}{pxsys}{10.9091}{106} 
\glyphat{451.858}{695.197}{NewPXMI}{10.9091}{27} 
\glyphat{458.166}{693.560}{NewPXMI}{7.9701}{56} 
\glyphat{461.278}{695.197}{pxsys}{10.9091}{185} 
\glyphat{465.489}{695.197}{NewPXMI}{10.9091}{48} 
\glyphat{473.703}{695.197}{pxsys}{10.9091}{184} 
\glyphat{484.482}{695.197}{NewPXMI}{10.9091}{17} 
\glyphat{490.591}{695.197}{NewPXMI}{10.9091}{67} 
\glyphat{494.878}{695.197}{pxsys}{10.9091}{186} 
\wordat{502.111}{695.197}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{79.370}{681.105}{zpl-Regular-lf-t1}{10.9090}{25.4400}{some}
\glyphat{107.865}{681.105}{NewPXMI}{10.9091}{56} 
\wordat{111.443}{681.105}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{118.119}{681.105}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{139.108}{681.105}{zpl-Regular-lf-t1}{10.9090}{57.6000}{substitution}
\wordat{199.436}{681.105}{zpl-Regular-lf-t1}{10.9090}{7.8000}{is}
\wordat{209.963}{681.105}{zpl-Regular-lf-t1}{10.9090}{45.5673}{invertible}
\wordat{258.268}{681.105}{zpl-Regular-lf-t1}{10.9090}{37.9637}{modulo}
\glyphat{299.286}{681.105}{NewPXMI}{10.9091}{63} 
\wordat{305.286}{681.105}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{310.741}{681.105}{zpl-Regular-lf-t1}{10.9090}{10.5818}{so}
\glyphat{324.377}{681.105}{NewPXMI}{10.9091}{63} 
\wordat{333.116}{681.105}{zpl-Regular-lf-t1}{10.9090}{38.7709}{remains}
\wordat{374.614}{681.105}{zpl-Regular-lf-t1}{10.9090}{24.6436}{good}
\wordat{401.985}{681.105}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{423.181}{681.105}{zpl-Regular-lf-t1}{10.9090}{22.4727}{does}
\wordat{448.381}{681.105}{zpl-Regular-lf-t1}{10.9090}{15.6982}{not}
\wordat{466.817}{681.105}{zpl-Regular-lf-t1}{10.9090}{31.0692}{divide}
\wordat{500.614}{681.105}{zpl-Regular-lf-t1}{10.9090}{15.2945}{the}
\wordat{79.370}{667.014}{zpl-Regular-lf-t1}{10.9090}{36.5531}{content}
\wordat{118.660}{667.014}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{131.179}{667.014}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{149.516}{667.014}{zpl-Regular-lf-t1}{10.9090}{60.6882}{transformed}
\wordat{212.942}{667.014}{zpl-Regular-lf-t1}{10.9090}{59.1192}{polynomial.}
\wordat{276.034}{667.014}{zpl-Regular-lf-t1}{10.9090}{31.1786}{Apply}
\wordat{309.951}{667.014}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{313.584}{667.014}{zpl-Regular-lf-t1}{10.9090}{14.8473}{B.1}
\wordat{328.431}{667.014}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{334.801}{667.014}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{347.130}{667.014}{zpl-Regular-lf-t1}{10.9090}{11.5835}{its}
\wordat{361.451}{667.014}{zpl-Regular-lf-t1}{10.9090}{45.4327}{primitive}
\wordat{409.621}{667.014}{zpl-Regular-lf-t1}{10.9090}{23.0557}{part.}
\wordat{436.649}{667.014}{zpl-Regular-lf-t1}{10.9090}{21.2531}{This}
\wordat{460.639}{667.014}{zpl-Regular-lf-t1}{10.9090}{36.9314}{bounds}
\wordat{500.308}{667.014}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{79.370}{652.923}{zpl-Regular-lf-t1}{10.9090}{59.8364}{contribution}
\wordat{141.934}{652.923}{zpl-Regular-lf-t1}{10.9090}{11.7709}{by}
\glyphat{156.650}{652.923}{NewPXMI}{10.9091}{36} 
\glyphat{165.624}{651.206}{NewPXMI}{7.9701}{25} 
}
\layer{
\glyphat{172.462}{651.206}{NewPXMI}{7.9701}{150} 
\glyphat{174.774}{651.206}{NewPXMI}{7.9701}{22} 
\glyphat{180.847}{651.206}{NewPXMI}{7.9701}{150} 
\glyphat{183.397}{651.206}{NewPXMI}{7.9701}{58} 
\glyphat{187.872}{652.923}{pxsys}{10.9091}{185} 
\glyphat{191.428}{652.923}{NewPXMI}{10.9091}{43} 
\wordat{200.200}{656.883}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{204.185}{656.883}{pxsys}{7.9701}{157} 
\glyphat{208.441}{656.883}{NewPXMI}{7.9701}{58} 
\wordat{214.734}{652.923}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{229.930}{652.923}{pxsys}{10.9091}{185} 
\wordat{233.705}{652.923}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\glyphat{239.378}{652.923}{NewPXMI}{10.9091}{29} 
\glyphat{248.541}{652.923}{pxsys}{10.9091}{186} 
\glyphat{252.316}{652.923}{pxsys}{10.9091}{186} 
\wordat{256.090}{652.923}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{262.756}{652.923}{zpl-Regular-lf-t1}{10.9090}{56.0618}{Summation}
\wordat{321.545}{652.923}{zpl-Regular-lf-t1}{10.9090}{23.4436}{costs}
\glyphat{187.656}{624.145}{pxsys}{10.9091}{28} 
\glyphat{198.517}{622.428}{NewPXMI}{7.9701}{25} 
\glyphat{205.355}{622.428}{NewPXMI}{7.9701}{150} 
\glyphat{207.667}{622.428}{NewPXMI}{7.9701}{22} 
\glyphat{213.740}{622.428}{NewPXMI}{7.9701}{150} 
\glyphat{216.290}{622.428}{NewPXMI}{7.9701}{58} 
\glyphat{224.014}{624.145}{NewPXMI}{10.9091}{29} 
\wordat{233.178}{628.651}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{237.163}{628.651}{pxsys}{7.9701}{157} 
\glyphat{241.419}{628.651}{NewPXMI}{7.9701}{58} 
\wordat{247.712}{624.145}{zpl-Regular-lf-t1}{10.9090}{15.1964}{log}
\glyphat{262.908}{624.145}{pxsys}{10.9091}{185} 
\wordat{266.683}{624.145}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{272.356}{624.145}{NewPXMI}{10.9091}{29} 
\glyphat{281.519}{624.145}{pxsys}{10.9091}{186} 
\glyphat{289.122}{635.905}{txexs}{11.4873}{213} 
\glyphat{288.435}{610.623}{NewPXMI}{7.9701}{17} 
\glyphat{292.819}{610.623}{pxsys}{7.9701}{20} 
\glyphat{298.788}{610.623}{NewPXMI}{7.9701}{29} 
\glyphat{287.590}{602.672}{NewPXMI}{7.9701}{17} 
\glyphat{291.974}{602.672}{pxsys}{7.9701}{50} 
\glyphat{296.787}{602.672}{pxsys}{7.9701}{77} 
\glyphat{309.560}{631.531}{NewPXMI}{10.9091}{25} 
\glyphat{318.832}{635.491}{NewPXMI_gnu}{7.9701}{36} 
\glyphat{324.778}{635.491}{pxsys}{7.9701}{185} 
\glyphat{328.014}{635.491}{NewPXMI}{7.9701}{17} 
\glyphat{332.397}{635.491}{pxsys}{7.9701}{186} 
\glyphat{313.466}{615.647}{NewPXMI}{10.9091}{17} 
\wordat{319.466}{618.800}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{323.451}{618.800}{pxsys}{7.9701}{157} 
\glyphat{327.707}{618.800}{NewPXMI}{7.9701}{58} 
\glyphat{339.878}{624.145}{pxsys}{10.9091}{28} 
\glyphat{353.994}{624.145}{NewPXMI}{10.9091}{29} 
\wordat{363.156}{628.651}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{367.141}{628.651}{pxsys}{7.9701}{157} 
\glyphat{371.397}{628.651}{NewPXMI}{7.9701}{58} 
\glyphat{375.374}{628.651}{pxsys}{7.9701}{184} 
\glyphat{380.626}{628.651}{NewPXMI_gnu}{7.9701}{19} 
\glyphat{385.026}{628.651}{pxsys}{7.9701}{184} 
\glyphat{390.597}{628.651}{NewPXMI}{7.9701}{62} 
\glyphat{394.534}{628.651}{pxsys}{7.9701}{185} 
\wordat{397.292}{628.651}{zpl-Regular-lf-t1}{7.9700}{3.9850}{1}
\glyphat{401.277}{628.651}{pxsys}{7.9701}{186} 
\glyphat{404.707}{624.145}{NewPXMI}{10.9091}{149} 
\wordat{79.032}{584.971}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{99.591}{584.971}{zpl-Regular-lf-t1}{10.9090}{44.5384}{rounding}
\wordat{146.791}{584.971}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{167.542}{584.971}{zpl-Regular-lf-t1}{10.9090}{34.9486}{density}
\wordat{205.153}{584.971}{zpl-Regular-lf-t1}{10.9090}{28.1599}{errors}
\wordat{235.975}{584.971}{zpl-Regular-lf-t1}{10.9090}{22.6541}{obey}
\wordat{261.280}{584.971}{zpl-Regular-lf-t1}{10.9090}{14.9993}{the}
\wordat{278.931}{584.971}{zpl-Regular-lf-t1}{10.9090}{24.4395}{same}
\wordat{306.032}{584.971}{zpl-Regular-lf-t1}{10.9090}{33.6230}{bound.}
\wordat{343.568}{584.971}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{364.127}{584.971}{zpl-Regular-lf-t1}{10.9090}{22.1516}{local}
\wordat{388.940}{584.971}{zpl-Regular-lf-t1}{10.9090}{26.5028}{lower}
\wordat{418.094}{584.971}{zpl-Regular-lf-t1}{10.9090}{30.9502}{bound}
\wordat{451.707}{584.971}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{462.013}{584.971}{zpl-Regular-lf-t1}{10.9090}{55.2614}{unchanged,}
\wordat{79.370}{570.880}{zpl-Regular-lf-t1}{10.9090}{10.5818}{so}
\wordat{92.679}{570.880}{zpl-Regular-lf-t1}{10.9090}{26.7927}{using}
\glyphat{122.526}{570.880}{NewPXMI_gnu}{10.9091}{17} 
\glyphat{128.025}{570.880}{pxsys}{10.9091}{157} 
\wordat{133.305}{570.880}{zpl-Regular-lf-t1}{10.9090}{5.4545}{2}
\wordat{141.486}{570.880}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{153.737}{570.880}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{171.759}{570.880}{zpl-Regular-lf-t1}{10.9090}{40.6037}{absolute}
\wordat{215.090}{570.880}{zpl-Regular-lf-t1}{10.9090}{40.2873}{estimate}
\wordat{258.105}{570.880}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\wordat{285.650}{570.880}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{303.672}{570.880}{zpl-Regular-lf-t1}{10.9090}{35.8473}{relative}
\wordat{342.247}{570.880}{zpl-Regular-lf-t1}{10.9090}{20.2582}{one.}
\put(508.600,570.880){\scalebox{0.9998}{$\square$}}
\wordat{79.370}{541.650}{zpl-Bold-lf-t1}{11.9550}{11.6205}{C.}
\wordat{97.207}{541.650}{zpl-Bold-lf-t1}{11.9550}{32.5421}{Scope}
\wordat{132.738}{541.650}{zpl-Bold-lf-t1}{11.9550}{11.2977}{of}
\wordat{147.024}{541.650}{zpl-Bold-lf-t1}{11.9550}{17.5024}{the}
\wordat{167.516}{541.650}{zpl-Bold-lf-t1}{11.9550}{36.7144}{formal}
\wordat{207.219}{541.650}{zpl-Bold-lf-t1}{11.9550}{61.7008}{verification}
\wordat{79.032}{520.585}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{101.287}{520.585}{zpl-Regular-lf-t1}{10.9090}{71.5595}{accompanying}
\wordat{176.474}{520.585}{zpl-Regular-lf-t1}{10.9090}{24.1685}{Lean}
}
\layer{
\wordat{204.258}{520.585}{zpl-Regular-lf-t1}{10.9090}{5.5636}{4}
\wordat{213.450}{520.585}{zpl-Regular-lf-t1}{10.9090}{36.8869}{sources}
\wordat{253.964}{520.585}{zpl-Regular-lf-t1}{10.9090}{15.2889}{are}
\wordat{272.880}{520.585}{zpl-Regular-lf-t1}{10.9090}{47.5691}{identified}
\wordat{324.066}{520.585}{zpl-Regular-lf-t1}{10.9090}{12.0175}{by}
\wordat{339.711}{520.585}{zpl-Regular-lf-t1}{10.9090}{55.0800}{declaration}
\wordat{398.418}{520.585}{zpl-Regular-lf-t1}{10.9090}{29.9769}{name.}
\wordat{435.027}{520.585}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{457.282}{520.585}{zpl-Regular-lf-t1}{10.9090}{58.6296}{supplement}
\wordat{79.370}{506.494}{zpl-Regular-lf-t1}{10.9090}{41.1153}{contains}
\wordat{123.823}{506.494}{zpl-Regular-lf-t1}{10.9090}{47.9586}{statement}
\wordat{175.120}{506.494}{zpl-Regular-lf-t1}{10.9090}{29.3315}{types,}
\wordat{207.935}{506.494}{zpl-Regular-lf-t1}{10.9090}{32.1690}{source}
\wordat{243.431}{506.494}{zpl-Regular-lf-t1}{10.9090}{21.1196}{pins}
\wordat{267.888}{506.494}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{290.065}{506.494}{zpl-Regular-lf-t1}{10.9090}{43.8971}{recorded}
\wordat{337.289}{506.494}{zpl-Regular-lf-t1}{10.9090}{30.9672}{replay}
\wordat{371.595}{506.494}{zpl-Regular-lf-t1}{10.9090}{20.2183}{logs}
\wordat{395.151}{506.494}{zpl-Regular-lf-t1}{10.9090}{23.9904}{from}
\wordat{422.480}{506.494}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{441.407}{506.494}{zpl-Regular-lf-t1}{10.9090}{38.4113}{original}
\wordat{483.157}{506.494}{zpl-Regular-lf-t1}{10.9090}{32.7476}{formal}
\wordat{79.370}{492.403}{zpl-Regular-lf-t1}{10.9090}{66.6488}{development.}
\wordat{149.967}{492.403}{zpl-Regular-lf-t1}{10.9090}{21.0656}{This}
\wordat{173.768}{492.403}{zpl-Regular-lf-t1}{10.9090}{34.4770}{edition}
\wordat{210.980}{492.403}{zpl-Regular-lf-t1}{10.9090}{33.0542}{retains}
\wordat{246.770}{492.403}{zpl-Regular-lf-t1}{10.9090}{26.1500}{those}
\wordat{275.655}{492.403}{zpl-Regular-lf-t1}{10.9090}{20.0399}{logs}
\wordat{298.430}{492.403}{zpl-Regular-lf-t1}{10.9090}{18.6723}{and}
\wordat{319.837}{492.403}{zpl-Regular-lf-t1}{10.9090}{15.4628}{the}
\wordat{338.024}{492.403}{zpl-Regular-lf-t1}{10.9090}{71.1597}{corresponding}
\wordat{411.919}{492.403}{zpl-Regular-lf-t1}{10.9090}{39.3187}{sources.}
\wordat{455.198}{492.403}{zpl-Regular-lf-t1}{10.9090}{18.4627}{The}
\wordat{476.396}{492.403}{zpl-Regular-lf-t1}{10.9090}{39.5062}{external}
\wordat{79.370}{478.312}{zpl-Regular-lf-t1}{10.9090}{26.5163}{input}
\wordat{110.270}{478.312}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{122.611}{478.312}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{142.595}{478.312}{zpl-Regular-lf-t1}{10.9090}{59.5087}{two-column}
\wordat{206.488}{478.312}{zpl-Regular-lf-t1}{10.9090}{41.2266}{theorem}
\wordat{252.099}{478.312}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{266.186}{478.312}{zpl-Regular-lf-t1}{10.9090}{3.7054}{[}
\wordat{269.896}{478.312}{zpl-Regular-lf-t1}{10.9090}{10.9091}{28}
\wordat{280.805}{478.312}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{287.969}{478.312}{zpl-Regular-lf-t1}{10.9090}{10.9091}{29}
\wordat{298.878}{478.312}{zpl-Regular-lf-t1}{10.9090}{6.4872}{].}
\wordat{314.267}{478.312}{zpl-Regular-lf-t1}{10.9090}{12.0954}{Its}
\wordat{330.747}{478.312}{zpl-Regular-lf-t1}{10.9090}{66.5300}{formalization}
\wordat{401.661}{478.312}{zpl-Regular-lf-t1}{10.9090}{35.4626}{applies}
\wordat{441.507}{478.312}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{455.483}{478.312}{zpl-Regular-lf-t1}{10.9090}{19.4505}{that}
\wordat{479.318}{478.312}{zpl-Regular-lf-t1}{10.9090}{36.5865}{specific}
\wordat{79.370}{464.221}{zpl-Regular-lf-t1}{10.9090}{49.7455}{statement.}
\wordat{79.370}{439.779}{zpl-Bold-lf-t1}{10.9090}{18.7855}{C.1.}
\wordat{103.610}{439.779}{zpl-Bold-lf-t1}{10.9090}{56.9782}{Polynomial}
\wordat{163.316}{439.779}{zpl-Bold-lf-t1}{10.9090}{31.8982}{values}
\wordat{79.032}{421.703}{zpl-Regular-lf-t1}{10.9090}{18.2618}{The}
\wordat{100.021}{421.703}{zpl-Regular-lf-t1}{10.9090}{18.9273}{first}
\wordat{121.676}{421.703}{zpl-Regular-lf-t1}{10.9090}{21.5891}{item}
\wordat{145.992}{421.703}{zpl-Regular-lf-t1}{10.9090}{21.0546}{uses}
\wordat{169.774}{421.703}{cmtt10}{9.9630}{46.1457}{SF.Moving}
\wordat{215.920}{421.703}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{221.375}{421.703}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{239.396}{421.703}{zpl-Regular-lf-t1}{10.9090}{25.3964}{other}
\wordat{267.520}{421.703}{zpl-Regular-lf-t1}{10.9090}{26.2146}{items}
\wordat{296.462}{421.703}{cmtt10}{9.9630}{35.8910}{SF.Poly}
\wordat{332.353}{421.703}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{84.214}{404.623}{zpl-Regular-lf-t1}{10.9090}{6.6109}{$\bullet$}
\wordat{96.280}{404.623}{cmtt10}{9.9630}{71.7822}{weighted\char95{}bound}
\wordat{168.061}{404.623}{zpl-Regular-lf-t1}{10.9090}{2.6755}{,}
\wordat{173.470}{404.623}{cmtt10}{9.9630}{46.1457}{log\char95{}bound}
\wordat{222.348}{404.623}{zpl-Regular-lf-t1}{10.9090}{18.1182}{and}
\wordat{243.198}{404.623}{cmtt10}{9.9630}{56.4002}{count\char95{}bound}
\wordat{302.330}{404.623}{zpl-Regular-lf-t1}{10.9090}{19.7984}{give}
\wordat{324.868}{404.623}{zpl-Regular-lf-t1}{10.9090}{42.5612}{Theorem}
\wordat{370.158}{404.623}{zpl-Regular-lf-t1}{10.9090}{13.3773}{3.1}
\wordat{386.264}{404.623}{zpl-Regular-lf-t1}{10.9090}{13.4736}{for}
\wordat{402.467}{404.623}{zpl-Regular-lf-t1}{10.9090}{17.1550}{any}
\wordat{422.351}{404.623}{zpl-Regular-lf-t1}{10.9090}{24.4323}{finite}
\wordat{449.512}{404.623}{zpl-Regular-lf-t1}{10.9090}{28.3492}{prime}
\wordat{480.590}{404.623}{zpl-Regular-lf-t1}{10.9090}{15.8280}{set.}
\wordat{500.378}{404.623}{zpl-Regular-lf-t1}{10.9090}{15.7424}{For}
\wordat{96.279}{390.532}{zpl-Regular-lf-t1}{10.9090}{5.3455}{a}
\wordat{104.233}{390.532}{zpl-Regular-lf-t1}{10.9090}{23.3703}{fixed}
\wordat{130.212}{390.532}{zpl-Regular-lf-t1}{10.9090}{33.7619}{sample}
\wordat{166.593}{390.532}{zpl-Regular-lf-t1}{10.9090}{20.8366}{only}
\wordat{190.049}{390.532}{zpl-Regular-lf-t1}{10.9090}{33.1846}{finitely}
\wordat{225.842}{390.532}{zpl-Regular-lf-t1}{10.9090}{26.5776}{many}
\wordat{255.028}{390.532}{zpl-Regular-lf-t1}{10.9090}{32.8532}{primes}
\wordat{290.501}{390.532}{zpl-Regular-lf-t1}{10.9090}{51.2629}{contribute.}
\wordat{345.666}{390.532}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{366.171}{390.532}{zpl-Regular-lf-t1}{10.9090}{22.2371}{code}
\wordat{391.017}{390.532}{zpl-Regular-lf-t1}{10.9090}{20.6335}{uses}
\wordat{414.270}{390.532}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{431.878}{390.532}{zpl-Regular-lf-t1}{10.9090}{41.9725}{resultant}
\wordat{476.459}{390.532}{zpl-Regular-lf-t1}{10.9090}{9.3973}{of}
\glyphat{488.690}{390.532}{NewPXMI}{10.9091}{27} 
\wordat{497.806}{390.532}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\glyphat{96.497}{376.441}{NewPXMI}{10.9091}{27} 
\glyphat{102.999}{380.401}{pxsys}{7.9701}{48} 
\wordat{108.735}{376.441}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
}
\layer{
\wordat{129.931}{376.441}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{147.953}{376.441}{zpl-Regular-lf-t1}{10.9090}{44.8473}{exponent}
\glyphat{195.855}{376.441}{NewPXMI}{10.9091}{51} 
\glyphat{201.637}{376.441}{pxsys}{10.9091}{185} 
\glyphat{205.739}{376.441}{NewPXMI}{10.9091}{51} 
\glyphat{213.942}{376.441}{pxsys}{10.9091}{0} 
\wordat{223.662}{376.441}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\glyphat{229.117}{376.441}{pxsys}{10.9091}{186} 
\glyphat{235.324}{376.441}{pxsys}{10.9091}{184} 
\glyphat{245.371}{376.441}{NewPXMI}{10.9091}{51} 
\glyphat{253.575}{376.441}{pxsys}{10.9091}{184} 
\wordat{263.295}{376.441}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\glyphat{271.782}{376.441}{pxmiaX}{10.9091}{61} 
\glyphat{282.441}{376.441}{NewPXMI}{10.9091}{51} 
\wordat{288.220}{380.401}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{295.128}{376.441}{pxsys}{10.9091}{184} 
\wordat{304.848}{376.441}{zpl-Regular-lf-t1}{10.9090}{5.4546}{3}
\wordat{310.303}{376.441}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{84.214}{356.482}{zpl-Regular-lf-t1}{10.9090}{6.6109}{$\bullet$}
\wordat{96.280}{356.482}{cmtt10}{9.9630}{41.0184}{crossing}
\wordat{140.023}{356.482}{zpl-Regular-lf-t1}{10.9090}{32.5239}{proves}
\wordat{175.274}{356.482}{zpl-Regular-lf-t1}{10.9090}{15.4781}{the}
\wordat{193.468}{356.482}{zpl-Regular-lf-t1}{10.9090}{56.3593}{logarithmic}
\wordat{252.554}{356.482}{zpl-Regular-lf-t1}{10.9090}{35.5047}{pairing}
\wordat{290.785}{356.482}{zpl-Regular-lf-t1}{10.9090}{9.1190}{at}
\glyphat{302.416}{356.482}{NewPXMI}{10.9091}{46} 
\glyphat{313.249}{356.482}{pxmiaX}{10.9091}{61} 
\glyphat{323.574}{366.083}{pxsys}{10.9091}{112} 
\glyphat{331.865}{356.482}{NewPXMI}{10.9091}{29} 
\wordat{341.029}{356.482}{zpl-Regular-lf-t1}{10.9090}{2.7600}{.}
\wordat{347.730}{356.482}{zpl-Regular-lf-t1}{10.9090}{18.4810}{The}
\wordat{368.938}{356.482}{zpl-Regular-lf-t1}{10.9090}{22.8749}{local}
\wordat{394.540}{356.482}{zpl-Regular-lf-t1}{10.9090}{51.9874}{alternative}
\wordat{449.251}{356.482}{cmtt10}{9.9630}{66.6548}{cells\char95{}or\char95{}full}
\wordat{96.279}{342.391}{zpl-Regular-lf-t1}{10.9090}{38.6005}{handles}
\wordat{137.795}{342.391}{zpl-Regular-lf-t1}{10.9090}{43.5188}{arbitrary}
\wordat{184.240}{342.391}{zpl-Regular-lf-t1}{10.9090}{39.3349}{content.}
\wordat{228.082}{342.391}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{249.635}{342.391}{zpl-Regular-lf-t1}{10.9090}{55.0800}{declaration}
\wordat{307.634}{342.391}{cmtt10}{9.9630}{51.2729}{root\char95{}error}
\wordat{361.826}{342.391}{zpl-Regular-lf-t1}{10.9090}{32.7810}{proves}
\wordat{397.533}{342.391}{zpl-Regular-lf-t1}{10.9090}{57.3278}{Proposition}
\wordat{457.777}{342.391}{zpl-Regular-lf-t1}{10.9090}{13.9091}{7.1}
\wordat{474.601}{342.391}{zpl-Regular-lf-t1}{10.9090}{22.7887}{with}
\wordat{500.305}{342.391}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{96.279}{328.300}{zpl-Regular-lf-t1}{10.9090}{29.6431}{actual}
\wordat{129.138}{328.300}{zpl-Regular-lf-t1}{10.9090}{38.8898}{number}
\wordat{171.255}{328.300}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{184.251}{328.300}{zpl-Regular-lf-t1}{10.9090}{24.7248}{roots}
\wordat{212.203}{328.300}{zpl-Regular-lf-t1}{10.9090}{9.1911}{at}
\wordat{224.610}{328.300}{zpl-Regular-lf-t1}{10.9090}{22.3102}{each}
\wordat{250.147}{328.300}{zpl-Regular-lf-t1}{10.9090}{46.8570}{modulus.}
\wordat{302.412}{328.300}{zpl-Regular-lf-t1}{10.9090}{12.0954}{Its}
\wordat{317.734}{328.300}{zpl-Regular-lf-t1}{10.9090}{43.7413}{majorant}
\wordat{364.702}{328.300}{zpl-Regular-lf-t1}{10.9090}{27.3286}{using}
\glyphat{395.575}{328.300}{NewPXMI}{10.9091}{51} 
\glyphat{401.357}{332.260}{pxsys}{7.9701}{106} 
\glyphat{403.509}{332.260}{NewPXMI}{7.9701}{42} 
\glyphat{410.347}{332.260}{pxsys}{7.9701}{106} 
\wordat{416.377}{328.300}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{427.553}{328.300}{cmtt10}{9.9630}{61.5275}{finite\char95{}error}
\wordat{489.080}{328.300}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{497.281}{328.300}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{96.279}{314.209}{zpl-Regular-lf-t1}{10.9090}{55.8023}{logarithmic}
\wordat{154.825}{314.209}{zpl-Regular-lf-t1}{10.9090}{40.3679}{estimate}
\wordat{197.929}{314.209}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{201.562}{314.209}{zpl-Regular-lf-t1}{10.9090}{13.6364}{7.5}
\wordat{215.198}{314.209}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{221.571}{314.209}{zpl-Regular-lf-t1}{10.9090}{18.5060}{and}
\wordat{242.821}{314.209}{zpl-Regular-lf-t1}{10.9090}{15.3252}{the}
\wordat{260.879}{314.209}{zpl-Regular-lf-t1}{10.9090}{43.1443}{resulting}
\wordat{306.767}{314.209}{zpl-Regular-lf-t1}{10.9090}{24.9553}{finite}
\wordat{334.466}{314.209}{zpl-Regular-lf-t1}{10.9090}{31.6450}{bound}
\wordat{368.843}{314.209}{zpl-Regular-lf-t1}{10.9090}{38.5096}{without}
\wordat{410.097}{314.209}{zpl-Regular-lf-t1}{10.9090}{5.4655}{a}
\wordat{418.295}{314.209}{zpl-Regular-lf-t1}{10.9090}{49.0252}{restriction}
\wordat{470.053}{314.209}{zpl-Regular-lf-t1}{10.9090}{12.3301}{on}
\wordat{485.126}{314.209}{zpl-Regular-lf-t1}{10.9090}{30.7815}{height}
\wordat{96.279}{300.118}{zpl-Regular-lf-t1}{10.9090}{14.9891}{are}
\wordat{113.996}{300.118}{cmtt10}{9.9630}{102.5461}{logarithmic\char95{}root\char95{}sum}
\wordat{219.269}{300.118}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{240.466}{300.118}{cmtt10}{9.9630}{87.1640}{height\char95{}free\char95{}error}
\wordat{327.630}{300.118}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{84.214}{280.159}{zpl-Regular-lf-t1}{10.9090}{6.6109}{$\bullet$}
\wordat{96.280}{280.159}{cmtt10}{9.9630}{66.6549}{density\char95{}limit}
\wordat{165.658}{280.159}{zpl-Regular-lf-t1}{10.9090}{32.5239}{proves}
\wordat{200.898}{280.159}{zpl-Regular-lf-t1}{10.9090}{60.1460}{convergence}
\wordat{263.760}{280.159}{zpl-Regular-lf-t1}{10.9090}{9.7042}{of}
\wordat{276.191}{280.159}{zpl-Regular-lf-t1}{10.9090}{15.4781}{the}
\wordat{294.396}{280.159}{zpl-Regular-lf-t1}{10.9090}{38.9271}{product}
\wordat{336.038}{280.159}{zpl-Regular-lf-t1}{10.9090}{13.9104}{for}
\wordat{352.665}{280.159}{zpl-Regular-lf-t1}{10.9090}{17.7082}{any}
\wordat{373.089}{280.159}{zpl-Regular-lf-t1}{10.9090}{13.5682}{set}
\wordat{389.384}{280.159}{zpl-Regular-lf-t1}{10.9090}{9.7042}{of}
\wordat{401.815}{280.159}{zpl-Regular-lf-t1}{10.9090}{36.6860}{primes.}
\wordat{442.431}{280.159}{zpl-Regular-lf-t1}{10.9090}{18.4810}{The}
\wordat{463.639}{280.159}{zpl-Regular-lf-t1}{10.9090}{52.2634}{statements}
\wordat{96.279}{266.068}{cmtt10}{9.9630}{66.6549}{uniform\char95{}sieve}
\wordat{167.167}{266.068}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{190.239}{266.068}{cmtt10}{9.9630}{82.0368}{uniform\char95{}relative}
}
\layer{
\wordat{276.509}{266.068}{zpl-Regular-lf-t1}{10.9090}{27.1283}{allow}
\wordat{307.866}{266.068}{zpl-Regular-lf-t1}{10.9090}{12.0397}{an}
\wordat{324.134}{266.068}{zpl-Regular-lf-t1}{10.9090}{38.0553}{integral}
\wordat{366.428}{266.068}{zpl-Regular-lf-t1}{10.9090}{50.5512}{parameter}
\wordat{421.215}{266.068}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\glyphat{431.797}{266.068}{pxsys}{10.9091}{20} 
\glyphat{445.084}{266.068}{NewPXMI}{10.9091}{23} 
\glyphat{457.095}{266.068}{pxsys}{10.9091}{20} 
\glyphat{470.382}{266.068}{NewPXMI}{10.9091}{29} 
\glyphat{479.707}{270.028}{NewPXMI}{7.9701}{22} 
\wordat{486.040}{266.068}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{497.279}{266.068}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{96.279}{251.977}{zpl-Regular-lf-t1}{10.9090}{48.8376}{combined}
\wordat{148.466}{251.977}{zpl-Regular-lf-t1}{10.9090}{47.9697}{statement}
\wordat{199.787}{251.977}{cmtt10}{9.9630}{76.9095}{uniform\char95{}theorem}
\wordat{280.050}{251.977}{zpl-Regular-lf-t1}{10.9090}{21.4756}{uses}
\wordat{304.875}{251.977}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{323.836}{251.977}{zpl-Regular-lf-t1}{10.9090}{49.9392}{coefficient}
\wordat{377.124}{251.977}{zpl-Regular-lf-t1}{10.9090}{32.2135}{bound}
\wordat{412.687}{251.977}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{425.762}{251.977}{zpl-Regular-lf-t1}{10.9090}{44.2531}{Theorem}
\wordat{473.364}{251.977}{zpl-Regular-lf-t1}{10.9090}{13.9091}{1.1}
\wordat{490.634}{251.977}{zpl-Regular-lf-t1}{10.9090}{26.6387}{itself,}
\wordat{96.279}{237.886}{zpl-Regular-lf-t1}{10.9090}{45.4471}{including}
\wordat{144.388}{237.886}{zpl-Regular-lf-t1}{10.9090}{30.1057}{height}
\wordat{177.156}{237.886}{zpl-Regular-lf-t1}{10.9090}{19.8530}{one.}
\wordat{200.932}{237.886}{zpl-Regular-lf-t1}{10.9090}{7.0881}{It}
\wordat{210.683}{237.886}{zpl-Regular-lf-t1}{10.9090}{24.3112}{gives}
\wordat{237.656}{237.886}{zpl-Regular-lf-t1}{10.9090}{14.9887}{the}
\wordat{255.306}{237.886}{zpl-Regular-lf-t1}{10.9090}{39.7916}{absolute}
\wordat{297.760}{237.886}{zpl-Regular-lf-t1}{10.9090}{30.9502}{bound}
\wordat{331.372}{237.886}{zpl-Regular-lf-t1}{10.9090}{20.7725}{and,}
\wordat{354.828}{237.886}{zpl-Regular-lf-t1}{10.9090}{26.4814}{when}
\wordat{383.972}{237.886}{zpl-Regular-lf-t1}{10.9090}{24.3325}{there}
\wordat{410.966}{237.886}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{421.272}{237.886}{zpl-Regular-lf-t1}{10.9090}{12.0594}{no}
\wordat{435.994}{237.886}{zpl-Regular-lf-t1}{10.9090}{22.1516}{local}
\wordat{460.807}{237.886}{zpl-Regular-lf-t1}{10.9090}{56.4587}{obstruction,}
\wordat{96.279}{223.795}{zpl-Regular-lf-t1}{10.9090}{21.7632}{both}
\wordat{120.775}{223.795}{zpl-Regular-lf-t1}{10.9090}{45.7277}{positivity}
\wordat{169.246}{223.795}{zpl-Regular-lf-t1}{10.9090}{18.3583}{and}
\wordat{190.337}{223.795}{zpl-Regular-lf-t1}{10.9090}{15.2028}{the}
\wordat{208.272}{223.795}{zpl-Regular-lf-t1}{10.9090}{35.6322}{relative}
\wordat{246.648}{223.795}{zpl-Regular-lf-t1}{10.9090}{34.1033}{bound.}
\wordat{284.709}{223.795}{zpl-Regular-lf-t1}{10.9090}{15.9618}{For}
\wordat{303.404}{223.795}{zpl-Regular-lf-t1}{10.9090}{15.2028}{the}
\wordat{321.350}{223.795}{zpl-Regular-lf-t1}{10.9090}{16.4606}{full}
\wordat{340.543}{223.795}{zpl-Regular-lf-t1}{10.9090}{13.3268}{set}
\wordat{356.602}{223.795}{zpl-Regular-lf-t1}{10.9090}{9.5316}{of}
\wordat{368.877}{223.795}{zpl-Regular-lf-t1}{10.9090}{36.0334}{primes,}
\wordat{407.647}{223.795}{cmtt10}{9.9630}{66.6548}{uniform\char95{}count}
\wordat{477.037}{223.795}{zpl-Regular-lf-t1}{10.9090}{20.9283}{uses}
\wordat{500.698}{223.795}{zpl-Regular-lf-t1}{10.9090}{15.2028}{the}
\wordat{96.279}{209.704}{zpl-Regular-lf-t1}{10.9090}{32.5200}{library}
\wordat{131.526}{209.704}{zpl-Regular-lf-t1}{10.9090}{45.0110}{predicate}
\wordat{179.265}{209.704}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{195.726}{209.704}{zpl-Regular-lf-t1}{10.9090}{71.5201}{squarefreeness}
\wordat{269.974}{209.704}{zpl-Regular-lf-t1}{10.9090}{9.5891}{of}
\wordat{282.290}{209.704}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{300.312}{209.704}{zpl-Regular-lf-t1}{10.9090}{40.6037}{absolute}
\wordat{343.643}{209.704}{zpl-Regular-lf-t1}{10.9090}{28.9964}{value.}
\wordat{79.370}{185.262}{zpl-Bold-lf-t1}{10.9090}{18.7855}{C.2.}
\wordat{103.610}{185.262}{zpl-Bold-lf-t1}{10.9090}{63.7964}{Progressions}
\wordat{79.370}{167.186}{zpl-Regular-lf-t1}{10.9090}{23.8364}{Here}
\wordat{105.934}{167.186}{zpl-Regular-lf-t1}{10.9090}{13.8873}{we}
\wordat{122.548}{167.186}{zpl-Regular-lf-t1}{10.9090}{43.1019}{suppress}
\wordat{168.377}{167.186}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{186.399}{167.186}{zpl-Regular-lf-t1}{10.9090}{28.3200}{prefix}
\wordat{217.447}{167.186}{cmtt10}{9.9630}{10.2546}{SF}
\wordat{227.702}{167.186}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\wordat{84.214}{150.106}{zpl-Regular-lf-t1}{10.9090}{6.6109}{$\bullet$}
\wordat{96.280}{150.106}{cmtt10}{9.9630}{61.5276}{prime\char95{}excess}
\wordat{160.389}{150.106}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{181.071}{150.106}{cmtt10}{9.9630}{66.6550}{prime\char95{}squares}
\wordat{250.309}{150.106}{zpl-Regular-lf-t1}{10.9090}{26.9411}{prove}
\wordat{279.829}{150.106}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{283.462}{150.106}{zpl-Regular-lf-t1}{10.9090}{13.6364}{4.1}
\wordat{297.098}{150.106}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{303.313}{150.106}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{324.000}{150.106}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{341.565}{150.106}{zpl-Regular-lf-t1}{10.9090}{54.5771}{logarithmic}
\wordat{398.729}{150.106}{zpl-Regular-lf-t1}{10.9090}{30.9502}{bound}
\wordat{432.262}{150.106}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{435.895}{150.106}{zpl-Regular-lf-t1}{10.9090}{13.6364}{4.2}
\wordat{449.531}{150.106}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{455.747}{150.106}{zpl-Regular-lf-t1}{10.9090}{13.4599}{for}
\wordat{471.783}{150.106}{zpl-Regular-lf-t1}{10.9090}{17.1375}{any}
\wordat{491.497}{150.106}{zpl-Regular-lf-t1}{10.9090}{24.4073}{finite}
\wordat{95.952}{136.015}{zpl-Regular-lf-t1}{10.9090}{28.8982}{prime}
\wordat{127.577}{136.015}{zpl-Regular-lf-t1}{10.9090}{16.1346}{set.}
\wordat{147.650}{136.015}{zpl-Regular-lf-t1}{10.9090}{23.8909}{Only}
\wordat{174.268}{136.015}{zpl-Regular-lf-t1}{10.9090}{33.8728}{finitely}
\wordat{210.868}{136.015}{zpl-Regular-lf-t1}{10.9090}{27.1200}{many}
\wordat{240.716}{136.015}{zpl-Regular-lf-t1}{10.9090}{33.5237}{primes}
\wordat{276.967}{136.015}{zpl-Regular-lf-t1}{10.9090}{31.0692}{divide}
\wordat{310.763}{136.015}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{328.785}{136.015}{zpl-Regular-lf-t1}{10.9090}{37.1782}{sample.}
\wordat{84.214}{116.056}{zpl-Regular-lf-t1}{10.9090}{6.6109}{$\bullet$}
\wordat{96.280}{116.056}{cmtt10}{9.9630}{56.4003}{progression}
\wordat{152.679}{116.056}{zpl-Regular-lf-t1}{10.9090}{2.7055}{,}
}
\layer{
\wordat{158.119}{116.056}{cmtt10}{9.9630}{56.4003}{class\char95{}count}
\wordat{214.519}{116.056}{zpl-Regular-lf-t1}{10.9090}{2.7055}{,}
\wordat{219.960}{116.056}{cmtt10}{9.9630}{71.7822}{relative\char95{}bound}
\wordat{294.475}{116.056}{zpl-Regular-lf-t1}{10.9090}{18.3214}{and}
\wordat{315.529}{116.056}{cmtt10}{9.9630}{82.0366}{distribution\char95{}one}
\wordat{400.299}{116.056}{zpl-Regular-lf-t1}{10.9090}{27.1087}{check}
\wordat{430.146}{116.056}{zpl-Regular-lf-t1}{10.9090}{43.0384}{Theorem}
\wordat{475.911}{116.056}{zpl-Regular-lf-t1}{10.9090}{18.9382}{11.1}
\wordat{497.587}{116.056}{zpl-Regular-lf-t1}{10.9090}{18.3214}{and}
\wordat{96.279}{101.965}{zpl-Regular-lf-t1}{10.9090}{45.4185}{Corollary}
\wordat{144.405}{101.965}{zpl-Regular-lf-t1}{10.9090}{18.7282}{11.2}
\wordat{163.133}{101.965}{zpl-Regular-lf-t1}{10.9090}{2.6755}{,}
\wordat{168.527}{101.965}{zpl-Regular-lf-t1}{10.9090}{45.4935}{including}
\wordat{216.728}{101.965}{zpl-Regular-lf-t1}{10.9090}{15.0040}{the}
\wordat{234.440}{101.965}{zpl-Regular-lf-t1}{10.9090}{38.8262}{uniform}
\wordat{275.973}{101.965}{zpl-Regular-lf-t1}{10.9090}{53.6697}{quantifiers.}
\wordat{333.581}{101.965}{zpl-Regular-lf-t1}{10.9090}{17.9149}{The}
\wordat{354.204}{101.965}{zpl-Regular-lf-t1}{10.9090}{67.7961}{short-segment}
\wordat{424.707}{101.965}{zpl-Regular-lf-t1}{10.9090}{31.4848}{results}
\wordat{458.896}{101.965}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{462.529}{101.965}{zpl-Regular-lf-t1}{10.9090}{19.0909}{12.4}
\wordat{481.620}{101.965}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{485.253}{101.965}{zpl-Regular-lf-t1}{10.9090}{2.6754}{,}
\wordat{490.640}{101.965}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{494.273}{101.965}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.5}
\wordat{513.364}{101.965}{zpl-Regular-lf-t1}{10.9090}{3.6328}{)}
\wordat{96.279}{87.874}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{117.475}{87.874}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{121.108}{87.874}{zpl-Regular-lf-t1}{10.9090}{19.0909}{11.6}
\wordat{140.199}{87.874}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{146.559}{87.874}{zpl-Regular-lf-t1}{10.9090}{14.9891}{are}
\wordat{164.276}{87.874}{cmtt10}{9.9630}{51.2730}{sparse\char95{}gap}
\wordat{215.549}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{221.004}{87.874}{cmtt10}{9.9630}{61.5276}{sparse\char95{}bound}
\wordat{285.259}{87.874}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{306.456}{87.874}{cmtt10}{9.9630}{102.5458}{least\char95{}representative}
\wordat{409.001}{87.874}{zpl-Regular-lf-t1}{10.9090}{2.7273}{.}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
\put(309.342,626.780){\rule{26.311bp}{0.644bp}}
\put(331.647,366.084){\rule{9.382bp}{0.638bp}}
}

\pdfbookmark[1]{C Scope of the formal verification}{heading19}
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(240.948,747.505){\hyperlink{sheet14}{\linkarea{\rule{7.404bp}{14.778bp}}}}
\put(94.841,734.106){\hyperlink{sheet16}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(265.326,705.924){\hyperlink{sheet16}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(312.587,663.651){\hyperlink{sheet42}{\linkarea{\rule{16.840bp}{12.334bp}}}}
\put(268.900,477.081){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.602bp}}}}
\put(286.973,477.081){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.602bp}}}}
\put(369.160,400.550){\hyperlink{sheet8}{\linkarea{\rule{15.370bp}{13.044bp}}}}
\put(456.779,338.318){\hyperlink{sheet17}{\linkarea{\rule{15.902bp}{13.044bp}}}}
\put(200.566,310.845){\hyperlink{sheet18}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(472.371,249.301){\hyperlink{sheet3}{\linkarea{\rule{15.902bp}{11.647bp}}}}
\put(282.465,146.742){\hyperlink{sheet11}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(434.899,146.742){\hyperlink{sheet11}{\linkarea{\rule{15.629bp}{12.335bp}}}}
\put(474.916,113.276){\hyperlink{sheet27}{\linkarea{\rule{20.931bp}{11.751bp}}}}
\put(143.413,97.892){\hyperlink{sheet28}{\linkarea{\rule{20.720bp}{13.044bp}}}}
\put(461.533,98.602){\hyperlink{sheet32}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(493.277,98.602){\hyperlink{sheet28}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(120.112,84.510){\hyperlink{sheet28}{\linkarea{\rule{21.083bp}{12.335bp}}}}
}}
\finishsheet
\startsheet{48}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{48}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{84.214}{751.561}{zpl-Regular-lf-t1}{10.9090}{6.6109}{$\bullet$}
\wordat{96.279}{751.561}{zpl-Regular-lf-t1}{10.9090}{10.1558}{In}
\wordat{109.142}{751.561}{zpl-Regular-lf-t1}{10.9090}{15.4934}{the}
\wordat{127.343}{751.561}{zpl-Regular-lf-t1}{10.9090}{54.0611}{namespace}
\wordat{184.110}{751.561}{cmtt10}{9.9630}{25.6365}{Joint}
\wordat{209.746}{751.561}{zpl-Regular-lf-t1}{10.9090}{2.7627}{,}
\wordat{215.221}{751.561}{cmtt10}{9.9630}{56.4003}{model\char95{}limit}
\wordat{274.328}{751.561}{zpl-Regular-lf-t1}{10.9090}{32.5560}{proves}
\wordat{309.591}{751.561}{zpl-Regular-lf-t1}{10.9090}{60.1944}{convergence}
\wordat{372.493}{751.561}{zpl-Regular-lf-t1}{10.9090}{9.7138}{of}
\wordat{384.915}{751.561}{zpl-Regular-lf-t1}{10.9090}{61.2111}{finite-period}
\wordat{448.833}{751.561}{zpl-Regular-lf-t1}{10.9090}{44.6457}{averages.}
\wordat{497.402}{751.561}{zpl-Regular-lf-t1}{10.9090}{18.4992}{The}
\wordat{96.279}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.1757}{tail}
\wordat{114.182}{737.470}{zpl-Regular-lf-t1}{10.9090}{39.8038}{estimate}
\wordat{156.712}{737.470}{zpl-Regular-lf-t1}{10.9090}{9.4094}{in}
\wordat{168.849}{737.470}{zpl-Regular-lf-t1}{10.9090}{34.4148}{Section}
\wordat{205.990}{737.470}{zpl-Regular-lf-t1}{10.9090}{10.7782}{12}
\wordat{219.495}{737.470}{zpl-Regular-lf-t1}{10.9090}{44.0612}{identifies}
\wordat{266.283}{737.470}{zpl-Regular-lf-t1}{10.9090}{17.6547}{this}
\wordat{286.665}{737.470}{zpl-Regular-lf-t1}{10.9090}{22.4402}{limit}
\wordat{311.832}{737.470}{zpl-Regular-lf-t1}{10.9090}{22.0845}{with}
\wordat{336.643}{737.470}{zpl-Regular-lf-t1}{10.9090}{15.1111}{the}
\wordat{354.481}{737.470}{zpl-Regular-lf-t1}{10.9090}{57.5556}{expectation.}
\wordat{415.971}{737.470}{zpl-Regular-lf-t1}{10.9090}{18.0427}{The}
\wordat{436.741}{737.470}{zpl-Regular-lf-t1}{10.9090}{23.8306}{pairs}
\wordat{463.302}{737.470}{cmtt10}{9.9630}{51.2729}{joint\char95{}test}
\wordat{514.575}{737.470}{zpl-Regular-lf-t1}{10.9090}{2.6945}{,}
\wordat{96.279}{723.379}{cmtt10}{9.9630}{56.4003}{joint\char95{}count}
\wordat{155.407}{723.379}{zpl-Regular-lf-t1}{10.9090}{18.1736}{and}
\wordat{176.309}{723.379}{cmtt10}{9.9630}{51.2730}{short\char95{}test}
\wordat{227.581}{723.379}{zpl-Regular-lf-t1}{10.9090}{2.6836}{,}
\wordat{232.993}{723.379}{cmtt10}{9.9630}{56.4003}{short\char95{}count}
\wordat{292.121}{723.379}{zpl-Regular-lf-t1}{10.9090}{19.8589}{give}
\wordat{314.712}{723.379}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{318.345}{723.379}{zpl-Regular-lf-t1}{10.9090}{19.0909}{12.1}
\wordat{337.436}{723.379}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{343.796}{723.379}{zpl-Regular-lf-t1}{10.9090}{18.1736}{and}
\wordat{364.698}{723.379}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{368.331}{723.379}{zpl-Regular-lf-t1}{10.9090}{19.0909}{12.2}
\wordat{387.422}{723.379}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{393.782}{723.379}{zpl-Regular-lf-t1}{10.9090}{29.7347}{before}
\wordat{426.243}{723.379}{zpl-Regular-lf-t1}{10.9090}{38.6551}{division}
\wordat{467.625}{723.379}{zpl-Regular-lf-t1}{10.9090}{11.5826}{by}
\glyphat{482.148}{723.379}{NewPXMI}{10.9091}{29} 
\wordat{491.312}{723.379}{zpl-Regular-lf-t1}{10.9090}{2.6836}{.}
\wordat{497.935}{723.379}{zpl-Regular-lf-t1}{10.9090}{17.9696}{The}
\wordat{96.279}{709.288}{zpl-Regular-lf-t1}{10.9090}{18.0473}{two}
\wordat{117.045}{709.288}{zpl-Regular-lf-t1}{10.9090}{68.6254}{short-segment}
\wordat{188.401}{709.288}{zpl-Regular-lf-t1}{10.9090}{44.5876}{estimates}
\wordat{235.718}{709.288}{zpl-Regular-lf-t1}{10.9090}{22.2071}{have}
\wordat{260.655}{709.288}{zpl-Regular-lf-t1}{10.9090}{69.8928}{corresponding}
\wordat{333.267}{709.288}{zpl-Regular-lf-t1}{10.9090}{22.5537}{limit}
\wordat{358.550}{709.288}{zpl-Regular-lf-t1}{10.9090}{44.7284}{theorems}
\wordat{405.998}{709.288}{zpl-Regular-lf-t1}{10.9090}{13.6384}{for}
\glyphat{422.577}{709.288}{NewPXMI}{10.9091}{29} 
\glyphat{431.741}{709.288}{pxsys}{10.9091}{157} 
\glyphat{437.239}{709.288}{NewPXMI}{10.9091}{32} 
\glyphat{445.017}{709.288}{pxsys}{10.9091}{185} 
\glyphat{449.010}{709.288}{NewPXMI}{10.9091}{45} 
\glyphat{457.672}{709.288}{pxsys}{10.9091}{186} 
\wordat{461.446}{713.248}{zpl-Regular-lf-t1}{7.9700}{3.9850}{2}
\glyphat{468.959}{709.288}{pxsys}{10.9091}{33} 
\glyphat{483.741}{709.288}{pxsys}{10.9091}{49} 
\wordat{493.535}{709.288}{zpl-Regular-lf-t1}{10.9090}{2.7082}{.}
\wordat{500.175}{709.288}{zpl-Regular-lf-t1}{10.9090}{15.9458}{For}
\wordat{96.279}{695.197}{zpl-Regular-lf-t1}{10.9090}{17.5309}{one}
\wordat{116.537}{695.197}{zpl-Regular-lf-t1}{10.9090}{23.4764}{form}
\wordat{142.741}{695.197}{cmtt10}{9.9630}{133.3099}{SF.short\char95{}progression\char95{}limit}
\wordat{278.778}{695.197}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\wordat{306.324}{695.197}{zpl-Regular-lf-t1}{10.9090}{35.8473}{relative}
\wordat{344.898}{695.197}{zpl-Regular-lf-t1}{10.9090}{62.1382}{convergence.}
\wordat{84.214}{674.785}{zpl-Regular-lf-t1}{10.9090}{6.6109}{$\bullet$}
\wordat{96.279}{674.785}{zpl-Regular-lf-t1}{10.9090}{16.0742}{For}
\wordat{115.083}{674.785}{zpl-Regular-lf-t1}{10.9090}{18.1818}{real}
\wordat{135.995}{674.785}{zpl-Regular-lf-t1}{10.9090}{13.4207}{set}
\wordat{152.146}{674.785}{zpl-Regular-lf-t1}{10.9090}{47.8406}{functions,}
\wordat{202.713}{674.785}{cmtt10}{9.9630}{117.9278}{Profiles.Budget.precise}
\wordat{323.369}{674.785}{zpl-Regular-lf-t1}{10.9090}{32.1594}{proves}
\wordat{358.258}{674.785}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{361.891}{674.785}{zpl-Regular-lf-t1}{10.9090}{13.6364}{5.3}
\wordat{375.527}{674.785}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{381.889}{674.785}{zpl-Regular-lf-t1}{10.9090}{18.4875}{and}
\wordat{403.106}{674.785}{cmtt10}{9.9630}{112.8004}{Profiles.Budget.paired}
\wordat{96.279}{660.694}{zpl-Regular-lf-t1}{10.9090}{24.8182}{gives}
\wordat{123.824}{660.694}{zpl-Regular-lf-t1}{10.9090}{11.3564}{its}
\wordat{137.908}{660.694}{zpl-Regular-lf-t1}{10.9090}{35.3673}{version}
\wordat{176.003}{660.694}{zpl-Regular-lf-t1}{10.9090}{22.3418}{with}
\wordat{201.072}{660.694}{zpl-Regular-lf-t1}{10.9090}{5.4545}{a}
\wordat{209.254}{660.694}{zpl-Regular-lf-t1}{10.9090}{42.3710}{common}
\wordat{254.352}{660.694}{zpl-Regular-lf-t1}{10.9090}{64.5927}{denominator.}
\wordat{84.214}{640.283}{zpl-Regular-lf-t1}{10.9090}{6.6109}{$\bullet$}
\wordat{96.279}{640.283}{zpl-Regular-lf-t1}{10.9090}{10.0756}{In}
}
\layer{
\wordat{109.076}{640.283}{cmtt10}{9.9630}{41.0184}{Profiles}
\wordat{150.095}{640.283}{zpl-Regular-lf-t1}{10.9090}{2.7409}{,}
\wordat{155.558}{640.283}{cmtt10}{9.9630}{61.5276}{series\char95{}bound}
\wordat{219.807}{640.283}{zpl-Regular-lf-t1}{10.9090}{24.9423}{gives}
\wordat{247.473}{640.283}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{251.106}{640.283}{zpl-Regular-lf-t1}{10.9090}{19.0909}{13.6}
\wordat{270.197}{640.283}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{273.830}{640.283}{zpl-Regular-lf-t1}{10.9090}{2.7409}{.}
\wordat{280.507}{640.283}{zpl-Regular-lf-t1}{10.9090}{18.3531}{The}
\wordat{301.579}{640.283}{zpl-Regular-lf-t1}{10.9090}{57.7236}{finite-prime}
\wordat{362.022}{640.283}{zpl-Regular-lf-t1}{10.9090}{40.4997}{estimate}
\wordat{405.238}{640.283}{cmtt10}{9.9630}{56.4002}{finite\char95{}test}
\wordat{464.359}{640.283}{zpl-Regular-lf-t1}{10.9090}{30.5667}{covers}
\wordat{497.656}{640.283}{zpl-Regular-lf-t1}{10.9090}{18.2545}{real}
\wordat{96.279}{626.192}{zpl-Regular-lf-t1}{10.9090}{21.1898}{tests}
\wordat{120.198}{626.192}{zpl-Regular-lf-t1}{10.9090}{22.0961}{with}
\glyphat{145.032}{626.192}{pxsys}{10.9091}{106} 
\glyphat{148.959}{626.192}{NewPXMI}{10.9091}{54} 
\glyphat{154.959}{626.192}{pxsys}{10.9091}{106} 
\glyphat{161.167}{626.192}{pxsys}{10.9091}{20} 
\wordat{172.152}{626.192}{zpl-Regular-lf-t1}{10.9090}{5.4545}{1}
\wordat{177.608}{626.192}{zpl-Regular-lf-t1}{10.9090}{2.6973}{.}
\wordat{184.265}{626.192}{zpl-Regular-lf-t1}{10.9090}{18.0610}{The}
\wordat{205.055}{626.192}{zpl-Regular-lf-t1}{10.9090}{57.9806}{declarations}
\wordat{265.770}{626.192}{cmtt10}{9.9630}{51.2729}{sharp\char95{}test}
\wordat{319.776}{626.192}{zpl-Regular-lf-t1}{10.9090}{18.2660}{and}
\wordat{340.776}{626.192}{cmtt10}{9.9630}{56.4002}{sharp\char95{}count}
\wordat{399.909}{626.192}{zpl-Regular-lf-t1}{10.9090}{19.9706}{give}
\wordat{422.609}{626.192}{zpl-Regular-lf-t1}{10.9090}{55.5854}{Proposition}
\wordat{480.924}{626.192}{zpl-Regular-lf-t1}{10.9090}{18.8810}{13.1}
\wordat{502.546}{626.192}{zpl-Regular-lf-t1}{10.9090}{13.5727}{for}
\glyphat{96.279}{612.101}{pxsys}{10.9091}{187} 
\wordat{100.097}{612.101}{zpl-Regular-lf-t1}{10.9090}{5.4546}{0}
\glyphat{105.879}{612.101}{NewPXMI}{10.9091}{150} 
\wordat{110.646}{612.101}{zpl-Regular-lf-t1}{10.9090}{5.4546}{1}
\glyphat{116.101}{612.101}{pxsys}{10.9091}{188} 
\wordat{119.919}{612.101}{zpl-Regular-lf-t1}{10.9090}{36.5673}{-valued}
\wordat{159.214}{612.101}{zpl-Regular-lf-t1}{10.9090}{45.0655}{functions}
\wordat{207.006}{612.101}{zpl-Regular-lf-t1}{10.9090}{18.4691}{and}
\wordat{228.203}{612.101}{zpl-Regular-lf-t1}{10.9090}{13.7346}{for}
\wordat{244.665}{612.101}{zpl-Regular-lf-t1}{10.9090}{15.2945}{the}
\wordat{262.686}{612.101}{zpl-Regular-lf-t1}{10.9090}{30.0109}{count,}
\wordat{295.425}{612.101}{zpl-Regular-lf-t1}{10.9090}{59.1819}{respectively.}
\wordat{79.370}{587.206}{zpl-Bold-lf-t1}{10.9090}{18.7855}{C.3.}
\wordat{103.610}{587.206}{zpl-Bold-lf-t1}{10.9090}{54.3710}{Additional}
\wordat{160.708}{587.206}{zpl-Bold-lf-t1}{10.9090}{60.5892}{declarations}
\wordat{224.025}{587.206}{zpl-Bold-lf-t1}{10.9090}{18.7855}{and}
\wordat{245.537}{587.206}{zpl-Bold-lf-t1}{10.9090}{27.8728}{scope}
\wordat{79.370}{569.130}{zpl-Regular-lf-t1}{10.9090}{10.2260}{In}
\wordat{93.168}{569.130}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{112.340}{569.130}{zpl-Regular-lf-t1}{10.9090}{54.4347}{namespace}
\wordat{170.344}{569.130}{cmtt10}{9.9630}{92.2914}{SF.Profiles.Budget}
\wordat{262.635}{569.130}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{269.200}{569.130}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{288.372}{569.130}{zpl-Regular-lf-t1}{10.9090}{59.7980}{declarations}
\wordat{351.743}{569.130}{cmtt10}{9.9630}{71.7820}{precise\char95{}vector}
\wordat{427.097}{569.130}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{449.507}{569.130}{cmtt10}{9.9630}{66.6548}{paired\char95{}vector}
\wordat{79.370}{555.039}{zpl-Regular-lf-t1}{10.9090}{20.6077}{give}
\wordat{105.686}{555.039}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{126.995}{555.039}{zpl-Regular-lf-t1}{10.9090}{69.9572}{normed-space}
\wordat{202.660}{555.039}{zpl-Regular-lf-t1}{10.9090}{48.5928}{estimates.}
\wordat{264.139}{555.039}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{288.474}{555.039}{zpl-Regular-lf-t1}{10.9090}{40.1249}{equality}
\wordat{334.307}{555.039}{zpl-Regular-lf-t1}{10.9090}{41.5047}{example}
\wordat{381.520}{555.039}{zpl-Regular-lf-t1}{10.9090}{7.9560}{is}
\wordat{395.182}{555.039}{cmtt10}{9.9630}{25.6364}{sharp}
\wordat{420.818}{555.039}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{436.485}{555.039}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{460.821}{555.039}{zpl-Regular-lf-t1}{10.9090}{55.0800}{declaration}
\wordat{79.370}{540.948}{cmtt10}{9.9630}{123.0552}{SF.Profiles.sharp\char95{}vector}
\wordat{205.144}{540.948}{zpl-Regular-lf-t1}{10.9090}{37.4652}{handles}
\wordat{245.331}{540.948}{zpl-Regular-lf-t1}{10.9090}{15.1416}{the}
\wordat{263.194}{540.948}{zpl-Regular-lf-t1}{10.9090}{64.8000}{Banach-space}
\wordat{330.716}{540.948}{zpl-Regular-lf-t1}{10.9090}{42.5737}{estimate.}
\wordat{377.231}{540.948}{zpl-Regular-lf-t1}{10.9090}{18.0792}{The}
\wordat{398.032}{540.948}{zpl-Regular-lf-t1}{10.9090}{63.4392}{identification}
\wordat{464.182}{540.948}{zpl-Regular-lf-t1}{10.9090}{9.4932}{of}
\wordat{476.397}{540.948}{zpl-Regular-lf-t1}{10.9090}{39.5064}{periodic}
\wordat{79.370}{526.857}{zpl-Regular-lf-t1}{10.9090}{26.7914}{limits}
\wordat{108.513}{526.857}{zpl-Regular-lf-t1}{10.9090}{21.9057}{with}
\wordat{132.771}{526.857}{zpl-Regular-lf-t1}{10.9090}{30.0415}{model}
\wordat{165.175}{526.857}{zpl-Regular-lf-t1}{10.9090}{58.9497}{expectations}
\wordat{226.477}{526.857}{zpl-Regular-lf-t1}{10.9090}{7.6440}{is}
\wordat{236.484}{526.857}{zpl-Regular-lf-t1}{10.9090}{26.0003}{given}
\wordat{264.836}{526.857}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{276.532}{526.857}{zpl-Regular-lf-t1}{10.9090}{14.9886}{the}
\wordat{293.872}{526.857}{zpl-Regular-lf-t1}{10.9090}{20.2806}{text.}
\wordat{317.970}{526.857}{zpl-Regular-lf-t1}{10.9090}{17.8966}{The}
\wordat{338.229}{526.857}{zpl-Regular-lf-t1}{10.9090}{57.4423}{declarations}
\wordat{398.031}{526.857}{cmtt10}{9.9630}{97.4185}{SF.Inputs.all\char95{}pairs}
\wordat{497.806}{526.857}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{79.370}{512.766}{cmtt10}{9.9630}{148.6917}{SF.Inputs.quadratic\char95{}positions}
\wordat{231.126}{512.766}{zpl-Regular-lf-t1}{10.9090}{55.8923}{correspond}
\wordat{290.078}{512.766}{zpl-Regular-lf-t1}{10.9090}{9.6028}{to}
\wordat{302.743}{512.766}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
\wordat{306.376}{512.766}{zpl-Regular-lf-t1}{10.9090}{6.5891}{P}
\wordat{312.965}{512.766}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{319.663}{512.766}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{341.566}{512.766}{zpl-Regular-lf-t1}{10.9090}{3.6327}{(}
}
\layer{
\wordat{345.199}{512.766}{zpl-Regular-lf-t1}{10.9090}{5.7273}{S}
\wordat{350.926}{512.766}{zpl-Regular-lf-t1}{10.9090}{3.6327}{)}
\wordat{354.559}{512.766}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{362.292}{512.766}{zpl-Regular-lf-t1}{10.9090}{16.3905}{For}
\glyphat{382.289}{512.766}{NewPXMI}{10.9091}{58} 
\glyphat{391.234}{512.766}{pxmiaX}{10.9091}{61} 
\wordat{402.034}{512.766}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{407.485}{512.766}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{413.416}{512.766}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{432.076}{512.766}{zpl-Regular-lf-t1}{10.9090}{48.0253}{repetition}
\wordat{483.173}{512.766}{zpl-Regular-lf-t1}{10.9090}{32.7365}{results}
\wordat{79.370}{498.675}{zpl-Regular-lf-t1}{10.9090}{36.7312}{include}
\wordat{119.802}{498.675}{cmtt10}{9.9630}{76.9095}{SF.return\char95{}lower}
\wordat{196.711}{498.675}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{203.437}{498.675}{cmtt10}{9.9630}{76.9095}{SF.return\char95{}upper}
\wordat{280.346}{498.675}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{287.071}{498.675}{cmtt10}{9.9630}{92.2912}{SF.return\char95{}exponent}
\wordat{383.063}{498.675}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{405.602}{498.675}{cmtt10}{9.9630}{82.0366}{SF.repeat\char95{}in\char95{}box}
\wordat{487.638}{498.675}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{497.274}{498.675}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{79.043}{484.584}{zpl-Regular-lf-t1}{10.9090}{19.1047}{pair}
\wordat{100.575}{484.584}{zpl-Regular-lf-t1}{10.9090}{26.7380}{count}
\wordat{129.739}{484.584}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{150.277}{484.584}{zpl-Regular-lf-t1}{10.9090}{17.8004}{real}
\wordat{170.504}{484.584}{zpl-Regular-lf-t1}{10.9090}{47.4891}{endpoints}
\wordat{220.420}{484.584}{zpl-Regular-lf-t1}{10.9090}{14.6893}{are}
\wordat{237.536}{484.584}{zpl-Regular-lf-t1}{10.9090}{33.3129}{treated}
\wordat{273.276}{484.584}{zpl-Regular-lf-t1}{10.9090}{11.5355}{by}
\wordat{287.235}{484.584}{cmtt10}{9.9630}{61.5275}{SF.tau\char95{}pairs}
\wordat{351.191}{484.584}{zpl-Regular-lf-t1}{10.9090}{18.0997}{and}
\wordat{371.718}{484.584}{zpl-Regular-lf-t1}{10.9090}{57.4530}{declarations}
\wordat{431.597}{484.584}{zpl-Regular-lf-t1}{10.9090}{9.3332}{in}
\wordat{443.360}{484.584}{cmtt10}{9.9630}{71.7820}{SF.DivisorRuns}
\wordat{515.142}{484.584}{zpl-Regular-lf-t1}{10.9090}{2.6727}{.}
\wordat{92.387}{470.493}{zpl-Regular-lf-t1}{10.9090}{18.6271}{The}
\wordat{115.665}{470.493}{zpl-Regular-lf-t1}{10.9090}{32.7476}{formal}
\wordat{153.064}{470.493}{zpl-Regular-lf-t1}{10.9090}{31.5236}{claims}
\wordat{189.239}{470.493}{zpl-Regular-lf-t1}{10.9090}{15.2889}{are}
\wordat{209.179}{470.493}{zpl-Regular-lf-t1}{10.9090}{35.2957}{limited}
\wordat{249.126}{470.493}{zpl-Regular-lf-t1}{10.9090}{9.5917}{to}
\wordat{263.369}{470.493}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{283.620}{470.493}{zpl-Regular-lf-t1}{10.9090}{43.4075}{supplied}
\wordat{331.679}{470.493}{zpl-Regular-lf-t1}{10.9090}{62.5798}{declarations.}
\wordat{403.973}{470.493}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{427.251}{470.493}{zpl-Regular-lf-t1}{10.9090}{16.8912}{full}
\wordat{448.794}{470.493}{zpl-Regular-lf-t1}{10.9090}{52.6765}{statements}
\wordat{506.121}{470.493}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{79.032}{456.402}{zpl-Regular-lf-t1}{10.9090}{48.9712}{Theorems}
\wordat{130.718}{456.402}{zpl-Regular-lf-t1}{10.9090}{8.6570}{A}
\wordat{139.375}{456.402}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{144.872}{456.402}{zpl-Regular-lf-t1}{10.9090}{6.7988}{B}
\wordat{151.671}{456.402}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{157.168}{456.402}{zpl-Regular-lf-t1}{10.9090}{7.8892}{C}
\wordat{167.772}{456.402}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{189.326}{456.402}{zpl-Regular-lf-t1}{10.9090}{8.6125}{D}
\wordat{197.938}{456.402}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{203.435}{456.402}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{221.751}{456.402}{zpl-Regular-lf-t1}{10.9090}{56.3374}{polynomial}
\wordat{280.803}{456.402}{zpl-Regular-lf-t1}{10.9090}{31.7684}{record}
\wordat{315.286}{456.402}{zpl-Regular-lf-t1}{10.9090}{17.7035}{law}
\wordat{335.705}{456.402}{zpl-Regular-lf-t1}{10.9090}{47.9585}{(Theorem}
\wordat{386.379}{456.402}{zpl-Regular-lf-t1}{10.9090}{13.9091}{9.1}
\wordat{400.288}{456.402}{zpl-Regular-lf-t1}{10.9090}{6.4872}{),}
\wordat{409.490}{456.402}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{427.805}{456.402}{zpl-Regular-lf-t1}{10.9090}{36.1414}{general}
\wordat{466.662}{456.402}{zpl-Regular-lf-t1}{10.9090}{32.7364}{results}
\wordat{502.113}{456.402}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\glyphat{79.916}{442.311}{NewPXMI}{10.9091}{58} 
\glyphat{89.767}{442.311}{NewPXMI_gnu}{10.9091}{55} 
\wordat{101.483}{442.311}{zpl-Regular-lf-t1}{10.9090}{5.4546}{2}
\wordat{110.496}{442.311}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{132.884}{442.311}{zpl-Regular-lf-t1}{10.9090}{58.8633}{Appendices}
\wordat{195.308}{442.311}{zpl-Regular-lf-t1}{10.9090}{8.6570}{A}
\wordat{207.515}{442.311}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{229.914}{442.311}{zpl-Regular-lf-t1}{10.9090}{6.7988}{B}
\wordat{240.262}{442.311}{zpl-Regular-lf-t1}{10.9090}{22.8443}{have}
\wordat{266.656}{442.311}{zpl-Regular-lf-t1}{10.9090}{66.9862}{mathematical}
\wordat{337.192}{442.311}{zpl-Regular-lf-t1}{10.9090}{31.6571}{proofs}
\wordat{372.410}{442.311}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{385.674}{442.311}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{404.835}{442.311}{zpl-Regular-lf-t1}{10.9090}{21.1085}{text.}
\wordat{432.364}{442.311}{zpl-Regular-lf-t1}{10.9090}{24.6469}{They}
\wordat{460.560}{442.311}{zpl-Regular-lf-t1}{10.9090}{15.2888}{are}
\wordat{479.410}{442.311}{zpl-Regular-lf-t1}{10.9090}{36.4975}{outside}
\wordat{79.370}{428.219}{zpl-Regular-lf-t1}{10.9090}{15.6005}{the}
\wordat{98.587}{428.219}{zpl-Regular-lf-t1}{10.9090}{27.7514}{scope}
\wordat{129.955}{428.219}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{143.352}{428.219}{zpl-Regular-lf-t1}{10.9090}{15.6004}{the}
\wordat{162.569}{428.219}{zpl-Regular-lf-t1}{10.9090}{32.7476}{formal}
\wordat{198.933}{428.219}{zpl-Regular-lf-t1}{10.9090}{55.4695}{verification}
\wordat{258.019}{428.219}{zpl-Regular-lf-t1}{10.9090}{9.7809}{of}
\wordat{271.416}{428.219}{zpl-Regular-lf-t1}{10.9090}{48.9711}{Theorems}
\wordat{324.003}{428.219}{zpl-Regular-lf-t1}{10.9090}{13.9091}{3.1}
\wordat{341.529}{428.219}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{363.984}{428.219}{zpl-Regular-lf-t1}{10.9090}{13.9091}{1.1}
\wordat{377.893}{428.219}{zpl-Regular-lf-t1}{10.9090}{2.7818}{.}
\wordat{387.284}{428.219}{zpl-Regular-lf-t1}{10.9090}{18.6270}{The}
\wordat{409.539}{428.219}{zpl-Regular-lf-t1}{10.9090}{43.2072}{summed}
\wordat{456.362}{428.219}{zpl-Regular-lf-t1}{10.9090}{59.2750}{discrepancy}
}
\layer{
\wordat{514.491}{428.219}{zpl-Regular-lf-t1}{10.9090}{2.7818}{,}
\wordat{79.370}{414.128}{zpl-Regular-lf-t1}{10.9090}{57.1386}{congruence}
\wordat{139.391}{414.128}{zpl-Regular-lf-t1}{10.9090}{68.7443}{constructions,}
\wordat{211.073}{414.128}{zpl-Regular-lf-t1}{10.9090}{34.7950}{further}
\wordat{248.761}{414.128}{zpl-Regular-lf-t1}{10.9090}{23.0557}{local}
\wordat{274.698}{414.128}{zpl-Regular-lf-t1}{10.9090}{36.3751}{density}
\wordat{313.966}{414.128}{zpl-Regular-lf-t1}{10.9090}{58.3292}{calculations}
\wordat{375.189}{414.128}{zpl-Regular-lf-t1}{10.9090}{18.8385}{and}
\wordat{396.909}{414.128}{zpl-Regular-lf-t1}{10.9090}{27.6179}{lower}
\wordat{427.409}{414.128}{zpl-Regular-lf-t1}{10.9090}{36.9314}{bounds}
\wordat{467.234}{414.128}{zpl-Regular-lf-t1}{10.9090}{14.0092}{for}
\wordat{484.136}{414.128}{zpl-Regular-lf-t1}{10.9090}{31.7684}{record}
\wordat{79.370}{400.037}{zpl-Regular-lf-t1}{10.9090}{65.0728}{discrepancies}
\wordat{147.170}{400.037}{zpl-Regular-lf-t1}{10.9090}{14.9891}{are}
\wordat{164.886}{400.037}{zpl-Regular-lf-t1}{10.9090}{19.2109}{also}
\wordat{186.825}{400.037}{zpl-Regular-lf-t1}{10.9090}{38.8146}{justified}
\wordat{228.367}{400.037}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{240.617}{400.037}{zpl-Regular-lf-t1}{10.9090}{15.2946}{the}
\wordat{258.639}{400.037}{zpl-Regular-lf-t1}{10.9090}{20.6945}{text.}
\wordat{79.370}{375.143}{zpl-Bold-lf-t1}{10.9090}{18.7855}{Use}
\wordat{100.883}{375.143}{zpl-Bold-lf-t1}{10.9090}{10.3091}{of}
\wordat{113.919}{375.143}{zpl-Bold-lf-t1}{10.9090}{12.7309}{AI}
\wordat{129.377}{375.143}{zpl-Bold-lf-t1}{10.9090}{24.2400}{tools}
\wordat{79.370}{357.067}{zpl-Regular-lf-t1}{10.9090}{39.6465}{OpenAI}
\wordat{122.277}{357.067}{zpl-Regular-lf-t1}{10.9090}{31.8352}{Codex}
\wordat{157.383}{357.067}{zpl-Regular-lf-t1}{10.9090}{38.5449}{assisted}
\wordat{199.189}{357.067}{zpl-Regular-lf-t1}{10.9090}{9.7141}{in}
\wordat{212.163}{357.067}{zpl-Regular-lf-t1}{10.9090}{55.1023}{developing}
\wordat{270.537}{357.067}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{289.397}{357.067}{zpl-Regular-lf-t1}{10.9090}{55.5028}{arguments,}
\wordat{348.294}{357.067}{zpl-Regular-lf-t1}{10.9090}{36.4418}{writing}
\wordat{388.007}{357.067}{zpl-Regular-lf-t1}{10.9090}{15.5893}{the}
\wordat{406.868}{357.067}{zpl-Regular-lf-t1}{10.9090}{24.1684}{Lean}
\wordat{434.297}{357.067}{zpl-Regular-lf-t1}{10.9090}{34.4389}{proofs,}
\wordat{472.130}{357.067}{zpl-Regular-lf-t1}{10.9090}{43.7747}{checking}
\wordat{79.370}{342.976}{zpl-Regular-lf-t1}{10.9090}{45.6679}{examples}
\wordat{127.754}{342.976}{zpl-Regular-lf-t1}{10.9090}{18.6169}{and}
\wordat{149.098}{342.976}{zpl-Regular-lf-t1}{10.9090}{39.4660}{drafting}
\wordat{191.280}{342.976}{zpl-Regular-lf-t1}{10.9090}{15.4169}{the}
\wordat{209.413}{342.976}{zpl-Regular-lf-t1}{10.9090}{58.0498}{manuscript.}
\wordat{271.400}{342.976}{zpl-Regular-lf-t1}{10.9090}{18.4080}{The}
\wordat{292.524}{342.976}{zpl-Regular-lf-t1}{10.9090}{39.4001}{external}
\wordat{334.640}{342.976}{zpl-Regular-lf-t1}{10.9090}{37.8825}{spectral}
\wordat{375.238}{342.976}{zpl-Regular-lf-t1}{10.9090}{40.7416}{theorem}
\wordat{418.707}{342.976}{zpl-Regular-lf-t1}{10.9090}{18.6169}{and}
\wordat{440.040}{342.976}{zpl-Regular-lf-t1}{10.9090}{11.4472}{its}
\wordat{454.203}{342.976}{zpl-Regular-lf-t1}{10.9090}{32.3624}{formal}
\wordat{489.282}{342.976}{zpl-Regular-lf-t1}{10.9090}{26.6222}{proof}
\wordat{79.370}{328.885}{zpl-Regular-lf-t1}{10.9090}{14.9891}{are}
\wordat{97.086}{328.885}{zpl-Regular-lf-t1}{10.9090}{48.1091}{attributed}
\wordat{147.923}{328.885}{zpl-Regular-lf-t1}{10.9090}{49.2110}{separately}
\wordat{199.861}{328.885}{zpl-Regular-lf-t1}{10.9090}{9.5236}{in}
\wordat{212.112}{328.885}{zpl-Regular-lf-t1}{10.9090}{3.6327}{[}
\wordat{215.745}{328.885}{zpl-Regular-lf-t1}{10.9090}{10.9091}{28}
\wordat{226.654}{328.885}{zpl-Regular-lf-t1}{10.9090}{2.7273}{,}
\wordat{232.108}{328.885}{zpl-Regular-lf-t1}{10.9090}{10.9091}{29}
\wordat{243.017}{328.885}{zpl-Regular-lf-t1}{10.9090}{6.3600}{].}
\wordat{79.370}{298.750}{zpl-Bold-lf-t1}{11.9550}{59.4652}{References}
\wordat{85.928}{279.343}{zpl-Regular-lf-t1}{9.9630}{11.6164}{[1]}
\wordat{103.004}{279.343}{zpl-Regular-lf-t1}{9.9630}{9.9925}{A.}
\wordat{115.487}{279.343}{zpl-Regular-lf-t1}{9.9630}{26.7994}{Beker,}
\wordat{144.777}{279.343}{zpl-Italic-lf-t1}{9.9630}{48.7470}{Consecutive}
\wordat{196.015}{279.343}{zpl-Italic-lf-t1}{9.9630}{31.5615}{integers}
\wordat{230.067}{279.343}{zpl-Italic-lf-t1}{9.9630}{18.0124}{with}
\wordat{250.570}{279.343}{zpl-Italic-lf-t1}{9.9630}{32.9961}{different}
\wordat{286.057}{279.343}{zpl-Italic-lf-t1}{9.9630}{34.9688}{numbers}
\wordat{323.516}{279.343}{zpl-Italic-lf-t1}{9.9630}{7.1930}{of}
\wordat{333.200}{279.343}{zpl-Italic-lf-t1}{9.9630}{31.4519}{divisors}
\wordat{364.652}{279.343}{zpl-Regular-lf-t1}{9.9630}{2.4907}{,}
\wordat{369.633}{279.343}{zpl-Regular-lf-t1}{9.9630}{21.5989}{note,}
\wordat{393.723}{279.343}{zpl-Regular-lf-t1}{9.9630}{4.9813}{3}
\wordat{401.195}{279.343}{zpl-Regular-lf-t1}{9.9630}{35.0584}{October}
\wordat{438.744}{279.343}{zpl-Regular-lf-t1}{9.9630}{22.4158}{2025.}
\wordat{85.928}{259.095}{zpl-Regular-lf-t1}{9.9630}{11.6164}{[2]}
\wordat{102.999}{259.095}{zpl-Regular-lf-t1}{9.9630}{8.6121}{L.}
\wordat{114.112}{259.095}{zpl-Regular-lf-t1}{9.9630}{31.5877}{Cheng,}
\wordat{148.200}{259.095}{zpl-Italic-lf-t1}{9.9630}{41.7802}{Squarefree}
\wordat{192.471}{259.095}{zpl-Italic-lf-t1}{9.9630}{31.6978}{integers}
\wordat{226.659}{259.095}{zpl-Italic-lf-t1}{9.9630}{8.3420}{in}
\wordat{237.502}{259.095}{zpl-Italic-lf-t1}{9.9630}{41.0501}{arithmetic}
\wordat{281.053}{259.095}{zpl-Italic-lf-t1}{9.9630}{50.1223}{progressions}
\wordat{333.676}{259.095}{zpl-Italic-lf-t1}{9.9630}{15.0037}{and}
\wordat{351.170}{259.095}{zpl-Italic-lf-t1}{9.9630}{11.9729}{the}
\wordat{365.643}{259.095}{zpl-Italic-lf-t1}{9.9630}{16.0939}{first}
\wordat{384.238}{259.095}{zpl-Italic-lf-t1}{9.9630}{25.8764}{return}
\wordat{412.615}{259.095}{zpl-Italic-lf-t1}{9.9630}{7.2218}{of}
\wordat{422.327}{259.095}{zpl-Italic-lf-t1}{9.9630}{11.9729}{the}
\wordat{436.801}{259.095}{zpl-Italic-lf-t1}{9.9630}{40.1099}{squarefree}
\wordat{479.411}{259.095}{zpl-Italic-lf-t1}{9.9630}{35.2387}{sequence}
\wordat{514.650}{259.095}{zpl-Regular-lf-t1}{9.9630}{2.5006}{,}
\wordat{102.999}{246.661}{zpl-Regular-lf-t1}{9.9630}{39.8205}{alphaXiv}
\wordat{141.724}{246.661}{zpl-Regular-lf-t1}{9.9630}{2.4906}{,}
\wordat{146.705}{246.661}{zpl-Regular-lf-t1}{9.9630}{9.9626}{14}
\wordat{159.158}{246.661}{zpl-Regular-lf-t1}{9.9630}{44.6922}{December}
\wordat{206.341}{246.661}{zpl-Regular-lf-t1}{9.9630}{22.4158}{2026.}
\wordat{85.928}{226.414}{zpl-Regular-lf-t1}{9.9630}{11.6164}{[3]}
\wordat{103.004}{226.414}{zpl-Regular-lf-t1}{9.9630}{9.7235}{K.}
\wordat{115.218}{226.414}{zpl-Regular-lf-t1}{9.9630}{40.8068}{Dohmen,}
\wordat{158.515}{226.414}{zpl-Italic-lf-t1}{9.9630}{37.6885}{Improved}
\wordat{198.695}{226.414}{zpl-Italic-lf-t1}{9.9630}{42.8292}{Bonferroni}
}
\layer{
\wordat{244.015}{226.414}{zpl-Italic-lf-t1}{9.9630}{46.5353}{Inequalities}
\wordat{293.040}{226.414}{zpl-Italic-lf-t1}{9.9630}{12.1743}{via}
\wordat{307.705}{226.414}{zpl-Italic-lf-t1}{9.9630}{34.0721}{Abstract}
\wordat{344.268}{226.414}{zpl-Italic-lf-t1}{9.9630}{6.0872}{T}
\wordat{349.259}{226.414}{zpl-Italic-lf-t1}{9.9630}{17.9028}{ubes}
\wordat{367.162}{226.414}{zpl-Regular-lf-t1}{9.9630}{2.4907}{,}
\wordat{372.144}{226.414}{zpl-Regular-lf-t1}{9.9630}{39.6910}{Springer,}
\wordat{414.325}{226.414}{zpl-Regular-lf-t1}{9.9630}{22.4158}{2003.}
\wordat{85.928}{206.166}{zpl-Regular-lf-t1}{9.9630}{11.6164}{[4]}
\wordat{102.999}{206.166}{zpl-Regular-lf-t1}{9.9630}{10.2025}{A.}
\wordat{117.419}{206.166}{zpl-Regular-lf-t1}{9.9630}{26.8476}{Entin,}
\wordat{148.931}{206.166}{zpl-Italic-lf-t1}{9.9630}{25.2522}{Lower}
\wordat{178.410}{206.166}{zpl-Italic-lf-t1}{9.9630}{29.5507}{bounds}
\wordat{212.178}{206.166}{zpl-Italic-lf-t1}{9.9630}{10.1618}{on}
\wordat{226.567}{206.166}{zpl-Italic-lf-t1}{9.9630}{12.1739}{the}
\wordat{242.958}{206.166}{zpl-Italic-lf-t1}{9.9630}{18.4336}{least}
\wordat{265.609}{206.166}{zpl-Italic-lf-t1}{9.9630}{34.6214}{common}
\wordat{304.458}{206.166}{zpl-Italic-lf-t1}{9.9630}{34.4487}{multiple}
\wordat{343.134}{206.166}{zpl-Italic-lf-t1}{9.9630}{7.3369}{of}
\wordat{354.698}{206.166}{zpl-Italic-lf-t1}{9.9630}{4.5119}{a}
\wordat{363.427}{206.166}{zpl-Italic-lf-t1}{9.9630}{45.4844}{polynomial}
\wordat{413.139}{206.166}{zpl-Italic-lf-t1}{9.9630}{35.8002}{sequence}
\wordat{453.166}{206.166}{zpl-Italic-lf-t1}{9.9630}{15.2428}{and}
\wordat{472.626}{206.166}{zpl-Italic-lf-t1}{9.9630}{10.1619}{its}
\wordat{487.015}{206.166}{zpl-Italic-lf-t1}{9.9630}{27.5894}{radical}
\wordat{514.605}{206.166}{zpl-Regular-lf-t1}{9.9630}{2.5405}{,}
\wordat{102.999}{193.732}{zpl-Regular-lf-t1}{9.9630}{26.3810}{arXiv:}
\wordat{129.380}{193.732}{cmtt10}{8.9660}{46.8245}{2401.05184}
\wordat{178.695}{193.732}{zpl-Regular-lf-t1}{9.9630}{29.0509}{(2024).}
\wordat{85.928}{173.484}{zpl-Regular-lf-t1}{9.9630}{11.6164}{[5]}
\wordat{102.999}{173.484}{zpl-Regular-lf-t1}{9.9630}{5.8971}{P}
\wordat{107.598}{173.484}{zpl-Regular-lf-t1}{9.9630}{2.4408}{.}
\wordat{112.382}{173.484}{zpl-Regular-lf-t1}{9.9630}{27.5522}{Erd\char174{}s,}
\wordat{142.306}{173.484}{zpl-Regular-lf-t1}{9.9630}{23.7542}{Some}
\wordat{168.404}{173.484}{zpl-Regular-lf-t1}{9.9630}{40.7327}{problems}
\wordat{211.480}{173.484}{zpl-Regular-lf-t1}{9.9630}{16.5293}{and}
\wordat{230.342}{173.484}{zpl-Regular-lf-t1}{9.9630}{28.7238}{results}
\wordat{261.409}{173.484}{zpl-Regular-lf-t1}{9.9630}{8.5234}{in}
\wordat{272.276}{173.484}{zpl-Regular-lf-t1}{9.9630}{48.6703}{elementary}
\wordat{323.289}{173.484}{zpl-Regular-lf-t1}{9.9630}{34.1229}{number}
\wordat{359.756}{173.484}{zpl-Regular-lf-t1}{9.9630}{28.4602}{theory}
\wordat{388.216}{173.484}{zpl-Regular-lf-t1}{9.9630}{2.4408}{,}
\wordat{393.029}{173.484}{zpl-Italic-lf-t1}{9.9630}{21.0693}{Publ.}
\wordat{416.432}{173.484}{zpl-Italic-lf-t1}{9.9630}{23.8812}{Math.}
\wordat{442.656}{173.484}{zpl-Italic-lf-t1}{9.9630}{36.4564}{Debrecen}
\wordat{481.456}{173.484}{zpl-Bold-lf-t1}{9.9630}{4.8817}{2}
\wordat{488.681}{173.484}{zpl-Regular-lf-t1}{9.9630}{28.4700}{(1951),}
\wordat{102.501}{161.051}{zpl-Regular-lf-t1}{9.9630}{37.3597}{103\char21{}109.}
\wordat{85.928}{140.803}{zpl-Regular-lf-t1}{9.9630}{11.6164}{[6]}
\wordat{103.004}{140.803}{zpl-Regular-lf-t1}{9.9630}{6.0174}{P}
\wordat{107.726}{140.803}{zpl-Regular-lf-t1}{9.9630}{2.4906}{.}
\wordat{112.707}{140.803}{zpl-Regular-lf-t1}{9.9630}{28.1144}{Erd\char174{}s,}
\wordat{143.313}{140.803}{zpl-Regular-lf-t1}{9.9630}{55.8005}{Arithmetical}
\wordat{201.604}{140.803}{zpl-Regular-lf-t1}{9.9630}{45.2003}{properties}
\wordat{249.295}{140.803}{zpl-Regular-lf-t1}{9.9630}{8.7571}{of}
\wordat{260.542}{140.803}{zpl-Regular-lf-t1}{9.9630}{54.6548}{polynomials}
\wordat{315.197}{140.803}{zpl-Regular-lf-t1}{9.9630}{2.4907}{,}
\wordat{320.179}{140.803}{zpl-Italic-lf-t1}{9.9630}{5.8082}{J.}
\wordat{328.477}{140.803}{zpl-Italic-lf-t1}{9.9630}{30.4457}{London}
\wordat{361.414}{140.803}{zpl-Italic-lf-t1}{9.9630}{24.3685}{Math.}
\wordat{388.273}{140.803}{zpl-Italic-lf-t1}{9.9630}{16.5081}{Soc.}
\wordat{407.272}{140.803}{zpl-Bold-lf-t1}{9.9630}{9.9626}{28}
\wordat{419.725}{140.803}{zpl-Regular-lf-t1}{9.9630}{29.0509}{(1953),}
\wordat{451.267}{140.803}{zpl-Regular-lf-t1}{9.9630}{37.3597}{416\char21{}425.}
\wordat{85.928}{120.555}{zpl-Regular-lf-t1}{9.9630}{11.6164}{[7]}
\wordat{103.004}{120.555}{zpl-Regular-lf-t1}{9.9630}{6.0174}{P}
\wordat{107.726}{120.555}{zpl-Regular-lf-t1}{9.9630}{2.4906}{.}
\wordat{112.707}{120.555}{zpl-Regular-lf-t1}{9.9630}{28.1144}{Erd\char174{}s,}
\wordat{143.313}{120.555}{zpl-Regular-lf-t1}{9.9630}{24.2390}{Some}
\wordat{170.042}{120.555}{zpl-Regular-lf-t1}{9.9630}{68.1840}{unconventional}
\wordat{240.717}{120.555}{zpl-Regular-lf-t1}{9.9630}{41.5639}{problems}
\wordat{284.771}{120.555}{zpl-Regular-lf-t1}{9.9630}{8.6974}{in}
\wordat{295.959}{120.555}{zpl-Regular-lf-t1}{9.9630}{34.8193}{number}
\wordat{333.269}{120.555}{zpl-Regular-lf-t1}{9.9630}{29.0311}{theory}
\wordat{362.300}{120.555}{zpl-Regular-lf-t1}{9.9630}{2.4907}{,}
\wordat{367.282}{120.555}{zpl-Italic-lf-t1}{9.9630}{24.3685}{Math.}
\wordat{394.141}{120.555}{zpl-Italic-lf-t1}{9.9630}{21.3000}{Mag.}
\wordat{417.932}{120.555}{zpl-Bold-lf-t1}{9.9630}{9.9626}{52}
\wordat{430.385}{120.555}{zpl-Regular-lf-t1}{9.9630}{29.0509}{(1979),}
\wordat{461.927}{120.555}{zpl-Regular-lf-t1}{9.9630}{27.3971}{67\char21{}70.}
\wordat{85.928}{100.307}{zpl-Regular-lf-t1}{9.9630}{11.6164}{[8]}
\wordat{102.999}{100.307}{zpl-Regular-lf-t1}{9.9630}{5.9813}{P}
\wordat{107.683}{100.307}{zpl-Regular-lf-t1}{9.9630}{2.4757}{.}
\wordat{112.664}{100.307}{zpl-Regular-lf-t1}{9.9630}{27.9458}{Erd\char174{}s,}
\wordat{143.115}{100.307}{zpl-Regular-lf-t1}{9.9630}{24.0936}{Some}
\wordat{169.714}{100.307}{zpl-Regular-lf-t1}{9.9630}{41.3146}{problems}
\wordat{213.534}{100.307}{zpl-Regular-lf-t1}{9.9630}{16.7655}{and}
\wordat{232.805}{100.307}{zpl-Regular-lf-t1}{9.9630}{29.1341}{results}
\wordat{264.445}{100.307}{zpl-Regular-lf-t1}{9.9630}{11.1704}{on}
\wordat{278.121}{100.307}{zpl-Regular-lf-t1}{9.9630}{35.9868}{additive}
\wordat{316.613}{100.307}{zpl-Regular-lf-t1}{9.9630}{16.7655}{and}
\wordat{335.884}{100.307}{zpl-Regular-lf-t1}{9.9630}{60.8231}{multiplicative}
\wordat{399.212}{100.307}{zpl-Regular-lf-t1}{9.9630}{34.6104}{number}
\wordat{436.318}{100.307}{zpl-Regular-lf-t1}{9.9630}{28.8668}{theory}
\wordat{465.185}{100.307}{zpl-Regular-lf-t1}{9.9630}{2.4757}{,}
\wordat{470.166}{100.307}{zpl-Regular-lf-t1}{9.9630}{8.6452}{in}
\wordat{481.317}{100.307}{zpl-Italic-lf-t1}{9.9630}{34.5906}{Analytic}
\wordat{102.999}{87.874}{zpl-Italic-lf-t1}{9.9630}{33.0559}{Number}
\wordat{138.546}{87.874}{zpl-Italic-lf-t1}{9.9630}{28.3735}{Theory}
\wordat{169.410}{87.874}{zpl-Regular-lf-t1}{9.9630}{61.8279}{(Philadelphia,}
}
\layer{
\wordat{233.728}{87.874}{zpl-Regular-lf-t1}{9.9630}{25.7334}{1980),}
\wordat{261.952}{87.874}{zpl-Regular-lf-t1}{9.9630}{33.2452}{Lecture}
\wordat{297.688}{87.874}{zpl-Regular-lf-t1}{9.9630}{25.5142}{Notes}
\wordat{325.693}{87.874}{zpl-Regular-lf-t1}{9.9630}{8.6974}{in}
\wordat{336.881}{87.874}{zpl-Regular-lf-t1}{9.9630}{26.0920}{Math.}
\wordat{365.464}{87.874}{zpl-Bold-lf-t1}{9.9630}{14.9439}{899}
\wordat{380.408}{87.874}{zpl-Regular-lf-t1}{9.9630}{2.4907}{,}
\wordat{385.389}{87.874}{zpl-Regular-lf-t1}{9.9630}{39.6911}{Springer,}
\wordat{427.571}{87.874}{zpl-Regular-lf-t1}{9.9630}{22.4158}{1981,}
\wordat{452.477}{87.874}{zpl-Regular-lf-t1}{9.9630}{37.3597}{171\char21{}182.}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
}

\pdfbookmark[1]{References}{heading20}
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(204.994,733.397){\hyperlink{sheet31}{\linkarea{\rule{12.771bp}{13.044bp}}}}
\put(317.348,720.015){\hyperlink{sheet31}{\linkarea{\rule{21.084bp}{12.334bp}}}}
\put(367.334,720.015){\hyperlink{sheet32}{\linkarea{\rule{21.083bp}{12.334bp}}}}
\put(360.895,671.422){\hyperlink{sheet13}{\linkarea{\rule{15.629bp}{12.334bp}}}}
\put(250.110,636.919){\hyperlink{sheet35}{\linkarea{\rule{21.083bp}{12.335bp}}}}
\put(479.931,622.119){\hyperlink{sheet33}{\linkarea{\rule{20.874bp}{13.349bp}}}}
\put(305.379,509.402){\hyperlink{sheet11}{\linkarea{\rule{8.582bp}{12.335bp}}}}
\put(344.203,509.402){\hyperlink{sheet11}{\linkarea{\rule{7.720bp}{12.335bp}}}}
\put(129.723,452.329){\hyperlink{sheet1}{\linkarea{\rule{10.649bp}{13.043bp}}}}
\put(143.877,452.329){\hyperlink{sheet2}{\linkarea{\rule{8.792bp}{13.043bp}}}}
\put(156.174,452.329){\hyperlink{sheet3}{\linkarea{\rule{9.881bp}{13.043bp}}}}
\put(188.333,452.329){\hyperlink{sheet3}{\linkarea{\rule{10.605bp}{13.043bp}}}}
\put(385.382,452.329){\hyperlink{sheet23}{\linkarea{\rule{15.901bp}{13.043bp}}}}
\put(194.311,438.238){\hyperlink{sheet41}{\linkarea{\rule{10.650bp}{13.043bp}}}}
\put(228.916,438.238){\hyperlink{sheet42}{\linkarea{\rule{8.791bp}{13.043bp}}}}
\put(323.009,424.147){\hyperlink{sheet8}{\linkarea{\rule{15.902bp}{13.043bp}}}}
\put(362.992,424.147){\hyperlink{sheet3}{\linkarea{\rule{15.901bp}{13.043bp}}}}
\put(214.748,327.654){\hyperlink{sheet49}{\linkarea{\rule{12.902bp}{9.601bp}}}}
\put(231.112,327.654){\hyperlink{sheet49}{\linkarea{\rule{12.901bp}{9.601bp}}}}
\put(143.776,275.622){\href{https://drive.google.com/file/d/1dPzHQw08tetxr-OwIlWddELunW0DXvxJ/view}{\linkarea{\rule{221.868bp}{12.000bp}}}}
\put(147.199,255.289){\href{https://www.alphaxiv.org/abs/2612.squarefree-arithmetic-progressions-returns}{\linkarea{\rule{368.447bp}{12.085bp}}}}
\put(157.515,222.608){\href{https://doi.org/10.1007/b13785}{\linkarea{\rule{210.640bp}{12.085bp}}}}
\put(102.003,190.574){\href{https://arxiv.org/abs/2401.05184}{\linkarea{\rule{75.198bp}{11.437bp}}}}
\put(141.308,169.679){\href{https://www.renyi.hu/~p_erdos/1951-13.pdf}{\linkarea{\rule{247.901bp}{12.084bp}}}}
\put(142.312,136.997){\href{https://doi.org/10.1112/jlms/s1-28.4.416}{\linkarea{\rule{173.878bp}{12.085bp}}}}
\put(142.312,116.750){\href{https://renyi.hu/~p_erdos/1979-22.pdf}{\linkarea{\rule{220.981bp}{12.084bp}}}}
\put(142.123,96.502){\href{https://renyi.hu/~p_erdos/1981-33.pdf}{\linkarea{\rule{324.055bp}{12.084bp}}}}
}}
\finishsheet
\startsheet{49}
\layer{
\wordat{79.020}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{88.237}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5480}{uniform}
\wordat{123.027}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{144.143}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2792}{for}
\wordat{159.664}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8952}{power-free}
\wordat{204.801}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{506.941}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{49}
\wordat{85.928}{751.561}{zpl-Regular-lf-t1}{9.9630}{11.6164}{[9]}
\wordat{102.999}{751.561}{zpl-Regular-lf-t1}{9.9630}{5.8971}{P}
\wordat{107.598}{751.561}{zpl-Regular-lf-t1}{9.9630}{2.4408}{.}
\wordat{112.352}{751.561}{zpl-Regular-lf-t1}{9.9630}{25.1113}{Erd\char174{}s}
\wordat{139.768}{751.561}{zpl-Regular-lf-t1}{9.9630}{16.5293}{and}
\wordat{158.611}{751.561}{zpl-Regular-lf-t1}{9.9630}{8.4062}{L.}
\wordat{169.331}{751.561}{zpl-Regular-lf-t1}{9.9630}{30.9303}{Mirsky}
\wordat{199.207}{751.561}{zpl-Regular-lf-t1}{9.9630}{2.4408}{,}
\wordat{204.001}{751.561}{zpl-Regular-lf-t1}{9.9630}{16.3439}{The}
\wordat{222.649}{751.561}{zpl-Regular-lf-t1}{9.9630}{51.0037}{distribution}
\wordat{275.967}{751.561}{zpl-Regular-lf-t1}{9.9630}{8.5820}{of}
\wordat{286.853}{751.561}{zpl-Regular-lf-t1}{9.9630}{27.6498}{values}
\wordat{316.807}{751.561}{zpl-Regular-lf-t1}{9.9630}{8.5820}{of}
\wordat{327.702}{751.561}{zpl-Regular-lf-t1}{9.9630}{13.6882}{the}
\wordat{343.705}{751.561}{zpl-Regular-lf-t1}{9.9630}{30.4909}{divisor}
\wordat{376.500}{751.561}{zpl-Regular-lf-t1}{9.9630}{36.1927}{function}
\glyphat{415.306}{751.561}{NewPXMI}{9.9626}{51} 
\glyphat{420.586}{751.561}{pxsys}{9.9626}{185} 
\glyphat{424.232}{751.561}{NewPXMI}{9.9626}{61} 
\glyphat{430.270}{751.561}{pxsys}{9.9626}{186} 
\wordat{433.717}{751.561}{zpl-Regular-lf-t1}{9.9630}{2.4408}{,}
\wordat{438.501}{751.561}{zpl-Italic-lf-t1}{9.9630}{20.3175}{Proc.}
\wordat{461.123}{751.561}{zpl-Italic-lf-t1}{9.9630}{29.8466}{London}
\wordat{493.273}{751.561}{zpl-Italic-lf-t1}{9.9630}{23.8812}{Math.}
\wordat{102.720}{739.127}{zpl-Italic-lf-t1}{9.9630}{16.5080}{Soc.}
\wordat{121.719}{739.127}{zpl-Regular-lf-t1}{9.9630}{11.6164}{(3)}
\wordat{135.826}{739.127}{zpl-Bold-lf-t1}{9.9630}{4.9813}{2}
\wordat{143.298}{739.127}{zpl-Regular-lf-t1}{9.9630}{29.0509}{(1952),}
\wordat{174.839}{739.127}{zpl-Regular-lf-t1}{9.9630}{37.3597}{257\char21{}271.}
\wordat{80.947}{718.921}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[10]}
\wordat{102.999}{718.921}{zpl-Regular-lf-t1}{9.9630}{7.8754}{S.}
\wordat{114.086}{718.921}{zpl-Regular-lf-t1}{9.9630}{9.3286}{R.}
\wordat{126.625}{718.921}{zpl-Regular-lf-t1}{9.9630}{29.3982}{Garcia}
\wordat{159.235}{718.921}{zpl-Regular-lf-t1}{9.9630}{17.2040}{and}
\wordat{179.660}{718.921}{zpl-Regular-lf-t1}{9.9630}{8.7494}{E.}
\wordat{191.621}{718.921}{zpl-Regular-lf-t1}{9.9630}{7.8754}{S.}
\wordat{202.707}{718.921}{zpl-Regular-lf-t1}{9.9630}{18.4844}{Lee,}
\wordat{224.586}{718.921}{zpl-Regular-lf-t1}{9.9630}{64.3855}{Unconditional}
\wordat{292.182}{718.921}{zpl-Regular-lf-t1}{9.9630}{32.9142}{explicit}
\wordat{328.308}{718.921}{zpl-Regular-lf-t1}{9.9630}{39.5702}{Mertens\char39{}}
\wordat{371.089}{718.921}{zpl-Regular-lf-t1}{9.9630}{41.9583}{theorems}
\wordat{416.258}{718.921}{zpl-Regular-lf-t1}{9.9630}{12.7938}{for}
\wordat{432.273}{718.921}{zpl-Regular-lf-t1}{9.9630}{35.5157}{number}
\wordat{471.000}{718.921}{zpl-Regular-lf-t1}{9.9630}{24.4901}{fields}
\wordat{498.702}{718.921}{zpl-Regular-lf-t1}{9.9630}{17.2040}{and}
\wordat{102.999}{706.487}{zpl-Regular-lf-t1}{9.9630}{44.5394}{Dedekind}
\wordat{150.282}{706.487}{zpl-Regular-lf-t1}{9.9630}{18.3421}{zeta}
\wordat{171.368}{706.487}{zpl-Regular-lf-t1}{9.9630}{33.3512}{residue}
\wordat{207.453}{706.487}{zpl-Regular-lf-t1}{9.9630}{33.7272}{bounds}
\wordat{241.180}{706.487}{zpl-Regular-lf-t1}{9.9630}{2.5405}{,}
\wordat{246.525}{706.487}{zpl-Italic-lf-t1}{9.9630}{48.1469}{Ramanujan}
\wordat{297.416}{706.487}{zpl-Italic-lf-t1}{9.9630}{5.9244}{J.}
\wordat{306.074}{706.487}{zpl-Bold-lf-t1}{9.9630}{10.1619}{57}
\wordat{318.979}{706.487}{zpl-Regular-lf-t1}{9.9630}{29.6320}{(2022),}
\wordat{351.416}{706.487}{zpl-Regular-lf-t1}{9.9630}{48.2689}{1169\char21{}1191.}
\wordat{402.428}{706.487}{zpl-Regular-lf-t1}{9.9630}{15.0700}{See}
\wordat{420.232}{706.487}{zpl-Regular-lf-t1}{9.9630}{17.8950}{also}
\wordat{440.871}{706.487}{zpl-Regular-lf-t1}{9.9630}{26.9188}{arXiv:}
\wordat{467.786}{706.487}{cmtt10}{8.9660}{46.8246}{2007.10313}
\wordat{514.610}{706.487}{zpl-Regular-lf-t1}{9.9630}{2.5405}{,}
\wordat{102.690}{694.054}{zpl-Regular-lf-t1}{9.9630}{39.6213}{Theorem}
\wordat{144.802}{694.054}{zpl-Regular-lf-t1}{9.9630}{7.4719}{1.}
\wordat{80.947}{673.848}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[11]}
\wordat{102.999}{673.848}{zpl-Regular-lf-t1}{9.9630}{9.7926}{A.}
\wordat{114.764}{673.848}{zpl-Regular-lf-t1}{9.9630}{42.5292}{Granville,}
\wordat{159.382}{673.848}{zpl-Regular-lf-t1}{9.9630}{20.4835}{ABC}
\wordat{181.838}{673.848}{zpl-Regular-lf-t1}{9.9630}{27.7865}{allows}
\wordat{211.597}{673.848}{zpl-Regular-lf-t1}{9.9630}{10.0270}{us}
\wordat{223.606}{673.848}{zpl-Regular-lf-t1}{9.9630}{8.4160}{to}
\wordat{234.004}{673.848}{zpl-Regular-lf-t1}{9.9630}{24.4182}{count}
\wordat{260.404}{673.848}{zpl-Regular-lf-t1}{9.9630}{49.5099}{squarefrees}
\wordat{309.914}{673.848}{zpl-Regular-lf-t1}{9.9630}{2.4408}{,}
\wordat{314.434}{673.848}{zpl-Italic-lf-t1}{9.9630}{14.3716}{Int.}
\wordat{330.788}{673.848}{zpl-Italic-lf-t1}{9.9630}{23.8714}{Math.}
\wordat{356.641}{673.848}{zpl-Italic-lf-t1}{9.9630}{16.5489}{Res.}
\wordat{375.172}{673.848}{zpl-Italic-lf-t1}{9.9630}{17.2225}{Not.}
\wordat{394.376}{673.848}{zpl-Bold-lf-t1}{9.9630}{19.5267}{1998}
\wordat{415.885}{673.848}{zpl-Regular-lf-t1}{9.9630}{28.4699}{(1998),}
\wordat{446.435}{673.848}{zpl-Regular-lf-t1}{9.9630}{13.4539}{no.}
\wordat{461.870}{673.848}{zpl-Regular-lf-t1}{9.9630}{12.2042}{19,}
\wordat{476.154}{673.848}{zpl-Regular-lf-t1}{9.9630}{41.4943}{991\char21{}1009.}
\wordat{80.947}{653.641}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[12]}
\wordat{102.994}{653.641}{zpl-Regular-lf-t1}{9.9630}{10.2017}{D.}
\wordat{115.687}{653.641}{zpl-Regular-lf-t1}{9.9630}{9.1457}{R.}
\wordat{127.323}{653.641}{zpl-Regular-lf-t1}{9.9630}{62.3658}{Heath-Brown,}
\wordat{192.179}{653.641}{zpl-Regular-lf-t1}{9.9630}{50.6199}{Square-free}
\wordat{245.290}{653.641}{zpl-Regular-lf-t1}{9.9630}{28.2141}{values}
\wordat{275.995}{653.641}{zpl-Regular-lf-t1}{9.9630}{8.7571}{of}
\glyphat{287.442}{653.641}{NewPXMI}{9.9626}{61} 
\wordat{293.485}{657.257}{zpl-Regular-lf-t1}{7.9700}{3.6364}{2}
\glyphat{299.833}{653.641}{pxsys}{9.9626}{184} 
\wordat{308.710}{653.641}{zpl-Regular-lf-t1}{9.9630}{4.9813}{1}
\wordat{313.691}{653.641}{zpl-Regular-lf-t1}{9.9630}{2.4907}{,}
}
\layer{
\wordat{318.672}{653.641}{zpl-Italic-lf-t1}{9.9630}{18.6898}{Acta}
\wordat{339.853}{653.641}{zpl-Italic-lf-t1}{9.9630}{24.3785}{Arith.}
\wordat{366.722}{653.641}{zpl-Bold-lf-t1}{9.9630}{14.9439}{155}
\wordat{384.156}{653.641}{zpl-Regular-lf-t1}{9.9630}{29.0509}{(2012),}
\wordat{415.698}{653.641}{zpl-Regular-lf-t1}{9.9630}{22.4158}{1\char21{}13.}
\wordat{80.947}{633.434}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[13]}
\wordat{102.994}{633.434}{zpl-Regular-lf-t1}{9.9630}{9.5541}{C.}
\wordat{115.039}{633.434}{zpl-Regular-lf-t1}{9.9630}{32.2290}{Hooley}
\wordat{146.222}{633.434}{zpl-Regular-lf-t1}{9.9630}{2.4906}{,}
\wordat{151.203}{633.434}{zpl-Regular-lf-t1}{9.9630}{13.6288}{On}
\wordat{167.323}{633.434}{zpl-Regular-lf-t1}{9.9630}{13.9676}{the}
\wordat{183.781}{633.434}{zpl-Regular-lf-t1}{9.9630}{27.7956}{power}
\wordat{214.067}{633.434}{zpl-Regular-lf-t1}{9.9630}{16.7969}{free}
\wordat{233.355}{633.434}{zpl-Regular-lf-t1}{9.9630}{28.2141}{values}
\wordat{264.060}{633.434}{zpl-Regular-lf-t1}{9.9630}{8.7571}{of}
\wordat{275.307}{633.434}{zpl-Regular-lf-t1}{9.9630}{54.6548}{polynomials}
\wordat{329.962}{633.434}{zpl-Regular-lf-t1}{9.9630}{2.4907}{,}
\wordat{334.943}{633.434}{zpl-Italic-lf-t1}{9.9630}{52.9612}{Mathematika}
\wordat{390.405}{633.434}{zpl-Bold-lf-t1}{9.9630}{9.9626}{14}
\wordat{402.858}{633.434}{zpl-Regular-lf-t1}{9.9630}{29.0509}{(1967),}
\wordat{434.400}{633.434}{zpl-Regular-lf-t1}{9.9630}{27.3971}{21\char21{}26.}
\wordat{80.947}{613.227}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[14]}
\wordat{102.999}{613.227}{zpl-Regular-lf-t1}{9.9630}{8.4062}{B.}
\wordat{113.573}{613.227}{zpl-Regular-lf-t1}{9.9630}{7.5666}{S.}
\wordat{123.307}{613.227}{zpl-Regular-lf-t1}{9.9630}{15.8947}{Ho,}
\wordat{141.428}{613.227}{zpl-Italic-lf-t1}{9.9630}{7.0491}{A}
\wordat{150.644}{613.227}{zpl-Italic-lf-t1}{9.9630}{39.1315}{squarefree}
\wordat{191.943}{613.227}{zpl-Italic-lf-t1}{9.9630}{21.5477}{lower}
\wordat{215.658}{613.227}{zpl-Italic-lf-t1}{9.9630}{24.5939}{bound}
\wordat{242.410}{613.227}{zpl-Italic-lf-t1}{9.9630}{10.7006}{for}
\wordat{255.278}{613.227}{zpl-Italic-lf-t1}{9.9630}{22.4752}{Erd\char174{}s}
\wordat{279.921}{613.227}{zpl-Italic-lf-t1}{9.9630}{32.5217}{Problem}
\wordat{314.610}{613.227}{zpl-Italic-lf-t1}{9.9630}{14.6451}{675}
\wordat{329.255}{613.227}{zpl-Regular-lf-t1}{9.9630}{2.4408}{,}
\wordat{333.931}{613.227}{zpl-Regular-lf-t1}{9.9630}{23.0024}{April}
\wordat{359.092}{613.227}{zpl-Regular-lf-t1}{9.9630}{21.9676}{2026.}
\wordat{383.227}{613.227}{zpl-Regular-lf-t1}{9.9630}{14.4790}{See}
\wordat{399.873}{613.227}{zpl-Regular-lf-t1}{9.9630}{17.1932}{also}
\wordat{419.234}{613.227}{zpl-Regular-lf-t1}{9.9630}{13.6882}{the}
\wordat{435.090}{613.227}{zpl-Regular-lf-t1}{9.9630}{34.7868}{revision}
\wordat{472.034}{613.227}{zpl-Regular-lf-t1}{9.9630}{10.5347}{by}
\wordat{484.726}{613.227}{zpl-Regular-lf-t1}{9.9630}{31.1743}{Claude}
\wordat{102.999}{600.794}{zpl-Regular-lf-t1}{9.9630}{24.0497}{Opus}
\wordat{129.539}{600.794}{zpl-Regular-lf-t1}{9.9630}{14.9439}{5.5,}
\wordat{146.974}{600.794}{zpl-Italic-lf-t1}{9.9630}{41.6138}{Squarefree}
\wordat{191.078}{600.794}{zpl-Italic-lf-t1}{9.9630}{38.8442}{translates}
\wordat{232.413}{600.794}{zpl-Italic-lf-t1}{9.9630}{14.9439}{and}
\wordat{249.848}{600.794}{zpl-Italic-lf-t1}{9.9630}{22.9438}{Erd\char174{}s}
\wordat{275.282}{600.794}{zpl-Italic-lf-t1}{9.9630}{32.0895}{problem}
\wordat{309.862}{600.794}{zpl-Italic-lf-t1}{9.9630}{19.9252}{\char35{}675}
\wordat{329.788}{600.794}{zpl-Regular-lf-t1}{9.9630}{2.4907}{,}
\wordat{334.769}{600.794}{zpl-Regular-lf-t1}{9.9630}{35.0584}{October}
\wordat{372.318}{600.794}{zpl-Regular-lf-t1}{9.9630}{22.4158}{2026.}
\wordat{80.947}{580.587}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[15]}
\wordat{102.994}{580.587}{zpl-Regular-lf-t1}{9.9630}{9.1357}{X.}
\wordat{114.621}{580.587}{zpl-Regular-lf-t1}{9.9630}{25.0260}{Jiang,}
\wordat{142.137}{580.587}{zpl-Italic-lf-t1}{9.9630}{14.9439}{The}
\wordat{159.572}{580.587}{zpl-Italic-lf-t1}{9.9630}{29.3399}{density}
\wordat{191.402}{580.587}{zpl-Italic-lf-t1}{9.9630}{7.1930}{of}
\wordat{201.086}{580.587}{zpl-Italic-lf-t1}{9.9630}{17.7235}{long}
\wordat{221.300}{580.587}{zpl-Italic-lf-t1}{9.9630}{18.8293}{runs}
\wordat{242.620}{580.587}{zpl-Italic-lf-t1}{9.9630}{7.1930}{of}
\wordat{252.304}{580.587}{zpl-Italic-lf-t1}{9.9630}{18.8194}{non-}
\glyphat{271.322}{580.587}{NewPXMI}{9.9626}{65} 
\wordat{275.796}{580.587}{zpl-Italic-lf-t1}{9.9630}{17.4644}{-free}
\wordat{295.751}{580.587}{zpl-Italic-lf-t1}{9.9630}{31.5615}{integers}
\wordat{327.312}{580.587}{zpl-Regular-lf-t1}{9.9630}{2.4907}{,}
\wordat{332.293}{580.587}{zpl-Regular-lf-t1}{9.9630}{26.3810}{arXiv:}
\wordat{358.665}{580.587}{cmtt10}{8.9660}{46.8246}{2609.09221}
\wordat{407.980}{580.587}{zpl-Regular-lf-t1}{9.9630}{29.0509}{(2026).}
\wordat{80.947}{560.381}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[16]}
\wordat{102.999}{560.381}{zpl-Regular-lf-t1}{9.9630}{8.7494}{B.}
\wordat{114.746}{560.381}{zpl-Regular-lf-t1}{9.9630}{20.0798}{Kerr}
\wordat{137.824}{560.381}{zpl-Regular-lf-t1}{9.9630}{17.2040}{and}
\wordat{158.025}{560.381}{zpl-Regular-lf-t1}{9.9630}{11.8081}{W.}
\wordat{172.831}{560.381}{zpl-Regular-lf-t1}{9.9630}{92.1273}{Wongcharoenbhorn,}
\wordat{268.088}{560.381}{zpl-Italic-lf-t1}{9.9630}{42.4562}{Squarefree}
\wordat{313.542}{560.381}{zpl-Italic-lf-t1}{9.9630}{25.8213}{values}
\wordat{342.372}{560.381}{zpl-Italic-lf-t1}{9.9630}{7.3369}{of}
\wordat{352.706}{560.381}{zpl-Italic-lf-t1}{9.9630}{31.3595}{random}
\wordat{387.063}{560.381}{zpl-Italic-lf-t1}{9.9630}{49.4374}{polynomials}
\wordat{436.501}{560.381}{zpl-Regular-lf-t1}{9.9630}{2.5405}{,}
\wordat{442.171}{560.381}{zpl-Regular-lf-t1}{9.9630}{26.9086}{arXiv:}
\wordat{469.081}{560.381}{cmtt10}{8.9660}{46.8246}{2610.33628}
\wordat{102.670}{547.947}{zpl-Regular-lf-t1}{9.9630}{29.0509}{(2026).}
\wordat{80.947}{527.741}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[17]}
\wordat{102.999}{527.741}{zpl-Regular-lf-t1}{9.9630}{7.2323}{F.}
\wordat{112.733}{527.741}{zpl-Regular-lf-t1}{9.9630}{6.5188}{Y}
\wordat{118.255}{527.741}{zpl-Regular-lf-t1}{9.9630}{2.4433}{.}
\wordat{123.200}{527.741}{zpl-Regular-lf-t1}{9.9630}{20.4165}{Kuo,}
\wordat{146.129}{527.741}{zpl-Regular-lf-t1}{9.9630}{5.7369}{I.}
\wordat{154.368}{527.741}{zpl-Regular-lf-t1}{9.9630}{10.5747}{H.}
\wordat{167.444}{527.741}{zpl-Regular-lf-t1}{9.9630}{26.3293}{Sloan,}
\wordat{196.275}{527.741}{zpl-Regular-lf-t1}{9.9630}{9.9004}{G.}
\wordat{208.678}{527.741}{zpl-Regular-lf-t1}{9.9630}{11.3273}{W.}
\wordat{222.507}{527.741}{zpl-Regular-lf-t1}{9.9630}{54.4862}{Wasilkowski}
\wordat{279.495}{527.741}{zpl-Regular-lf-t1}{9.9630}{16.5462}{and}
\wordat{298.543}{527.741}{zpl-Regular-lf-t1}{9.9630}{10.5747}{H.}
\wordat{311.620}{527.741}{zpl-Regular-lf-t1}{9.9630}{65.9112}{Wo\char185{}niakowski,}
\wordat{380.033}{527.741}{zpl-Italic-lf-t1}{9.9630}{13.0376}{On}
}
\layer{
\wordat{395.573}{527.741}{zpl-Italic-lf-t1}{9.9630}{59.7541}{decompositions}
\wordat{457.829}{527.741}{zpl-Italic-lf-t1}{9.9630}{7.0563}{of}
\wordat{467.387}{527.741}{zpl-Italic-lf-t1}{9.9630}{48.5147}{multivariate}
\wordat{102.999}{515.307}{zpl-Italic-lf-t1}{9.9630}{37.8280}{functions}
\wordat{140.827}{515.307}{zpl-Regular-lf-t1}{9.9630}{2.4906}{,}
\wordat{145.808}{515.307}{zpl-Regular-lf-t1}{9.9630}{43.6262}{expanded}
\wordat{191.925}{515.307}{zpl-Regular-lf-t1}{9.9630}{34.7894}{version,}
\wordat{229.205}{515.307}{zpl-Regular-lf-t1}{9.9630}{39.6212}{Theorem}
\wordat{271.317}{515.307}{zpl-Regular-lf-t1}{9.9630}{14.9439}{2.1.}
\wordat{80.947}{495.101}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[18]}
\wordat{102.999}{495.101}{zpl-Regular-lf-t1}{9.9630}{6.1378}{P}
\wordat{107.846}{495.101}{zpl-Regular-lf-t1}{9.9630}{2.5405}{.}
\wordat{112.978}{495.101}{zpl-Regular-lf-t1}{9.9630}{11.0764}{Le}
\wordat{126.646}{495.101}{zpl-Regular-lf-t1}{9.9630}{36.0136}{Boudec,}
\wordat{165.271}{495.101}{zpl-Italic-lf-t1}{9.9630}{13.5559}{On}
\wordat{181.418}{495.101}{zpl-Italic-lf-t1}{9.9630}{12.1739}{the}
\wordat{196.183}{495.101}{zpl-Italic-lf-t1}{9.9630}{48.5432}{distribution}
\wordat{247.318}{495.101}{zpl-Italic-lf-t1}{9.9630}{7.3369}{of}
\wordat{257.246}{495.101}{zpl-Italic-lf-t1}{9.9630}{40.7592}{squarefree}
\wordat{300.596}{495.101}{zpl-Italic-lf-t1}{9.9630}{32.2029}{integers}
\wordat{335.401}{495.101}{zpl-Italic-lf-t1}{9.9630}{8.4750}{in}
\wordat{346.467}{495.101}{zpl-Italic-lf-t1}{9.9630}{41.7043}{arithmetic}
\wordat{390.762}{495.101}{zpl-Italic-lf-t1}{9.9630}{50.9313}{progressions}
\wordat{441.694}{495.101}{zpl-Regular-lf-t1}{9.9630}{2.5405}{,}
\wordat{446.846}{495.101}{zpl-Regular-lf-t1}{9.9630}{26.9188}{arXiv:}
\wordat{473.763}{495.101}{cmtt10}{8.9660}{42.1422}{1411.2360}
\wordat{102.670}{482.667}{zpl-Regular-lf-t1}{9.9630}{29.0509}{(2014).}
\wordat{80.947}{462.461}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[19]}
\wordat{102.999}{462.461}{zpl-Regular-lf-t1}{9.9630}{9.9180}{K.}
\wordat{115.986}{462.461}{zpl-Regular-lf-t1}{9.9630}{17.8341}{Liu,}
\wordat{137.041}{462.461}{zpl-Regular-lf-t1}{9.9630}{5.9650}{I.}
\wordat{146.075}{462.461}{zpl-Regular-lf-t1}{9.9630}{8.7494}{E.}
\wordat{157.904}{462.461}{zpl-Regular-lf-t1}{9.9630}{50.8905}{Shparlinski}
\wordat{211.873}{462.461}{zpl-Regular-lf-t1}{9.9630}{17.2040}{and}
\wordat{232.146}{462.461}{zpl-Regular-lf-t1}{9.9630}{7.8754}{T.}
\wordat{243.090}{462.461}{zpl-Regular-lf-t1}{9.9630}{31.8777}{Zhang,}
\wordat{278.189}{462.461}{zpl-Regular-lf-t1}{9.9630}{36.5318}{Average}
\wordat{317.790}{462.461}{zpl-Regular-lf-t1}{9.9630}{53.0855}{distribution}
\wordat{373.955}{462.461}{zpl-Regular-lf-t1}{9.9630}{8.9323}{of}
\glyphat{386.454}{462.461}{NewPXMI}{9.9626}{58} 
\wordat{391.426}{462.461}{zpl-Regular-lf-t1}{9.9630}{20.5168}{-free}
\wordat{415.012}{462.461}{zpl-Regular-lf-t1}{9.9630}{39.8243}{numbers}
\wordat{457.915}{462.461}{zpl-Regular-lf-t1}{9.9630}{8.8713}{in}
\wordat{469.855}{462.461}{zpl-Regular-lf-t1}{9.9630}{46.0535}{arithmetic}
\wordat{102.700}{450.027}{zpl-Regular-lf-t1}{9.9630}{56.5676}{progressions}
\wordat{159.268}{450.027}{zpl-Regular-lf-t1}{9.9630}{2.4906}{,}
\wordat{164.249}{450.027}{zpl-Italic-lf-t1}{9.9630}{24.3685}{Math.}
\wordat{191.108}{450.027}{zpl-Italic-lf-t1}{9.9630}{26.2315}{Nachr.}
\wordat{219.830}{450.027}{zpl-Bold-lf-t1}{9.9630}{14.9439}{293}
\wordat{237.265}{450.027}{zpl-Regular-lf-t1}{9.9630}{29.0509}{(2020),}
\wordat{268.806}{450.027}{zpl-Regular-lf-t1}{9.9630}{47.3223}{1505\char21{}1514.}
\wordat{80.947}{429.821}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[20]}
\wordat{102.999}{429.821}{zpl-Regular-lf-t1}{9.9630}{6.5188}{Y}
\wordat{108.521}{429.821}{zpl-Regular-lf-t1}{9.9630}{2.4433}{.}
\wordat{113.476}{429.821}{zpl-Regular-lf-t1}{9.9630}{16.5755}{Ma,}
\wordat{132.553}{429.821}{zpl-Italic-lf-t1}{9.9630}{40.8133}{Squarefree}
\wordat{175.879}{429.821}{zpl-Italic-lf-t1}{9.9630}{24.8242}{values}
\wordat{203.215}{429.821}{zpl-Italic-lf-t1}{9.9630}{7.0563}{of}
\wordat{212.773}{429.821}{zpl-Italic-lf-t1}{9.9630}{52.7075}{multivariable}
\wordat{267.982}{429.821}{zpl-Italic-lf-t1}{9.9630}{47.5374}{polynomials}
\wordat{318.022}{429.821}{zpl-Italic-lf-t1}{9.9630}{8.1509}{in}
\wordat{328.684}{429.821}{zpl-Italic-lf-t1}{9.9630}{45.3873}{rectangular}
\wordat{376.583}{429.821}{zpl-Italic-lf-t1}{9.9630}{21.1006}{boxes}
\wordat{397.684}{429.821}{zpl-Regular-lf-t1}{9.9630}{2.4433}{,}
\wordat{402.639}{429.821}{zpl-Regular-lf-t1}{9.9630}{39.2008}{Hexagon}
\wordat{444.342}{429.821}{zpl-Regular-lf-t1}{9.9630}{59.2751}{2612.02426v1,}
\wordat{506.129}{429.821}{zpl-Regular-lf-t1}{9.9630}{9.7733}{15}
\wordat{102.999}{417.387}{zpl-Regular-lf-t1}{9.9630}{44.6922}{December}
\wordat{150.182}{417.387}{zpl-Regular-lf-t1}{9.9630}{22.4158}{2026.}
\wordat{80.947}{397.181}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[21]}
\wordat{102.999}{397.181}{zpl-Regular-lf-t1}{9.9630}{10.0624}{A.}
\wordat{115.549}{397.181}{zpl-Regular-lf-t1}{9.9630}{6.0595}{P}
\wordat{120.305}{397.181}{zpl-Regular-lf-t1}{9.9630}{2.5081}{.}
\wordat{125.301}{397.181}{zpl-Regular-lf-t1}{9.9630}{44.7242}{Mangerel,}
\wordat{172.513}{397.181}{zpl-Regular-lf-t1}{9.9630}{47.6336}{Squarefree}
\wordat{222.625}{397.181}{zpl-Regular-lf-t1}{9.9630}{35.2336}{integers}
\wordat{260.336}{397.181}{zpl-Regular-lf-t1}{9.9630}{8.7582}{in}
\wordat{271.582}{397.181}{zpl-Regular-lf-t1}{9.9630}{45.4665}{arithmetic}
\wordat{319.527}{397.181}{zpl-Regular-lf-t1}{9.9630}{56.9636}{progressions}
\wordat{378.969}{397.181}{zpl-Regular-lf-t1}{9.9630}{8.6579}{to}
\wordat{390.104}{397.181}{zpl-Regular-lf-t1}{9.9630}{33.1769}{smooth}
\wordat{425.759}{397.181}{zpl-Regular-lf-t1}{9.9630}{32.3543}{moduli}
\wordat{458.114}{397.181}{zpl-Regular-lf-t1}{9.9630}{2.5081}{,}
\wordat{463.110}{397.181}{zpl-Italic-lf-t1}{9.9630}{27.0171}{Forum}
\wordat{492.605}{397.181}{zpl-Italic-lf-t1}{9.9630}{24.5491}{Math.}
\wordat{102.720}{384.747}{zpl-Italic-lf-t1}{9.9630}{25.4644}{Sigma}
\wordat{130.675}{384.747}{zpl-Bold-lf-t1}{9.9630}{4.9813}{9}
\wordat{138.147}{384.747}{zpl-Regular-lf-t1}{9.9630}{29.0509}{(2021),}
\wordat{169.689}{384.747}{zpl-Regular-lf-t1}{9.9630}{17.2253}{e72,}
\wordat{189.405}{384.747}{zpl-Regular-lf-t1}{9.9630}{22.4158}{1\char21{}47.}
\wordat{80.947}{364.541}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[22]}
\wordat{102.999}{364.541}{zpl-Regular-lf-t1}{9.9630}{8.7494}{L.}
\wordat{114.553}{364.541}{zpl-Regular-lf-t1}{9.9630}{32.1928}{Mirsky}
\wordat{145.699}{364.541}{zpl-Regular-lf-t1}{9.9630}{2.5405}{,}
\wordat{151.136}{364.541}{zpl-Regular-lf-t1}{9.9630}{56.9063}{Arithmetical}
\wordat{210.857}{364.541}{zpl-Regular-lf-t1}{9.9630}{32.7618}{pattern}
\wordat{246.423}{364.541}{zpl-Regular-lf-t1}{9.9630}{42.3952}{problems}
\wordat{291.623}{364.541}{zpl-Regular-lf-t1}{9.9630}{34.7535}{relating}
\wordat{329.192}{364.541}{zpl-Regular-lf-t1}{9.9630}{8.7595}{to}
\wordat{340.756}{364.541}{zpl-Regular-lf-t1}{9.9630}{48.5838}{divisibility}
}
\layer{
\wordat{392.154}{364.541}{zpl-Regular-lf-t1}{9.9630}{10.9646}{by}
\glyphat{406.131}{364.541}{NewPXMI}{9.9626}{65} 
\wordat{410.604}{364.541}{zpl-Regular-lf-t1}{9.9630}{9.3794}{th}
\wordat{422.788}{364.541}{zpl-Regular-lf-t1}{9.9630}{32.6703}{powers}
\wordat{455.458}{364.541}{zpl-Regular-lf-t1}{9.9630}{2.5405}{,}
\wordat{460.895}{364.541}{zpl-Italic-lf-t1}{9.9630}{21.1468}{Proc.}
\wordat{484.846}{364.541}{zpl-Italic-lf-t1}{9.9630}{31.0547}{London}
\wordat{102.999}{352.107}{zpl-Italic-lf-t1}{9.9630}{24.3685}{Math.}
\wordat{129.858}{352.107}{zpl-Italic-lf-t1}{9.9630}{16.5080}{Soc.}
\wordat{148.857}{352.107}{zpl-Regular-lf-t1}{9.9630}{11.6164}{(2)}
\wordat{162.964}{352.107}{zpl-Bold-lf-t1}{9.9630}{9.9626}{50}
\wordat{175.417}{352.107}{zpl-Regular-lf-t1}{9.9630}{29.0509}{(1948),}
\wordat{206.959}{352.107}{zpl-Regular-lf-t1}{9.9630}{37.3597}{497\char21{}508.}
\wordat{80.947}{331.901}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[23]}
\wordat{102.999}{331.901}{zpl-Regular-lf-t1}{9.9630}{12.0106}{M.}
\wordat{117.500}{331.901}{zpl-Regular-lf-t1}{9.9630}{9.2188}{R.}
\wordat{129.209}{331.901}{zpl-Regular-lf-t1}{9.9630}{28.3795}{Murty}
\wordat{160.079}{331.901}{zpl-Regular-lf-t1}{9.9630}{17.0016}{and}
\wordat{179.572}{331.901}{zpl-Regular-lf-t1}{9.9630}{10.8658}{H.}
\wordat{192.928}{331.901}{zpl-Regular-lf-t1}{9.9630}{31.2316}{Pasten,}
\wordat{226.650}{331.901}{zpl-Regular-lf-t1}{9.9630}{42.1274}{Counting}
\wordat{271.268}{331.901}{zpl-Regular-lf-t1}{9.9630}{46.6666}{squarefree}
\wordat{320.425}{331.901}{zpl-Regular-lf-t1}{9.9630}{28.4498}{values}
\wordat{351.365}{331.901}{zpl-Regular-lf-t1}{9.9630}{8.8272}{of}
\wordat{362.683}{331.901}{zpl-Regular-lf-t1}{9.9630}{55.0920}{polynomials}
\wordat{420.265}{331.901}{zpl-Regular-lf-t1}{9.9630}{20.5666}{with}
\wordat{443.322}{331.901}{zpl-Regular-lf-t1}{9.9630}{22.1935}{error}
\wordat{468.006}{331.901}{zpl-Regular-lf-t1}{9.9630}{21.0186}{term}
\wordat{489.025}{331.901}{zpl-Regular-lf-t1}{9.9630}{2.5106}{,}
\wordat{494.026}{331.901}{zpl-Italic-lf-t1}{9.9630}{14.7823}{Int.}
\wordat{511.299}{331.901}{zpl-Italic-lf-t1}{9.9630}{5.8547}{J.}
\wordat{102.999}{319.467}{zpl-Italic-lf-t1}{9.9630}{33.0559}{Number}
\wordat{138.546}{319.467}{zpl-Italic-lf-t1}{9.9630}{28.3735}{Theory}
\wordat{169.410}{319.467}{zpl-Bold-lf-t1}{9.9630}{9.9626}{10}
\wordat{181.863}{319.467}{zpl-Regular-lf-t1}{9.9630}{29.0509}{(2014),}
\wordat{213.404}{319.467}{zpl-Regular-lf-t1}{9.9630}{47.3223}{1743\char21{}1760.}
\wordat{80.947}{299.261}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[24]}
\wordat{102.999}{299.261}{zpl-Regular-lf-t1}{9.9630}{9.3286}{R.}
\wordat{115.559}{299.261}{zpl-Regular-lf-t1}{9.9630}{12.1536}{M.}
\wordat{130.934}{299.261}{zpl-Regular-lf-t1}{9.9630}{31.8066}{Nunes,}
\wordat{166.155}{299.261}{zpl-Regular-lf-t1}{9.9630}{13.9014}{On}
\wordat{183.278}{299.261}{zpl-Regular-lf-t1}{9.9630}{14.2469}{the}
\wordat{200.756}{299.261}{zpl-Regular-lf-t1}{9.9630}{20.3745}{least}
\wordat{224.362}{299.261}{zpl-Regular-lf-t1}{9.9630}{47.2222}{squarefree}
\wordat{274.805}{299.261}{zpl-Regular-lf-t1}{9.9630}{35.5157}{number}
\wordat{313.553}{299.261}{zpl-Regular-lf-t1}{9.9630}{8.8713}{in}
\wordat{325.655}{299.261}{zpl-Regular-lf-t1}{9.9630}{10.9951}{an}
\wordat{339.872}{299.261}{zpl-Regular-lf-t1}{9.9630}{46.0535}{arithmetic}
\wordat{389.157}{299.261}{zpl-Regular-lf-t1}{9.9630}{53.3802}{progression}
\wordat{442.537}{299.261}{zpl-Regular-lf-t1}{9.9630}{2.5405}{,}
\wordat{448.492}{299.261}{zpl-Italic-lf-t1}{9.9630}{54.0204}{Mathematika}
\wordat{505.744}{299.261}{zpl-Bold-lf-t1}{9.9630}{10.1618}{63}
\wordat{102.670}{286.827}{zpl-Regular-lf-t1}{9.9630}{29.0509}{(2017),}
\wordat{134.212}{286.827}{zpl-Regular-lf-t1}{9.9630}{37.3597}{483\char21{}498.}
\wordat{80.947}{266.621}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[25]}
\wordat{102.999}{266.621}{zpl-Regular-lf-t1}{9.9630}{38.3293}{OpenAI,}
\wordat{143.811}{266.621}{zpl-Italic-lf-t1}{9.9630}{41.9983}{Squarefree}
\wordat{188.292}{266.621}{zpl-Italic-lf-t1}{9.9630}{25.5428}{values}
\wordat{216.328}{266.621}{zpl-Italic-lf-t1}{9.9630}{7.2577}{of}
\wordat{226.069}{266.621}{zpl-Italic-lf-t1}{9.9630}{32.6095}{quartics}
\wordat{261.161}{266.621}{zpl-Italic-lf-t1}{9.9630}{15.0784}{and}
\wordat{278.733}{266.621}{zpl-Italic-lf-t1}{9.9630}{41.5359}{power-free}
\wordat{322.762}{266.621}{zpl-Italic-lf-t1}{9.9630}{25.5428}{values}
\wordat{350.787}{266.621}{zpl-Italic-lf-t1}{9.9630}{7.2577}{of}
\wordat{360.528}{266.621}{zpl-Italic-lf-t1}{9.9630}{48.9042}{polynomials}
\wordat{409.432}{266.621}{zpl-Regular-lf-t1}{9.9630}{2.5131}{,}
\wordat{414.428}{266.621}{zpl-Regular-lf-t1}{9.9630}{39.4048}{preprint,}
\wordat{456.316}{266.621}{zpl-Regular-lf-t1}{9.9630}{10.0522}{24}
\wordat{468.861}{266.621}{zpl-Regular-lf-t1}{9.9630}{47.2457}{September}
\wordat{102.999}{254.187}{zpl-Regular-lf-t1}{9.9630}{22.4158}{2026.}
\wordat{80.947}{233.981}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[26]}
\wordat{102.994}{233.981}{zpl-Regular-lf-t1}{9.9630}{37.9874}{OpenAI,}
\wordat{143.472}{233.981}{zpl-Italic-lf-t1}{9.9630}{14.9439}{The}
\glyphat{161.305}{233.981}{NewPXMI}{9.9626}{48} 
\glyphat{166.326}{233.981}{NewPXMI}{9.9626}{49} 
\glyphat{171.736}{233.981}{NewPXMI}{9.9626}{50} 
\wordat{178.780}{233.981}{zpl-Italic-lf-t1}{9.9630}{41.0758}{conjecture}
\wordat{219.856}{233.981}{zpl-Regular-lf-t1}{9.9630}{2.4906}{,}
\wordat{224.837}{233.981}{zpl-Regular-lf-t1}{9.9630}{39.0534}{preprint,}
\wordat{266.381}{233.981}{zpl-Regular-lf-t1}{9.9630}{9.9626}{11}
\wordat{278.834}{233.981}{zpl-Regular-lf-t1}{9.9630}{44.7022}{December}
\wordat{326.027}{233.981}{zpl-Regular-lf-t1}{9.9630}{22.4158}{2026.}
\wordat{80.947}{213.774}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[27]}
\wordat{102.994}{213.774}{zpl-Regular-lf-t1}{9.9630}{37.9874}{OpenAI,}
\wordat{143.472}{213.774}{zpl-Italic-lf-t1}{9.9630}{35.2577}{Absolute}
\wordat{181.221}{213.774}{zpl-Italic-lf-t1}{9.9630}{30.9239}{spectral}
\wordat{214.635}{213.774}{zpl-Italic-lf-t1}{9.9630}{24.9065}{height}
\wordat{242.032}{213.774}{zpl-Italic-lf-t1}{9.9630}{45.9873}{inequalities}
\wordat{290.510}{213.774}{zpl-Italic-lf-t1}{9.9630}{9.9626}{on}
\wordat{302.964}{213.774}{zpl-Italic-lf-t1}{9.9630}{11.9252}{the}
\wordat{317.379}{213.774}{zpl-Italic-lf-t1}{9.9630}{38.5851}{projective}
\wordat{358.455}{213.774}{zpl-Italic-lf-t1}{9.9630}{14.9539}{line}
\wordat{373.409}{213.774}{zpl-Regular-lf-t1}{9.9630}{2.4907}{,}
\wordat{378.390}{213.774}{zpl-Regular-lf-t1}{9.9630}{39.0534}{preprint,}
\wordat{419.934}{213.774}{zpl-Regular-lf-t1}{9.9630}{9.9626}{14}
\wordat{432.388}{213.774}{zpl-Regular-lf-t1}{9.9630}{44.6923}{December}
\wordat{479.571}{213.774}{zpl-Regular-lf-t1}{9.9630}{22.4158}{2026.}
\wordat{80.947}{193.567}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[28]}
\wordat{102.999}{193.567}{zpl-Regular-lf-t1}{9.9630}{38.7472}{OpenAI,}
\wordat{147.965}{193.567}{zpl-Italic-lf-t1}{9.9630}{52.9839}{Mathematics}
}
\layer{
\wordat{200.949}{193.567}{zpl-Regular-lf-t1}{9.9630}{2.5405}{,}
\wordat{210.633}{193.567}{zpl-Regular-lf-t1}{9.9630}{22.0715}{Lean}
\wordat{238.924}{193.567}{zpl-Regular-lf-t1}{9.9630}{63.2982}{formalization,}
\wordat{309.369}{193.567}{cmtt10}{8.9660}{159.2038}{Beal/SpectralBound/Inequality.lean}
\wordat{468.572}{193.567}{zpl-Regular-lf-t1}{9.9630}{2.5405}{,}
\wordat{478.256}{193.567}{zpl-Regular-lf-t1}{9.9630}{37.6497}{theorem}
\wordat{102.999}{181.134}{cmtt10}{8.9660}{88.9665}{Spectral.inequality}
\wordat{191.966}{181.134}{zpl-Regular-lf-t1}{9.9630}{2.4906}{.}
\wordat{196.947}{181.134}{zpl-Regular-lf-t1}{9.9630}{38.0173}{Revision}
\wordat{237.455}{181.134}{cmtt10}{8.9660}{56.1895}{d8a83e95f278}
\wordat{293.645}{181.134}{zpl-Regular-lf-t1}{9.9630}{2.4907}{.}
\wordat{298.626}{181.134}{zpl-Regular-lf-t1}{9.9630}{14.7746}{See}
\wordat{315.891}{181.134}{zpl-Regular-lf-t1}{9.9630}{17.5441}{also}
\wordat{335.926}{181.134}{zpl-Regular-lf-t1}{9.9630}{13.9676}{the}
\wordat{352.384}{181.134}{zpl-Regular-lf-t1}{9.9630}{24.8467}{scope}
\wordat{379.722}{181.134}{zpl-Regular-lf-t1}{9.9630}{8.7571}{of}
\wordat{390.969}{181.134}{zpl-Regular-lf-t1}{9.9630}{13.9676}{the}
\wordat{407.428}{181.134}{zpl-Regular-lf-t1}{9.9630}{59.5663}{formalization}
\wordat{466.994}{181.134}{zpl-Regular-lf-t1}{9.9630}{2.4907}{.}
\wordat{80.947}{160.927}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[29]}
\wordat{102.999}{160.927}{zpl-Regular-lf-t1}{9.9630}{38.5192}{OpenAI,}
\wordat{144.013}{160.927}{zpl-Italic-lf-t1}{9.9630}{52.6823}{Mathematics}
\wordat{196.696}{160.927}{zpl-Regular-lf-t1}{9.9630}{2.5255}{,}
\wordat{201.716}{160.927}{zpl-Regular-lf-t1}{9.9630}{23.0934}{same}
\wordat{227.315}{160.927}{zpl-Regular-lf-t1}{9.9630}{38.5192}{revision.}
\wordat{268.331}{160.927}{cmtt10}{8.9660}{84.2844}{Beal/Spectral.lean}
\wordat{352.615}{160.927}{zpl-Regular-lf-t1}{9.9630}{2.5255}{,}
\wordat{357.641}{160.927}{cmtt10}{8.9660}{65.5545}{Beal/Band.lean}
\wordat{423.196}{160.927}{zpl-Regular-lf-t1}{9.9630}{2.5255}{,}
\wordat{428.222}{160.927}{cmtt10}{8.9660}{65.5545}{Beal/Jets.lean}
\wordat{493.776}{160.927}{zpl-Regular-lf-t1}{9.9630}{2.5255}{,}
\wordat{498.807}{160.927}{zpl-Regular-lf-t1}{9.9630}{17.1028}{and}
\wordat{102.765}{148.494}{cmtt10}{8.9660}{98.3314}{Arith/Place/Defs.lean}
\wordat{201.096}{148.494}{zpl-Regular-lf-t1}{9.9630}{2.4906}{.}
\wordat{80.947}{128.287}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[30]}
\wordat{102.994}{128.287}{zpl-Regular-lf-t1}{9.9630}{11.9153}{M.}
\wordat{117.400}{128.287}{zpl-Regular-lf-t1}{9.9630}{32.6474}{Pandey}
\wordat{149.001}{128.287}{zpl-Regular-lf-t1}{9.9630}{2.4906}{,}
\wordat{153.983}{128.287}{zpl-Italic-lf-t1}{9.9630}{41.6138}{Squarefree}
\wordat{198.087}{128.287}{zpl-Italic-lf-t1}{9.9630}{34.9687}{numbers}
\wordat{235.547}{128.287}{zpl-Italic-lf-t1}{9.9630}{8.3088}{in}
\wordat{246.346}{128.287}{zpl-Italic-lf-t1}{9.9630}{20.4731}{short}
\wordat{269.310}{128.287}{zpl-Italic-lf-t1}{9.9630}{35.0783}{intervals}
\wordat{304.388}{128.287}{zpl-Regular-lf-t1}{9.9630}{2.4907}{,}
\wordat{309.369}{128.287}{zpl-Regular-lf-t1}{9.9630}{26.3810}{arXiv:}
\wordat{335.760}{128.287}{cmtt10}{8.9660}{46.8246}{2401.13981}
\wordat{385.075}{128.287}{zpl-Regular-lf-t1}{9.9630}{29.0509}{(2024).}
\wordat{80.947}{108.081}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[31]}
\wordat{102.994}{108.081}{zpl-Regular-lf-t1}{9.9630}{11.9153}{M.}
\wordat{117.400}{108.081}{zpl-Regular-lf-t1}{9.9630}{32.6474}{Pandey}
\wordat{149.001}{108.081}{zpl-Regular-lf-t1}{9.9630}{2.4906}{,}
\wordat{153.983}{108.081}{zpl-Italic-lf-t1}{9.9630}{41.6138}{Squarefree}
\wordat{198.087}{108.081}{zpl-Italic-lf-t1}{9.9630}{34.9687}{numbers}
\wordat{235.547}{108.081}{zpl-Italic-lf-t1}{9.9630}{8.3088}{in}
\wordat{246.346}{108.081}{zpl-Italic-lf-t1}{9.9630}{20.4731}{short}
\wordat{269.310}{108.081}{zpl-Italic-lf-t1}{9.9630}{37.5690}{intervals:}
\wordat{310.475}{108.081}{zpl-Italic-lf-t1}{9.9630}{29.4195}{explicit}
\wordat{342.385}{108.081}{zpl-Italic-lf-t1}{9.9630}{14.9439}{and}
\wordat{359.820}{108.081}{zpl-Italic-lf-t1}{9.9630}{41.9127}{formalized}
\wordat{401.733}{108.081}{zpl-Regular-lf-t1}{9.9630}{2.4907}{,}
\wordat{406.714}{108.081}{zpl-Regular-lf-t1}{9.9630}{26.3909}{arXiv:}
\wordat{433.096}{108.081}{cmtt10}{8.9660}{46.8246}{2608.06682}
\wordat{482.411}{108.081}{zpl-Regular-lf-t1}{9.9630}{29.0509}{(2026).}
\wordat{80.947}{87.874}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[32]}
\wordat{102.999}{87.874}{zpl-Regular-lf-t1}{9.9630}{7.6219}{T.}
\wordat{113.109}{87.874}{zpl-Regular-lf-t1}{9.9630}{27.9207}{Reuss,}
\wordat{143.518}{87.874}{zpl-Italic-lf-t1}{9.9630}{20.2988}{Pairs}
\wordat{166.304}{87.874}{zpl-Italic-lf-t1}{9.9630}{7.1283}{of}
\glyphat{176.417}{87.874}{NewPXMI}{9.9626}{58} 
\wordat{181.389}{87.874}{zpl-Italic-lf-t1}{9.9630}{17.3073}{-free}
\wordat{201.184}{87.874}{zpl-Italic-lf-t1}{9.9630}{37.1223}{numbers,}
\wordat{240.794}{87.874}{zpl-Italic-lf-t1}{9.9630}{45.7413}{consecutive}
\wordat{289.024}{87.874}{zpl-Italic-lf-t1}{9.9630}{42.5721}{square-full}
\wordat{334.094}{87.874}{zpl-Italic-lf-t1}{9.9630}{34.6441}{numbers}
\wordat{368.738}{87.874}{zpl-Regular-lf-t1}{9.9630}{2.4682}{,}
\wordat{373.704}{87.874}{zpl-Regular-lf-t1}{9.9630}{26.1336}{arXiv:}
\wordat{399.841}{87.874}{cmtt10}{8.9660}{42.1422}{1212.3150}
\wordat{441.984}{87.874}{zpl-Regular-lf-t1}{9.9630}{2.4682}{,}
\wordat{446.940}{87.874}{zpl-Regular-lf-t1}{9.9630}{32.0081}{version}
\wordat{481.436}{87.874}{zpl-Regular-lf-t1}{9.9630}{4.9365}{2}
\wordat{488.861}{87.874}{zpl-Regular-lf-t1}{9.9630}{28.7895}{(2014).}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
}

\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(203.002,747.755){\href{https://doi.org/10.1112/plms/s3-2.1.257}{\linkarea{\rule{231.711bp}{12.364bp}}}}
\put(223.588,715.115){\href{https://doi.org/10.1007/s11139-021-00435-6}{\linkarea{\rule{293.314bp}{12.085bp}}}}
\put(102.003,702.766){\href{https://doi.org/10.1007/s11139-021-00435-6}{\linkarea{\rule{140.176bp}{12.000bp}}}}
\put(439.877,702.766){\href{https://arxiv.org/abs/2007.10313}{\linkarea{\rule{75.730bp}{12.000bp}}}}
\put(158.382,670.042){\href{https://doi.org/10.1155/S1073792898000592}{\linkarea{\rule{152.524bp}{12.084bp}}}}
\put(191.188,649.835){\href{https://doi.org/10.4064/aa155-1-1}{\linkarea{\rule{123.501bp}{13.418bp}}}}
\put(150.212,629.628){\href{https://doi.org/10.1112/S002557930000797X}{\linkarea{\rule{180.752bp}{12.085bp}}}}
\put(140.431,609.422){\href{https://boonsuan.github.io/erdos675_squarefree_old.pdf}{\linkarea{\rule{189.823bp}{12.084bp}}}}
\put(145.978,596.988){\href{https://boonsuan.github.io/erdos675_squarefree.pdf}{\linkarea{\rule{184.807bp}{12.085bp}}}}
\put(331.293,576.782){\href{https://arxiv.org/abs/2609.09221}{\linkarea{\rule{75.198bp}{12.084bp}}}}
\put(441.172,556.575){\href{https://arxiv.org/abs/2610.33628}{\linkarea{\rule{75.730bp}{12.085bp}}}}
\put(379.038,524.020){\href{https://web.maths.unsw.edu.au/~fkuo/pubs/preprint/ksww09-decomp.pdf}{\linkarea{\rule{137.864bp}{12.000bp}}}}
\put(102.003,511.502){\href{https://web.maths.unsw.edu.au/~fkuo/pubs/preprint/ksww09-decomp.pdf}{\linkarea{\rule{39.821bp}{12.084bp}}}}
\put(445.854,491.380){\href{https://arxiv.org/abs/1411.2360}{\linkarea{\rule{71.048bp}{12.000bp}}}}
\put(277.189,458.655){\href{https://doi.org/10.1002/mana.201900006}{\linkarea{\rule{239.713bp}{12.085bp}}}}
\put(102.003,446.222){\href{https://doi.org/10.1002/mana.201900006}{\linkarea{\rule{58.261bp}{12.084bp}}}}
\put(131.561,426.015){\href{https://hexagonmath.org/2612.02426v1}{\linkarea{\rule{267.121bp}{12.085bp}}}}
\put(171.513,393.375){\href{https://doi.org/10.1017/fms.2021.67}{\linkarea{\rule{287.600bp}{12.085bp}}}}
\put(150.136,360.735){\href{https://doi.org/10.1112/plms/s2-50.7.497}{\linkarea{\rule{306.323bp}{12.085bp}}}}
\put(225.658,328.095){\href{https://doi.org/10.1142/S1793042114500535}{\linkarea{\rule{264.361bp}{12.085bp}}}}
\put(165.157,295.455){\href{https://doi.org/10.1112/S0025579317000043}{\linkarea{\rule{278.379bp}{12.085bp}}}}
\put(142.818,262.815){\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Squarefree-values-of-quartics-and-power-free-values-of-polynomials-September-24-2026/build/main.tex}{\linkarea{\rule{267.606bp}{12.085bp}}}}
\put(142.481,230.175){\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/The-abc-conjecture-December-11-2026/build/main.tex}{\linkarea{\rule{78.376bp}{12.085bp}}}}
\put(142.481,209.968){\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Absolute-spectral-height-inequalities-on-the-projective-line-December-14-2026/build/main.tex}{\linkarea{\rule{231.920bp}{12.085bp}}}}
\put(308.373,189.762){\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal/SpectralBound/Inequality.lean}{\linkarea{\rule{161.196bp}{12.084bp}}}}
\put(236.459,177.328){\href{https://github.com/openai/math/commit/d8a83e95f2784780115951f4e26343f0de305676}{\linkarea{\rule{58.182bp}{12.085bp}}}}
\put(351.388,177.328){\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/docs/385.md}{\linkarea{\rule{116.603bp}{12.085bp}}}}
\put(267.335,157.122){\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal/Spectral.lean}{\linkarea{\rule{86.276bp}{12.084bp}}}}
\put(356.645,157.122){\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal/Band.lean}{\linkarea{\rule{67.547bp}{12.084bp}}}}
\put(427.226,157.122){\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal/Jets.lean}{\linkarea{\rule{67.547bp}{12.084bp}}}}
\put(101.769,147.105){\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Transcendence/Arith/Place/Defs.lean}{\linkarea{\rule{100.324bp}{8.777bp}}}}
\put(308.379,124.482){\href{https://arxiv.org/abs/2401.13981}{\linkarea{\rule{75.198bp}{12.084bp}}}}
\put(405.724,104.275){\href{https://arxiv.org/abs/2608.06682}{\linkarea{\rule{75.198bp}{12.085bp}}}}
\put(372.703,84.153){\href{https://arxiv.org/abs/1212.3150}{\linkarea{\rule{70.277bp}{12.000bp}}}}
}}
\finishsheet
\startsheet{50}
\layer{
\wordat{79.370}{780.751}{zpl-Regular-lf-t1}{8.9660}{8.9664}{50}
\wordat{364.430}{780.751}{zpl-Regular-lf-t1}{8.9660}{6.9759}{A}
\wordat{373.647}{780.751}{zpl-Regular-lf-t1}{8.9660}{32.5481}{uniform}
\wordat{408.437}{780.751}{zpl-Regular-lf-t1}{8.9660}{18.8743}{sieve}
\wordat{429.553}{780.751}{zpl-Regular-lf-t1}{8.9660}{13.2793}{for}
\wordat{445.074}{780.751}{zpl-Regular-lf-t1}{8.9660}{42.8953}{power-free}
\wordat{490.211}{780.751}{zpl-Regular-lf-t1}{8.9660}{25.6977}{values}
\wordat{80.947}{751.561}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[33]}
\wordat{102.999}{751.561}{zpl-Regular-lf-t1}{9.9630}{10.0824}{A.}
\wordat{115.574}{751.561}{zpl-Regular-lf-t1}{9.9630}{18.6670}{Sah,}
\wordat{136.724}{751.561}{zpl-Italic-lf-t1}{9.9630}{12.8468}{An}
\wordat{152.064}{751.561}{zpl-Italic-lf-t1}{9.9630}{37.4748}{improved}
\wordat{192.032}{751.561}{zpl-Italic-lf-t1}{9.9630}{25.3217}{bound}
\wordat{219.836}{751.561}{zpl-Italic-lf-t1}{9.9630}{10.0523}{on}
\wordat{232.382}{751.561}{zpl-Italic-lf-t1}{9.9630}{12.0325}{the}
\wordat{246.897}{751.561}{zpl-Italic-lf-t1}{9.9630}{18.2248}{least}
\wordat{267.615}{751.561}{zpl-Italic-lf-t1}{9.9630}{34.2480}{common}
\wordat{304.346}{751.561}{zpl-Italic-lf-t1}{9.9630}{34.0771}{multiple}
\wordat{340.916}{751.561}{zpl-Italic-lf-t1}{9.9630}{7.2577}{of}
\wordat{350.657}{751.561}{zpl-Italic-lf-t1}{9.9630}{44.9938}{polynomial}
\wordat{398.133}{751.561}{zpl-Italic-lf-t1}{9.9630}{39.3245}{sequences}
\wordat{437.458}{751.561}{zpl-Regular-lf-t1}{9.9630}{2.5131}{,}
\wordat{442.464}{751.561}{zpl-Regular-lf-t1}{9.9630}{26.6184}{arXiv:}
\wordat{469.081}{751.561}{cmtt10}{8.9660}{46.8246}{1911.00168}
\wordat{102.670}{739.127}{zpl-Regular-lf-t1}{9.9630}{29.0509}{(2019).}
\wordat{80.947}{718.724}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[34]}
\wordat{102.999}{718.724}{zpl-Regular-lf-t1}{9.9630}{10.0325}{A.}
\wordat{115.532}{718.724}{zpl-Regular-lf-t1}{9.9630}{7.2218}{V}
\wordat{121.554}{718.724}{zpl-Regular-lf-t1}{9.9630}{2.5006}{.}
\wordat{126.555}{718.724}{zpl-Regular-lf-t1}{9.9630}{51.3026}{Sutherland,}
\wordat{180.358}{718.724}{zpl-Italic-lf-t1}{9.9630}{27.5067}{18.785}
\wordat{210.365}{718.724}{zpl-Italic-lf-t1}{9.9630}{33.1881}{Number}
\wordat{246.054}{718.724}{zpl-Italic-lf-t1}{9.9630}{28.4870}{Theory}
\wordat{277.042}{718.724}{zpl-Italic-lf-t1}{9.9630}{5.8314}{I,}
\wordat{285.374}{718.724}{zpl-Italic-lf-t1}{9.9630}{29.9474}{Lecture}
\wordat{317.822}{718.724}{zpl-Italic-lf-t1}{9.9630}{5.0012}{6}
\wordat{322.823}{718.724}{zpl-Regular-lf-t1}{9.9630}{2.5006}{,}
\wordat{327.824}{718.724}{zpl-Regular-lf-t1}{9.9630}{64.0356}{Massachusetts}
\wordat{394.360}{718.724}{zpl-Regular-lf-t1}{9.9630}{36.7990}{Institute}
\wordat{433.660}{718.724}{zpl-Regular-lf-t1}{9.9630}{8.7921}{of}
\wordat{444.943}{718.724}{zpl-Regular-lf-t1}{9.9630}{51.0225}{Technology}
\wordat{494.915}{718.724}{zpl-Regular-lf-t1}{9.9630}{2.5006}{,}
\wordat{499.916}{718.724}{zpl-Regular-lf-t1}{9.9630}{15.9839}{Fall}
\wordat{102.999}{706.291}{zpl-Regular-lf-t1}{9.9630}{22.4158}{2025,}
\wordat{127.905}{706.291}{zpl-Regular-lf-t1}{9.9630}{14.4657}{pp.}
\wordat{144.862}{706.291}{zpl-Regular-lf-t1}{9.9630}{22.4158}{9\char21{}11.}
\wordat{80.947}{685.887}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[35]}
\wordat{102.999}{685.887}{zpl-Regular-lf-t1}{9.9630}{9.7926}{A.}
\wordat{114.461}{685.887}{zpl-Regular-lf-t1}{9.9630}{7.0491}{V}
\wordat{120.319}{685.887}{zpl-Regular-lf-t1}{9.9630}{2.4408}{.}
\wordat{124.439}{685.887}{zpl-Regular-lf-t1}{9.9630}{47.6256}{Sutherland}
\wordat{173.744}{685.887}{zpl-Regular-lf-t1}{9.9630}{22.0261}{(ed.),}
\wordat{197.616}{685.887}{zpl-Italic-lf-t1}{9.9630}{14.6450}{The}
\wordat{213.940}{685.887}{zpl-Italic-lf-t1}{9.9630}{27.4155}{further}
\wordat{243.035}{685.887}{zpl-Italic-lf-t1}{9.9630}{34.7575}{theorems}
\wordat{277.792}{685.887}{zpl-Regular-lf-t1}{9.9630}{2.4408}{,}
\wordat{282.069}{685.887}{zpl-Regular-lf-t1}{9.9630}{46.2197}{statements}
\wordat{329.968}{685.887}{zpl-Regular-lf-t1}{9.9630}{21.0595}{from}
\wordat{352.706}{685.887}{zpl-Regular-lf-t1}{9.9630}{13.6882}{the}
\wordat{368.074}{685.887}{zpl-Regular-lf-t1}{9.9630}{21.2060}{Lean}
\wordat{390.959}{685.887}{zpl-Regular-lf-t1}{9.9630}{56.5395}{development}
\wordat{449.178}{685.887}{zpl-Regular-lf-t1}{9.9630}{8.5820}{of}
\wordat{459.439}{685.887}{zpl-Regular-lf-t1}{9.9630}{8.4062}{L.}
\wordat{469.515}{685.887}{zpl-Regular-lf-t1}{9.9630}{33.9862}{Alp\char246{}ge,}
\wordat{505.337}{685.887}{zpl-Regular-lf-t1}{9.9630}{10.5640}{an}
\wordat{102.999}{673.454}{zpl-Regular-lf-t1}{9.9630}{50.6327}{anonymous}
\wordat{155.848}{673.454}{zpl-Regular-lf-t1}{9.9630}{51.8239}{collaborator}
\wordat{209.888}{673.454}{zpl-Regular-lf-t1}{9.9630}{16.5293}{and}
\wordat{228.634}{673.454}{zpl-Regular-lf-t1}{9.9630}{33.6152}{Claude,}
\wordat{264.524}{673.454}{zpl-Regular-lf-t1}{9.9630}{29.0557}{entries}
\wordat{295.799}{673.454}{cmtt10}{8.9660}{121.7441}{PowerFreeValuesPowerSaving}
\wordat{417.543}{673.454}{zpl-Regular-lf-t1}{9.9630}{2.4408}{,}
\wordat{422.256}{673.454}{cmtt10}{8.9660}{93.6493}{PowerFreeValuesBoxes}
\wordat{102.999}{661.021}{zpl-Regular-lf-t1}{9.9630}{16.8667}{and}
\wordat{122.357}{661.021}{cmtt10}{8.9660}{135.7911}{PowerFreeValuesShortIntervals}
\wordat{258.148}{661.021}{zpl-Regular-lf-t1}{9.9630}{2.4907}{,}
\wordat{263.129}{661.021}{zpl-Regular-lf-t1}{9.9630}{37.9077}{accessed}
\wordat{303.528}{661.021}{zpl-Regular-lf-t1}{9.9630}{9.9626}{24}
\wordat{315.981}{661.021}{zpl-Regular-lf-t1}{9.9630}{44.6923}{December}
\wordat{363.164}{661.021}{zpl-Regular-lf-t1}{9.9630}{22.4158}{2026.}
\wordat{80.947}{640.617}{zpl-Regular-lf-t1}{9.9630}{16.5977}{[36]}
\wordat{102.999}{640.617}{zpl-Regular-lf-t1}{9.9630}{11.6770}{M.}
\wordat{117.048}{640.617}{zpl-Regular-lf-t1}{9.9630}{28.6359}{Zhong}
\wordat{148.057}{640.617}{zpl-Regular-lf-t1}{9.9630}{16.5293}{and}
\wordat{166.959}{640.617}{zpl-Regular-lf-t1}{9.9630}{7.5276}{T.}
\wordat{176.859}{640.617}{zpl-Regular-lf-t1}{9.9630}{30.6276}{Zhang,}
\wordat{209.878}{640.617}{zpl-Regular-lf-t1}{9.9630}{16.3439}{The}
\wordat{228.595}{640.617}{zpl-Regular-lf-t1}{9.9630}{51.0037}{distribution}
\wordat{281.971}{640.617}{zpl-Regular-lf-t1}{9.9630}{8.5820}{of}
\wordat{292.925}{640.617}{zpl-Regular-lf-t1}{9.9630}{48.6215}{square-free}
\wordat{343.919}{640.617}{zpl-Regular-lf-t1}{9.9630}{34.2889}{integers}
\wordat{380.581}{640.617}{zpl-Regular-lf-t1}{9.9630}{8.5234}{in}
\wordat{391.477}{640.617}{zpl-Regular-lf-t1}{9.9630}{44.2475}{arithmetic}
\wordat{438.097}{640.617}{zpl-Regular-lf-t1}{9.9630}{55.4363}{progressions}
\wordat{495.905}{640.617}{zpl-Regular-lf-t1}{9.9630}{19.9953}{with}
\wordat{102.700}{628.184}{zpl-Regular-lf-t1}{9.9630}{26.3909}{prime}
\wordat{131.582}{628.184}{zpl-Regular-lf-t1}{9.9630}{27.7956}{power}
\wordat{161.868}{628.184}{zpl-Regular-lf-t1}{9.9630}{32.1294}{moduli}
\wordat{193.997}{628.184}{zpl-Regular-lf-t1}{9.9630}{2.4906}{,}
\wordat{198.979}{628.184}{zpl-Italic-lf-t1}{9.9630}{5.8082}{J.}
}
\layer{
\wordat{207.277}{628.184}{zpl-Italic-lf-t1}{9.9630}{33.0559}{Number}
\wordat{242.824}{628.184}{zpl-Italic-lf-t1}{9.9630}{28.3735}{Theory}
\wordat{273.688}{628.184}{zpl-Bold-lf-t1}{9.9630}{14.9439}{284}
\wordat{291.123}{628.184}{zpl-Regular-lf-t1}{9.9630}{29.0509}{(2026),}
\wordat{322.664}{628.184}{zpl-Regular-lf-t1}{9.9630}{37.3597}{149\char21{}177.}
\put(79.370,777.184){\rule{436.535bp}{0.279bp}}
}

\contacts
\AddToShipoutPictureFG*{\AtPageLowerLeft{
\put(441.464,747.840){\href{https://arxiv.org/abs/1911.00168}{\linkarea{\rule{75.438bp}{12.000bp}}}}
\put(179.366,714.918){\href{https://math.mit.edu/classes/18.785/2025/LectureNotes6.pdf}{\linkarea{\rule{144.452bp}{12.085bp}}}}
\put(196.617,682.082){\href{https://math.mit.edu/~drew/alpoge-anon-claude/further/}{\linkarea{\rule{82.171bp}{12.084bp}}}}
\put(208.887,636.812){\href{https://doi.org/10.1016/j.jnt.2026.01.006}{\linkarea{\rule{308.015bp}{12.084bp}}}}
\put(102.003,624.378){\href{https://doi.org/10.1016/j.jnt.2026.01.006}{\linkarea{\rule{92.991bp}{12.085bp}}}}
}}
\finishsheet

\end{document}